\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb,mathrsfs}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{caption}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\def\paperTitle{Bounded Gaps Between Primes: An Upper Bound of 158}

\def\paperAuthor{
Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}.}
\and Song Yue
}

\renewcommand{\d}{\mathrm{d}} 

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{December 13, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
Let $p_n$ be the $n$th prime and set $H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n)$.
Zhang~\cite{zha14} proved $H_1<7\times 10^7$.
Polymath8a~\cite{pol14} proved $H_1\le4680$.
Maynard~\cite{may15} proved $H_1\le600$.
Polymath8b~\cite{polb14} proved $H_1\le246$.
Stadlmann~\cite{sta26} proved $H_1\le240$.
Song and Yue~\cite{sy26_236} proved $H_1\le236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} reported $H_1\le186$.
Sharifi~\cite{g26} reported $H_1\le182$.
Song and Yue~\cite{sy26_176} proved $H_1\le176$.
Song and Yue~\cite{sy26_168} proved $H_1\le168$.
Song and Yue~\cite{sy26_162} proved $H_1\le162$.
In this paper, we prove that $H_1\le158$, so there are infinitely many pairs of consecutive primes that differ by at most $158$.
\end{abstract}
\newpage

\section{Introduction}
Let $p_n$ denote the $n$th prime.
By the prime number theorem, the average of the first $n$ gaps between consecutive primes is asymptotic to $\log n$.
How small a gap can occur infinitely often?
Define
\[
    H_1:=\liminf_{n\to\infty}(p_{n+1}-p_n).
\]
When finite, $H_1$ is the smallest integer that occurs infinitely often as a gap between consecutive primes.
Since all but the first gap are even, $H_1\ge2$.
The twin prime conjecture asserts that $H_1=2$.

For a positive even integer $d$, let $\pi_d(x)$ count the pairs of primes $p<q$ with $p\le x$ and $q-p=d$.
Thus $\pi_2(x)$ counts twin prime pairs, whereas for $d>2$ the two primes need not be consecutive.
In 1923, Hardy and Littlewood~\cite{hl23} conjectured that for each fixed positive even integer $d$,
\[
    \pi_d(x)\sim c_d\frac{x}{(\log x)^2},
    \qquad c_2=2C_2,\qquad C_2:=\prod_{p>2}(1-\tfrac{1}{(p-1)^2}),
\]
where $x\to\infty$, $c_d>0$ is an explicit constant depending only on $d$, and the product runs over the odd primes.

For every $\epsilon>0$, are there infinitely many $n$ for which $p_{n+1}-p_n<\epsilon\log p_n$?
In 2009, Goldston, Pintz, and Y{\i}ld{\i}r{\i}m~\cite{gpy09} proved unconditionally that
\[
    \liminf_{n\to\infty}\frac{p_{n+1}-p_n}{\log p_n}=0
\]
and showed that the Elliott--Halberstam conjecture implies $H_1\le16$.

In 2013, Zhang~\cite{zha14} proved the first unconditional bound on $H_1$, namely $H_1<7\times10^7$.
Later that year, Polymath8a~\cite{pol14} reduced the upper bound to $4680$.

The diameter of a block of $m+1$ consecutive primes is the sum of $m$ consecutive prime gaps.
For each integer $m\ge1$, define the limit inferior of these diameters by
\[
    H_m:=\liminf_{n\to\infty}(p_{n+m}-p_n).
\]
The inequality $H_m\le H$ means that for arbitrarily large $x$, the interval $[x,x+H]$ contains at least $m+1$ primes.
Maynard~\cite{may15} proved $H_1\le600$ and $H_m\le C m^3 e^{4m}$ for an absolute constant $C$, and obtained $H_1\le12$ under the Elliott--Halberstam conjecture.
In 2014, Polymath8b~\cite{polb14} proved $H_1\le246$ and $H_2\le398130$ unconditionally and $H_1\le6$ under the generalized Elliott--Halberstam conjecture.

In 2026, Stadlmann~\cite{sta26} lowered the unconditional upper bound on $H_1$ to $240$.
Song and Yue~\cite{sy26_236} improved it to $236$.
Axiom~\cite{axi26} reported $H_1\le212$.
OpenAI~\cite{oai26} gave the bound $H_1\le186$.
Sharifi~\cite{g26} reported a further improvement to $182$.

Song and Yue~\cite{sy26_176} then proved $H_1\le176$.
In their next paper~\cite{sy26_168}, they reduced the bound to $168$.
Their subsequent paper~\cite{sy26_162} established $H_1\le162$.

\subsection{Our result}
We state our result as follows.

\begin{theorem}[Informal version of Theorem~\ref{thm:paired_admissible_translates}]
\label{thm:intro_hereditary_two_primes}
We have $H_1\le158$.
\end{theorem}

This improves the bound of Song and Yue~\cite{sy26_162} from $162$ to $158$ (Table~\ref{tab:prime_gap_bounds}). Thus for some fixed even integer $d$ with $2\le d\le158$, we have $p_{n+1}-p_n=d$ for infinitely many $n$.

\begin{table}[!ht]
\centering
\caption{Upper bounds for $H_1$.}\label{tab:prime_gap_bounds}
\begin{tabular}{|c|l|l|r|}
\hline
\textbf{Year} & \textbf{Authors} & \textbf{Reference} & \textbf{$H_1\leq$}\\
\hline
2013 & Zhang & \cite{zha14} & $7\times 10^7$\\
2013 & Polymath8a & \cite{pol14} & $4680$\\
2013 & Maynard & \cite{may15} & $600$\\
2014 & Polymath8b & \cite{polb14} & $246$\\
2026 & Stadlmann & \cite{sta26} & $240$\\
2026 & Song and Yue & \cite{sy26_236} & $236$\\
2026 & Axiom & \cite{axi26} & $212$\\
2026 & OpenAI & \cite{oai26} & $186$\\
2026 & Sharifi & \cite{g26} & $182$\\
2026 & Song and Yue & \cite{sy26_176} & $176$\\
2026 & Song and Yue & \cite{sy26_168} & $168$\\
2026 & Song and Yue & \cite{sy26_162} & $162$\\
\hline
2026 & This paper & Theorem~\ref{thm:intro_hereditary_two_primes} & $158$\\
\hline
\end{tabular}
\end{table}
\section{Preliminaries}

\subsection{Dense divisors and discrepancy}\label{subsec:dense_divisors_and_discrepancy}

\begin{definition}[Discrepancy]\label{def:progression_discrepancy}
Let $\tau$ count divisors and $*$ denote Dirichlet convolution. For $(b,q)=1$, let $\Delta(f;q,b)$ be the sum of $f$ on $b\bmod q$ minus the mean of the sums over all reduced residue classes modulo $q$.
\end{definition}

\begin{definition}[Sequences at scale $N$]\label{def:coefficient_sequences}
Put $\ell:=\log x$. A coefficient at scale $N\ge1$ has support in $[cN,CN]$ and size $O(\tau(m)^C\ell^C)$ for fixed $0<c<C$. A smooth factor is $\psi(m/N)$ with $\psi$ supported in $[c,C]$ and $\|\psi^{(r)}\|_\infty\ll_r\ell^{C_r}$ for $r\ge0$. All bounds are uniform.
\end{definition}

\begin{definition}[Siegel--Walfisz property {\cite[Definition~2.5(ii)]{pol14}}]\label{def:siegel_walfisz_property}
With $\Delta$ as in Definition~\ref{def:progression_discrepancy}, a coefficient $\beta$ at scale $N$ has property $S$ if for some fixed $C$ and every $A>0$,
$|\Delta(\beta\mathbf1_{(\cdot,s)=1};q,b)|\ll_A\tau(qs)^C N\ell^{-A}$ uniformly for $q,s\ge1$ and $(b,q)=1$.
\end{definition}

\begin{definition}[Dense divisors]\label{def:divisor_discrepancy_dense_divisors}
For $Y\ge1$ put $D_0(Y):=\mathbb Z_{>0}$. For $j\ge1$, put $q\in D_j(Y)$ if for all integers $a,b\ge0$ with $a+b=j-1$ and $1\le U\le Yq$ there are $l\in D_a(Y)$ and $r\in D_b(Y)$ with $q=lr$ and $U/Y\le r\le U$.
\end{definition}

\begin{definition}[Moduli]\label{def:divisor_discrepancy_moduli}
Take $j\in\{0,1,2,3\}$ and fixed $0<\epsilon<1/2$. For $j>0$ fix $0<\omega<1/12$ and $0<\delta<1/4+\omega$. For $j=0$ put $\omega:=0$ and $\delta:=1$. Use $\mathcal D_j:=\{q\le x^{1/2+2\omega-\epsilon}:\mu^2(q)=1,\ q\in D_j(x^\delta)\}$.
\end{definition}

\begin{definition}[Residue classes]\label{def:distribution_residue_classes}
For $j>0$, let $A(q)$ consist of the classes obtained from at most $C$ unit choices per prime, with $C$ fixed. For $j=0$, take all units modulo $q$.
\end{definition}

\begin{definition}[Distribution]\label{def:divisor_discrepancy_distribution}
For $A(q)$ as in Definition~\ref{def:distribution_residue_classes}, let $f\in\mathcal E_j$ if for all fixed $K,A>0$, uniformly in the choices,
$\sum_{q\in\mathcal D_j}\tau(q)^K\max_{b\in A(q)}|\Delta(f;q,b)|\ll_{K,A,C} x(\log x)^{-A}$.
Empty maxima are zero. For $\mathcal E_j^*$ take $K=0$ and, only if $j>0$, one choice per prime.
\end{definition}

\begin{definition}[Common ranges]\label{def:divisor_discrepancy_common_ranges}
Use $j=0$ without further restrictions. At $j=1,2,3$ impose respectively $108\omega+30\delta<1$, $280\omega+80\delta<3$, $240\omega+80\delta<3$.
\end{definition}

\subsection{Distribution of convolutions}\label{subsec:distribution_of_convolutions}

\begin{definition}[Bilinear ranges]\label{def:divisor_discrepancy_bilinear_ranges}
For $0<\sigma<1/2$ use $68\omega+14\delta<1$ at $j=1,2$, with $54\omega+15\delta+5\sigma<1$ at $j=1$ and $56\omega+16\delta+4\sigma<1$ at $j=2$. At $j=3$ use $72\omega+24\delta<1$, $48\omega+16\delta+4\sigma<1$ and $64\omega+20\delta+2\sigma<1$.
\end{definition}

\begin{definition}[Two factors]\label{def:divisor_discrepancy_two_factors}
Take coefficients $\alpha,\beta$ at $M,N$ as in Definition~\ref{def:coefficient_sequences}, with $MN\asymp x$ and $\beta$ satisfying $S$ of Definition~\ref{def:siegel_walfisz_property}. At $j=0$ take $M,N\ge x^\kappa$ for fixed $\kappa>0$. Otherwise take $x^{1/2-\sigma}\le N\le x^{1/2}$ in Definition~\ref{def:divisor_discrepancy_bilinear_ranges}.
\end{definition}

\begin{definition}[Three smooth factors]\label{def:divisor_discrepancy_three_smooth_factors}
For $j>0$ take a coefficient $\alpha$ at $M$ and smooth $\psi_i$ at $N_i$ for $1\le i\le3$, with $MN_1N_2N_3\asymp x$. Require $1/18+28\omega/9+2\delta/9<1/10$, $x^{.2}\le N_i\le x^{.4}$ and $N_iN_k\ge x^{.6}$ for $i\ne k$.
\end{definition}

\begin{definition}[Bilinear data away from the midpoint]\label{def:divisor_discrepancy_bilinear_data_away_from_midpoint}
For $j>0$ take coefficients $\alpha,\beta$ at $M,N$ with $MN\asymp x$, $N:=x^\gamma$ and $0<\gamma<1/2$. Require $S$ for $\beta$. Use parameters a fixed positive distance inside the stated strict inequalities.
\end{definition}

\begin{definition}[Shorter scales]\label{def:divisor_discrepancy_shorter_scales}
In Definition~\ref{def:divisor_discrepancy_bilinear_data_away_from_midpoint} take $j=1,2$ and $1/2-\sigma\le\gamma\le1/2-2\omega-c$ for fixed $c>0$, $0<\sigma<1/2$. Require $54\omega+15\delta+5\sigma<1$ at $j=1$ or $56\omega+16\delta+4\sigma<1$ at $j=2$.
\end{definition}

\begin{definition}[Incidence range]\label{def:divisor_discrepancy_incidence_range}
In Definition~\ref{def:divisor_discrepancy_bilinear_data_away_from_midpoint} take $j=3$ and $D>\delta$. Require $12\omega+6D<\gamma$, $16\omega+7D<\gamma$, $.3+8\omega+3.2D<\gamma$ and $\gamma+2\omega+D<1/2$.
\end{definition}

\begin{lemma}[Shorter factor {\cite[Theorem 5.1(i),(ii)]{pol14}}]\label{lem:divisor_discrepancy_shorter_factor}
In Definition~\ref{def:divisor_discrepancy_shorter_scales}, $\alpha*\beta\in\mathcal E_j^*$.
\end{lemma}

\begin{lemma}[Incidence {\cite[incidence companion, Theorem~2.1 and Corollary~9.3]{g26}}]\label{lem:divisor_discrepancy_incidence}
In Definition~\ref{def:divisor_discrepancy_incidence_range}, $\alpha*\beta\in\mathcal E_3^*$ uniformly on compact subranges.
\end{lemma}

\begin{lemma}[Bilinear estimate {\cite[Propositions 2.15, 2.16 and 2.18]{oai26}}]\label{lem:divisor_discrepancy_bilinear_estimate}
In Definition~\ref{def:divisor_discrepancy_two_factors}, $\alpha*\beta\in\mathcal E_j^*$.
\end{lemma}

\begin{lemma}[Trilinear estimate {\cite[Proposition 2.17]{oai26}}]\label{lem:divisor_discrepancy_trilinear_estimate}
In Definition~\ref{def:divisor_discrepancy_three_smooth_factors}, $\alpha*\psi_1*\psi_2*\psi_3\in\mathcal E_1^*$ at the same parameters.
\end{lemma}

\begin{lemma}[Divisor weights {\cite[Propositions 2.11 and 2.14]{oai26}}]\label{lem:divisor_weight_discrepancy}
For a coefficient at scale $x$, membership in $\mathcal E_j^*$ implies membership in $\mathcal E_j$.
\end{lemma}

\begin{lemma}[Prime intervals {\cite[Proposition 2.10]{oai26}}]\label{lem:divisor_discrepancy_prime_intervals}
Prime indicators on subintervals of $[N,2N]$ have $S$ at $N\ge x^\kappa$ for fixed $\kappa>0$.
\end{lemma}

\begin{lemma}[Smooth cutoffs {\cite[Lemma 3.4(iii), proof]{pol14}}]\label{lem:divisor_discrepancy_smooth_cutoffs}
For fixed $\kappa>0$ and $x^\kappa\le N\le4x$, smooth factors, also multiplied by $\mu\mathbf1_{m\le (2x)^{1/20}}$, have $S$.
\end{lemma}

\begin{definition}[Partitions of one]\label{def:divisor_discrepancy_partitions_of_one}
For a finite list of nonnegative numbers summing to one and $1/10<s<1/2$, consider a term $\ge1/2+s$, a subsum in $(1/2-s,1/2]$, or three distinct indices with terms in $[2s,1/2-s]$ and pair sums at least $1/2+s$.
\end{definition}

\begin{lemma}[Partition {\cite[Lemma 3.1]{pol14}}]\label{lem:divisor_discrepancy_partition}
At least one alternative in Definition~\ref{def:divisor_discrepancy_partitions_of_one} occurs.
\end{lemma}

\begin{lemma}[One smooth factor {\cite[Lemma 2.20]{oai26}}]\label{lem:single_smooth_factor_estimate}
For a coefficient $\alpha$ at $M$ and smooth $\psi$ at $N$, $MN\asymp x$, $x^{1/2-s}\le N\le x^{1/2}$ and $0<4s<1-28\omega-8\delta$, we have $\alpha*\psi\in\mathcal E_1^*$.
\end{lemma}

\begin{definition}[Three factor range]\label{def:three_factor_support_range}
Use $0<\sigma<1/6$, $15\sigma>1/2+56\omega+4\delta$ and $108\omega+2\delta>1$. Take $\alpha$ at $M$ and smooth $\psi_i$ at $N_i$ with $MN_1N_2N_3\asymp x$, $x^{2\sigma}\ll N_i\ll x^{1/2-\sigma}$ and $N_iN_k\gg x^{1/2+\sigma}$ for $i\ne k$.
\end{definition}

\begin{lemma}[Three smooth factors {\cite[incidence companion, Prop.~10.1, (10.5)--(10.6)]{g26}}]\label{lem:factor_support_three_smooth_factors}
In Definition~\ref{def:three_factor_support_range}, $\alpha*\psi_1*\psi_2*\psi_3\in\mathcal E_1^*$.
\end{lemma}

\begin{lemma}[Weil bound {\cite[Eq.~(4.3)]{pol14}}]\label{lem:weil_kloosterman_bound}
For prime $p$ and $p\nmid b$, $|\sum_{u\in\mathbb F_p^\times} e_p(au+b/u)|\ll\sqrt p$, with $e_q(t):=\exp(2\pi it/q)$.
\end{lemma}

\subsection{Primes and divisor weights in progressions}\label{subsec:primes_and_divisor_weights_in_progressions}

\begin{lemma}[Bombieri--Vinogradov {\cite[Theorem~2.3]{polb14}}]\label{lem:bombieri_vinogradov_theorem}
For fixed $0<\theta<1/2$ and $A>0$, the sum over $q\le x^\theta$ of $\max_{(b,q)=1}|\Delta(\Lambda\mathbf1_{[x,2x)};q,b)|$ is $\ll_A x\ell^{-A}$.
\end{lemma}

\begin{definition}[Two ranges for the von Mangoldt function]\label{def:von_mangoldt_distribution_ranges}
In Definition~\ref{def:divisor_discrepancy_moduli} take $j\in\{1,2\}$ and $\sigma:=.10001$. Require $2\omega<\sigma$, $68\omega+14\delta<1$ and $1/18+28\omega/9+2\delta/9<\sigma$. At order one require $54\omega+15\delta+5\sigma<1$ and at order two require $56\omega+16\delta+4\sigma<1$.
\end{definition}

\begin{lemma}[Dense moduli {\cite[Claim~2.3, Lemma~2.7 and Theorem~2.8(i),(ii),(iv),(v)]{pol14}}]\label{lem:von_mangoldt_distribution_for_dense_moduli}
Under Definition~\ref{def:von_mangoldt_distribution_ranges}, $\Lambda\mathbf1_{[x,2x)}\in\mathcal E_j^*$.
\end{lemma}

\begin{lemma}[Prime distribution {\cite[Corollary~2.19]{oai26}}]\label{lem:prime_distribution_in_progressions}
In Definition~\ref{def:divisor_discrepancy_common_ranges}, for $1\le j\le3$ the prime indicator and $\Lambda$ on subintervals of $[x,2x)$ satisfy the $\mathcal E_j^*$ estimate.
\end{lemma}

\begin{lemma}[Divisor moments {\cite[Lemma~1.3]{pol14}, \cite[Lemma~3.11]{sy26_176}}]\label{lem:divisor_moment_bounds}
For fixed $D,c>0$ and $q\le x^{1-c}$, $\sum_{n\le 2x,\ n\equiv b\bmod q}\tau(n)^D\ll (x/q)\tau(q)^C\ell^C$ for some $C=C(D,c)$.
\end{lemma}

\begin{lemma}[Classical bilinear range {\cite[Theorem~2.9]{pol14}}]\label{lem:classical_bilinear_range}
For $\alpha,\beta$ as in Definition~\ref{def:divisor_discrepancy_two_factors} at $j=0$, one has $\alpha*\beta\in\mathcal E_0^*$ for each fixed $0<\epsilon<1/2$.
\end{lemma}

\subsection{Ordered five-prime terms}\label{subsec:ordered_five_prime_terms}

\begin{definition}[Parameters for the decomposition]\label{def:harman_decomposition_parameters}
Define $\lambda:=1-2a$, $L:=1-a$ and $b:=8a-3$. Take $.4<a<5/12$, $.1<\lambda<1-I-a<I<a<c<.5$, $2I+3a<2$, $3I+7a<4$ and $2I+a>1$. For a prime $p_j$ write $\alpha_j:=\log_x p_j$.
\end{definition}

\begin{definition}[First ordered count]\label{def:first_ordered_five_prime_count}
For $x\le n<2x$ let $E_1(n)$ count $n=p_1p_2p_3p_4p_5$ with $\lambda<\alpha_4<\alpha_3<\alpha_2<\alpha_1<a$, $p_5>p_4$, $\alpha_1+\alpha_2<a$ and $\alpha_2+\alpha_3+\alpha_4>L$.
\end{definition}

\begin{definition}[Second ordered count {\cite[incidence companion, Section~11]{g26}}]\label{def:second_ordered_five_prime_count}
Let $E_2(n)$ count $n=p_2p_3p_4p_5p_6$ in the same interval with $\lambda<\alpha_j<b$ for $2\le j\le6$, $p_2,p_4>p_3$, $p_6>p_5$, $\alpha_2+\alpha_4<a$ and $\alpha_3+\alpha_4+\alpha_5>L$.
\end{definition}

\begin{definition}[Bilinear input {\cite[incidence companion, Section~10]{g26}}]\label{def:harman_bilinear_input}
On a common family of squarefree moduli with coherent primitive classes use the discrepancy bound of Definition~\ref{def:divisor_discrepancy_distribution} with $K=0$. Require it for products of two coefficients with property $S$, of scale product $\asymp x$ and shorter exponent in $[a,1/2]$.
\end{definition}

\begin{definition}[Smooth inputs]\label{def:harman_smooth_inputs}
Require the same estimate with one smooth factor of length at least $x^I$ and complementary coefficient satisfying $S$, or with three smooth factors of lengths $x^{1-2c}\ll N_i\ll x^c$, $N_iN_j\gg x^{1-c}$ for $i\ne j$, and a residual coefficient. Use total scale $\asymp x$ throughout.
\end{definition}

\begin{definition}[Uniformity in the decomposition]\label{def:harman_decomposition_uniformity}
Require Definitions~\ref{def:harman_bilinear_input} and~\ref{def:harman_smooth_inputs} uniformly on smooth subdivisions with fixed slack in the length ranges. Use the initial convolutions of \cite[application, Sections~3.4 and~4]{g26} and choose the first eligible pair in lexicographic order as in \cite[application, Section~4.2]{g26}.
\end{definition}

\begin{lemma}[Harman decomposition {\cite[incidence companion, Proposition~10.1 and Theorem~11.1]{g26}}]\label{lem:harman_decomposition}
Under Definitions~\ref{def:harman_decomposition_parameters}--\ref{def:harman_decomposition_uniformity} the bound holds for $\mathbf1_{\mathbb P}-E_1-E_2$ on $[x,2x)$.
\end{lemma}

\subsection{Incidence operators}\label{subsec:incidence_operators}

\begin{definition}[Dispersion {\cite[Sections~5.2--5.3]{pol14}}]\label{def:incidence_dispersion}
For a squarefree modulus $rq$ and a prescribed primitive class modulo $r$, use the average over primitive classes modulo $q$ with the class modulo $r$ fixed. In the dispersion sum the two short arguments then agree modulo $r$.
\end{definition}

\begin{definition}[Incidence rows]\label{def:incidence_rows}
For squarefree $q$, $(a,q)=1$ and input $F$ on $\mathbb Z/q\mathbb Z$ define
\[
 \mathcal I F(E,j):=\sum_{z\bmod q}F(z)e_q(a/(Ej+E^2z)),
\]
with zero summand at nonunit denominators and zero row if $(E,q)>1$.
\end{definition}

\begin{definition}[Window on the rows]\label{def:incidence_row_window}
Use a fixed smooth nonnegative weight $W$ on a bounded box, translated and scaled to lengths $D_1,D_2\ge1$ in the two row variables. Allow the shear $j-\tau E$ and an affine parametrization of $E$ with step a unit modulo $q$. Write $D:=\max(D_1,D_2)$.
\end{definition}

\begin{lemma}[Incidence window {\cite[incidence companion, Lemma~4.1]{g26}}]\label{lem:incidence_window_bound}
For $\epsilon>0$ and the rows and weights of Definitions~\ref{def:incidence_rows} and~\ref{def:incidence_row_window},
\[
 \sum_{E,j}W(E,j)|\mathcal I F(E,j)|^2\ll_\epsilon q^\epsilon(D_1D_2+q^{1/2}D+q^{3/2})\|F\|_2^2.
\]
\end{lemma}

\begin{definition}[Fraction inputs]\label{def:incidence_fraction_inputs}
Let $U,V\ge1$, take $O(V)$ distinct unit denominators $|u|\asymp U$ modulo $q$, and fix a shift $B$. For each $u$ distribute coefficients of size at most $|c_u|$ over an interval of $O(V)$ integers $k$. Define $F(z)$ as their sum over $(k+B)/u\equiv z\bmod q$.
\end{definition}

\begin{lemma}[Fractions {\cite[incidence companion, Lemma~5.1]{g26}}]\label{lem:incidence_fraction_bound}
In Definition~\ref{def:incidence_fraction_inputs}, $\|F\|_2^2\ll_\epsilon (qUV)^\epsilon(1+UV/q)V\sum_u|c_u|^2$ for each $\epsilon>0$.
\end{lemma}

\subsection{Complete sums and three smooth factors}\label{subsec:complete_sums_and_three_smooth_factors}

\begin{definition}[Kloosterman sums {\cite[Lemma~8.14]{sy26_176}}]\label{def:kloosterman_sums}
For $r=2,3$ and $z\in\mathbb F_p^\times$ define
\[
 \mathrm{Kl}_{r,p}(z):=p^{-(r-1)/2}\sum_{u_1\cdots u_r=z}e_p(u_1+\cdots+u_r),\qquad u_i\in\mathbb F_p^\times.
\]
\end{definition}

\begin{definition}[Six traces]\label{def:six_kloosterman_traces}
For six units $m_i$ modulo $p$ use either $F(z,m):=\mathrm{Kl}_{2,p}(z/m)$ or $F(z,m):=\mathrm{Kl}_{3,p}(-zm)$ throughout. Define
\[
 K:=\sum_{z\in\mathbb F_p^\times}\prod_{i=1}^3 F(z,m_i)\overline{F(z,m_{i+3})}.
\]
\end{definition}

\begin{lemma}[Complete correlations {\cite[Lemmas~3.30, 3.31, 8.28 and~A.11]{sy26_176}}]\label{lem:complete_trace_correlations}
The traces in Definition~\ref{def:six_kloosterman_traces} are bounded. If some label occurs only once up to sign then $K\ll\sqrt p$.
\end{lemma}

\begin{definition}[Fourier scales {\cite[Kloosterman companion, Sections~11--12 and~14]{g26}}]\label{def:fourier_scales}
Take three smooth factors and a residual coefficient of length $M=x^w$ with total scale $\asymp x$. On squarefree moduli of size $Q=x^\theta$ use coherent units. Require the smooth lengths and their complementary Fourier lengths to be positive powers of $x$.
\end{definition}

\begin{definition}[Extraction {\cite[Lemma~3.32]{sy26_176}}]\label{def:fourier_divisor_extraction}
Choose one divisor of size $x^s$ with $s_0-\delta\le s\le s_0$ before removing the Fourier radical $b$ of the removed prime-power product $P$. With reduced size $V$ and common divisor $g$ define $U':=Q/(bVg)$, $W_1:=Vg$ and $K_1:=xPU'/(bQ^2M)$.
\end{definition}

\begin{definition}[Exponents at the frequency scale]\label{def:frequency_scale_exponents}
At $b=P=g=1$ define $u:=\theta-s$, $l:=u-s$ and $k:=1-\theta-s-w$. Require $k>0$. The following lists give the density powers at frequency scale $C=K_1$ in the three-factor estimate. Write $z:=\max(0,2w-s)$.
\end{definition}

\begin{definition}[Fourth moment powers]\label{def:distribution_ranges_fourth_moment_powers}
Let $\mathcal D_4$ contain $2w-k-2l,2w-s-2l,2w-k-l$ and $j+s/2-k,j+(k+u-s)/2$ for $j\in\{w,2w-u/2\}$.
\end{definition}

\begin{definition}[Sixth moment powers]\label{def:distribution_ranges_sixth_moment_powers}
Let $\mathcal D_6$ contain $2w-k-2l,2w-s-2l,w-k-l,2w-k-l+(k-u)/2$ and $j+(s-2k)/3,j+(k+u-s)/3$ for $j\in\{w,2w-u/3+(\delta-6w/7)/3\}$.
\end{definition}

\begin{definition}[Moving terms]\label{def:moving_term_exponents}
For $i=4,6$ define $B_i:=\max_{d\in\mathcal D_i}(\theta-1/2-s/4+(2w+z+d)/12)$. Use powers relative to $x$, allowing arbitrarily small losses in the smooth Fourier truncations.
\end{definition}

\begin{lemma}[Central terms {\cite[Lemma~8.29, Eq.~(128)]{sy26_176}}]\label{lem:central_fourier_terms}
For Definitions~\ref{def:fourier_scales}--\ref{def:frequency_scale_exponents}, the two central powers are bounded by $(w+3\theta+s_0)/2-1$ and $w+3\theta/2-1$.
\end{lemma}

\begin{lemma}[Fourth moment {\cite[Lemma~8.30, after Eq.~(130)]{sy26_176}}]\label{lem:fourth_moment_bound}
With the first extraction alone, the fourth moment on primes dividing only one modulus gives moving power at most $B_4$ at $b=P=g=1$.
\end{lemma}

\begin{definition}[Selected divisors]\label{def:selected_frequency_divisors}
For each reduced modulus on the two sides, with respective frequency divisors $f,f'$, select one divisor $D'$ before enlarging the moment. Require $(D')^{-1}+(D'/M)^6\ll bgf x^\delta M^{-6/7}$ on the first side and the same with $f'$ on the second.
\end{definition}

\begin{lemma}[Sixth moment {\cite[Lemmas~8.25--8.30]{sy26_176}}]\label{lem:sixth_moment_bound}
Under Definition~\ref{def:selected_frequency_divisors} the sixth moment gives moving power at most $B_6$ of Definition~\ref{def:moving_term_exponents} at $b=P=g=1$.
\end{lemma}

\begin{lemma}[Frequency divisors {\cite[Lemma~8.30]{sy26_176}}]\label{lem:frequency_divisor_bound}
Before the last square root the frequency gcd $e$ contributes $e^{-1/6}e_s^{-5/6}$, where $e_s$ is its part on the extracted factor and $e/e_s\mid g$.
\end{lemma}

\newcommand{\DLT}[1]{Lemma~\ref{lem:#1}}
\newcommand{\DHLdef}[1]{Definition~\ref{#1}}

\section{Quadratic comparisons for the prime score}\label{sec:quadratic_prime_score_comparisons}

\subsection{A two-prime correction}\label{subsec:two_prime_correction}

\begin{theorem}[Five squared norm bounds]\label{thm:paired_tests_squared_norm_bounds}
At the levels of \DHLdef{def:paired_test_levels}, paired divisor tests of prime value one satisfy the squared norm bounds of \DHLdef{def:paired_tests_norm_bounds}.
\end{theorem}
\begin{proof}
Use the ordered measure of \DHLdef{def:paired_tests_ordered_measure} and the test of \DHLdef{def:paired_divisor_test}. At the successive knots of \DHLdef{def:paired_tests_divisor_coefficients}, choose the following values of $1000f$. The first column gives $N$.
\[
\begin{array}{r|rrrrrrrrrrrr}
19&968&971&845&848&842&790&658&610&508&417&333&265\\
36&961&968&832&828&837&784&680&606&506&415&332&254\\
54&953&965&818&806&830&775&701&600&504&412&331&246\\
64&931&966&807&787&823&771&709&602&502&410&333&213\\
75&868&963&801&770&814&776&660&617&503&417&315&123
\end{array}
\]
For $1000\beta$ use the following entries. The first six entries after $N$ correspond to $(0,0),\ldots,(0,5)$ and the next five to $(1,1),\ldots,(1,5)$ in \DHLdef{def:paired_tests_pair_coefficients}.
\[
\begin{array}{r|rrrrrr|rrrrr}
19&1494&1358&1296&1161&1069&1016&1188&1129&1016&1007&0\\
36&1491&1345&1283&1149&1047&972&1165&1106&977&945&0\\
54&1490&1334&1271&1140&1041&969&1141&1084&958&972&0\\
64&1476&1320&1253&1124&1018&922&1124&1064&922&912&0\\
75&1422&1291&1219&1088&966&833&1109&1037&862&833&0
\end{array}
\]
For $p=2,\ldots,7$ use the mesh denominators $4000,4000,1600,800,400,400$, respectively. Apply Lemma~\ref{lem:ordered_simplices_cell_contribution} with these data. For each $1\le l<p$ start with remaining sum $R=M-l$ and lower endpoint $a_0=Mb$. In position $i$ take each integer from $a_{i-1}$ through $\lfloor R/(p-i+1)\rfloor$, subtract it from $R$ and continue, taking the entire remainder at the last position. This visits each ordered cell once.

Round each contribution up at 24 decimal places. Sum over the cells and $l$ and round up at six places. The resulting integers in millionths are
\[
\begin{array}{r|rrrrrr|r}
N\backslash p&2&3&4&5&6&7&\mathrm{Sum}\\ \hline
19&165419&93685&3077&242&0&0&262423\\
36&175553&95057&3851&328&0&0&274789\\
54&184660&96821&4959&439&0&0&286879\\
64&196895&98270&6059&576&1&1&301802\\
75&219888&100066&9319&760&1&1&330035
\end{array}
\]
Since $8b>1$, there are no higher orders. Adding one for the prime atom gives the assertion.
\end{proof}

\begin{definition}[Five levels]\label{def:paired_test_levels}
For $N=19,36,54,64,75$ in order, define $1000b_N$ by $155$, $150$, $145$, $140$, $135$ and $2000u_N$ by $846$, $851$, $856$, $861$, $867$. Write $b:=b_N$ and $u:=u_N$.
\end{definition}

\begin{definition}[Norm bounds]\label{def:paired_tests_norm_bounds}
In the same order define $10^6\nu_N$ by $1262423$, $1274789$, $1286879$, $1301802$ and $1330035$.
\end{definition}

\begin{definition}[Ordered measure]\label{def:paired_tests_ordered_measure}
Give the prime atom mass one. For $2\le p\le7$ use $0<\alpha_1<\cdots<\alpha_p$ with $\sum_j\alpha_j=1$ and density $1/\prod_j\alpha_j$ in the first $p-1$ coordinates. Denote the resulting measure by $\mu$ and define $\alpha_A:=\sum_{j\in A}\alpha_j$.
\end{definition}

\begin{definition}[Divisor coefficients]\label{def:paired_tests_divisor_coefficients}
Define $f$ by linear interpolation at the knots $b$, $.18$, $.20$, $.22$, $.24$, $.26$, $2b$, $.325$, $.36$, $.39$, $.41$ and $\lfloor1000u\rfloor/1000$. Extend it by zero outside their span.
\end{definition}

\begin{definition}[Pair coefficients]\label{def:paired_tests_pair_coefficients}
Index the first six successive knot intervals by $I_0,\ldots,I_5$, closed on the left and open on the right. Define $\beta$ to be constant on $I_r\times I_s$ for $0\le r\le1$ and $r\le s\le5$, and zero elsewhere.
\end{definition}

\begin{definition}[Retained region]\label{def:paired_tests_retained_region}
Retain a composite point when $\alpha_1>b$ and no nonempty proper subset has sum in $[u,1-u]$. Write $\mathcal A_p$ for all nonempty proper subsets of $\{1,\ldots,p\}$.
\end{definition}

\begin{definition}[Paired divisor test]\label{def:paired_divisor_test}
Define $\chi_N$ to be one at the prime atom and zero on discarded points. At a retained point define $\chi_N:=1-\sum_{A\in\mathcal A_p} f(\alpha_A)+\sum_{j<k}\beta(\alpha_j,\alpha_k)$.
\end{definition}

\subsection{Bounds on the ordered simplexes}\label{subsec:ordered_simplices}

\begin{definition}[Mesh cells]\label{def:ordered_simplices_mesh_cells}
Write $M\alpha_j=a_j+\xi_j$ with $a_j$ integral and $0<\xi_j<1$, omitting null boundaries. Define $l:=M-\sum_j a_j$, $a_A:=\sum_{j\in A}a_j$ and $d_a:=\prod_v(\#\{j:a_j=v\})!$, over distinct values $v$.
\end{definition}

\begin{definition}[Slice coefficient]\label{def:ordered_simplices_slice_coefficient}
For $1\le l<p$ define $V_{p,l}:=\sum_{j=0}^{l-1}(-1)^j\binom{p}{j}(l-j)^{p-1}/(p-1)!$.
\end{definition}

\begin{lemma}[Slice volume]\label{lem:ordered_simplices_slice_volume}
For nondecreasing $a$ and $1\le l<p$, the ordered slice has volume $M^{1-p}V_{p,l}/d_a$ in the first $p-1$ coordinates.
\end{lemma}
\begin{proof}
Before ordering the $\xi_j$, the cube volume below a sum $t$ is $\sum_{j=0}^p(-1)^j\binom{p}{j}(t-j)_+^p/p!$ by inclusion-exclusion. Its derivative at $l$ is $V_{p,l}$, the slice volume in the first $p-1$ variables since the last coordinate has coefficient one. Permutations preserve that volume. Only equal $a_j$ require ordering inside the cell, giving the divisor $d_a$. Scaling gives $M^{1-p}$.
\end{proof}

\begin{definition}[Subset intervals]\label{def:ordered_simplices_subset_intervals}
For $A\in\mathcal A_p$ with $r:=|A|$, define $J_A$ to be the open interval with endpoints $(a_A+\max(0,l+r-p))/M$ and $(a_A+\min(l,r))/M$.
\end{definition}

\begin{lemma}[Cell contribution]\label{lem:ordered_simplices_cell_contribution}
Use the meshes in Theorem~\ref{thm:paired_tests_squared_norm_bounds}. For $a_1\ge Mb$ the cell contributes at most $MV_{p,l}C^2/(d_a\prod_{j=1}^p(a_j+{\bf1}_{j>p-l}))$, with $C$ as below.
\end{lemma}
\begin{proof}
Since $\sum_{j\in A}\xi_j$ and $\sum_{j\notin A}\xi_j$ lie in $(0,r)$ and $(0,p-r)$ respectively and sum to $l$, we have $\alpha_A\in J_A$. If any $J_A\subseteq [u,1-u]$, take $C:=0$. Otherwise take the two inward endpoint limits of $f$ on $J_A$, its values at all intervening knots and zero when $J_A$ extends outside the support. Round their minimum down and maximum up at nine decimal places, obtaining $L_A$ and $U_A$.

Every endpoint of the six pair intervals is an integral multiple of $1/M$. Hence the pair sum $B_a:=\sum_{j<k}\beta(a_j/M,a_k/M)$ is constant on the ordered cell. Define
\[
 C:=\max(|1+B_a-\sum_A U_A|,|1+B_a-\sum_A L_A|).
\]
This bounds $|\chi_N|$ even on cells meeting the boundary of the retained region. The concave function $\sum_j\log(a_j+\xi_j)$ attains its minimum on the closed unordered slice at a vertex. At a vertex at most one coordinate can be fractional, and integrality of $l$ excludes even one. Of the vertices with $l$ ones the smallest product is obtained by placing them on the last $l$ coordinates, since $(a+1)/a$ decreases. Multiply the resulting density bound by the volume in Lemma~\ref{lem:ordered_simplices_slice_volume}.
\end{proof}

\subsection{A restriction from two and three prime factors}\label{subsec:paired_factor_restriction}

\begin{definition}[Central interval]\label{def:paired_factor_restriction_central_interval}
Define $J:=(.20,.423)$, $D:=\{(s,t):s,t,1-s-t\in J\}$ and $v:=1-s-t$. Write $\rho[h]$ for integration over $J$ with density $1/(s(1-s))$ and $\lambda[h]$ for integration over $D$ with density $1/(6stv)$.
\end{definition}

\begin{definition}[Central identity]\label{def:paired_factor_restriction_central_identity}
Extend functions on ordered simplexes by symmetry. For $g(s):=\chi(s,1-s)$ the central identity means $\chi(s,t,v)=g(s)+g(t)+g(v)-2$ almost everywhere on $D$.
\end{definition}

\begin{lemma}[Stability of the central identity]\label{lem:central_identity_stability}
Every linear combination of paired divisor tests with coefficients summing to one satisfies the central identity.
\end{lemma}
\begin{proof}
For $s\in J$ the point $(s,1-s)$ is retained. Its value is $1-f(s)$, since $1-s>.577$ and $s>.20$. For $(s,t)\in D$ the three singletons lie below $u$, their complements lie above $1-u$, and every pair sum exceeds $.577$. All pair coefficients vanish since the smaller coordinate in each pair exceeds $.20$. The value is $1-f(s)-f(t)-f(v)$. This proves the identity for one test. The constant term is preserved because the coefficients sum to one.
\end{proof}

\begin{definition}[Marginal density ratio]\label{def:paired_factor_restriction_marginal_density_ratio}
For $s\in J$ define $L(s):=\max(.20,.577-s)$, $B(s):=\min(.423,.80-s)$ and $c(s):=\log(B(s)/L(s))$.
\end{definition}

\begin{lemma}[Marginal integral]\label{lem:paired_factor_restriction_marginal_integral}
For any nonnegative measurable $h$ on $J$, $\lambda[h(s)+h(t)+h(v)]=\rho[ch]$.
\end{lemma}
\begin{proof}
By symmetry the three terms give equal integrals. For fixed $s$ the interval of integration for $t$ is $(L(s),B(s))$, with $L(s)+B(s)=1-s$. An antiderivative of $1/(t(1-s-t))$ is $\log(t/(1-s-t))/(1-s)$. Its endpoint difference is $2c(s)/(1-s)$. The factor $3/6$ cancels the factor two, leaving density $c(s)/(s(1-s))$.
\end{proof}

\begin{lemma}[Joint density bound]\label{lem:paired_factor_restriction_joint_density_bound}
On $D$ one has $0<c(s)+c(t)+c(v)<7/4$.
\end{lemma}
\begin{proof}
Each $c$ is positive on $J$. Up to $.377$ it equals $\log(.423/(.577-s))$ and is increasing and convex. From $.377$ onwards it equals $\log((.80-s)/.20)$ and decreases. Any excess over $.377$ can be transferred to coordinates below $.377$ without decreasing the sum, since $3(.377)>1$.

On the closed region with all three coordinates between $.20$ and $.377$ and total one, convexity bounds the sum by its maximum at a vertex. The vertices are the permutations of $(.246,.377,.377)$. Their common value is $\log(423^3/(331\cdot200^2))<7/4$, since $423^3/(331\cdot200^2)<\sum_{j=0}^6(7/4)^j/j!$.
\end{proof}

\begin{lemma}[Unavoidable composite mass]\label{lem:paired_factor_restriction_unavoidable_composite_mass}
Every real test of prime value one satisfying the central identity has squared norm greater than $1.216$.
\end{lemma}
\begin{proof}
Retain just the two-prime points over $J$ and the three-prime points over $D$. The factor $1/6$ in $\lambda$ accounts for the six orderings. Define $w:=g(s)+g(t)+g(v)$. By \DLT{paired_factor_restriction_marginal_integral} with $h:=g^2/c$, the two contributions sum to
\[
 \lambda[(w-2)^2+g(s)^2/c(s)+g(t)^2/c(t)+g(v)^2/c(v)].
\]
Cauchy--Schwarz and \DLT{paired_factor_restriction_joint_density_bound} bound the integrand below by $(w-2)^2+4w^2/7\ge16/11$. Subtracting $.20$ from each coordinate gives the simplex of total $.40$. Each upper cutoff removes a triangle of area $(.177)^2/2$, and the three triangles are disjoint. By $stv\le1/27$ the composite mass is at least
\[
 \frac{16}{11}\frac{27}{12}(.40^2-3(.177)^2)>.216.
\]
Add one for the prime atom.
\end{proof}

\subsection{The contribution of the five tests}\label{subsec:five_tests}

\begin{definition}[Comparison coefficients]\label{def:five_tests_comparison_coefficients}
For $.335\le z\le .4149$ define $K(\nu,z):=1/(\nu z^2)-1/z$. In the order of \DHLdef{def:paired_test_levels} define $10^6\nu_N^0$ by $1403892$, $1443398$, $1485112$, $1529461$ and $1583922$.
\end{definition}

\begin{lemma}[Coefficient gain]\label{lem:five_tests_coefficient_gain}
Throughout this range $K(\nu_N,z)\ge 1.2115 K(\nu_N^0,z)>0$.
\end{lemma}
\begin{proof}
Since $1.583922(.4149)<1$, division gives
\[
 \frac{K(\nu_N,z)}{K(\nu_N^0,z)}-1
 =\frac{\nu_N^0-\nu_N}{\nu_N(1-\nu_N^0 z)}.
\]
The right side increases with $z$. At $.335$, multiplying by the positive denominators gives lower bounds $.2115$, $.2560$, $.3065$, $.3586$ and $.4066$, respectively.
\end{proof}

\begin{definition}[Interval space]\label{def:five_tests_interval_space}
Use a finite measure space of intervals $J$ with weights $q_J F_J$, where $q_J>0$ and $F_J\ge1$. Write $[h]:=\sum_J q_J F_J h(J)$ for scalar or vector valued $h$. Define $[h,k]:=[\langle h,k\rangle]$ for functions taking values in a real Hilbert space.
\end{definition}

\begin{definition}[Nested projections]\label{def:five_tests_nested_projections}
For nested nonempty sets $E_N$, increasing with $N$, define $P_N$ to project orthogonally onto the scalar functions supported on $E_N$ with mean zero. For a scalar function $t$ define $v_N:=P_Nt-P_{N^-}t$, with zero initial projection, and $\Delta_N:=[v_N^2]$.
\end{definition}

\begin{definition}[Short vectors]\label{def:five_tests_short_vectors}
Let $\tau_N$ be the tests of Theorem~\ref{thm:paired_tests_squared_norm_bounds}. For $\sigma\in L^2(\mu)$ with $\|\sigma\|^2=1/z$, define $m_N:=\langle\sigma,\tau_N\rangle$ and $g:=\sum_N K(\nu_N,z)\Delta_N$.
\end{definition}

\begin{lemma}[Joint recovery]\label{lem:five_tests_joint_recovery}
Suppose $\langle W,\sigma\rangle=0$ and $\langle W,\tau_N\rangle=u_N'+rt(1/z-m_N)$ on $E_N$, with $u_N'$ and $r$ constant. Then $[W,W]\ge r^2g$.
\end{lemma}
\begin{proof}
Here $W$ is a function of $J$ with values in the space of \DHLdef{def:five_tests_short_vectors}. The mean-zero subspaces are nested. Thus the $v_N$ are pairwise orthogonal, supported on their respective $E_N$, and satisfy $[v_N]=0$ and $[tv_N]=\Delta_N$.

Define $Z_N:=rv_N(\tau_N/(\nu_N z)-\sigma)$. The constants $u_N'$ disappear on taking the mean. Theorem~\ref{thm:paired_tests_squared_norm_bounds} gives
\[
 2[W,Z_N]-[Z_N,Z_N]
 \ge r^2\Delta_N(\frac{2(1/z-m_N)}{\nu_N z}-\frac{1}{\nu_N z^2}
                 +\frac{2m_N}{\nu_N z}-\frac{1}{z})
 =r^2\Delta_N K(\nu_N,z).
\]
For distinct indices the inner product $[Z_N,Z_{N'}]$ vanishes by orthogonality in the interval variable alone. Expand $[W-\sum_N Z_N,W-\sum_N Z_N]\ge0$ and sum the preceding bounds.
\end{proof}

\begin{definition}[Selected intervals]\label{def:five_tests_selected_intervals}
Fix a nonempty set $A\subseteq E_{19}$. Define $H:=\sum_{J\in A}q_J$, $Y:=\sum_{J\in A}q_J/F_J$, $X_N:=[{\bf1}_{E_N}]$, $U:=H/(1-z)$ and $t(J):=z{\bf1}_A(J)/((1-z)F_J)$.
\end{definition}

\begin{lemma}[Size of the correction]\label{lem:five_tests_size_of_correction}
With \DHLdef{def:five_tests_selected_intervals}, $0\le g<U$ and $\sum_{n\le N}\Delta_n=(z/(1-z))^2(Y-H^2/X_N)$, summing over the five indices.
\end{lemma}
\begin{proof}
On $E_N$ the projection subtracts the constant $[t]/X_N$ and is zero elsewhere. Its squared norm is $[t^2]-[t]^2/X_N$. Substitution and the orthogonal sum of the successive differences give the identity. Since $Y\le H$ and all the coefficients satisfy $0<K(\nu_N,z)<(1-z)/z^2$, the bound follows.
\end{proof}

\begin{definition}[Row reward]\label{def:five_tests_row_reward}
For $0\le s<U$ define $R(s):=\max_{r\in\mathbb R}(1-(1-Ur)^2-(U-s)r^2)$. Define $g_0:=\sum_N K(\nu_N^0,z)\Delta_N$ using the same intervals and weights.
\end{definition}

\begin{lemma}[Increase in the recovered part]\label{lem:five_tests_increase_in_recovered_part}
With the same interval data, $R(g)-R(0)\ge 1.2115(R(g_0)-R(0))$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:five_tests_coefficient_gain} and~\ref{lem:five_tests_size_of_correction}, $0\le1.2115g_0\le g<U$. Completing the square gives the maximizer $r=U/(U(1+U)-s)$ and
\[
 R(s)=\frac{U^2}{U(1+U)-s},\qquad
 R(s)-R(0)=\frac{Us}{(1+U)(U(1+U)-s)}.
\]
The numerator grows by at least the asserted factor and the positive denominator decreases weakly. Each projection difference enters the new sum once.
\end{proof}

\subsection{An upper bound for the comparison}\label{subsec:comparison_upper_bound}

\begin{definition}[Projection sums]\label{def:comparison_upper_bound_projection_sums}
Keep $A,H,Y,z,t,U$ of \DHLdef{def:five_tests_selected_intervals}. For any finite increasing chain of sets containing $A$ take successive projection differences as in \DHLdef{def:five_tests_nested_projections}. Define $s:=\sum_n k_n\Delta_n$.
\end{definition}

\begin{definition}[Admissible coefficients for the bound]\label{def:comparison_admissible_coefficients}
Use either $k_n:=K(\nu,z)$ with $1\le\nu\le1/z$ bounding the squared norm of a test of prime value one satisfying the central identity, or $k_n:=M/(1-zM)$ with $0\le zM\le2/5$.
\end{definition}

\begin{lemma}[Uniform row bound]\label{lem:comparison_uniform_row_bound}
For \DHLdef{def:comparison_admissible_coefficients} we have $0\le s<U$ and $R(s)\le H/(H+27/152)$.
\end{lemma}
\begin{proof}
Define $d:=1-z$ and $c_*:=27/152$. In the first case \DLT{paired_factor_restriction_unavoidable_composite_mass} gives $\nu>152/125$, whence $z^2 k_n=1/\nu-z\le d-c_*$. In the second case $z^2 k_n\le 2z/3\le d-c_*$ since $z\le.4149$. All coefficients are nonnegative.

By orthogonality $\sum_n\Delta_n\le[t^2]=z^2Y/d^2$, independently of how far the chain extends. Consequently $s\le(d-c_*)H/d^2<U$, using $Y\le H$. Substituting in the expression for $R$ in \DLT{five_tests_increase_in_recovered_part} yields
\[
 R(s)=\frac{H^2}{H^2+dH-d^2s}\le \frac{H}{H+c_*}.
\]
\end{proof}

\begin{definition}[Degree masses]\label{def:comparison_upper_bound_degree_masses}
For $0\le j\le8192$ let $m_j\ge0$ be the total mass at degree $j$. Define $G:=\sum_j m_j$, $S:=\sum_{j\le7168}m_j$ and $\mathcal D_{36}:=\{6474,\ldots,7168\}$. For $i\in\mathcal D_{36}$ define $j(i):=14666-i$.
\end{definition}

\begin{definition}[Exterior charges]\label{def:comparison_upper_bound_exterior_charges}
Give degree $j>7168$ a cost $C_j\ge0$. For each $i\in\mathcal D_{36}$ let $A_i$ be the intervals selecting degree $i$ and $H_i:=\sum_{J\in A_i}q_J$. Require a charge of at least $q_J F_J C_{j(i)}$ for each $J\in A_i$, additive over these pairs.
\end{definition}

\begin{definition}[Comparison score]\label{def:upper_bound_comparison_score}
Define $P_{\rm c}$ as the total reward less the exterior charges. Allow reward at most $m_i$ below $6474$, at most $m_i R(s_i)$ on $\mathcal D_{36}$ with the preceding data and coefficients, and zero above $7168$. For $i\in\mathcal D_{36}$ with $H_i=0$ use zero.
\end{definition}

\begin{definition}[Degree penalty]\label{def:comparison_upper_bound_degree_penalty}
Define $D_*:=\sum_{i\in\mathcal D_{36}}(m_i-(\sqrt{m_i}-\sqrt{27C_{j(i)}/152})_+^2)$, where $y_+:=\max(y,0)$.
\end{definition}

\begin{lemma}[Cost of the first exterior degree]\label{lem:comparison_upper_bound_cost_of_first_exterior_degree}
One has $P_{\rm c}\le S-D_*$.
\end{lemma}
\begin{proof}
The first integer $j$ with $i+j>14665$ is $j(i)$, and the range of $j(i)$ is $7498$ through $8192$. Different $i$ give distinct columns. Since $F_J\ge1$, the assigned costs total at least $\sum_i H_i C_{j(i)}$. \DLT{comparison_uniform_row_bound} bounds the net contribution from each such row by $m_iH_i/(H_i+c_*)-C_{j(i)}H_i$, where $c_*:=27/152$.

For $m,C\ge0$ the supremum of $mH/(H+c_*)-CH$ over $H\ge0$ is $(\sqrt m-\sqrt{c_*C})_+^2$. For $C=0$ take the limit as $H$ tends to infinity. Otherwise the derivative is $mc_* /(H+c_*)^2-C$, so the maximizing value is $(\sqrt{mc_*/C}-c_*)_+$. Substitution and summation give the bound.
\end{proof}

\begin{lemma}[Necessary condition for a ratio below one]\label{lem:necessary_condition_for_ratio_below_one}
For $G>1$, $(G-P_{\rm c})/(G-1)<1$ requires $D_*<S-1$.
\end{lemma}
\begin{proof}
The positive denominator gives $P_{\rm c}>1$. Apply \DLT{comparison_upper_bound_cost_of_first_exterior_degree} and subtract one. The restriction concerns the score obtained from Definition~\ref{def:upper_bound_comparison_score}.
\end{proof}

\begin{definition}[Lift levels]\label{def:comparison_upper_bound_lift_levels}
For $7498\le j\le8192$ define $y_j:=1.24990-7j(.296)/(2\cdot8192)$. For $0<y\le.344$ define $a_y:=(y-1/4)_+$ and $b_+(y):=y-2a_y^2+8a_y^3/3$.
\end{definition}

\begin{definition}[Harmonic mass]\label{def:comparison_upper_bound_harmonic_mass}
Define $b_{\rm h}(y):=y$ for $0<y\le1/4$ and $b_{\rm h}(y):=2y-1/4-y\log(4y)$ for $1/4<y\le.344$.
\end{definition}

\begin{lemma}[Exterior charge bound]\label{lem:comparison_exterior_charge_bound}
For $0<y\le y_j$ one has $0<b_{\rm h}(y)\le b_+(y_j)$. Hence $m_j/b_{\rm h}(y)\ge m_j/b_+(y_j)$.
\end{lemma}
\begin{proof}
The levels satisfy $.2139\le y_j<.344$. Above $1/4$ the derivative of $b_{\rm h}$ is $1-\log(4y)>0$. The two branches agree at $1/4$, so $0<b_{\rm h}(y)\le b_{\rm h}(y_j)$. For $s\ge0$ define $f(s):=b_{\rm h}(1/4+s)-b_+(1/4+s)$ on $s\le.094$. Then $f(0)=f'(0)=0$ and
\[
 f''(s)=4-16s-\frac4{1+4s}=-\frac{64s^2}{1+4s}\le0.
\]
It follows that $f(s)\le0$. Below $1/4$ the functions are equal. Division gives the charge inequality.
\end{proof}

\begin{lemma}[Additivity across exterior groups]\label{lem:exterior_group_additivity}
If selecting $i$ charges every group of $j(i)$ at rate $q_JF_J/b_{\rm h}(y)$ with $0<y\le y_{j(i)}$, one may use $C_{j(i)}:=m_{j(i)}/b_+(y_{j(i)})$.
\end{lemma}
\begin{proof}
For each group multiply the rate by its nonnegative mass. \DLT{comparison_exterior_charge_bound} permits replacing all denominators by $b_+(y_{j(i)})$, even when the levels differ. Sum the masses at degree $j(i)$. A given interval uses different degrees for different $i$, so each of these charges is used at most once.
\end{proof}

\subsection{A sharper exterior charge}\label{subsec:exterior_charge}

\begin{definition}[Polynomial denominators]\label{def:exterior_charge_polynomial_denominators}
With $a:=a_y$ from \DHLdef{def:comparison_upper_bound_lift_levels}, define $b_2(y):=y-2a^2$ and
\[
 b_6(y):=b_2(y)+\frac83 a^3-\frac{16}3 a^4+\frac{64}5 a^5-\frac{512}{15}a^6.
\]
\end{definition}

\begin{lemma}[Harmonic denominator]\label{lem:exterior_charge_harmonic_denominator}
On every exterior row of \DHLdef{def:finite_score_rows}, $y:=z_{ij}$ satisfies $0<b_2(y)\le b_6(y)\le b_{\rm h}(y)$.
\end{lemma}
\begin{proof}
The branches in \DHLdef{def:finite_score_levels} decrease with $i$. Evaluating at $K_j+1$ and $8192$ gives $.2139\le y\le.344$. Below $1/4$ all three functions equal $y$. Above it, $0\le a\le.094$, so $b_2>0$ and
\[
 b_6-b_2=\tfrac83 a^3(1-2a)+\tfrac{64}5 a^5(1-8a/3)\ge0.
\]
By \DHLdef{def:comparison_upper_bound_harmonic_mass}, $b_{\rm h}-b_6$ and its first derivative vanish at $1/4$. Its second derivative for $y>1/4$ is $4096a^5/(1+4a)\ge0$. Integrating twice proves the last inequality.
\end{proof}

\begin{definition}[Refined charges]\label{def:exterior_charge_refined_charges}
In \DHLdef{def:finite_score_exterior_charge} replace only $c_{ij0}$ by $1/b_6(z_{ij})$ or $1/b_{\rm h}(z_{ij})$ to define $\widehat C$ or $C_{\rm h}$, respectively. In each case of \DHLdef{def:finite_score_selections} define $W_{ij}:=\sum_{J:p_{Jj0}<i}q_JF_J$.
\end{definition}

\begin{lemma}[Saving on the exterior rows]\label{lem:exterior_row_charge_saving}
We have $C_{\rm h}\le\widehat C$. In cases $0$ and $1$, respectively, $10^{17}(C-\widehat C)$ is at least $144968193755$ and $121199713849$.
\end{lemma}
\begin{proof}
The first assertion follows termwise from Lemma~\ref{lem:exterior_charge_harmonic_denominator}. For $d=0$ the upper endpoint in \DHLdef{def:finite_score_exterior_intervals} is $8192$. Interchanging the two finite sums gives
\[
 C-\widehat C=\sum_{j=0}^8\sum_{i=K_j+1}^{8192}d_{ij}W_{ij}
 (1/b_2(z_{ij})-1/b_6(z_{ij})).
\]
For each $j$ start with zero at $K_j$. For each of the $778$ selections add $\lfloor10^{54}q_J F_J\rfloor$ at $p_{Jj0}+1$, omitting indices above $8192$. The cumulative sum through $i$, divided by $10^{54}$, bounds $W_{ij}$ from below. Multiply by $d_{ij}$ from \DHLdef{def:finite_geometric_score} and the exact reciprocal difference, then round down to $54$ places. All factors are nonnegative. The sums for each $j$, rounded down in units of $10^{-17}$, are
\[
\begin{array}{r|rr@{\qquad}r|rr}
 j & a=0 & a=1 & j & a=0 & a=1 \\ \hline
 0&124243134823&103681663804 &5&130792622&113107628\\
 1&650040286&492482357 &6&8917536&6892813\\
 2&9714032400&8201668615 &7&11634728&10289052\\
 3&8743807032&7426168306 &8&58468144&57913588\\
 4&1407366181&1209527682 &&&
\end{array}
\]
Summing before the final rounding by column gives the two stated integers.
\end{proof}

\begin{definition}[Refined finite score]\label{def:exterior_charge_refined_finite_score}
With $P_{\rm fin}$ from \DHLdef{def:numerical_bounds_finite_score}, define $\widehat P_{\rm fin}:=P_{\rm fin}+C-\widehat C$ and $\widehat L_{\rm fin}:=G-\widehat P_{\rm fin}$. The short contribution and all projection terms are unchanged.
\end{definition}

\begin{lemma}[Refined finite ratios]\label{lem:exterior_charge_refined_finite_ratios}
In cases $0$ and $1$, respectively, $\widehat L_{\rm fin}/B<1.25627013419891$ and $\widehat L_{\rm fin}/B<1.19765054475440$.
\end{lemma}
\begin{proof}
Subtract the lower bounds in Lemmas~\ref{lem:finite_score_contribution_before_projection}, \ref{lem:numerical_bounds_recovered_contributions} and~\ref{lem:exterior_row_charge_saving} from $1.02654113160153628$ using \DLT{finite_score_mass_check}. In units of $10^{-17}$ the bounds are
\[
\begin{array}{c|rrr}
 a & \widehat P_{\rm fin}\text{ lower} & \widehat L_{\rm fin}\text{ upper} & B\text{ lower}\\ \hline
 0&99319830064268353&3334283095885275&2654113160153627\\
 1&99475413088055816&3178700072097812&2654113160153627
\end{array}
\]
For the last two columns $l,b$ and the claimed ratio bound $r$, $10^{14}(rb-l)$ equals $1510056217594657$ and $146814298420880$, respectively. Both integers are positive.
\end{proof}

\begin{lemma}[Transfer with harmonic charge]\label{lem:exterior_harmonic_charge_transfer}
If $G\in[G_-,G_+]$ and \DHLdef{def:prime_score_conditions_comparison_condition} holds with $C_{\rm h}$ in place of $C$, the bounds of Lemma~\ref{lem:exterior_charge_refined_finite_ratios} hold for $L/B$.
\end{lemma}
\begin{proof}
Apply \DLT{prime_score_conditions_projection_bound} to these vectors and maximize in the row variables by \DLT{numerical_bounds_row_optimization}. This gives $P\ge m_*+R-C_{\rm h}+\sum_i E_i\ge\widehat P_{\rm fin}$ by Lemma~\ref{lem:exterior_row_charge_saving}. Divide $G-P\le\widehat L_{\rm fin}$ by $B>0$. The comparison with $C$ alone does not give this stronger hypothesis.
\end{proof}

\subsection{A restriction on the paired tests for the given masses}\label{subsec:paired_mass_restriction}

\begin{definition}[Aggregated masses]\label{def:paired_mass_restriction_aggregated_masses}
In \DHLdef{def:comparison_upper_bound_degree_masses} take $m_0:=m_*$, $m_i:=0$ for $1\le i\le5645$ and $m_i:=\sum_{r=0}^8d_{ir}$ thereafter, using \DHLdef{def:finite_geometric_score}. For $7498\le j\le8192$ take $C_j:=m_j/b_+(y_j)$.
\end{definition}

\begin{lemma}[Paired test bound]\label{lem:restricted_mass_paired_test_bound}
Under Definitions~\ref{def:upper_bound_comparison_score} and~\ref{def:paired_mass_restriction_aggregated_masses}, the score satisfies $P_{\rm c}\le.99913055708735001$ and the ratio exceeds $1.03275832$.
\end{lemma}
\begin{proof}
Summing through $7168$ gives $10^{17}S\le101126038068907857$. To bound the penalty of \DHLdef{def:comparison_upper_bound_degree_penalty}, let $A_i:=10^{42}m_i$ and $V_i:=10^{42}(27/152)C_{14666-i}$. A lower bound for $10^{42}$ times the $i$th summand is
\[
 A_i-(1+\lfloor\sqrt{A_i}\rfloor-\lfloor\sqrt{\lfloor V_i\rfloor}\rfloor)_+^2,
\]
since the first root was rounded up and the subtracted root down. Starting at $6474$, sum these integers in successive blocks, divide by $10^{25}$ and take floors. The end degrees and lower bounds are
\[
\begin{array}{r|r@{\qquad}r|r}
 6599&1065410978299 &6999&299984314955431\\
 6699&7378003416804 &7099&379995140261842\\
 6799&62353283011365 &7168&281371107529394\\
 6899&180835100019717 &&
\end{array}
\]
Before rounding by blocks this gives $10^{17}D_*\ge1212982360172856$. Subtraction in \DLT{comparison_upper_bound_cost_of_first_exterior_degree} proves the first bound. \DLT{finite_score_mass_check} now gives
\[
 \frac{G-P_{\rm c}}{G-1}=1+\frac{1-P_{\rm c}}{G-1}\ge1+\frac{.00086944291264999}{.02654113160153628}>1.03275832.
\] This restriction uses \DHLdef{def:comparison_admissible_coefficients} and need not hold for tests violating the central identity.
\end{proof}

\subsection{Choosing the prices together with the projection}\label{subsec:joint_prices}

\begin{definition}[Price multipliers]\label{def:joint_prices_price_multipliers}
In case $1$ of \DHLdef{def:finite_score_selections} let $a_J$ be $10,8,7,6$ as $b_{J0}$ lies in $(-\infty,6500)$, $[6500,7000)$, $[7000,7100)$ or $[7100,\infty)$, respectively. Define $s'_{J0}:=10s_{J0}$ and $s'_{Jd}:=a_J s_{Jd}$ for $1\le d\le3$.
\end{definition}

\begin{definition}[Revised comparison]\label{def:joint_prices_comparison}
Use primes on quantities evaluated at $s'$ with all lengths, cutoffs, shifts and test vectors unchanged. Define $P'_{\rm fin}:=m_*+R-\widehat C'+\sum_i E'_i$ and $L'_{\rm fin}:=G-P'_{\rm fin}$. Use the rounding of \DLT{numerical_bounds_recovered_contributions} for $g'_i$.
\end{definition}

\begin{lemma}[Price constraints and cost]\label{lem:joint_prices_price_constraints_and_cost}
We have $s'_{J0}\le4000s'_{J1}$, $s'_{J1}\le2s'_{J2}$, $s'_{J2}\le100s'_{J3}$ and $10^{17}\widehat C'\le570053054026385$.
\end{lemma}
\begin{proof}
For each of the $778$ rows the three integers $400a_Js_{J1}-s_{J0}$, $2s_{J2}-s_{J1}$ and $100s_{J3}-s_{J2}$ are nonnegative by substitution. The intervals in \DHLdef{def:finite_score_exterior_intervals} depend only on the cutoffs. Since $F'_J=1+(a_J/10)(F_J-1)$, the multiplier on each old cost is $F'_J/F_J$ for $d=0$ and $10F'_J/(a_JF_J)$ otherwise.

Use the prefix sums of \DLT{finite_score_contribution_before_projection} with $1/b_6$ in column zero. For each interval multiply the difference by $q_JS'_J/s'_{Jd}$, rounding up at $54$ decimal places both in the prefix summands and after multiplication. The four column ceilings in units of $10^{-17}$ are
\[
 561510707299840,\qquad3291650540216,\qquad4872962681355,\qquad377733504976.
\]
Adding at precision $10^{-54}$ before taking the ceiling at $10^{-17}$ gives the stated total.
\end{proof}

\begin{lemma}[Recovery after the price change]\label{lem:joint_prices_recovery_after_price_change}
We have $0\le g'_i<.778U_i$ and $10^{17}\sum_i E'_i\ge408340790602142$.
\end{lemma}
\begin{proof}
Only $X_i$ and $Y_i$ change in \DHLdef{def:numerical_bounds_price_differences}. At $b_{J0}$ enter $q_JF'_J$ rounded both ways and $q_J/F'_J$ rounded down to $26$ places. Sum from larger to smaller degrees. In the first increment of \DLT{numerical_bounds_recovered_contributions} use the lower sums for $Y'_i$ and $X'_{l_{in}}$. In each later difference of reciprocals use the upper sum at the preceding index and the lower sum at the new index. Take positive parts by \DLT{numerical_bounds_nested_projections} and round each product with $K_{in}$ down to $27$ places. The maximum of $g'_i/U_i$ is between $.77790140$ and $.77790141$.

Substitute in \DHLdef{def:numerical_bounds_recovery}. Rounding each reward down at $21$ places gives the following block floors in units of $10^{-17}$, starting at $5646$. The middle column stops after the fourteen listed shifts.
\[
\begin{array}{r|rr}
 \text{last degree}&n\le84&n\le319\\ \hline
6299&66999556930&70682671493\\
6499&1217784869206&1304388832940\\
6699&6144852050284&6735782789755\\
6899&116787378990259&124747470029939\\
7099&202177473734218&223853336599438\\
7168&47945340850684&51629129678575
\end{array}
\]
The last column before rounding by blocks totals $4083407906021426564$ units of $10^{-21}$.
\end{proof}

\begin{lemma}[Revised score]\label{lem:joint_prices_score}
The score satisfies $P'_{\rm fin}\ge.99476616426644021$ and the loss satisfies $L'_{\rm fin}\le.03177496733509607$.
\end{lemma}
\begin{proof}
The price change preserves $H_{ir}$ and hence $R$. By Lemmas~\ref{lem:finite_score_contribution_before_projection}, \ref{lem:joint_prices_price_constraints_and_cost} and~\ref{lem:joint_prices_recovery_after_price_change}, a lower bound for $10^{17}P'_{\rm fin}$ is
\[
 71944903690650309+27693424999417955-570053054026385+408340790602142.
\]
Subtract the sum from $102654113160153628$ by \DLT{finite_score_mass_check}. The increase in the projection bound is $1639698295574$ units against an increase of $436359707369$ in the charge ceiling of the same precision, computed as in \DLT{joint_prices_price_constraints_and_cost} with the two price choices.
\end{proof}

\begin{lemma}[Comparison at the revised prices]\label{lem:joint_price_comparison}
If $G\in[G_-,G_+]$ and \DHLdef{def:prime_score_conditions_comparison_condition} holds at $s'$ with charge $C'_{\rm h}$, then $P\ge P'_{\rm fin}$ and $L\le L'_{\rm fin}$.
\end{lemma}
\begin{proof}
Use $q_JF'_J$ throughout the projection space, including the mean on each nested set, and replace $F_J$ by $F'_J$ in $t_i(J)$. The proof of \DLT{prime_score_conditions_projection_bound} applies with these positive masses and gives $\sum_i g'_ir_i^2$ as a lower bound for the square. \DLT{joint_prices_recovery_after_price_change} permits row optimization by \DLT{numerical_bounds_row_optimization}. The omitted part of $R$ is unchanged. Now $C'_{\rm h}\le\widehat C'$ by Lemma~\ref{lem:exterior_charge_harmonic_denominator}, giving the first assertion. Subtract it from $G$ for the second.
\end{proof}

\subsection{The diagonal for the restricted divisor sum}\label{subsec:restricted_diagonal}

\begin{definition}[Divisor weights]\label{def:restricted_diagonal_divisor_weights}
For a finite nonempty divisor-closed set $D$ of squarefree integers define $H_D:=\sum_{a\in D}1/\varphi(a)$ and $\lambda_D(d):=\mu(d)d H_D^{-1}\sum_{a\in D,\ d\mid a}1/\varphi(a)$. For such $D,E$ define $Q(D,E):=\sum_{d,e}\lambda_D(d)\lambda_E(e)/[d,e]$, with $[d,e]$ the least common multiple.
\end{definition}

\begin{lemma}[Common divisor sum]\label{lem:restricted_diagonal_common_divisor_sum}
We have $\lambda_D(1)=1$ and $Q(D,E)=H_{D\cap E}/(H_DH_E)$.
\end{lemma}
\begin{proof}
The first identity is immediate. For $r\mid a$ with $a$ squarefree, $\sum_{r\mid d\mid a}\mu(d)$ equals $\mu(r)$ if $a=r$ and zero otherwise. Thus
\[
 \sum_{r\mid d}\lambda_D(d)/d=\frac{\mu(r){\bf1}_{r\in D}}{\varphi(r)H_D}.
\]
Expand $1/[d,e]=(de)^{-1}\sum_{r\mid d,\ r\mid e}\varphi(r)$ and use the identity for both weights.
\end{proof}

\begin{definition}[Presieved divisors]\label{def:restricted_diagonal_presieved_divisors}
For $2\le w\le(\log x)^{1/4}$ define $W:=\prod_{p\le w}p$ and $B_x^*:=\varphi(W)(\log x)/W$. Define $D(t)$ to be the squarefree integers up to $x^t$ coprime to $W$. In $D^*(t)$ retain only those with all prime factors at most $x^{1/4}$.
\end{definition}

\begin{lemma}[Unrestricted harmonic sum]\label{lem:restricted_diagonal_unrestricted_harmonic_sum}
Uniformly for $0\le t\le.344$, we have $H_{D(t)}=tB_x^*+o(B_x^*)$.
\end{lemma}
\begin{proof}
Write $\mu^2(n){\bf1}_{(n,W)=1}/\varphi(n)=\sum_{ab=n}f(a)/b$. Comparison at prime powers gives multiplicative $f$ with $f(p)=-1/p$ for $p\le w$ and $f(p)=-f(p^2)=1/(p(p-1))$ otherwise. All remaining positive powers give zero. Hence $\sum f(a)=\varphi(W)/W$ and
\[
 \sum_a |f(a)|(1+\log a)\ll w(1+(\log w)^2).
\]
Indeed the small primes contribute at most $\prod_{2\le n\le w}(1+1/n)\le w$ to the absolute product and at most $\sum_{n\le w}(\log n)/n$ to the logarithmic factor. The other factors converge by comparison with $\sum_{n\ge2}(1+\log n)/n^2$. Sum $1/b$ up to $x^t/a$ and extend the leading sum to all $a$, using $t\log x\le\log a$ on the tail. The displayed error is $o(B_x^*)$ since $B_x^*\ge(\log x)/w$.
\end{proof}

\begin{lemma}[Prime reciprocal average]\label{lem:restricted_diagonal_prime_reciprocal_average}
Uniformly for $1/4\le u\le.344$, $\sum_{x^{1/4}<p\le x^u}(\log p)/((p-1)\log x)=u-1/4+O(1/\log x)$.
\end{lemma}
\begin{proof}
Define $\Lambda(p^k):=\log p$ for $k\ge1$ and zero elsewhere. For each prime power $p^k\in(n,2n]$ its contribution to the valuation of $\binom{2n}{n}$ is one, and all the other contributions are nonnegative. Thus $\sum_{n<d\le2n}\Lambda(d)\le2n\log 2$. Summing at powers of two and using positivity gives $\sum_{d\le N}\Lambda(d)\ll N$. Consequently
\[
 N\sum_{d\le N}\Lambda(d)/d=\sum_{d\le N}\Lambda(d)\lfloor N/d\rfloor+O(N)=\log(N!)+O(N).
\]
The right side is $N\log N+O(N)$ by integral comparison. Prime powers of exponent at least two and the replacement of $1/p$ by $1/(p-1)$ each cost at most $\sum_{n\ge2}(\log n)/(n(n-1))$ after division by $N$. Subtract the endpoint estimates and divide by $\log x$.
\end{proof}

\begin{lemma}[Restricted harmonic sum]\label{lem:restricted_diagonal_harmonic_sum}
Uniformly for $.2139\le y\le.344$, $H_{D^*(y)}/B_x^*=b_{\rm h}(y)+o(1)$.
\end{lemma}
\begin{proof}
For $y\le1/4$ apply Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} directly. Otherwise a removed integer has a unique prime factor $p>x^{1/4}$. The cofactor is smaller than $p$, so for large $x$ the exact deduction is
\[
 H_{D(y)}-H_{D^*(y)}=\sum_{x^{1/4}<p\le x^y}\frac{H_{D(y-\log p/\log x)}}{p-1}.
\]
By Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} the sum of the reciprocal weights is bounded. Divide by $B_x^*$ and apply Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} uniformly. Partial summation in Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} against $(y-u)/u$, of uniformly bounded variation, gives the deduction
\[
 \int_{1/4}^y (y-u)\frac{\mathrm d u}{u}+o(1)=y\log(4y)-y+1/4+o(1).
\]
Subtracting from $y+o(1)$ gives \DHLdef{def:comparison_upper_bound_harmonic_mass}.
\end{proof}

\begin{lemma}[Exterior diagonal]\label{lem:restricted_exterior_diagonal}
For $D:=D^*(z_{ij})$ on an exterior row, $B_x^*Q(D,D)=1/b_{\rm h}(z_{ij})+o(1)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:restricted_diagonal_common_divisor_sum} gives $B_x^*/H_D$. Apply Lemma~\ref{lem:restricted_diagonal_harmonic_sum} and the positive lower bound in Lemma~\ref{lem:exterior_charge_harmonic_denominator}. Multiplying by $q_J F'_J d_{ij}$ and summing over the finitely many indices $p_{Jj0}<i\le8192$ gives precisely the column $d=0$ of $C'_{\rm h}$ in the limit. This evaluates the divisor diagonal only. It does not establish the mixed identities in \DHLdef{def:prime_score_mixed_conditions}.
\end{proof}

\subsection{Integration of the partial sums on a cell}\label{subsec:cell_integration}

\begin{definition}[Product cells]\label{def:cell_integration_product_cells}
Use Definitions~\ref{def:larger_shift_cells}--\ref{def:disjoint_shifts_assignment} for $3\le p\le7$. For $p=8,9$ use the same rule with $N=140,112$, respectively, and $a_1\ge1$. Write $N\alpha_j=a_j+\xi_j$ and $l:=N-\sum_j a_j$.
\end{definition}

\begin{definition}[Slice densities]\label{def:cell_integration_slice_densities}
Let $B_1(u):={\bf1}_{(0,1)}(u)$. For integers $r\ge2$ define
\[
 B_r(u):=\frac{1}{(r-1)!}\sum_{j=0}^r(-1)^j\binom rj(u-j)_+^{r-1}.
\]
\end{definition}

\begin{definition}[Mean of a positive part]\label{def:cell_integration_mean_of_positive_part}
For $1\le r<p$ define $f_r(u):=B_r(u)B_{p-r}(l-u)/B_p(l)$ and $J_r(t):=\int_{-\infty}^t(t-u)f_r(u)\mathrm d u$. Use the uniform probability measure on $0<\xi_j<1$, $\sum_j\xi_j=l$, before ordering equal bins.
\end{definition}

\begin{lemma}[Partial sums on the slice]\label{lem:cell_integration_partial_sums_on_slice}
For $|A|=r$ with $1\le r<p$, the mean of $(t-\sum_{j\in A}\xi_j)_+$ equals $J_r(t)$.
\end{lemma}
\begin{proof}
The density of the sum of $r$ independent uniform coordinates on $(0,1)$ is $B_r$. Indeed, inclusion and exclusion for the upper bounds gives the distribution function as the alternating sum of translated simplex volumes $(u-j)_+^r/r!$ with multiplicities $\binom rj$. Differentiate away from the knots. On the slice use $u:=\sum_{j\in A}\xi_j$ and all but one coordinate in each of the two blocks as variables. This linear substitution in the first $p-1$ free coordinates has absolute determinant one. The two volume factors are $B_r(u)$ and $B_{p-r}(l-u)$. Their integral is $B_p(l)>0$ since $1\le l<p$. Normalizing proves the formula.
\end{proof}

\begin{definition}[Supporting lines]\label{def:cell_integration_supporting_lines}
Write $T_v(t):=J_r(v)+(t-v)J'_r(v)$ and $D:=2520p$. At each $t=j/p$ define $J_r^+(t):=\lceil D J_r(t)\rceil/D$ and $J_r^-(t):=\lfloor D\min_{\pm}T_{t\pm1/(2p)}(t)\rfloor/D$. Interpolate each bound linearly between knots.
\end{definition}

\begin{lemma}[Rational bounds]\label{lem:cell_integration_rational_bounds}
We have $J_r^-(t)\le J_r(t)\le J_r^+(t)$ for every real $t$. Both bounds are rational at rational arguments.
\end{lemma}
\begin{proof}
By \DLT{cell_integration_partial_sums_on_slice}, $J_r$ is convex with derivative $\int_{-\infty}^t f_r(u)\mathrm d u$. The upper chord dominates $J_r$. At both ends of a grid interval the lower value lies below the same tangent, taken at its midpoint. Linear interpolation therefore stays below that tangent everywhere on the interval.

For evaluation, split the support $[\max(0,l+r-p),\min(l,r)]$ at the integers. On each piece expand $f_r$ as a polynomial. For a monomial $cu^j$ on $[a,b]$ truncated at $b\le t$, add $c(b^{j+1}-a^{j+1})/(j+1)$ to $J'_r(t)$ and $c(b^{j+2}-a^{j+2})/(j+2)$ to $tJ'_r(t)-J_r(t)$. All endpoints for the required evaluations are rational.
\end{proof}

\begin{definition}[Signed bounds]\label{def:cell_integration_signed_bounds}
For $.335<z\le.4149$ start $U^-$ and $U^+$ at $z$. For each proper nonempty block $A$ of size $r$ and bin sum $s:=\sum_{j\in A}a_j$, add $(-1)^r J_r^\pm(Nz-s)/N$ to $U^\pm$ for even $r$, reversing the superscripts on $J$ for odd $r$.
\end{definition}

\begin{definition}[Cell weight]\label{def:integration_cell_weight}
On each interval of length $1/(pN)$ with endpoints on that grid, let $W$ equal $U^-$ if both endpoint values of $U^-$ are nonnegative, or $-U^+$ if both values of $U^+$ are nonpositive. Otherwise let $W:=0$. At a grid point use the interval to its right.
\end{definition}

\begin{lemma}[Integrated cell bound]\label{lem:integrated_cell_bound}
With tie divisor $d_a$ as in \DLT{factorization_weights_squared_norms}, the cell integral of $L_z^2$ against $\mu_p$ is at least $A_a(W/z)^2$, where $A_a:=10^{-18}\lfloor10^{18}N B_p(l)/(d_a\prod_j(a_j+l/p))\rfloor$.
\end{lemma}
\begin{proof}
Write $E$ for the uniform mean in \DHLdef{def:cell_integration_mean_of_positive_part}. The empty block contributes $z$ to $z E L_z$ and the full block contributes zero. By Lemmas~\ref{lem:cell_integration_partial_sums_on_slice} and~\ref{lem:cell_integration_rational_bounds}, $U^-\le z E L_z\le U^+$. The bounds are affine on each grid interval since $s$ is integral. The sign test gives $|z E L_z|\ge W$ throughout it.

Write $D_a:=\prod_j(a_j+\xi_j)$. Both $L_z$ and $D_a$ are symmetric under exchanges within equal bins. The ordered integral is therefore $N B_p(l)E(L_z^2/D_a)/d_a$. By Cauchy--Schwarz,
\[
 E(L_z^2/D_a)\ge(E L_z)^2/E D_a.
\]
The mean of a product of $r$ distinct fractional coordinates is at most $(l/p)^r$. Indeed by exchangeability it equals the mean of the normalized elementary symmetric polynomial. Averaging any two coordinates preserves their sum and increases their product weakly, so it cannot decrease that polynomial. Repeatedly averaging the largest and smallest coordinates gives the constant vector in the limit since the sum of squares decreases by half the squared range. Expanding $D_a$ now gives $E D_a\le\prod_j(a_j+l/p)$. Rounding down proves the bound.
\end{proof}

\begin{lemma}[Two factors]\label{lem:cell_integration_two_factors}
For $840\le k<1000$, the integral of $L_z^2$ on $k\le2000\alpha_1<k+1$ against $\mu_2$ is at least $8000/((2k+1)(3999-2k))$.
\end{lemma}
\begin{proof}
Both coordinates exceed $z$, so \DHLdef{def:disjoint_shifts_lift} gives $L_z=1$. The density $1/t+1/(1-t)$ is convex. Its value at the midpoint times the width $1/2000$ is the stated lower bound.
\end{proof}

\begin{definition}[Product masses]\label{def:cell_integration_product_masses}
For $d\in\{7,9\}$ and $85\le n\le319$ let $M_{n,d}(z)$ sum the bounds of Lemmas~\ref{lem:integrated_cell_bound} and~\ref{lem:cell_integration_two_factors} through $p=d$ at shifts at least $n$. Round down to $27$ places per exact shift and factor count, and separately for each two-factor band.
\end{definition}

\begin{lemma}[Disjoint products]\label{lem:cell_integration_disjoint_products}
The mass $M_{n,d}(z)$ is at most the integral of $L_z^2$ over the corresponding union with the ordered measures of \DHLdef{def:factorization_weights_ordered_density}.
\end{lemma}
\begin{proof}
Use $n_k$ of \DHLdef{def:disjoint_shifts_bands} for a two-factor band. Each higher cell has a single shift by \DHLdef{def:disjoint_shifts_assignment}, even when several blocks attain the maximum. Cells of fixed order are disjoint up to null boundaries, and different orders use distinct factor counts. Sum the bounds once per cell. In particular $p=8,9$ lie outside every listed test since $8b_n>1$ in \DLT{factorization_weights_squared_norms}.
\end{proof}

\subsection{The comparison through nine factors}\label{subsec:nine_factor_comparison}

\begin{definition}[Extended recovery]\label{def:nine_factor_comparison_extended_recovery}
At the prices of \DHLdef{def:joint_prices_price_multipliers} replace $M_n^-(z_i)$ by $M_{n,d}(z_i)$ throughout \DHLdef{def:numerical_bounds_recovery}. Denote the resulting quantities by $g_{i,d},E_{i,d}$ with the rounding in \DLT{numerical_bounds_recovered_contributions}. Define $P_d:=m_*+R-\widehat C'+\sum_i E_{i,d}$ and $L_d:=G-P_d$.
\end{definition}

\begin{lemma}[Numerical product masses]\label{lem:nine_factor_comparison_numerical_product_masses}
On the indicated rows and shifts, $z_i M_{n,7}(z_i)<.212$ and $z_i M_{n,9}(z_i)<.222$.
\end{lemma}
\begin{proof}
The masses decrease weakly with $n$, so take $n=85$. For each $p=3,\ldots,9$ and $l=1,\ldots,p-1$ list nondecreasing positive $a_j$ with sum $N-l$, taking each entry through the remaining average rounded down. In order of increasing $p$ the numbers of cells of positive shift are
\[
 67199,\quad7109828,\quad29744163,\quad17698157,\quad30118405,\quad47095448,\quad23925589.
\]
For a fixed grid interval and an exact shift, add the triples $A_a(w_0^2,w_0w_1,w_1^2)$ for that $p$, using the two endpoint values of the chosen affine function $W$. At $v:=pNz_i-\lfloor pNz_i\rfloor$ take the scalar product with $((1-v)^2,2v(1-v),v^2)$ and divide by $z_i^2$. This sums the squares without any cross term between cells. Round as in \DHLdef{def:cell_integration_product_masses} and add from the largest shift down. For $i=7168$, $z_i=1717/5000$, the floors of the separate contributions at $85$ in units of $10^{-13}$, in order from two through nine factors, are
\[
\begin{array}{rrrr}
2513828598143&1421281799946&471872470860&1090583973203\\
391490706517&279587765207&198008766527&95584851199.
\end{array}
\]
Taking the maximum of $z_i M_{85,d}(z_i)$ over $5646\le i\le7168$ and rounding up at eight places gives $.21183129$ and $.22191329$, respectively.
\end{proof}

\begin{lemma}[Projection totals]\label{lem:nine_factor_comparison_projection_totals}
For both choices $0\le g_{i,d}<.778U_i$. For $d=7,9$ the lower bounds for $10^{17}\sum_i E_{i,d}$ are $408840867824434$ and $411236749158171$, respectively.
\end{lemma}
\begin{proof}
Use the increments in \DLT{joint_prices_recovery_after_price_change}. For $n>84$ define $M:=M_{n,d}(z_i)$ and use the multiplier $M/(1-z_iM)$. The denominator is positive by \DLT{nine_factor_comparison_numerical_product_masses}. Round each product down at $27$ places before adding to the fourteen initial terms. In both cases $\max_i g_{i,d}/U_i<.77790141$. Rounding each $E_{i,d}$ down at $21$ places gives the following block floors at $17$ places starting at $5646$.
\[
\begin{array}{r|rr}
 \text{last degree}&d=7&d=9\\ \hline
6299&70733302942&70922980998\\
6499&1305662622548&1310501813155\\
6699&6744910657706&6780120797206\\
6899&124860716733857&125372818974146\\
7099&224175353344507&225743220458410\\
7168&51683491162872&51959164134253
\end{array}
\]
The sums at scale $10^{21}$ before rounding by blocks are
\[
 4088408678244341677,\qquad 4112367491581716281.
\]
\end{proof}

\begin{lemma}[Finite scores through seven and nine factors]\label{lem:seven_and_nine_factor_scores}
We have $P_7\ge.99477116503866313$ and $P_9\ge.99479512385200050$.
\end{lemma}
\begin{proof}
Use the same $m_*,R,\widehat C'$ as in \DLT{joint_prices_score}. In units of $10^{-17}$ the common lower bound before projection is
\[
 71944903690650309+27693424999417955-570053054026385=99068275636041879.
\]
Add the respective floors of \DLT{nine_factor_comparison_projection_totals}. No part of the former recovery is added separately.
\end{proof}

\begin{lemma}[Ratios for the revised case $1$]\label{lem:seven_and_nine_factor_ratios}
We have $L_7/B<1.19700874249967$ and $L_9/B<1.19610603745691$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:finite_score_mass_check} and~\ref{lem:seven_and_nine_factor_scores}. At scale $10^{17}$ the budget is at least $b:=2654113160153627$. The two loss ceilings $l_d$ are $3176996656287315$ and $3174600774953578$. For the displayed endpoints $r_d$, direct multiplication gives $10^{14}(r_db-l_d)=330474119680309$ and $1394615199271257$, respectively. Both differences are positive.
\end{proof}

\begin{definition}[Comparison through order $d$]\label{def:factor_order_comparison}
Use \DHLdef{def:prime_score_conditions_comparison_condition} at $s'$ with $C'_{\rm h}$. In \DHLdef{def:prime_score_norm_conditions} require $m_{in}=\|\tau_{in}\|^2\ge M_{n,d}(z_i)$ for appended shifts. Require the same orthogonality and mixed identities for these vectors.
\end{definition}

\begin{lemma}[Transfer through order $d$]\label{lem:factor_order_transfer}
For $G\in[G_-,G_+]$, \DHLdef{def:factor_order_comparison} implies $P\ge P_d$ and $L\le L_d$.
\end{lemma}
\begin{proof}
For an appended shift write $M:=M_{n,d}(z_i)$. \DLT{nine_factor_comparison_numerical_product_masses} gives $1-z_iM>0$. In the proof of \DLT{prime_score_conditions_projection_bound} use $(z_iM\sigma_i-\tau_{in})/(1-z_iM)$ in the corresponding increment. The constant in the mixed identity cancels by centering, and the coefficient of $r_i^2\Delta'_{in}$ is
\[
 \frac{m_{in}-z_i M^2}{(1-z_i M)^2}\ge\frac{M}{1-z_iM}.
\]
Distinct increments are orthogonal by \DLT{numerical_bounds_nested_projections}. The listed coefficients are unchanged, so the square pays at least $\sum_i g_{i,d}r_i^2$. Apply \DLT{numerical_bounds_row_optimization} using \DLT{nine_factor_comparison_projection_totals} and use $C'_{\rm h}\le\widehat C'$ as in \DLT{joint_price_comparison}. This proves $P\ge P_d$. Subtraction from $G$ gives the loss bound. The product integral in \DLT{cell_integration_disjoint_products} alone does not establish the mixed identities.
\end{proof}

\subsection{The exterior charge for the thirty tests}\label{subsec:extended_exterior_charge}

\begin{definition}[Restricted divisor set]\label{def:extended_exterior_charge_restricted_divisor_set}
Use $\eta:=459/2000$ and $b_{r,\eta}$ of \DHLdef{def:extended_shifts_scaled_denominator}. Write $b_{\rm h,\eta}:=b_{*,\eta}$. Let $D_\eta(y)$ consist of the members of $D(y)$ in \DHLdef{def:restricted_diagonal_presieved_divisors} with all prime factors at most $x^\eta$.
\end{definition}

\begin{lemma}[Diagonal with cutoff $x^\eta$]\label{lem:extended_charge_diagonal_at_cutoff}
For $D:=D_\eta(y)$ one has $B_x^* Q(D,D)=1/b_{\rm h,\eta}(y)+o(1)$ on exterior rows.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:restricted_diagonal_common_divisor_sum} and~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} it suffices to compute the loss from $H_{D(y)}/B_x^*=y+o(1)$. It vanishes for $y\le\eta$. Otherwise $y<2\eta$, so a deleted integer has exactly one prime $p>x^\eta$, larger than its cofactor. The deduction equals
\[
 \sum_{x^\eta<p\le x^y}\frac{H_{D(y-\log p/\log x)}}{(p-1)B_x^*}
 =\int_\eta^y (y-v)\frac{\mathrm d v}{v}+o(1)=y\log(y/\eta)-y+\eta+o(1).
\]
Indeed, subtracting the endpoint estimates in the proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} at $x^\eta$ and $x^v$ gives $v-\eta+O(1/\log x)$ for the weighted prime sum. The total reciprocal weight is bounded since $v\ge\eta$. Apply Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} uniformly and sum by parts against $(y-v)/v$. Subtracting gives $2y-\eta-y\log(y/\eta)$ for $y>\eta$ and $y$ otherwise. These are precisely the two branches of $b_{\rm h,\eta}$. Lemma~\ref{lem:extended_shifts_exterior_denominator} permits inversion.
\end{proof}

\begin{definition}[Prices for case $2$]\label{def:extended_charge_prices}
Apply the multipliers of \DHLdef{def:joint_prices_price_multipliers} to $Q_{36\mathrm b}$. Define $S'_J:=\sum_d s'_{Jd}$ and $F'_J:=S'_J/s'_{J0}$. In \DHLdef{def:finite_score_exterior_charge} use $s'$ and $c_{ij0}:=1/b_{r,\eta}(z_{ij})$ to define $C'_{r,\eta}$ for $r=2,12,{\rm h}$.
\end{definition}

\begin{lemma}[Four charges]\label{lem:extended_exterior_charge_four_charges}
At the revised prices the harmonic and polynomial charges satisfy $C'_{\rm h,\eta}\le C'_{12,\eta}\le.00548822982082332$.
\end{lemma}
\begin{proof}
Substitution in the $778$ rows gives $400a_Js_{J1}\ge s_{J0}$, $2s_{J2}\ge s_{J1}$ and $100s_{J3}\ge s_{J2}$. Use $F'_J=1+(a_J/10)(F_J-1)$. From $K_j$ sum $c_{ijd}d_{ij}$ rounded up at $54$ places. For each interval of \DHLdef{def:finite_score_exterior_intervals} multiply the prefix difference by $q_JS'_J/s'_{Jd}$ and round up again at $54$ places. For $r=12$ the column ceilings at scale $10^{17}$ are
\[
 540693179903314,\qquad3134504374633,\qquad4636282977347,\qquad359014827040.
\]
Sum before taking these four ceilings to obtain the stated total. Lemma~\ref{lem:extended_shifts_exterior_denominator} gives the first inequality since the masses are nonnegative.
\end{proof}

\subsection{Projection with the extended bands}\label{subsec:extended_bands}

\begin{definition}[Extended masses]\label{def:extended_band_masses}
For $156\le n\le319$ define $\widetilde M_{n,d}$ by \DHLdef{def:cell_integration_product_masses} with the bands of \DHLdef{def:extended_factor_weight_bands}. For higher cells take the largest eligible $k:=\lfloor2000c_A\rfloor$. Group by $p$ and exact shift $n_k$ before rounding down at $27$ places. Keep $n_k\ge n$.
\end{definition}

\begin{lemma}[Assignment and separation]\label{lem:extended_bands_assignment_and_separation}
Each cell contributes at most its integral once. For $p\ge8$ all thirty listed multipliers vanish.
\end{lemma}
\begin{proof}
Both branches in \DHLdef{def:extended_factor_weight_bands} are nondecreasing in $k$. Thus the minimum for each eligible block in \DHLdef{def:disjoint_shifts_assignment} occurs at the left endpoint and the largest left endpoint attains the maximum. Ties give a single group. Apply \DLT{integrated_cell_bound} to each higher cell and \DLT{cell_integration_two_factors} to each two-factor band. For $p\ge8$ and $\alpha_1\ge b_n$ the first four coordinates and their complement both have sum at least $4b_n\ge u_n$ by Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. \DHLdef{def:factorization_weights_multiplier} gives zero in this case and also for $\alpha_1<b_n$.
\end{proof}

\begin{lemma}[Bounds for the denominators]\label{lem:extended_bands_bounds_for_denominators}
For $5646\le i\le7168$ and $n\ge156$ in the list, $z_i\widetilde M_{n,7}(z_i)<.201$ and $z_i\widetilde M_{n,9}(z_i)<.211$.
\end{lemma}
\begin{proof}
All bands have positive shift, so the cell counts in \DLT{nine_factor_comparison_numerical_product_masses} apply. Sum the endpoint triples there for each $p,n_k$, interpolate at $pNz_i-\lfloor pNz_i\rfloor$ and divide by $z_i^2$. Add the rounded sums by decreasing shift, including the separately rounded two-factor bands. At $i=7168$, $n=156$ the floors in units of $10^{-13}$ for $p=2,\ldots,9$ are
\[
\begin{array}{rrrr}
2310220192024&1314596204104&454296805298&1094287567329\\
396647780752&278610102173&198605817900&95037640319.
\end{array}
\]
The masses are nonincreasing in $n$. Taking the maximum over $i$ at $156$ and rounding up at eight places gives $.20084294$ and $.21092666$ for the two products with $z_i$.
\end{proof}

\begin{definition}[Extended recovery]\label{def:extended_band_recovery}
Use the prices of \DHLdef{def:extended_charge_prices} and the list of \DHLdef{def:extended_factor_weights_shift_list}. In \DHLdef{def:numerical_bounds_recovery} denote the results by $g^{(2)}_{i,d},E^{(2)}_{i,d}$, using $\widetilde M_{n,d}$ at appended shifts. The index $d=0$ denotes the original masses of Lemma~\ref{lem:extended_factor_weights_finite_loss_bound}.
\end{definition}

\begin{lemma}[Three recovery sums]\label{lem:extended_bands_three_recovery_sums}
For $d=0,7,9$ one can take $0\le g^{(2)}_{i,d}<.778305U_i$ with the recovery floors below.
\end{lemma}
\begin{proof}
Use the two lower differences and the rounding at $26,27,21$ places of \DLT{numerical_bounds_recovered_contributions} with $s'$ and all thirty listed coefficients unchanged. At appended shifts multiply by $M/(1-z_iM)$ for the indicated mass $M$. The $1523$ rows have $H_i>0$ and the largest quotient by $U_i$ is below $.778305$. From $5646$ the block floors at scale $10^{17}$ are
\[
\begin{array}{r|rrr}
\text{last degree}&d=0&d=7&d=9\\ \hline
6299&81189300436&81189300436&81189300436\\
6499&1540251269837&1540624542689&1542022675043\\
6699&8344681289029&8350066168578&8370670015076\\
6899&158163877040769&158195076680584&158332401389880\\
7099&302942768814233&303135897774426&304051097789095\\
7168&65792177584337&65831335328340&66024902531689
\end{array}
\]
Before rounding by blocks the three sums in units of $10^{-21}$ are
\[
5368649452986436312,\quad5371341897950567049,\quad5384022837012227735.
\]
\end{proof}

\begin{definition}[Revised scores in case $2$]\label{def:extended_band_scores}
For $d=0,7,9$ take the choices of Lemma~\ref{lem:extended_bands_three_recovery_sums}. Define $P^{(2)}_d:=m_*+R-C'_{12,\eta}+\sum_i E^{(2)}_{i,d}$ and $L^{(2)}_d:=G-P^{(2)}_d$ for $G\in[G_-,G_+]$.
\end{definition}

\begin{lemma}[Finite scores in case $2$]\label{lem:extended_band_finite_scores}
At order nine, $P^{(2)}_9\ge.99592656045300802$ and $L^{(2)}_9\le.03061457114852826$.
\end{lemma}
\begin{proof}
Neither the short cutoffs nor the lengths change. By Lemmas~\ref{lem:finite_score_contribution_before_projection}, \ref{lem:extended_factor_weights_finite_loss_bound} and~\ref{lem:extended_exterior_charge_four_charges} the common lower bound at scale $10^{17}$ is
\[
71944903690650309+27658173053031603-548822982082332=99054253761599580.
\]
Add just one of the three ungrouped sums of Lemma~\ref{lem:extended_bands_three_recovery_sums}, divided by $10^4$ and rounded down. Subtract the result from $102654113160153628$, the upper bound for $10^{17}G$ in \DLT{finite_score_mass_check}. The resulting bounds are
\[
\begin{array}{c|rr}
 d&10^{17}P^{(2)}_d\text{ lower}&10^{17}L^{(2)}_d\text{ upper}\\ \hline
0&99591118706898223&3062994453255405\\
7&99591387951394636&3062725208758992\\
9&99592656045300802&3061457114852826
\end{array}
\]
\end{proof}

\begin{lemma}[Revised finite ratios]\label{lem:extended_bands_finite_ratios}
For $d=0,7,9$ the finite ratios $L^{(2)}_d/B$ are respectively less than $1.15405571218302$, $1.15395426794151$ and $1.15347648352553$.
\end{lemma}
\begin{proof}
Let $l_d$ denote the last column of Lemma~\ref{lem:extended_band_finite_scores} and $r_d$ the corresponding endpoint in the statement. By \DLT{finite_score_mass_check}, $10^{17}B\ge b:=2654113160153627>0$. In order of increasing $d$, the integers $10^{14}(r_db-l_d)$ equal
\[
1482743874081354,\qquad1433359265035677,\qquad1150070937659731.
\]
All three are positive.
\end{proof}

\begin{definition}[Comparison for the extended masses]\label{def:extended_band_mass_comparison}
For $d=7,9$ use \DHLdef{def:prime_score_conditions_comparison_condition} with the list of \DHLdef{def:extended_factor_weights_shift_list}, prices $s'$ and charge $C'_{\rm h,\eta}$. In \DHLdef{def:prime_score_norm_conditions} require $\|\tau_{in}\|^2=m_{in}\ge\widetilde M_{n,d}(z_i)$ for appended shifts. Retain the mixed identities and row orthogonality.
\end{definition}

\begin{lemma}[Transfer for the thirty tests]\label{lem:extended_bands_transfer_for_thirty_tests}
For $G\in[G_-,G_+]$, \DHLdef{def:extended_band_mass_comparison} implies $P\ge P^{(2)}_d$ and $L\le L^{(2)}_d$.
\end{lemma}
\begin{proof}
Use the inner product with masses $q_JF'_J$. All projection sets are nested, so \DLT{numerical_bounds_nested_projections} applies. For the first thirty shifts use the listed vectors in \DLT{prime_score_conditions_projection_bound}. For each remaining shift use $M:=\widetilde M_{n,d}(z_i)$ in its second vector. Lemma~\ref{lem:extended_bands_bounds_for_denominators} gives $1-z_iM>0$. Centering removes the constant in \DHLdef{def:prime_score_mixed_conditions}. The coefficient of $r_i^2\Delta_{in}$ for the new vector is
\[
 \frac{m_{in}-z_iM^2}{(1-z_iM)^2}\ge\frac{M}{1-z_iM}.
\]
The vectors for distinct increments are orthogonal. Expanding the square as in \DLT{prime_score_conditions_projection_bound} gives at least $\sum_i g^{(2)}_{i,d}r_i^2$. Now apply \DLT{numerical_bounds_row_optimization} using Lemma~\ref{lem:extended_bands_three_recovery_sums} and bound $C'_{\rm h,\eta}$ by Lemma~\ref{lem:extended_exterior_charge_four_charges}. This proves the score bound. Subtracting from $G$ gives the loss bound. The diagonal of Lemma~\ref{lem:extended_charge_diagonal_at_cutoff} does not establish the mixed identities.
\end{proof}

\subsection{Projection in all eight short groups}\label{subsec:short_group_projection}

\begin{definition}[Active rows]\label{def:short_group_projection_active_rows}
Use the lengths, prices and charge of \DHLdef{def:extended_shift_finite_score}. Index the short rows with $H_{ir}>0$ by $a=(i,r)$. Write $H_a:=H_{ir}$, $z_a:=z_{ir}$, $d_a:=d_{ir}$, $U_a:=H_a/(1-z_a)$ and $A_a:=A_{ir}$.
\end{definition}

\begin{definition}[Two choices of shift]\label{def:short_group_projection_two_choices_of_shift}
Take the $36$ listed tests of \DHLdef{def:extended_shifts_longer_list}. For $\lambda=0$ use $N:=n$. For $\lambda=1$ use $N:=n_{2000u_n}$ from \DHLdef{def:extended_factor_weight_bands}, with $u_n$ from Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} or $u$ from \DHLdef{def:six_further_shifts}. At equal $N$ retain the first test and its $\nu_n$.
\end{definition}

\begin{lemma}[Range of a listed test]\label{lem:short_group_projection_range_of_listed_test}
In either list $n_k\ge N$ whenever $2000u_n\le k<1000$. The second list has $35$ entries.
\end{lemma}
\begin{proof}
By monotonicity it suffices to evaluate at $2000u_n$. Substitution in order of the original $n$ gives
\[
\begin{array}{rrrrrrrrrrrr}
5&9&12&19&26&36&47&54&61&64&71&78\\
81&85&88&92&99&102&102&105&112&116&123&126\\
130&137&140&147&150&157&175&192&209&227&244&260.
\end{array}
\]
Each entry is at least its original shift. At $102$ keep the test originally at $100$. The multipliers are unchanged, so the integral bounds in Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds} still apply. This band calculation alone gives no mixed identity at a larger shift.
\end{proof}

\begin{definition}[Permitted degrees]\label{def:short_group_projection_permitted_degrees}
For $\lambda=0$ define $f_{Jr}:=b_{Jr}$. For $\lambda=1$ let $f_{Jr}$ be the minimum of $8192$ and all $T_{rj0}-p_{Jj0}$ with $p_{Jj0}>K_j$. In group $0$ only, append $N=261,\ldots,319$ to either list.
\end{definition}

\begin{lemma}[Degree inequalities]\label{lem:short_group_projection_degree_inequalities}
We have $f_{Jr}\ge b_{Jr}$. If $i\le f_{Jr}+N$ and $K_j<l\le p_{Jj0}$, then $i+l\le T_{rj0}+N$.
\end{lemma}
\begin{proof}
When $p_{Jj0}>K_j$, \DHLdef{def:finite_score_exterior_intervals} gives $p_{Jj0}\le T_{rj0}-b_{Jr}$ for every $r$. Hence either choice lies between $b_{Jr}$ and $T_{rj0}-p_{Jj0}$. Add $N+l$ to the upper bound. If no such $j$ occurs, only the first claim remains and $b_{Jr}\le8192$.
\end{proof}

\begin{definition}[Two numerical restrictions]\label{def:short_group_projection_two_numerical_restrictions}
Define $\sigma_N:=.080336501-4Nh$ and $\omega(t):=(th-.4999999)/2$. For $j=7$ define $(a_j,b_j,c_j,10^6\delta_j):=(56,16,4,191)$. For $j=8$ use $(54,15,5,61)$.
\end{definition}

\begin{definition}[Restricted endpoints]\label{def:short_group_projection_restricted_endpoints}
Let $D_j(N)$ be the largest integer $t\le T_{0j0}+N$ satisfying $68\omega(t)+14\delta_j\le.99999$ and $a_j\omega(t)+b_j\delta_j+c_j\sigma_N\le.99999$.
\end{definition}

\begin{lemma}[Endpoint test]\label{lem:short_group_projection_endpoint_test}
Both endpoints are nondecreasing and $D_j(N)\ge T_{0j0}$. For $j=7$ the full endpoint fails the second inequality on $22$ of the first $30$ original shifts.
\end{lemma}
\begin{proof}
The restrictions weaken with $N$. For $w:=\min((.99999-14\delta_j)/68,(.99999-b_j\delta_j-c_j\sigma_N)/a_j)$ take the smaller of $T_{0j0}+N$ and $\lfloor(.4999999+2w)/h\rfloor$. At $N=1$ this gives $14482,14345$, one above $14481,14344$. For $j=7$ the second left side at $t=14481+N$ increases with slope $12h$. It passes at $54$ and fails at $60$, reaching $1.042311054$ at $155$. The original list has eight shifts through $54$ and the next is $60$.
\end{proof}

\begin{definition}[Projection sets]\label{def:short_group_projection_sets}
For $\rho=0$ let $S_{aN}$ consist of $J$ with $i\le f_{Jr}+N$. For $\rho=1$ impose in addition $i+p_{Jj0}\le D_j(N)$ for $j=7,8$ whenever $p_{Jj0}>K_j$. Write $X_{aN}:=\sum_{J\in S_{aN}}q_JF_J$ and $Y_a:=\sum_{J\in A_a}q_J/F_J$.
\end{definition}

\begin{lemma}[Support and nesting]\label{lem:short_group_projection_support_and_nesting}
The sets increase with $N$ and contain $A_a$. For $\rho=1$, the two restrictions hold at $i+l$ for $J\in S_{aN}$, $j=7,8$ and $K_j<l\le p_{Jj0}$.
\end{lemma}
\begin{proof}
The thresholds increase by \DLT{short_group_projection_endpoint_test}. For $J\in A_a$ we have $i\le b_{Jr}\le f_{Jr}$. If $p_{Jj0}>K_j$, \DHLdef{def:finite_score_exterior_intervals} gives $i+p_{Jj0}\le T_{rj0}$. In the two relevant columns of $T_{36}$ one has $T_{rj0}\le T_{0j0}\le D_j(N)$. This proves containment. For the last assertion both left sides increase with $t$, and $i+l\le D_j(N)$.
\end{proof}

\begin{definition}[Projection increments]\label{def:short_group_projection_increments}
Give $J$ mass $q_JF_J$. Define $t_a(J):=z_a{\bf1}_{A_a}(J)/((1-z_a)F_J)$ and $V_{aN}:=(z_a/(1-z_a))^2(Y_a-H_a^2/X_{aN})$. Write $\Delta_{aN}$ for the successive differences of $V_{aN}$ from zero along the chosen list.
\end{definition}

\begin{lemma}[Orthogonality within a row]\label{lem:short_group_projection_orthogonality_within_row}
For fixed $a$, the successive increments $v_{aN}$ of the mean-zero projections of $t_a$ on $S_{aN}$ are orthogonal and $\langle t_a,v_{aN}\rangle=\|v_{aN}\|^2=\Delta_{aN}$.
\end{lemma}
\begin{proof}
By \DLT{short_group_projection_support_and_nesting} the projection is $t_a-(z_a U_a/X_{aN}){\bf1}_{S_{aN}}$. Indeed its weighted sum vanishes and the subtracted term is constant there. Its squared norm is $V_{aN}$ by expansion. The spaces are nested, so subtracting consecutive projections gives the asserted identities by Pythagoras. This argument does not impose orthogonality between different rows.
\end{proof}

\begin{definition}[Row coefficients]\label{def:short_group_projection_row_coefficients}
For a listed test define $K_{aN}:=1/(\nu_n z_a^2)-1/z_a$. For an appended shift define $M:=\widetilde M_{N,9}(z_a)$ from \DHLdef{def:extended_band_masses} and $K_{aN}:=M/(1-z_aM)$.
\end{definition}

\begin{definition}[Rounded recovery]\label{def:short_group_projection_rounded_recovery}
Apply the two lower differences of \DLT{numerical_bounds_recovered_contributions} with $X_{aN},Y_a,H_a,z_a$ and $26$ places. Define $g_a$ as the sum of their positive parts times $K_{aN}$, rounded down at $27$ places per product. Define $E_a:=d_a U_ag_a/((1+U_a)(U_a(1+U_a)-g_a))$ when $g_a<U_a$.
\end{definition}

\begin{lemma}[Lower differences]\label{lem:short_group_projection_lower_differences}
For every active row, $0\le g_a\le\sum_N K_{aN}\Delta_{aN}$.
\end{lemma}
\begin{proof}
\DHLdef{def:finite_score_levels} gives $0<z_a\le.4149$ and $2.145786\cdot.4149<1$, so the listed coefficients are positive. For appended shifts use Lemma~\ref{lem:extended_bands_bounds_for_denominators}. Form $X^-_{aN},X^+_{aN}$ by rounding each $q_JF_J$ down and up, and $Y^-_a$ by rounding each $q_J/F_J$ down. Since $F_J\ge1$, the rounded lower mass of a nonempty set is positive by Lemma~\ref{lem:extended_shifts_short_and_exterior_sums}. For the first shift and for a shift with predecessor $N'$ the respective lower differences are
\[
 (z_a/(1-z_a))^2Y^-_a-(z_aU_a)^2/X^-_{aN},\qquad
 (z_aU_a)^2(1/X^+_{aN'}-1/X^-_{aN}).
\]
Each is at most $\Delta_{aN}$ by the signs of the reciprocal terms. Take positive parts by \DLT{short_group_projection_orthogonality_within_row}, multiply and round down.
\end{proof}

\subsection{The four finite comparisons}\label{subsec:finite_comparisons}

\begin{lemma}[Sums by group]\label{lem:finite_comparisons_sums_by_group}
On all $10976$ active rows we have $0\le g_a<.814U_a$.
\end{lemma}
\begin{proof}
For group $r$ enter $q_J$ and the rounded lower value of $q_J/F_J$ at $b_{Jr}$ and sum down to $5646$. The last degrees with $H_{ir}>0$ are $7168,7168,7168,6932,6932,6932,6918,6918$. Thus there are $3\cdot1523+3\cdot1287+2\cdot1273$ rows. For each shift enter the two rounded values of $q_JF_J$ at $\min(K_r,f_{Jr}+N)$, taking the further minimum with $D_j(N)-p_{Jj0}$ for each applicable restriction when $\rho=1$. Sum downwards to form $X_{aN}^-,X_{aN}^+$.

For group zero compute the appended masses as in Lemma~\ref{lem:extended_bands_bounds_for_denominators}, now starting the list at $261$. The maximum of $z_a\widetilde M_{261,9}(z_a)$ rounded up at eight places is $.03535288$. At $7168$ the floors of the eight contributions for $p=2,\ldots,9$ at scale $10^{13}$ are
\[
\begin{array}{rrrr}
340032730664&189239020401&66705739658&293114361503\\
59099035791&49721063972&31583418144&0.
\end{array}
\]
Use \DLT{short_group_projection_lower_differences} in list order. For each $\lambda$ the following are the ceilings of $10^8g_a/U_a$ maximized over the indicated groups and both choices of $\rho$.
\[
\begin{array}{c|rrr}
\lambda&r=0,1,2&r=3,4,5&r=6,7\\ \hline
0&77837864&80085052&80703355\\
1&78652773&80776618&81382351
\end{array}
\]
The bound on $g_a$ permits evaluation of $E_a$. The sums of $\lfloor10^{21}E_a\rfloor$ by group, with columns indexed by $(\lambda,\rho)$, are
\[
\begin{array}{r|rr}
 r&(0,0)&(0,1)\\ \hline
0&5674050012388475338&5506634332931969832\\
1&144997809034392786&143328659932445966\\
2&81821078752811842&80750257745374652\\
3&22402957533810123&22402957533810123\\
4&1004193884696466&1004193884696466\\
5&11004409684582&11004409684582\\
6&18843220934321915&18843220934321915\\
7&1706697592006994&1706697592006994\\ \hline
\text{sum}&5944836974530200046&5774681324964310530
\end{array}
\]
\[
\begin{array}{r|rr}
 r&(1,0)&(1,1)\\ \hline
0&5702603652072292041&5534151904800435492\\
1&145710560228983316&144034564342292176\\
2&82243479926745330&81167933139063360\\
3&23781185451769779&23781185451769779\\
4&1070006384979114&1070006384979114\\
5&11773801541752&11773801541752\\
6&19190181673306547&19190181673306547\\
7&1734051882346316&1734051882346316\\ \hline
\text{sum}&5976344891421964195&5805141601475734536
\end{array}
\]
\end{proof}

\begin{definition}[Eight-group scores]\label{def:finite_comparisons_eight_group_scores}
For $\lambda,\rho\in\{0,1\}$ define $P^{(8)}_{\lambda,\rho}:=m_*+R-C+\sum_a E_a$ with the choices of \DHLdef{def:short_group_projection_rounded_recovery}. Define $L^{(8)}_{\lambda,\rho}:=G-P^{(8)}_{\lambda,\rho}$ for $G\in[G_-,G_+]$.
\end{definition}

\begin{lemma}[Finite losses]\label{lem:finite_comparison_losses}
$P^{(8)}_{1,0}\ge.99649068085283207$ and $P^{(8)}_{1,1}\ge.99631947756288584$.
\end{lemma}
\begin{proof}
Take the sum $s$ in each column of \DLT{finite_comparisons_sums_by_group}. Lemma~\ref{lem:extended_shifts_short_and_exterior_sums} gives $10^{17}P^{(8)}_{\lambda,\rho}\ge p$ with $p:=99051433596141011+\lfloor s/10^4\rfloor$. By \DLT{numerical_bounds_row_optimization} each $E_a$ is an increment over the short contribution already in $R$. Thus the new sum replaces the entire earlier recovery. Subtract $p$ from $102654113160153628$ in \DLT{finite_score_mass_check} to bound $10^{17}L^{(8)}_{\lambda,\rho}$ above by $l$.
\[
\begin{array}{c|rr}
(\lambda,\rho)&p&l\\ \hline
(0,0)&99645917293594031&3008195866559597\\
(0,1)&99628901728637442&3025211431516186\\
(1,0)&99649068085283207&3005045074870421\\
(1,1)&99631947756288584&3022165403865044
\end{array}
\]
\end{proof}

\begin{lemma}[Eight-group ratios]\label{lem:finite_comparisons_eight_group_ratios}
For $\lambda=1$ the finite ratio is below $1.13222191125283$ with $\rho=0$ and below $1.13867240072391$ with $\rho=1$.
\end{lemma}
\begin{proof}
Let $b:=2654113160153627\le10^{17}B$ by \DLT{finite_score_mass_check}. With $l$ from \DLT{finite_comparison_losses}, the integer $D:=qb-10^{14}l$ for each numerator $q$ below is positive. Hence the corresponding ratio is strictly below $q/10^{14}$.
\[
\begin{array}{c|rr}
 (\lambda,\rho)&q&D\\ \hline
 (0,0)&113340904665327&2309564340191029\\
 (0,1)&113982006379151&732421169830677\\
 (1,0)&113222191125283&704580283851441\\
 (1,1)&113867240072391&988256161212157
\end{array}
\]
For group zero in the first column of \DLT{finite_comparisons_sums_by_group} we obtain $p=99618838597379858$, $l=3035274562773770$ and $D=213286764250205$ for $q=114361158685415$. This isolates the effect of the revised product masses at the original shifts.
\end{proof}

\begin{lemma}[Restriction to thirty tests]\label{lem:finite_comparisons_restriction_to_thirty_tests}
With group zero alone and the thirty tests of \DHLdef{def:extended_band_scores} at $d=9$, imposing $\rho=1$ gives a finite ratio below $1.15813758405803$.
\end{lemma}
\begin{proof}
Use $f_{J0}=b_{J0}$ with the thirty original shifts and append $156,\ldots,319$. Form the restricted sums as in \DLT{finite_comparisons_sums_by_group} with the prices of \DHLdef{def:extended_charge_prices}. The maximum of $g_a/U_a$ is below $.778305$. The six block floors at scale $10^{17}$ with endpoints of Lemma~\ref{lem:extended_bands_three_recovery_sums} are
\[
\begin{array}{rrr}
81189300436&1449017384678&7376219806145\\
151410023710673&300313143312854&65401601922333.
\end{array}
\]
At scale $10^{21}$ the ungrouped sum is $5260311954371212102$. Adding its floor at scale $10^{17}$ to the common bound of Lemma~\ref{lem:extended_band_finite_scores} gives $p=99580284957036701$. Hence $l=3073828203116927$. For $q=115813758405803$ the difference in \DLT{finite_comparisons_eight_group_ratios} is $1782930088297481$.
\end{proof}

\subsection{The signed terms between different rows}\label{subsec:signed_rows}

\begin{definition}[Quadratic expression]\label{def:signed_rows_quadratic_expression}
Define $\xi_a:=U_a\sqrt{d_a}/(U_a(1+U_a)-g_a)$. For vectors $W_J$ in a common real Hilbert space write $\langle W,Z\rangle:=\sum_J q_JF_J\langle W_J,Z_J\rangle$. Define $\mathcal Q(W):=m_*-C+\sum_a(d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2)+\|W\|^2$.
\end{definition}

\begin{definition}[Row vectors]\label{def:signed_rows_row_vectors}
For any vectors $w_{aN}$ in the same space define $Z_{aN}(J):=\xi_a v_{aN}(J)w_{aN}$, $Z_a:=\sum_N Z_{aN}$ and $Z:=\sum_a Z_a$. Order rows lexicographically.
\end{definition}

\begin{definition}[Signed sum]\label{def:signed_row_sum}
Define $D_{aN}:=2\langle W,Z_{aN}\rangle-\|Z_{aN}\|^2-\xi_a^2 K_{aN}\Delta_{aN}$ and $\mathcal E:=\sum_{a,N}D_{aN}-2\sum_{a<b}\langle Z_a,Z_b\rangle$.
\end{definition}

\begin{lemma}[Joint square]\label{lem:signed_rows_joint_square}
For arbitrary $W$ and $w_{aN}$ we have $\mathcal Q(W)\ge P^{(8)}_{\lambda,\rho}+\mathcal E+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The choice of $\xi_a$ maximizes the row quadratic by Lemmas~\ref{lem:numerical_bounds_row_optimization} and~\ref{lem:finite_comparisons_sums_by_group}. The rows with $H_{ir}=0$ contribute zero to $R$. Hence
\[
 \mathcal Q(W)-P^{(8)}_{\lambda,\rho}=\|W\|^2-\sum_a \xi_a^2g_a.
\]
For each fixed $a$ the vectors $Z_{aN}$ are mutually orthogonal by \DLT{short_group_projection_orthogonality_within_row}, since the inner product factors into the scalar inner product of the increments and that of the vectors $w_{aN}$. Thus
\[
 \|Z\|^2=\sum_{a,N}\|Z_{aN}\|^2+2\sum_{a<b}\langle Z_a,Z_b\rangle.
\]
Expand $\|W\|^2=\|W-Z\|^2+2\langle W,Z\rangle-\|Z\|^2$. Substitution gives the asserted right side plus $\sum_a\xi_a^2(\sum_N K_{aN}\Delta_{aN}-g_a)$, which is nonnegative by \DLT{short_group_projection_lower_differences}.
\end{proof}

\begin{definition}[Row identities]\label{def:signed_rows_row_identities}
Use Definitions~\ref{def:prime_score_conditions_test_vectors}--\ref{def:prime_score_mixed_conditions} separately on each row with $a,N,z_a,t_a,\xi_a,S_{aN}$ in place of $i,n,z_i,t_i,r_i,A_{l_{in},0}$. Use the retained $\nu_n$ and the appended mass of \DHLdef{def:short_group_projection_row_coefficients}. Omit orthogonality across rows.
\end{definition}

\begin{lemma}[Individual terms]\label{lem:signed_rows_individual_terms}
Under \DHLdef{def:signed_rows_row_identities}, the vectors below give $D_{aN}\ge0$ for every $a,N$.
\end{lemma}
\begin{proof}
Write $z:=z_a$ and $m:=\langle\sigma_a,\tau_{aN}\rangle$. Use $w_{aN}:=\tau_{aN}/(\nu_n z)-\sigma_a$ for listed tests and $w_{aN}:=(zM\sigma_a-\tau_{aN})/(1-zM)$ for appended shifts. Each increment has zero mean on its support and inner product $\Delta_{aN}$ with $t_a$. Hence the constant term in the mixed identity drops out. As in \DLT{prime_score_conditions_projection_bound}, the coefficient of $\xi_a^2\Delta_{aN}$ in $2\langle W,Z_{aN}\rangle-\|Z_{aN}\|^2$ is at least
\[
 2(1/z-m)/(\nu_n z)-1/(\nu_n z^2)+2m/(\nu_n z)-1/z=K_{aN}
\]
for listed tests. For appended shifts it is $(m-zM^2)/(1-zM)^2\ge M/(1-zM)$ since $m\ge M$. The cross terms between different rows remain in \DHLdef{def:signed_row_sum}.
\end{proof}

\begin{definition}[Two directions]\label{def:signed_rows_two_directions}
Define $Z_0^*:=\sum_{a=(i,0)}Z_a$ and $Z_+^*:=Z-Z_0^*$. Let $V$ be the component of $Z_+^*$ perpendicular to the span of $Z_0^*$. For a direction $Y$ define $J(Y):=\langle W,Y\rangle^2/\|Y\|^2$ if $Y\ne0$ and $J(0):=0$.
\end{definition}

\begin{lemma}[Choice of two coefficients]\label{lem:signed_rows_choice_of_two_coefficients}
For arbitrary row vectors, $\mathcal Q(W)\ge P^{(8)}_{\lambda,\rho}+J(Z_0^*)+J(V)-\sum_a\xi_a^2g_a$. This lower bound is at least $P^{(8)}_{\lambda,\rho}+\mathcal E$.
\end{lemma}
\begin{proof}
For $Y$ in the span of $Z_0^*,Z_+^*$ maximize $2\langle W,Y\rangle-\|Y\|^2$. The span is also generated by the orthogonal pair $Z_0^*,V$. On each nonzero direction $D$ the maximizing scalar is $\langle W,D\rangle/\|D\|^2$, giving $J(D)$. A zero direction contributes zero. Thus $\|W\|^2\ge J(Z_0^*)+J(V)$. Insert this in the first identity in the proof of Lemma~\ref{lem:signed_rows_joint_square}. Taking $Y=Z$ gives at least the second bound by \DLT{short_group_projection_lower_differences} and the expansion of $\|Z\|^2$ in Lemma~\ref{lem:signed_rows_joint_square}. In particular a direction parallel to $Z_0^*$ contributes no additional square.
\end{proof}

\begin{lemma}[A sufficient signed estimate]\label{lem:sufficient_signed_row_estimate}
For $G\in[G_-,G_+]$ and $P\ge\mathcal Q(W)$, either $\mathcal E$ or $J(Z_0^*)+J(V)-\sum_a\xi_a^2g_a$ is a lower bound on $P-P^{(8)}_{\lambda,\rho}$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:signed_rows_joint_square} and~\ref{lem:signed_rows_choice_of_two_coefficients}, using $\|W-Z\|^2\ge0$. The two estimates use the same square, so one can take their maximum.
\end{proof}

\begin{lemma}[Required signed contributions]\label{lem:required_signed_row_contributions}
Under the hypotheses of Lemma~\ref{lem:sufficient_signed_row_estimate}, write $e_*$ for the larger lower bound there. The thresholds below suffice for $L/B<r$.
\end{lemma}
\begin{proof}
For $r\ge1$ the required inequality is $P>1-(r-1)B$. Let $p$ be the score floor in \DLT{finite_comparison_losses}. By \DLT{finite_score_mass_check} it suffices that
\[
 10^{17}e_*>10^{17}-p-(r-1)2654113160153627.
\]
Dividing the right side by $10^{17}$ gives the following strict thresholds for $e_*$.
\[
\begin{array}{c|rr}
 r&(1,0)&(1,1)\\ \hline
1.14&-.0002064392770471478&-.0000352359871009178\\
1.13& .0000589720389682149& .0002301753289144449\\
1.10& .0008552059870143030& .0010264092769605330\\
1& .0035093191471679300& .0036805224371141600
\end{array}
\]
Thus the displayed test at $r=1$ still calls for a positive contribution even with exact mixed identities. For primes the geometric enclosure, the comparison $P\ge\mathcal Q(W)$ and a suitable signed bound still require arithmetic estimates.
\end{proof}

\subsection{Product integrals for all eight groups}\label{subsec:group_integrals}

\begin{definition}[Long product sums]\label{def:group_integrals_long_product_sums}
Use the bands of \DHLdef{def:extended_shifts_band_assignment}. For $d=7,9$, $228\le n\le552$ and $.281<z\le.4149$ define $M^*_{n,d}(z)$ by the sum and rounding of \DHLdef{def:cell_integration_product_masses}, with the same signed bounds at these $z$.
\end{definition}

\begin{lemma}[Disjoint lower sums]\label{lem:group_integrals_disjoint_lower_sums}
The integral of $L_z^2$ over the assigned cells through order $d$ at shifts at least $n$ is at least $M^*_{n,d}(z)$.
\end{lemma}
\begin{proof}
For two factors use \DLT{cell_integration_two_factors}, since $.4149<.42$. For each higher order use \DHLdef{def:cell_integration_product_cells}. The lower and upper lines in \DLT{cell_integration_rational_bounds} apply at every argument. In particular the empty block still contributes $z$ and the full block contributes zero since $0<z<1$. Thus the affine bounds and the Cauchy--Schwarz argument of \DLT{integrated_cell_bound} apply throughout the enlarged range.

For an eligible block $A$ use the shift at $k=\lfloor2000c_A\rfloor$. This is the minimum over its bands by Lemma~\ref{lem:extended_shifts_band_range}. Take the maximum of these shifts once per cell, even when several blocks attain it. Cells in each ordered simplex have disjoint interiors and the different orders lie in separate simplexes. Rounding down therefore gives the claim.
\end{proof}

\begin{definition}[Modified coefficients]\label{def:group_integrals_modified_coefficients}
For case $3$ replace $M_n^-$ by $M^*_{n,d}$ in \DHLdef{def:extended_shifts_two_coefficients}. Apply \DHLdef{def:extended_shifts_choice_on_each_increment}, writing $K^*_{an,d}$ for the result. Keep the sets and increments of Definitions~\ref{def:extended_shifts_row_sets} and~\ref{def:extended_shifts_increments}.
\end{definition}

\begin{definition}[Modified scores]\label{def:group_integrals_modified_scores}
Use \DHLdef{def:extended_shifts_eight_group_comparison} with $K^*_{an,d}$, writing $g^*_{a,d}$ and $E^*_{a,d}$ for the row terms. Define $P^*_{552,d}:=m_*+R-C+\sum_a E^*_{a,d}$ and $L^*_{552,d}:=G-P^*_{552,d}$.
\end{definition}

\begin{lemma}[Product bounds]\label{lem:group_integrals_product_bounds}
On active rows, $z_a M^*_{n,7}(z_a)<.183$ and $z_a M^*_{n,9}(z_a)<.193$.
\end{lemma}
\begin{proof}
The sums are nonnegative and nonincreasing in $n$, so use $n=228$. Enumerate positive bins in increasing order as in \DLT{nine_factor_comparison_numerical_product_masses}. Of those cells the numbers with shift at least $228$, for $p=3,\ldots,9$, are
\[
 42581,\quad 5258376,\quad 25693127,\quad 16622319,\quad 29268605,\quad 46291513,\quad 23735440.
\]
For each order and exact shift sum the endpoint triples of that lemma. For row $a$, take the grid interval starting at $\lfloor pNz_a\rfloor/(pN)$ and evaluate with $v=pNz_a-\lfloor pNz_a\rfloor$. For two factors sum $\lfloor 10^{27}\cdot8000/((2k+1)(3999-2k))\rfloor$ over $906\le k<1000$ and divide by $10^{27}$. Indeed $n_{905}=227$ and $n_{906}=230$.

At $a=(7168,0)$ the separate floors in units of $10^{-13}$ for $p=2,\ldots,9$ are
\[
\begin{array}{rrrr}
1885566609917&1093542893402&382412152853&1044973212193\\
389344381103&272650336377&195675389685&94315587950.
\end{array}
\]
Use the sums at $27$ places for all $10976$ rows in Lemma~\ref{lem:extended_shifts_finite_loss}. Taking the largest product with $z_a$ and rounding up to ten places gives $.1824686749$ and $.1929476612$ in order.
\end{proof}

\begin{lemma}[Eight row sums]\label{lem:group_integrals_eight_row_sums}
For $d=7,9$ one has $0\le g^*_{a,d}<.815 U_a$ and $g^*_{a,d}\le\sum_n K^*_{an,d}\Delta_{an}$ on every active row.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:group_integrals_product_bounds} and~\ref{lem:extended_shifts_finite_loss} all coefficients are nonnegative. Now apply the lower differences in Lemma~\ref{lem:extended_shifts_projection_bounds}.

For each group $r$ enter the two rounded values of $q_JF_J$ at $\min(K_r,f_{Jr})$. Their descending sums starting at $\max(5646,i-n)$ give $X^-_{an}$ and $X^+_{an}$ because $i\le K_r$. Compute $H_a,Y_a^-$ as in Lemma~\ref{lem:extended_shifts_finite_loss}. At each $n$ multiply the positive part of the lower difference by the chosen coefficient and round down at $27$ places. At $n=228,260$ in group zero the product coefficient is strictly larger in $1000,1145$ rows for $d=7$ and $1031,1177$ rows for $d=9$, respectively.

For each $d$ the columns below give $\lceil10^8\max_i(g^*_{a,d}/U_a)\rceil$ and $\sum_i\lfloor10^{21}E^*_{a,d}\rfloor$ on the active rows of $r$. Compute the first column before dividing for the second.
\[
\begin{array}{r|rr|rr}
 &\multicolumn{2}{c|}{d=7}&\multicolumn{2}{c}{d=9}\\
 r&\text{ceiling}&\text{sum}&\text{ceiling}&\text{sum}\\ \hline
0&78728769&5764438797714075242&78728769&5768100391599424669\\
1&78728769&147795865569766426&78728769&147927228357540278\\
2&78728769&83174948926784216&78728769&83240358647703741\\
3&79585159&24047509320159557&79589146&24065958962761596\\
4&79585159&1082439069156551&79589146&1083353142388513\\
5&79585159&11926459799643&79589146&11937865638041\\
6&81460984&19360122231317441&81460984&19371780089916674\\
7&81460984&1752804589886175&81460984&1753899352679301
\end{array}
\]
All ceilings are below $81500000$.
\end{proof}

\begin{lemma}[Two finite losses]\label{lem:group_integrals_two_finite_losses}
One has $10^{17}L^*_{552,7}\le3001283667934325$ and $10^{17}L^*_{552,9}\le3000894618520614$.
\end{lemma}
\begin{proof}
The sums of the two recovery columns in Lemma~\ref{lem:group_integrals_eight_row_sums} are $6041664413880945251$ and $6045554908018052813$. For either total $s$ use
\[
 10^{17}P^*_{552,d}\ge99048663050831209+\lfloor s/10^4\rfloor
\]
by Lemma~\ref{lem:extended_shifts_finite_loss}. The lower bounds are $99652829492219303$ and $99653218541633014$. For the loss bounds $l$ subtract these from $102654113160153628$ by \DLT{finite_score_mass_check}. The respective pairs $(q,2654113160153627q-10^{14}l)$ are
\[
 (113080471209472,465402017554944),\quad(113065812851285,1203041504360695).
\]
Both differences are positive, so each loss divided by $B$ is below $q/10^{14}$.
\end{proof}

\begin{definition}[Signed form for the product sums]\label{def:group_integrals_signed_form_for_product_sums}
Use \DHLdef{def:extended_shifts_signed_comparison} with $g^*_{a,d}$ in place of $g_a$. Write $\xi^*_{a,d}$ for the resulting maximizer and $\mathcal Q^*_{552,d}$ for the form.
\end{definition}

\begin{lemma}[Signed remainder]\label{lem:group_integrals_signed_remainder}
If $P\ge\mathcal Q^*_{552,d}(W)$, then $P-P^*_{552,d}\ge 2\langle W,Z\rangle-\|Z\|^2-\sum_a(\xi^*_{a,d})^2g^*_{a,d}$ for all $Z$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:group_integrals_eight_row_sums} gives $g^*_{a,d}<U_a$. As in Lemma~\ref{lem:extended_shifts_signed_bound}, the row identity of \DLT{numerical_bounds_row_optimization} gives
\[
 \mathcal Q^*_{552,d}(W)-P^*_{552,d}=\|W\|^2-\sum_a(\xi^*_{a,d})^2g^*_{a,d}.
\]
Use $\|W-Z\|^2\ge0$. The squared norm includes all terms between rows.
\end{proof}

\subsection{Product cells meeting the boundary}\label{subsec:boundary_cells}

\begin{definition}[Additional cells]\label{def:additional_boundary_cells}
Use the meshes of \DHLdef{def:cell_integration_product_cells} through order nine and meshes $88,72$ at orders ten and eleven, respectively. Allow $0\le a_1\le\cdots\le a_p$ and $1\le l:=N-\sum_j a_j<p$. Keep only positive coordinates $\alpha_j$.
\end{definition}

\begin{lemma}[Integrability at a face]\label{lem:boundary_cells_integrability_at_face}
For $2\le p\le11$ and $z>0$, the integral of $L_z^2$ against $\mu_p$ is finite.
\end{lemma}
\begin{proof}
In \DHLdef{def:disjoint_shifts_lift} pair each subset missing the first coordinate with its union with that coordinate. The two signs are opposite and the positive part is $1$-Lipschitz. Consequently
\[
 |L_z|\le 2^{p-1}\alpha_1/z,\qquad
 \alpha_1^2\le\prod_{j<p}\alpha_j^{2/(p-1)}.
\]
On the ordered simplex $1/\alpha_p\le p$. The integral is at most
\[
 \frac{p4^{p-1}}{z^2}\prod_{j<p}\int_0^1 t^{-1+2/(p-1)}\mathrm d t<\infty.
\]
In particular the part with $\alpha_1<\epsilon$ tends to zero as $\epsilon$ decreases to zero.
\end{proof}

\begin{definition}[Three extensions]\label{def:boundary_cells_three_extensions}
Start with $M^*_{n,9}(z)$ of Definition~\ref{def:group_integrals_long_product_sums}. For $j=1$ add order ten. For $j=2$ add orders ten and eleven. For $j=3$ include both orders and also the cells with $a_1=0$ at orders three through nine.
\end{definition}

\begin{definition}[Mass of an extension]\label{def:boundary_cells_mass_of_extension}
For $230\le n\le552$ denote the three sums by $M_{n}^{[j]}(z)$. For each added order use \DLT{integrated_cell_bound} and the assignment of Lemma~\ref{lem:group_integrals_disjoint_lower_sums}. Round down at $27$ places for each added order and exact shift separately.
\end{definition}

\begin{lemma}[Lower masses]\label{lem:boundary_cells_lower_masses}
The extended sums are lower bounds for the integrals of $L_z^2$ on the respective unions at shifts at least $n$.
\end{lemma}
\begin{proof}
For the initial mass apply Lemma~\ref{lem:group_integrals_disjoint_lower_sums}. On a new cell the product $D_a=\prod_i(a_i+\xi_i)$ is positive almost everywhere, even for several zero bins. By \DLT{boundary_cells_integrability_at_face}, $L_z/\sqrt{D_a}$ is square integrable for the uniform slice measure. Cauchy--Schwarz with $\sqrt{D_a}$ gives the same lower bound as in \DLT{integrated_cell_bound}. In that proof the expansion of $D_a$ requires only nonnegative bin indices, and each $a_i+l/p$ is positive. The slice density in \DLT{cell_integration_partial_sums_on_slice} follows by conditioning on the sum of $p$ uniform variables, also at orders ten and eleven. Thus the same interpolation and tie divisor apply. The added cells at the old orders have a zero bin, whereas the original cells there have none. The remaining additions have distinct orders.
\end{proof}

\begin{lemma}[Product denominators]\label{lem:boundary_cells_product_denominators}
For every active row, $0\le z_a M_n^{[j]}(z_a)<.199$.
\end{lemma}
\begin{proof}
Take $n=230$ by monotonicity. For each $l$ enumerate the bins in \DHLdef{def:additional_boundary_cells}, taking the next bin from its predecessor through the floor of the remaining average. At orders three through nine fix the first bin at zero. For each eligible block take the shift at its first band and retain the maximum once per cell. The added counts at orders three through eleven are
\[
\begin{array}{rrrrr}
95&40548&876468&2153405&7569733\\
19875984&17945115&15106839&5444065&
\end{array}
\]
Sum the triples and interpolate as in Lemma~\ref{lem:group_integrals_product_bounds}. At $z=1717/5000$ the separate floors of the added masses in units of $10^{-13}$ are
\[
\begin{array}{rrrrr}
8060903&19711778&424486667&2823181730&7361635759\\
12778665895&18930477373&66826449604&33538268804&
\end{array}
\]
Use the sums at $27$ places and the levels of \DHLdef{def:finite_score_levels}. Over the $10976$ rows the ceilings of $10^{10}\max_a z_aM_{230}^{[j]}(z_a)$ are $1953900860,1966104379,1982194655$, respectively.
\end{proof}

\begin{definition}[Tests on the enlarged union]\label{def:boundary_cells_tests_on_enlarged_union}
Write $R:={\bf1}_{\Omega}L_z$ for an assigned union in \DLT{boundary_cells_lower_masses}. Define $R_\epsilon:=R{\bf1}_{\alpha_1\ge\epsilon}$ and use \DHLdef{def:ordered_slices_one_variable_averages} for their values at integers, with $0<\epsilon<1/4$.
\end{definition}

\begin{lemma}[Smallest factor]\label{lem:boundary_cells_smallest_factor}
For each fixed $z$ one has $\mathcal A_x((R[m]-R_\epsilon[m])^2)\ll_z\epsilon^{1/5}$ uniformly for large $x$.
\end{lemma}
\begin{proof}
Fix the order $p$, write $u_q:=\log_x q$ for a prime $q$ and set $\beta:=2/(p-1)$. The proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} gives $\sum_{q\le Y}(\log q)/q=\log Y+O(1)$ for $Y\ge2$. Thus $\sum_{u_q\le v}u_q/q\ll v$ for all $v>0$, since the sum is empty for $x^v<2$. On $v/2<u_q\le v$ the sum of $u_q^\beta/q$ is $O_p(v^\beta)$. Summing the geometric series gives the same bound on $0<u_q\le v$.

Order the prime factors as $q_1<\cdots<q_p$. For fixed first $p-1$ factors, $u_{q_p}\ge1/p$ lies in an interval of length $h_x$ by \DHLdef{def:ordered_slices_one_variable_averages}. The same prime estimate bounds the reciprocal sum there by $O_p(h_x+1/\log x)=O_p(h_x)$. On the discarded part $u_{q_1}<2\epsilon$ and all $u_{q_i}\le2$. By the proof of \DLT{boundary_cells_integrability_at_face},
\[
 |R[m]|^2\le 4^{p-1}z^{-2}\prod_{i<p}u_{q_i}^{\beta}.
\]
After summing the last factor drop the ordering and coprimality restrictions on the others. The first contributes $O_p(\epsilon^\beta)$ and each remaining factor contributes $O_p(1)$. Divide by $h_x$ and use $\beta\ge1/5$ for $p\le11$.
\end{proof}

\begin{lemma}[One-variable limits]\label{lem:boundary_cells_one_variable_limits}
Lemma~\ref{lem:ordered_slices_local_mixed_averages} also holds when the pairs $(R[m],R)$ are adjoined. In particular $\langle L_z,R\rangle_1=\|R\|_{[1]}^2\ge M_n^{[j]}(z)$ on the corresponding union.
\end{lemma}
\begin{proof}
First use $R_\epsilon$. The proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} applies since the orders are bounded, every factor has size at least $\epsilon$ on this support, and the extra cut is a linear inequality after clearing the total. Thus the truncated discrete squared norms converge and are bounded in the limit by $\|R\|_{[1]}^2$, finite by \DLT{boundary_cells_integrability_at_face}. \DLT{boundary_cells_smallest_factor} and the triangle inequality bound the untruncated discrete norms as well. Cauchy--Schwarz now bounds the limiting upper error of truncating either entry by $O_z(\epsilon^{1/10})$ for a fixed other entry. The continuous error tends to zero by \DLT{boundary_cells_integrability_at_face}. Let $\epsilon$ decrease to zero. Finally square the indicator and apply \DLT{boundary_cells_lower_masses}.
\end{proof}

\begin{definition}[Two selections]\label{def:boundary_cells_two_selections}
For $v=0$ use \DHLdef{def:large_prime_cutoff_selections}. For $v=1$ apply its transformation once more to those data with the multipliers below. Use $t:=\min(11,\lfloor(7168-b_{J0})/50\rfloor)$, starting at zero in each line.
\end{definition}

\begin{definition}[Multipliers]\label{def:boundary_cells_multipliers}
Use the two sequences
\[
\begin{aligned}
 l_t&:=(1017,1003,1003,999,1001,982,983,982,973,996,962,983)_t,\\
 k_t&:=(999,998,1000,1003,1005,1007,1006,1012,1015,998,1061,1054)_t.
\end{aligned}
\]
\end{definition}

\begin{definition}[Exterior contribution]\label{def:boundary_cells_exterior_contribution}
For $\delta=0,1$ in \DHLdef{def:finite_score_exterior_charge} set $c_{ij0}:=1/(p(z_{ij})-\delta A(z_{ij}))$ from Definitions~\ref{def:series_exterior_price_comparison}, \ref{def:extended_shifts_first_exterior_price} and~\ref{def:cutoff_for_two_large_prime_factors}. Write $C_{v,\delta}$ for the sum and $R_v$ for \DHLdef{def:finite_score_short_contribution}.
\end{definition}

\begin{lemma}[Exterior bound]\label{lem:boundary_cells_exterior_bound}
At each exterior level $y$, $p(y)-\delta A(y)>0$ and $B_x^*Q(D^{(\delta)},D^{(\delta)})\le1/(p(y)-\delta A(y))+o(1)$.
\end{lemma}
\begin{proof}
For $y\le\eta$ the denominator equals $y$. Otherwise let $s:=y/\eta-1$ and $u:=(y-\eta)/(y+\eta)$. Bounding the truncated logarithm in \DHLdef{def:series_exterior_price_comparison} by $2u/(1-u^2)$ gives
\[
 p(y)\ge 2y-\eta-\frac{2yu}{1-u^2}=y-\eta s^2/2.
\]
The proof of Lemma~\ref{lem:large_prime_cutoff_exterior_diagonal} gives $A(y)\le\eta s^3/8$ and $s<1/2$. This proves positivity. The same proof bounds $H_{D^{(\delta)}(y)}/B_x^*$ below by $b_{*,\eta}(y)-\delta A(y)+o(1)$. Use Lemma~\ref{lem:extended_shifts_integral_bound} and invert by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}.
\end{proof}

\begin{lemma}[Two ordinary contributions]\label{lem:boundary_cells_two_ordinary_contributions}
We have $m_*+R_1-C_{1,0}\ge.99049403468351447$.
\end{lemma}
\begin{proof}
At scale $10^{17}$ the lower bounds for $R_v$ and upper bounds for $C_{v,\delta}$ are
\[
\begin{array}{c|rrr}
v&R_v&C_{v,0}&C_{v,1}\\ \hline
0&27646237232434742&541584010475111&541595485573351\\
1&27646912717524813&542412939823675&542424562758773
\end{array}
\]
For $v=0$ use the selections of Lemma~\ref{lem:large_prime_cutoff_cost_at_prices}. For $v=1$ multiply the integer lengths by $l_t$, divide by $1000$ and take floors. The sum and minimum are $371084216489342416741$ and $5133$. Replace $s_{J0}$ by $\min(k_t s_{J0},4000000s_{J1})$ and scale the other prices by $1000$. Thus the three successive ratios are still bounded by $4000,2,100$.

For both selections use the downward sums of the lengths at $b_{Jr}$ and round each short term down to $54$ places. For the exterior sums round $c_{ijd}d_{ij}$ up at $54$ places. For each $J,d$ sum these terms by prefix differences over the prescribed intervals, multiply by $q_JS_J/s_{Jd}$ and round up at $54$ places. For $\delta=0$ the ceilings by column at scale $10^{17}$ are
\[
\begin{array}{c|rrrr}
0&532294554413715&3599129193672&5281107859597&409219008129\\
1&533102742988302&3609771088703&5290590007671&409835739000.
\end{array}
\]
Only column zero changes for $\delta=1$. Sum before rounding outwards. For the claim use
\[
 71944903690650309+27646912717524813-542412939823675=99049403468351447.
\]
\end{proof}

\begin{definition}[Projection positions]\label{def:boundary_cells_projection_positions}
Take the listed positions in \DHLdef{def:large_prime_cutoff_listed_positions} through $227$, followed by all distinct $n_k\ge230$ in increasing order. Use \DHLdef{def:short_group_projection_sets} with $\lambda=1$, $\rho=0,1$ and \DHLdef{def:short_group_projection_increments} on this list.
\end{definition}

\begin{definition}[Coefficients]\label{def:boundary_cells_coefficients}
For $n\le260$ use the listed option $C_a^\circ(n)$ of \DHLdef{def:large_prime_cutoff_available_coefficients}. For $n\ge230$ allow $M/(1-z_a M)$ with $M:=M_n^{[j]}(z_a)$. Let $K_{an}$ be the largest available value, using the listed test at equality.
\end{definition}

\begin{definition}[Finite scores]\label{def:boundary_cells_finite_scores}
Use \DHLdef{def:short_group_projection_rounded_recovery} with these coefficients and the chosen prices. Write $P_{j,v,\delta,\rho}:=m_*+R_v-C_{v,\delta}+\sum_a E_a$ and $L_{j,v,\delta,\rho}:=G-P_{j,v,\delta,\rho}$.
\end{definition}

\begin{lemma}[One test per increment]\label{lem:boundary_cells_one_test_per_increment}
For either $\rho$, $0\le g_a\le\sum_n K_{an}\Delta_{an}$ on each active row.
\end{lemma}
\begin{proof}
There are $37$ listed positions through $227$. At $906\le k\le999$ the only repeated value is $260$, occurring for $915\le k\le933$ by \DHLdef{def:extended_shifts_band_assignment}. This gives $37+94-18=113$ positions. The list is a subsequence of \DHLdef{def:large_prime_cutoff_projection_positions}. Recompute each difference from its predecessor on this subsequence. The projection sets are nested by Lemma~\ref{lem:large_prime_cutoff_choice_at_each_position}, and a listed test at the least $m\ge n$ is used only on $S_{an}\subseteq S_{am}$. Hence \DLT{short_group_projection_orthogonality_within_row} gives orthogonal increments within the row. The listed coefficients are positive and \DLT{boundary_cells_product_denominators} bounds the product denominators away from zero. The lower differences of \DLT{short_group_projection_lower_differences} therefore apply with the chosen coefficient once per increment.
\end{proof}

\begin{lemma}[Recovery sums]\label{lem:boundary_cells_recovery_sums}
In the five cases below $g_a<.814 U_a$ throughout. For $(j,v,\rho)=(3,1,0)$ the recovery is at least $.006052625375685964621$.
\end{lemma}
\begin{proof}
For each $r$ accumulate downward the integer lengths and $\lfloor10^{26}q_J/F_J\rfloor$ at $b_{Jr}$. At each position accumulate $q_JF_J$ rounded both ways at $26$ places at the endpoints in Lemma~\ref{lem:large_prime_cutoff_joint_sums}. Use the positive parts of the lower differences and round each product down at $27$ places. For $j=3$, $\rho=0$ the product coefficient is larger on $991$ and $1194$ rows of group zero at $230$ and $260$, respectively.

Write $c:=\lceil10^8\max_a g_a/U_a\rceil$ and $s_r:=\sum_i\lfloor10^{21}E_{(i,r)}\rfloor$. Evaluate $c$ first, then divide for the recovery. With $s:=\sum_r s_r$ the sums are
\[
\begin{array}{c|rrr}
(j,v,\rho)&c&s_0&s\\ \hline
(1,0,0)&81382429&5772031022276860023&6049773338492899270\\
(2,0,0)&81382429&5772344742547840606&6050104813822806203\\
(3,0,0)&81382429&5772851776014975570&6050643125165064611\\
(3,1,0)&81382886&5774880803211743143&6052625375685964621\\
(3,1,1)&81382886&5558720506558967794&5831845733418265750
\end{array}
\]
The recovery is at least $s/10^{21}$ in each case.
\end{proof}

\begin{lemma}[Finite losses]\label{lem:boundary_cells_finite_losses}
We have $10^{17}L_{3,1,0,0}\le2999447154233585$.
\end{lemma}
\begin{proof}
Let $r_v,c_{v,\delta}$ be the integers in the proof of \DLT{boundary_cells_two_ordinary_contributions}. For each row in \DLT{boundary_cells_recovery_sums} define
\[
 p:=71944903690650309+r_v-c_{v,\delta}+\lfloor s/10^4\rfloor,
 \qquad l:=102654113160153628-p.
\]
By \DLT{finite_score_mass_check} these bound $10^{17}P_{j,v,\delta,\rho}$ below and $10^{17}L_{j,v,\delta,\rho}$ above. Addition gives
\[
\begin{array}{c|rr}
(j,v,\delta,\rho)&p&l\\ \hline
(1,0,0,0)&99654534246459229&2999578913694399\\
(2,0,0,0)&99654567393992220&2999545766161408\\
(3,0,0,0)&99654621225126446&2999491935027182\\
(3,1,0,0)&99654666005920043&2999447154233585\\
(3,1,1,0)&99654654382984945&2999458777168683\\
(3,1,0,1)&99632588041693273&3021525118460355\\
(3,1,1,1)&99632576418758175&3021536741395453
\end{array}
\]
With $b:=2654113160153627$ the following integer differences are positive.
\[
\begin{array}{c|rr}
(j,v,\delta,\rho)&q&bq-10^{14}l\\ \hline
(1,0,0,0)&113016240555500&706367819798500\\
(2,0,0,0)&113014991643680&2472950043627360\\
(3,0,0,0)&113012963428190&1436512982545130\\
(3,1,0,0)&113011276205721&2056718016300067\\
(3,1,1,0)&113011714127331&473382199479537\\
(3,1,0,1)&113843115803151&914918650678677\\
(3,1,1,1)&113843553724762&1985695994011774
\end{array}
\]
Since $10^{17}B\ge b$, the corresponding loss divided by $B$ is less than $q/10^{14}$ in each case.
\end{proof}

\begin{definition}[Quadratic form]\label{def:boundary_cells_quadratic_form}
For each comparison in \DLT{boundary_cells_finite_losses} use \DHLdef{def:extended_shifts_signed_comparison} with the corresponding $q_J,F_J,U_a,g_a$ and charge $C_{v,\delta}$. Denote the resulting form by $\mathcal Q_{j,v,\delta,\rho}$.
\end{definition}

\begin{lemma}[Signed difference]\label{lem:boundary_cells_signed_difference}
For $P\ge\mathcal Q_{j,v,\delta,\rho}(W)$ we have $P-P_{j,v,\delta,\rho}\ge2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for every $Z$.
\end{lemma}
\begin{proof}
The inequality $g_a<U_a$ from \DLT{boundary_cells_recovery_sums} makes the maximizing coefficient $\xi_a$ well defined. By \DLT{numerical_bounds_row_optimization}, each active row satisfies
\[
 \frac{d_a U_a}{1+U_a}+E_a
 =d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2+g_a\xi_a^2.
\]
Sum and subtract from the quadratic form. The difference is $\|W\|^2-\sum_a\xi_a^2g_a$. Apply $\|W-Z\|^2\ge0$. In particular, taking $Z=\sum_a Z_a$ retains all terms $-2\langle Z_a,Z_b\rangle$ for $a<b$ in the lower bound. \DLT{boundary_cells_one_variable_limits} controls one-variable averages and leaves the shifted products to be estimated.
\end{proof}

\subsection{Restricting the early factor tests}\label{subsec:early_factor_tests}

\begin{definition}[Two lists of thresholds]\label{def:early_factor_tests_two_lists_of_thresholds}
Use $H:=2000$ and the bands of \DHLdef{def:extended_shifts_band_assignment}. In list I take $(n,a)=(n_k,k)$ for $840\le k\le885$. In list II use every $2\le n\le157$ with $a:=H\max(.42,.41968+4hn)$.
\end{definition}

\begin{definition}[Parent test]\label{def:early_factor_tests_parent_test}
Take the first row $m$ in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} with $n_{H u_m}\ge n$. Use its parameters $b_m,c_m,l_m,t_m$, its ceiling $\nu_m$ and its multiplier $\chi_m$ from \DHLdef{def:factorization_weights_multiplier} with $A_{36\mathrm b}$ of Definition~\ref{def:quadratic_exterior_price_comparison}.
\end{definition}

\begin{definition}[Restricted test]\label{def:early_factor_tests_restricted_test}
Keep the prime value one. On composites let $\chi_{m,a}$ equal $\chi_m$ unless a proper nonempty block has sum in $[a/H,1-a/H]$, in which case set it to zero. Write $U:=H u_m$ and $w_j:=\min(1,j+1-a)$ for $\lfloor a\rfloor\le j<U$.
\end{definition}

\begin{lemma}[Range of each restriction]\label{lem:early_factor_tests_range_of_each_restriction}
For both lists, $840\le a\le U$ and $n=\lfloor(a/H-.41968)/(4h)\rfloor$.
\end{lemma}
\begin{proof}
Through $k=885$ the first argument of the minimum in \DHLdef{def:extended_shifts_band_assignment} is at most $157$, so it determines $n_k$. These integers increase strictly and end at $157$. This gives the assertion for list I. For list II the choice of $m$ gives $U/H\ge.41968+4hn$, and $U\ge841$. At the lower endpoint $.42$ the floor is $2$, which covers the only application of the maximum with a strict increase. In particular, for every smaller block size $s\in[a/H,1/2]$, the same floor at $s$ is at least $n$. This uses the actual endpoint in list II, without rounding it down to a band edge.
\end{proof}

\begin{definition}[Integer bins]\label{def:early_factor_tests_integer_bins}
Write $F(r):=f_m(\lfloor r/20\rfloor)$ and $G(i,l):=g_m(\lfloor i/20\rfloor,\lfloor l/20\rfloor)$ in the notation of \DHLdef{def:factorization_weights}. Define $B_j:=H(1-F(j))^2/((j+1)(H-j-1))$.
\end{definition}

\begin{lemma}[Two factors]\label{lem:early_factor_tests_two_factors}
The removed squared mass at order two is at least $\sum_{j=\lfloor a\rfloor}^{U-1} w_j B_j$.
\end{lemma}
\begin{proof}
For $\max(a,j)<H\alpha_1<j+1$ the smaller factor is at least $.42>b_m$ and below $u_m$. The unique bipartition gives value $1-F(j)$ in the parent test. The new test vanishes there. The interval has length $w_j/H$ and $1/(t(1-t))$ decreases up to $1/2$. Its value at $(j+1)/H$ gives the bound.
\end{proof}

\begin{definition}[Rectangles for three factors]\label{def:early_factor_tests_rectangles_for_three_factors}
Use the coordinates $x:=H\alpha_1$, $s:=H\min(\alpha_3,1-\alpha_3)$ with $i<x<i+1$, $\max(j,a)<s<j+1$ for integers $i\ge Hb_m$. Use $q=j$ for $H\alpha_3=s$ and $q=H-j-1$ for $H\alpha_3=H-s$.
\end{definition}

\begin{definition}[Retained rectangles]\label{def:early_factor_tests_retained_rectangles}
Let $l:=H-q-i-2$ and $r:=l+2$. Require $i+1\le l$, $r\le q$ and $\lfloor l/20\rfloor=\lfloor(r-1)/20\rfloor$. For $q=H-j-1$ omit rectangles with $i<Ht_m$ and $l<2Hb_m<r$.
\end{definition}

\begin{definition}[Three-factor values]\label{def:early_three_factor_values}
Use $e=1$ if $q=j$, $i<Hl_m$ and $q<Hc_m$, or if $q=H-j-1$, $i<Ht_m$ and $r\le2Hb_m$. Otherwise use $e=0$. Define $V:=1-F(i)-F(l)-F(j)-eG(i,l)$.
\end{definition}

\begin{definition}[Mass for a unit interval]\label{def:early_factor_tests_mass_for_unit_interval}
For both choices of $q$ and the retained $i$ of \DHLdef{def:early_factor_tests_retained_rectangles} let $T_j$ be the sum of $10^{-18}\lfloor10^{18}HV^2/((i+1)r(q+1))\rfloor$.
\end{definition}

\begin{lemma}[Three factors]\label{lem:early_factor_tests_three_factors}
The removed squared mass at order three is at least $\sum_{j=\lfloor a\rfloor}^{U-1}w_j T_j$.
\end{lemma}
\begin{proof}
On each rectangle $l<H\alpha_2<r$ and $q<H\alpha_3<q+1$. Thus the coordinates are ordered, and the first exceeds $b_m$. For $q=j$ all three coordinates are below $u_m$. For $q=H-j-1$ the first two sum to $s/H<u_m$ and the last exceeds $1-u_m$. Hence the parent retains the rectangle, whereas the new test discards it by the partition separating the last factor.

The three bipartitions have smaller sides $\alpha_1,\alpha_2,s/H$. Their bins are fixed by \DHLdef{def:early_factor_tests_retained_rectangles}. The only three-block partition has the two smallest sizes $\alpha_1,\alpha_2$. All parameter boundaries are integral in the scaled variables. For $q=j$ only the first alternative in \DHLdef{def:factorization_weights_two_and_three_blocks} is possible, since $\alpha_3<u_m$. Otherwise only the second is possible since $c_m<1-u_m$. The omitted crossing intervals ensure that its truth value is constant. Thus the parent value is exactly $V$.

The absolute Jacobian from $(x,s)$ to $(\alpha_1,\alpha_2)$ is $H^{-2}$. The density is at least $H^3/((i+1)r(q+1))$. Multiply by the area $w_j$, the Jacobian and $V^2$. Rounding the coefficient down and summing over disjoint rectangles proves the result.
\end{proof}

\begin{definition}[Reduced ceilings]\label{def:early_factor_tests_reduced_ceilings}
For $d=2,3$ set $S_d:=\sum_{j=\lfloor a\rfloor}^{U-1}w_j(B_j+{\bf1}_{d=3}T_j)$ and $v_n:=10^9\nu_m-\lfloor10^9 S_d\rfloor$. Use the chosen list and $d$ throughout each comparison.
\end{definition}

\begin{lemma}[Norm and local products]\label{lem:early_factor_tests_norm_and_local_products}
The squared norm of $\chi_{m,a}$ is at most $10^{-9}v_n$. The test also satisfies the local limit of Lemma~\ref{lem:ordered_slices_local_mixed_averages}.
\end{lemma}
\begin{proof}
Start with Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Subtract the mass in Lemma~\ref{lem:early_factor_tests_two_factors} and, for $d=3$, that in Lemma~\ref{lem:early_factor_tests_three_factors}. The two orders are disjoint. All coordinates on the support remain bounded away from zero. The proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} applies since the extra cuts use finitely many linear inequalities on each simplex.
\end{proof}

\begin{definition}[First separating partition]\label{def:early_factor_tests_first_separating_partition}
On each composite simplex order the bipartitions by the binary mask of the side omitting the last index. Let $R_\pi$ equal $\chi_m$ where $\pi$ is the first partition whose smaller side has size at least $a/H$, and zero elsewhere. All $R_\pi$ vanish at the prime atom.
\end{definition}

\begin{lemma}[Removed part]\label{lem:early_factor_tests_removed_part}
One has $\chi_m-\chi_{m,a}=\sum_\pi R_\pi$. On the support of each summand the smaller side has size in $[a/H,u_m)$ up to null boundaries.
\end{lemma}
\begin{proof}
If $\chi_m$ is nonzero, each smaller side has size below $u_m$. On a composite point with at least one side meeting the new lower threshold, exactly one summand takes that value. All other points contribute zero to the difference. In particular the summands have disjoint supports. Only finitely many orders occur by Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}.
\end{proof}

\begin{lemma}[Numerical ceilings]\label{lem:early_factor_tests_numerical_ceilings}
All the $v_n$ are positive and at most $1538126000$.
\end{lemma}
\begin{proof}
For each $n$ use the first available row by \DLT{short_group_projection_range_of_listed_test}, in particular row $100$ at the tie at $102$. List the integers $j$ from $\lfloor a\rfloor$ through $U-1$. For each $q$ enumerate $i$ from $Hb_m$ through $\lfloor(H-q-3)/2\rfloor$ by $i+1\le l$, applying the remaining restrictions in \DHLdef{def:early_factor_tests_retained_rectangles}. For example at $n=2$ one has $m=1$, $a=840$ and $U=841$. The two choices of $q$ give $247$ and $95$ rectangles. The floors at scale $10^{18}$ for $B_{840}$ and the two parts of $T_{840}$ are
\[
 233458127111505,\qquad684340731851985,\qquad66248288697072.
\]
Keep $B_j$ exact, multiply by the indicated widths before the final floor in \DHLdef{def:early_factor_tests_reduced_ceilings}, and sum the resulting integers. In the table $v_2$ denotes the value at position two.
\[
\begin{array}{cc|rrr}
\text{list}&d&v_2&\sum_n v_n&\sum_n n v_n\\ \hline
\mathrm I&2&1132428542&59895866518&5017745389649\\
\mathrm I&3&1131677953&59876871939&5016722204056\\
\mathrm{II}&2&1132428542&203390773798&17001021815502\\
\mathrm{II}&3&1131677953&203262549637&16993216475891
\end{array}
\]
The smallest entry over all positions and choices is $1131677953$. The upper bound follows already from $S_d\ge0$ and Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}.
\end{proof}

\begin{definition}[New increments]\label{def:early_factor_tests_increments}
In \DHLdef{def:boundary_cells_projection_positions} replace the positions through $157$ by list $b\in\{\mathrm I,\mathrm{II}\}$. At each replacement use $K_{an}:=10^9/(v_n z_a^2)-1/z_a$. Keep all later coefficients of \DHLdef{def:boundary_cells_coefficients} with $j=3$.
\end{definition}

\begin{definition}[Scores for restricted tests]\label{def:restricted_early_factor_scores}
Use selection $v=1$ of \DHLdef{def:boundary_cells_two_selections} and recompute $g_a,E_a$ by \DHLdef{def:short_group_projection_rounded_recovery}. Define $P'_{b,d,\delta,\rho}:=m_*+R_1-C_{1,\delta}+\sum_a E_a$ and $L'_{b,d,\delta,\rho}:=G-P'_{b,d,\delta,\rho}$.
\end{definition}

\begin{lemma}[Disjoint projection increments]\label{lem:early_factor_tests_disjoint_projection_increments}
For both lists and either $\rho$ one has $0\le g_a\le\sum_n K_{an}\Delta_{an}$.
\end{lemma}
\begin{proof}
The sets for consecutive integer shifts are nested by Lemmas~\ref{lem:short_group_projection_endpoint_test} and~\ref{lem:short_group_projection_support_and_nesting}. Take successive differences from zero on the new list. \DLT{short_group_projection_orthogonality_within_row} gives squared norms of orthogonal increments. Inserting a position splits an increment into two perpendicular components, and the old increment is omitted. The early coefficients are positive since $1.538126\cdot.4149<1$ by Lemma~\ref{lem:early_factor_tests_numerical_ceilings}. The remaining coefficients satisfy \DLT{boundary_cells_one_test_per_increment}. Apply the rounded lower differences of \DLT{short_group_projection_lower_differences} once per component. This uses orthogonality in the selection variable even when two tests have overlapping support on factorizations.
\end{proof}

\begin{definition}[Mixed residual]\label{def:early_factor_tests_mixed_residual}
Fix a row $A=(i,r)$, its $\sigma_A$, and a real $\xi$. For any test $T$ in the common inner product space with prime value $T_*$ define
\[
 D_J(T):=\langle W_J,T\rangle-\xi t_A(J)(T_*/z_A-\langle\sigma_A,T\rangle).
\]
\end{definition}

\begin{lemma}[Reduction to the removed terms]\label{lem:early_factor_tests_reduction_to_removed_terms}
Whenever $D_J(\chi_m)$ is constant on $S_{A,n_{H u_m}}$, $D_J(\chi_{m,a})+\sum_\pi D_J(R_\pi)$ is constant on $S_{An}$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:early_factor_tests_range_of_each_restriction}, $n\le n_{H u_m}$. The sets in \DHLdef{def:short_group_projection_sets} are nested for either choice of $\rho$. Restrict the given equality to the smaller set and use the linearity of $D_J$ in Lemma~\ref{lem:early_factor_tests_removed_part}. Each removed term has prime value zero, so its residual is $\langle W_J,R_\pi\rangle+\xi t_A(J)\langle\sigma_A,R_\pi\rangle$. Thus once the parent identity holds, constancy for the restricted test is equivalent to constancy for the sum of these residuals.
\end{proof}

\begin{lemma}[Recovered masses]\label{lem:early_factor_tests_recovered_masses}
For the five choices below $g_a<.815U_a$ on every active row.
\end{lemma}
\begin{proof}
List I contributes $46$ early positions and list II contributes $156$. There are $84$ further positions in each case by \DLT{boundary_cells_one_test_per_increment}. The lengths and cutoffs have not changed, so retain the downward sums for $H_a$ and $Y_a^-$ of \DLT{boundary_cells_recovery_sums}. For each new $n$ accumulate $q_JF_J$ rounded both ways to $26$ places at the smaller of $K_r$ and $f_{Jr}+n$. For $\rho=1$ take also the minimum with the applicable endpoints from \DHLdef{def:short_group_projection_sets}. Use the resulting downward sums for $X^-_{an},X^+_{an}$.

Multiply the positive part of each lower difference in \DLT{short_group_projection_lower_differences} by its coefficient and round down at $27$ places before adding. Compute $c:=\lceil10^8\max_a(g_a/U_a)\rceil$ first. For $s_r:=\sum_i\lfloor10^{21}E_{(i,r)}\rfloor$ the resulting integers are
\[
\begin{array}{c|rrr}
 (b,d,\rho)&c&s_0&\sum_r s_r\\ \hline
 (\mathrm I,2,0)&81390223&5778534184462301047&6056453410677562885\\
 (\mathrm I,3,0)&81413834&5784529888781599928&6062738484717020807\\
 (\mathrm{II},2,0)&81397125&5783388524683265113&6061536956640860763\\
 (\mathrm{II},3,0)&81442938&5794801219569390398&6073494164340496636\\
 (\mathrm{II},3,1)&81442938&5578011027106950008&5852070911577362255
\end{array}
\]
All five ceilings are below $81500000$.
\end{proof}

\begin{lemma}[Finite loss]\label{lem:early_factor_tests_finite_loss}
For list II, $10^{17}L'_{\mathrm{II},3,0,0}\le2997360275368132$.
\end{lemma}
\begin{proof}
Define $p_0:=99049403468351447$ and $p_1:=99049391845416349$ using \DLT{boundary_cells_two_ordinary_contributions}. With $s$ the last column in Lemma~\ref{lem:early_factor_tests_recovered_masses}, define $p:=p_\delta+\lfloor s/10^4\rfloor$ and $l:=102654113160153628-p$. These bound the score below and loss above at scale $10^{17}$ by \DLT{finite_score_mass_check}. In particular
\[
 99049403468351447+\lfloor6073494164340496636/10^4\rfloor=99656752884785496.
\]
For $D:=2654113160153627q-10^{14}l$ the integer comparisons give
\[
\begin{array}{c|rrr}
 (b,d,\delta,\rho)&l&q&D\\ \hline
(\mathrm I,2,0,0)&2999064350734425&112996853177159&2380875487405693\\
(\mathrm I,3,0,0)&2998435843330479&112973172671995&2122552280575865\\
(\mathrm{II},2,0,0)&2998555996138095&112977699713623&1960652584760621\\
(\mathrm{II},3,0,0)&2997360275368132&112932648101359&2239714307479093\\
(\mathrm{II},3,1,0)&2997371898303230&112933086022969&656378490658563\\
(\mathrm{II},3,0,1)&3019502600644445&113766912653780&1191235062260060\\
(\mathrm{II},3,1,1)&3019514223579543&113767350575391&2262012405593157
\end{array}
\]
Each difference is positive, so $L'_{b,d,\delta,\rho}/B<q/10^{14}$ in every row.
\end{proof}

\begin{definition}[Signed form]\label{def:early_factor_tests_signed_form}
For each row of Lemma~\ref{lem:early_factor_tests_finite_loss} let $\mathcal Q'$ and $\xi_a$ be given by \DHLdef{def:extended_shifts_signed_comparison} with the data of \DHLdef{def:restricted_early_factor_scores} and charge $C_{1,\delta}$.
\end{definition}

\begin{lemma}[Signed comparison]\label{lem:early_factor_tests_signed_comparison}
If $P\ge\mathcal Q'(W)$, then $P-P'_{b,d,\delta,\rho}\ge2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for all $Z$.
\end{lemma}
\begin{proof}
Use $g_a<U_a$ by Lemma~\ref{lem:early_factor_tests_recovered_masses} in the row identity of \DLT{boundary_cells_signed_difference}. Summing gives $\mathcal Q'(W)-P'_{b,d,\delta,\rho}=\|W\|^2-\sum_a\xi_a^2g_a$. Apply $\|W-Z\|^2\ge0$, retaining the terms between rows. The threshold calculation in Lemma~\ref{lem:early_factor_tests_range_of_each_restriction} alone gives no shifted mixed identity.
\end{proof}

\subsection{Restricted tests with the second mass table}\label{subsec:mass_table_tests}

\begin{definition}[Two choices of lengths and prices]\label{def:masses_two_choices_of_lengths_and_prices}
Use the masses $D_{36\mathrm d}$, budget $B'$ and cutoffs of \DHLdef{def:radial_masses_and_selections}. For $v=0$ take $Q_{36\mathrm d}$ unchanged. For $v=1$ let $t:=\min(5,\lfloor(7168-b_{J0})/150\rfloor)$ and use the multipliers below.
\end{definition}

\begin{definition}[Length multipliers]\label{def:masses_length_multipliers}
For $v=1$ replace $q_J$ by $10^{-14}\lfloor10^{14}q_J l_t/1000\rfloor$, where $(l_0,\ldots,l_5):=(1002,996,996,997,996,999)$.
\end{definition}

\begin{definition}[Price multipliers]\label{def:masses_price_multipliers}
Starting at $t=0$ define the rows $(u_{dt})_t$ for $d=1,2,3$ by $(930,914,938,1024,997,1000)$, $(1196,1139,1087,1053,837,956)$ and $(916,873,878,970,999,1025)$, respectively.
\end{definition}

\begin{definition}[Ordered prices]\label{def:masses_ordered_prices}
For $v=1$ let $(c_1,c_2,c_3):=(4000,2,100)$ and $s^*_{J0}:=1000s_{J0}$. For $d=1,2,3$ in turn define $s^*_{Jd}:=\max(u_{dt}s_{Jd},\lceil s^*_{J,d-1}/c_d\rceil)$. Replace $s$ by $s^*$ and recompute $S_J,F_J$.
\end{definition}

\begin{lemma}[Selection bounds]\label{lem:masses_selection_bounds}
Both choices have positive lengths, $s_{J,d-1}\le c_ds_{Jd}$ and $q_JS_J<10^{13}\min_d s_{Jd}$.
\end{lemma}
\begin{proof}
For $v=0$ compare adjacent entries in each of the $778$ rows and apply Lemma~\ref{lem:radial_masses_short_and_exterior_terms}. For $v=1$ the order follows from the ceiling. Applying Definitions~\ref{def:masses_length_multipliers} and~\ref{def:masses_ordered_prices} to those rows gives
\[
10^{14}\min_J q_J=5345,\qquad 10^{14}\sum_J q_J=295691076818073225900.
\]
The largest ratio $q_JS_J/\min_d s_{Jd}$ is
\[
 \frac{9157276784339611099743267501}{4100000000000000}<10^{13}.
\]
\end{proof}

\begin{definition}[Ordinary contribution]\label{def:masses_ordinary_contribution}
Use $R_v,C_{v,\delta}$ of \DHLdef{def:boundary_cells_exterior_contribution} at these masses and selections. Define $A_{v,\delta}:=m'_*+R_v-C_{v,\delta}$ for $\delta\in\{0,1\}$.
\end{definition}

\begin{lemma}[Bounds before projection]\label{lem:masses_bounds_before_projection}
For the integers $a_{v,\delta}$ below we have $a_{v,\delta}-1<10^{24}A_{v,\delta}<a_{v,\delta}+4$.
\end{lemma}
\begin{proof}
Accumulate $H_{ir}$ downwards as in \DLT{finite_score_contribution_before_projection}. Round each short term down at $54$ places. For each $J,d$ sum the upward rounded interval entries over $j$ before multiplying by $q_JS_J/s_{Jd}$ and rounding up again at $54$ places. Use $1/(p-\delta A)$ for $d=0$ by \DLT{boundary_cells_exterior_bound}. The floors at scale $10^{24}$ give
\[
\begin{array}{c|rrr}
 v & \widehat R_v & \widehat C_{v,0} & \widehat C_{v,1}\\ \hline
 0&272597981501531932237163&5445184326179892865785&5445292109173612181801\\
 1&272591910321903229135973&5438139284125231912881&5438247279793094953748
\end{array}
\]
Define $a_{v,\delta}:=723685744390118596671616+\widehat R_v-\widehat C_{v,\delta}$. By \DLT{masses_selection_bounds} the error bounds in Lemma~\ref{lem:radial_masses_short_and_exterior_terms} still apply, since the same intervals occur and there are fewer final roundings. The charge floor costs less than one unit on the lower side. The positive floors and both rounding errors cost less than four on the upper side.
\end{proof}

\begin{definition}[Projection at each degree]\label{def:masses_projection_at_each_degree}
Use list II with $d=3$ in \DHLdef{def:early_factor_tests_increments}. For $\rho=0,1$ use the sets of \DHLdef{def:short_group_projection_sets} and form $U_a,g_a,E_a$ as in \DHLdef{def:short_group_projection_rounded_recovery} for the choice $v$. Write $a=(i,r)$.
\end{definition}

\begin{definition}[Group totals]\label{def:masses_group_totals}
Over the active rows let $s_{v,\rho,r}:=\sum_i\lfloor10^{28}E_{(i,r)}\rfloor$, $s_{v,\rho}:=\sum_r s_{v,\rho,r}$ and $c_{v,\rho}:=\lceil10^8\max_a g_a/U_a\rceil$.
\end{definition}

\begin{lemma}[Projection bound]\label{lem:masses_projection_bound}
For each of the four lists of increments, $0\le g_a<.816U_a$ and $g_a\le\sum_n K_{an}\Delta_{an}$ on every active row.
\end{lemma}
\begin{proof}
By \DLT{masses_selection_bounds} the active rows are the same $10976$ as in Lemma~\ref{lem:radial_masses_finite_score}. With masses $q_JF_J$, the projection onto constants on a set is its weighted mean. Its support is unchanged, so Lemma~\ref{lem:early_factor_tests_disjoint_projection_increments} applies to all $240$ differences.

For $X^\pm_{an}$ sum $q_JF_J$ rounded both ways at $26$ places over the sets in \DHLdef{def:short_group_projection_sets}. Round $q_J/F_J$ down at the same precision to form $Y_a^-$ on $A_a$, keeping $H_a$ exact. Starting from $w:=Y_a^-/(1-z_a)^2$ and $g_a:=0$, add $10^{-27}\lfloor10^{27}z_a^2 K_{an}(w-U_a^2/X_{an}^-)_+\rfloor$ to $g_a$ and replace $w$ by $U_a^2/X_{an}^+$ at each successive $n$. These are the differences of \DLT{short_group_projection_lower_differences}. Thus
\[
 (c_{0,0},c_{0,1},c_{1,0},c_{1,1})=(81502549,81502549,81504637,81504637).
\]
Each is less than $81600000$.
\end{proof}

\begin{lemma}[Recovered mass]\label{lem:masses_recovered_mass}
The four integers $s_{v,\rho}$ are given by the column sums below.
\end{lemma}
\begin{proof}
With $g_a$ from \DLT{masses_projection_bound}, add $\lfloor10^{28}d'_{ir}U_ag_a/((1+U_a)(U_a(1+U_a)-g_a))\rfloor$ at each active degree. The denominator is positive. Summing by group gives
\[
\begin{array}{c|rr}
(v,r)&s_{v,0,r}&s_{v,1,r}\\ \hline
(0,0)&57494261601478712761392600&55156357171041566371153533\\
(0,1)&1478254499419967565422354&1449137438623095229463981\\
(0,2)&835528599910296588871543&816356416898464942188195\\
(0,3)&246350988655253306608599&246315798277794273266811\\
(0,4)&11174605460681559403997&11172477621654371369457\\
(0,5)&124075410174275206700&124043511486813780566\\
(0,6)&192490942097331536401781&192478595308815399413846\\
(0,7)&18786668517547153673615&18785879258591898397027\\ \hline
\text{total}&60276971980949964746981189&57890727820541469299033416\\ \hline
(1,0)&57498059138521259618258058&55153867523743485698484502\\
(1,1)&1478284346460648055722441&1449084611352393781711994\\
(1,2)&835303801160302258792281&816077383141970751483347\\
(1,3)&246231411560485579339198&246196030626849263266459\\
(1,4)&11168302216842294810688&11166162816774736636625\\
(1,5)&124005286190939419837&123973213448891379143\\
(1,6)&192434692468659416330921&192422280924530657336340\\
(1,7)&18788055297226374901796&18787261909822375753031\\ \hline
\text{total}&60280393752971614537575220&57887725227729276156051441
\end{array}
\]
\end{proof}

\begin{definition}[Finite scores]\label{def:masses_finite_scores}
Define $P^*_{v,\delta,\rho}:=A_{v,\delta}+\sum_a E_a$ and $L^*_{v,\delta,\rho}:=G'-P^*_{v,\delta,\rho}$ with $G'\in[G'_-,G'_+]$. Write $D_{v,\delta,\rho}:=10^{28}-10^4(a_{v,\delta}-1)-s_{v,\rho}$.
\end{definition}

\begin{lemma}[Score intervals]\label{lem:masses_score_intervals}
For $D:=D_{v,\delta,\rho}$ we have $D-60976<10^{28}(1-P^*_{v,\delta,\rho})<D$.
\end{lemma}
\begin{proof}
By \DLT{masses_recovered_mass}, the sum of the $10976$ floors differs from $10^{28}\sum_a E_a$ by less than $10976$. The interval in \DLT{masses_bounds_before_projection} contributes width $5\cdot10^4$ in these units. Adding the endpoints and subtracting from $10^{28}$ gives the stated interval. In particular
\[
\begin{aligned}
 10^{28}P^*_{1,0,0}&>10^4\cdot990839515427896593894707+60280393752971614537575220\\
 &=9968675548031937553484645220.
\end{aligned}
\]
\end{proof}

\begin{lemma}[Finite ratios]\label{lem:masses_finite_ratios}
For the integers $q$ below we have $q<10^{20}(L^*_{v,\delta,\rho}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:radial_masses_budget}, $b<10^{24}B'<b+1$ with $b:=25946497296160978149240$. Divide the positive deficit in \DLT{masses_score_intervals} by $B'$. It suffices to compare $10^{20}(D-60976)$ with $10^4q(b+1)$ and $10^{20}D$ with $10^4(q+1)b$. Substitution gives
\[
\begin{array}{c|rr}
(v,\delta,\rho)&D&q\\ \hline
(0,0,0)&31337612364343674823088811&12077781446430675446\\
(0,1,0)&31338690194280867983248811&12078196851224968291\\
(0,0,1)&33723856524752170271036584&12997460173455445036\\
(0,1,1)&33724934354689363431196584&12997875578249737881\\
(1,0,0)&31324451968062446515354780&12072709318146455938\\
(1,1,0)&31325531924741076924024780&12073125542604926561\\
(1,0,1)&33717120493304784896878559&12994864049835945139\\
(1,1,1)&33718200449983415305548559&12995280274294415762
\end{array}
\]
The two smallest differences over these rows are
\[
\begin{aligned}
 \min(10^{20}(D-60976)-10^4q(b+1))&=64824396447859092828690000,\\
 \min(10^4(q+1)b-10^{20}D)&=20465597683254263363600000.
\end{aligned}
\]
Both are positive. Use $L^*/B'-1=(1-P^*)/B'$.
\end{proof}

\begin{definition}[Signed quadratic form]\label{def:masses_signed_quadratic_form}
Use \DHLdef{def:extended_shifts_signed_comparison} with the masses, lengths and prices of Definitions~\ref{def:masses_two_choices_of_lengths_and_prices}--\ref{def:masses_ordered_prices}, the charge $C_{v,\delta}$ and the increments of \DHLdef{def:masses_projection_at_each_degree}. Denote the form by $\mathcal Q^*_{v,\delta,\rho}$.
\end{definition}

\begin{lemma}[Comparison with primes]\label{lem:masses_comparison_with_primes}
If $P\ge\mathcal Q^*_{v,\delta,\rho}(W)$, then $P-P^*_{v,\delta,\rho}\ge 2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for every $Z$.
\end{lemma}
\begin{proof}
\DLT{masses_projection_bound} gives $g_a<U_a$. Apply the row identity of \DLT{boundary_cells_signed_difference} with $d'_{ir}$ and sum over the active rows. Subtraction gives $\mathcal Q^*_{v,\delta,\rho}(W)-P^*_{v,\delta,\rho}=\|W\|^2-\sum_a\xi_a^2g_a$. The result follows from $\|W-Z\|^2\ge0$. No term between distinct rows of $Z$ is discarded.
\end{proof}

\subsection{Corrections from three blocks}\label{subsec:three_block_tests}

\begin{definition}[Block sums]\label{def:three_block_sums}
Use $b,u,N$ from \DHLdef{def:paired_test_levels}. Write $\mathcal P_m$ for the unordered partitions of the $p$ labelled indices into $m$ nonempty blocks. Let $s_\pi,t_\pi$ be the two smallest values of $\alpha_A$ for $A\in\pi$, counted with multiplicity.
\end{definition}

\begin{definition}[Three-block test]\label{def:three_block_test}
Set $D_3:=1-\sum_{\pi\in\mathcal P_2} f_3(s_\pi)+\sum_{\pi\in\mathcal P_3}H_3(s_\pi,t_\pi)$. Let $\psi_N$ equal $D_3$ on the retained region of \DHLdef{def:paired_tests_retained_region}, zero on the other composite points and one at the prime atom. Write $Q_N:=\|\psi_N\|_{L^2(\mu)}^2$.
\end{definition}

\begin{definition}[Five ceilings]\label{def:three_block_tests_five_ceilings}
Let $j$ be the position of $N$ in \DHLdef{def:paired_test_levels}, starting at zero. Set $c:=(560,546,534,522,510)_j/2000$ and $\rho_N:=(1168188,1195545,1226365,1260968,1311083)_j/10^6$. Write $Q_{N,p}$ for the contribution of order $p$ to $Q_N$.
\end{definition}

\begin{definition}[Support parameters]\label{def:three_block_tests_support_parameters}
Put $h:=.296/8192$, $a:=\max(.419664+4Nh,.413520+7Nh)$, $\lambda:=1-2a$, $I:=(.365,.360,.362,.365,.365)_j$, $L_0:=1-a-I$ and $R_0:=a-L_0$.
\end{definition}

\begin{definition}[Allowed rectangles]\label{def:three_block_tests_allowed_rectangles}
Require $b\le s\le t\le .44$ and $s\le c$ on the closed support of $H_3$. If $j\ge2$ and $L_0<s<R_0$, require $R_0\le t\le 2b$. If $j\ge3$ and $s<a-2\lambda$, require $t\le2b$.
\end{definition}

\begin{definition}[Divisor weight]\label{def:three_block_tests_divisor_weight}
Interpolate $f_3$ linearly at the knots $2000b$, $350$, $400$, $450$, $2000c-1$, $2000c$, $570$, $610$, $700$, $760$, $810$, $2000u$ in units of $1/2000$. Extend $f_3$ by zero. Write $f_{3,k}$ for the ordinate at knot $k$, starting at zero.
\end{definition}

\begin{definition}[Step weight]\label{def:three_block_tests_step_weight}
Use common breakpoints for both arguments of $H_3$ in units of $1/2000$. Number the left-closed, right-open intervals from zero. Set $H_3(s,t):=H_{rq}^{(3)}$ for $s\le t$ in intervals $r,q$, respectively. Blank and unlisted entries are zero. Extend by zero elsewhere.
\end{definition}

\begin{lemma}[Three-block cell estimate]\label{lem:three_block_cell_estimate}
The cell bound of Lemma~\ref{lem:ordered_simplices_cell_contribution} holds for $\psi_N$ with the following choice of $C$.
\end{lemma}
\begin{proof}
Use the meshes of Theorem~\ref{thm:paired_tests_squared_norm_bounds} and the intervals $J_A$ of \DHLdef{def:ordered_simplices_subset_intervals}. Take $C:=0$ if some $J_A$ lies in $[u,1-u]$. Otherwise each two-block partition has a fixed smaller side on the cell. Indeed an interval meeting $1/2$ has length at most $p/M<.02$, so it would be inside $[u,1-u]$. For the smaller block $A$ take the extreme values of $f_3$ over the closure of $J_A\cap(b,u)$, using the two endpoints and intervening knots. Round outwards at nine decimal places.

For each three-block partition sort the three lower endpoints of $J_A$ and separately sort the three upper endpoints. The first and second pairs of endpoints enclose $s_\pi$ and $t_\pi$ by monotonicity of order statistics. For each $r\le q$ whose two intervals meet the respective open ranges, include $H_{rq}^{(3)}$ in the list of possible values. Take the minimum and maximum of this list. The second sum is at most $(1-b)/2<.44$. The omitted interval boundaries have measure zero.

Combine the intervals with the signs of \DHLdef{def:three_block_test} and let $C$ be the larger absolute endpoint. This bounds $|\psi_N|$ also on discarded points. The proof of Lemma~\ref{lem:ordered_simplices_cell_contribution} applies since the density and cell volume are unchanged.
\end{proof}

\begin{definition}[Cell totals]\label{def:three_block_tests_cell_totals}
Use the ordered enumeration of Theorem~\ref{thm:paired_tests_squared_norm_bounds}. Let $E_{N,p}$ be $10^9$ times the sum of the bounds of Lemma~\ref{lem:three_block_cell_estimate}, rounding up each term at $24$ decimal places and the sum at nine.
\end{definition}

\begin{lemma}[Three-block norms at the first three levels]\label{lem:three_block_norms_initial_levels}
For $N\in\{19,36,54\}$ there are weights satisfying \DHLdef{def:three_block_tests_allowed_rectangles} with $Q_N<\rho_N$.
\end{lemma}
\begin{proof}
Use the following $1000f_{3,k}$ in knot order.
\[
\begin{array}{r|rrrrrrrrrrrr}
N&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
19&955&903&864&934&1015&657&631&619&701&708&656&650\\
36&943&899&855&919&1006&678&649&607&667&661&602&584\\
54&937&908&840&885&997&703&662&610&640&592&543&494
\end{array}
\]
Take the breakpoints of $H_3$ to be
\[
\begin{array}{r|l}
19&310,350,400,450,490,560,570,610,700,760,810,880\\
36&300,350,400,450,490,546,570,610,700,760,810,880\\
54&290,350,400,420,440,450,490,534,570,580,610,700,760,810,880
\end{array}
\]
For each $j,r$ use these values of $1000H_{rq}^{(3)}$ in order of $q$.
\[
\begin{array}{rr|rrrrrrrrrrrrrr}
j&r&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
0&0&1464&1426&1439&1445&1469&&&&&141&13&&&\\
&1&&1237&1164&1183&1118&&&&576&430&314&&&\\
&2&&&859&&&&&&948&787&&&&\\
&3&&&&&&&&1150&1226&1277&&&&\\
&4&&&&&&&1282&1313&1387&&&&&\\
1&0&1414&1371&1373&1374&1390&1200&&&&79&-23&&&\\
&1&&1180&1101&1098&1079&&&&431&359&275&&&\\
&2&&&817&&&&&&808&673&&&&\\
&3&&&&&&&&1025&1107&1123&&&&\\
&4&&&&&&&1179&1194&1290&&&&&\\
2&0&1404&1338&1315&1377&1291&1284&1287&1129&&&&&79&-1\\
&1&&1133&1033&1173&999&992&986&&&&&381&323&276\\
&2&&&831&995&741&598&&&&&&547&493&\\
&4&&&&&&&&&&&903&789&766&\\
&5&&&&&&&&&&&876&957&919&\\
&6&&&&&&&&&&&1050&1163&&
\end{array}
\]
The first argument is at most $c$ throughout the closed support. For $N=54$ one has $(L_0,R_0)\subset(.210,.220)$. A nonzero rectangle meeting this range in the first argument has second argument in $[.220,.290]$. Substitution in \DHLdef{def:three_block_tests_cell_totals} gives
\[
\begin{array}{r|rrrrrr}
N\backslash p&2&3&4&5&6&7\\ \hline
19&76598839&78961966&8112652&4514072&0&0\\
36&96485098&86142611&7826661&5090249&0&0\\
54&119568140&95305050&7700413&3790951&0&0
\end{array}
\]
Adding the prime atom gives $Q_N\le1+10^{-9}\sum_{p=2}^7 E_{N,p}<\rho_N$ in each case.
\end{proof}

\begin{lemma}[Three-block norms at the last two levels]\label{lem:three_block_norms_terminal_levels}
For $N\in\{64,75\}$ there are weights satisfying \DHLdef{def:three_block_tests_allowed_rectangles} with $Q_N<\rho_N$.
\end{lemma}
\begin{proof}
Use the following $1000f_{3,k}$ in knot order.
\[
\begin{array}{r|rrrrrrrrrrrr}
N&0&1&2&3&4&5&6&7&8&9&10&11\\ \hline
64&954&904&822&830&995&765&646&625&603&538&496&350\\
75&877&930&782&783&984&745&601&643&580&506&444&119
\end{array}
\]
Take the breakpoints of $H_3$ to be
\[
\begin{array}{r|l}
64&280,310,350,400,410,450,490,522,560,570,610,700,760,810,880\\
75&270,330,350,400,450,460,490,510,540,570,610,700,760,810,880
\end{array}
\]
For each $j,r$ use these values of $1000H_{rq}^{(3)}$ in order of $q$.
\[
\begin{array}{rr|rrrrrrrrrrrrrr}
j&r&0&1&2&3&4&5&6&7&8&9&10&11&12&13\\ \hline
3&0&1524&1451&1367&1330&1375&1298&1322&1070&&&&&&\\
&1&&1340&1257&1206&1295&1136&1098&1010&&&&&93&86\\
&2&&&1076&970&1105&857&846&&&&&290&281&269\\
&3&&&&800&922&528&&&&&&420&402&\\
&5&&&&&&&&&&&693&814&745&\\
&6&&&&&&&&&&&885&1043&&\\
4&0&1418&1384&1279&1264&1196&1161&1171&918&&&&&&\\
&1&&1317&1200&1223&1135&996&896&765&&&&&101&110\\
&2&&&1041&1042&899&700&718&746&&&&129&205&271\\
&3&&&&&&496&&&&&&&&\\
&5&&&&&&&&&&&520&748&672&\\
&6&&&&&&&&&&&696&957&&
\end{array}
\]
Again $s\le c$. For $N=64,75$ the intervals $(L_0,R_0)$ lie in $(.205,.225)$ and $(.200,.230)$, respectively. On these strips the nonzero rectangles have $t$ in $[.225,.280]$ and $[.230,.270]$, respectively. For $N=64$ one has $a-2\lambda<.155$ and for $N=75$ one has $a-2\lambda<.165$. Thus $t\le 2b$ whenever $s<a-2\lambda$. Substitution in \DHLdef{def:three_block_tests_cell_totals} gives
\[
\begin{array}{r|rrrrrr}
N\backslash p&2&3&4&5&6&7\\ \hline
64&148668086&100202721&9602944&2493955&12&1\\
75&195658744&99853737&14112596&1457565&204&7
\end{array}
\]
Adding the prime atom gives $Q_N\le1+10^{-9}\sum_{p=2}^7 E_{N,p}<\rho_N$ in each case.
\end{proof}

\begin{definition}[Three-block recovery]\label{def:three_block_recovery}
Set $g_3:=\sum_N K(\rho_N,z)\Delta_N$ with the projections of \DHLdef{def:five_tests_nested_projections}. In order of $N$ take $10^4\epsilon_N$ to be $1397$, $1156$, $867$, $574$ and $260$.
\end{definition}

\begin{lemma}[Gain at each level]\label{lem:three_block_tests_gain_at_each_level}
For the weights of Lemmas~\ref{lem:three_block_norms_initial_levels} and~\ref{lem:three_block_norms_terminal_levels}, $K(Q_N,z)>K(\rho_N,z)>(1+\epsilon_N)K(\nu_N,z)>0$.
\end{lemma}
\begin{proof}
The function $K(\cdot,z)$ decreases and $\nu_N z<1$. One has
\[
 \frac{K(\rho_N,z)}{K(\nu_N,z)}-1
 =\frac{\nu_N-\rho_N}{\rho_N(1-\nu_N z)}
 \ge\frac{\nu_N-\rho_N}{\rho_N(1-.335\nu_N)}>\epsilon_N,
\]
where the identity follows by multiplying by $z^2$, the first inequality follows from $z\ge.335$ and $\rho_N<\nu_N$, and the last follows by substituting the five pairs in $\nu_N-\rho_N>\epsilon_N\rho_N(1-.335\nu_N)$.
\end{proof}

\begin{lemma}[Row gain]\label{lem:three_block_tests_row_gain}
With the data of \DHLdef{def:five_tests_selected_intervals}, $0\le g_3<U$ and $R(g_3)-R(0)\ge 1.026(R(g)-R(0))$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:three_block_tests_gain_at_each_level} gives $g_3\ge1.026g$ since each $\Delta_N$ is nonnegative. The upper bound follows as in \DLT{five_tests_size_of_correction}, since $\rho_N>1$. In the expression for $R(s)-R(0)$ in the proof of \DLT{five_tests_increase_in_recovered_part}, replacing $g$ by $g_3$ increases the numerator by a factor of at least $1.026$ when $g>0$ and decreases the positive denominator weakly. For $g=0$ the conclusion follows from $g_3\ge0$.
\end{proof}

\subsection{Factorizations of the three-block weights}\label{subsec:block_factorization}

\begin{definition}[Mixed refinements]\label{def:block_factorization_mixed_refinements}
Split one, two or three blocks of total mass one into positive parts. Mark at most two parts, each at most $.25$, with sum at most $.344$. Each block has at most one unmarked part above $\lambda$. For three blocks the smaller two sums $(s,t)$ must be in the closed support of $H_3$.
\end{definition}

\begin{definition}[Alternatives]\label{def:block_factorization_alternatives}
A split is a subset of parts with sum in $[a,1-a]$. A large part exceeds $\lambda$. A triple consists of three large parts with each pair sum above $1-a$. Its remainder is one minus the sum of the three parts.
\end{definition}

\begin{lemma}[Mixed refinements]\label{lem:block_factorization_mixed_refinements}
Every mixed refinement has a split, a part at least $I$, or a triple with remainder below $c-\lambda$.
\end{lemma}
\begin{proof}
Exclude the first two alternatives. A subtotal below $a$ stays below $a$ on adjoining all unused small parts one at a time, since $a+\lambda=1-a$. There are at least three large parts. Otherwise set aside at most one large part and adjoin the small parts to the remaining large part or to zero. The total would be below $2a$. There are at most five large parts by \DHLdef{def:block_factorization_mixed_refinements}. Let $w$ denote the sum of the small parts. Direct substitution gives
\[
 b<\lambda,\qquad 2\lambda>c\ge .25,\qquad 2L_0>.344,\qquad 3a/2+.344<1.
\]

With three large parts, each part plus $w$ is below $a$, so each opposite pair exceeds $1-a$. Adding the two bounds for the other parts shows that each part exceeds $\lambda+w$. A marked large part is at most $.25\le c$. If all three are unmarked, they occupy distinct blocks and the smallest block has sum at most $c$. Thus $w<c-\lambda$.

With four large parts exactly one of each two complementary pairs has sum above $1-a$. Indeed a pair below $a$ stays below $a$ after adding $w$, and two disjoint pairs cannot both exceed $1-a$. The three larger pairs form a triangle or a star. In a triangle each vertex is below $a-\lambda$ by pairing with the fourth part. Thus each vertex exceeds $1-a-(a-\lambda)=2\lambda$ by a triangle edge. All three vertices are unmarked, forcing three distinct blocks each exceeding $c$.

In a star the center exceeds $1-3a/2$ by adding the three edge inequalities. This exceeds $I$ for $j=0,1$. For $j\ge2$ every leaf exceeds $L_0$, and every leaf plus $w$ is below $R_0$ by pairing with a second leaf. The center exceeds $.25$ and is unmarked. Two marked leaves are impossible by $2L_0>.344$. Hence exactly one large leaf is marked and the three unmarked large parts occupy distinct blocks. At least one unmarked leaf has no other large part in its block. Thus $L_0<s<R_0$. \DHLdef{def:three_block_tests_allowed_rectangles} gives $R_0\le t\le2b$. Neither smaller block contains the center or two large parts since $1-3a/2>2b$ and $2\lambda>2b$. Each contains one large leaf and has sum below $R_0$, a contradiction.

With five large parts there are three unmarked parts in distinct blocks and two marked parts. If every pair of unmarked parts has sum below $a$, add $w$ to each such pair and sum to obtain total mass below $3a/2+.344$. A pair above $1-a$ is impossible for $j\le2$ since its complement exceeds $3\lambda>a$. For $j=3,4$ there is at most one such pair. Two disjoint pairs are impossible and two with a common endpoint would give total above $2(1-a)-I+2\lambda>1$. Thus each endpoint is below $a-\lambda$ by another pairing, hence above $2\lambda$ by the large pair. These endpoints are unmarked. The smallest block has mass at most $c<2\lambda$, so it contains the third unmarked large part and neither marked part. Its sum $s$ is below $a-2\lambda$ since the complement of the large pair includes this block and both marked parts. Now $t>2\lambda$ contradicts \DHLdef{def:three_block_tests_allowed_rectangles}.
\end{proof}

\begin{lemma}[Short refinements]\label{lem:block_factorization_short_refinements}
With $a:=.4$ and $\lambda:=.2$, every partition of one into positive parts has a split, a part at least $.35$, or a triple with remainder below $.1$.
\end{lemma}
\begin{proof}
Exclude the first two alternatives. As in \DLT{block_factorization_mixed_refinements} there are at least three large parts. There are at most four since $5\lambda=1$. With four the triangle requires a part above $.4$ and the star requires a center above $.4$. With three, adding the three pair bounds gives large mass above $.9$.
\end{proof}

\begin{definition}[Factor weights]\label{def:block_factorization_factor_weights}
For a squarefree integer $n>1$ measure sizes by $\ell(d):=\log d/\log n$. On divisors of $n$ let $R_b(d)$ indicate that every prime factor has size above $b$. Set $C(p):=-1$ for primes of size at most $b$ and $C(d):=0$ otherwise.
\end{definition}

\begin{definition}[Product weights]\label{def:block_factorization_product_weights}
For block sizes with smallest values $s,t$ set $F_1:=1$, $F_2:=-f_3(s)$ and $F_3:=H_3(s,t)$. Put $\Phi_N(n):=D_3$ on $R_b(n)=1$, using the sizes of the prime factors and setting $D_3:=1$ at a prime. Put $\Phi_N(n):=0$ otherwise.
\end{definition}

\begin{definition}[Ordered products]\label{def:block_factorization_ordered_products}
For $1\le m\le3$ sum over ordered factorizations $d_1\cdots d_m=n$ with $d_i>1$. Let $B_m(n)$ denote the sum of $F_m(\ell(d_1),\ldots,\ell(d_m))\prod_i R_b(d_i)$.
\end{definition}

\begin{lemma}[Labelled factors]\label{lem:block_factorization_labelled_factors}
One has $\Phi_N(n)=\sum_{m=1}^3 B_m(n)/m!$.
\end{lemma}
\begin{proof}
The product of the roughness indicators equals $R_b(n)$. If it is one, label the prime factors by their indices. Each ordered factorization assigns the labels to nonempty blocks, and exactly $m!$ orderings give each unordered partition. A prime has just the one-block term.
\end{proof}

\begin{definition}[Exterior divisor sum]\label{def:block_factorization_exterior_divisor_sum}
For a bounded function $w$ on $[0,.344]$ put $T(n):=\sum_e(-1)^{\omega(e)}w(\ell(e))$, summing over $e\mid n$ with $\ell(e)\le .344$ and $\ell(p)\le .25$ for each prime $p\mid e$. Here $\omega(e)$ counts distinct prime factors.
\end{definition}

\begin{lemma}[Mixed products]\label{lem:block_factorization_mixed_products}
The product $\Phi_N(n)T(n)$ expands into mixed refinements of \DHLdef{def:block_factorization_mixed_refinements} by marking at most two primes and expanding the remaining rough factors.
\end{lemma}
\begin{proof}
Initially $R_b(n)=1$ on the nonzero terms. Every prime in $e$ has size above $b$, hence there are at most two by $3b>.344$. In each summand of \DLT{block_factorization_labelled_factors} choose $v=0,1,2$ ordered distinct prime divisors of sizes in $(b,.25]$ with product $e$ of size at most $.344$. Assign each to one of the $m$ blocks. Use multiplier $(-1)^v w(\ell(e))/v!$ and factor $n/e$ into $m$ ordered factors $u_i$, allowing units. The original $d_i$ is $u_i$ times the labels assigned to that block. Keep $d_i>1$, use $\prod_i R_b(u_i)$ and retain $F_m$ on the original block sizes. This counts each term exactly. If $R_b(n)=0$, a prime of size at most $b$ remains unmarked and makes the product zero.

On squarefree divisors one has the finite identity
\[
 R_b(u)=\sum_{r\ge0}\frac{1}{r!}(\mathbf1*C^{*r})(u),
\]
where $\mathbf1$ is constant one, $*$ is Dirichlet convolution, and the zeroth power is the convolution unit. Indeed any subset of $r$ small prime divisors occurs $r!$ times with sign $(-1)^r$, giving inclusion and exclusion. Expand each $R_b(u_i)$ this way. Its labelled factors have sizes at most $b<\lambda$ and the factor from $\mathbf1$ is the only possible unmarked part above $\lambda$ in that block. Ignore units. The marked factors and the support of $F_3$ give the required restrictions.
\end{proof}

\begin{lemma}[Intersections]\label{lem:block_factorization_intersections}
A product $\Phi_N(n)\Phi_{N'}(n)$ expands into terms with at most seven nonunit rough factors at the larger of the two thresholds.
\end{lemma}
\begin{proof}
For the two ordered factorizations put $e_{iq}:=\gcd(d_i,d'_q)$. Squarefreeness makes the product of all entries equal to $n$. The row and column products recover the two factorizations, so imposing their nonunit conditions gives a bijection. Keep both original multipliers on those products. The roughness indicators reduce to one indicator at the larger threshold on each entry. At most seven entries exceed one in a nonzero term since $8b>1$ for either threshold.
\end{proof}

\begin{definition}[Divisor targets]\label{def:block_factorization_divisor_targets}
Set $\theta:=(26726,26809,26897,26946,27000)_j/10^5$. Choose $(Q_0,d,S)$ among $(.529906,.000011,\theta)$, $(.523250,.000191,.265)$ and $(.518300,.000061,.265)$. Write $T_0:=Q_0+Nh$.
\end{definition}

\begin{definition}[Exponent ranges]\label{def:block_factorization_exponent_ranges}
Take $|q-T_0|\le2\cdot10^{-9}$, $S-d\le y\le S$ and $0\le w\le c-\lambda+10^{-5}$. Put $u':=q-y$, $l':=u'-y$, $k':=1+u'-2q-w$ and $\omega_0:=(T_0-.5)/2+5\cdot10^{-8}$.
\end{definition}

\begin{definition}[Fourth moment powers]\label{def:block_factorization_fourth_moment_powers}
Let $\mathcal D$ consist of $2w-k'-2l'$, $2w-y-2l'$, $2w-k'-l'$ and the two expressions $v+y/2-k'$ and $v+(k'+u'-y)/2$ for both $v\in\{w,2w-u'/2\}$. Put $\mathcal Z:=\{0,2w-y\}$.
\end{definition}

\begin{definition}[Largest exponent]\label{def:block_factorization_largest_exponent}
Let $B_0$ be the maximum of $(w+3q+S)/2-1$, $w+3q/2-1$ and $q-1/2-y/4+(2w+z'+r)/12$ over $z'\in\mathcal Z$, $r\in\mathcal D$.
\end{definition}

\begin{lemma}[Exponent margins]\label{lem:block_factorization_exponent_margins}
Throughout \DHLdef{def:block_factorization_exponent_ranges}, $.25+7\omega_0+2d<I-.0004$ and $B_0<-.00008$.
\end{lemma}
\begin{proof}
The quantity $.25+7\omega_0+2d-I$ is largest for the first choice of $Q_0$ at each level and is at most $-.0004775$. The upper endpoint for $w$ exceeds the bound on the remainder in \DLT{block_factorization_mixed_refinements} by $10^{-5}$. Each power is affine in $(q,y,w)$ after choosing its indices, so its maximum is attained at one of the eight corners.

For a direct integer calculation put $D_0:=10^{13}$. At each corner multiply $q,y,w,S,u',k',l'$ by $D_0$, using the same letters for the resulting integers. With $z'$ and $r$ computed in these units take the maximum of
\[
 12(w+3q+S)-24D_0,\quad 24w+36q-24D_0,\quad
 24q-12D_0-6y+4w+2z'+2r .
\]
Here $2r$ is integral. The maximum over the corners equals $24D_0$ times the largest value of $B_0$. Divide by $24\cdot10^7$ and round up. In the order of \DHLdef{def:block_factorization_divisor_targets} the ceilings in millionths are
\[
\begin{array}{r|rrr}
N&1&2&3\\ \hline
19&-320&-6878&-11416\\
36&-454&-7185&-11722\\
54&-125&-6817&-11458\\
64&-302&-6933&-11761\\
75&-84&-6648&-11578
\end{array}
\]
Every entry is below $-80$.
\end{proof}

\subsection{Further tests and the revised exterior charge}\label{subsec:further_tests_exterior_charge}

\begin{definition}[Six further shifts]\label{def:six_further_shifts}
In case $2$ take $n$ successively from $175,192,209,227,244,260$. For its position $r$ starting at zero set $b:=.110-.005r$, $u:=(1-b)/2$ and $t:=(17,17,16,16,16,15)_r$.
\end{definition}

\begin{definition}[Retained factorizations]\label{def:extended_shifts_retained_factorizations}
Use the ordered density of \DHLdef{def:factorization_weights_ordered_density}. Retain $\alpha$ if $\alpha_1>b$ and every unordered bipartition $\pi$ has smaller sum $s_\pi<u$. Set $\iota(x):=\lfloor100x\rfloor$ and $j_0:=\iota(b)$.
\end{definition}

\begin{definition}[Counts]\label{def:extended_shifts_counts}
For $j_0\le j<100u$ let $v_j$ be minus the number of $\pi$ with $\iota(s_\pi)=j$. For $j_0\le j<t$ and $j\le k<200b$ let $v_{jk}$ count pairs $r<s$ with $(\iota(\alpha_r),\iota(\alpha_s))=(j,k)$. Collect these entries in $v$.
\end{definition}

\begin{lemma}[Support of the pair correction]\label{lem:extended_shifts_support_of_pair_correction}
Each counted pair gives a distinct three-block partition with two singleton blocks. In all six rows $n_k\ge n$ for $2000u\le k<1000$.
\end{lemma}
\begin{proof}
Both coordinates are below $2b$. Their sum is below $4b\le u$, so all remaining coordinates form a block of size greater than $1-u$. This block is distinguished by size, even when it is a singleton. Conversely any block of size below $2b$ is a singleton on the retained set. Thus using the two smaller blocks in these bins counts exactly the indicated pairs. For the band assertion the first argument of the maximum in \DHLdef{def:extended_factor_weight_bands} is nondecreasing and at $k=2000u$ takes the values $175,192,209,227,244,260$, respectively.
\end{proof}

\begin{definition}[Cell mass bound]\label{def:extended_shifts_cell_mass_bound}
Use the cells of \DLT{factorization_weights_squared_norms} for $2\le p<1/b$, $1\le l<p$, $a_1\ge Nb$ and $\sum_i a_i=N-l$. Put $\bar\alpha_i:=(a_i+l/p)/N$ and $w_a:=NV_{pl}/(d_a\prod_i(a_i+{\bf1}_{i>p-l}))$.
\end{definition}

\begin{definition}[Coefficient selection]\label{def:extended_shifts_coefficient_selection}
At $N:=200$ sum over cells with retained $\bar\alpha$. Put $v_a:=v(\bar\alpha)$, $m_a:=\lfloor10^{16}w_a\rfloor$, $A:=\sum_a m_av_av_a^{\mathsf T}$ and $d:=\sum_a m_av_a$. Set $x:=-(A+10^{10}I)^{-1}d$.
\end{definition}

\begin{definition}[Six multipliers]\label{def:extended_shifts_six_multipliers}
Round each entry of $x$ to $c_j:=10^{-5}\lfloor10^5x_j+1/2\rfloor$, likewise for pairs. Set $\psi_n:=1+c^{\mathsf T}v$ on the retained set, zero on other composites and one at the prime atom.
\end{definition}

\begin{lemma}[Coefficients]\label{lem:extended_shifts_coefficients}
The unique minimizer of $10^{10}\|y\|^2+\sum_a m_a(1+v_a^{\mathsf T}y)^2$ is $x$, and $10^5\|c\|_\infty\le146507$.
\end{lemma}
\begin{proof}
The quadratic matrix $A+10^{10}I$ is positive definite since $m_a\ge0$. Subtracting the value at $x$ gives $(y-x)^{\mathsf T}(A+10^{10}I)(y-x)$ by the equation for $x$.

For the integer calculation take single indices first and pairs second, in lexicographic order within each group. For each $p,l$ start at $a_1=200b$ and enumerate nondecreasing tuples of sum $200-l$ by bounding each next entry by the remaining average. Test bipartitions by all nonempty subsets omitting the last coordinate. Evaluate the bins of $\bar\alpha$ with denominator $200p$. Discard any tuple failing the retention test before adding its outer product. Starting with the augmented matrix $(A+10^{10}I\mid-d)$, eliminate in increasing column order. For a pivot $D$ in position $(r,r)$ replace each trailing entry $a_{ij}$ by $(Da_{ij}-a_{ir}a_{rj})/D_{\rm prev}$, starting with $D_{\rm prev}:=1$ and then using the previous pivot. Each step is a nonzero scaling of ordinary elimination. Back substitution and the indicated rounding give
\[
\begin{array}{r|r|r|r|r}
n&\dim x&\sum_a m_a&10^5\max_j|c_j|&10^5\sum_j jc_j\\ \hline
175&85&29183420799064602&146507&349766224\\
192&91&31066251735184285&130835&382833295\\
209&80&33401188824522876&108813&258336848\\
227&86&35729714476259180&97225&282970025\\
244&79&38602289073348317&96922&223100726\\
260&80&41542012827132414&96219&226321701
\end{array}
\]
where $j$ in the last two columns denotes position starting at one, including the pair entries.
\end{proof}

\begin{definition}[Squared norm ceilings]\label{def:extended_shifts_squared_norm_ceilings}
In the order of \DHLdef{def:six_further_shifts} set
\[
 10^6(\nu_n)_n:=(1642863,1716923,1824632,1918913,2019963,2145786).
\]
\end{definition}

\begin{lemma}[Six norm bounds]\label{lem:extended_shifts_six_norm_bounds}
For each shift, $1+\sum_{p\ge2}\|\psi_n\|_{L^2(\mu_p)}^2\le\nu_n$.
\end{lemma}
\begin{proof}
If $pb\ge1$, the retention test fails. Otherwise $p\le11$. For successive $p$ starting at two, use
\[
 N:=4000,4000,1600,800,400,400,200,200,200,200.
\]
In particular $Nb$ is integral and every coordinate bin is constant on the interior of a cell. Use the coefficients of \DHLdef{def:extended_shifts_six_multipliers} unchanged. The point $\bar\alpha$ used to select them plays no role in the upper bound.

For a nonempty subset omitting the last index, let $r$ be its cardinality and $s$ the sum of its integer entries. Put
\[
 x:=s+\max(0,l+r-p),\quad y:=s+\min(l,r),\quad
 m:=\min(x,N-y),\quad M:=\min(y,N-x).
\]
The smaller block size multiplied by $N$ lies strictly between $m$ and $M$ off the cell boundaries, by the bounds on the sum of the $r$ fractional coordinates and its complement. Discard the cell when $m\ge Nu$ for any subset. For every other cell, start both endpoints at
\[
 1+\sum_{r<s}c_{\iota(a_r/N),\iota(a_s/N)},
\]
where omitted pair coefficients are zero. For each subset subtract from the lower endpoint the largest $c_j$ and from the upper endpoint the smallest $c_j$ for
\[
 \lfloor100m/N\rfloor\le j<\lceil100\min(M/N,u)\rceil.
\]
These are outward bounds on the retained part. Write $A_a$ for the larger absolute endpoint. The same absolute bound holds on the deleted part since the multiplier vanishes there. The density bound of \DLT{factorization_weights_squared_norms} gives the upper contribution $w_a A_a^2$. The bounds are invariant under permutations within equal integer entries, so the divisor $d_a$ applies before ordering the fractional coordinates.

For each $p,l$ enumerate the tuples as in Lemma~\ref{lem:extended_shifts_coefficients} with $N$ in place of $200$. Sum $\lceil10^{17}w_a A_a^2\rceil$ once per surviving cell, using all subsets just specified even if two have the same integer sum. Denote the totals for $2\le p\le4$, $5\le p\le7$ and $8\le p\le11$ by $C_1,C_2,C_3$, respectively. This gives
\[
\begin{array}{r|rrr}
n&C_1&C_2&C_3\\ \hline
175&63867886049966028&418405600963253&4594403\\
192&71161360168765013&530933966899932&1967246144\\
209&81678365962546208&784784710856881&1585647553\\
227&90889601919942796&1001671098087857&5910054006\\
244&100615533204847693&1380723754825712&2861776339\\
260&112599508696351189&1978962611712035&45353251919
\end{array}
\]
The prime atom contributes one. In each row $10^6+\lceil(C_1+C_2+C_3)/10^{11}\rceil=10^6\nu_n$.
\end{proof}

\begin{definition}[Longer list]\label{def:extended_shifts_longer_list}
Keep the thirty pairs of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, follow them by the six pairs of \DHLdef{def:extended_shifts_squared_norm_ceilings}, then append the integers from $261$ through $319$. Keep the bands of \DHLdef{def:extended_factor_weight_bands}.
\end{definition}

\begin{lemma}[Separation at the final shifts]\label{lem:final_shift_separation}
On every cell or two-factor band assigned a shift of at least $261$, all $36$ listed multipliers vanish almost everywhere.
\end{lemma}
\begin{proof}
The first branch in \DHLdef{def:extended_factor_weight_bands} is at most $260$. The second is at least $261$ precisely when
\[
 k/2000\ge (12(.529852+263h)-5+.0008)/3=.49101971875.
\]
Hence $k\ge983$. For a cell, take an eligible block achieving the maximum in \DHLdef{def:disjoint_shifts_assignment}. The left endpoint index $\lfloor2000c_A\rfloor$ must also be at least $983$. Its smaller block size is therefore at least $983/2000$. The same lower bound holds on each two-factor band in question. The largest retention threshold in the list is $915/2000$, proving the assertion even for factorizations with more than seven primes.
\end{proof}

\begin{definition}[Marked divisors]\label{def:extended_shifts_marked_divisors}
For a squarefree $m>1$ use $\ell(d):=\log d/\log m$. On the retained set of \DHLdef{def:extended_shifts_retained_factorizations}, take $e\mid m$ with $\ell(e)\le.344$ as in \DHLdef{def:block_factorization_exterior_divisor_sum}. Write $v:=\omega(e)$ and $a_1\le\cdots\le a_v$ for its prime sizes.
\end{definition}

\begin{lemma}[Four marked primes]\label{lem:extended_shifts_four_marked_primes}
One has $v\le4$. If $v=4$, then $n=260$ and $\{\ell(d):d\mid m/e\}\cap[u-\ell(e),1-u]$ lies in four intervals of total length $\le.004$.
\end{lemma}
\begin{proof}
Each marked prime has size above $b$. We have $5b\ge.425$ throughout and $4b\ge.36$ in the first five rows. This proves the claims about $v$. In the last row $b=.085=1-2u$ and $a_j<.344-3b=.089$. Put $s_0:=0$ and $s_j:=\sum_{r\le j}a_r$. For $d\mid m/e$ write $q:=\ell(d)$. Each $q+s_j$ is a divisor size and hence avoids $[u,1-u]$. For $u-\ell(e)\le q\le1-u$ the chain starts below $u$ and ends above $1-u$. At its crossing one has
\[
 1-u-s_{j+1}<q<u-s_j,\qquad 0\le j<4.
\]
The lengths sum to $\sum_{j=1}^4(a_j-b)=\ell(e)-4b\le.004$. In fact for fixed $j$ all sums of $j$ marked sizes added to $q$ are on the same side of the forbidden interval. One can pass between the subsets by single exchanges of size less than $.004$, whereas the forbidden interval has length $.085$. Thus the upper endpoint can be reduced to $u$ minus the sum of the $j$ largest marked sizes.
\end{proof}

\begin{lemma}[Intermediate shifts]\label{lem:intermediate_shifts}
With the case $2$ prices, lengths and charge, the longer list gives a finite score at least $.99615475685559994$.
\end{lemma}
\begin{proof}
Let $V_{in}$ be as in \DHLdef{def:numerical_bounds_successive_increments}. For consecutive listed shifts $m<n$ after $155$ (allowing $m=155$), the new contribution before rounding is
\[
 (1/(\nu_nz_i^2)-1/z_i)(V_{in}-V_{im}).
\]
This uses the full increment from $m$ to $n$. No term of the old list with $m<j\le n$ is added. By \DLT{numerical_bounds_nested_projections}, the increment is nonnegative. At $261$ the predecessor is $260$ as before.

Form $X^-,X^+,Y^-$ and the lower differences exactly as in \DLT{numerical_bounds_recovered_contributions}. For the first $36$ shifts use the listed coefficients of \DHLdef{def:numerical_bounds_recovery} with the ceilings from Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds}. For the other $59$ use $M_n^-$ from \DHLdef{def:numerical_bounds_lower_masses}. For each $p=3,\ldots,7$ the counts with shift at least $261$ are $7871,1120284,7686875,4280395,12036788$. These counts use the maximum over eligible blocks once per cell. For each $z_i$, sum from shift $319$ down to $261$, including the two-factor summands. This gives $z_iM_{261}^-(z_i)<.034$.

For $5646\le i\le7168$ round the product at each shift down to $27$ places and sum to obtain $0\le g_i<.779U_i$. Round $E_i$ down at $21$ places. In the six consecutive degree ranges of \DLT{numerical_bounds_recovered_contributions}, the integer sums in these units are
\[
\begin{array}{rrr}
811731306366086&15477601377788030&84718524706726321\\
1601724289719316795&3209985831326086510&701373872920715883.
\end{array}
\]
The sum is $5614091851356999625$. With the original charge the lower bound in units of $10^{-17}$ is
\[
 99054066500424295+\lfloor5614091851356999625/10^4\rfloor
 =99615475685559994,
\]
where the first summand is the bound before projection in Lemma~\ref{lem:extended_factor_weights_finite_loss_bound}.
\end{proof}

\begin{definition}[Scaled denominator]\label{def:extended_shifts_scaled_denominator}
For $\eta:=.2295$, $y>0$, put $s:=(y/\eta-1)_+$ and $b_{r,\eta}(y):=y-\eta\sum_{k=2}^r(-s)^k/(k(k-1))$. Put $b_{*,\eta}(y):=y-\eta((1+s)\log(1+s)-s)$.
\end{definition}

\begin{lemma}[Exterior denominator]\label{lem:extended_shifts_exterior_denominator}
For every exterior level $y:=z_{ij}$ one has $0<b_{2,\eta}(y)\le b_{12,\eta}(y)\le b_{*,\eta}(y)$.
\end{lemma}
\begin{proof}
The endpoint calculation of Lemma~\ref{lem:exterior_charge_harmonic_denominator} gives $.2139\le y\le.344$, hence $0\le s<1/2$. Below $\eta$ all denominators equal $y$. Above $\eta$ the first is $\eta(1+s-s^2/2)>0$. The increase from degree two to degree twelve is
\[
 \eta\sum_{j=1}^5 \frac{s^{2j+1}}{2j+1}
 (1/(2j)-s/(2j+2))\ge0.
\]
The difference $b_{*,\eta}-b_{12,\eta}$ and its first derivative in $s$ vanish at zero. Its second derivative is $\eta s^{11}/(1+s)$ by summing the finite geometric progression. Two integrations prove the upper bound.
\end{proof}

\begin{definition}[Length factors]\label{def:extended_shifts_length_factors}
Take $\ell_J$ at the first endpoint $\ge b_{J0}$ in case $2$.
\[
\begin{array}{rrrrr}
(6570,1009)&(6667,1008)&(6749,992)&(6819,982)&(6879,970)\\
(6939,970)&(6999,945)&(7039,891)&(7069,1053)&(7089,998)\\
(7109,1027)&(7129,1024)&(7149,1038)&(7167,1042)&(7168,1085).
\end{array}
\]
\end{definition}

\begin{definition}[Price factors]\label{def:extended_shifts_price_factors}
Take $k_J$ at the first endpoint $\ge b_{J0}$ as above.
\[
\begin{array}{rrrrr}
(6469,480)&(6549,342)&(6609,265)&(6659,203)&(6699,159)\\
(6719,133)&(6789,124)&(6839,130)&(6900,138)&(6959,147)\\
(7019,157)&(7069,168)&(7119,180)&(7168,192).
\end{array}
\]
\end{definition}

\begin{definition}[Revised selections]\label{def:extended_shift_selections}
Keep the case $2$ cutoffs. Use $q'_J:=10^{-14}\lfloor10^{14}q_J\ell_J/1000\rfloor$ and $s'_{J0}:=\min(k_Js_{J0},400000s_{J1})$. Set $s'_{Jd}:=100s_{Jd}$ for $d=1,2,3$. Suppress primes after substitution.
\end{definition}

\begin{definition}[Finite score through shift $260$]\label{def:extended_shift_finite_score}
Use Definitions~\ref{def:extended_shifts_longer_list} and~\ref{def:extended_shift_selections}. In \DHLdef{def:finite_score_exterior_charge} set $c_{ij0}:=1/b_{12,\eta}(z_{ij})$. Write $P_{260}:=m_*+R-C+\sum_i E_i$ with the rounding of \DLT{intermediate_shifts}, and $L_{260}:=G-P_{260}$.
\end{definition}

\begin{lemma}[Revised short and exterior sums]\label{lem:extended_shifts_short_and_exterior_sums}
For \DHLdef{def:extended_shift_finite_score}, $10^{17}(m_*+R-C)\ge99051433596141011$.
\end{lemma}
\begin{proof}
In each pair the endpoint precedes its factor. The $778$ revised lengths have minimum $5324$ and sum $381700757648555906189$ in units of $10^{-14}$. The price rule gives $s_{J0}\le4000s_{J1}$ and preserves $s_{J1}\le2s_{J2}$ and $s_{J2}\le100s_{J3}$. For each $r<8$ add the length at $b_{Jr}$ and sum downwards to form $H_{ir}$. Rounding each summand of \DHLdef{def:finite_score_short_contribution} down at $54$ places gives the following floors by $r$, in units of $10^{-17}$,
\[
\begin{array}{rrrr}
27274221386078592&293367169308420&61343411227537&8122402324715\\
246814144655&1952920108&11505727571538&4686732927303.
\end{array}
\]
Form $S_J$ afresh. For each $j,d$ form prefix sums of $c_{ijd}d_{ij}$ rounded up at $54$ places per term. Subtract at the endpoints in \DHLdef{def:finite_score_exterior_intervals}, multiply by $q_JS_J/s_{Jd}$ and round each product up at $54$ places as in \DLT{finite_score_contribution_before_projection}. The ceilings for $d=0,1,2,3$ in units of $10^{-17}$ are
\[
 537769788332922,\quad3561575683382,\quad5228924070504,\quad405402925362.
\]
With $b_{2,\eta}$ the first ceiling is $538391883671363$. The other three are unchanged. Summing before the final rounding by column gives
\[
 10^{17}R\ge27653495596502871,\qquad 10^{17}C\le546965691012169.
\]
Adding the floor $71944903690650309$ for $10^{17}m_*$ to the first integer and subtracting the second proves the claim.
\end{proof}

\begin{lemma}[Finite comparison through shift $260$]\label{lem:extended_shift_finite_comparison}
One has $P_{260}\ge.99618830516356555$ and $L_{260}\le.03035282643797073$.
\end{lemma}
\begin{proof}
Recompute $F_J$, $H_i$ and $U_i$ with \DHLdef{def:extended_shift_selections}. For $X_i^-,X_i^+$ round each new $q_JF_J$ down and up, respectively, at $26$ places. For $Y_i^-$ round each $q_J/F_J$ down at $26$ places. Use the two lower differences in \DLT{numerical_bounds_recovered_contributions} with the predecessors in \DHLdef{def:extended_shifts_longer_list}. The appended masses are unchanged, since the shifts and $z_i$ are unchanged from \DLT{intermediate_shifts}. All $1523$ rows have $H_i>0$ and $0\le g_i<.779U_i$ after rounding each product down at $27$ places. Summing $\lfloor10^{21}E_i\rfloor$ over consecutive ranges starting at $5646$ gives
\[
\begin{array}{r|r@{\qquad}r|r}
\text{last degree}&\text{sum}&\text{last degree}&\text{sum}\\ \hline
6299&805072125130251&6899&1648032729693118745\\
6499&15576937950901201&7099&3213393118749407009\\
6699&86542365962612184&7168&709618977674279259
\end{array}
\]
Thus
\[
\begin{aligned}
 10^{17}P_{260}&\ge99051433596141011+\lfloor5673969202155448649/10^4\rfloor\\
 &=99618830516356555,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:extended_shifts_short_and_exterior_sums} and the sum of the six integer contributions, and the second evaluates the floor. Subtraction from $10^{17}G\le102654113160153628$ in \DLT{finite_score_mass_check} gives the loss bound.
\end{proof}

\begin{definition}[At most two large prime factors]\label{def:cutoff_for_two_large_prime_factors}
Set $\theta:=.0849$ and $h_y:=(y-3\theta)_+$. In $D_\eta(y)$ of \DHLdef{def:extended_exterior_charge_restricted_divisor_set} retain the $d$ with at most two prime factors above $x^\theta$. Denote this set by $D^\circ(y)$ and put $A(y):=h_y^4(5\theta+2h_y)/(720\theta^3(\theta+h_y))$.
\end{definition}

\begin{lemma}[Cost of the restriction]\label{lem:large_prime_cutoff_cost_of_restriction}
For $0\le y\le.344$ we have $H_{D_\eta(y)}-H_{D^\circ(y)}\le B_x^*(A(y)+o(1))$ uniformly.
\end{lemma}
\begin{proof}
Write $u_p:=\log p/\log x$. For each excluded divisor mark three distinct prime factors above $x^\theta$. Each unordered triple has six orderings. For $v:=u_p+u_q+u_r$ the remaining cofactor belongs to $D(y-v)$. Multiplicativity of $\varphi$ on coprime factors gives the upper bound
\[
 \frac16\sum_{p,q,r>x^\theta,\ v\le y}
 \frac{H_{D(y-v)}}{B_x^*(p-1)(q-1)(r-1)}
\]
for the normalized difference, since dropping distinctness, coprimality and the upper prime cutoff only adds nonnegative terms.

On $[\theta,.344]$ the sum of $1/(p-1)$ over $\theta<u_p\le a$ is $\log(a/\theta)+O(1/\log x)$ uniformly in $a$. Indeed, subtract the endpoint estimates in the proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average} at $x^\theta,x^a$, then sum by parts with $1/u$. The total mass is bounded. Thus Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} replaces the normalized numerator by $y-v$ with total error $o(1)$. Apply the reciprocal estimate successively to the three variables with the function $(y-v)_+$. Its variation in each variable is bounded uniformly. Up to $o(1)$ the resulting bound is one sixth of the integral of
\[
 \frac{h_y-S}{(\theta+s_1)(\theta+s_2)(\theta+s_3)},\qquad S:=s_1+s_2+s_3,
\]
over $s_i\ge0$, $S\le h_y$, after subtracting $\theta$ from each prime size.

On this simplex,
\[
 \frac{1}{\prod_i(\theta+s_i)}\le \frac{1}{\theta^2(\theta+S)}
 \le \frac{1}{\theta^3}(1-S/(\theta+h_y)),
\]
where the first step drops the higher products in the denominator and the second uses $S\le h_y$ in $\theta/(\theta+S)=1-S/(\theta+S)$. The volume below $S=w$ is $w^3/6$. Integrating with density $w^2/2$ gives $h_y^4/24$ for $h_y-S$ and $h_y^5/40$ for $S(h_y-S)$. The bound is therefore
\[
 \frac{1}{6\theta^3}(h_y^4/24-h_y^5/(40(\theta+h_y)))=A(y).
\]
\end{proof}

\begin{definition}[Two exterior prices]\label{def:large_prime_cutoff_two_exterior_prices}
For $\delta\in\{0,1\}$ define $b^{(\delta)}(y):=b_{12,\eta}(y)-\delta A(y)$. Write $D^{(0)}(y):=D_\eta(y)$ and $D^{(1)}(y):=D^\circ(y)$.
\end{definition}

\begin{lemma}[Exterior diagonal]\label{lem:large_prime_cutoff_exterior_diagonal}
At each exterior level $y$ and for $D:=D^{(\delta)}(y)$ we have $b^{(\delta)}(y)\ge b_{2,\eta}(y)>0$ and $B_x^*Q(D,D)\le1/b^{(\delta)}(y)+o(1)$.
\end{lemma}
\begin{proof}
Write $s:=(y/\eta-1)_+$. The first pair of terms in the proof of Lemma~\ref{lem:extended_shifts_exterior_denominator} gives $b_{12,\eta}(y)-b_{2,\eta}(y)\ge\eta s^3(1/6-s/12)\ge\eta s^3/8$ since $s<1/2$. As $3\theta>\eta$,
\[
 A(y)\le h_y^4/(144\theta^3)\le .0893(\eta s)^3/(144\theta^3)\le\eta s^3/8,
\]
where the first step drops the subtracted term of Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction}, the second uses $h_y\le\min(.0893,\eta s)$, and the third uses $.0893\eta^2<18\theta^3$. Positivity follows from Lemma~\ref{lem:extended_shifts_exterior_denominator}. The sets are nonempty and divisor-closed. Lemmas~\ref{lem:extended_charge_diagonal_at_cutoff} and~\ref{lem:restricted_diagonal_common_divisor_sum} give $H_{D_\eta(y)}/B_x^*=b_{*,\eta}(y)+o(1)$. Subtract the loss of Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction} for $\delta=1$ and use $b_{*,\eta}\ge b_{12,\eta}$. Invert the lower bound on $H_D/B_x^*$ by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}.
\end{proof}

\begin{definition}[Six intermediate tests]\label{def:large_prime_cutoff_six_intermediate_tests}
Before each row of \DHLdef{def:six_further_shifts} insert a row with $b$ increased by $.0025$, $u:=(1-b)/2$ and $t$ unchanged. Give the inserted rows, in order, indices $164,182,199,216,233,251$.
\end{definition}

\begin{definition}[Intermediate coefficients]\label{def:large_prime_cutoff_intermediate_coefficients}
Use Definitions~\ref{def:extended_shifts_retained_factorizations}--\ref{def:extended_shifts_counts} with $k<\lfloor200b\rfloor$ for the pairs. Use Definitions~\ref{def:extended_shifts_cell_mass_bound}--\ref{def:extended_shifts_six_multipliers} with $N:=400$ to select the new coefficients. Keep the original six multipliers unchanged.
\end{definition}

\begin{lemma}[Support and coefficients]\label{lem:large_prime_cutoff_support_and_coefficients}
Each counted pair determines a distinct partition with two singleton blocks. For the new tests $10^5\|c\|_\infty\le149133$.
\end{lemma}
\begin{proof}
A counted pair has both coordinates below $2b$. Their sum is less than $(t+\lfloor200b\rfloor)/100\le.39<u$. Hence the complementary block has size above $1-u$. It determines the two singletons uniquely, and each block of size below $2b$ must be a singleton by retention.

The quadratic of Lemma~\ref{lem:extended_shifts_coefficients} is strictly convex also at the finer mesh. For each $p,l$ enumerate the nondecreasing tuples with $a_1\ge400b$ and sum $400-l$. Test the subsets omitting the last coordinate at $(pa_i+l)/(400p)$. On retention accumulate $m_a$, $m_av_a$ and $m_av_av_a^{\mathsf T}$ as in \DHLdef{def:extended_shifts_coefficient_selection}. Eliminate in the order and with the pivots of Lemma~\ref{lem:extended_shifts_coefficients}. Back substitution and rounding give the integers below, where $j$ indexes all entries starting at one.
\[
\begin{array}{r|r|r|r|r}
n&\dim x&\sum_a m_a&10^5\|c\|_\infty&10^5\sum_j jc_j\\ \hline
164&85&28083222076175110&149133&353631635\\
182&91&29978424915604402&134630&387716111\\
199&80&32066726696007283&111417&262091993\\
216&86&34377951375228424&97478&286369703\\
233&79&36948638229452199&97112&226099360\\
251&80&39823619676258444&97172&229444094
\end{array}
\]
\end{proof}

\begin{lemma}[Averaged density]\label{lem:large_prime_cutoff_averaged_density}
The ordered mass of a cell in \DHLdef{def:extended_shifts_cell_mass_bound} is at most $w'_a:=(NV_{pl}/d_a)\prod_i (p(a_i+1)-l)/(pa_i(a_i+1))$.
\end{lemma}
\begin{proof}
On the unordered slice write $\xi_i:=N\alpha_i-a_i$ with $\sum_i\xi_i=l$. The chord bound is
\[
 \frac{1}{a_i+\xi_i}\le\frac{1+(1-\xi_i)/a_i}{a_i+1}.
\]
For $r$ distinct indices the mean of the product of $1-\xi_i$ is at most $(1-l/p)^r$. Indeed these variables are exchangeable with sum $p-l$, so the pair averaging argument of \DLT{integrated_cell_bound} applies. Expand the product of the chords. All coefficients in the variables $1-\xi_i$ are nonnegative, so replacing each by $1-l/p$ bounds the mean above. Multiply by $NV_{pl}$ and divide by $d_a$ since the density is symmetric within ties.
\end{proof}

\begin{definition}[Norm ceilings]\label{def:large_prime_cutoff_norm_ceilings}
In increasing order of the twelve indices above $155$, use the following values of $10^6\nu_n^\circ$.
\[
\begin{array}{rrrrrr}
1621126&1641653&1690379&1715791&1795191&1823012\\
1885075&1917704&1984013&2018004&2105020&2145009
\end{array}
\]
\end{definition}

\begin{lemma}[Twelve norm bounds]\label{lem:large_prime_cutoff_twelve_norm_bounds}
For each of these tests $1+\sum_{p\ge2}\|\psi_n\|_{L^2(\mu_p)}^2\le\nu_n^\circ$.
\end{lemma}
\begin{proof}
Use the enumeration and the two endpoints of Lemma~\ref{lem:extended_shifts_six_norm_bounds} with the indicated pair ranges. For the original six rows take the meshes for $p=2,\ldots,11$ to be
\[
 4000,4000,2000,1000,400,400,200,200,200,200.
\]
For the inserted rows take $4000,4000,2400,800$ and then $400$ throughout. Every mesh is a multiple of $100$ with $Nb$ integral. Omit $pb\ge1$. For $p=2,3$ use $w'_a$ from Lemma~\ref{lem:large_prime_cutoff_averaged_density}, and otherwise use $w_a$ from \DHLdef{def:extended_shifts_cell_mass_bound}. Multiply the mass bound by the square of the larger absolute endpoint, with the following refinement.

For $p=4,l=2$, use the eight equal regions of \DLT{factorization_weights_squared_norms}. For each pair containing the first index, the sign of $\xi_1+\xi_j-1$ selects the lower or upper unit interval of the pair sum in mesh units. The complementary sum uses the opposite sign. Singletons already have unit intervals. Since $Nu$ and $N/100$ are integers, all bins and all retention tests are constant off the boundaries of each region. Take the mean of the eight squared values, counting a discarded region as zero, before multiplying by $w_a$. This is valid on the unordered slice by the pointwise density bound in \DLT{factorization_weights_squared_norms}. The sum over all regions is invariant under permutations within ties, which justifies the division by $d_a$ for the full cell.

Round the resulting contribution up once per cell in units of $10^{-17}$. Write $T_4$ for the sum at $p=4$ and $T$ for the sum over all composite orders. The enumeration gives
\[
\begin{array}{r|rr|r}
n&T_4&T&10^6\nu_n^\circ\\ \hline
164&5724971152531120&62112587285520253&1621126\\
175&6480056054274872&64165241948164141&1641653\\
182&7102071815450940&69037862127129919&1690379\\
192&7731175787540588&71579000684163724&1715791\\
199&9640626560602949&79519043329087893&1795191\\
209&10604401362912424&82301140827313857&1823012\\
216&11627059157802349&88507412834691471&1885075\\
227&12358890451440628&91770335910196362&1917704\\
233&13766238524136836&98401217326003021&1984013\\
244&14669050621462820&101800385034845879&2018004\\
251&16146199792578639&110501930432076022&2105020\\
260&16870985524372904&114500840516626130&2145009
\end{array}
\]
Adding the prime atom gives the upper bound $1+10^{-17}T$. Rounding up to six places gives $10^6\nu_n^\circ=10^6+\lceil T/10^{11}\rceil$.
\end{proof}

\begin{lemma}[Degrees of the charged divisors]\label{lem:large_prime_cutoff_degrees_of_charged_divisors}
For the cutoffs of \DHLdef{def:extended_shift_selections}, $p_{Jj0}<i\le8192$ implies $z_{ij}\le3090361/10240000<.3018$.
\end{lemma}
\begin{proof}
Taking the maximum of $b_{Jr}$ in each column of case $2$ gives
\[
 (7168,7168,7168,6932,6932,6932,6918,6918).
\]
In \DHLdef{def:finite_score_exterior_intervals} the minimum over $J$ commutes with both clippings and the minimum over $r$. Subtract the displayed maxima from $T_{rj0}$ before taking the minimum in $r$. Clipping gives the minima of $p_{Jj0}$ in order of $j$,
\[
 (7497,7497,7497,7497,7497,7496,7487,7251,6918).
\]
The exterior branches of \DHLdef{def:finite_score_levels} decrease in $i$. Evaluate each at one above the corresponding minimum. The maximum occurs at $j=5$, $i=7497$ and equals $.30179306640625$.
\end{proof}

\begin{lemma}[Two marked primes]\label{lem:large_prime_cutoff_two_marked_primes}
On the listed rough supports at scale $x$, the $D^\circ(y)$ divisor sum involves only $1$, primes and products of two distinct primes.
\end{lemma}
\begin{proof}
Let $\lambda:=\lambda_{D^\circ(y)}$ as in \DHLdef{def:restricted_diagonal_divisor_weights}. A nonzero coefficient requires the divisor to divide an element of $D^\circ(y)$ and hence to belong to it. Let $\Psi$ be one of the thirty tests of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} or the twelve tests of Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds}, evaluated on the ordered logarithmic prime sizes of $m$. On its nonzero support each prime factor of $m$ is at least $m^{.085}$ by the respective cutoffs. In particular for $m\ge x/2$ and sufficiently large $x$ this exceeds $x^\theta$. For $y:=z_{ij}$ with $p_{Jj0}<i$ one therefore has
\[
 \Psi(m)\sum_{d\mid m}\lambda(d)
 =\Psi(m)(1+\sum_{p\mid m}\lambda(p)+\sum_{p<q,\ pq\mid m}\lambda(pq)),
\]
where $p,q$ are primes. Indeed $\lambda(1)=1$ by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}, and the supported divisors are squarefree. For $D_\eta(y)$ alone the same reasoning with Lemma~\ref{lem:large_prime_cutoff_degrees_of_charged_divisors} excludes four factors since $4\theta>.3018$. The restriction excludes the three-factor term as well. This calculation concerns the listed tests and the ordinary exterior divisors only.
\end{proof}

\begin{definition}[Length and price multipliers]\label{def:large_prime_cutoff_length_and_price_multipliers}
Take $(l_J,k_J)$ from the first triple $(d,l_J,k_J)$ with $d\ge b_{J0}$ in the following order, continuing in \DHLdef{def:large_prime_cutoff_remaining_multipliers}.
\[
\begin{array}{rrrr}
(6359,989,1000)&(6469,984,1000)&(6549,1013,1086)&(6609,1017,1024)\\
(6659,976,992)&(6699,1016,970)&(6719,1032,997)&(6789,991,1016)
\end{array}
\]
\end{definition}

\begin{definition}[Remaining multipliers]\label{def:large_prime_cutoff_remaining_multipliers}
Continue the triples in the order
\[
\begin{array}{rrrr}
(6839,996,1016)&(6900,991,1019)&(6959,994,1024)&(7019,979,1026)\\
(7069,995,1019)&(7119,977,1009)&(7167,1006,1010)&(7168,984,1048).
\end{array}
\]
\end{definition}

\begin{definition}[Revised selections]\label{def:large_prime_cutoff_selections}
After \DHLdef{def:extended_shift_selections} put $q'_J:=10^{-14}\lfloor10^{14}q_Jl_J/1000\rfloor$. Take $s'_{J0}:=\min(k_Js_{J0},4000000s_{J1})$ and $s'_{Jd}:=1000s_{Jd}$ for $1\le d\le3$. Suppress primes.
\end{definition}

\begin{definition}[Two charges]\label{def:large_prime_cutoff_two_charges}
For $\delta\in\{0,1\}$ use \DHLdef{def:finite_score_exterior_charge} with $c_{ij0}:=1/b^{(\delta)}(z_{ij})$ and the revised selections. Denote the charge by $C_\delta$ and set $P_{\delta,*}:=m_*+R-C_\delta$.
\end{definition}

\begin{lemma}[Cost at the revised prices]\label{lem:large_prime_cutoff_cost_at_prices}
We have $10^{17}P_{0,*}\ge99049556912569569$ and $10^{17}P_{1,*}\ge99049545437471322$.
\end{lemma}
\begin{proof}
In units of $10^{-14}$ the $778$ lengths sum to $377501907034591274435$ and their minimum is $5276$. Each price is positive. The three successive price ratios are at most $4000,2,100$ by the minimum in \DHLdef{def:large_prime_cutoff_selections} and the common scaling in the last three columns. Recompute $S_J,F_J$ with these prices. In each group add the lengths at the old cutoffs and sum down from the largest degree. Rounding the terms of \DHLdef{def:finite_score_short_contribution} down at $54$ places gives group floors at scale $10^{17}$ of
\[
\begin{array}{rrrr}
27267273501251245&293201826820111&61246398237885&8097004122959\\
245745193043&1942253543&11485792770018&4685021785934.
\end{array}
\]
Compute the exterior prefixes and products with upward rounding at $54$ places as in Lemma~\ref{lem:extended_shifts_short_and_exterior_sums}. At scale $10^{17}$ the column zero ceilings for $\delta=0,1$ are $532294554454086$ and $532306029552333$. The other three column ceilings are $3599129193672,5281107859597,409219008129$ for both choices. Summing before rounding by group or column gives
\[
 10^{17}R\ge27646237232434742,\qquad
 10^{17}(C_0,C_1)\le(541584010515482,541595485613729)
\]
componentwise. Add $71944903690650309$ for the floor of $10^{17}m_*$ and subtract the respective ceilings.
\end{proof}

\subsection{Projection at the additional positions}\label{subsec:additional_projection_positions}

\begin{definition}[Listed positions]\label{def:large_prime_cutoff_listed_positions}
Use the first $29$ distinct positions through $157$ of \DLT{short_group_projection_range_of_listed_test} with their retained norm ceilings. Follow them by the twelve indices of Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds} with their new ceilings. Write $\nu(m)$ for the ceiling at position $m$.
\end{definition}

\begin{lemma}[Range of the new tests]\label{lem:large_prime_cutoff_range_of_tests}
Each listed position $m$ satisfies $n_k\ge m$ for $\lfloor2000u\rfloor\le k<1000$ with the bands of \DHLdef{def:extended_shifts_band_assignment}.
\end{lemma}
\begin{proof}
For the original rows apply Lemma~\ref{lem:extended_shifts_band_range}. For the six inserted rows the lower indices are $887,892,897,902,907,912$. At these indices the minimum in \DHLdef{def:extended_shifts_band_assignment} equals $a_k$ and gives $164,182,199,216,233,251$, respectively. The claim follows by monotonicity.
\end{proof}

\begin{definition}[Product masses on all eight groups]\label{def:large_prime_cutoff_group_masses}
For $.281<z\le.4149$ use Definitions~\ref{def:cell_integration_signed_bounds} and~\ref{def:integration_cell_weight} with the same formulas. Assign each eligible cell of \DHLdef{def:cell_integration_product_cells} to the largest $k:=\lfloor2000c_A\rfloor$ over its eligible blocks.
\end{definition}

\begin{definition}[Rounding by band]\label{def:large_prime_cutoff_rounding_by_band}
Use the bands of \DHLdef{def:extended_shifts_band_assignment}. Define $M_N^\circ(z)$ by adding the bounds of Lemmas~\ref{lem:cell_integration_two_factors} and~\ref{lem:integrated_cell_bound} for $n_k\ge N$, rounding down at $27$ places for each pair $(p,k)$ before summing.
\end{definition}

\begin{lemma}[Mass bound]\label{lem:large_prime_cutoff_mass_bound}
At every active level and $N\ge161$, $0\le z_a M_N^\circ(z_a)<.221$. The mass is a lower bound on the integral of $L_{z_a}^2$ on the assigned union.
\end{lemma}
\begin{proof}
\DHLdef{def:finite_score_levels} gives $.281<z_a\le.4149$. For $p=2$ both coordinates exceed this upper endpoint and \DLT{cell_integration_two_factors} applies. For $p\ge3$ the bounds of \DLT{cell_integration_rational_bounds} hold for all arguments. In the proof of \DLT{integrated_cell_bound} the empty and full blocks still give $z_a$ and zero, respectively. The same argument therefore applies down to $.281$. Monotonicity in Lemma~\ref{lem:extended_shifts_band_range} makes the least shift of a block the shift at its first band. Maximizing the index gives this maximum shift even at ties and assigns the cell once.

The bands with shift at least $161$ are exactly $886\le k\le999$. Enumerate the cells as in \DLT{nine_factor_comparison_numerical_product_masses}. For $p=3,\ldots,9$ the respective counts with assigned index at least $886$ are
\[
 50501,\ 5939038,\ 27297454,\ 17037778,\ 29679592,\ 46498980,\ 23809428.
\]
For each $p,k$ sum the triples of squared endpoints and their product with weights $A_a$ as in \DLT{nine_factor_comparison_numerical_product_masses}. Use the interval starting at $\lfloor pNz_a\rfloor/(pN)$, here writing $N$ for the cell mesh only. Evaluate the squared affine function by the three weights in that lemma, divide by $z_a^2$ and round down. Add the separately rounded two-factor terms and sum in decreasing $k$. At degree $7168$ of group zero the floors of $10^{13}M_N^\circ(z_a)$ at shifts $161,260,264,552$ are
\[
 6105939338474,\qquad5010697436569,\qquad4222276827372,\qquad20000005000.
\]
At shift $161$ take the ceiling of $10^8\max_i z_a M_{161}^\circ(z_a)$ for each $r$. The values for $r=0$ through $7$ are
\[
\begin{array}{rrrr}
20967796&21004671&21004671&20866229\\
20866229&20866229&22022933&22022933.
\end{array}
\]
Larger shifts only remove nonnegative terms.
\end{proof}

\begin{definition}[Projection positions]\label{def:large_prime_cutoff_projection_positions}
Use $\lambda=1$ in \DHLdef{def:short_group_projection_permitted_degrees} and either $\rho$ in \DHLdef{def:short_group_projection_sets}. In every group take the first $29$ positions of \DHLdef{def:large_prime_cutoff_listed_positions}, then all distinct $n_k$ for $886\le k\le999$ in increasing order.
\end{definition}

\begin{definition}[Available coefficients]\label{def:large_prime_cutoff_available_coefficients}
For $N\le260$ take the least listed $m\ge N$ and set $C_a^\circ(N):=1/(\nu(m)z_a^2)-1/z_a$. For $N\ge161$ write $M:=M_N^\circ(z_a)$ and $D_a^\circ(N):=M/(1-z_a M)$.
\end{definition}

\begin{definition}[Joint recovery]\label{def:large_prime_cutoff_joint_recovery}
Take $K_{aN}$ to be the largest available coefficient in \DHLdef{def:large_prime_cutoff_available_coefficients}, preferring the listed test at equality. Form $g_a,E_a$ by \DHLdef{def:short_group_projection_rounded_recovery}. Set $P^\circ_{\delta,\rho}:=P_{\delta,*}+\sum_a E_a$ and $L^\circ_{\delta,\rho}:=G-P^\circ_{\delta,\rho}$.
\end{definition}

\begin{lemma}[Choice at each position]\label{lem:large_prime_cutoff_choice_at_each_position}
For every row $0\le g_a\le\sum_N K_{aN}\Delta_{aN}$. Where both tests are available, the product test wins exactly when $z_a(M+\nu(m))>1$.
\end{lemma}
\begin{proof}
Every listed position above $157$ occurs among the $96$ distinct later shifts by Lemmas~\ref{lem:extended_shifts_band_range} and~\ref{lem:large_prime_cutoff_range_of_tests}. The sets are nested and contain $A_a$ by Lemmas~\ref{lem:short_group_projection_degree_inequalities}--\ref{lem:short_group_projection_support_and_nesting}. The endpoint inequalities remain monotone through $552$ since $\sigma_N$ decreases. Thus $S_{aN}\subseteq S_{a,m}$ for the listed choice. Each projection increment is counted once. Even for overlapping test supports, its coefficient is the larger of the two available values and never their sum.

The listed coefficients are positive by $2.145009\cdot.4149<1$. For the other coefficients apply Lemma~\ref{lem:large_prime_cutoff_mass_bound}. On the common range,
\[
 D_a^\circ(N)-C_a^\circ(N)=\frac{z_a(M+\nu(m))-1}{\nu(m)z_a^2(1-z_a M)}.
\]
This proves the selection rule. The increments in \DHLdef{def:short_group_projection_increments} are nonnegative by \DLT{short_group_projection_orthogonality_within_row}. Apply the lower differences of \DLT{short_group_projection_lower_differences} with these predecessors. All rounded lower masses on nonempty sets are positive by Lemma~\ref{lem:large_prime_cutoff_cost_at_prices}. Multiplication by the chosen coefficient and rounding down prove the bounds.
\end{proof}

\begin{lemma}[Joint sums]\label{lem:large_prime_cutoff_joint_sums}
Every active row has $g_a<.814U_a$. At $\rho=0,1$ the sums of $\lfloor10^{21}E_a\rfloor$ are $6048920220907374168$ and $5833546399589553147$, respectively.
\end{lemma}
\begin{proof}
Use the $10976$ rows and last degrees of \DLT{finite_comparisons_sums_by_group}. Form the two downward sums at $b_{Jr}$ for $q_J$ and $10^{-26}\lfloor10^{26}q_J/F_J\rfloor$. At each of the $125$ positions enter $q_JF_J$ rounded down and up at $26$ places at the smaller of the last active degree and $f_{Jr}+N$. For $\rho=1$ take also the minimum with $D_j(N)-p_{Jj0}$ for each applicable $j$ of \DHLdef{def:short_group_projection_sets}. Sum downwards to obtain $X^-_{aN},X^+_{aN}$.

In group zero the numbers of rows selecting the product test at the ten positions from $230$ through $260$ are, in order,
\[
 973,969,1018,1013,1010,1135,1132,1184,1181,1176.
\]
For each row take the positive part of each lower difference of \DLT{short_group_projection_lower_differences}, multiplying by $K_{aN}$ and rounding down at $27$ places before adding. For $r=0,1,2$ the ceiling of $10^8\max_i g_a/U_a$ is $78652849$ for either restriction. For $r=3,4,5$ the ceilings are $80788483,80788016$ in order of $\rho$, and for $r=6,7$ both equal $81382429$. Hence the denominators in $E_a$ are positive. Evaluating the rational expression in \DHLdef{def:short_group_projection_rounded_recovery} gives
\[
\begin{array}{r|rr}
 &\multicolumn{2}{c}{\sum_i\lfloor10^{21}E_{(i,r)}\rfloor}\\
 r&\rho=0&\rho=1\\ \hline
0&5771224896885969842&5560342508222263425\\
1&148027830656862806&145309943463742388\\
2&83356536483050145&81586860315647745\\
3&24067982068935125&24065315082545654\\
4&1082672092622805&1082512924373479\\
5&11913435369833&11911074810832\\
6&19394037572514375&19393054288743791\\
7&1754351712049237&1754294217425833
\end{array}
\]
Summing in $r$ proves the claim. Each $E_a$ measures the increase over the short contribution by \DLT{numerical_bounds_row_optimization}, so this sum replaces the entire earlier recovery.
\end{proof}

\begin{lemma}[Finite losses at the new positions]\label{lem:large_prime_cutoff_finite_losses_at_positions}
We have $P^\circ_{0,0}\ge.99654448934660306$ and $P^\circ_{1,0}\ge.99654437459562059$.
\end{lemma}
\begin{proof}
Write $p_{\delta,*}$ for the corresponding integer in Lemma~\ref{lem:large_prime_cutoff_cost_at_prices} and $s_\rho$ for the sum in Lemma~\ref{lem:large_prime_cutoff_joint_sums}. Then $p:=p_{\delta,*}+\lfloor s_\rho/10^4\rfloor$ bounds $10^{17}P^\circ_{\delta,\rho}$ below. By \DLT{finite_score_mass_check}, $l:=102654113160153628-p$ bounds $10^{17}L^\circ_{\delta,\rho}$ above. For the finite ratios use $D:=2654113160153627q-10^{14}l$.
\[
\begin{array}{c|rr}
 (\delta,\rho)&p&l\\ \hline
 (0,0)&99654448934660306&2999664225493322\\
 (1,0)&99654437459562059&2999675700591569\\
 (0,1)&99632911552528524&3021201607625104\\
 (1,1)&99632900077430277&3021213082723351
\end{array}
\]
\[
\begin{array}{c|rr}
 (\delta,\rho)&q&D\\ \hline
(0,0)&113019454879599&561217628155573\\
(1,0)&113019887231106&402170613121462\\
(0,1)&113830926766146&1444867662711542\\
(1,1)&113831359117653&1285820647677431
\end{array}
\]
All four differences are positive. Thus $L^\circ_{\delta,\rho}/B<q/10^{14}$ in each case. At fixed $\rho$ the cost in the score floor for removing the third marked prime is $11475098247/10^{17}$.
\end{proof}

\subsection{Inner products on ordered slices}\label{subsec:inner_products_slices}

\begin{definition}[Ordered slices]\label{def:ordered_slices}
For $s>0$ let $\mu^{[s]}$ be the sum of the measures of \DHLdef{def:factorization_weights_ordered_density} at total $s$ over all orders $p\ge2$, with mass $1/s$ at $(s)$. Write $\langle F,G\rangle_s:=\int FG\,\mathrm d\mu^{[s]}$.
\end{definition}

\begin{definition}[Subset differences]\label{def:ordered_slices_subset_differences}
For real $f\in L^2[0,s]$ put $Tf(\alpha):=\sum_A(-1)^{|A|}\int_{\alpha_A}^s f(t)\,\mathrm d t$, summing over all subsets. On any list set $U_y(\alpha):=\sum_A(-1)^{|A|}(y-\alpha_A)_+$.
\end{definition}

\begin{lemma}[Exponential products]\label{lem:ordered_slices_exponential_products}
For $a,b>0$ put $F_a(\alpha):=\prod_i(1-e^{-a\alpha_i})$. Then $\langle F_a,F_b\rangle_s=\int_0^s ab e^{-(a+b)t}\,\mathrm d t$.
\end{lemma}
\begin{proof}
Write $q(t):=(1-e^{-at})(1-e^{-bt})/t$ for $t>0$ and $q(0):=0$. The contribution of order $p$ is $q^{*p}(s)/p!$, where $*$ denotes convolution on the positive half-line. Indeed the integrand is symmetric, and the ordering selects one of $p!$ chambers. This also holds at order one. On $[0,S]$ the convolution is bounded by $\max_{[0,S]}q^p\, S^{p-1}/(p-1)!$ by the simplex volume. Thus the sum $H(s)$ is continuous.

For $c>0$ we have
\[
\begin{aligned}
 \int_0^\infty e^{-ct}q(t)\,\mathrm d t
 &=\int_0^a (1/(c+u)-1/(c+b+u))\,\mathrm d u\\
 &=\log\frac{(c+a)(c+b)}{c(c+a+b)},
\end{aligned}
\]
where the first step writes $(1-e^{-at})/t$ as the integral of $e^{-ut}$ and integrates in $t$, and the second evaluates the two logarithms. The Laplace transform of $H$ is the exponential of this transform minus one by nonnegative integration of the convolution series. Its value $ab/(c(c+a+b))$ is also the transform of the asserted integral.

For completeness, multiply the difference of the two functions of $s$ by $e^{-s}$ and push the resulting finite signed measure forward by $s\mapsto e^{-s}$. Its moments of orders $j\ge0$ vanish by the transforms at $c=j+1$. Polynomials approximate continuous functions uniformly on $[0,1]$. Indeed the Bernstein averages at mesh $1/n$ have mean argument $t$ and variance $t(1-t)/n$ by the binomial formula, so uniform continuity gives the approximation. The pushed measure thus vanishes. Continuity gives the identity at every $s>0$.
\end{proof}

\begin{lemma}[Isometry on a slice]\label{lem:ordered_slices_isometry_on_slice}
For $f,g\in L^2[0,s]$ one has $\langle Tf,Tg\rangle_s=\int_0^s f(t)g(t)\,\mathrm d t$.
\end{lemma}
\begin{proof}
For $f(t):=ae^{-at}$ the constant endpoint term cancels in the nonempty list and $Tf=F_a$ by expansion. Lemma~\ref{lem:ordered_slices_exponential_products} and bilinearity give the identity on the span for positive integer $a$. The span is dense. Indeed a continuous function divided by $e^{-t}$ is a continuous function of $e^{-t}$ on $[e^{-s},1]$ and admits uniform polynomial approximation there. Continuous functions are dense in $L^2$ on this interval of integration.

For a sequence in the span converging to $f$, the images are Cauchy in the slice norm. At each fixed list of length $p$ the formula in \DHLdef{def:ordered_slices_subset_differences} changes by at most $2^p\sqrt{s}$ times the input error in $L^2$ by Cauchy--Schwarz. Thus the pointwise limit identifies the norm limit, by taking an almost everywhere convergent subsequence. Pass to the limit in both arguments.
\end{proof}

\begin{lemma}[All short levels]\label{lem:ordered_slices_all_short_levels}
For $0<z,w\le1$ the lifts of \DHLdef{def:disjoint_shifts_lift} satisfy $\langle L_z,L_w\rangle_1=1/\max(z,w)$.
\end{lemma}
\begin{proof}
For $0\le y\le s$ we have $U_y=T{\bf1}_{[0,y]}$. Hence $\langle U_y,U_v\rangle_s=\min(y,v)$ for both levels in $[0,s]$ by Lemma~\ref{lem:ordered_slices_isometry_on_slice}. At $s=1$ divide by $zw$ since $U_z=zL_z$ and $U_w=wL_w$. In particular the squared norm is exactly $1/z$, including the prime atom and all composite orders.
\end{proof}

\begin{definition}[Marked integrals]\label{def:ordered_slices_marked_integrals}
Write $|u|:=\sum_i u_i$. For $0<c<1$ use the product measure $\mathrm d\pi_c^j(u):=\prod_{i=1}^j\mathrm d u_i/u_i$ on $(c,1]^j$. Set $J_{j,c}(y):=\int(y-|u|)_+\,\mathrm d\pi_c^j(u)/j!$. Empty lists have mass one.
\end{definition}

\begin{definition}[Marked differences]\label{def:ordered_slices_marked_differences}
For $k\ge0$ define $C_{k,c}(y)$ by summing over subsets $I$ of at most $k$ entries above $c$. With $r:=k-|I|$ each summand is $(-1)^{|I|}\int U_{y-\alpha_I-|u|}(\alpha\setminus I)\,\mathrm d\pi_c^r(u)/r!$.
\end{definition}

\begin{definition}[Common marks]\label{def:ordered_slices_common_marks}
For $0\le h\le\min(k,l)$ set $m:=k-h$, $n:=l-h$, $e:=\max(c,d)$. Define
\[
 I_h(t):=\frac{1}{h!m!n!}\int (t-|u|-|a|-|b|)_+
 \mathrm d\pi_e^h(u)\,\mathrm d\pi_c^m(a)\,\mathrm d\pi_d^n(b).
\]
\end{definition}

\begin{lemma}[Contraction of marks]\label{lem:ordered_slices_contraction_of_marks}
For $0<y,v<1/2$ and $t:=\min(y,v)$ the inner product of $C_{k,c}(y)$ and $C_{l,d}(v)$ on the unit slice is $\sum_{h=0}^{\min(k,l)} I_h(t)$.
\end{lemma}
\begin{proof}
Here $h$ counts common selected entries. To see the formula, use unordered lists with density divided by the factorial of their length. Designate the common entries by $u$, and place the remaining marks of the first and second factors in lists $a,b$, respectively. Let $A,B$ be the subsets of these lists selected from the original entries. Unselected slots are the integration variables of \DHLdef{def:ordered_slices_marked_differences}. After removal of the selected entries the residual list $\beta$ has measure $\mu^{[s]}$ with $s:=1-|u|-a_A-b_B$. Indeed each selected size $t$ contributes $\mathrm d t/t$, and the remaining coordinates sum to $s$. A residual entry always exists on nonzero terms since $y+v<1$. For residual length $p$ the multinomial count cancels the original factorial, leaving $1/(p!h!|A|!|B|!)$. Including the two integration factorials and summing over subsets of the labelled slots gives precisely the factor $1/(h!m!n!)$ in addition to $1/p!$.

Set $Y:=y-|u|-|a|$ and $V:=v-|u|-|b|$. Keep only $Y,V>0$, so $s\ge1-y-v>0$ and $s\ge\max(Y,V)$. The first lift on $\beta$ with the entries from $B$ adjoined is
\[
 \sum_{D\subseteq B}(-1)^{|D|}U_{Y-b_D}(\beta)
\]
by splitting its subsets. The second lift similarly uses $E\subseteq A$ and $V-a_E$. Their termwise inner product on $\beta$ is $(\min(Y-b_D,V-a_E))_+$ before signs, by Lemma~\ref{lem:ordered_slices_isometry_on_slice}. These expansions are absolutely integrable termwise by Cauchy--Schwarz and the same norm formula, since all mark measures are finite. Thus no interchange uses cancellation for convergence.

The value just obtained is independent of $A,B$ once $D,E$ are fixed. Summing the outer sign $(-1)^{|A|+|B|}$ over supersets cancels every term except $D$ and $E$ equal to their full lists. The two remaining signs cancel the outer sign. This gives the asserted integral, including when one list is empty.
\end{proof}

\begin{definition}[Exterior lifts]\label{def:ordered_slices_exterior_lifts}
For $.2139\le y\le.3018$ and $\delta\in\{0,1\}$ put $B_\delta(y):=b_{*,\eta}(y)-\delta J_{3,\theta}(y)$ and $V_\delta(y):=U_y-C_{1,\eta}(y)-\delta C_{3,\theta}(y)$. Set $T_\delta(y):=V_\delta(y)/B_\delta(y)$.
\end{definition}

\begin{lemma}[Exact exterior Gram matrix]\label{lem:ordered_slices_exact_exterior_gram_matrix}
For $t:=\min(y,v)$ one has $\langle V_\delta(y),V_\epsilon(v)\rangle_1=B_{\max(\delta,\epsilon)}(t)$ and $B_\delta(t)\ge b^{(\delta)}(t)>0$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:ordered_slices_contraction_of_marks} take the unmarked case $k=0$ for $U_y$. Its pairing with $C_{j,c}(v)$ gives $J_{j,c}(t)$. For two marks of type $(1,\eta)$ only full overlap contributes since $2\eta>.3018$. For two of type $(3,\theta)$ full overlap is again necessary since $4\theta>.3018$. Each such pairing therefore gives the same $J_{j,c}(t)$ as pairing with the unmarked lift. The two different types have zero inner product since $\eta+2\theta>.3018$ even at maximum overlap. Expand the two differences, using $t-J_{1,\eta}(t)=b_{*,\eta}(t)$ by integration and $\delta+\epsilon-\delta\epsilon=\max(\delta,\epsilon)$. The integral bound $J_{3,\theta}(t)\le A(t)$ is proved in Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction}. Apply Lemmas~\ref{lem:extended_shifts_exterior_denominator} and~\ref{lem:large_prime_cutoff_exterior_diagonal}, whose denominator inequalities hold on the stated interval.
\end{proof}

\begin{lemma}[Change of mixed entries]\label{lem:ordered_slices_change_of_mixed_entries}
For a listed test $\Psi$ of ceiling $\nu$, $|\langle\Psi,T_1(y)-T_0(y)\rangle_1|^2\le (\nu-1)J_{3,\theta}(y)/(B_0(y)B_1(y))$.
\end{lemma}
\begin{proof}
The squared norm of the difference is $1/B_1(y)-1/B_0(y)$ by Lemma~\ref{lem:ordered_slices_exact_exterior_gram_matrix}. At $(1)$ the only nonzero term in each marked difference has empty selected subset, giving $J_{j,c}(y)$. Hence both normalized lifts equal one there. Remove the prime atom from $\Psi$ before applying Cauchy--Schwarz. Its remaining squared norm is at most $\nu-1$ by Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:large_prime_cutoff_twelve_norm_bounds}.
\end{proof}

\begin{definition}[Divisor sums on integers]\label{def:ordered_slices_divisor_sums_on_integers}
Write $S_D(m):=\sum_{d\mid m}\lambda_D(d)$ using \DHLdef{def:restricted_diagonal_divisor_weights}. For $D=D(z)$, $0<z\le.4149$, use profile $L_z$ and mass $z$. For $D=D^{(\delta)}(y)$ use profile $T_\delta(y)$ and mass $B_\delta(y)$ as in \DHLdef{def:ordered_slices_exterior_lifts}.
\end{definition}

\begin{lemma}[Exact deleted mass]\label{lem:ordered_slices_exact_deleted_mass}
For both exterior sets $H_{D^{(\delta)}(y)}/B_x^*=B_\delta(y)+o(1)$ uniformly on the indicated interval.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:extended_charge_diagonal_at_cutoff} gives the unrestricted value. Each deleted integer contains exactly three primes above $x^\theta$, as $4\theta>.3018$. Each of these has exponent at most $.3018-2\theta<\eta$. The remaining cofactor has exponent below $\theta$, hence is automatically coprime to the three primes. Thus the ordered triple sum in Lemma~\ref{lem:large_prime_cutoff_cost_of_restriction}, with distinct primes, now gives equality. Repeated entries have normalized contribution $o(1)$ since $\sum_{p>x^\theta}1/(p-1)^2\ll x^{-\theta}$ and the other reciprocal sum is bounded. The same uniform partial summation gives exactly $J_{3,\theta}(y)+o(1)$ for the deduction.
\end{proof}

\begin{definition}[Selected prime factors]\label{def:ordered_slices_selected_prime_factors}
Fix $0<\gamma<\theta$. On squarefree $x\le m\le x^2$ with all primes above $x^\gamma$ put $u_p:=\log_x p$ for $p\mid m$. For a subset $I$ write $d_I:=\prod_{p\in I}p$, $u_I:=\sum_{p\in I}u_p$ and $r_I:=\#\{p\in I:u_p>\theta\}$.
\end{definition}

\begin{lemma}[Coefficients on rough integers]\label{lem:ordered_slices_coefficients_on_rough_integers}
On \DHLdef{def:ordered_slices_selected_prime_factors}, $S_D(m)=F((u_p)_{p\mid m})+o(1)$ uniformly for each fixed level and profile $F$ of \DHLdef{def:ordered_slices_divisor_sums_on_integers}.
\end{lemma}
\begin{proof}
Evaluate the subset formulas at $u_p$ without rescaling. There are at most $2/\gamma$ entries. For the unrestricted sum multiply by $z$. Its term for $I$ is $(-1)^{|I|}(z-u_I)_++o(1)$ by Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum}, whose proof is uniform up to $.4149$. Indeed $d_I/\varphi(d_I)=1+O_\gamma(x^{-\gamma})$. The normalized cofactor mass lost by excluding a prime dividing $d_I$ is $O(1/(p-1))$ for each such prime by removing it. This proves the assertion for $L_z$.

For the exterior sum multiply by $B_\delta(y)$ and suppose $u_I\le y$. Write $Y:=y-u_I$ and $r:=r_I\le3$. When every $u_p$ in $I$ is at most $\eta$ the term for $I$ is
\[
 (-1)^{|I|}\{Y-J_{1,\eta}(Y)-\delta J_{3-r,\theta}(Y)\}+o(1).
\]
Indeed before either exclusion the normalized cofactor mass is $Y+o(1)$ as above. A cofactor with a prime above $x^\eta$ has just one such prime, giving the first deduction by the reciprocal sum in Lemma~\ref{lem:extended_charge_diagonal_at_cutoff}. The other deletion requires exactly $3-r$ primes above $x^\theta$ in the cofactor when $r<3$. Use the calculation of Lemma~\ref{lem:ordered_slices_exact_deleted_mass} with $3-r$ variables. If $r=3$, the whole cofactor mass is removed for $\delta=1$, as $J_{0,\theta}(Y)=Y$. The two deletions are disjoint since $\eta+2\theta>.3018$. The normalization follows from Lemma~\ref{lem:ordered_slices_exact_deleted_mass}.

In the expansion of $C_{k,c}(y)$, group by the union $I$ of the selected entries and the subset in $U$. If $j$ of its entries exceed $c$, the coefficient after the sign $(-1)^{|I|}$ is
\[
 \sum_{i=0}^{\min(j,k)}\binom ji J_{k-i,c}(Y),
\]
by choosing the $i$ selected entries. For $(k,c)=(1,\eta)$ this gives $J_{1,\eta}(Y)$ if $j=0$, and $Y$ if $j=1$ since then $Y<\eta$. In the latter case the triple correction vanishes and the term cancels, as required for an excluded prime. For $(3,\theta)$ only $i=r$ can contribute since any smaller $i$ would need at least four sizes above $\theta$. Subtracting the marked differences from $U_y$ therefore gives precisely the stated coefficients. Terms with $u_I>y$ vanish on both sides.
\end{proof}

\begin{lemma}[Arithmetic Gram matrix]\label{lem:ordered_slices_arithmetic_gram_matrix}
For the two divisor sums with fixed levels and profiles $F,G$, the mean $x^{-1}\sum_{x<m\le2x,\ (m,W)=1} S_D(m)S_E(m)$ equals $(\langle F,G\rangle_1+o(1))/\log x$.
\end{lemma}
\begin{proof}
For $d\in D$, $|\lambda_D(d)|\le d/\varphi(d)$ since removing $d$ sends its multiples in $D$ to distinct members of $D$ coprime to $d$. This is $x^{o(1)}$ uniformly, since $2^{\omega(d)}\le C_\epsilon d^\epsilon$ by separating primes below $2^{1/\epsilon}$. For any pair $d,e$ the count is $x\varphi(W)/(W[d,e])+O(2^{\omega(W)})$ by inclusion and exclusion, as $([d,e],W)=1$. After normalization the error is $O(x^{2\cdot.4149-1+o(1)})$.

The main term is $B_x^* H_{D\cap E}/(H_DH_E)$ by Lemma~\ref{lem:restricted_diagonal_common_divisor_sum}. The intersection uses the smaller level and all restrictions present. For unrestricted sets the proof of Lemma~\ref{lem:restricted_diagonal_unrestricted_harmonic_sum} applies unchanged through $.4149$ since its error bound is independent of the upper endpoint. For exterior sets use Lemma~\ref{lem:ordered_slices_exact_deleted_mass}. Their limiting intersection mass gives the numerator of the normalized inner product by Lemmas~\ref{lem:ordered_slices_all_short_levels} and~\ref{lem:ordered_slices_exact_exterior_gram_matrix}. For one unrestricted level $z$ and one exterior level $y$, Lemma~\ref{lem:ordered_slices_contraction_of_marks} with $k=0$ gives $\langle U_z,V_\delta(y)\rangle_1=B_\delta(\min(z,y))$, extending $B_\delta(t):=t$ below $.2139$. This agrees with the intersection since then $t<\eta$ and $t<3\theta$. Division by the two masses proves the formula.
\end{proof}

\begin{definition}[Product tests]\label{def:ordered_slices_product_tests}
Let $\Omega_N$ be the union of the assigned cells and two-factor bands used in \DHLdef{def:large_prime_cutoff_rounding_by_band} for $n_k\ge N$. The product test at $z$ is $\mathbf1_{\Omega_N}L_z$. Use $\Psi$ from \DHLdef{def:large_prime_cutoff_listed_positions} for a listed test.
\end{definition}

\begin{definition}[One-variable averages]\label{def:ordered_slices_one_variable_averages}
Put $h_x:=(\log x)^{-1/2}$. Over $x<m\le x^{1+h_x}$ coprime to $W$ set $\mathcal A_x(f):=h_x^{-1}\sum_m f(m)/m$. For a listed or product test $R$ set $R[m]:=R((\log_m p)_{p\mid m})$ on squarefree integers, zero otherwise.
\end{definition}

\begin{definition}[Profile pairs]\label{def:ordered_slices_profile_pairs}
Pair $S_D$ with its profile $F$ in \DHLdef{def:ordered_slices_divisor_sums_on_integers} and $m\mapsto R[m]$ with $R$ for each listed or product test. Write $\|F\|_{[1]}^2:=\langle F,F\rangle_1$.
\end{definition}

\begin{lemma}[Local mixed averages]\label{lem:ordered_slices_local_mixed_averages}
For any two pairs $(f,F),(g,G)$ of \DHLdef{def:ordered_slices_profile_pairs} one has $\mathcal A_x(fg)\to\langle F,G\rangle_1$.
\end{lemma}
\begin{proof}
For two divisor sums replace the counting interval in Lemma~\ref{lem:ordered_slices_arithmetic_gram_matrix} by the logarithmically weighted interval here. Over multiples of $q$ the sum of reciprocal integers in this interval is $h_x(\log x)/q+O(1/x)$ by integral comparison. Thus the same main term holds with error $O(x^{2\cdot.4149-1+o(1)})$ after the two divisor sums and inclusion and exclusion for $W$.

All other products are supported on finitely many orders with all sizes bounded away from zero by the listed cutoffs and the positive bins of the product cells. Choose $\gamma$ smaller than these lower bounds and than $\theta$. On $[\gamma,2]$ the measure putting weight $1/p$ at $u_p:=\log_x p$ differs from $\mathrm d u/u$ on every interval by $O_\gamma(1/\log x)$ by partial summation in the proof of Lemma~\ref{lem:restricted_diagonal_prime_reciprocal_average}. At order $j$ use $j$ copies and divide by $j!$ before ordering. Repeated primes have mass $O_\gamma(x^{-\gamma})$ for $j\ge2$ by the sum of reciprocal squares. Coprimality to $W$ is automatic on these lists for large $x$.

The cut $1<\sum_i u_i\le1+h_x$ gives total mass $O_\gamma(h_x)$ by fixing all but one coordinate. Thus Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} permits replacing $S_D$ by its profile at $u$. The other factors are evaluated at $u/\sum_i u_i$. In each coordinate separately the resulting integrand including the cut is uniformly bounded and has bounded variation. Indeed finitely many linear inequalities determine the ordering, bins, subset tests, and signs of positive parts after clearing the positive total. The marked integrals $J_{j,c}$ are Lipschitz since the mark measures are finite. The grouped expansion in Lemma~\ref{lem:ordered_slices_coefficients_on_rough_integers} therefore has bounded variation on each piece. Successive one-dimensional partial summations cost $O(1/(h_x\log x))=o(1)$ after normalization.

For the continuous product measure set $s:=\sum_i u_i$ and $\alpha_i:=u_i/s$. The Jacobian $s^{j-1}$ leaves $\mathrm d s/s$ times the ordered density at total one after symmetry. At order one this gives just $\mathrm d s/s$ and the prime atom. As $s$ decreases to one the profile at $s\alpha$ tends to its value at $\alpha$ off finitely many null boundaries, and the prime value is constant near one. Bounded convergence on the retained compact sizes and $\log(1+h_x)/h_x\to1$ give the assertion.
\end{proof}

\begin{lemma}[Simultaneous local norms]\label{lem:ordered_slices_simultaneous_local_norms}
At every active $z$ the listed tests satisfy $\|\Psi\|_{[1]}^2\le\nu(m)$ and each product test $R$ satisfies $\langle L_z,R\rangle_1=\|R\|_{[1]}^2\ge M_N^\circ(z)$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:large_prime_cutoff_twelve_norm_bounds} for the first assertion. The indicator in \DHLdef{def:ordered_slices_product_tests} is idempotent. Apply Lemma~\ref{lem:large_prime_cutoff_mass_bound} for the lower bound on the assigned union. Lemmas~\ref{lem:ordered_slices_all_short_levels} and~\ref{lem:ordered_slices_local_mixed_averages} realize all these entries in the same one-variable limit. This calculation does not evaluate the mixed products with the other shifted coordinates in \DHLdef{def:signed_rows_row_identities}.
\end{proof}

\subsection{Restricted multipliers and the signed comparison}\label{subsec:restricted_multiplier_bounds}

\begin{definition}[Integer thresholds through $260$]\label{def:restricted_multipliers_integer_thresholds}
For $2\le n\le260$ put $t_n:=\max(.42,.41968+4hn)$ and let $m:=m(n)$ be the first position at least $n$ in \DHLdef{def:large_prime_cutoff_listed_positions}. Write $\Psi_m$ for its listed test and $b,u$ for the rough and bipartition cutoffs of that test.
\end{definition}

\begin{definition}[Restricted multipliers]\label{def:restricted_multipliers}
At the prime atom set $s:=0$ and $\Phi_n:=1$. On composites let $s$ be the largest smaller sum over all bipartitions and put $\Phi_n:=\Psi_m\mathbf1_{s<t_n}$. Write $\nu(m)$ for the original ceiling. The multiplier at the tie at $102$ uses row $100$.
\end{definition}

\begin{lemma}[Support of the deduction]\label{lem:restricted_multipliers_support_of_deduction}
We have $t_n\le u$. The removed squared mass is supported on $t_n\le s<u$ and Lemma~\ref{lem:ordered_slices_local_mixed_averages} includes the pairs $(\Phi_n[\cdot],\Phi_n)$.
\end{lemma}
\begin{proof}
For $n\le157$ use Lemma~\ref{lem:early_factor_tests_range_of_each_restriction}. At the twelve subsequent listed positions, $m=n_{\lfloor2000u\rfloor}$ by \DHLdef{def:extended_shifts_band_assignment} and Lemma~\ref{lem:large_prime_cutoff_range_of_tests}. In particular $n\le m\le (u-.41968)/(4h)$ and $u\ge.42$. The restriction splits $\Psi_m$ into two parts with disjoint supports. The parent is zero for $s\ge u$. On the removed part $\lfloor(s-.41968)/(4h)\rfloor\ge n$ by the actual value of $s$. No rounding of $s$ to the preceding band edge is needed. The extra cuts are finitely many linear tests on the same compact sizes, so the proof of Lemma~\ref{lem:ordered_slices_local_mixed_averages} applies.
\end{proof}

\begin{definition}[Meshes for the deduction]\label{def:restricted_multipliers_meshes_for_deduction}
Use the cells of \DLT{factorization_weights_squared_norms} for $p=2,3,4$. Set $D:=4000$, except that $D:=2000$ for $p=4$ and $m\le157$. Write $D\alpha_i=a_i+\xi_i$, $l:=\sum_i\xi_i$ and let $d_a$ be the tie factorial. Work before ordering within ties.
\end{definition}

\begin{definition}[Regions on a slice]\label{def:restricted_multipliers_regions_on_slice}
For $(p,l)=(4,2)$ take the eight regions given by the signs of $\xi_1+\xi_j-1$ for $2\le j\le4$. Otherwise take the full slice. Write $V$ for the volume of one region in the first $p-1$ fractional coordinates.
\end{definition}

\begin{lemma}[Simplex regions]\label{lem:restricted_multipliers_simplex_regions}
Every region is a simplex. On its interior $v:=10^5\Psi_m$ and all proper block floors $\lfloor D\alpha_A\rfloor$ are constant.
\end{lemma}
\begin{proof}
For $l=1$ the vertices are the coordinate vectors, and for $l=p-1$ their complements. The volume in each case is $1/(p-1)!$. At $p=4,l=2$ set $y_j:=\xi_1+\xi_j-1$ for $j=2,3,4$. Then $2\xi_1=1+\sum_j y_j$ and $2\xi_j=1+2y_j-\sum_i y_i$, summing only over the three $y$ coordinates. The bounds $0\le\xi_i\le1$ give the eight signed sums of $y$ at most one, equivalently $\sum_j|y_j|\le1$. In one octant the four vertices in $y$ are zero and the three signed coordinate vectors. Each region has volume $(2/3)/8=1/12$ by \DLT{factorization_weights_squared_norms}.

The singleton floors are $a_i$ and the complementary floors are $D-1-a_i$. At order four the pair floors are $a_i+a_j$ plus zero for $l=1$, one for $l=3$ and $\mathbf1_{\xi_i+\xi_j>1}$ for $l=2$. Complementary pairs have opposite signs. All cutoffs in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} are integral in either mesh. The twelve later tests have integral cutoffs in mesh $4000$. Sorting block sizes commutes with taking floors. Since $100$ divides $D$, all bins and all decisions for the parent multiplier are fixed.
\end{proof}

\begin{definition}[Choice of a block]\label{def:restricted_multipliers_choice_of_block}
Among nonempty proper subsets $A$ with $\lfloor D\alpha_A\rfloor<D/2$ maximize $j:=\lfloor D\alpha_A\rfloor$. Break ties by the least $\sum_{i\in A}2^{i-1}$. Write $\lambda$ for the fraction of the region where $D\alpha_A\ge Dt_n$ for this chosen $A$.
\end{definition}

\begin{lemma}[Fraction above a cut]\label{lem:restricted_multipliers_fraction_above_cut}
The chosen fraction $\lambda$ is rational and gives a lower bound for the fraction removed, wherever the parent is nonzero.
\end{lemma}
\begin{proof}
The chosen block has size below $1/2$ in the interior, so $s\ge\alpha_A$. It suffices that this one block reach $t_n$, even if another has the same floor. Evaluate $D\alpha_A$ at the vertices in Lemma~\ref{lem:restricted_multipliers_simplex_regions}, writing $c:=Dt_n$. Return one if every value is at least $c$, and zero if all values are at most $c$ with some strict inequality. Otherwise choose a smallest and a largest value $a<c<b$ and set $r:=(c-a)/(b-a)$. Split their edge at the point with value $c$.

The simplex with the maximum vertex replaced by the cut point has relative volume $r$. The one with the minimum replaced has relative volume $1-r$. Indeed they share the face joining the cut point to the other vertices, and their determinants scale by the two edge fractions. Take the weighted mean of the two recursive answers. Each child has one fewer vertex off the cutting plane. All vertices and cuts are rational, which proves the claim including cases of repeated values.
\end{proof}

\begin{definition}[Order by order deduction]\label{def:restricted_multiplier_deduction_by_order}
Let $A_{pn}$ be the sum over the regions of order $p$ with $a_1\ge Db$ of $\lambda\lfloor 10^7 D V v^2/(d_a\prod_i(a_i+1))\rfloor$. For $j=2,3,4$ put $v_{nj}:=10^9\nu(m)-\lfloor10^{-8}\sum_{p=2}^j A_{pn}\rfloor$.
\end{definition}

\begin{lemma}[Norm after the cut]\label{lem:restricted_multipliers_norm_after_cut}
For all $2\le n\le260$ and $2\le j\le4$, $\|\Phi_n\|_{[1]}^2\le 10^{-9}v_{nj}$.
\end{lemma}
\begin{proof}
The unordered density on the fractional slice is $D/\prod_i(a_i+\xi_i)$. Use $a_i+\xi_i\le a_i+1$ and the constant squared value $10^{-10}v^2$ on each region. Lemma~\ref{lem:restricted_multipliers_fraction_above_cut} gives the removed fraction from below. The actual removed integrand is symmetric within ties. Thus its ordered integral equals the full integral divided by $d_a$, even if the single block used for the lower bound depends on the ordering. Sum the bounds on the full regions and divide by $d_a$. Taking floors with this divisor included before multiplying by $\lambda$ only decreases the lower bound.

Consequently the removed integral at order $p$ is at least $10^{-17}A_{pn}$. Subtract the disjoint orders from the parent norm ceiling of Lemma~\ref{lem:ordered_slices_simultaneous_local_norms} and round the total deduction down at nine places. No estimate for the removed part of higher orders is required.
\end{proof}

\begin{lemma}[Integer norm bounds]\label{lem:restricted_multipliers_integer_norm_bounds}
All $259$ ceilings decrease for $j=4$, with $1130847700\le v_{n4}\le2142271670$.
\end{lemma}
\begin{proof}
Run through the integers $2\le n\le260$, using the first position at least $n$ in the list of \DLT{short_group_projection_range_of_listed_test} through $157$, and then the twelve positions of Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds}. For $1\le l<p$ enumerate nondecreasing bins $a_i\ge Db$ of sum $D-l$, taking each next entry through the floor of the remaining average. For the first $29$ parents use Definitions~\ref{def:factorization_weights_two_and_three_blocks} and~\ref{def:factorization_weights_multiplier} with $A_{36\mathrm b}$ and the parameters of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. For the other parents use the multipliers in Lemma~\ref{lem:large_prime_cutoff_twelve_norm_bounds}.

Form each block floor as in Lemma~\ref{lem:restricted_multipliers_simplex_regions} and take the block in \DHLdef{def:restricted_multipliers_choice_of_block}. Skip zero values and floors below $\lfloor Dt_n\rfloor$. Above this floor use $\lambda=1$. At equality use Lemma~\ref{lem:restricted_multipliers_fraction_above_cut}. For example, at order three with $l=1$ a singleton in the crossing bin has fraction $(1-Dt_n+\lfloor Dt_n\rfloor)^2$ by similarity of triangles. It suffices to accumulate the integer floors by parent, mesh, block floor and sorted vertex values of $D\alpha_A-\lfloor D\alpha_A\rfloor$ before applying the common fraction.

The results at $n=2$ and the sums of the individual integer parts are
\[
\begin{array}{c|rr}
 p&A_{p,2}&\sum_{n=2}^{260}\lfloor A_{pn}\rfloor\\ \hline
 2&23337654305005&55748932658360739\\
 3&85512541370695&21005331833938433\\
 4&72579864157183&45320603088710562
\end{array}
\]
Keep the fractions through the sum in \DHLdef{def:restricted_multiplier_deduction_by_order}. The integer outputs give
\[
\begin{array}{c|rrr}
 j&v_{2j}&\sum_n v_{nj}&\sum_n n v_{nj}\\ \hline
 2&1132428624&394627686804&57482260414241\\
 3&1131573499&394417633493&57457989631147\\
 4&1130847700&393964427456&57374201072745
\end{array}
\]
For $j=4$ the minimum and maximum occur at $2$ and $260$. The deduction is positive in all $259$ cases.
\end{proof}

\begin{definition}[Refined positions]\label{def:restricted_multipliers_refined_positions}
Use every integer from $2$ to $260$ and then the distinct $n_k>260$ of \DHLdef{def:extended_shifts_band_assignment}. For each selection use only the cutoff $f_{Jr}$ for $\lambda=1$ in \DHLdef{def:short_group_projection_permitted_degrees} and either $\rho$ in \DHLdef{def:short_group_projection_sets}. Use only this list for $\Delta_{an}$.
\end{definition}

\begin{definition}[Choice at a refined position]\label{def:restricted_multipliers_choice_at_refined_position}
At $z:=z_a$ use $10^9/(v_{n4}z^2)-1/z$ for $n\le260$. For $n\ge230$ allow $M/(1-zM)$ with $M:=M_n^{[3]}(z)$ from \DHLdef{def:boundary_cells_mass_of_extension}. Let $K_{an}$ be the larger available coefficient, taking $\Phi_n$ at equality.
\end{definition}

\begin{definition}[Refined score]\label{def:restricted_multipliers_refined_score}
Use $g_a,E_a$ of \DHLdef{def:short_group_projection_rounded_recovery} with the refined positions and coefficients. For case $4$ of \DHLdef{def:radial_masses_and_selections} set $P^{\rm r}_\rho:=m'_*+R'-C'+\sum_a E_a$ and $L^{\rm r}_\rho:=G'-P^{\rm r}_\rho$.
\end{definition}

\begin{lemma}[One contribution per increment]\label{lem:restricted_multiplier_increment_contribution}
With either choice of endpoints the $325$ positions give $0\le g_a\le\sum_n K_{an}\Delta_{an}$ on each active row.
\end{lemma}
\begin{proof}
The $66$ distinct positions above $260$ come from $934\le k\le999$ by \DHLdef{def:extended_shifts_band_assignment}. There are $259$ earlier integers. The sets are nested and contain $A_a$ by Lemmas~\ref{lem:short_group_projection_endpoint_test} and~\ref{lem:short_group_projection_support_and_nesting}, which use only the cutoffs. These agree in cases $2$ and $4$ by direct comparison of the eight cutoff entries in each of the $778$ selections. The first coefficients are positive since $2.142271670\cdot.4149<1$. The others are nonnegative with $zM<.199$ by \DLT{boundary_cells_product_denominators}.

\DLT{short_group_projection_orthogonality_within_row} applies on the refined list. Inserting an intermediate set splits the old projection difference into orthogonal differences, and the old difference is discarded. Each new difference uses just one coefficient, even at positions where the two tests have overlapping support. Apply the lower differences of \DLT{short_group_projection_lower_differences}, taking positive parts and rounding each product down. No monotonicity of the chosen coefficients is needed.
\end{proof}

\begin{lemma}[Refined radial recovery]\label{lem:restricted_multipliers_refined_radial_recovery}
In case $4$, $g_a<.816U_a$ for both endpoint choices. At $\rho=0$ the sum of recoveries exceeds $.00604195375170862630$.
\end{lemma}
\begin{proof}
Use $D_{36\mathrm d}$ and $Q_{36\mathrm d}$ of \DHLdef{def:radial_masses_and_selections}. Keep the $10976$ active rows of Lemma~\ref{lem:radial_masses_finite_score}. Accumulate the integer lengths and $\lfloor10^{26}q_J/F_J\rfloor$ downwards from $b_{Jr}$ for $H_a$ and $Y_a^-$. At each position enter $q_J F_J$ rounded down and up at $26$ places at the smaller of the last active degree and $f_{Jr}+n$. For $\rho=1$ take also the minimum with each applicable $D_j(n)-p_{Jj0}$ of \DHLdef{def:short_group_projection_sets}. Summing downwards gives the two bounds for $X_{an}$.

Use the integers of Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} for the listed choices. For $n\ge230$ accumulate the masses by exact shift as in Lemmas~\ref{lem:group_integrals_product_bounds} and~\ref{lem:boundary_cells_product_denominators}, including the cells meeting zero. At the first position take the positive part of $(z_a/(1-z_a))^2Y_a^--(z_aU_a)^2/X^-_{an}$. Thereafter replace the positive term inside this difference by $(z_aU_a)^2/X^+_{an'}$ for the immediate predecessor $n'$. Multiply by $K_{an}$, round down at $27$ places and sum for $g_a$.

Compute $c_r:=\lceil10^8\max_{a=(i,r)} g_a/U_a\rceil$ before forming $E_a$. With $s_r:=\sum_i\lfloor10^{28}E_{(i,r)}\rfloor$, the results for $\rho=0$ are
\[
\begin{array}{c|rr}
 r&c_r&s_r\\ \hline
 0&78840061&57630104130742480114541046\\
 1&78840061&1481737247924590061543464\\
 2&78840061&837593692088852970530119\\
 3&79678044&247017164382261534477809\\
 4&79678044&11206466603097545214961\\
 5&79678044&124449199220492972113\\
 6&81553833&192928032617395722568510\\
 7&81553833&18826333528364598251642
\end{array}
\]
For $\rho=1$ only $c_3,c_4,c_5$ change among the ceilings, each to $79676558$. The first group gives $s_0=55275058170472137574761663$. In order of $\rho=0,1$ the sums $s^{(\rho)}:=\sum_r s_r$ are
\[
 60419537517086263040099664,\qquad 58015589108431180805843370.
\]
Each recovery sum is at least $10^{-28}s^{(\rho)}$.
\end{proof}

\begin{lemma}[Radial deficit]\label{lem:restricted_multipliers_radial_deficit}
For the integers $d_\rho$ below, $d_\rho<10^{28}(1-P^{\rm r}_\rho)<d_\rho+60976$.
\end{lemma}
\begin{proof}
Put $d_0:=31195046828207376529909360$ and $d_1:=33598995236862458764165654$. With $a_0$ of Lemma~\ref{lem:radial_masses_short_and_exterior_terms} and $s^{(\rho)}$ of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery},
\[
 10^4(a_0-1)+s^{(\rho)}<10^{28}P^{\rm r}_\rho<10^4(a_0+4)+s^{(\rho)}+10976,
\]
where the first inequality uses the lower endpoint and the rounded recoveries, and the second uses the upper endpoint and an error below one per active row. Subtract the upper endpoint from $10^{28}$ to obtain $d_\rho$. The interval width is $5\cdot10^4+10976=60976$.
\end{proof}

\begin{definition}[Original masses at the refined positions]\label{def:refined_positions_original_masses}
With $D_{36}$ and selection $v=1$ of \DHLdef{def:boundary_cells_two_selections} put $P^{\rm o}_{\delta,\rho}:=m_*+R_1-C_{1,\delta}+\sum_a E_a$ and $L^{\rm o}_{\delta,\rho}:=G-P^{\rm o}_{\delta,\rho}$. Use \DHLdef{def:restricted_multipliers_choice_at_refined_position} on this selection.
\end{definition}

\begin{lemma}[Original mass comparison]\label{lem:restricted_multipliers_original_mass_comparison}
At the original masses $P^{\rm o}_{0,0}\ge.99658176171425342$ and $L^{\rm o}_{0,0}/B<1.12879022405921$.
\end{lemma}
\begin{proof}
Repeat the downward sums of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} with these lengths and prices. For the separate order contributions replace $v_{n4}$ by $v_{nj}$ throughout, keeping all $325$ positions. Write $c:=\lceil10^8\max_a g_a/U_a\rceil$, $s_r:=\sum_i\lfloor10^{21}E_{(i,r)}\rfloor$ and $s:=\sum_r s_r$. The factor $10^{21}$ applies here only to the final recoveries. The results are
\[
\begin{array}{cc|rrr}
 j&\rho&c&s_0&s\\ \hline
 2&0&81397120&5786405157748217157&6064704268091084159\\
 3&0&81450099&5799162593912854269&6078072202632540832\\
 4&0&81494654&5808367940721222174&6087727030738952026\\
 4&1&81494654&5589932657460706531&5864604333382985851
\end{array}
\]
For $j=4$ take $p_0:=99049403468351447$ and $p_1:=99049391845416349$ from \DLT{boundary_cells_two_ordinary_contributions}. The score in units of $10^{-17}$ is at least $p:=p_\delta+\lfloor s/10^4\rfloor$. For $\delta=\rho=0$ this gives $99658176171425342$. \DLT{finite_score_mass_check} bounds $10^{17}L^{\rm o}_{0,0}$ above by $2995936988728286$ and $10^{17}B$ below by $2654113160153627$. The integer difference for the ratio is
\[
\begin{aligned}
 &112879022405921\cdot2654113160153627-10^{14}\cdot2995936988728286\\
 &\qquad=2453595514425467>0.
\end{aligned}
\]
\end{proof}

\begin{definition}[Row images]\label{def:restricted_multipliers_row_images}
In case $4$ write $\mathcal Q^{\rm r}_\rho,\xi_a$ for \DHLdef{def:extended_shifts_signed_comparison} with \DHLdef{def:restricted_multipliers_refined_score}. Map the span of the profiles of each row isometrically and linearly into one real Hilbert space. Allow the row images to overlap.
\end{definition}

\begin{definition}[Local directions]\label{def:restricted_multipliers_local_directions}
In row $a$ let $\sigma$ be the image of $L_z$, $z:=z_a$, and $\tau$ the image of the chosen $\Phi_n$ or $R$ of \DHLdef{def:boundary_cells_tests_on_enlarged_union}. Put $m:=\langle\sigma,\tau\rangle$. For $\Phi_n$ set $\nu:=10^{-9}v_{n4}$, $w_{an}:=\tau/(\nu z)-\sigma$ and $h_{an}:=(1/z-m)/(\nu z)$.
\end{definition}

\begin{definition}[Product directions]\label{def:restricted_multipliers_product_directions}
For $R$ take $M$ of \DHLdef{def:restricted_multipliers_choice_at_refined_position} and put $w_{an}:=(zM\sigma-\tau)/(1-zM)$ and $h_{an}:=m/(1-zM)$. Use \DHLdef{def:signed_rows_row_vectors} for $Z_{an},Z_a,Z$ in both cases.
\end{definition}

\begin{lemma}[Local contribution]\label{lem:restricted_multipliers_local_contribution}
For every chosen direction, $2h_{an}-\|w_{an}\|^2\ge K_{an}$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:ordered_slices_all_short_levels} gives $\|\sigma\|^2=1/z$. For a listed choice,
\[
 2h_{an}-\|w_{an}\|^2=2/(\nu z^2)-\|\tau\|^2/(\nu z)^2-1/z\ge 1/(\nu z^2)-1/z,
\]
where the equality follows by cancellation of the two mixed terms and the inequality follows from Lemma~\ref{lem:restricted_multipliers_norm_after_cut}. For a product choice $\|\tau\|^2=m$ by \DLT{boundary_cells_one_variable_limits}. Now
\[
 2h_{an}-\|w_{an}\|^2=(m-zM^2)/(1-zM)^2\ge M/(1-zM),
\]
where the equality follows by expansion and the inequality follows from $m\ge M$ in the same lemma. In each case the right side is the selected coefficient.
\end{proof}

\begin{definition}[Signed remainder]\label{def:restricted_multipliers_signed_remainder}
Use the inner product of \DHLdef{def:signed_rows_quadratic_expression} and put $e_{an}:=\langle W,Z_{an}\rangle-\xi_a^2\Delta_{an}h_{an}$. Define $\mathcal R_\rho(W):=2\sum_{a,n}e_{an}-2\sum_{a<b}\langle Z_a,Z_b\rangle$.
\end{definition}

\begin{lemma}[Signed square]\label{lem:restricted_multipliers_signed_square}
For all $W$, $\mathcal Q^{\rm r}_\rho(W)\ge P^{\rm r}_\rho+\mathcal R_\rho(W)+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The denominators defining $\xi_a$ are positive by Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery}. In the notation of \DHLdef{def:restricted_multipliers_refined_score},
\[
 \mathcal Q^{\rm r}_\rho(W)-P^{\rm r}_\rho=\|W\|^2-\sum_a\xi_a^2g_a
\]
by the maximizing value in \DLT{numerical_bounds_row_optimization}. In a single row the increments are orthogonal in the variable $J$ by \DLT{short_group_projection_orthogonality_within_row}. Thus
\[
\begin{aligned}
 2\langle W,Z_a\rangle-\|Z_a\|^2
 &=2\sum_n e_{an}+\xi_a^2\sum_n\Delta_{an}(2h_{an}-\|w_{an}\|^2)\\
 &\ge 2\sum_n e_{an}+\xi_a^2\sum_n\Delta_{an}K_{an}\\
 &\ge 2\sum_n e_{an}+\xi_a^2g_a,
\end{aligned}
\]
where the first step uses the orthogonal increments of \DLT{short_group_projection_orthogonality_within_row}, the second uses Lemma~\ref{lem:restricted_multipliers_local_contribution} and the third uses Lemma~\ref{lem:restricted_multiplier_increment_contribution}. Sum over $a$ and expand $\|W-Z\|^2$. All terms between distinct rows remain in $\mathcal R_\rho(W)$.
\end{proof}

\begin{definition}[Refined tests at the revised prices]\label{def:restricted_multipliers_refined_tests_at_prices}
Take $v=1$ of \DHLdef{def:masses_two_choices_of_lengths_and_prices} and the $325$ positions of \DHLdef{def:restricted_multipliers_refined_positions}. Recompute the increments and recoveries at these lengths and prices. Put $P^\#_{\delta\rho}:=A_{1,\delta}+\sum_a E_a$ and $L^\#_{\delta\rho}:=G'-P^\#_{\delta\rho}$ for $\delta,\rho\in\{0,1\}$.
\end{definition}

\begin{lemma}[Recovery at the revised prices]\label{lem:restricted_multipliers_recovery_at_prices}
We have $g_a<.816U_a$ in every active row and $\sum_a E_a>.00604230215247753556$ at $\rho=0$.
\end{lemma}
\begin{proof}
Use the lengths of \DHLdef{def:masses_length_multipliers} and update the three secondary prices in order as in \DHLdef{def:masses_ordered_prices}. The sum of the new integer lengths is $295691076818073225900$ and the minimum is $5345$. All sets of indices are unchanged since the cutoffs are fixed and the lengths are positive. \DLT{masses_selection_bounds} supplies the bounds on the prices. In particular the positions, the ceilings of Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} and the masses $M_n^{[3]}(z_a)$ are the same for both price choices.

For each $J$ form the new $F_J$ before rounding $q_J F_J$ and $q_J/F_J$. Repeat the downward sums of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} with the new $U_a:=H_a/(1-z_a)$ throughout. With $c_r$ and $s_r$ as in that lemma the entries for the two endpoints are
\[
\begin{array}{c|rr|rr}
 r&c_r(0)&c_r(1)&s_r(0)&s_r(1)\\ \hline
0&78842083&78842083&57633962284185562041828772&55272588749979974934659951\\
1&78842083&78842083&1481768560573191900621112&1452227935869371380087925\\
2&78842083&78842083&837369170448018674480309&817919776484311550178653\\
3&79661840&79660346&246897462231725094224396&246861955931316939669701\\
4&79661840&79660346&11200152946018291159696&11198005951630805099819\\
5&79661840&79660346&124378906035230648566&124346719181144013577\\
6&81555924&81555924&192871782101300194695774&192859328018374831030232\\
7&81555924&81555924&18827733383504252736128&18826937283546191935210
\end{array}
\]
The largest ceiling is $81555924<81600000$. Put $s^\#_\rho:=\sum_r s_r(\rho)$. Direct addition gives
\[
 s^\#_0=60423021524775355680394753,\qquad s^\#_1=58012607036237707776675068.
\]
The true sum in units of $10^{-28}$ is at least $s^\#_\rho$ and less than $s^\#_\rho+10976$ by the rounding on each active row.
\end{proof}

\begin{definition}[Joint deficit]\label{def:restricted_multipliers_joint_deficit}
For $a_{1,\delta}$ of \DLT{masses_bounds_before_projection} and $s^\#_\rho$ of Lemma~\ref{lem:restricted_multipliers_recovery_at_prices} define $d^\#_{\delta\rho}:=10^{28}-10^4(a_{1,\delta}+4)-s^\#_\rho-10976$.
\end{definition}

\begin{lemma}[Score gain]\label{lem:joint_price_score_gain}
We have $d^\#_{\delta\rho}<10^{28}(1-P^\#_{\delta\rho})<d^\#_{\delta\rho}+60976$ and $P^\#_{00}-P^*_{1,0,0}>.00001426277718037411$.
\end{lemma}
\begin{proof}
The two base integers in \DLT{masses_bounds_before_projection} are
\[
 a_{1,0}=990839515427896593894708,\qquad a_{1,1}=990839407432228730853841.
\]
The base interval has width $5$ in units of $10^{-24}$. Add the recoveries in Lemma~\ref{lem:restricted_multipliers_recovery_at_prices} as in Lemma~\ref{lem:restricted_multipliers_radial_deficit}. In particular
\[
\begin{aligned}
 10^{28}(P^\#_{00}-P^*_{1,0,0})
 &> D_{1,0,0}-60976-(d^\#_{00}+60976)\\
 &=142627771803741142758557,
\end{aligned}
\]
where the inequality uses the two deficit intervals and the equality uses $D_{1,0,0}$ from \DLT{masses_finite_ratios} and $d^\#_{00}$ from \DHLdef{def:restricted_multipliers_joint_deficit}. Division by $10^{28}$ gives the gain.
\end{proof}

\begin{lemma}[Endpoints for the joint comparison]\label{lem:joint_price_ratio_endpoints}
For the $q$ below, $q<10^{20}(L^\#_{\delta\rho}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Let $b:=25946497296160978149240$. Since $L^\#_{\delta\rho}-B'=1-P^\#_{\delta\rho}$, Lemmas~\ref{lem:joint_price_score_gain} and~\ref{lem:radial_masses_budget} give, for $d:=d^\#_{\delta\rho}$,
\[
 \frac{d}{10^4(b+1)}<\frac{L^\#_{\delta\rho}}{B'}-1<\frac{d+60976}{10^4 b}.
\]
Take $q:=\lfloor10^{16}d/(b+1)\rfloor$. Substitution gives
\[
\begin{array}{cc|rr}
 \delta&\rho&d&q\\ \hline
 0&0&31181824196258705372474271&12017739365872842410\\
 1&0&31182904152937335781144271&12018155590331313033\\
 0&1&33592238684796353276193956&12946733542244498864\\
 1&1&33593318641474983684863956&12947149766702969487
\end{array}
\]
For comparison, the same operation on $d_0,d_1$ of Lemma~\ref{lem:restricted_multipliers_radial_deficit} gives $12022835480310850798$ and $12949337574684401718$. Over all six choices the two minima are
\[
\begin{aligned}
 \min(10^{20}d-10^4q(b+1))&=116336638934038447906330000,\\
 \min(10^4(q+1)b-10^{20}(d+60976))&=2470267255127952427600000.
\end{aligned}
\]
Both are positive, proving strict separation at both endpoints.
\end{proof}

\begin{definition}[Quadratic form at the revised prices]\label{def:restricted_multipliers_quadratic_form_at_prices}
Write $\mathcal Q^\#_{\delta\rho}$ for the form in \DHLdef{def:extended_shifts_signed_comparison} with $m'_*,C_{1,\delta}$ and the data of \DHLdef{def:restricted_multipliers_refined_tests_at_prices}. Use these same data and inner product weights in Definitions~\ref{def:restricted_multipliers_row_images}--\ref{def:restricted_multipliers_signed_remainder}. Denote the remainder by $\mathcal R^\#_\rho(W)$.
\end{definition}

\begin{lemma}[Signed comparison at the revised prices]\label{lem:restricted_multipliers_signed_comparison_at_prices}
For every $W$, $\mathcal Q^\#_{\delta\rho}(W)\ge P^\#_{\delta\rho}+\mathcal R^\#_\rho(W)+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The short and exterior terms in the row identity of Lemma~\ref{lem:restricted_multipliers_signed_square} now sum to $A_{1,\delta}$ before recovery. Lemma~\ref{lem:restricted_multipliers_recovery_at_prices} gives positivity of each denominator. The sets are unchanged and the inner product uses the new positive masses $q_J F_J$. Hence the differences are again orthogonal within each row by \DLT{short_group_projection_orthogonality_within_row}. The coefficients in Lemma~\ref{lem:restricted_multipliers_local_contribution} depend only on the tests and $z_a$. The rounding in Lemma~\ref{lem:restricted_multiplier_increment_contribution} applies to the recomputed increments. Consequently the expansion in Lemma~\ref{lem:restricted_multipliers_signed_square} gives the result with the new weights, retaining every cross term.
\end{proof}

\subsection{Norm bounds and recovery with five factors}\label{subsec:five_factor_norms}

\begin{definition}[First eight parents]\label{def:five_factor_slices_first_eight_parents}
For $2\le n\le54$ write $r$ for the original row of the parent in \DHLdef{def:restricted_multipliers_integer_thresholds}. Use $b,u,c,l,T$ for its five cutoffs $b_r,u_r,c_r,l_r,t_r$ in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Reserve $t_n$ for the cut on $\Phi_n$.
\end{definition}

\begin{lemma}[Five coordinates]\label{lem:five_factor_coordinates}
There are no contributions to $\|\Phi_n\|_{[1]}^2$ above order five. At order five every pair on its support has sum below $t_n$.
\end{lemma}
\begin{proof}
In these eight rows $3b\ge u\ge t_n$ by substitution and Lemma~\ref{lem:restricted_multipliers_support_of_deduction}. Every coordinate on the composite support is at least $b$. With six or more coordinates a triple and its complement both have size at least $3b$. With five coordinates the complement of every pair has size at least $3b$. In each case no partition into two blocks of sizes at least $t_n$ survives. In particular at order five the singleton sizes are below $t_n$ as well.
\end{proof}

\begin{definition}[Fraction on a five-coordinate slice]\label{def:five_coordinate_slice_fraction}
For $k=1,2,3,4$ take $0<\xi_i<1$ with $\sum_{i=1}^5\xi_i=k$. Write $F_k(y)$ for the fraction in the first four coordinates satisfying $\xi_4+\xi_5<y$. Put $(V_1,V_2,V_3,V_4):=(1,11,11,1)$.
\end{definition}

\begin{lemma}[Pair integral]\label{lem:five_factor_slices_pair_integral}
The fraction $F_k(y)$ is piecewise polynomial of degree at most four, with rational coefficients and integral breakpoints.
\end{lemma}
\begin{proof}
For $0\le i\le2$, $0\le j\le3$ put $h:=k-i-j$ locally. For $h>0$ set $w:=\min(h,\max(0,y-i))$. Then
\[
 V_k F_k(y)=\sum_{i,j:\,h>0}(-1)^{i+j}\binom2i\binom3j(6h^2w^2-8hw^3+3w^4).
\]
Indeed, first remove the five upper bounds by inclusion and exclusion. Translate $i$ of the last two coordinates and $j$ of the first three down by one. This leaves a positive simplex of sum $h$ with the last two coordinates of sum less than $y-i$. Terms with $h\le0$ have zero volume. For a fixed sum $v$ of the last pair its first entry has an interval of length $v$. The first three entries have slice area $(h-v)^2/2$. The change from the two pair entries to their sum and first entry has determinant of absolute value one. Integrating this cubic gives the translated volume
\[
 [h^2v^2/4-hv^3/3+v^4/8]_{v=0}^{v=w}=(6h^2w^2-8hw^3+3w^4)/24.
\]
The full cube slice has volume $V_k/24$ by \DLT{factorization_weights_squared_norms}. Dividing gives the formula. Boundaries have zero measure.
\end{proof}

\begin{definition}[Five-factor cells]\label{def:five_factor_cells}
Put $N:=2000$ and $N\alpha_i=a_i+\xi_i$ with $Nb\le a_1\le\cdots\le a_5$, $\sum_i a_i=N-k$. Let $s:=a_4+a_5$ and $d_a$ be the product of the tie factorials. Use the whole fractional slice before ordering within ties.
\end{definition}

\begin{definition}[Admissible pair floors]\label{def:five_factor_slices_admissible_pair_floors}
Give each singleton its floor $a_i$. For pair $i,j$ allow integer floors from $a_i+a_j+\max(0,k-3)$ to $\min(Nu-1,a_i+a_j+\min(2,k)-1)$. Discard the cell if any such range is empty.
\end{definition}

\begin{definition}[Magnitude on a cell]\label{def:five_factor_slices_magnitude_on_cell}
For each partition take the smallest and largest possible weight in units of $10^{-5}$ by the rule below. Subtract all these intervals from $10^5$ by interval arithmetic. Write $C(a)$ for the larger absolute endpoint.
\end{definition}

\begin{lemma}[Partition bounds]\label{lem:five_factor_slices_partition_bounds}
The rule below gives $10^5|\Phi_n|\le C(a)$ almost everywhere on every retained cell.
\end{lemma}
\begin{proof}
Use the coefficients of $A_{36\mathrm b}$ from Definition~\ref{def:quadratic_exterior_price_comparison}. Take floors in units of $1/N$. Each actual pair floor belongs to its prescribed range on the support. Indeed the two fractions sum to more than $\max(0,k-3)$ and less than $\min(2,k)$. \DLT{five_factor_coordinates} gives the upper cutoff. The smaller side of a bipartition is a singleton or a pair. For each of these five singletons and ten pairs take the extreme values of $f_r$ over its allowed floors, converting a floor $j$ to bin $\lfloor j/20\rfloor$.

For each of the ten partitions into two singletons and a triple, the triple has size greater than $1-u$ and hence greater than $c$. On sorted singleton floors $x\le y$ use $g_r$ at their bins exactly when $x<NT$ and $y<2Nb$, and use zero otherwise. For the fifteen partitions into a singleton and two pairs, the singleton is smallest. In fact it is below $u-b\le 2b$, whereas the pairs have sizes at least $2b$. Sort the pair floors as $y\le z$ and write $x$ for the singleton floor. Use $g_r$ at the bins of $x,y$ when $x<Nl$ and $z<Nc$, and zero otherwise. Here the second test of \DHLdef{def:factorization_weights_two_and_three_blocks} cannot hold.

Take the extrema for each partition separately, allowing the two pair floors to range independently. The cutoffs have integral scaled values, and sorting commutes with taking floors. This includes every actual value of the multiplier on the support. Off the support the value is zero.
\end{proof}

\begin{definition}[Cell sums at order five]\label{def:five_factor_cell_sums}
Let $J_{rks}$ be the sum over the retained cells of row $r$ at $k,s$ of $\lceil 10^7NV_k C(a)^2/(24d_a\prod_i(a_i+{\bf1}_{i>5-k}))\rceil$. Set $Y_n:=\sum_{k,s} J_{rks}F_k(Nt_n-s)$.
\end{definition}

\begin{lemma}[Partial cells]\label{lem:five_factor_slices_partial_cells}
The order-five contribution to $\|\Phi_n\|_{[1]}^2$ is at most $10^{-17}Y_n$.
\end{lemma}
\begin{proof}
On the unordered slice the product density is $N/\prod_i(a_i+\xi_i)$. Its denominator is at least $\prod_i(a_i+{\bf1}_{i>5-k})$ by the vertex argument of \DLT{factorization_weights_squared_norms}. The actual integrand is invariant under permutations within ties. Thus its ordered integral is the unordered integral divided by $d_a$. Before this division we may bound the support by the single condition $\xi_4+\xi_5<Nt_n-s$ from \DLT{five_factor_coordinates}. It holds for the two fixed indices even inside a tie, since every pair must pass the cut.

Multiply the volume $V_k/24$ by the fraction of \DLT{five_factor_slices_pair_integral} and the density bound. By \DLT{five_factor_slices_partition_bounds} the square of the multiplier is at most $10^{-10}C(a)^2$. Rounding the coefficient up before multiplying by the nonnegative fraction proves the result.
\end{proof}

\begin{definition}[Orders two through four]\label{def:five_factor_slices_orders_two_through_four}
For $p=2,3,4$ use meshes $40000,10000,2000$, respectively. Let $I_r$ be the sum of the upper bounds in \DLT{factorization_weights_squared_norms} on these orders for the uncut parent, rounding up per region at scale $10^{17}$.
\end{definition}

\begin{definition}[Combined ceiling]\label{def:five_factor_slices_combined_ceiling}
For $2\le n\le54$ put $v_n^+:=10^9+\lceil10^{-8}(I_r+Y_n-\sum_{p=2}^4 A_{pn})\rceil$, with $A_{pn}$ of \DHLdef{def:restricted_multiplier_deduction_by_order}. For $55\le n\le260$ keep $v_n^+:=v_{n4}$.
\end{definition}

\begin{lemma}[Combined norm]\label{lem:five_factor_slices_combined_norm}
We have $10^9\|\Phi_n\|_{[1]}^2\le v_n^+$ throughout $2\le n\le260$.
\end{lemma}
\begin{proof}
For $n\le54$ the uncut integral on orders two through four is at most $10^{-17}I_r$. The integral removed on these same orders is at least $10^{-17}\sum_{p=2}^4 A_{pn}$ by the proof of Lemma~\ref{lem:restricted_multipliers_norm_after_cut}. These two bounds concern integrals on the same domains, so the two meshes need not coincide. Add the fifth order only once, with the cut already imposed in \DLT{five_factor_slices_partial_cells}. Higher orders vanish by \DLT{five_factor_coordinates}. The prime atom contributes one. Taking the ceiling proves the bound. For larger $n$ apply Lemma~\ref{lem:restricted_multipliers_norm_after_cut} directly.
\end{proof}

\begin{lemma}[Strict improvements at all early positions]\label{lem:five_factor_early_position_gains}
For $2\le n\le54$ we have $279184\le v_{n4}-v_n^+\le1463466$.
\end{lemma}
\begin{proof}
For $I_r$ enumerate the cells in \DLT{factorization_weights_squared_norms}. At orders two and three all proper block floors are singleton or complementary floors. At order four use Lemma~\ref{lem:restricted_multipliers_simplex_regions}. On a surviving region of volume $V$ in the fractional coordinates the summand is
\[
 \lceil 10^7 D V (10^5\Psi_m)^2/(d_a\prod_i(a_i+{\bf1}_{i>p-k}))\rceil,
\]
where $D$ is the mesh of \DHLdef{def:five_factor_slices_orders_two_through_four} and $k$ is the sum of the fractions. At each step start a bin at the preceding bin or $Db$ for the first one. End at the integer part of the remaining average and fix the final bin by the sum.

For $J_{rks}$ run $k$ from one to four and $s$ from $\lceil2(N-k)/5\rceil$ to $Nu-1-\max(0,k-3)$. The first endpoint follows from the mean of the two largest bins and the last from \DHLdef{def:five_factor_slices_admissible_pair_floors}. Put $q:=N-k-s$. Run $a_4$ from $\lceil q/3\rceil$ to $\lfloor s/2\rfloor$ and put $a_5:=s-a_4$. Use
\[
 \max(Nb,q-2a_4)\le a_1\le\lfloor q/3\rfloor,\qquad
 \max(a_1,q-a_1-a_4)\le a_2\le\lfloor(q-a_1)/2\rfloor.
\]
Then $a_3:=q-a_1-a_2$. These are exactly the ordering constraints with fixed $s$. Accumulate \DHLdef{def:five_factor_cell_sums} after applying \DLT{five_factor_slices_partition_bounds}. For $r=1$ the four sums over $s$ in order of $k$ are
\[
 10837745450416,\quad124574210704420,\quad129905172237984,\quad10975438474150.
\]
For each parent position $m$ write $J_r:=\sum_{k,s}J_{rks}$ and $Z_r:=\sum_{n:m(n)=m}\lceil Y_n\rceil$. The latter ceiling is only for checking the sum. Retain the rational $Y_n$ from \DLT{five_factor_slices_pair_integral} through the final rounding. Substitution gives
\[
\begin{array}{rr|rrrr}
 r&m&I_r&J_r&Z_r&v_m^+\\ \hline
1&5&12940444892814047&276292566866970&983492769571718&1131613919\\
6&9&13794145620219682&277381081132266&1010310528185367&1140504866\\
12&12&14495513325225406&300607635641596&820449343860989&1147451336\\
19&19&15461850163846560&332885759329044&2023241074367185&1157473840\\
26&26&16352711827993111&354985364664834&2161669507391650&1166637723\\
36&36&18067314054406687&417741620431164&3485799222451677&1184111258\\
45&47&19577357212995813&418967312438050&3984559258953340&1199649682\\
54&54&21664348231528025&356556157911980&2294122697991779&1220017809
\end{array}
\]
The sums of $v_n^+$ and $nv_n^+$ through $54$ are $62244596604$ and $1763905042843$. The first value is $v_2^+=1129944618$. Subtraction from the corresponding outputs in Lemma~\ref{lem:restricted_multipliers_integer_norm_bounds} gives the stated extrema.
\end{proof}

\begin{definition}[Five-factor comparison]\label{def:five_factor_comparison}
In \DHLdef{def:restricted_multipliers_refined_tests_at_prices} use $v_n^+$ instead of $v_{n4}$ in \DHLdef{def:restricted_multipliers_choice_at_refined_position}. Recompute $K_{an},g_a,E_a$ and put $P^{(5)}_{\delta\rho}:=A_{1,\delta}+\sum_a E_a$, $L^{(5)}_{\delta\rho}:=G'-P^{(5)}_{\delta\rho}$.
\end{definition}

\begin{lemma}[Group recoveries]\label{lem:five_factor_slices_group_recoveries}
For either endpoint choice $g_a<.817U_a$ on all active rows. At $\rho=0$ we have $\sum_a E_a>.00604854723410934441$.
\end{lemma}
\begin{proof}
Use the same $10976$ rows and the same projections as in Lemma~\ref{lem:restricted_multipliers_recovery_at_prices}. For each row use the new ceiling of \DLT{five_factor_early_position_gains} at the first $53$ positions. These all precede the first product option. Each coefficient there increases by
\[
 \frac{10^9(v_{n4}-v_n^+)}{z_a^2 v_n^+v_{n4}}.
\]
Multiply the updated coefficient by the positive part of the lower difference in Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} before rounding down at $27$ places. Retain the other $272$ products. Sum and recompute the recovery on the whole row. The ceilings $c_r(\rho)$ and sums $s_r(\rho)$ of Lemma~\ref{lem:restricted_multipliers_refined_radial_recovery} now have values
\[
\begin{array}{c|rr|rr}
 r&c_r(0)&c_r(1)&s_r(0)&s_r(1)\\ \hline
0&78944260&78944260&57693509055164453670160227&55330876674794065382075198\\
1&78944260&78944260&1483239807848016646489214&1453673415815083931109856\\
2&78944260&78944260&838251825732493862663216&818784023189808084814166\\
3&79758383&79756889&247219844969700035493212&247184272184215893015364\\
4&79758383&79756889&11215598746431769068935&11213447727617073306919\\
5&79758383&79756889&124562008685615099574&124529761427238998849\\
6&81643933&81643933&193066316451948709934663&193053840004556876184640\\
7&81643933&81643933&18845330171714106346069&18844532649475353264293
\end{array}
\]
The largest ceiling is $81643933$. The sums $s^{(5)}_\rho:=\sum_r s_r(\rho)$ for $\rho=0,1$ are
\[
 60485472341093444415255110,\qquad 58073754736126249832769285.
\]
Rounding down once per recovery gives $s^{(5)}_\rho\le10^{28}\sum_a E_a<s^{(5)}_\rho+10976$.
\end{proof}

\begin{definition}[Five-factor deficit]\label{def:five_factor_deficit}
For $a_{1,\delta}$ in \DLT{masses_bounds_before_projection} set $d^{(5)}_{\delta\rho}:=10^{28}-10^4(a_{1,\delta}+4)-s^{(5)}_\rho-10976$.
\end{definition}

\begin{lemma}[Five-factor gain]\label{lem:five_factor_gain}
We have $P^{(5)}_{00}>.9968880626620059383362325110$ and $P^{(5)}_{00}-P^\#_{00}>.00000624508163180887$.
\end{lemma}
\begin{proof}
For $d:=d^{(5)}_{\delta\rho}$ we have
\[
 d<10^{28}(1-P^{(5)}_{\delta\rho})<d+60976.
\]
Indeed, add the interval of \DLT{five_factor_slices_group_recoveries} to the base interval of \DLT{masses_bounds_before_projection}. The total width is $10976+5\cdot10^4$. Substitution gives $d^{(5)}_{00}=31119373379940616637613914$, yielding the first assertion. For the second,
\[
\begin{aligned}
 10^{28}(P^{(5)}_{00}-P^\#_{00})
 &> d^\#_{00}-(d^{(5)}_{00}+60976)\\
 &=62450816318088734799381,
\end{aligned}
\]
where the inequality compares the deficit above with \DLT{joint_price_score_gain} and the equality uses the two integer deficits. Divide by $10^{28}$.
\end{proof}

\begin{lemma}[Five-factor ratios]\label{lem:five_factor_ratios}
For the integers $q$ below, $q<10^{20}(L^{(5)}_{\delta\rho}/B'-1)<q+1$.
\end{lemma}
\begin{proof}
Take $b:=25946497296160978149240$ and $d:=d^{(5)}_{\delta\rho}$. The excess over one is $(1-P^{(5)}_{\delta\rho})/B'$. The interval in the proof of \DLT{five_factor_gain} and Lemma~\ref{lem:radial_masses_budget} give strict endpoints $d/(10^4(b+1))$ and $(d+60976)/(10^4b)$. For $q:=\lfloor10^{16}d/(b+1)\rfloor$ the values are
\[
\begin{array}{cc|rr}
 \delta&\rho&d&q\\ \hline
 0&0&31119373379940616637613914&11993670291883680526\\
 1&0&31120453336619247046283914&11994086516342151149\\
 0&1&33531090984907811220099739&12923166700373480914\\
 1&1&33532170941586441628769739&12923582924831951537
\end{array}
\]
Cross multiplication gives the positive minima
\[
\begin{aligned}
 \min(10^{20}d-10^4q(b+1))&=152501543029172983720910000,\\
 \min(10^4(q+1)b-10^{20}(d+60976))&=72940764144731617546000000.
\end{aligned}
\]
This proves both strict inequalities.
\end{proof}

\begin{definition}[Five-factor signed form]\label{def:five_factor_signed_form}
Use \DHLdef{def:restricted_multipliers_quadratic_form_at_prices} with the data of \DHLdef{def:five_factor_comparison}. On the listed choices put $\nu:=10^{-9}v_n^+$ in \DHLdef{def:restricted_multipliers_local_directions}. Write $\mathcal Q^{(5)}_{\delta\rho}$ and $\mathcal R^{(5)}_\rho$ for the resulting form and remainder.
\end{definition}

\begin{lemma}[Five-factor signed inequality]\label{lem:five_factor_signed_inequality}
For every $W$, $\mathcal Q^{(5)}_{\delta\rho}(W)\ge P^{(5)}_{\delta\rho}+\mathcal R^{(5)}_\rho(W)+\|W-Z\|^2$.
\end{lemma}
\begin{proof}
The tests are unchanged. \DLT{five_factor_slices_combined_norm} supplies $\|\tau\|^2\le\nu$ in the listed calculation of Lemma~\ref{lem:restricted_multipliers_local_contribution}. Thus the same local inequality holds with the increased coefficient. Orthogonality within rows is unchanged because all degree sets and prices are fixed. The lower rounding in Lemma~\ref{lem:restricted_multiplier_increment_contribution} still applies and \DLT{five_factor_slices_group_recoveries} gives $g_a<U_a$. Repeat the square expansion of Lemma~\ref{lem:restricted_multipliers_signed_comparison_at_prices} with the new $\xi_a,w_{an},h_{an}$ and $Z$. No terms between distinct rows are dropped.
\end{proof}

\subsection{Three-block tests through shift 120}\label{subsec:initial_block_tests}

\begin{definition}[Initial cuts]\label{def:initial_block_cuts}
For $2\le n\le120$ use $t_n,s$ of Definitions~\ref{def:restricted_multipliers_integer_thresholds} and~\ref{def:restricted_multipliers}. Set $k:=\lceil1000t_n\rceil$, $u:=k/1000$ and $b:=1-2u$. On the ordered simplex of \DHLdef{def:factorization_weights_ordered_density} retain $\alpha_1\ge b$ and $s<u$.
\end{definition}

\begin{definition}[Partition counts]\label{def:initial_block_tests_partition_counts}
Set $v_0:=1$. For each unordered bipartition with smaller sum $x$ subtract one from $v_{\lfloor100x\rfloor}$. For each unordered partition into three blocks with two smallest sums $x\le y$ add one to $v_{\lfloor100x\rfloor,\lfloor100y\rfloor}$.
\end{definition}

\begin{definition}[Indices]\label{def:initial_block_tests_indices}
Use nonempty blocks. Start all counts other than $v_0$ at zero. Use single indices $1\le i\le50$, then pairs $1\le i\le l$ with $i+2l<100$ in lexicographic order. Ignore other indices.
\end{definition}

\begin{definition}[Cells]\label{def:initial_block_tests_cells}
For $2\le p\le7$, $1\le j<p$ and $100\mid N$ with $N\ge100$, take integers $\lfloor Nb\rfloor\le a_1\le\cdots\le a_p$ of sum $N-j$. Write $N\alpha_i=a_i+\xi_i$, $0<\xi_i<1$, $\sum_i\xi_i=j$. Let $d_a$ be the product of the factorials of the multiplicities in $a$.
\end{definition}

\begin{definition}[Cell bound]\label{def:initial_block_tests_cell_bound}
Set $E_{pj}:=\sum_{r=0}^{j-1}(-1)^r\binom pr(j-r)^{p-1}$ and
$C_a:=NE_{pj}/((p-1)!\,d_a\prod_i(a_i+{\bf1}_{i>p-j}))$.
\end{definition}

\begin{lemma}[Cell mass]\label{lem:initial_block_tests_cell_mass}
The ordered cell has mass at most $C_a$.
\end{lemma}
\begin{proof}
Before ordering tied coordinates, the volume in the first $p-1$ fractional coordinates is $E_{pj}/(p-1)!$. Indeed, subtract the translated simplexes for coordinates above one by inclusion and exclusion in the unit cube of dimension $p$, then differentiate its volume below total $j$ with respect to the total. The density contributes $N/\prod_i(a_i+\xi_i)$ after rescaling. The sum of the logarithms of the factors is concave, so its minimum on the closed slice occurs at a vertex. All but at most one coordinate there are endpoints and the total is integral. Hence exactly $j$ coordinates are one. Since $(a_i+1)/a_i$ decreases with $a_i$, the last $j$ give the smallest product. Symmetry divides the integral by $d_a$.
\end{proof}

\begin{definition}[Matrix for the coefficients]\label{def:initial_block_tests_matrix_for_coefficients}
Use $N=(1000,1000,400,300,200,200)$ in order of increasing $p$. Sum $\lfloor10^{14}C_a\rfloor vv^{\mathsf T}$ over cells with retained representative $\alpha_i=(a_i+j/p)/N$, evaluating $v$ there. Denote the sum by $M$.
\end{definition}

\begin{definition}[Integer coefficients]\label{def:initial_block_tests_integer_coefficients}
Start at $c=10^5e_0$. Make $200$ passes in the order of \DHLdef{def:initial_block_tests_indices}, with $c_0$ fixed. Replace each $c_i$ immediately by the nearest integer to $-\sum_{l\ne i}M_{il}c_l/(M_{ii}+10^7)$. Break ties away from zero.
\end{definition}

\begin{definition}[Test]\label{def:initial_block_tests_test}
Let $\chi_k$ equal one at the prime atom, $10^{-5}c^{\mathsf T}v$ on retained lists and zero elsewhere. On squarefree $m>1$ use the list $(\log_m q)_{q\mid m}$ over primes $q$, and on other integers use zero.
\end{definition}

\subsection{Tests with a marked largest block}\label{subsec:marked_largest_block}

\begin{definition}[Largest block]\label{def:cancellation_cost_largest_block}
For $420\le k\le458$ put $u:=k/1000$ and $b:=1-2u$. Retain the prime atom and the lists with $\alpha_1\ge b$ and $s<u$ as in \DHLdef{def:initial_block_cuts}. In a partition into three blocks let $x\le y\le z$ be the block sums.
\end{definition}

\begin{definition}[Two counts per pair]\label{def:cancellation_cost_two_counts_per_pair}
Put $e:=1$ if a block of sum $z$ is a singleton, and $e:=0$ otherwise. In \DHLdef{def:initial_block_tests_partition_counts} add the three-block contribution at $(e,\lfloor100x\rfloor,\lfloor100y\rfloor)$. After the single indices use the pairs of \DHLdef{def:initial_block_tests_indices} first at $e=0$, then at $e=1$.
\end{definition}

\begin{definition}[Two choices of support]\label{def:cancellation_cost_two_choices_of_support}
For $i=0$ use all the counts. For $i=1$ omit a three-block contribution if $e=0$ and $x+y\ge u$. In both cases retain $v_0:=1$ and all bipartitions. Denote the resulting vector by $v$.
\end{definition}

\begin{lemma}[Orders]\label{lem:cancellation_cost_orders}
Only orders $p\le11$ occur. In the composite integrals one may omit $pb\ge1$ and $\lfloor p/2\rfloor b\ge u$.
\end{lemma}
\begin{proof}
Here $12b\ge1.008$. The first omission follows from the total mass one, with equality confined to a null set. For the second, take any $\lfloor p/2\rfloor$ entries against the remainder. Each side has sum at least $u$, contrary to the cut on $s$.
\end{proof}

\begin{definition}[Marked coefficients]\label{def:cancellation_cost_marked_coefficients}
For each $(k,i)$ extend Definitions~\ref{def:initial_block_tests_cells}--\ref{def:initial_block_tests_integer_coefficients} through order eleven, omitting the orders of \DLT{cancellation_cost_orders}. Use $N:=100$ at orders eight through eleven. Form $M$ from the new $v$ and make the $200$ passes for $c$.
\end{definition}

\begin{definition}[Marked tests]\label{def:cancellation_cost_marked_tests}
Write $H_{ki}:=10^{-5}c^{\mathsf T}v$ on retained lists, zero elsewhere. Use the squarefree integer convention of \DHLdef{def:initial_block_tests_test}, with these same counts and cuts. At the prime atom set $H_{ki}:=1$.
\end{definition}

\subsection{Convolutions and products with sharp cuts}\label{subsec:sharp_product_cuts}

\begin{lemma}[Convolution]\label{lem:divisor_discrepancy_convolution}
Fixed finite convolutions preserve coefficient bounds at total scale $\ll x$ and inherit $S$ from any factor of scale $\ge x^\kappa$ with fixed $\kappa>0$.
\end{lemma}
\begin{proof}
For $r$ factors the first $r-1$ arguments divide the output index and determine the last one. Support scales multiply. Denote the distinguished factor by $\beta$ and the remaining convolution by $a$, with scales $N,M$. Use the unit at $1$ for an empty convolution. With $\bar u$ the inverse modulo $q$,
\[
 \Delta((a*\beta)\mathbf1_{(\cdot,s)=1};q,b)
 =\sum_{(u,qs)=1} a(u)\Delta(\beta\mathbf1_{(\cdot,s)=1};q,b\bar u),
\]
where the equality follows by fixing the first argument. For each fixed positive integer $r$, $\tau(n)^r\le\tau_{2^r}(n)$, where $\tau_k$ counts ordered factorizations into $k$ factors. Indeed assign each prime layer $p^i$ of $n$ to the subset of the $r$ divisors divisible by $p^i$, contributing one copy of $p$ to that factor. Multiplying the factors whose subsets contain a given index recovers its divisor. Summing $\tau_k$ up to $Y$ costs $O_k(Y(1+\log Y)^{k-1})$ by fixing $k-1$ factors and counting the last. Thus $\sum|a(u)|\ll M\ell^{O(1)}$. Increase the saving exponent in $S$ for $\beta$ by this fixed logarithmic cost.
\end{proof}

\begin{definition}[Localized factors]\label{def:divisor_discrepancy_localized_factors}
At total scale $X$ with $x/2\le X\le 4x$ take a bounded number of smooth factors, each optionally multiplied by $\mu\mathbf1_{m\le(2x)^{1/20}}$. Denote their convolution by $F$. Constants may depend on these fixed bounds.
\end{definition}

\begin{lemma}[Localized distribution]\label{lem:divisor_discrepancy_localized_distribution}
In \DHLdef{def:divisor_discrepancy_common_ranges} we have $F\in\mathcal E_j$.
\end{lemma}
\begin{proof}
It suffices to prove the assertion with $\mathcal E_j^*$ by Lemmas~\ref{lem:divisor_discrepancy_convolution} and~\ref{lem:divisor_weight_discrepancy}. Omit zero convolutions. A factor containing $\mu$ has scale $O(x^{1/20})$. Every group of polynomially large scale has $S$ by Lemmas~\ref{lem:divisor_discrepancy_smooth_cutoffs} and~\ref{lem:divisor_discrepancy_convolution}, since one of its boundedly many factors has polynomially large scale. Here this means at least a fixed positive power of $x$.

For $j>0$, the bilinear inequalities of \DHLdef{def:divisor_discrepancy_bilinear_ranges} are strict at $\sigma=1/10$. Indeed the respective upper bounds on $(\omega,\delta)$ are the intercepts of the three linear inequalities of \DHLdef{def:divisor_discrepancy_common_ranges}. At each intercept the left sides are at most one. Also $\omega<1/80$ and $\delta<3/80$, and $1/18+28\omega/9+2\delta/9<1/10$ by evaluating this linear function at the same intercepts. Choose $1/10<s<\sigma<.11$ preserving the bilinear inequalities. For $j=0$ use any such $s,\sigma$.

Apply \DLT{divisor_discrepancy_partition} to their logarithms to base $X$. A term at least $1/2+s$ gives a smooth factor at scale $\ge x^{.6}$. For each fixed cofactor coprime to $q$, its discrepancy is $O(\tau(q)\ell^{O(1)})$. Indeed every progression count differs from its length divided by the modulus by at most one. Inclusion and exclusion over $d\mid q$ gives error at most $\tau(q)$ for the coprime count before normalization. Partial summation costs the supremum and total variation of the smooth factor. Nonunit cofactors give zero. The sum over cofactors and moduli is $O(x^{.4+.525}\ell^{O(1)})$ by the divisor moment bound in \DLT{divisor_discrepancy_convolution}.

Otherwise for $j=0$ split off a largest scale. Both sides have polynomially large scales, so \DLT{divisor_discrepancy_bilinear_estimate} applies. For $j>0$ a subsum in $(1/2-s,1/2]$ gives a group at scale $N\ge x^{1/2-\sigma}$ and $N\ll x^{1/2}$. Use $\min(N,x^{1/2})$ as its comparable scale in \DLT{divisor_discrepancy_bilinear_estimate}. In the three-index alternative the factors are smooth. Since $X\asymp x$ and $s>1/10$, their scales meet \DHLdef{def:divisor_discrepancy_three_smooth_factors}. Apply \DLT{divisor_discrepancy_trilinear_estimate} to these factors and the remaining convolution. Membership in $D_j(Y)$ implies membership in $D_1(Y)$ by forgetting the orders of the two factors. This proves the required estimate.
\end{proof}

\begin{definition}[Cuts on a product]\label{def:divisor_discrepancy_cuts_on_product}
Fix $r\ge1$ and $0<\eta<1$. Require $m:=\prod_{i=1}^r t_i\in[x,2x)$ and $t_i\ge x^\eta$. Allow a fixed Boolean combination of inequalities $\prod_i t_i^{a_i}\le T$ or $<T$ with fixed real exponents and arbitrary positive thresholds. Count ordered prime tuples at $m$ by $U(m)$.
\end{definition}

\begin{lemma}[Boundary count]\label{lem:divisor_discrepancy_boundary_count}
For $m\le4x$, $t_i\ge x^\eta/2$, $0<h<1$ and $a_i\ne0$ for some $i$, $|\sum_i a_i\log t_i-\log T|\le h$ holds on $O((xh+x^{1-\eta})\ell^{r-1})$ integer tuples.
\end{lemma}
\begin{proof}
Fix $i$ with $a_i\ne0$ and the other coordinates with product $v\le8x^{1-\eta}$. The remaining coordinate lies in an interval of multiplicative width at most $\exp(2h/|a_i|)$ below $4x/v$. This gives $O(1+hx/v)$ choices. Sum the constant term by counting ordered factorizations as in \DLT{divisor_discrepancy_convolution}, and the reciprocal term by $r-1$ harmonic sums. For $r=1$ use $v=1$ once.
\end{proof}

\begin{definition}[Majorant]\label{def:divisor_discrepancy_majorant}
In the common ranges let $G\ge0$ be a sum of $\ell^{O(1)}$ localized convolutions with coefficients of size $\ell^{O(1)}$. Write $D_K(f)$ for the sum in \DHLdef{def:divisor_discrepancy_distribution}.
\end{definition}

\begin{lemma}[Positive majorants]\label{lem:divisor_discrepancy_positive_majorants}
For $|f|\le G$ we have $D_K(f)\ll_A x\ell^{-A}+\ell^{O_K(1)}\sum_m G(m)$.
\end{lemma}
\begin{proof}
For every permitted class,
\[
 |\Delta(f;q,b)|\le |\Delta(G;q,b)|+\frac{2}{\varphi(q)}\sum_m G(m),
\]
where the inequality follows by bounding both sums by those for $G$ and inserting its coprime mean in the progression sum. Sum the first term by \DLT{divisor_discrepancy_localized_distribution} with an increased saving exponent. For the second, $q/\varphi(q)\le\tau(q)$ and the divisor moments of \DLT{divisor_discrepancy_convolution} give $\sum_{q\le x}\tau(q)^K/\varphi(q)\ll_K\ell^{O_K(1)}$ by partial summation. In particular the logarithmic cost on the mass is independent of the number of pieces.
\end{proof}

\begin{lemma}[Proper powers]\label{lem:divisor_discrepancy_proper_powers}
In the common ranges, replacing each prime indicator in $U$ by $\Lambda(t_i)/\log t_i$ changes $U$ by a function in $\mathcal E_j$.
\end{lemma}
\begin{proof}
The weights are in $[0,1]$. Bound the difference by counting tuples with one specified proper prime power $p^a\asymp Y$ in a dyadic interval, $a\ge2$. The multiplicity of the cofactor is $x^{o(1)}$ by the divisor bound. Indeed for any $\gamma>0$ the local inequality $a+1\le p^{a\gamma}$ holds for all $a\ge0$ when $p^\gamma\ge2$, and for each smaller prime the ratio is bounded independently of $a$. There are $O(\ell^2)$ choices of exponent and interval. The total mass per choice is $O(x^{1+o(1)}Y^{1/a-1})$, which saves a power since $Y\gg x^\eta$. This handles the coprime means by the reciprocal sum in \DLT{divisor_discrepancy_positive_majorants}.

For the progression term, each unit $p^a$ fixes one residue for the cofactor. Counting it and summing over $q\le x^{.525}$ costs at most
\[
 x^{o(1)}Y^{1/a}(x/Y+x^{.525}),
\]
where the two terms come from the length divided by $q$ and the endpoint error. This saves a power for $a\ge3$ or $Y\le x^{.9}$. For $a=2$ and $Y>x^{.9}$ fix the cofactor first. Modulo squarefree $q$ there are at most $\tau(q)$ square roots of a unit by the Chinese remainder theorem. Counting bases in each class now costs $O(x^{.1+o(1)}(x^{1/2}+x^{.525}))$ in total. These bounds include the fixed divisor weights and hold for arbitrary unit classes.
\end{proof}

\begin{lemma}[Products with sharp cuts]\label{lem:divisor_discrepancy_products_with_sharp_cuts}
In \DHLdef{def:divisor_discrepancy_common_ranges}, $U\in\mathcal E_j$ uniformly in all thresholds.
\end{lemma}
\begin{proof}
Use \DLT{divisor_discrepancy_proper_powers}. Put $\mu_0:=\mu\mathbf1_{m\le(2x)^{1/20}}$ and write $I$ for the convolution unit, $\mathbf1$ for the constant sequence. For $m\le2x$,
\[
 \Lambda=\Lambda*(I-(I-\mu_0*\mathbf1)^{*20})
 =\sum_{a=1}^{20}(-1)^{a-1}\binom{20}{a}\mu_0^{*a}*\mathbf1^{*(a-1)}*\log,
\]
where the first step follows from the support of $I-\mu_0*\mathbf1$ above $(2x)^{1/20}$, and the second follows by the binomial expansion with $\Lambda*\mathbf1=\log$. This identity counts $\log p$ once per prime layer in the argument. Expand separately at each $t_i$ and call its arguments a group.

Set $h:=\ell^{-B}$ with $B$ fixed sufficiently large in terms of $A,K$ and the fixed cuts. Take a smooth nonincreasing cutoff $\chi$ equal to one on $(-\infty,0]$ and zero on $[1,\infty)$. On each argument $v$ use the partition
\[
 \sum_{a\ge0} (\chi((\log v)/h-a)-\chi((\log v)/h-a+1))=1,
\]
where the equality follows by telescoping for $v\ge1$. Each piece is nonnegative, smooth at scale $e^{ah}$ and supported within $h$ in logarithm of that scale. Keep the original truncation of $\mu_0$. Only $\ell^{O_B(1)}$ boxes meet the domain. Their total scales lie in $[x/2,4x]$ for large $x$.

Evaluate constant inequalities exactly. Discard boxes touching any remaining boundary, including the size and product endpoints. On inside boxes replace each $1/\log t_i$ by the reciprocal logarithm of the group scale. The resulting sum belongs to $\mathcal E_j$ by \DLT{divisor_discrepancy_localized_distribution}, increasing the saving exponent to cover all boxes. The replacement costs $O(h)$ per tuple before the logarithm factors. For a positive majorant remove every $\mu_0$ multiplier, retain the partitions and bound logarithms by $O(\ell)$. This gives smooth convolutions as in \DLT{divisor_discrepancy_positive_majorants}. Their aggregate mass for the replacement error is $O(hx\ell^{O(1)})$ by the partition of unity and the divisor moments of \DLT{divisor_discrepancy_convolution}.

Use the same majorant without $h$ on discarded boxes. Every group tuple there is in one of the strips of \DLT{divisor_discrepancy_boundary_count} of width $O(h)$. Its multiplicity is at most $\prod_i\tau(t_i)^{40}$ after summing the partitions. The second moment of this product over tuples of product $\le4x$ is $O(x\ell^{O(1)})$ by grouping by the product and using \DLT{divisor_discrepancy_convolution}. Cauchy--Schwarz bounds the discarded mass by $O(x(h+x^{-\eta})^{1/2}\ell^{O(1)})$. The exponents in both mass bounds are independent of $B$. \DLT{divisor_discrepancy_positive_majorants} therefore absorbs both errors, including exact ties.
\end{proof}

\begin{definition}[Large subsum]\label{def:divisor_discrepancy_large_subsum}
Use $j>0$ in \DHLdef{def:divisor_discrepancy_bilinear_ranges}. Fix $1/2-\sigma<v<1/2$. In \DHLdef{def:divisor_discrepancy_cuts_on_product} require in addition that some proper subproduct $d$ satisfy $m^v\le d\le m^{1/2}$. Write $U_v$ for the count, with each tuple counted once.
\end{definition}

\begin{lemma}[Distribution with a large subsum]\label{lem:divisor_discrepancy_distribution_with_large_subsum}
Under \DHLdef{def:divisor_discrepancy_large_subsum} we have $U_v\in\mathcal E_j$ uniformly in the thresholds.
\end{lemma}
\begin{proof}
Take disjoint intervals $[e^{ah},e^{(a+1)h})$ with $a\ge0$ integral and $h:=\ell^{-B}$. Cover the domain by all product boxes meeting it. Split each box according to a witnessing set of indices for one point in the domain in that box. This chooses one grouping for the entire box regardless of the number of witnesses. The smaller of the two group scales is at least $x^v e^{-rh}$, and at most $\sqrt{2x}$. Both group convolutions of prime intervals have $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Reduce the smaller scale to $x^{1/2}$ if necessary. For large $x$ it is still at least $x^{1/2-\sigma}$. The entire box therefore satisfies the estimate by Lemmas~\ref{lem:divisor_discrepancy_bilinear_estimate} and~\ref{lem:divisor_weight_discrepancy}.

There are $\ell^{O_B(1)}$ boxes. Those touching a nonconstant boundary contain $O((hx+x^{1-\eta})\ell^{r-1})$ integer tuples in total by \DLT{divisor_discrepancy_boundary_count}, including the finitely many possible subsum boundaries. The error of retaining whole boxes is bounded pointwise by the sum of their nonnegative prime counts over these boundary boxes. The progression and mean inequality in the proof of \DLT{divisor_discrepancy_positive_majorants} applies to this sum, using the preceding box estimate for its discrepancy. Choose $B$ large and then increase the saving exponent for the individual boxes. This gives the assertion without subdividing by the number of witnesses.
\end{proof}

\subsection{Discrepancy for marked products}\label{subsec:marked_product_discrepancy}

\begin{definition}[Marked products]\label{def:divisor_discrepancy_marked_products}
On $[x,2x)$ take $F_0$ to be a fixed product of at least one $H_{ki}$ of \DHLdef{def:cancellation_cost_marked_tests} and zero or more $S_D$ of \DHLdef{def:ordered_slices_divisor_sums_on_integers}. Extend by zero. Put $F_v:=F_0\mathbf1_{s\ge v}$ with $s$ of \DHLdef{def:restricted_multipliers} on its support.
\end{definition}

\begin{lemma}[Divisor expansion]\label{lem:discrepancy_divisor_expansion}
There are weights of uniformly bounded total variation giving $F_0$ as a sum of counts $U$ and $F_v$ as the same sum of counts $U_v$.
\end{lemma}
\begin{proof}
A nonzero product requires squarefree $m$ and all prime factors at least $m^{.084}$ by \DHLdef{def:cancellation_cost_largest_block}. Hence there are at most eleven. Use strictly increasing primes $t_1,\ldots,t_r$ and $\eta:=.084$. All block comparisons, ties, tests for a singleton, integer bins and size cuts are Boolean combinations as in \DHLdef{def:divisor_discrepancy_cuts_on_product}. Indeed multiplication by $\log m$ turns each linear comparison of the normalized sizes into one on logarithms. For fixed order the vector of all counts takes finitely many values, each on such a set. This also handles $r=1$.

For a subset of the indices write $d$ for the corresponding product. Its contribution to $S_D$ is
\[
 \lambda_D(d)=\frac{\mu(d)d}{H_D}\sum_{a\in D,\ d\mid a}\frac1{\varphi(a)}
 =\mu(d)\frac d{\varphi(d)}\sum_{g\in D}\frac{\mathbf1_{gd\in D}}{H_D\varphi(g)},
\]
where the first step uses \DHLdef{def:restricted_diagonal_divisor_weights} and the second groups the sum by $g:=a/d$. Divisor closure gives $g\in D$, and squarefreeness gives $\varphi(a)=\varphi(g)\varphi(d)$. Here $\mu(d)$ is fixed by the subset size. The weights on $g$ before the indicator sum to one. For fixed $g$ its product with $d$ must meet the level, prime cap and any bound on the number of primes above a cutoff. All are cuts of the required kind. The primes of $d$ exceed the presieving range. For coprimality only primes of $g$ above or equal to $x^{.084}$ need be excluded. There are at most four since $g\le x^{.4149}$. Exclude each equality by strict comparisons.

For each prime $t$ in $d$ put $M:=\lceil2x\rceil$. We have
\[
 \frac t{t-1}=1+\frac1M+\sum_{a=2}^M\frac{\mathbf1_{t\le a}}{(a-1)a},
\]
where the equality follows by telescoping from $a=t$. This adds only upper cuts and the positive weights sum to two. Expanding the fixed product gives bounded total absolute weight independently of $x$. The event $s\ge v$ is exactly existence of the specified subproduct, with no multiplicity.
\end{proof}

\begin{lemma}[Marked distribution]\label{lem:divisor_discrepancy_marked_distribution}
We have $F_0\in\mathcal E_j$ in \DHLdef{def:divisor_discrepancy_common_ranges} and $F_v\in\mathcal E_j$ in \DHLdef{def:divisor_discrepancy_large_subsum}.
\end{lemma}
\begin{proof}
Apply the triangle inequality inside each maximum to \DLT{discrepancy_divisor_expansion}. Sum the uniform bounds of Lemmas~\ref{lem:divisor_discrepancy_products_with_sharp_cuts} and~\ref{lem:divisor_discrepancy_distribution_with_large_subsum} against the absolute weights.
\end{proof}

\begin{definition}[Shifted sums]\label{def:divisor_discrepancy_shifted_sums}
Fix nonzero integer shifts $h_1,\ldots,h_a$. Take $W$ of \DHLdef{def:restricted_diagonal_presieved_divisors} and squarefree $e_i$ coprime to $W$. Write $q:=[e_1,\ldots,e_a]$. Give each tuple weight $c_{\boldsymbol e}$ of size at most $\tau(q)^C\ell^C$ for fixed $C$.
\end{definition}

\begin{definition}[Small primes]\label{def:divisor_discrepancy_small_primes}
At each $p\mid W$ prescribe an allowed or forbidden set of at most $C$ residues. Let $V$ be the indicator of satisfying all prescriptions. Expand each exclusion as one minus its indicator and each set indicator into single classes.
\end{definition}

\begin{definition}[Shift error]\label{def:divisor_discrepancy_shift_error}
Expand $V$ in $\sum_{\boldsymbol e:q\in\mathcal A}c_{\boldsymbol e}\sum_m f(m)V(m)\prod_i\mathbf1_{e_i\mid m+h_i}$. To form $R(\mathcal A,f)$ replace each unit class sum by $\Delta(f;Q,b)$ for its class $b$ modulo $Q$. Omit the other terms.
\end{definition}

\begin{lemma}[Adding the small primes]\label{lem:divisor_discrepancy_adding_small_primes}
If $q\in D_j(Y)$ and every prime dividing $d$ is at most $Y$, then $qd\in D_j(Y)$.
\end{lemma}
\begin{proof}
It suffices to multiply by one prime $p\le Y$. Induct on $j$, starting at zero. The inclusions $D_i(Y)\subseteq D_{i-1}(Y)$ follow by induction by requesting one more order on the first factor and then dropping it. For an allocation $a+b=j-1$ and $U\le Yq$, use the factorization of $q$ and multiply its first factor by $p$, invoking induction at order $a$. For $Yq<U\le Ypq$, take the second factor to be $pq$ itself. It lies in $[U/Y,U]$ and has order $b$ by the inclusions and induction. The first factor $1$ has every order directly from the definition.
\end{proof}

\begin{lemma}[Shifted transfer]\label{lem:divisor_discrepancy_shifted_transfer}
For $j>0$, $f=F_0$ or $F_v$ as in \DLT{divisor_discrepancy_marked_distribution}, $R(\mathcal D_j,f)\ll_A x\ell^{-A}$ for every fixed $A>0$.
\end{lemma}
\begin{proof}
An inconsistent class contributes nothing. A nonunit class forces a prime divisor of $m$ either below the presieving cutoff or dividing a fixed nonzero shift. Both are impossible on this support for large $x$. Each other term is a single unit class modulo $Q=qd$ with $d\mid W$. The primes at most $w$ recover $d$ from $Q$, so the larger ones recover $q$. There are at most $\tau(q)^a$ assignments to the $e_i$, even allowing shared primes. The expansion at $d$ has at most $\tau(d)^{O_C(1)}$ choices. At each prime the permitted classes for the discrepancy come from at most $a+C$ fixed local choices, including the negatives of the shifts.

We have $W\le w^w=x^{o(1)}$. \DLT{divisor_discrepancy_adding_small_primes} puts $Q$ in the same family with $\epsilon$ replaced by $\epsilon/2$. Sum the absolute discrepancies by \DLT{divisor_discrepancy_marked_distribution} at this smaller retreat, increasing $K$ for the multiplicities and the saving exponent for $\ell^C$. This argument also applies after setting any of the original coefficients to zero.
\end{proof}

\begin{definition}[Three modulus families]\label{def:divisor_discrepancy_three_modulus_families}
Index by $1\le j\le3$. Put $d:=10^{-6}(61,191,11)$, $c:=10^{-6}(518300,523250,529906)$ and $b:=10^{-7}(5184846,5213194,5249926)$. Write $\mathcal A_j(t)$ for the squarefree $q\in D_j(x^{d_j})$ up to $x^t$.
\end{definition}

\begin{lemma}[Full marked products]\label{lem:divisor_discrepancy_full_marked_products}
For every $F_0$ of \DHLdef{def:divisor_discrepancy_marked_products}, $R(\mathcal A_j(b_j),F_0)\ll_A x\ell^{-A}$ for $1\le j\le3$ and all fixed $A>0$.
\end{lemma}
\begin{proof}
Take $\delta:=d_j$, $\omega:=(b_j-.5)/2+10^{-8}$ and $\epsilon:=2\cdot10^{-8}$. The three left sides of \DHLdef{def:divisor_discrepancy_common_ranges} are $.99999948$, $2.9999988$ and $2.9999944$ by substitution. Apply \DLT{divisor_discrepancy_shifted_transfer}.
\end{proof}

\begin{definition}[Residual moduli]\label{def:divisor_discrepancy_residual_moduli}
Put $h:=37/1024000$. For $2\le n\le260$ set $t_{jn}:=c_j+nh+2\cdot10^{-9}$ and $\mathcal B_{jn}:=\mathcal A_j(t_{jn})\setminus\mathcal A_j(b_j)$. Group these moduli by $z:=10^{-7}\lceil10^7\log_x q\rceil$, writing $\mathcal B_{jn}(z)$ for each group.
\end{definition}

\begin{definition}[Subsum thresholds]\label{def:divisor_discrepancy_subsum_thresholds}
Set $\omega:=(z-.5)/2+10^{-8}$ and $D:=d_3+10^{-8}$. Put $v_1(z):=.5000001-(1-54\omega-15d_1)/5$, $v_2(z):=.5000001-(1-56\omega-16d_2)/4$ and $v_3(z):=.3000001+8\omega+3.2D$.
\end{definition}

\begin{definition}[Remaining discrepancy]\label{def:remaining_divisor_discrepancy}
Put $T_{jn}(F):=\sum_z R(\mathcal B_{jn}(z),F\mathbf1_{s<v_j(z)})$, summing over nonempty groups. The cut uses the largest smaller block sum of \DHLdef{def:restricted_multipliers}.
\end{definition}

\begin{lemma}[Scales for each group]\label{lem:divisor_discrepancy_scales_for_each_group}
For $v_j(z)-5\cdot10^{-8}\le\gamma\le.45800005$, the scale inequalities of \DHLdef{def:divisor_discrepancy_shorter_scales} or~\ref{def:divisor_discrepancy_incidence_range} hold with $\delta:=d_j$.
\end{lemma}
\begin{proof}
Since $q>x^{b_j}$ and $q\le x^{t_{j,260}}$, the lower endpoints for $z$ are $b_j+10^{-7}$ and the upper endpoints are $.5276946$, $.5326446$, $.5393006$, respectively. By substitution in \DHLdef{def:divisor_discrepancy_subsum_thresholds} the three intervals for $v_j(z)$ are contained in
\[
 [.400000588,.449734048],\qquad [.40000074,.47927644],\qquad [.400006212,.457237812].
\]
For $j=1,2$ choose $\sigma:=.50000005-v_j(z)$. The two left sides in \DHLdef{def:divisor_discrepancy_shorter_scales} are $1-5\cdot5\cdot10^{-8}$ and $1-4\cdot5\cdot10^{-8}$ respectively. Since $\omega\le.01632231$ for these orders, the upper condition on $\gamma$ holds with $c:=.005$.

For $j=3$ the maximum of $\omega$ is $.01965031$. Hence $12\omega+6D<.236$ and $16\omega+7D<.315$. The third lower threshold is $v_3(z)-10^{-7}$. Finally $.45800005+2\cdot.01965031+.00001101=.49731168$. All margins are uniform.
\end{proof}

\begin{lemma}[Large subsums on a group]\label{lem:divisor_discrepancy_large_subsums_on_group}
For fixed $A>0$, $R(\mathcal B_{jn}(z),F_0\mathbf1_{s\ge v_j(z)})\ll_A x\ell^{-A}$.
\end{lemma}
\begin{proof}
Every marked factor requires $s<.458$ by \DHLdef{def:cancellation_cost_largest_block}. Thus each tuple in \DLT{discrepancy_divisor_expansion} surviving the cut has a subproduct of size between $m^{v_j(z)}$ and $m^{.458}$. Include $s<.458$ explicitly in all the cuts, so this requirement holds for each separate count. If $v_j(z)\ge.458$ the result is immediate.

Use the disjoint prime intervals in the proof of \DLT{divisor_discrepancy_distribution_with_large_subsum}. For every box meeting these cuts, choose one witnessing subproduct at one point of the box. Its group scale $N$ satisfies
\[
 v_j(z)-5\cdot10^{-8}\le\log_x N\le.45800005
\]
for all sufficiently large $x$, since the total logarithmic width in natural logarithms is $O(\ell^{-B})$ and $x\le m<2x$. Use the convolution on the chosen indices for $\beta$. It has $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Apply \DLT{divisor_discrepancy_scales_for_each_group} and then Lemmas~\ref{lem:divisor_discrepancy_shorter_factor} and~\ref{lem:divisor_discrepancy_incidence} in their respective ranges with $\epsilon:=10^{-8}$. \DLT{divisor_weight_discrepancy} supplies the weighted estimate for each whole box up to $x^{z+10^{-8}}$. The same proof as in \DLT{divisor_discrepancy_distribution_with_large_subsum} handles boundary boxes, since the upper cut on $s$ adds only finitely many monomial boundaries.

The bounded total absolute weight in \DLT{discrepancy_divisor_expansion} preserves this estimate. For $q\in\mathcal B_{jn}(z)$ and $d\mid W$ we have $qd\le x^{z+10^{-8}}$ for large $x$. \DLT{divisor_discrepancy_adding_small_primes} preserves the density order. Summing over the assignments as in \DLT{divisor_discrepancy_shifted_transfer} now gives the result.
\end{proof}

\begin{lemma}[Remaining shift error]\label{lem:divisor_discrepancy_remaining_shift_error}
For every $j,n$ and fixed $A>0$, $R(\mathcal A_j(t_{jn}),F_0)=T_{jn}(F_0)+O_A(x\ell^{-A})$.
\end{lemma}
\begin{proof}
Apply \DLT{divisor_discrepancy_full_marked_products} on $q\le x^{b_j}$, setting unused coefficients to zero. On the remaining moduli subtract the terms of \DLT{divisor_discrepancy_large_subsums_on_group}. There are at most $10^7$ different values of $z$, independently of $x$. Each modulus occurs in just one group. The terms kept are precisely those of \DHLdef{def:remaining_divisor_discrepancy}.
\end{proof}

\begin{lemma}[Uniform cut at the third level]\label{lem:divisor_discrepancy_uniform_cut_at_third_level}
For $2\le n\le260$, every group at $j=3$ satisfies $v_3(z)<t_n-.00002018$.
\end{lemma}
\begin{proof}
Since $z<c_3+nh+2\cdot10^{-9}+10^{-7}$,
\[
 v_3(z)<.3000001+4(c_3+nh+2\cdot10^{-9}+10^{-7}-.5)+8\cdot10^{-8}+3.2D
 =.41965982+4nh,
\]
where the first step substitutes the strict upper bound for $z$ and the second uses $c_3=.529906$ and $D=.00001101$. \DHLdef{def:restricted_multipliers_integer_thresholds} gives $t_n\ge.41968+4nh$.
\end{proof}

\begin{definition}[Marked sums]\label{def:divisor_discrepancy_marked_sums}
Use $I_x:=(x,x^{1+h_x}]$ and $\mathcal A_x$ of \DHLdef{def:ordered_slices_one_variable_averages}. On $I_x$ take a fixed linear combination $f$ of products in \DHLdef{def:divisor_discrepancy_marked_products} with the new interval and divisor sets still at $x$. Extend by zero. Let $p_f$ be the sum of the coefficients.
\end{definition}

\begin{definition}[Shifted average]\label{def:divisor_discrepancy_shifted_average}
For the data of Definitions~\ref{def:divisor_discrepancy_shifted_sums} and~\ref{def:divisor_discrepancy_small_primes} put $a_g(m):=\mathbf1_{I_x}(m)g(m)/(mh_x)$. Write $S_x(\mathcal A,g)$ for the sum of \DHLdef{def:divisor_discrepancy_shift_error} with $a_g$ in place of $f$, and $R_x(\mathcal A,g):=R(\mathcal A,a_g)$.
\end{definition}

\begin{definition}[Local factor]\label{def:divisor_discrepancy_local_factor}
Let $v_p$ count the unit residues satisfying the prescription at $p\mid W$. In the sum below retain tuples giving one consistent unit class modulo $q$. Set $C_x(\mathcal A):=(\prod_{p\mid W}\frac{v_p}{p-1})\sum_{\boldsymbol e:q\in\mathcal A}c_{\boldsymbol e}/\varphi(q)$.
\end{definition}

\begin{lemma}[Coprime means]\label{lem:divisor_discrepancy_coprime_means}
For $\mathcal A\subseteq[1,x]$ we have $S_x(\mathcal A,f)=C_x(\mathcal A)\mathcal A_x(f)+R_x(\mathcal A,f)+O(x^{-.084+o(1)})$.
\end{lemma}
\begin{proof}
By the support of the marked factors all prime divisors of $m$ exceed or equal $m^{.084}$. The argument of \DLT{discrepancy_divisor_expansion} bounds $f$ uniformly. In particular $(m,W)=1$ on this support. For a fixed expanded unit class modulo $Q=qd$, $d\mid W$, the difference between the unrestricted mass and the mass coprime to $Q$ is at most
\[
 \sum_{(m,Q)>1}|a_f(m)|
 \ll\frac1{h_x}\sum_{\substack{p\mid q\\p\ge x^{.084}}}\sum_{m\in I_x,\ p\mid m}\frac1m
 \ll x^{-.084}\ell,
\]
where the first bound groups the discarded integers by a shared prime. For the second there are at most eleven such primes, and the sum over multiples is at most $(1+h_x\ell)/p$ by harmonic summation since $p\le x$.

The coprime means carry the divisor $\varphi(Q)$ in the denominator. At each $Q$ the total absolute coefficient is at most $\tau(Q)^{O(1)}\ell^{O(1)}$ by the unique splitting at $w$ in \DLT{divisor_discrepancy_shifted_transfer}. Summing the cost over $Q\le xW\le x^2$ gives the stated error by the reciprocal divisor sum in \DLT{divisor_discrepancy_positive_majorants}. Nonunit classes again contribute zero. For the unrestricted mass, an allowed set at $p$ contributes $v_p/(p-1)$ and a forbidden set contributes one minus the fraction of excluded units, also $v_p/(p-1)$. The Chinese remainder theorem multiplies these factors and gives the factor $1/\varphi(q)$ for the class on the remaining primes. This gives exactly $C_x(\mathcal A)\mathcal A_x(f)$.
\end{proof}

\begin{lemma}[Logarithmic transfer]\label{lem:divisor_discrepancy_logarithmic_transfer}
For $a_f$ the errors in Lemmas~\ref{lem:divisor_discrepancy_full_marked_products} and~\ref{lem:divisor_discrepancy_remaining_shift_error} are $O_A(\ell^{-A})$. This includes the prime indicator $f:=P$.
\end{lemma}
\begin{proof}
Cover $I_x$ by $O(1+h_x\ell)$ disjoint intervals, each contained in $[X,2X)$ with $X\ge x$, by splitting at powers of two times $x$. On each interval allow any further subinterval. The two endpoint cuts are among those of \DHLdef{def:divisor_discrepancy_cuts_on_product}. The representation in \DLT{discrepancy_divisor_expansion} still uses only bounded total absolute weight, since the sets at $x$ are kept fixed and their endpoints are arbitrary thresholds at scale $X$. The primes in a contributing tuple are at least $X^{.084}$. For $P$ take the single prime variable with no divisor sums. Since $s=0$ on primes, its part on $s\ge v$ vanishes for every positive $v$.

Both density and modulus cutoffs at $x$ are admissible at $X$. Indeed increasing $Y$ preserves $D_j(Y)$ by induction on $j$. For an enlarged parameter $Y'$ and $U\le Yq$ use the original factors. For $Yq<U\le Y'q$ take the second factor $q$ by the inclusions of \DLT{divisor_discrepancy_adding_small_primes}. The presieving cutoff still satisfies its size bound. To use the reduction of \DLT{divisor_discrepancy_remaining_shift_error}, first restrict the coefficients to $q\le x^{b_j}$ and apply the full estimate there. For each original group, keep $z$ fixed at its value computed at $x$. Its moduli are at most $X^z$. Apply the proof of \DLT{divisor_discrepancy_large_subsums_on_group} with the same threshold and parameters at scale $X$. Thus neither the modulus groups nor their cuts change in partial summation.

The resulting unweighted errors are $O_D(X\ell^{-D})$ uniformly on subintervals for every fixed $D>0$. Partial summation with $1/m$ costs at most $2/X$ on each interval. Summation and division by $h_x$ cost $O(\ell)$, absorbed by taking $D=A+2$.
\end{proof}

\begin{definition}[Composite part]\label{def:divisor_discrepancy_composite_part}
Write $g:=f-p_fP$ on $I_x$, zero elsewhere. For $\mathcal A:=\mathcal A_j(t_{jn})$ put $M_x:=S_x(\mathcal A,P)-C_x(\mathcal A)\mathcal A_x(P)$.
\end{definition}

\begin{lemma}[Prime atom]\label{lem:divisor_discrepancy_prime_atom}
For fixed $A>0$, $S_x(\mathcal A,f)=C_x(\mathcal A)\mathcal A_x(f)+p_fM_x+T_{jn}(a_g)+O_A(\ell^{-A})$.
\end{lemma}
\begin{proof}
Every marked factor is one at a prime. For primes in $I_x$ the divisor sums also equal one since only $d=1$ contributes and $\lambda_D(1)=1$. Thus $g$ vanishes at every prime. The proof of \DLT{divisor_discrepancy_coprime_means} applies to $P$ with the same error. Subtract $p_f$ times that identity from the identity for $f$. The difference of the two shift errors is $R_x(\mathcal A,g)$ by linearity. Apply \DLT{divisor_discrepancy_logarithmic_transfer} to the difference and move the actual prime sum to the right. The remaining discrepancy involves only squarefree composites of orders two through eleven. The local mass in the formula is exact even when $C_x(\mathcal A)$ grows with $x$.
\end{proof}

\subsection{Distribution with a free integer factor}\label{subsec:free_factor_distribution}

\begin{definition}[Group parameters]\label{def:factor_support_group_parameters}
Fix a group of \DHLdef{def:divisor_discrepancy_residual_moduli}. At scale $X\ge x$ use $\delta:=d_j$, $\omega:=\max\{.0093,(z-.5)/2+10^{-8}\}$ and $\epsilon:=10^{-8}$. Write $\mathcal E,\mathcal E^*$ for $\mathcal E_1,\mathcal E_1^*$ at $X$ and $\ell_X:=\log X$.
\end{definition}

\begin{definition}[Factor boundaries]\label{def:factor_support_boundaries}
Put $\theta:=\max\{1/3,1/4+7\omega+2\delta+10^{-6}\}$, $\sigma:=1/30+56\omega/15+4\delta/15+10^{-6}$ and $\rho:=1/2+\sigma+10^{-6}$. Call a factor of $m$ large if it exceeds $m^\theta$.
\end{definition}

\begin{lemma}[Available ranges]\label{lem:factor_support_available_ranges}
We have $\theta<.388$, $.568<\rho<.607$, $\theta+\rho<1$ and the two parameter inequalities of \DHLdef{def:three_factor_support_range}.
\end{lemma}
\begin{proof}
The bounds on $z$ in \DLT{divisor_discrepancy_scales_for_each_group} give $.0093\le\omega\le.01965031$. Even with $\delta=.000191$, the second argument of the maximum for $\theta$ is at most $.38793517$. Substitution gives $.068<\sigma<.1069$, and $108\cdot.0093>1$. The strict lower bound on $15\sigma$ follows from the added $10^{-6}$.
\end{proof}

\begin{lemma}[Completion]\label{lem:factor_support_completion}
For squarefree $l$, any interval $I$ of length $M$ and $A\in\mathbb Z$, the sum of $e_l(A\bar u)$ over $u\in I$ coprime to $l$ is $\ll l^{o(1)}(1+M/l)\sqrt{l(l,A)}$.
\end{lemma}
\begin{proof}
For each additive twist $e_l(ku)$ the complete sum factors by the Chinese remainder theorem. At $p\mid l$ the inverse coefficient is $A$ times a unit. Use Lemma~\ref{lem:weil_kloosterman_bound} when $p\nmid A$ and the bound $p$ otherwise. Their product is at most $l^{o(1)}\sqrt{l(l,A)}$, since a fixed constant per prime is bounded by $p^\eta$ for all sufficiently large $p$ at each fixed $\eta>0$. Remove complete periods. For a remaining interval of length below $l$ its normalized Fourier coefficients have absolute sum $O(\log(2l))$ by geometric summation, bounding the term at $0<|k|\le l/2$ by $1/(2|k|)$. Fourier inversion gives the result.
\end{proof}

\begin{definition}[A divisor of the modulus]\label{def:factor_support_divisor_of_modulus}
Use a dyadic range $Q\le q<2Q$ from \DHLdef{def:factor_support_group_parameters}, $Q\ge X^{.499}$. For each $q$ choose $q=rs$ with $X^{.36-\delta}\le r\le X^{.36}$ by \DHLdef{def:divisor_discrepancy_dense_divisors}. For fixed $r$ put $S:=Q/r$ and sum over the assigned $s$. Use coherent unit classes $b_q$, a coefficient $\alpha$ at $M\ll X^{1/2}$ and $0<|h|\le H$.
\end{definition}

\begin{lemma}[Reciprocal sums]\label{lem:factor_support_reciprocal_sums}
We have
\[
 \sum_s|\sum_{(u,rs)=1}\alpha(u)e_{rs}(hb_{rs}\bar u)|\ll X^{o(1)}(M(SM+X^{.001}S^2Q\sqrt{H/r}))^{1/2}.
\]
\end{lemma}
\begin{proof}
Choose phases for the absolute values. Cauchy--Schwarz in $u$ costs $\sum_u|\alpha(u)|^2\ll MX^{o(1)}$ in the squared bound by \DLT{divisor_discrepancy_convolution}. Expand the remaining square on the whole support interval. The diagonal is $O(SM)$. For $s_1\ne s_2$ put $g:=(s_1,s_2)$, $l:=rs_1s_2/g$. The two unit restrictions become $(u,l)=1$. The same local classes give a common lift $b_l$. The phase is $e_l(A\bar u)$ with $A:=hb_l(s_2-s_1)/g$. We have
\[
 (l,A)\le |h|g(r,s_2-s_1),\qquad l(l,A)\le 4Q^2H(r,s_2-s_1)/r,
\]
where the first bound follows since $(s_2-s_1)/g$ is coprime to both $s_i/g$, and the second substitutes $s_i<2Q/r$. Also $l\ge Q$, so $1+M/l\ll X^{.001}$. Each nonzero difference occurs $O(S)$ times. Summing $\sqrt{(r,k)}$ over $1\le k\le 2S$ costs at most $2S\sum_{d\mid r}d^{-1/2}$ by counting multiples. \DLT{factor_support_completion} now gives the off-diagonal term, since $\tau(r)=X^{o(1)}$ by the elementary divisor bound. Indeed for fixed $\eta>0$, $a+1\le p^{a\eta}$ for large primes, and the finitely many remaining primes cost bounded factors depending on $\eta$.
\end{proof}

\begin{lemma}[Free integer factor]\label{lem:free_integer_factor_support}
For a coefficient $\alpha$ at $M$ and smooth $\psi$ at $N\gg X^\theta$ with $MN\asymp X$, we have $\alpha*\psi\in\mathcal E$.
\end{lemma}
\begin{proof}
For $N\le X^{1/2}$ take $s:=1/2-\theta+5\cdot10^{-7}$ in Lemma~\ref{lem:single_smooth_factor_estimate}. Its strict inequality holds by \DHLdef{def:factor_support_boundaries}. For $N>X^{1/2}$ write $\psi(v):=\Psi(v/N)$ and take $\widehat\Psi$ to be its profile's Fourier transform with kernel $e_1(-ty)$. For $(u,q)=1$ the sum over $v\equiv b_q\bar u\pmod q$ is
\[
 \frac Nq\sum_{h\in\mathbb Z}\widehat\Psi(hN/q)e_q(hb_q\bar u),
\]
where the formula follows by integrating the Fourier coefficients of the smooth periodization of $\Psi(\cdot/N)$ with period $q$. The constant coefficient cancels in $\Delta$. For $Q\le q<2Q$ keep $0<|h|\le H:=X^{.001}Q/N$. Integration by parts $k$ times bounds the transform by $O_k(\ell_X^{C_k}(1+|h|N/q)^{-k})$, so the omitted tail is smaller than any power of $X^{-1}$ after summation by choosing $k$ sufficiently large.

It remains to treat $H\ge1$, whence $X^{.499}\le Q\le X^{.54}$ and $H\le X^{.041}$. The mean of the phase over unit classes is bounded by $(q,h)/\varphi(q)$ by factoring into prime sums. Thus the total cost of the means is $\ll X^{1+o(1)}H^2/Q$. For the selected classes use \DLT{factor_support_reciprocal_sums} for each frequency, bounding the outside transform factor by $X^{o(1)}N/Q$. Since $\sum_r S\ll Q\log X$, division by $X$ bounds the result by
\[
 X^{o(1)}\max_r H(S^{-1}+X^{.001}Q\sqrt{H/r}/M)^{1/2}.
\]
Here $H^2/S\le X^{-.057}$ since $S\ge X^{.139}$. The other squared term satisfies
\[
 \frac{X^{.001}QH^{5/2}}{M\sqrt r}\ll
 \frac{X^{.0035}Q^{7/2}}{X N^{3/2}\sqrt r}\le X^{-.0364},
\]
where the first step substitutes $H$ and $MN\asymp X$, and the second uses $N>X^{1/2}$, $Q\le X^{.54}$ and $r\ge X^{.3598}$. Summing over dyadic ranges proves membership in $\mathcal E^*$. Lemmas~\ref{lem:divisor_discrepancy_convolution} and~\ref{lem:divisor_weight_discrepancy} give the assertion in both ranges.
\end{proof}

\begin{definition}[Factor lists]\label{def:supported_factor_lists}
Write $\mathcal P(a)$ for the multiset of prime factors of $a$ with multiplicity. For a multiset $U$ of numbers $>1$ use $\pi U$ for its product, $\mu(U)$ for $(-1)^{\#U}$ on distinct entries and zero otherwise. Sum over submultisets once per multiplicity vector. Use $+$ for multiset union with multiplicity.
\end{definition}

\begin{definition}[Evaluation on a list]\label{def:factor_support_evaluation_on_list}
Put $f_z:=f\mathbf1_{s<v_j(z)}$ in \DHLdef{def:divisor_discrepancy_marked_sums}, also allowing $f:=P$. For $\pi U=m$ define $F_m(U)$ by applying the ordered cuts of \DLT{discrepancy_divisor_expansion} for $f_z$ to the sorted entries, omitting primality. For $P$ test for one entry. Extend by zero off $I_x$.
\end{definition}

\begin{lemma}[Formal cuts]\label{lem:factor_support_formal_cuts}
We have $F_m(\mathcal P(m))=f_z(m)$. Each evaluation uses a sum of bounded total absolute weight of tests with uniformly bounded numbers of monomial cuts.
\end{lemma}
\begin{proof}
In the expansion keep strict ordering, the bound of eleven entries and the lower bound $m^{.084}$ on each entry. Failures, including repeated entries, give zero. For each fixed choice of the indices of the expansion, the remaining tests are those of \DLT{discrepancy_divisor_expansion}, with $s<v_j(z)$ given by finitely many subproduct tests. The same expansion works on $I_x$ as in \DLT{divisor_discrepancy_logarithmic_transfer}. Use $M:=\lceil x^{1+h_x}\rceil$ in the telescoping identity there. Fix this expression for all evaluations, using real entries in the comparisons. At actual prime lists the expansion is exact. For $P$ use just the length test on $I_x$.
\end{proof}

\begin{definition}[One unspecified factor]\label{def:unspecified_factor_support}
For $m>1$ and $\pi U<m^{1-\theta}$ put $G_m(U):=F_m(U+\{m/(\pi U)\})$. Such $U$ contains at most one large entry. For $U=\{p\}+V$ with $p$ large set $Y_m(p,V):=(G_m(U)-G_m(V))/(2-\mathbf1_{p\pi U=m})$.
\end{definition}

\begin{definition}[Coefficients containing a large entry]\label{def:factor_support_coefficients_containing_large_entry}
For $U=\{p\}+V$ as in Definition~\ref{def:unspecified_factor_support}, put $\lambda_m(U):=\sum_{D\subseteq V}\mu(V-D)Y_m(p,D)$. Here $p$ may be any real number above $m^\theta$.
\end{definition}

\begin{definition}[Coefficients with small entries]\label{def:factor_support_coefficients_with_small_entries}
For $\pi U<m^{1-\theta}$ with no large entry put
\[
 B_m(U):=G_m(U)-\sum_{D\subseteq U:\ m^\theta\pi D<\pi U}\lambda_m(\{m/(\pi U)\}+D),\qquad
 \lambda_m(U):=\sum_{V\subseteq U}\mu(U-V)B_m(V).
\]
\end{definition}

\begin{definition}[Divisor sum]\label{def:factor_support_divisor_sum}
Set $\lambda_m(U):=0$ when $\pi U\ge m^{1-\theta}$. For $\pi T=m$ put $L_m(T):=\sum_{U\subseteq T}\lambda_m(U)$ and $D_m(T):=F_m(T)-L_m(T)$. On integers put $L(m):=L_m(\mathcal P(m))$.
\end{definition}

\begin{lemma}[Large entries]\label{lem:factor_support_large_entries}
For every list $T$ of product $m$ containing a large entry we have $D_m(T)=0$.
\end{lemma}
\begin{proof}
There are at most two large entries since $3\theta\ge1$. For any multiset $U$, $\sum_{V\subseteq U}\mu(V)$ equals one for the empty multiset and zero otherwise, by multiplying the factors $1-1$ for its distinct entries. Thus summing either coefficient formula over the corresponding submultisets inverts the sum with $\mu$.

For exactly one large entry $p$, write $T=\{p\}+U$. All submultisets of $U$ occur, since $\pi U=m/p<m^{1-\theta}$. Their sum is $B_m(U)$. The remaining retained terms are precisely the terms subtracted in $B_m(U)$, since $p\pi D<m^{1-\theta}$ is equivalent to $m^\theta\pi D<\pi U$. This leaves $G_m(U)=F_m(T)$.

For two large entries $p,q$ write $T=\{p,q\}+U$. Now $\pi U<m^{1-2\theta}\le m^\theta$. The sum on $U$ alone is $B_m(U)=G_m(U)$. No retained submultiset contains both entries. Each of $p,q$ can be joined to every submultiset of $U$, since omission of the other leaves product below the cutoff. For $p\ne q$ the two sums are $Y_m(p,U)$ and $Y_m(q,U)$ by inversion. Each equals $(F_m(T)-G_m(U))/2$. For $p=q$ only one such sum occurs and its denominator is one. In either case the total is $F_m(T)$.
\end{proof}

\begin{lemma}[Variation in the product]\label{lem:factor_support_variation_in_product}
On $[X,2X)$ the function $m\mapsto\lambda_m(\mathcal P(d))$ has supremum and total variation $\ll\tau(d)^C\ell_X^C$ for some fixed $C$, uniformly in integers $d\ge1$.
\end{lemma}
\begin{proof}
Use the formulas also for real $m$. It suffices to treat $d<(2X)^{1-\theta}$. Each submultiset choice costs at most $\tau(d)$ possibilities and there is a bounded number of nested choices. The possible distinguished entries are among $O(\ell_X)$ factors or are of the form $m/(\pi V)$ for a fixed submultiset $V$. The latter is large and each term in the subtraction is in the domain of \DHLdef{def:factor_support_coefficients_containing_large_entry} by the strict cutoff there.

Fix all choices and a test of \DLT{factor_support_formal_cuts}. Every entry used is a constant times a power of $m$. Each size comparison, equality, ordering and support test therefore changes truth at most twice, with constant tests evaluated exactly. The number of comparisons is at most polynomial in $\ell_X$ even when testing all entries for largeness. Multiset differences among the integer prime factors are fixed, and in the subtraction the distinguished entry exceeds all the others. Each resulting bounded term has variation at most a fixed power of $\ell_X$. Summing the absolute weights and the choices proves the estimate.
\end{proof}

\begin{lemma}[Distribution of the divisor sum]\label{lem:factor_support_distribution_of_divisor_sum}
For every subinterval $I\subseteq[X,2X)$ we have $\mathbf1_I L\in\mathcal E$ uniformly in $I$.
\end{lemma}
\begin{proof}
Put $c_d(m):=\mathbf1_I(m)\lambda_m(\mathcal P(d))$, extended by zero. The extension costs at most twice the supremum in variation. We have $\mathbf1_I(m)L(m)=\sum_{dv=m}c_d(dv)$. Partition $v$ by the smooth functions of \DLT{divisor_discrepancy_products_with_sharp_cuts} with logarithmic width $h:=\ell_X^{-B}$, taking $B$ sufficiently large. For a piece $\psi_N$ centered at $N$, replace $c_d(dv)$ by $c_d(dN)$. Bound the error by the variation $b_N(d)$ of $c_d$ on $[dNe^{-h},dNe^h]$ times the nonnegative partition function.

Every relevant piece has $d\asymp X/N$, $d<(2X)^{1-\theta}$ and $N\gg X^\theta$. Both coefficient sequences obey \DLT{factor_support_variation_in_product}. Lemma~\ref{lem:free_integer_factor_support} gives $\mathcal E$ for the approximant and for the positive majorant, increasing the saving to cover the $\ell_X^{O_B(1)}$ pieces. For each $d$, bounded overlap gives $\sum_N b_N(d)\ll\tau(d)^C\ell_X^C$. The total majorant mass is
\[
 \ll \sum_{d<(2X)^{1-\theta}}(1+hX/d)\tau(d)^C\ell_X^C
 \ll (X^{1-\theta}+hX)\ell_X^{O(1)},
\]
where the first bound counts integers in the support of each piece and the second applies the divisor moments of \DLT{divisor_discrepancy_convolution} and partial summation. The exponents here are independent of $B$. Apply the discrepancy inequality in the proof of \DLT{divisor_discrepancy_positive_majorants} to this majorant, choosing $B$ after the desired saving and divisor weight.
\end{proof}

\begin{definition}[Three distinguished factors]\label{def:factor_support_three_distinguished_factors}
Use $\boldsymbol u\in\mathcal T_m$ for triples with $1<u_i\le m^\theta$ and $u_i u_k\ge m^\rho$ for all $i\ne k$. Write $[\boldsymbol u]$ for their multiset, $w(\boldsymbol u)$ for the product of factorials of its multiplicities and $\boldsymbol e\boldsymbol u:=(e_i u_i)_{i=1}^3$.
\end{definition}

\begin{definition}[Three integer variables]\label{def:factor_support_three_integer_variables}
Sum over positive integers in ordered slots, with $m=a\prod_{i=1}^3 e_i u_i$. Put
\[
 J(m):=\frac16\sum_{\boldsymbol u,\,\boldsymbol e\boldsymbol u\in\mathcal T_m}
 w(\boldsymbol e\boldsymbol u)D_m(\mathcal P(a)+[\boldsymbol e\boldsymbol u])\prod_{i=1}^3\mu(e_i),\qquad E_z(m):=f_z(m)-L(m)-J(m).
\]
\end{definition}

\begin{lemma}[Sizes of the three variables]\label{lem:factor_support_sizes_of_three_variables}
If $m=d u_1u_2u_3$ with $d\ge1$ and $\boldsymbol u\in\mathcal T_m$, then $d<m^{.148}$ and $u_i\ge m^{\rho-\theta}>m^{.18}$.
\end{lemma}
\begin{proof}
Multiplying the three pair inequalities gives $d\le m^{1-3\rho/2}$. Dividing any pair inequality by the upper bound for one factor gives the other estimate. Apply \DLT{factor_support_available_ranges}.
\end{proof}

\begin{lemma}[Exact support]\label{lem:exact_factor_support}
If $E_z(m)\ne0$ on $I_x$, then $m$ has at least four prime factors with multiplicity. The largest three $p_1\ge p_2\ge p_3$ satisfy $p_1\le m^\theta$ and $p_2p_3<m^\rho$.
\end{lemma}
\begin{proof}
For a large prime factor, \DLT{factor_support_large_entries} gives $L(m)=f_z(m)$ and $J(m)=0$ since every $u_i$ is at most $m^\theta$ and the complementary product is below $m^{.148}$ by \DLT{factor_support_sizes_of_three_variables}. Otherwise there are at least three prime factors since $2\theta<1$. Suppose $p_2p_3\ge m^\rho$. Then $\boldsymbol p:=(p_1,p_2,p_3)\in\mathcal T_m$. Set $b:=m/(p_1p_2p_3)$. In every summand of $J$, each $u_i$ contains one of the $p_i$ since $b<m^{.148}$ whereas $u_i>m^{.18}$. Thus each contains exactly one, counting multiplicity.

Fix a distinct ordering $\boldsymbol q$ of these three values and write $u_i=q_i r_i$, $k_i:=e_i r_i$. For fixed $a\prod_i k_i=b$ with $\boldsymbol k\boldsymbol q\in\mathcal T_m$, every $e_i\mid k_i$ is allowed. Indeed $q_i\le u_i\le k_i q_i$ preserves the lower pair and upper individual bounds. The weight and the list in $D_m$ depend only on $a,\boldsymbol k,\boldsymbol q$. The remaining multiplier is $\prod_i\sum_{e_i\mid k_i}\mu(e_i)$, which is zero unless all $k_i=1$, when it is one. There are $6/w(\boldsymbol p)$ distinct orderings. Consequently $J(m)=D_m(\mathcal P(m))$, including ties. Finally for exactly three prime factors $p_2p_3=m/p_1\ge m^{1-\theta}>m^\rho$ by \DLT{factor_support_available_ranges}.
\end{proof}

\begin{lemma}[Cuts for the three variables]\label{lem:factor_support_cuts_for_three_variables}
At fixed $d:=a\prod_i e_i$, the coefficient of $\boldsymbol u$ in $\mathbf1_I J$, $I\subseteq[X,2X)$ an interval, is a sum of monomial tests of total absolute weight $\ll\tau(d)^C\ell_X^C$.
\end{lemma}
\begin{proof}
Here each summand uses at most $O(\ell_X^C)$ comparisons with exponent vectors from a fixed finite set. Include $\boldsymbol u\in\mathcal T_m$ and the interval test in every summand. There are at most $\tau(d)^3$ choices for $a,\boldsymbol e$. The three entries $e_i u_i$ exceed $d$ by \DLT{factor_support_sizes_of_three_variables}, so equality with any prime from $a$ is impossible. Split into the finitely many equality patterns of these entries to fix $w$, submultiset multiplicities and the corresponding values of $\mu$.

Each submultiset selection costs at most $8\tau(d)$ choices. Expand $L_m$ through Definitions~\ref{def:factor_support_coefficients_containing_large_entry} and~\ref{def:factor_support_coefficients_with_small_entries} with their domain tests. There are boundedly many such selections in each nested term. Every selected product is a constant times a monomial in the $u_i$. This remains true for an added entry $m/(\pi U)$ since $m=d\prod_i u_i$. The added large entry in the subtraction is distinct from all the selected small entries. Each variable occurs at most three times in a submultiset product before the divisions, and there are boundedly many divisions. The tests of \DLT{factor_support_formal_cuts} use at most eleven entries when nonzero. Hence the new exponents come from a fixed finite set. Testing the prime factors of $a$ and evaluating the cuts costs at most a fixed power of $\ell_X$ comparisons. Summing the absolute weights proves the claim.
\end{proof}

\begin{lemma}[Distribution of the three variables]\label{lem:factor_support_distribution_of_three_variables}
For every subinterval $I\subseteq[X,2X)$ we have $\mathbf1_I J\in\mathcal E$ uniformly in $I$.
\end{lemma}
\begin{proof}
Partition the $u_i$ as in \DLT{factor_support_distribution_of_divisor_sum} with width $h:=\ell_X^{-B}$. For each box of scales $N_i$ and each $d$, evaluate tests constant in the variables exactly. Keep terms of \DLT{factor_support_cuts_for_three_variables} true throughout the box, and majorize terms varying on it by their absolute weights. Use only boxes meeting the respective tests. Both the kept and the majorizing coefficients, summed at $d$, have the bound of that lemma. Their scale is $M:=\max\{1,X/(N_1N_2N_3)\}$ and $MN_1N_2N_3\asymp X$. Every used box satisfies
\[
 N_i\gg X^{\rho-\theta},\qquad N_i\ll X^\theta,\qquad N_iN_k\gg X^\rho\quad(i\ne k),
\]
where the first bound follows from \DLT{factor_support_sizes_of_three_variables} and the others from the defining cuts, since the logarithmic widths are $O(h)$. We have $\theta<1/2-\sigma$ and $\rho-\theta>2\sigma$ by \DLT{factor_support_available_ranges}. Lemmas~\ref{lem:factor_support_three_smooth_factors}, \ref{lem:divisor_discrepancy_convolution} and~\ref{lem:divisor_weight_discrepancy} give $\mathcal E$ for both sums after increasing the saving for $\ell_X^{O_B(1)}$ boxes.

For fixed $d$ each varying test puts the entire box in one of its logarithmic boundary strips of width $O(h)$. Fix two variables and use a third with nonzero exponent. If the fixed product is $v$, the third has $O(1+hX/(dv))$ choices and $v\ll X^{1-.18}/d$ by \DLT{factor_support_sizes_of_three_variables}. These bounds apply to the full box with absolute scale factors. Counting pairs and summing reciprocals as in \DLT{divisor_discrepancy_boundary_count} gives $O((X^{1-.18}+hX)\ell_X^2/d)$ tuples per strip. The partition sums to one, so summing the absolute weights and the comparisons gives total mass
\[
 \ll (X^{1-.18}+hX)\ell_X^{O(1)}\sum_{d\le 4X}\tau(d)^C/d
 \ll (X^{1-.18}+hX)\ell_X^{O(1)},
\]
where the second bound follows by the divisor moments of \DLT{divisor_discrepancy_convolution}. Neither logarithmic exponent depends on $B$. The majorant argument of \DLT{factor_support_distribution_of_divisor_sum} proves the assertion.
\end{proof}

\begin{definition}[Upper endpoint of the bilinear range]\label{def:factor_support_upper_endpoint_of_bilinear_range}
Use $\omega,D$ of \DHLdef{def:divisor_discrepancy_subsum_thresholds}. Set $u_j(z):=1/2-2\omega-c_j^*-10^{-7}$ with $c_1^*:=c_2^*:=.005$ and $c_3^*:=D$.
\end{definition}

\begin{lemma}[Extended group range]\label{lem:factor_support_extended_group_range}
\DLT{divisor_discrepancy_scales_for_each_group} holds with upper endpoint $u_j(z)+5\cdot10^{-8}$.
\end{lemma}
\begin{proof}
Keep the lower endpoint and all parameters of that lemma. For $j=1,2$ the upper endpoint is below $1/2-2\omega-.005$. For $j=3$ it is below $1/2-2\omega-D$. These are the only upper restrictions on $\gamma$ in Definitions~\ref{def:divisor_discrepancy_shorter_scales} and~\ref{def:divisor_discrepancy_incidence_range}.
\end{proof}

\begin{definition}[A further cut]\label{def:factor_support_further_cut}
Fix $0<\eta<1$. Write $m=b\prod_{i=1}^r t_i$ using all prime factors $t_i\ge m^\eta$ in increasing order with ties. Put $\chi_z(m):=1$ if a subproduct of the $t_i$, optionally multiplied by $b$, lies in $[m^{v_j(z)},m^{u_j(z)}]$ and includes at least one $t_i$. Otherwise put $\chi_z(m):=0$.
\end{definition}

\begin{lemma}[Coefficients with fixed small factors]\label{lem:factor_support_coefficients_with_fixed_small_factors}
For fixed $b$ and $r$, the ordered prime tuple weight $\mathbf1_I\chi_z E_z$ has the cut representation of \DLT{factor_support_cuts_for_three_variables} with $b$ in place of $d$.
\end{lemma}
\begin{proof}
Here $I\subseteq[X,2X)$ is any subinterval. There are at most $1/\eta$ prime variables. Require $t_i\ge m^\eta$ and the largest prime of $b$ to be below $m^\eta$, using $1$ for the largest prime of $1$. These are monomial tests after substituting $m=b\prod_i t_i$. Split the cut of \DHLdef{def:factor_support_further_cut} by the first witnessing choice in a fixed order. This is a bounded list of Boolean tests. Split ties among the $t_i$ before choosing any divisors. No $t_i$ divides $b$.

For $F_m$ and $L_m$ proceed as in \DLT{factor_support_cuts_for_three_variables}, choosing submultisets of $\mathcal P(b)+[\boldsymbol t]$. Each choice costs at most $2^r\tau(b)$ possibilities. For $J$ assign the prime multiplicities of this same multiset to the seven ordered factors $a,e_i,u_i$. Each assignment occurs once by unique factorization, with at most $(2^r\tau(b))^6$ possibilities since the seventh factor is determined. The values of $\mu(e_i)$ are fixed by the assignments. Every $e_i u_i$ is a monomial times a constant. Test the two triple conditions and all ties of the three entries. They exceed $a$ by \DLT{factor_support_sizes_of_three_variables}. Thus the three entries cannot coincide with a prime of $a$. The prime list of $a$ itself consists of selected primes of $b$ and selected $t_i$. Expanding the list formulas now has the same bounds as before. The exponents belong to a fixed finite set for fixed $\eta$. The domain, ordering and first witness tests are retained in each term.
\end{proof}

\begin{lemma}[Selected discrepancy]\label{lem:factor_support_selected_discrepancy}
For fixed $A>0$, $R_x(\mathcal B_{jn}(z),\chi_z E_z)\ll_{A,\eta}\ell^{-A}$.
\end{lemma}
\begin{proof}
Use the parameters of \DLT{divisor_discrepancy_large_subsums_on_group} at scale $X$ on an interval $I\subseteq[X,2X)$ in $I_x$. The assertion is immediate when $v_j(z)>u_j(z)$. Otherwise use the disjoint intervals of \DLT{divisor_discrepancy_distribution_with_large_subsum} on each $t_i$ at width $h:=\ell_X^{-B}$. Fix the first witnessing choice, including the decision on $b$, and the box. For each $b$ keep weights of tests true throughout the box and bound varying tests by their absolute weights. Retain only tests meeting the domain. Both sequences on $b$ have size $\ll\tau(b)^C\ell_X^C$ by \DLT{factor_support_coefficients_with_fixed_small_factors}. For lower endpoints $N_i$ put $M:=\max\{1,X/\prod_i N_i\}$. Then $b\asymp M$ on these sequences. A scale equal to one allows the unit at one.

The group of the witness is a convolution of prime intervals and, if chosen, the sequence on $b$. Its scale $N$ is the product of the corresponding scales. Since the box meets the witness condition,
\[
 v_j(z)-5\cdot10^{-8}\le \log_X N\le u_j(z)+5\cdot10^{-8}
\]
for sufficiently large $X$. At least one prime interval in this group has scale $\gg X^\eta$. Thus the group has $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}, even if the sequence on $b$ is arbitrary within its bound. The other group is a coefficient at the complementary scale. \DLT{factor_support_extended_group_range} and the bilinear argument of \DLT{divisor_discrepancy_large_subsums_on_group} give the weighted estimate on the whole box for both sequences. This uses prime intervals without imposing ordering or distinctness inside the convolutions.

For fixed $b$ each varying comparison with nonzero exponent vector puts the box in a strip of width $O(h)$. A variable with nonzero exponent is $\gg X^\eta$ everywhere in the box. Fixing the other variables as in \DLT{factor_support_distribution_of_three_variables} gives $O_\eta((X^{1-\eta}+hX)\ell_X^r/b)$ integer tuples per strip. Constant comparisons are evaluated exactly. Summing over disjoint boxes and using the weight and cut bounds of \DLT{factor_support_coefficients_with_fixed_small_factors} gives mass $O_\eta((X^{1-\eta}+hX)\ell_X^{O(1)})$ by \DLT{divisor_discrepancy_convolution}. Thus the positive majorant argument of \DLT{divisor_discrepancy_positive_majorants} absorbs the boundary terms. Increase the saving for the $\ell_X^{O_{B,\eta}(1)}$ boxes. The multiplicity bound of \DLT{divisor_discrepancy_shifted_transfer} and partial summation of \DLT{divisor_discrepancy_logarithmic_transfer} give the assertion.
\end{proof}

\begin{definition}[Discrepancy on the remaining integers]\label{def:factor_support_discrepancy_on_remaining_integers}
Fix $0<\eta<1$. For $\mathcal A:=\mathcal A_j(t_{jn})$ put $U_{jn}(f):=\sum_z R_x(\mathcal B_{jn}(z),(1-\chi_z)E_z)$. Compute the parameters and both sums $L,J$ separately for each group. Use only the unit classes of \DHLdef{def:divisor_discrepancy_shift_error}.
\end{definition}

\begin{lemma}[Reduction to four or more factors]\label{lem:factor_support_reduction_to_four_or_more_factors}
For $f$ of \DHLdef{def:divisor_discrepancy_marked_sums} or $P$ and each fixed $A>0$, $S_x(\mathcal A,f)=C_x(\mathcal A)\mathcal A_x(f)+U_{jn}(f)+O_{A,\eta}(\ell^{-A})$.
\end{lemma}
\begin{proof}
We have
\[
 \begin{aligned}
 S_x(\mathcal A,f)-C_x(\mathcal A)\mathcal A_x(f)
 &=R_x(\mathcal A,f)+O(x^{-.084+o(1)})\\
 &=\sum_z R_x(\mathcal B_{jn}(z),f_z)+O_A(\ell^{-A}),
 \end{aligned}
\]
where the first step follows from \DLT{divisor_discrepancy_coprime_means} and the second from \DLT{divisor_discrepancy_logarithmic_transfer}. Use $f_z=E_z+L+J$ only inside the linear discrepancy. This keeps the coprime means of $L$ and $J$ intact.

On any subinterval at scale $X\ge x$ in $I_x$, the expanded modulus $Q=qd$ with $d\mid W$ is squarefree and lies in $D_1(X^{d_j})$ by Lemmas~\ref{lem:divisor_discrepancy_adding_small_primes} and~\ref{lem:divisor_discrepancy_logarithmic_transfer}. Moreover $Q\le x^zW\le X^{z+10^{-8}}$ for large $x$, within the range of \DHLdef{def:factor_support_group_parameters}. The class choices and coefficient multiplicities are bounded as in \DLT{divisor_discrepancy_shifted_transfer}. Lemmas~\ref{lem:factor_support_distribution_of_divisor_sum} and~\ref{lem:factor_support_distribution_of_three_variables} give an unweighted error $O_D(X\ell^{-D})$ for each of the two sums for every fixed $D>0$. The partial summation in \DLT{divisor_discrepancy_logarithmic_transfer} and the bounded number of groups bound both contributions. Discard $\chi_z E_z$ by \DLT{factor_support_selected_discrepancy}. Lemma~\ref{lem:exact_factor_support} applies to the signed remainder even for $P$. The new weights can involve small primes and more than eleven factors.
\end{proof}

\subsection{Exclusion of small primes and repeated factors}\label{subsec:small_prime_exclusions}

\begin{definition}[Small prime threshold]\label{def:factor_support_small_prime_threshold}
Put $l:=\log\log x$, $Y:=x^{1/l}$, $K:=\lceil l/\sqrt{\log l}\rceil$ and $Z(m):=\mathbf1_{p\mid m\Rightarrow p>Y}$. Use $x$ sufficiently large. Work on $I\subseteq [X,2X)\cap I_x$ with $x\le X\le x^{1+h_x}$ and fixed $j,n,z$ as before.
\end{definition}

\begin{lemma}[Divisor moments in a class]\label{lem:factor_support_divisor_moments_in_class}
For $q\le X^{.54}$, $(b,q)=1$ and fixed $C>0$, the sum of $\tau(m)^C$ on integers of $I$ in class $b$ is $\ll_C(X/q)\ell^{O_C(1)}$.
\end{lemma}
\begin{proof}
Set aside each prime factor above $X^{.2}$ with its multiplicity. There are at most six such factors. Multiply the remaining factors in any order into consecutive products, starting a new group whenever the next factor would raise the product above $X^{.2}$. Each pair of consecutive groups has combined product above $X^{.2}$, so there are at most twelve products for large $X$. Hence
\[
 \tau(m)^C\le 2^{6C}\sum_{d\mid m,\ d\le X^{.2}}\tau(d)^{12C},
\]
where the bound follows from submultiplicativity by using the largest divisor count among the products, or $d=1$ for an empty list. For each such $d$ a term requires $(d,q)=1$ and there are $O(X/(dq))$ multiples in the class since $dq\le X^{.74}$. Sum by \DLT{divisor_discrepancy_convolution} and partial summation.
\end{proof}

\begin{definition}[Truncated exclusion]\label{def:factor_support_truncated_exclusion}
Use the intervals $(Y^{2^{-i-1}},Y^{2^{-i}}]$ for $i\ge0$. Set $\gamma(c):=\mu(c)$ if all primes of $c$ are at most $Y$ with at most $K$ distinct ones in each interval. Set $\gamma(c):=0$ otherwise. Put $\Gamma(m):=\sum_{c\mid m}\gamma(c)$.
\end{definition}

\begin{lemma}[Local exclusion error]\label{lem:factor_support_local_exclusion_error}
For fixed $C,A>0$, the sum of $\tau(m)^C|Z(m)-\Gamma(m)|$ over the class in \DLT{factor_support_divisor_moments_in_class} is $\ll_{C,A}(X/q)\ell^{-A}$.
\end{lemma}
\begin{proof}
There are $O(l)$ nonempty intervals and in each the sum of reciprocal primes is bounded by an absolute constant $C_0$. Indeed the product of the primes in $(a,2a]$ divides $\binom{2a}a\le 4^a$ for integral $a$. For $a=2^k$, $k\ge1$, the reciprocal sum on that interval is at most $2/k$. A range $(t,t^2]$ with $t\ge2$ meets only indices between $\lfloor\log_2 t\rfloor$ and $2\log_2 t$, giving a bounded sum. The bottom interval costs a constant as well.

The difference vanishes unless $K+1$ distinct primes of one interval divide $m$, by the full divisor sum of $\mu$. For each such product $d$ we have $d\le Y^{K+1}=X^{o(1)}$. Its multiples cost $O(X/(dq))$ in a unit class. Thus the number of exceptions is
\[
 \ll (X/q)l C_0^{K+1}/(K+1)!\ll_D (X/q)\ell^{-D}
\]
for every fixed $D>0$, where the first bound expands a power of the reciprocal sum and the second uses $(K+1)!\ge(K/2)^{K/2}$ and $K\log K/l\to\infty$. Now $|Z-\Gamma|\le 1+\tau(m)$. Use Cauchy--Schwarz on the exceptional set with \DLT{factor_support_divisor_moments_in_class} at exponent $2C+2$, choosing $D$ sufficiently large.
\end{proof}

\begin{lemma}[Removing repeated factors]\label{lem:factor_support_removing_repeated_factors}
For squarefree $q$, \DLT{factor_support_local_exclusion_error} holds with $|Z-\Gamma|$ replaced by $Z(1-\mu^2)$.
\end{lemma}
\begin{proof}
For $Y<p\le X^{1/3}$ with $p^2\mid m$ the count is $O(X/(qY)+X^{1/3})$ by summing $1+X/(qp^2)$. For $p>X^{1/3}$ write $m=tp^2$ with $t\le 2X^{1/3}$. For fixed $t$ the congruence for $p$ has at most $\tau(q)$ roots since $q$ is squarefree and the class is a unit. Summing $\tau(q)(1+\sqrt{2X/t}/q)$ over $t$ costs $O(\tau(q)(X^{1/3}+X^{2/3}/q))$. Both counts are $\ll_D(X/q)\ell^{-D}$ for every fixed $D>0$ since $q\le X^{.54}$ and $Y$ exceeds every fixed power of $\ell$. Conclude by Cauchy--Schwarz as in \DLT{factor_support_local_exclusion_error}.
\end{proof}

\begin{lemma}[Exclusion in the free factor]\label{lem:free_factor_exclusion}
Both $\mathbf1_I\Gamma L$ and $\mathbf1_I\Gamma J$ belong to $\mathcal E$ of \DHLdef{def:factor_support_group_parameters}.
\end{lemma}
\begin{proof}
A nonzero $\gamma(c)$ requires $c\le Y^{2K}=X^{o(1)}$, since $\sum_{i\ge0}2^{-i}=2$. In the proof of \DLT{factor_support_distribution_of_divisor_sum} write $m=dv$ and in that of \DLT{factor_support_distribution_of_three_variables} write $m=du_1u_2u_3$. Denote the free variables in either case by $v_i$. For each $p\mid c$ use
\[
 \mathbf1_{p\mid m}=1-(1-\mathbf1_{p\mid d})\prod_i(1-\mathbf1_{p\mid v_i}),
\]
where the subtracted term tests that no factor is divisible by $p$. After expansion require $c_0\mid d$ and $c_i\mid v_i$ with all $c_i\mid c$ and $[c_0,c_1,\ldots]=c$. Write $v_i=c_i v_i'$ and collect terms at $D:=d\prod_{i\ge1}c_i$. There are at most $\tau(D)^{O(1)}$ choices since $c\mid D$, each $c_i\mid D$ and $d$ is determined. This grouping includes primes dividing several factors.

For $L$ the new coefficient at $D$ is a signed sum of the old coefficients at $d$. It satisfies \DLT{factor_support_variation_in_product} with an increased constant and vanishes for $D>X^{1-\theta+o(1)}$. Run the partition proof of \DLT{factor_support_distribution_of_divisor_sum} with $N\ge X^{\theta-o(1)}$. In the short range of Lemma~\ref{lem:free_integer_factor_support} this still exceeds $X^{\theta-5\cdot10^{-7}}$ for large $X$. The long range is unchanged. The mass cost becomes $(X^{1-\theta+o(1)}+hX)\ell_X^{O(1)}$.

For $J$ the substitutions change only the thresholds in \DLT{factor_support_cuts_for_three_variables}. The three free scales now satisfy $N_i\ge X^{\rho-\theta-o(1)}$, $N_i\ll X^\theta$ and $N_iN_k\ge X^{\rho-o(1)}$ for $i\ne k$. The strict margins in \DHLdef{def:factor_support_boundaries} preserve \DHLdef{def:three_factor_support_range}. Since $\rho-\theta>.18$ with fixed slack, the same strip count as in \DLT{factor_support_distribution_of_three_variables} applies at $D$. Summing the collected weights thus gives the same distribution bound.
\end{proof}

\begin{definition}[Rough squarefree remainder]\label{def:factor_support_rough_squarefree_remainder}
Put $V_z(m):=\mu^2(m)Z(m)E_z(m)$ and write $R_z(g):=R_x(\mathcal B_{jn}(z),g)$.
\end{definition}

\begin{lemma}[Exclusion in the shift sum]\label{lem:factor_support_exclusion_in_shift_sum}
For every fixed $A>0$, $R_z(E_z)=R_z(V_z)+O_A(\ell^{-A})$.
\end{lemma}
\begin{proof}
The list formulas bound $|L(m)|+|J(m)|$ by $O(\tau(m)^C\ell^C)$ for some fixed $C$. Indeed each has bounded nesting depth, with at most $8\tau(m)$ submultisets per choice, at most $\tau(m)^6$ choices of the seven factors for $J$, and bounded evaluations by \DLT{factor_support_formal_cuts}. Moreover $\mu^2 Z f_z=f_z$ for large $x$ by the rough squarefree support. Thus
\[
 E_z-V_z=(\Gamma-1)(L+J)+(Z-\Gamma)(L+J)-Z(1-\mu^2)(L+J),
\]
where the identity expands $E_z=f_z-L-J$. The discrepancy of the first term has arbitrary logarithmic saving by Lemmas~\ref{lem:factor_support_distribution_of_divisor_sum}, \ref{lem:factor_support_distribution_of_three_variables} and~\ref{lem:free_factor_exclusion}. For the other two terms Lemmas~\ref{lem:factor_support_local_exclusion_error} and~\ref{lem:factor_support_removing_repeated_factors} control each unit sum and hence the unit average at every expanded modulus $Q$. Sum with the multiplicities of \DLT{divisor_discrepancy_shifted_transfer}, using $\sum_{Q\le X}\tau(Q)^C/Q\ll\ell^{O_C(1)}$ by \DLT{divisor_discrepancy_convolution}. Partial summation as in \DLT{divisor_discrepancy_logarithmic_transfer} finishes the proof.
\end{proof}

\begin{definition}[Subsets of the larger primes]\label{def:factor_support_subsets_of_larger_primes}
Use \DHLdef{def:factor_support_further_cut} with $0<\eta<.084$. Write $\alpha_i:=\log_m t_i$, $w:=\log_m b$, $v:=v_j(z)$ and $u:=u_j(z)$. For $A\subseteq\{1,\ldots,r\}$ put $s_A:=\sum_{i\in A}\alpha_i$, including $s_\emptyset:=0$.
\end{definition}

\begin{definition}[Enlarged selection]\label{def:factor_support_enlarged_selection}
Set $\xi_z:=1$ if $\chi_z=1$ or if $u-v\ge\eta$ and some $s_A$ belongs to $[v-w,u]$. Otherwise set $\xi_z:=0$. On $\xi_z-\chi_z=1$ take the first such $A$ in a fixed order.
\end{definition}

\begin{lemma}[First crossing]\label{lem:factor_support_first_crossing}
On $\xi_z-\chi_z=1$ a unique shortest initial segment of the increasing prime list of $b$ raises $s_A$ into $[v,u]$. This segment is nonempty.
\end{lemma}
\begin{proof}
We have $s_A<v$ since otherwise $\chi_z=1$ and $v>0$. The full list reaches $v$ since $s_A+w\ge v$. Each increment is below $\eta\le u-v$. Thus the first sum reaching $v$ is below $u$.
\end{proof}

\begin{definition}[Factors at the crossing]\label{def:factor_support_factors_at_crossing}
On squarefree integers with $Z(\xi_z-\chi_z)=1$ let $p$ be the last prime of the initial segment. Write $b=p b_- b_+$ using the products of the prime factors strictly below and strictly above $p$, respectively. Empty products are one.
\end{definition}

\begin{definition}[Permitted factor weights]\label{def:permitted_factor_weights}
Use ordered factorizations of $b_-,b_+$, each with at most eleven slots, allowing units. Give each slot weight $1$ or $\mu$ of its value. Allow fixed Boolean combinations of monomial cuts on the slots, $p$ and the $t_i$, with the complexity and exponent set fixed for each $\eta$.
\end{definition}

\begin{lemma}[Factoring the weights]\label{lem:factor_support_factoring_weights}
On the support in \DHLdef{def:factor_support_factors_at_crossing}, $E_z$ is a sum of the permitted counts with bounded total absolute weight.
\end{lemma}
\begin{proof}
The order of the $t_i$, the choice of $A$ and the first crossing are monomial tests, the last requiring
\[
 s_A+\log_m b_-<v\le s_A+\log_m(pb_-).
\]
Require all prime factors of the two sides to lie in $(Y,p)$ and $(p,m^\eta)$ respectively, and $Y<p<m^\eta$. Restrict to $t_i\le m^\theta$ by Lemma~\ref{lem:exact_factor_support}. The term $f_z$ vanishes since $p<m^{.084}$.

For $L$ all entries in $T:=\mathcal P(m)$ are small in the sense of \DHLdef{def:factor_support_boundaries}. Expanding a term of $L_m(T)$ requires a chain
\[
 T\supseteq U\supseteq V\supseteq D\supseteq C
\]
by first choosing $U$ in the divisor sum, $V$ in the formula for $\lambda_m(U)$, $D$ in the subtraction in $B_m(V)$ and $C$ in the coefficient with distinguished entry $m/(\pi V)$. For the term without subtraction end at $V$. Assign $p$ and the $t_i$ individually to the successive differences or the innermost set. For each side an ordered factorization into at most five factors assigns all other primes to these same sets, bijectively by squarefreeness. The signs $\mu(U-V)$ and $\mu(D-C)$ separate into the individual signs and the corresponding factor weights. All product restrictions are monomial. Whenever a prime of $b$ appears as a separate entry in an evaluation of $F_m$, that evaluation vanishes. Test this by whether a factor is one and where $p$ was assigned. Otherwise \DLT{factor_support_formal_cuts} gives the required cuts, including those for the added entries.

For $J$ first assign primes to $a,e_i,u_i$ in \DHLdef{def:factor_support_three_integer_variables}. The three $e_i u_i$ are treated as individual entries, with the product cuts of $\mathcal T_m$. These entries exceed $a$ and do not exceed $m^\theta$. They are pairwise distinct on squarefree integers. In the expansion of $L_m$ on this list assign these entries to the chain individually, and use at most five factors for the primes of $a$ on each side of $p$. For the six slots $e_i,u_i$ keep one factor each on each side. The three signs $\mu(e_i)$ again separate. For $F_m$ on the same list there is no chain. This proves the asserted representation with $6+5$ factors per side and with no choice counted twice.
\end{proof}

\begin{lemma}[Prime at the crossing]\label{lem:factor_support_prime_at_crossing}
Prime intervals of scale $Y/2\le N\le4X$ have property $S$ at $X$ uniformly on subintervals of $[N,2N]$.
\end{lemma}
\begin{proof}
Apply \DLT{divisor_discrepancy_prime_intervals} with ambient parameter $N$. Since $\log N\gg \ell/l\gg\ell_X^{1/2}$, twice the requested logarithmic saving suffices. In the convolution proof of \DLT{divisor_discrepancy_convolution} only this uniform property and the divisor moments of the other factors are needed. It therefore also applies with this distinguished prime interval.
\end{proof}

\begin{definition}[Intervals for the factors]\label{def:factor_support_intervals_for_factors}
Use disjoint intervals of logarithmic width $h:=\ell_X^{-B}$ as in \DLT{divisor_discrepancy_distribution_with_large_subsum} for all variables of \DLT{factor_support_factoring_weights}. Separate the unit. For each nonunit factor on either side of $p$ record also the intervals of its least and greatest prime factors. Keep all primes above $Y$.
\end{definition}

\begin{lemma}[Whole boxes]\label{lem:factor_support_whole_boxes}
Each box meeting the cuts for a fixed crossing has the weighted distribution bound of \DLT{divisor_discrepancy_large_subsums_on_group}, also with the signs removed.
\end{lemma}
\begin{proof}
After fixing the intervals the restrictions on each individual factor, including the recorded extreme intervals, depend on it alone. Temporarily drop the squarefree restriction on the total product. The resulting count before imposing the joint tests is a convolution. Use $p$, all factors of $b_-$ and the primes $t_i$ with $i\in A$ as the shorter group. Its scale $N$, the product of the lower endpoints with units of scale one, satisfies
\[
 v-5\cdot10^{-8}\le \log_X N\le u+5\cdot10^{-8},
\]
where the bounds follow from \DLT{factor_support_first_crossing} at a point of the box and the bounded number of factors of logarithmic width $h$. All individual slots other than units exceed $Y$. The distinguished $p$ is a prime interval, so the group has $S$ by \DLT{factor_support_prime_at_crossing}. All other factors are coefficients and the total scale is comparable to $X$. Apply \DLT{factor_support_extended_group_range} and the bilinear estimates used in \DLT{divisor_discrepancy_large_subsums_on_group}. Removing any nonsquarefree products costs arbitrary logarithmic savings by \DLT{factor_support_removing_repeated_factors}, since the multiplicity is bounded by a fixed power of $\tau(m)$ and the whole box is in $[X/2,4X]$. The proof of that estimate applies on this larger interval with only absolute changes to the counting bounds.
\end{proof}

\begin{lemma}[Boundary boxes]\label{lem:factor_support_boundary_boxes}
For each fixed term the total unsigned mass of boxes meeting both sides of a cut is $\ll_\eta X(h+1/Y)\ell_X^{O_\eta(1)}$, with exponent independent of $B$.
\end{lemma}
\begin{proof}
Remove the unit variables and evaluate constant tests exactly. For an ordinary monomial comparison, a box meeting both sides is contained in a logarithmic strip of width $O_\eta(h)$. For an extreme prime comparison, split out that prime as an additional variable and replace its factor by the remaining quotient. Indeed only comparisons of an extreme prime with $p$ or $m^\eta$ are needed besides the fixed lower cutoff $Y$. The exponent of the extracted prime is nonzero, being $1$ or $1-\eta$ after moving powers of $m$ to the same side. Its interval is recorded, so the strip width is still $O_\eta(h)$. No lower bound on the quotient is needed.

Choose a variable with nonzero exponent and size at least $Y$, using the extracted prime in the second case. Fix the other variables of product $a\le 4X/Y$. There are $O_\eta(1+hX/a)$ choices for this variable. The count over the other variables is bounded by ordered factorizations, so summing the unit term costs $O_\eta((X/Y)\ell_X^{O_\eta(1)})$ and the other term costs $O_\eta(hX\ell_X^{O_\eta(1)})$ by harmonic summation. Each tuple belongs to just one box since the extreme primes are determined. This proves the claim also for equality cuts.
\end{proof}

\begin{lemma}[Removal of the enlarged selection]\label{lem:factor_support_removal_of_enlarged_selection}
For every fixed $A>0$, $R_z(\xi_z V_z)\ll_{A,\eta}\ell^{-A}$.
\end{lemma}
\begin{proof}
For $\chi_z V_z$ repeat \DLT{factor_support_selected_discrepancy} with the coefficient on $b$ multiplied by $Z(b)$. This gives the required restriction since all $t_i$ exceed $Y$ for large $x$. Impose squarefreeness by \DLT{factor_support_removing_repeated_factors} using the divisor bound of \DLT{factor_support_exclusion_in_shift_sum}.

For $(\xi_z-\chi_z)V_z$ use \DLT{factor_support_factoring_weights}. For each term keep entire boxes inside the cuts. Majorize errors by the unsigned counts of boxes meeting the domain and a varying comparison. \DLT{factor_support_whole_boxes} gives arbitrary logarithmic saving on each such whole box, and there are $\ell_X^{O_{B,\eta}(1)}$ boxes. \DLT{factor_support_boundary_boxes} and the inequality of \DLT{divisor_discrepancy_positive_majorants} absorb the majorant by first choosing $B$ large and then the individual savings. The outside weights have bounded absolute sum. Apply the multiplicity count of \DLT{divisor_discrepancy_shifted_transfer} and the partial summation of \DLT{divisor_discrepancy_logarithmic_transfer}.
\end{proof}

\subsection{Finite comparison for 36 shifts}\label{subsec:finite_score}

\begin{definition}[Geometric score]\label{def:finite_geometric_score}
Let $e:=5645$, $h:=37/1024000$ and $e<i\le8192$. The first row of the accompanying numerical table $D_{36}$ gives $m_*,G_-,G_+$ in units of $10^{-42}$. Each remaining row gives $i$ followed by the nine masses $d_{ir}$ in the same units, $0\le r\le8$.
\end{definition}

\begin{definition}[Budget and loss]\label{def:finite_score_budget_and_loss}
For $G\in[G_-,G_+]$ and a score $P$, define $B:=G-1$ and $L:=G-P$. The comparison concerns the ratio $L/B$ for $B>0$.
\end{definition}

\begin{lemma}[Mass check]\label{lem:finite_score_mass_check}
We have $0.02654113160153627\le B\le0.02654113160153628$.
\end{lemma}
\begin{proof}
The three initial integers of $D_{36}$ are
\[
\begin{aligned}
10^{42}m_*&=719449036906503092448356755147442292847564,\\
10^{42}G_-&=1026541131601536278752723655730532940494025,\\
10^{42}G_+&=1026541131601536278752723655730537849942384.
\end{aligned}
\]
Subtracting $10^{42}$ from each of the last two and rounding outwards gives the bounds.
As a check on the normalization, summing the nine columns over the $2547$ degrees gives
$10^{42}(m_*+\sum_{i,r}d_{ir}-G_-)=878845089<4909448359=10^{42}(G_+-G_-)$.
\end{proof}

\begin{definition}[Rows]\label{def:finite_score_rows}
Let $K_r:=7168$ for $0\le r\le5$ and $K_r:=6918$ otherwise. A short row has $r<8$ and $i\le K_r$. An exterior row has $i>K_r$. For $t:=ih$ set $c_0:=.216101$ and $c_r:=.260601$ for $1\le r\le5$.
\end{definition}

\begin{definition}[Levels]\label{def:finite_score_levels}
For $r\le5$ let $z_{ir}:=1.25004-3.5t-2\max(.00007,c_r-t+h)$, capped at $.4149$ on short rows. For $r\ge6$ let $z_{ir}:=\min(.49999-t+\min(.16665-t/2,t/8-.00005),1.2499-3.5t)$.
\end{definition}

\begin{definition}[Selections]\label{def:finite_score_selections}
Each row of $Q_{36}$ gives a case $a\in\{0,1\}$, a length $q_J$ in units of $10^{-14}$, eight cutoffs $b_{Jr}$ and four positive integers $s_{Jd}$, indexed from zero. In either case let $S_J:=\sum_{d=0}^3s_{Jd}$ and $F_J:=S_J/s_{J0}$.
\end{definition}

\begin{definition}[Short contribution]\label{def:finite_score_short_contribution}
Let $A_{ir}:=\{J:b_{Jr}\ge i\}$ and $H_{ir}:=\sum_{J\in A_{ir}}q_J$. Define $R:=\sum_{i,r} d_{ir}H_{ir}/(1-z_{ir}+H_{ir})$ over the short rows of the specified case.
\end{definition}

\begin{definition}[Exterior intervals]\label{def:finite_score_exterior_intervals}
Each row of $T_{36}$ gives $r,j,T_{rj0},\ldots,T_{rj3}$. Let $p_{Jj,-1}:=8192$ and $p_{Jjd}:=\max(K_j,\min(8192,\min_{0\le r<8}(T_{rjd}-b_{Jr})))$ for $0\le d\le3$.
\end{definition}

\begin{definition}[Exterior factors]\label{def:finite_score_exterior_factors}
Let $v:=.419664$, $y:=\min(.83315-2ih,.2896)$, replacing $.2896$ by $.2699$ if $j=7$. For $j<8$ define $D_{ij}:=\max_{w\in\{v,1-3v/2\}}(.24128-w/2)/(y-w/2)$ and let $D_{i8}:=1$.
\end{definition}

\begin{definition}[Exterior charge]\label{def:finite_score_exterior_charge}
Let $c_{ij0}:=1/(z_{ij}-2(z_{ij}-.25)_+^2)$ and $(c_{ij1},c_{ij2},c_{ij3}):= D_{ij}(.000231,.000082,.000000441)/.5851$. Define $C:=\sum_{J,j,d}(q_JS_J/s_{Jd})\sum_{p_{Jjd}<i\le p_{Jj,d-1}}c_{ijd}d_{ij}$.
\end{definition}

\begin{lemma}[Contribution before projection]\label{lem:finite_score_contribution_before_projection}
In cases $0$ and $1$, respectively, $m_*+R-C$ is at least $.99075872481952261$ and $.99068590796035399$.
\end{lemma}
\begin{proof}
There are $778$ selections in each case. For each selection, add $q_J$ at $b_{Jr}$ in column $r$. Summing from larger to smaller degrees gives $H_{ir}$. The entries of $T_{36}$ decrease weakly in the last index, so the four intervals in \DHLdef{def:finite_score_exterior_intervals} are disjoint.
For each $j,d$ start the prefix sum at zero at $K_j$. Add $c_{ijd}d_{ij}$ rounded up to $54$ decimal places at each successive degree. Subtract the two prefix sums at the endpoints of each interval, multiply by $q_JS_J/s_{Jd}$, and round up again to $54$ places. Each difference uses exactly the rounded summands in its interval. Round the short summands down to $54$ places.
The resulting totals, rounded outwards to units of $10^{-17}$ after summation, are
\[
\begin{array}{c|rrr}
a & R\text{ lower} & C\text{ upper} & m_*+R-C\text{ lower}\\ \hline
0&27751995854359624&621027063057672&99075872481952261\\
1&27693424999417955&569737894032865&99068590796035399
\end{array}
\]
The last column uses $\lfloor10^{17}m_*\rfloor=71944903690650309$.
\end{proof}

\subsection{Weights on factorizations}\label{subsec:factorization_weights}

\begin{definition}[Ordered density]\label{def:factorization_weights_ordered_density}
For $p\ge2$ let $\alpha_1\le\cdots\le\alpha_p$ be positive with $\sum_j\alpha_j=1$. Use the measure $d\mu_p:=d\alpha_1\cdots d\alpha_{p-1}/\prod_j\alpha_j$. A block has size equal to the sum of its coordinates.
\end{definition}

\begin{definition}[Factor weights]\label{def:factorization_weights}
Rows $(n,2,j,0,v)$ and $(n,3,j,k,v)$ of $A_{36}$ specify $f_n(j):=10^{-5}v$ and $g_n(j,k):=10^{-5}v$, respectively. Unlisted entries are zero. Let $[x]:=\lfloor100x\rfloor$ in these weights.
\end{definition}

\begin{definition}[Two and three blocks]\label{def:factorization_weights_two_and_three_blocks}
For an unordered partition into two nonempty blocks of sizes $x\le y$ use $f_n([x])$. For three nonempty blocks of sizes $x\le y\le z$ use $g_n([x],[y])$ if either $x<l_n$ and $z<c_n$, or $x<t_n$, $y<2b_n$ and $z>1-u_n$. Otherwise use zero.
\end{definition}

\begin{definition}[Multiplier]\label{def:factorization_weights_multiplier}
Let $\chi_n$ be one minus the sum of these weights over all such partitions. Set $\chi_n:=0$ if $\alpha_1<b_n$ or any nonempty proper block has size in $[u_n,1-u_n]$. At the prime atom let $\chi_n:=1$.
\end{definition}

\begin{lemma}[Squared norms]\label{lem:factorization_weights_squared_norms}
For the parameters in the proof, $1+\sum_{p\ge2}\int\chi_n^2\,d\mu_p\le\nu_n$.
\end{lemma}
\begin{proof}
The five parameter columns below are in units of $1/2000$. The last two columns give the upper sum for the composite part in units of $10^{-17}$ and the full ceiling in units of $10^{-6}$. All bounds below use rational arithmetic.
\[
\begin{array}{r|rrrrr|rr}
 n&u_n&b_n&c_n&l_n&t_n&\text{composite part}&10^6\nu_n\\ \hline
1&841&320&841&578&450&13266140948559673&1132662\\
6&842&317&842&574&447&14085998616325546&1140860\\
12&844&314&844&570&444&15039132819185537&1150392\\
19&846&310&846&565&440&16021592552720023&1160216\\
26&848&306&848&560&437&16938245184049251&1169383\\
36&851&300&851&552&431&18755711015335179&1187558\\
45&853&295&852&545&426&20042363928031425&1200424\\
54&856&290&842&538&421&22335719406805594&1223358\\
60&859&285&834&532&417&24353992891821730&1243540\\
64&861&281&828&527&414&25795901554220980&1257960\\
70&864&275&820&520&410&27894643349290071&1278947\\
75&867&270&810&514&406&30458030843679944&1304581\\
80&869&264&792&507&402&33327893813577922&1333279\\
84&871&260&780&502&399&35399994642160786&1354000\\
\end{array}
\]
Since $8b_n>1$, only $2\le p\le7$ occur. In this order take $N$ from $40000,10000,2000,1000,800,600$. For $1\le k<p$ enumerate nondecreasing integers $a_i\ge\lfloor Nb_n\rfloor$ with sum $N-k$, taking each next entry through the floor of the remaining average. On the cell $N\alpha_i=a_i+\xi_i$, $0<\xi_i<1$, $\sum_i\xi_i=k$, the volume in the first $p-1$ fractional coordinates before ordering is
\[
V_{pk}:=\frac{1}{(p-1)!}\sum_{j=0}^k(-1)^j\binom pj(k-j)^{p-1}
\]
by inclusion and exclusion. Divide by $d_a$, the product of the factorials of the multiplicities of equal entries, by symmetry. The product $\prod_i(a_i+\xi_i)$ is at least $\prod_i(a_i+{\bf1}_{i>p-k})$. Indeed the minimum of its logarithm on the closed slice occurs at a vertex, and increasing a larger entry by one gives a smaller relative increase.

For a block of $r$ entries with integer sum $s$, the scaled size lies between $s+\max(0,k-p+r)$ and $s+\min(k,r)$. Discard a cell if any such interval lies in $[Nu_n,N(1-u_n)]$. For each partition sort the lower and upper endpoints separately. Bound the weight by the least and greatest entries in the resulting bins, including zero whenever a support test is undecided. Subtract the intervals from one and take the larger absolute endpoint $A$. Count the cell with the upper bound
\[
 \frac{NV_{pk}A^2}{d_a\prod_i(a_i+{\bf1}_{i>p-k})}.
\]
For $p=4$, $k=2$, subdivide by the three signs of $\xi_1+\xi_j-1$ for $2\le j\le4$. The eight regions have equal volume. Indeed, permuting coordinates interchanges the three pairings, changing the first coordinate by a double transposition reverses two signs, and replacing all $\xi_i$ by $1-\xi_i$ reverses all three. Use the resulting unit intervals for the pair sums, with opposite signs for complementary pairs. Sum over the eight regions before restricting the order within ties. Rounding each region's contribution up in units of $10^{-17}$ gives the composite column. For example, at $n=19$ the nonzero totals for $p=2,3,4,5$ are
\[
7189239675174761,\quad 7760762276459005,\quad729702658004924,\quad341887943081333.
\]
Adding the prime atom and rounding up gives the last column.
\end{proof}

\subsection{Disjoint contributions at larger shifts}\label{subsec:disjoint_shifts}

\begin{definition}[Bands]\label{def:disjoint_shifts_bands}
For $840\le k<1000$ let $g:=k/2000$. For $k<929$ define $n_k$ as the floor of $\min((g+1.6998)/4-.529906,(g-.42)/7+.00085,.006,.46895-g)/h$. Otherwise let $n_k:=\lfloor((5+3g-.0008)/12-.529852)/h\rfloor-2$.
\end{definition}

\begin{lemma}[Band endpoints]\label{lem:disjoint_shifts_band_endpoints}
For the fourteen listed shifts, $n_k\ge n$ for $2000u_n\le k<1000$ except at $(n,k)=(80,929),(84,929),(84,930)$.
\end{lemma}
\begin{proof}
Below $929$ the minimum of the four affine functions in \DHLdef{def:disjoint_shifts_bands} is concave. Its minimum on the indicated integer interval is attained at one of the two ends. Substitution at $2000u_n$ in the order of \DLT{factorization_weights_squared_norms} gives
\[
4, 8, 15, 21, 28, 39, 46, 55, 61, 65, 70, 76, 80, 84.
\]
At $928$ the value of $n_k$ is $136$. From $929$ onwards the rule is nondecreasing and the first three values are $77,80,84$. Thus the band rule alone does not supply the mixed conditions at the three indicated pairs.
\end{proof}

\begin{definition}[Cells for larger shifts]\label{def:larger_shift_cells}
Use the cells in the proof of \DLT{factorization_weights_squared_norms} with $a_1\ge1$, $p=3,\ldots,7$ and respective denominators $N=1000,800,400,200,160$. Denote the slice sum by $l$ in place of $k$.
\end{definition}

\begin{definition}[Block endpoints]\label{def:disjoint_shifts_block_endpoints}
For a block $A$ of cardinality $r$ and integer sum $s$, let $x_A:=(s+\max(0,l-p+r))/N$, $v_A:=(s+\min(l,r))/N$ and $m_A:=(s+lr/p)/N$. Let $c_A:=\min(x_A,1-v_A)$ and $e_A:=\min(v_A,1-x_A,1/2)$.
\end{definition}

\begin{definition}[Assignment]\label{def:disjoint_shifts_assignment}
The cell shift is the maximum over proper nonempty $A$ with $c_A\ge.42$ of $\min\{n_k:\lfloor2000c_A\rfloor\le k<\lceil2000e_A\rceil\}$. Give the cell shift zero if there is no eligible block.
\end{definition}

\begin{definition}[Lift]\label{def:disjoint_shifts_lift}
For $z>0$ define $L_z(\alpha):=z^{-1}\sum_A(-1)^{|A|}(z-\sum_{i\in A}\alpha_i)_+$ over all subsets, including the empty set. Let $M_n(z)$ be the integral of $L_z^2$ over cells of shift at least $n$, plus $\sum_{k:n_k\ge n}1/(2000g_k(1-g_k))$, where $g_k:=(k+1)/2000$.
\end{definition}

\begin{lemma}[Lower sum on a cell]\label{lem:disjoint_shifts_lower_sum_on_cell}
The contribution of each cell to $M_n(z)$ is bounded below by the rational expression in the proof whenever its shift is at least $n$ and $z$ is rational.
\end{lemma}
\begin{proof}
The smaller of a block and its complement has size in $[c_A,e_A]$. Taking the maximum in \DHLdef{def:disjoint_shifts_assignment} assigns the cell once, even when several blocks attain it. Enumeration gives $67199$, $7109828$, $29744163$, $17698157$ and $30118405$ cells of positive shift in order of increasing $p$.

Let $E$ be uniform expectation on the unordered slice. For the hinge $H_z(t):=(z-t)_+$, convexity bounds the expected hinge for block $A$ below by $H_z(m_A)$ and above by its chord on $[x_A,v_A]$ evaluated at $m_A$. At coincident endpoints take the common value. Sum these intervals with signs $(-1)^{|A|}$, obtaining bounds on $zE L_z$. Evaluate both bounds at the consecutive grid points of step $1/(pN)$ enclosing $z$. If the lower bounds are both nonnegative, interpolate them linearly to obtain $W$. If the upper bounds are both nonpositive, interpolate their negatives. Otherwise let $W:=0$. All hinges are affine between these grid points, so $|zE L_z|\ge W$.

By exchangeability and Maclaurin's inequality, the expectation of a product of $r$ distinct fractional coordinates is at most $(l/p)^r$. Expanding the product thus gives $E\prod_i(a_i+\xi_i)\le\prod_i(a_i+l/p)$. Cauchy--Schwarz and the cell volume give the lower bound
\[
 \int_{\rm cell} L_z^2\,d\mu_p
 \ge 10^{-18}\lfloor\frac{10^{18}NV_{pl}}{d_a\prod_i(a_i+l/p)}\rfloor (W/z)^2 .
\]
\end{proof}

\subsection{The two numerical bounds}\label{subsec:numerical_bounds}

\begin{definition}[Lists of shifts]\label{def:numerical_bounds_lists_of_shifts}
Case $0$ uses shifts $19$, $36$, $54$, $64$, $75$ with respective values $\nu_n$ of $1.41$, $1.45$, $1.49$, $1.54$, $1.59$. Case $1$ uses \DLT{factorization_weights_squared_norms}. In each case append all integers after the last shift through $319$.
\end{definition}

\begin{definition}[Price differences]\label{def:numerical_bounds_price_differences}
For $e<i\le7168$ let $H_i:=H_{i0}$ and $z_i:=z_{i0}$. Define $X_i:=\sum_{J\in A_{i0}}q_JF_J$, $Y_i:=\sum_{J\in A_{i0}}q_J/F_J$, $U_i:=H_i/(1-z_i)$ and $l_{in}:=\max(e+1,i-n)$.
\end{definition}

\begin{definition}[Successive increments]\label{def:numerical_bounds_successive_increments}
Let $V_{in}:=(z_i/(1-z_i))^2(Y_i-H_i^2/X_{l_{in}})$. Let $\Delta_{in}$ be its successive differences along the specified list, starting from zero.
\end{definition}

\begin{definition}[Lower masses]\label{def:numerical_bounds_lower_masses}
Let $M_n^-(z)$ use the cell bounds of \DLT{disjoint_shifts_lower_sum_on_cell} in $M_n(z)$. Round down to $27$ places after summing for each pair of factor count and exact shift. Round down each two-factor summand separately to the same precision.
\end{definition}

\begin{definition}[Recovery]\label{def:numerical_bounds_recovery}
For a listed pair let $K_{in}:=1/(\nu_n z_i^2)-1/z_i$. For an appended shift let $K_{in}:=M_n^-(z_i)/(1-z_i M_n^-(z_i))$. For $0\le g_i\le\sum_n K_{in}\Delta_{in}$ with $g_i<U_i$, let $E_i:=d_{i0}U_i g_i/((1+U_i)(U_i(1+U_i)-g_i))$.
\end{definition}

\begin{lemma}[Nested projections]\label{lem:numerical_bounds_nested_projections}
The differences $\Delta_{in}$ are nonnegative and are squared norms of mutually orthogonal increments.
\end{lemma}
\begin{proof}
Give $J$ mass $q_J F_J$ and let $t(J):=z_i{\bf1}_{A_{i0}}(J)/((1-z_i)F_J)$. The sets $A_{l_{in},0}$ increase with $n$ and contain the support of $t$. The projection onto mean-zero functions supported on each set is obtained by subtracting the mean there. Its squared norm is
\[
 \sum_J q_J F_J t(J)^2-\frac{(\sum_J q_J F_J t(J))^2}{X_{l_{in}}}=V_{in}.
\]
The projection spaces are nested. Pythagoras gives the assertion.
\end{proof}

\begin{lemma}[Row optimization]\label{lem:numerical_bounds_row_optimization}
For $d:=d_{i0}$ the maximum of $d-(\sqrt d-U_i r)^2-(U_i-g_i)r^2$ over real $r$ equals $dU_i/(1+U_i)+E_i$.
\end{lemma}
\begin{proof}
The quadratic coefficient is $-D$ for $D:=U_i(1+U_i)-g_i>0$. Completing the square gives $dU_i^2/D-D(r-U_i\sqrt d/D)^2$. Subtracting $dU_i/(1+U_i)$ from the maximum leaves $E_i$.
\end{proof}

\begin{lemma}[Recovered contributions]\label{lem:numerical_bounds_recovered_contributions}
One can take $0\le g_i<.778U_i$ with $10^{17}\sum_i E_i$ at least $243812614122337$ and $406701092306568$ in cases $0$ and $1$, respectively.
\end{lemma}
\begin{proof}
Form $M_n^-(z_i)$ by summing the rounded contributions in \DHLdef{def:numerical_bounds_lower_masses} from the largest shift down to $n$. The $1523$ rows have $.335<z_i\le.4149$, $H_i>0$ and $0\le z_iM_n^-(z_i)<.221$.

For each $J$ round $q_JF_J$ both ways and $q_J/F_J$ down to $26$ decimal places before forming the sums $X_i^-,X_i^+,Y_i^-$. Keep $H_i$ exact. For the first shift use the positive part of
\[
 (z_i/(1-z_i))^2Y_i^--(z_i U_i)^2/X_{l_{in}}^- .
\]
For each subsequent shift with predecessor $m$ use the positive part of
$(z_iU_i)^2(1/X_{l_{im}}^+-1/X_{l_{in}}^-)$.
\DLT{numerical_bounds_nested_projections} shows that both choices are lower bounds. Multiply by $K_{in}$, using $M_n^-$ for appended shifts, and round down to $27$ places. Sum once over the list to obtain $g_i$. Division gives $g_i/U_i<.498$ in case $0$ and $g_i/U_i<.778$ in case $1$.

Round each $E_i$ down to $21$ places. The following block sums start at $5646$ and are rounded down to units of $10^{-17}$ for display.
\[
\begin{array}{r|rr}
\text{last degree}&a=0&a=1\\ \hline
6299&44505305835&70667759902\\
6499&822379001477&1298051817681\\
6699&4336179277544&6673706683871\\
6899&77682405779426&124358733459679\\
7099&131529087205815&222988094112141\\
7168&29398057552238&51311838473291
\end{array}
\]
The ungrouped totals in units of $10^{-21}$ are $2438126141223372377$ and $4067010923065681909$. Dividing by $10^4$ and taking floors proves the bounds.
\end{proof}

\begin{definition}[Finite score]\label{def:numerical_bounds_finite_score}
For each case let $P_{\rm fin}:=m_*+R-C+\sum_i E_i$ with the choices of \DLT{numerical_bounds_recovered_contributions}. Define $L_{\rm fin}:=G-P_{\rm fin}$.
\end{definition}

\begin{lemma}[Finite loss bounds]\label{lem:numerical_loss_bounds}
In cases $0$ and $1$, respectively, $L_{\rm fin}\le.03334428064079030$ and $L_{\rm fin}\le.03178821271811661$.
\end{lemma}
\begin{proof}
Adding the bounds of Lemmas~\ref{lem:finite_score_contribution_before_projection} and~\ref{lem:numerical_bounds_recovered_contributions}, then subtracting from the upper bound for $G$ in \DLT{finite_score_mass_check}, gives the following bounds in units of $10^{-17}$.
\[
\begin{array}{c|rrr}
a & P_{\rm fin}\text{ lower} & L_{\rm fin}\text{ upper} & B\text{ lower}\\ \hline
0&99319685096074598&3334428064079030&2654113160153627\\
1&99475291888341967&3178821271811661&2654113160153627
\end{array}
\]
In case $0$ this gives $L_{\rm fin}/B\le1.25632475439971$, since
\[
\begin{aligned}
&125632475439971\cdot2654113160153627-10^{14}\cdot3334428064079030\\
&\qquad=1361422776424817>0.
\end{aligned}
\]
\end{proof}

\subsection{Sufficient conditions for the prime score}\label{subsec:prime_score_conditions}

\begin{definition}[Prime score]\label{def:prime_score_criterion}
For a fixed admissible $36$-tuple $(h_j)$ and nonnegative weights $w_x$ of positive total mass on $x\le m<2x$, let $P$ be the lower limit of the weighted mean of $\sum_{j=1}^{36}{\bf1}_{\mathbb P}(m+h_j)$.
\end{definition}

\begin{definition}[Test vectors]\label{def:prime_score_conditions_test_vectors}
For each $e<i\le7168$ take fixed vectors $\sigma_i,\tau_{in}$ in a real Hilbert space, with different rows orthogonal. Require $\|\sigma_i\|^2=1/z_i$ and let $m_{in}:=\langle\sigma_i,\tau_{in}\rangle$.
\end{definition}

\begin{definition}[Norm conditions]\label{def:prime_score_norm_conditions}
Require $\|\tau_{in}\|^2\le\nu_n$ for the listed pairs and $\|\tau_{in}\|^2=m_{in}\ge M_n^-(z_i)$ for appended shifts. Let $t_i(J):=z_i{\bf1}_{A_{i0}}(J)/((1-z_i)F_J)$.
\end{definition}

\begin{definition}[Mixed conditions]\label{def:prime_score_mixed_conditions}
For real $r_i$ require $\langle W_J,\sigma_i\rangle=0$ for all $J$. On $A_{l_{in},0}$ require $\langle W_J,\tau_{in}\rangle-r_it_i(J)(\epsilon_n/z_i-m_{in})$ to be constant in $J$, where $\epsilon_n$ is one for listed pairs and zero for appended shifts.
\end{definition}

\begin{lemma}[Projection bound]\label{lem:prime_score_conditions_projection_bound}
Under Definitions~\ref{def:prime_score_conditions_test_vectors}--\ref{def:prime_score_mixed_conditions}, $\sum_J q_JF_J\|W_J\|^2\ge\sum_i g_i r_i^2$.
\end{lemma}
\begin{proof}
Let $v_{in}$ be the projection increments of \DLT{numerical_bounds_nested_projections}. They have mean zero, are supported on $A_{l_{in},0}$ and satisfy $\langle v_{in},t_i\rangle=\|v_{in}\|^2=\Delta_{in}$. For a fixed row and shift abbreviate $z:=z_i$, $m:=m_{in}$ and $M:=M_n^-(z)$. Define
\[
 Z_{in}:=r_iv_{in}
 \begin{cases}
 \tau_{in}/(\nu_n z)-\sigma_i & \text{for a listed pair},\\
 (zM\sigma_i-\tau_{in})/(1-zM)&\text{for an appended shift}.
 \end{cases}
\]
These vectors are orthogonal by the row condition and \DLT{numerical_bounds_nested_projections}. The constant in \DHLdef{def:prime_score_mixed_conditions} drops out. For a listed pair the coefficient of $r_i^2\Delta_{in}$ in $2\langle W,Z_{in}\rangle-\|Z_{in}\|^2$ is at least
\[
 \frac{2(1/z-m)}{\nu_n z}-\frac1{\nu_n z^2}+\frac{2m}{\nu_n z}-\frac1z=K_{in}.
\]
For an appended shift the coefficient is $(m-zM^2)/(1-zM)^2\ge K_{in}$. Expanding $\|W-\sum_{i,n} Z_{in}\|^2\ge0$ in the norm with masses $q_JF_J$ proves the claim.
\end{proof}

\begin{definition}[Comparison condition]\label{def:prime_score_conditions_comparison_condition}
Let $d_i:=d_{i0}$ and $R':=R-\sum_i d_iU_i/(1+U_i)$. Require for every $(r_i)$ a family as in Definitions~\ref{def:prime_score_conditions_test_vectors}--\ref{def:prime_score_mixed_conditions} with
$P\ge m_*+R'-C+\sum_i(d_i-(\sqrt{d_i}-U_ir_i)^2-U_ir_i^2)+\sum_J q_JF_J\|W_J\|^2$.
\end{definition}

\begin{lemma}[Transfer to primes]\label{lem:prime_score_conditions_transfer_to_primes}
If the geometric score lies in $[G_-,G_+]$ and \DHLdef{def:prime_score_conditions_comparison_condition} holds, then $P\ge P_{\rm fin}$ and $L\le L_{\rm fin}$.
\end{lemma}
\begin{proof}
Apply \DLT{prime_score_conditions_projection_bound} and then maximize each row by \DLT{numerical_bounds_row_optimization}. The terms $d_iU_i/(1+U_i)$ restore the omitted part of $R$. This gives $P\ge P_{\rm fin}$, so $G-P\le L_{\rm fin}$. The budget is positive by \DLT{finite_score_mass_check}.
\end{proof}

\subsection{A comparison with thirty factor weights}\label{subsec:extended_factor_weights}

\begin{definition}[Third comparison]\label{def:quadratic_exterior_price_comparison}
In case $2$ retain $D_{36}$ and $T_{36}$. Use $Q_{36\mathrm b}$ and $A_{36\mathrm b}$ in place of $Q_{36}$ and $A_{36}$, with the same units. For $\eta:=.2295$ set $c_{ij0}:=1/(z_{ij}-(z_{ij}-\eta)_+^2/(2\eta))$.
\end{definition}

\begin{definition}[Extended bands]\label{def:extended_factor_weight_bands}
For case $2$ let $g:=k/2000$ and $840\le k<1000$. In the assignment and lower sums use
$ n_k:=\max\{\min(260,\lfloor(g-.41968)/(4h)\rfloor),\lfloor((5+3g-.0008)/12-.529852)/h\rfloor-2\}$.
\end{definition}

\begin{lemma}[Thirty squared norms]\label{lem:extended_factor_weights_thirty_squared_norms}
For the parameters below, $1+\sum_{p\ge2}\int\chi_n^2\,d\mu_p\le\nu_n$ and $n_k\ge n$ whenever $2000u_n\le k<1000$.
\end{lemma}
\begin{proof}
The five parameter columns have units of $1/2000$. Let $C_n$ be the upper sum for the composite part in units of $10^{-17}$. Use the partitions of \DHLdef{def:factorization_weights_two_and_three_blocks} and the cell bounds of \DLT{factorization_weights_squared_norms}.
\[
\begin{array}{r|rrrrr|rr}
n&u_n&b_n&c_n&l_n&t_n&C_n&10^6\nu_n\\ \hline
1&841&320&841&578&450&13266140948559673&1132662\\
6&842&317&842&574&447&14085998616325546&1140860\\
12&843&314&843&570&444&14845409440807678&1148455\\
19&845&310&845&565&440&15845318576220310&1158454\\
26&847&306&847&560&437&16761963880607419&1167620\\
36&850&300&850&552&431&18504443907781114&1185045\\
45&853&295&852&545&426&20042363928031425&1200424\\
54&855&290&842&538&421&22066682146389200&1220667\\
60&857&286&836&533&418&23540080799978059&1235401\\
64&858&284&832&530&416&24339742254528147&1243398\\
70&860&280&826&525&413&25752606934298603&1257527\\
75&862&277&820&521&410&27064008302175235&1270641\\
80&863&275&814&518&407&28223874133143371&1282239\\
84&864&272&810&514&405&29319205161436693&1293193\\
88&865&270&806&512&403&30239766661809767&1302398\\
92&866&268&802&509&401&31220726664591435&1312208\\
96&868&265&795&505&399&32941194456279959&1329412\\
100&869&263&789&502&396&34186304533475980&1341864\\
102&869&262&786&501&395&34573782435568006&1345738\\
105&870&260&780&498&394&35557673623578308&1355577\\
110&872&257&771&494&391&37539097965678132&1375391\\
115&873&254&762&490&388&39052547246103460&1390526\\
120&875&251&753&486&386&40741904722436918&1407420\\
125&876&249&747&483&383&42026962897033034&1420270\\
130&877&246&738&479&380&43724142054843837&1437242\\
135&879&243&729&475&377&45867898834531819&1458679\\
140&880&240&720&471&375&47407901243562622&1474080\\
145&882&237&711&467&372&49802233083780154&1498023\\
150&883&234&702&463&369&51707601885952087&1517077\\
155&885&231&693&459&367&53812535546798928&1538126\\
\end{array}
\]
Indeed $4b_n\ge u_n$ in every row. For $p\ge8$ and $\alpha_1\ge b_n$, four coordinates and their complement each have sum at least $u_n$, so $\chi_n=0$. For $2\le p\le7$ the same six denominators and rounding rule as in \DLT{factorization_weights_squared_norms} apply. For example, at $n=155$ the six upper sums are
\[
\begin{aligned}
&40570128487950513,\quad 8971216875291075,\quad 4090549352867728,\\
&180047371144354,\quad 561614337200,\quad 31845208058.
\end{aligned}
\]
The last column equals $10^6+\lceil C_n/10^{11}\rceil$. Both arguments of the maximum in \DHLdef{def:extended_factor_weight_bands} are nondecreasing. The table gives $u_n-.41968\ge4hn$ in every row. Since $n\le155$, the first argument suffices.
\end{proof}

\begin{definition}[Third list of shifts]\label{def:extended_factor_weights_shift_list}
For case $2$ take the thirty pairs $(n,\nu_n)$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, then append each integer from $156$ through $319$. Use this list in the projection increments, the recovery and the comparison condition.
\end{definition}

\begin{lemma}[Third finite loss bound]\label{lem:extended_factor_weights_finite_loss_bound}
In case $2$ we have $P_{\rm fin}\ge.99588633371638288$ and $L_{\rm fin}\le.03065479788515340$.
\end{lemma}
\begin{proof}
Using the $778$ selections in Definition~\ref{def:quadratic_exterior_price_comparison}, sum the short contributions and the four exterior charges as in \DLT{finite_score_contribution_before_projection}. The bounds in units of $10^{-17}$ are
\[
\begin{aligned}
10^{17}R&\ge27658173053031603, & 10^{17}C&\le549010243257617,\\
10^{17}(m_*+R-C)&\ge99054066500424295.
\end{aligned}
\]
Every band has positive shift, so the counts of assigned cells in \DLT{disjoint_shifts_lower_sum_on_cell} are unchanged. Reassign each cell by \DHLdef{def:extended_factor_weight_bands} before summing in \DHLdef{def:numerical_bounds_lower_masses}. Apply the two lower bounds for the increments in the proof of \DLT{numerical_bounds_recovered_contributions} to the list of \DHLdef{def:extended_factor_weights_shift_list}. The $1523$ rows have $H_i>0$, $0\le z_iM_n^-(z_i)<.227$ at the appended shifts and $0\le g_i<.779U_i$. Rounding each $E_i$ down at $21$ decimal places gives the following block floors in units of $10^{-17}$.
\[
\begin{array}{r|r@{\qquad}r|r}
\text{last degree}&\text{floor}&\text{last degree}&\text{floor}\\ \hline
6299&81173130636&6899&157625758007475\\
6499&1533383855125&7099&301685310522118\\
6699&8267730860612&7168&65373514838025
\end{array}
\]
Before rounding the six blocks, the sum is $5345668712139937962$ in units of $10^{-21}$. Thus
\[
 10^{17}P_{\rm fin}\ge99054066500424295+534566871213993=99588633371638288.
\]
\DLT{finite_score_mass_check} gives $10^{17}G\le102654113160153628$. Subtraction gives the loss bound.
\end{proof}

\subsection{A comparison through shift 552}\label{subsec:extended_shifts}

\begin{definition}[Fourth comparison]\label{def:series_exterior_price_comparison}
In case $3$ use $Q_{36\mathrm c}$ in the units of \DHLdef{def:finite_score_selections}. Retain $D_{36},T_{36},A_{36\mathrm b}$ and $\eta=.2295$. For $z>\eta$ define $u:=(z-\eta)/(z+\eta)$ and $p(z):=2z-\eta-2z(u+u^3/3+u^5/5+u^7/7+u^9/(9(1-u^2)))$.
\end{definition}

\begin{definition}[First exterior price]\label{def:extended_shifts_first_exterior_price}
For $z\le\eta$ set $p(z):=z$. In \DHLdef{def:finite_score_exterior_charge} take $c_{ij0}:=1/p(z_{ij})$, keeping the three other factors unchanged.
\end{definition}

\begin{lemma}[Integral bound]\label{lem:extended_shifts_integral_bound}
For $0<z\le.344$ we have $0<p(z)\le z-\int_{\min(z,\eta)}^z(z-t)\,dt/t$.
\end{lemma}
\begin{proof}
For $z\le\eta$ both sides equal $z$. Otherwise the right side is $2z-\eta-z\log(z/\eta)$. Integrating the geometric series for $2/(1-u^2)$ gives
\[
 \log(z/\eta)=2\sum_{j\ge0}\frac{u^{2j+1}}{2j+1}
 \le 2(u+u^3/3+u^5/5+u^7/7+u^9/(9(1-u^2))).
\]
The last expression is at most $2u/(1-u^2)<1$ since $0<u<1/5$. This proves both inequalities.
\end{proof}

\begin{definition}[Band assignment]\label{def:extended_shifts_band_assignment}
In case $3$, for $840\le k<1000$ let $g:=k/2000$. Define $a_k:=\lfloor(g-.41968)/(4h)\rfloor$ and $b_k:=\lfloor(5g-2.22011)/(12h)\rfloor$. Use $n_k:=\min(a_k,\max(260,b_k))$.
\end{definition}

\begin{definition}[Test positions]\label{def:extended_shifts_test_positions}
For each pair of Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds} set $N=n_{2000u_n}$, using $u$ of \DHLdef{def:six_further_shifts} in the last six pairs. Keep the first test at a tie and write $\nu(N)$ for its ceiling.
\end{definition}

\begin{lemma}[Band range]\label{lem:extended_shifts_band_range}
The $n_k$ increase weakly from $2$ to $552$. There are $35$ distinct positions, each at least the original shift of its test.
\end{lemma}
\begin{proof}
Both arguments of the minimum are nondecreasing. At $k=840$ and $999$ the minimum equals $a_k$, giving $2$ and $552$. Substitution of the $36$ endpoints in order gives
\[
\begin{array}{rrrrrrrrrrrr}
5&9&12&19&26&36&47&54&61&64&71&78\\
81&85&88&92&99&102&102&105&112&116&123&126\\
130&137&140&147&150&157&175&192&209&227&244&260.
\end{array}
\]
At $102$ retain the test originally at $100$. The multipliers are unchanged.
\end{proof}

\begin{definition}[Row sets]\label{def:extended_shifts_row_sets}
For $a=(i,r)$ a short row with $H_a:=H_{ir}>0$, write $z_a=z_{ir}$, $d_a=d_{ir}$ and $U_a=H_a/(1-z_a)$. Let $f_{Jr}$ be the minimum of $8192$ and the $T_{rj0}-p_{Jj0}$ with $p_{Jj0}>K_j$. Set $S_{aN}:=\{J:i\le f_{Jr}+N\}$.
\end{definition}

\begin{definition}[Increments]\label{def:extended_shifts_increments}
Take the positions through $227$, then every integer through $552$. In Definitions~\ref{def:numerical_bounds_price_differences} and~\ref{def:numerical_bounds_successive_increments} replace $i$ by $a$, $A_{i0}$ by $A_{ir}$ and $A_{l_{in},0}$ by $S_{aN}$. Write $X_{aN}$ for the mass of $S_{aN}$ and $\Delta_{aN}$ for the resulting increment.
\end{definition}

\begin{definition}[Two coefficients]\label{def:extended_shifts_two_coefficients}
For a listed position let $C_a(m):=1/(\nu(m) z_a^2)-1/z_a$. For $N\ge228$ let $D_a(N):=M_N^-(z_a)/(1-z_a M_N^-(z_a))$ with the bands of \DHLdef{def:extended_shifts_band_assignment}. For $228\le N\le260$ take $m(N)=244$ if $N\le244$ and $260$ otherwise.
\end{definition}

\begin{definition}[Choice on each increment]\label{def:extended_shifts_choice_on_each_increment}
Use $K_{aN}:=C_a(N)$ through $227$, $K_{aN}:=D_a(N)$ after $260$ and $K_{aN}:=\max\{C_a(m(N)),D_a(N)\}$ in between. Use the corresponding test, choosing the listed one on ties.
\end{definition}

\begin{definition}[Eight-group comparison]\label{def:extended_shifts_eight_group_comparison}
Use the rounding in \DLT{numerical_bounds_recovered_contributions} for $g_a$ with $K_{aN}$ and $\Delta_{aN}$. Define $E_a$ by \DHLdef{def:numerical_bounds_recovery} with these row data. Set $P_{552}:=m_*+R-C+\sum_a E_a$ and $L_{552}:=G-P_{552}$.
\end{definition}

\begin{lemma}[Projection bounds]\label{lem:extended_shifts_projection_bounds}
The increments in each row are squared norms of orthogonal vectors. If $K_{aN}\ge0$, then $0\le g_a\le\sum_N K_{aN}\Delta_{aN}$.
\end{lemma}
\begin{proof}
\DHLdef{def:finite_score_exterior_intervals} gives $p_{Jj0}\le T_{rj0}-b_{Jr}$ whenever $p_{Jj0}>K_j$. Thus $f_{Jr}\ge b_{Jr}$, so the sets $S_{aN}$ are nested and contain $A_{ir}$. Project $t_a(J):=z_a{\bf1}_{A_{ir}}(J)/((1-z_a)F_J)$ onto mean-zero functions supported on each set, with masses $q_JF_J$. \DLT{numerical_bounds_nested_projections} applies with these sets. The two lower differences in \DLT{numerical_bounds_recovered_contributions} round the positive terms down and the subtracted terms up. Taking positive parts, multiplying by $K_{aN}$ and rounding down proves the inequalities.

For $228\le N\le260$ we have $S_{aN}\subseteq S_{a,m(N)}$. A mixed identity constant on the latter set is therefore constant on the support of the increment at $N$. Using the listed test on this smaller set leaves its coefficient unchanged in the square expansion of \DLT{prime_score_conditions_projection_bound}. At a common shift the two tests have separate vectors, one for each type in \DHLdef{def:prime_score_mixed_conditions}. \DHLdef{def:extended_shifts_choice_on_each_increment} selects one per increment. Orthogonality within the row holds even when consecutive increments use the same test.
\end{proof}

\begin{lemma}[Finite loss through shift $552$]\label{lem:extended_shifts_finite_loss}
We have $P_{552}\ge.99652755180594628$ and $L_{552}\le.03001357979559000$.
\end{lemma}
\begin{proof}
Sum the $778$ selections of $Q_{36\mathrm c}$ by the prefix sums and outward rounding of \DLT{finite_score_contribution_before_projection}. With the price of \DHLdef{def:extended_shifts_first_exterior_price} this gives
\[
 10^{17}R\ge27646063151646709,\qquad 10^{17}C\le542303791465809.
\]
Adding $\lfloor10^{17}m_*\rfloor=71944903690650309$ to the difference gives $99048663050831209$.

All bands have positive shift by Lemma~\ref{lem:extended_shifts_band_range}. The assigned cell counts of \DLT{disjoint_shifts_lower_sum_on_cell} therefore remain unchanged. For each eligible block use the first band it meets, since the shifts are nondecreasing. Maximize over the eligible blocks of each cell and count the cell once. Sum by \DHLdef{def:numerical_bounds_lower_masses} down to $N=228$. The active rows have $.281<z_a\le.4149$ and $0\le z_aM_N^-(z_a)<.300$. Thus all coefficients are nonnegative since $2.145786\cdot.4149<1$.

For each group enter $q_J$ and $q_J/F_J$ at $b_{Jr}$, rounding only the latter down at $26$ places. Enter the two values of $q_JF_J$ rounded down and up at $26$ places at $\min(K_r,f_{Jr}+N)$. Sum downwards in degree to obtain $H_a,Y_a^-,X_{aN}^-,X_{aN}^+$. The last active degree is $7168$ in groups $0$ to $2$, $6932$ in groups $3$ to $5$ and $6918$ in groups $6$ and $7$. This gives $3\cdot1523+3\cdot1287+2\cdot1273=10976$ rows. Apply the two lower differences of \DLT{numerical_bounds_recovered_contributions}. At $N=228,260$ the appended coefficient is strictly larger in $992,1138$ rows of group zero, respectively.

The second column of each half gives $\lceil10^8\max_i g_a/U_a\rceil$ after rounding the products down at $27$ places. Hence $g_a<.815U_a$. With $s_r:=\sum_i\lfloor10^{21}E_a\rfloor$ we obtain
\[
\begin{array}{r|rr@{\qquad}r|rr}
r&\text{ceiling}&s_r&r&\text{ceiling}&s_r\\ \hline
0&78728769&5763739093022458785&4&79584388&1082267550751087\\
1&78728769&147770617348153087&5&79584388&11924331335352\\
2&78728769&83162712043417168&6&81460984&19358051584014760\\
3&79584388&24044021481697263&7&81460984&1752610272369278
\end{array}
\]
The sum of the eight integers gives
\[
\begin{aligned}
 10^{17}P_{552}
 &\ge99048663050831209+\lfloor6040921297634196780/10^4\rfloor\\
 &=99652755180594628.
\end{aligned}
\]
Subtract this from $102654113160153628$, the upper bound for $10^{17}G$ in \DLT{finite_score_mass_check}.
\end{proof}

\begin{definition}[Signed comparison]\label{def:extended_shifts_signed_comparison}
Let $\xi_a:=U_a\sqrt{d_a}/(U_a(1+U_a)-g_a)$. For vectors $W_J$ in a real Hilbert space use masses $q_JF_J$ in the inner product. Define
$\mathcal Q_{552}(W):=m_*-C+\sum_a(d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2)+\|W\|^2$.
\end{definition}

\begin{lemma}[Signed bound]\label{lem:extended_shifts_signed_bound}
If $P\ge\mathcal Q_{552}(W)$, then $P-P_{552}\ge2\langle W,Z\rangle-\|Z\|^2-\sum_a\xi_a^2g_a$ for every $Z$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:extended_shifts_finite_loss} gives $g_a<U_a$. By the row maximum of \DLT{numerical_bounds_row_optimization}, the contribution to $R$ plus $E_a$ equals
\[
 d_a-(\sqrt{d_a}-U_a\xi_a)^2-U_a\xi_a^2+\xi_a^2g_a .
\]
Inactive rows contribute zero. Subtract the sum from $\mathcal Q_{552}(W)-m_*+C$ and use $\|W-Z\|^2\ge0$. In particular, if $Z=\sum_a Z_a$, then the term $-\|Z\|^2$ includes $-2\sum_{a<b}\langle Z_a,Z_b\rangle$ in lexicographic order. Lemma~\ref{lem:extended_shifts_projection_bounds} only separates increments within a row.
\end{proof}

\subsection{A second mass table for 36 shifts}\label{subsec:radial_masses}

\begin{definition}[Masses and selections]\label{def:radial_masses_and_selections}
In case $4$ use $D_{36\mathrm d}$ and $Q_{36\mathrm d}$ in the units of Definitions~\ref{def:finite_geometric_score} and~\ref{def:finite_score_selections}. Keep the levels, prices, bands and tests of case $3$. Denote the resulting quantities by primes.
\end{definition}

\begin{definition}[Finite ratio]\label{def:radial_masses_finite_ratio}
For $G'\in[G'_-,G'_+]$ let $B':=G'-1$, $P':=m'_*+R'-C'+\sum_a E'_a$ and $L':=G'-P'$. Use $g'_a$ from \DHLdef{def:extended_shifts_eight_group_comparison} with the case $4$ data.
\end{definition}

\begin{lemma}[Budget]\label{lem:radial_masses_budget}
For $b:=25946497296160978149240$ we have $b<10^{24}B'<b+1$.
\end{lemma}
\begin{proof}
The first row of $D_{36\mathrm d}$ gives
\[
\begin{aligned}
10^{42}m'_*&=723685744390118596671616773350620894411351,\\
10^{42}G'_-&=1025946497296160978149240535279815598725992,\\
10^{42}G'_+&=1025946497296160978149240535279820642457902.
\end{aligned}
\]
The other $2547$ rows give
$10^{42}(m'_*+\sum_{i,r}d'_{ir}-G'_-)=902867120<5043731910=10^{42}(G'_+-G'_-)$.
Subtracting $10^{42}$ from each endpoint integer and dividing by $10^{18}$ gives the claim.
\end{proof}

\begin{lemma}[Short and exterior terms]\label{lem:radial_masses_short_and_exterior_terms}
For $a_0:=990838541565470636042994$ we have $a_0-1<10^{24}(m'_*+R'-C')<a_0+4$.
\end{lemma}
\begin{proof}
Use the $778$ selections in $Q_{36\mathrm d}$. Sum downwards from each cutoff for $H'_{ir}$ and use the four disjoint intervals of \DHLdef{def:finite_score_exterior_intervals} for each exterior group. Apply the rounding at $54$ places in the proof of \DLT{finite_score_contribution_before_projection} with the price of \DHLdef{def:extended_shifts_first_exterior_price}. Denote the resulting sums by $\widehat R$ and $\widehat C$. Taking floors gives
\[
\begin{aligned}
\lfloor10^{24}m'_*\rfloor&=723685744390118596671616,\\
\lfloor10^{24}\widehat R\rfloor&=272597981501531932237163,\\
\lfloor10^{24}\widehat C\rfloor&=5445184326179892865785.
\end{aligned}
\]
Adding the first two integers and subtracting the third gives $a_0$.
There are $10976$ nonzero lengths $H'_{ir}$, so $0\le R'-\widehat R\le10976\cdot10^{-54}$. For each selection the entries satisfy $q'_JS'_J<10^{13}\min_d s'_{Jd}$. Each interval has at most $8192-6918=1274$ terms. Subtraction of prefix sums keeps exactly the rounding errors in the interval. Thus
\[
0\le\widehat C-C'\le778\cdot9\cdot4(1274\cdot10^{13}+1)10^{-54}<10^{-33}.
\]
In units of $10^{-24}$, the fractional parts of the first two terms add less than two and the third subtracts less than one. The two rounding errors together add less than one, giving the claimed bounds.
\end{proof}

\begin{lemma}[Finite score]\label{lem:radial_masses_finite_score}
For $d:=31719465298435358989116307$ we have $d<10^{28}(1-P')<d+60976$.
\end{lemma}
\begin{proof}
The cutoffs in $Q_{36\mathrm d}$ agree row by row with those in $Q_{36\mathrm c}$. All lengths are positive. Hence the active rows, sets and coefficients are those of Lemma~\ref{lem:extended_shifts_finite_loss}. Recompute $H'_a$ exactly. For $Y'_a$ round $q'_J/F'_J$ down and for $X'_{aN}$ round $q'_JF'_J$ both ways at $26$ places before summation. Use the positive parts in \DLT{numerical_bounds_recovered_contributions} and round each product with $K_{aN}$ down at $27$ places to obtain $g'_a$ by summation.

For each group let $v_r:=\lceil10^8\max_i g'_a/U'_a\rceil$ and $s_r:=\sum_i\lfloor10^{28} E'_a\rfloor$ over active rows $a=(i,r)$. Substituting in \DHLdef{def:numerical_bounds_recovery} gives
\[
\begin{array}{c|r|r|r}
r&\text{rows}&v_r&s_r\\ \hline
0&1523&78711402&57131033899012699058068229\\
1&1523&78711402&1468343218671352212998408\\
2&1523&78711402&829867922443735000596071\\
3&1287&79476200&244629746328112835487585\\
4&1287&79476200&11091779894150470339502\\
5&1287&79476200&123091718358871345115\\
6&1273&81443015&191348713038955626098099\\
7&1273&81443015&18680675750916505959708
\end{array}
\]
In particular $0\le g'_a<.815U'_a$. The last column sums to $s:=59895119046858280580892717$. Each floor loses less than one unit, so Lemma~\ref{lem:radial_masses_short_and_exterior_terms} gives
\[
10^4(a_0-1)+s<10^{28}P'<10^4(a_0+4)+s+10976.
\]
Subtracting the endpoints from $10^{28}$ gives the two bounds.
\end{proof}

\begin{lemma}[Comparison with the prime score]\label{lem:radial_masses_comparison_with_prime_score}
If $P\ge\mathcal Q'_{552}(W)$ and $2\langle W,Z\rangle-\|Z\|^2\ge\sum_a(\xi'_a)^2g'_a$ for some $W,Z$, then $P\ge P'$.
\end{lemma}
\begin{proof}
By the proof of Lemma~\ref{lem:radial_masses_finite_score}, $g'_a<U'_a$ on all active rows. Thus the row identity in Lemma~\ref{lem:extended_shifts_signed_bound} applies with the new data. Summation gives
\[
P-P'\ge\|W\|^2-\sum_a(\xi'_a)^2g'_a\ge\|W-Z\|^2\ge0.
\]
\end{proof}

\subsection{The harmonic measure for the prime count}

\begin{definition}[Scale]\label{def:harmonic_measure_scale}
Fix distinct integer shifts $h_1,\ldots,h_{36}$ forming an admissible tuple. Let $s:=37/125$, $N:=8192$, $h:=s/N$, $R:=x^s$ and $W_0:=\prod_{p\le\log\log\log x}p$ over primes. Set $b:=\varphi(W_0)\log R/W_0$.
\end{definition}

\begin{definition}[Harmonic measure]\label{def:harmonic_measure}
Use the measure $\nu_x$ giving mass $1/(b\varphi(r))$ to each squarefree $r$ coprime to $W_0$. Set $t:=\log_R r$ and $u:=\log_R P^+(r)$, where $P^+(r)$ is the largest prime factor and $P^+(1):=1$.
\end{definition}

\begin{definition}[Limiting measure]\label{def:limiting_harmonic_measure}
Let $D(v)=1$ on $[0,1]$, with $D$ continuous and $vD'(v)=-D(v-1)$ for $v>1$. Let $\nu$ have marginal $\mathrm dt$ and conditional distribution $\Pr(u\le a\mid t)=D(t/a)$ for $a>0$.
\end{definition}

\begin{lemma}[Harmonic limit]\label{lem:harmonic_measure_limit}
On bounded $t$-intervals, $\nu_x$ converges weakly to $\nu$ in the variables $(t,u)$.
\end{lemma}
\begin{proof}
For $y\ge1$ the sum of $1/r$ over $r\le y$ coprime to $W_0$ is
$\varphi(W_0)\log y/W_0+O(\tau(W_0)(1+\log W_0))$ by inclusion and exclusion. To replace $1/r$ by $\mu^2(r)/\varphi(r)$ on these integers, convolve with the multiplicative function with local values $1/(p(p-1))$ and $-1/(p(p-1))$ at $p,p^2$, zero at higher powers, for $p\nmid W_0$. These are the nonconstant coefficients of $(1+X/(p-1))(1-X/p)$. Its absolute mass off $1$ tends to zero since $\sum_{p\nmid W_0}1/(p(p-1))=o(1)$. Applying the harmonic sum formula to each term gives
$\nu_x(t\le v)=v+o(1)$ uniformly for bounded $v\ge0$, since $\tau(W_0)(1+\log W_0)=o(b)$.

For fixed $a>0$ use inclusion and exclusion on the prime factors exceeding $R^a$. In the range $t\le v$ at most $\lfloor v/a\rfloor$ factors occur. Dropping coprimality of the remaining integer to the marked primes and allowing repetitions among marked primes costs $o(1)$, since a repeated prime contributes a sum bounded by a constant times $\sum_{p>R^a}(p-1)^{-2}$. The other marked sums are bounded by Mertens' theorem. That theorem gives limiting measure $\mathrm dz/z$ for $z=\log_R p$ with weight $1/(p-1)$ on $[a,v]$. Thus the limiting mass of $t\le v,\ u\le a$ is
\[
 \sum_{j\ge0}\frac{(-1)^j}{j!}
 \int_{z_1,\dots,z_j>a}(v-\sum z_i)_+\prod_i\frac{\mathrm dz_i}{z_i}.
\]
Differentiate in $v$ and rescale by $a$. The result at $y=v/a$ is the alternating sum of the integrals $F_j(y)$ of $\prod\mathrm dz_i/z_i$ over $z_i>1$, $\sum z_i\le y$, with coefficients $1/j!$ in absolute value and $F_0=1$. For $j\ge1$, multiplying the boundary integral for $F'_j(y)$ by $y=\sum z_i$ cancels each denominator in turn and gives $yF'_j(y)=jF_{j-1}(y-1)$ for $y>1$. Hence the alternating sum is $D(y)$. This proves convergence on the rectangles and gives the asserted conditional distribution. In particular $0\le D\le1$.
\end{proof}

\begin{lemma}[Products of coordinates]\label{lem:harmonic_measure_products_of_coordinates}
In fixed dimension on bounded totals, the product mass of tuples with a shared prime is $o(1)$.
\end{lemma}
\begin{proof}
Multiples of $p\nmid W_0$ have mass $O(1/(p-1))$ by removing $p$ and using Lemma~\ref{lem:harmonic_measure_limit}. Sum the product bound over primes and pairs of coordinates.
\end{proof}

\subsection{Divisor sums on an admissible tuple}
\begin{definition}[Roots]\label{def:admissible_tuple_roots}
For any set of shifts, use roots $\mathbf r$ with one integer per shift, whose product is squarefree and coprime to $W_0$. Let $\langle f,g\rangle_x:=\int fg\,\mathrm d\nu_x^{\otimes m}$ restricted to these roots, where $m$ is the number of shifts.
\end{definition}

\begin{definition}[Divisor sum]\label{def:admissible_tuple_divisor_sum}
For $m$ shifts indexed by $J$ and a bounded array $f$ supported on $\prod r_j\le x^a$, set
$\mathcal A_J(f;n):=b^{-m}\sum_{\mathbf r} f(\mathbf r)\prod_{j\in J}\{\varphi(r_j)^{-1}\prod_{p\mid r_j}(1-p\mathbf 1_{p\mid n+h_j})\}$.
\end{definition}

\begin{definition}[Averages]\label{def:admissible_tuple_averages}
Choose a residue class modulo $W_0$ avoiding the roots of all $n+h_j$, possible by admissibility. Let $\mathcal E$ be $W_0/x$ times the sum over $x\le n<2x$ in that class. Denote $\mathbf 1_{\mathbb P}(n+h_i)$ by $\pi_i$.
\end{definition}

\begin{lemma}[Ordinary pairing]\label{lem:admissible_tuple_ordinary_pairing}
For uniformly bounded arrays with support exponents $a,a'$ and $a+a'<1$,
$b^m\mathcal E(\mathcal A_J(f)\mathcal A_J(g))=\langle f,g\rangle_x+o(1)$.
\end{lemma}
\begin{proof}
Expand each root product as a sum over $d_j\mid r_j$ with factors $\mu(d_j)d_j\mathbf 1_{d_j\mid n+h_j}$. The coefficient at a given divisor tuple is $O(\prod_j d_j/\varphi(d_j))$ by removing the $d_j$ and applying Lemma~\ref{lem:harmonic_measure_limit}. The sum of absolute coefficients is at most $x^{a+o(1)}$ since an integer $d$ supports at most $\tau(d)^m$ such tuples and $d/\varphi(d)\le\tau(d)$. The Chinese remainder theorem therefore permits replacing progression counts by their densities, with normalized error at most $x^{a+a'-1+o(1)}$.

For every prime outside $W_0$ the shifts are distinct modulo $p$ once $x$ is large. In the local average the factor $1-p\mathbf 1_{p\mid n+h_j}$ has mean zero, second moment $p-1$, and product mean $-1$ for distinct shifts. Matching assignments at every prime give the diagonal $\langle f,g\rangle_x$. A prime occurring only once gives zero. At a mismatched prime the absolute local weight is $O_m((p-1)^{-2})$ including both denominators. After removing any nonempty set of mismatches, the absolute diagonal sum is $O_m(b^m)$ by Lemma~\ref{lem:harmonic_measure_limit}. The sum over mismatch sets contributes a relative factor $O_m(\prod_{p\nmid W_0}(1+C_m/(p-1)^2)-1)=o(1)$.
\end{proof}

\subsection{The full weight and an upper bound for arbitrary pairings}
\begin{definition}[Outer profile]\label{def:full_weight_outer_profile}
Take a bounded real profile $U$ on $36$ coordinates $(t,u)$ with discontinuities on a null set, supported on $\sum t_j\le1$. Let $I:=\int U^2\,\mathrm d\nu^{36}>0$. Use $A:=\mathcal A_{\{1,\ldots,36\}}(U)$ and $D_x:=\mathcal E(A^2)$.
\end{definition}

\begin{definition}[Marginals]\label{def:full_weight_marginals}
For $J_i:=\{1,\ldots,36\}\setminus\{i\}$ define $V_i$ by integrating $U$ in coordinate $i$ against $\nu$. Use $\nu_x$ instead for $V_{i,x}$ and require that the added root be coprime to the retained roots.
\end{definition}

\begin{definition}[Degree and mass]\label{def:full_weight_degree_and_mass}
On retained coordinates the degree is $\lceil N\sum_{j\in J_i}t_j\rceil$. Use $V_{i,l}$ and $V_{i,l,x}$ for the restrictions to degree $l$. Set $d_l:=(s/I)\sum_i\int V_{i,l}^2\,\mathrm d\nu^{35}$, $0\le l\le N$.
\end{definition}

\begin{definition}[Prime score and loss]\label{def:full_weight_prime_score_and_loss}
Let $P$ be as in \DHLdef{def:prime_score_criterion} with weight $A^2$ in the chosen class and zero elsewhere. Set $G:=\sum_l d_l$, $L:=G-P$ and $B:=G-1$ for this profile.
\end{definition}

\begin{lemma}[Restriction to a prime]\label{lem:full_weight_restriction_to_prime}
We have $b^{36}D_x\to I$. On $\pi_i=1$ for large $x$, $A=\sum_l\mathcal A_{J_i}(V_{i,l,x})$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:admissible_tuple_ordinary_pairing}, \ref{lem:harmonic_measure_limit} and~\ref{lem:harmonic_measure_products_of_coordinates}, using $2s<1$. Every factor $1-p\mathbf 1_{p\mid n+h_i}$ in the detected coordinate equals one on $\pi_i=1$ since $r_i\le R<n+h_i$. Sum out that root. The arrays $V_{i,l,x}$ are uniformly bounded by Lemma~\ref{lem:harmonic_measure_limit}. Their squared harmonic norms converge to $\int V_{i,l}^2\,\mathrm d\nu^{35}$ by introducing two independent erased roots and applying Lemmas~\ref{lem:harmonic_measure_limit} and~\ref{lem:harmonic_measure_products_of_coordinates}. The boundaries of the retained degrees have measure zero.
\end{proof}

\begin{definition}[Prime matrix]\label{def:full_weight_prime_matrix}
Let $H_x$ be the positive semidefinite matrix with quadratic form
$H_x[c]:=D_x^{-1}\sum_i\mathcal E(\pi_i(\sum_l c_l\mathcal A_{J_i}(V_{i,l,x}))^2)$.
Set $z_l:=1/2-lh$ and $T:=13837$.
\end{definition}

\begin{lemma}[An ordinary majorant]\label{lem:full_weight_ordinary_majorant}
For each fixed real vector $c$, $\limsup H_x[c]\le\sum_{l=0}^N c_l^2d_l/z_l$.
\end{lemma}
\begin{proof}
Choose $0<\epsilon<.204$ and set $a_l:=z_l-\epsilon$. For a fixed $i$, multiply summand $l$ inside the square by
\[
 S_l(n):=\frac{1}{Z_l}\sum_{r\le x^{a_l},\,(r,W_0)=1}
 \frac{\mu^2(r)}{\varphi(r)}\prod_{p\mid r}(1-p\mathbf 1_{p\mid n+h_i}),
 \qquad Z_l:=\sum_{r\le x^{a_l},\,(r,W_0)=1}\frac{\mu^2(r)}{\varphi(r)} .
\]
This is one on $\pi_i=1$. Dropping $\pi_i$ after multiplication gives an upper bound by a nonnegative ordinary square. Lemma~\ref{lem:harmonic_measure_limit} gives $Z_l/b\to a_l/s$. Each product of a retained divisor and an auxiliary divisor is at most $x^{lh+a_l}=x^{1/2-\epsilon}$. Thus the progression counting error in the square is $o(D_x)$ by the divisor expansion of \DLT{admissible_tuple_ordinary_pairing}.

The auxiliary root need not be coprime to the retained roots. At each prime there are at most two factors on either side and those on the same side belong to distinct shifts. With three or four factors, the absolute local mean is $O(p)$ since at most two factors can have size $p-1$ in any residue and only a bounded number of residues are exceptional. After the harmonic denominators this is $O(p^{-2})$. With two factors at distinct shifts it is $1/(p-1)^2$ in absolute value. For a nonempty set of such primes the remaining matched factors sum to $O(b^{36})$. The product of the two normalizations is $O(b^{-72})$, so the total error is $O(b^{-36})(\prod_{p\nmid W_0}(1+C/p^2)-1)=o(D_x)$ by Lemma~\ref{lem:full_weight_restriction_to_prime}. The independent diagonal can also include overlaps at cost $o(D_x)$ by Lemma~\ref{lem:harmonic_measure_products_of_coordinates}.

Distinct retained degrees have zero diagonal product. For degree $l$ the auxiliary diagonal equals $1/Z_l$. The retained diagonal gives $b^{-35}\langle V_{i,l,x},V_{i,l,x}\rangle_x$. Divide by $D_x$ and use Lemma~\ref{lem:full_weight_restriction_to_prime} to obtain $\sum_l c_l^2d_l/a_l$ after summation over $i$. Let $\epsilon$ decrease to zero after taking the upper limit.
\end{proof}

\subsection{Prime pairings and the remaining correlations}
\begin{lemma}[Prime pairing]\label{lem:prime_pairing}
For $l+j\le T$, $(H_x)_{lj}=\mathbf 1_{l=j}d_l+o(1)$.
\end{lemma}
\begin{proof}
Fix $i$ and take $J:=J_i$, $m:=35$, $f:=V_{i,l,x}$ and $g:=V_{i,j,x}$. The support exponents are $a:=lh$ and $a':=jh$, with $a+a'\le Th=.4999697265625$. Expand the two divisor sums as in \DLT{admissible_tuple_ordinary_pairing}, using the von Mangoldt weight $\Lambda(n+h_i)/\log x$ first. The compatible divisor pairs impose primitive classes on $n+h_i$ with moduli $q\le W_0 x^{a+a'}$ since the other shifts avoid zero at every contributing prime. For each modulus the total absolute coefficient is $O(\tau(q)^C)$ for fixed $C$, by the coefficient bound of \DLT{admissible_tuple_ordinary_pairing} and the bounded number of assignments per prime. \DLT{bombieri_vinogradov_theorem} applies with fixed exponent strictly between $a+a'$ and $1/2$. Indeed for the maximum $\Delta(q)$ over primitive classes of the absolute discrepancy of $\Lambda$ on $[x,2x)$ from its mean over those classes, Cauchy--Schwarz bounds the weighted sum by
\[
 (\sum_q\Delta(q))^{1/2}
 (\sum_q\tau(q)^{2C}\Delta(q))^{1/2}.
\]
The first sum is $O_A(x/(\log x)^A)$ for every $A>0$. The second is $O(x(\log x)^{C'})$ by $\Delta(q)\ll x\log x/q$ and $\sum_{q\le x}\tau(q)^{2C}/q\le\prod_{p\le x}(1+2^{2C}/p+O_C(p^{-2}))$. The product thus saves every fixed power of $\log x$, absorbing $W_0 b^{36}$ since $\log W_0=O(\log\log\log x)$. Fixed translations of endpoints cost $x^{a+a'+o(1)}$.

The prime number theorem gives the common factor $W_0/(\varphi(W_0)\log x)=s/b$ times $1+o(1)$. Removing powers of primes dividing $q$ from the common sum costs $O((\log x)^2)$ per modulus before normalization. Locally one excludes one residue. A singleton now has mean $-1/(p-1)$, a matching pair has mean $p-1/(p-1)$ and distinct shifts have product mean $1-2p/(p-1)$. After inserting the harmonic denominators all changes are $O_m((p-1)^{-2})$, so the proof of \DLT{admissible_tuple_ordinary_pairing} applies. Each divisor sum is $x^{o(1)}$ pointwise by the divisor bound, making proper prime powers negligible. We obtain
\[
 b^{36}\frac{\mathcal E(\Lambda(n+h_i)\mathcal A_J(f)\mathcal A_J(g))}{\log x}
 =s\langle f,g\rangle_x+o(1).
\]
For prime arguments, replacing $\log(n+h_i)/\log x$ by one changes the sum over $i$ after division by $D_x$ by at most
\[
 \frac{O(1)}{\log x}\sqrt{(H_x)_{ll}(H_x)_{jj}}=o(1).
\]
Here Cauchy--Schwarz gives the first bound and Lemma~\ref{lem:full_weight_ordinary_majorant} bounds both factors even if $2lh$ or $2jh$ exceeds $1/2$. The inner products vanish for distinct degrees. For equal degrees sum over $i$ and use Lemma~\ref{lem:full_weight_restriction_to_prime} and \DHLdef{def:full_weight_degree_and_mass}.
\end{proof}

\begin{lemma}[Limit matrix]\label{lem:prime_pairings_limit_matrix}
There is a symmetric matrix $H$ with $P=H[\mathbf1]$, $0\le H\le\operatorname{diag}(d_l/z_l)$ and $H_{lj}=\mathbf 1_{l=j}d_l$ for $l+j\le T$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:full_weight_restriction_to_prime}, $P=\liminf_{x\to\infty}H_x[\mathbf 1]$. Take a sequence attaining this lower limit. Lemma~\ref{lem:full_weight_ordinary_majorant} bounds each diagonal entry, hence all entries by positivity. Pass to a convergent subsequence and apply Lemmas~\ref{lem:full_weight_restriction_to_prime} and~\ref{lem:full_weight_ordinary_majorant}. \DLT{prime_pairing} gives the stated entries.
\end{proof}

\begin{definition}[Inner and outer vectors]\label{def:prime_pairings_inner_and_outer_vectors}
Let $K:=6918$, $e:=T-N=5645$. Realize $H$ as the Gram matrix of vectors $v_l$. Set $C:=\sum_{j>K}v_j$ and $f_i:=\langle v_i,C\rangle/\sqrt{d_i}$ for $i\le K$ when $d_i>0$, zero otherwise.
\end{definition}

\begin{lemma}[Prefix inequality]\label{lem:prime_pairings_prefix_inequality}
For $e<m\le K$ we have $\sum_{i\le m}f_i^2/(1-z_i)\le\sum_{j>T-m}d_j/z_j$.
\end{lemma}
\begin{proof}
The vectors $v_i/\sqrt{d_i}$ with $i\le K$ and $d_i>0$ are orthonormal by \DLT{prime_pairings_limit_matrix}. A zero mass forces $v_i=0$ by the upper matrix bound. Let $C_m:=\sum_{j>T-m}v_j$. Since $T-m\ge K$, the difference $C-C_m$ is orthogonal to $v_i$ for $i\le m$ by the known entries of $H$. Bessel's inequality gives $\|C_m\|^2\ge\sum_{i\le m} f_i^2$.

Apply the upper matrix bound to $C_m+\sum_{i\le m}u_i v_i/\sqrt{d_i}$, omitting zero masses. Expand and cancel $\sum u_i^2$ to obtain
\[
 \|C_m\|^2+\sum_{i\le m}\{2u_if_i-(1/z_i-1)u_i^2\}
 \le\sum_{j>T-m}d_j/z_j.
\]
Choose $u_i=z_if_i/(1-z_i)$. Adding the Bessel lower bound gives the claim since $1+z_i/(1-z_i)=1/(1-z_i)$.
\end{proof}

\begin{definition}[Prices]\label{def:prime_pairings_prices}
Choose $q_{e+1}\ge\cdots\ge q_K\ge q_{K+1}:=0$ and set $j(i):=T+1-i$. Set
$F(q):=\sum_{i\le e}d_i+\sum_{i=e+1}^K\{d_i q_i/(1-z_i+q_i)-q_i d_{j(i)}/z_{j(i)}\}$.
\end{definition}

\begin{lemma}[Prime lower bound]\label{lem:prime_pairing_lower_bound}
For every choice of prices in \DHLdef{def:prime_pairings_prices}, $P\ge F(q)$.
\end{lemma}
\begin{proof}
Project $\sum_l v_l$ onto the orthonormal family in the proof of \DLT{prime_pairings_prefix_inequality}. Its squared projection is $\sum_{i\le K}(\sqrt{d_i}+f_i)^2$, at most $P$. For $i\le e$, all outer degrees pair in the known range, so $f_i=0$.

Multiply \DLT{prime_pairings_prefix_inequality} by $q_m-q_{m+1}$ and sum over $m$. The coefficient of $f_i^2/(1-z_i)$ for $i>e$ is $q_i$. An exterior index $j$ first enters at $m=T+1-j$, so the corresponding coefficient is $q_{T+1-j}$ if this index is at most $K$, and otherwise zero. This yields
\[
 \sum_{i=e+1}^K q_i f_i^2/(1-z_i)
 \le\sum_{i=e+1}^K q_i d_{j(i)}/z_{j(i)} .
\]
For each $i>e$ through $K$, completing the square gives
\[
 (\sqrt{d_i}+f_i)^2+\frac{q_i f_i^2}{1-z_i}
 =\frac{d_iq_i}{1-z_i+q_i}
  +\frac{1-z_i+q_i}{1-z_i}
   (f_i+\frac{(1-z_i)\sqrt{d_i}}{1-z_i+q_i})^2 .
\]
Drop the nonnegative squares and use the summed inequality. All entries outside the known range were allowed to vary subject only to the two matrix bounds.
\end{proof}

\subsection{The profile on 36 coordinates}
\begin{definition}[Cells and grades]\label{def:prime_profile_cells_and_grades}
For $0<t\le1$ set $j:=\lceil Nt\rceil$. A coordinate has grade equal to the least $l\in\{0,1,2\}$ with $jh\,u/t\le c_l$, where $(c_0,c_1,c_2):=(.0985,.1303,.1705)$. The grade of a list is the maximum grade.
\end{definition}

\begin{definition}[Coordinate factors]\label{def:prime_profile_coordinate_factors}
Let $Y_a(j)$, $0\le a<16$, be the entries of the table $Y_{36\mathrm d}$ divided by $2^{32}$, with columns $0$ through $N$. The header gives $N,36,16,232$.
\end{definition}
\begin{definition}[Ordered groups]\label{def:prime_profile_ordered_groups}
Order each group of triples lexicographically. Take $(a,a,0)$ for $0\le a\le5$, then $(a,b',1)$ for $a\in\{0,3\}$, $6\le b'\le10$, then $(a,b',2)$ for $a\in\{0,3\}$, $b'\in\{6,8,9,10\}$. Finish with $(a,b',1)$ for $a\in\{0,1\}$, $11\le b'\le15$, then $(1,7,1),(1,8,1)$.
\end{definition}

\begin{definition}[Heights]\label{def:prime_profile_heights}
Set $Q:=2^{232}$. Table $H_{36\mathrm d}$ gives $31$ knots from zero to $N$, then rows by grade and triple. At each knot with entry $v$ use $\lfloor Qv/10^9\rfloor$. Between knots add the floor of the slope between these integers at each step from the left knot. Divide by $Q$ to obtain $H_{l,r}(m)$.
\end{definition}

\begin{definition}[Symmetric factor]\label{def:prime_profile_symmetric_factor}
For triple $r=(a,b',p)$ choose a uniform $p$-subset $S$ of $\{1,\ldots,36\}$. Set $W_r:=\mathbb E_S[(\prod_{\alpha\in S}Y_{b'}(j_\alpha))(\prod_{\alpha\notin S}Y_a(j_\alpha))]$.
\end{definition}
\begin{definition}[Profile]\label{def:prime_profile}
On the cells $0<t_\alpha\le1$ with $m:=\sum_\alpha j_\alpha\le N$ and list grade $l$ take $U:=\sum_r H_{l,r}(m)W_r$. Set $U:=0$ elsewhere, including all missing grades.
\end{definition}

\begin{lemma}[Cell measure]\label{lem:prime_profile_cell_measure}
In cell $j$, grades at most $l$ have mass $p_l(j)/N$ for $p_l(j):=D(jh/c_l)$. Position is uniform in each grade of positive mass.
\end{lemma}
\begin{proof}
The condition is $u\le c_l t/(jh)$, whose probability given $t$ is $D(jh/c_l)$ by \DHLdef{def:limiting_harmonic_measure}. Subtract consecutive cumulative probabilities for individual grades. All boundaries have measure zero by continuity in that definition. Also $\sum t_\alpha\le m/N$ and the table entries are bounded, verifying the support and regularity of \DHLdef{def:full_weight_outer_profile}.
\end{proof}

\begin{definition}[Erased heights]\label{def:prime_profile_erased_heights}
For retained grade $l$ and erased factor $Y_v$, use
$E_{l,r,v}(m):=N^{-1}\sum_{j=1}^{N-m}Y_v(j)\sum_{d=l}^2 H_{d,r}(m+j)(p_d(j)-\mathbf 1_{d>l}p_{d-1}(j))$,
taking $p_{-1}=0$.
\end{definition}

\begin{lemma}[Degree conversion]\label{lem:prime_profile_degree_conversion}
For 35 cells of fixed grades and index sum $m$, the fraction at degree $i$ is $w_{m-i}/35!$, with $w_j$ the Eulerian number of order $35$ and index $j$ extended by zero.
\end{lemma}
\begin{proof}
Erasing a coordinate of a triple term gives \DHLdef{def:prime_profile_erased_heights} by separating grades below or equal to the retained maximum from larger grades. Thus the marginal is constant on each retained cell with fixed grades. The deficits $j_\alpha-Nt_\alpha$ are independent uniform variables by \DLT{prime_profile_cell_measure}. The degree is $m$ minus the floor of their sum. The volume below an integer $j$ in the unit cube equals $C_j/35!$ with $C_j:=\sum_{a=0}^j(-1)^a\binom{35}a(j-a)^{35}$ by translating each subset of coordinates exceeding one. Take $w_j=C_{j+1}-C_j$.
\end{proof}

\subsection{Masses by degree and a lower bound for the prime score}
\begin{definition}[Coordinate polynomials]\label{def:degree_masses_coordinate_polynomials}
For grade bound $l$ and factors $Y_a,Y_b$ set
$A_{ab,l}(X):=\sum_{j=1}^N Y_a(j)Y_b(j)p_l(j)X^j/N$.
Truncate all products after degree $N$.
\end{definition}

\begin{definition}[Retained totals]\label{def:degree_masses_retained_totals}
Let $U_{m,l}$ be the contribution of retained sum of indices $m$ and grade $l$ to $\sum_i\int V_i^2\,\mathrm d\nu^{35}$, where $i$ indexes the erased coordinate.
\end{definition}

\begin{lemma}[Contractions]\label{lem:degree_masses_contractions}
For $a,b$ marks on $M$ positions with overlap $v$, the multiplicity is $\binom Ma\binom av\binom{M-a}{b-v}$.
\end{lemma}
\begin{proof}
Choose the first set, its intersection with the second set and the remaining positions of the second set. For each ordered pair of triples $r,r'$ of orders $p,p'$ divide this multiplicity by $\binom{36}p\binom{36}{p'}$. With $M=36$ take $(a,b)=(p,p')$. With $M=35$ take $(a,b)=(p-x,p'-y)$ summing over $x,y\in\{0,1\}$ with nonnegative differences, where $x,y$ record membership of the erased position. Multiply by $36$ in this case.

For grade bound $l$ multiply the coordinate polynomials of \DHLdef{def:degree_masses_coordinate_polynomials} in the four classes of positions. The counts of positions marked by neither, the first alone, the second alone and both are $M-a-b+v,a-v,b-v,v$. Subtract the product for grade bound $l-1$ using zero below grade zero. This difference enforces maximum grade $l$. Multiply its coefficient at $m$ by the two heights for this grade and sum, using the erased heights of \DHLdef{def:prime_profile_erased_heights} when $M=35$. In that case choose the erased factor of each term according to $x,y$. This yields $U_{m,l}$, and the sum over $m,l$ at $M=36$ yields $I$.
\end{proof}

\begin{lemma}[Mass and budget]\label{lem:degree_masses_mass_and_budget}
The profile in \DHLdef{def:prime_profile} gives $1.01002499999996<I<1.010025$ and
$.025946497296160978149240<B<.025946497296160978149241$.
\end{lemma}
\begin{proof}
For $p_l$ evaluate $D$ at $v=jh/c_l$. Take $m=4$ and $v=(k+y)/m$ with $0\le y\le1$. Expand $D(v)=\sum_{n\ge0}a_{kn}y^n$. Up to $k=m-1$ the series is one. At $k\ge m$ take the preceding value at one for the constant coefficient. The differential equation gives
\[
 a_{k,n+1}=-\frac{a_{k-m,n}+n a_{kn}}{(n+1)k}.
\]
Induction in $n$ gives $|a_{kn}|\le m^{-n}$. The convergent series solves the equation on each cell. At precision $b_0$ binary places, truncation at $d=\lceil b_0/\log_2 m\rceil$ costs at most $m^{-d}/(m-1)$. Round outwards at each recurrence and Horner step. Add one unit of error at transitions and evaluations, strictly more than this tail. Starting at $b_0=280$, increasing by $48$ if needed, the resulting bounds determine the floors of $Qp_l$ for all cells. Repeating with $m=8$ and $b_0=312$ gives the same floors.

Use units of $1/Q$ for polynomial coefficients. Use $\lfloor Qp_l(j)\rfloor/Q$ and round down the coordinate polynomial coefficients and each product in the order of \DHLdef{def:degree_masses_product}. Since $0\le Y_a<32$, the input error in the sum of absolute coefficients is at most $2(N+1)$ units. For two integer coefficient lists with sums $A,B$ and error bounds $e,f$ in units, use
\[
 N+1+\lceil(Af+Be+ef)/Q\rceil
\]
units for the product by the convolution inequality. Products are nonnegative before inserting the heights. For the erased heights use the input floors of $Qp_d$ and round down only at the end. The error is below $2^{-138}$ since $|H_{l,r}|<4096$, $Y_v<32$ and each grade difference costs at most $2/Q$.

For a product with sum $A$ and error $e$, let $a,b'$ bound the two absolute heights in units and let $\epsilon$ be zero for exact heights and $2^{94}$ for erased heights. In units of $Q^{-3}$ charge
$e(a+\epsilon)(b'+\epsilon)+A\epsilon(a+b'+\epsilon)$
by expanding the two height errors and then the product error. Apply the multiplicities in \DLT{degree_masses_contractions}, adding errors for both grade bounds. Denote the resulting endpoints of $I$ by $I_-,I_+$ and the sum of the absolute errors of all $U_{m,l}$ by $E$. This uses the sum of absolute errors over each entire list.

Exact integer summation gives $\lfloor10^{30}I_-\rfloor=1010024999999960605719421912912$, $\lceil10^{30}I_+\rceil=\lfloor10^{30}I_-\rfloor+1$ and $10^{39}E<404$. For each degree $i$ and grade $l$ compute $s\sum_{j=0}^{34} w_j U_{i+j,l}/35!$ from the central values, extending by zero. Subtract $sE$ for the lower endpoint and add $sE$ for the upper endpoint since the weights are nonnegative and sum to one after division by $35!$. Divide by $I_+$ below and $I_-$ above, clipping the lower endpoint at zero. Round outwards at $42$ decimal places before summing over $l$ to obtain $d_i^-,d_i^+$ by \DLT{prime_profile_degree_conversion}. Summation gives
\[
\begin{aligned}
 10^{42}\sum_{i\le e} d_i^-&=723685744390118596671616773350620894411351,\\
 10^{42}\sum_{i}d_i^-&=1025946497296160978149240535279815598725992,\\
 10^{42}\sum_{i}d_i^+&=1025946497296160978149240535279820642457902 .
\end{aligned}
\]
The three integers coincide with the first row of $D_{36\mathrm d}$ in Lemma~\ref{lem:radial_masses_budget}. Thus $G\in[G'_-,G'_+]$ for this profile. Subtract one from the last two totals after rescaling to bound $B$.
\end{proof}

\begin{definition}[Mass bounds]\label{def:degree_masses_mass_bounds}
Let $d_i^-,d_i^+$ be the sums of the three grade endpoints rounded outwards at 42 decimal places in the proof of \DLT{degree_masses_mass_and_budget}. Use \DHLdef{def:degree_masses_product} for multiplication.
\end{definition}
\begin{definition}[Product order]\label{def:degree_masses_product}
Take the triple with larger first index first, breaking ties by later position. Use the four classes in the order of \DLT{degree_masses_contractions}. Recursively split off the last factor, halving instead when the length is a power of two and the first and last unordered factor pairs coincide.
\end{definition}
\begin{definition}[Integer prices]\label{def:degree_masses_integer_prices}
With $M:=10^{12}$, $a_i:=1-z_i$ let $r_{K+1}:=0$. For $i=K,\ldots,e+1$ take
$r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{a_i z_{j(i)}d_i^-/d_{j(i)}^+}\rfloor-\lceil Ma_i\rceil))$.
For zero denominator take $r_i:=M^2$. Set $q_i:=r_i/M$.
\end{definition}

\begin{lemma}[Prime score]\label{lem:degree_masses_prime_score}
The profile in \DHLdef{def:prime_profile} gives $P>.86354618612018744532$.
\end{lemma}
\begin{proof}
The maximum in \DHLdef{def:degree_masses_integer_prices} makes the prices nonnegative and nonincreasing. Compute the square-root floor by taking the integer square root of the floor of the squared expression. There are $1001$ positive $r_i$ and the integer sums are
\[
 \sum r_i=6049118716820887650350658,\qquad
 \sum i r_i=34168623097697258685204013141 .
\]
Round the contribution at $e<i\le K$ in \DHLdef{def:prime_pairings_prices} downwards by taking
\[
 n_i:=\lfloor 10^{36}d_i^-q_i/(a_i+q_i)\rfloor
      -\lceil10^{36}q_i d_{j(i)}^+/z_{j(i)}\rceil .
\]
The sum of the $n_i$ is $139860441730068848656103250505277563$. Add $10^{-36}\sum n_i$ to the lower sum through $e$ from the proof of \DLT{degree_masses_mass_and_budget}. \DLT{prime_pairing_lower_bound} gives
\[
 10^{42}P\ge863546186120187445327720023855898457411351 .
\]
\end{proof}

\begin{lemma}[Zero prices]\label{lem:degree_masses_zero_prices}
For \DHLdef{def:prime_profile}, zero prices give $L/B<11.649386$.
\end{lemma}
\begin{proof}
Since $(5645+8192)h=.4999697265625$, every degree through $5645$ pairs with all retained degrees below the Bombieri--Vinogradov threshold. Choose every price equal to zero in \DLT{prime_pairing_lower_bound}. The first total in the proof of \DLT{degree_masses_mass_and_budget} gives $P>.72368574439011859667$. The upper endpoint for $G$ then gives $L<.30226075290604238148$. The inequality
$11.649386\cdot.02594649729616097814>.30226075290604238148$
proves the claim.
\end{proof}

\begin{lemma}[Criterion for two primes]\label{lem:degree_masses_criterion_for_two_primes}
If $B>0$ and $L/B<1$ in \DHLdef{def:full_weight_prime_score_and_loss}, infinitely many translates of the tuple contain at least two primes.
\end{lemma}
\begin{proof}
The definitions give $P-1=B-L>0$. The denominator $D_x$ is eventually positive by Lemma~\ref{lem:full_weight_restriction_to_prime}. Thus on each sufficiently large dyadic interval the weighted mean of the number of prime shifts exceeds one. Some translate in each of these disjoint intervals contains at least two primes.
\end{proof}

\begin{definition}[Finer retained degrees]\label{def:degree_masses_finer_retained_degrees}
Keep the profile of \DHLdef{def:prime_profile}. Set $n_*:=37N=303104$ and use degree $\lceil n_*\sum t_j\rceil$ on the retained coordinates. Denote the masses and prime matrices of Definitions~\ref{def:full_weight_degree_and_mass} and~\ref{def:full_weight_prime_matrix} for this partition by $D_i^*$ and $H_x^*$.
\end{definition}

\begin{definition}[Pairing range]\label{def:degree_masses_pairing_range}
Put $T_*:=512000$, $K_*:=256000$, $e_*:=T_*-n_*=208896$, $J(i):=T_*+1-i$, $Z_i:=1/2-i/1024000$ and $A_i:=1-Z_i$.
\end{definition}

\begin{lemma}[Pairing at the boundary]\label{lem:degree_masses_pairing_at_boundary}
Some limit $H^*$ of $H_x^*$ satisfies $H^*[\mathbf 1]=P$, $0\le H^*\le\operatorname{diag}(D_i^*/Z_i)$ and $H^*_{ij}=\mathbf 1_{i=j}D_i^*$ for $i+j\le T_*$.
\end{lemma}
\begin{proof}
The outer weight and $D_x$ are unchanged. Each original retained degree is a disjoint union of finer degrees, so $G=\sum_i D_i^*$. All new cuts have null boundary by the Lebesgue marginal in \DHLdef{def:limiting_harmonic_measure}. The proof of Lemma~\ref{lem:full_weight_restriction_to_prime} therefore gives the same decomposition and norm limits for these restrictions, including any further fixed cuts by retained total.

A retained root in degree $i$ has product at most $x^{i/1024000}$ since $s/n_*=1/1024000$. In the proof of Lemma~\ref{lem:full_weight_ordinary_majorant} take auxiliary exponent $Z_i-\epsilon$ for $0<\epsilon<.204$. Each combined support exponent is $1/2-\epsilon$, and disjoint pieces have zero ordinary diagonal pairing. The proof applies to every such subdivision with this same auxiliary exponent on all parts of degree $i$. This gives the asserted upper matrix bound in the limit. Select a subsequence as in \DLT{prime_pairings_limit_matrix}. For $i+j<T_*$ the proof of \DLT{prime_pairing} applies with support sum $(i+j)/1024000<1/2$.

For $i+j=T_*$ both indices are positive since $n_*<T_*$. In each of the two factors omit the strip where $n_*\sum t_k$ lies within $\eta$ of the upper endpoint of its degree, with $0<\eta<1$ fixed. The support sum is now at most $1/2-2\eta/1024000$. The same prime pairing argument gives the diagonal integral on the truncated pieces. Let $R_i(\eta)$ denote the omitted mass in degree $i$. The upper limit of the absolute error in the matrix entry is at most
\[
 \sqrt{R_i(\eta)D_j^*/(Z_iZ_j)}+\sqrt{D_i^*R_j(\eta)/(Z_iZ_j)},
\]
where the two terms follow by removing the first and then the second strip, applying Cauchy--Schwarz and the subdivision bound to each pairing. The omitted masses tend to zero by the null boundary property. Letting $\eta$ decrease to zero after taking the limit in $x$ proves the assertion.
\end{proof}

\begin{definition}[Price functional]\label{def:degree_masses_price_functional}
For $q_{e_*+1}\ge\cdots\ge q_{K_*}\ge0$ set
$F_*(q):=G-\sum_{i>e_*} D_i^*+\sum_{e_*<i\le K_*}(D_i^*q_i/(A_i+q_i)-q_i D_{J(i)}^*/Z_{J(i)})$.
\end{definition}

\begin{lemma}[Prices on finer degrees]\label{lem:degree_masses_prices_on_finer_degrees}
For every price vector in \DHLdef{def:degree_masses_price_functional}, $P\ge F_*(q)$.
\end{lemma}
\begin{proof}
Use Gram vectors of \DLT{degree_masses_pairing_at_boundary}. All degrees through $K_*$ are mutually orthogonal since $2K_*=T_*$. Degrees through $e_*$ are orthogonal to all exterior degrees since $e_*+n_*=T_*$. For $e_*<m\le K_*$ only exterior vectors with $j>T_*-m$ can contribute to the projection on degrees through $m$. The proof of \DLT{prime_pairings_prefix_inequality} therefore applies with masses $D_i^*$ and denominators $Z_i$. Set $q_{K_*+1}:=0$. Multiplication by $q_m-q_{m+1}$ and summation charges each exterior $j$ at $q_{T_*+1-j}$, since it first occurs at $m=T_*+1-j$. Completing the squares as in \DLT{prime_pairing_lower_bound} gives the claim. No entry with $i+j>T_*$ has been set to zero.
\end{proof}

\begin{definition}[Subdivided volumes]\label{def:degree_masses_subdivided_volumes}
For integers $r$ set $C(r):=\sum_{a=0}^{35}(-1)^a\binom{35}a(r-37a)_+^{35}$, $w(r):=C(r+1)-C(r)$ and $W_*:=37^{35}\cdot35!$.
\end{definition}

\begin{lemma}[Mass on a subinterval]\label{lem:degree_masses_mass_on_subinterval}
With $U_{m,l}$ from \DHLdef{def:degree_masses_retained_totals}, $D_i^*=s\sum_{m,l}w(37m-i)U_{m,l}/(I W_*)$.
\end{lemma}
\begin{proof}
Fix the retained cells and grades. The marginal is constant by \DLT{prime_profile_degree_conversion}. The $35$ deficits $37(j_\alpha-Nt_\alpha)$ are independent and uniform on $[0,37]$ by \DLT{prime_profile_cell_measure}. For cell sum $m$, degree $i$ means that the sum belongs to $[37m-i,37m-i+1)$. Subtracting the two simplex volumes with inclusion and exclusion at the upper faces gives the fraction $w(37m-i)/W_*$. These fractions are nonnegative and sum to one over $i$. Sum the squared marginal integrals with this factor.
\end{proof}

\begin{definition}[Central masses]\label{def:central_degree_masses}
Let $\widehat I,\widehat U_{m,l}$ be the rounded sums in \DLT{degree_masses_mass_and_budget} before error allowances, using \DHLdef{def:degree_masses_product}. Set $\widehat D_i:=s\sum_{m,l}w(37m-i)\widehat U_{m,l}/(\widehat I W_*)$.
\end{definition}

\begin{definition}[Integer mass bounds]\label{def:degree_masses_integer_mass_bounds}
Set $b_i:=\lfloor10^{32}\widehat D_i\rfloor$, $d_i^{\rm lo}:=10^{-32}\max(0,b_i-1)$ and $d_i^{\rm hi}:=10^{-32}(b_i+2)$.
\end{definition}

\begin{lemma}[Rounding on finer degrees]\label{lem:degree_masses_rounding_on_finer_degrees}
For every $i$ we have $d_i^{\rm lo}\le D_i^*\le d_i^{\rm hi}$.
\end{lemma}
\begin{proof}
Write $Q:=2^{232}$. Summing squares in \DHLdef{def:prime_profile_coordinate_factors} gives $\max_a\sum_j Y_a(j)^2/N<1.001$. Thus each coordinate polynomial has coefficient norm at most $2$ in $\ell^1$ by Cauchy--Schwarz. Its rounded version is nonnegative and no larger coefficientwise. The input error is at most $2(N+1)/Q$ by \DLT{degree_masses_mass_and_budget}. For $r\le36$ factors the product error in this norm is bounded by
\[
  3r(N+1)2^{r-1}/Q<2^{55}/Q,
\]
where each input error is multiplied by at most $2^{r-1}$ and each of the $r-1$ product roundings contributes at most $(N+1)2^{r-1}/Q$. Truncation does not increase the norm.

Both exact and rounded heights have absolute value at most $2^{17}$, since $|H_{l,r}|<4096$, $Y_v<32$ and the grade weights in \DHLdef{def:prime_profile_erased_heights} are nonnegative with sum at most one. The same holds with the cumulative probabilities rounded down. Each erased height has error at most $2^{20}/Q$, counting at most five probability errors in the grade differences and one final rounding. Hence a product of two heights has error at most $2^{38}/Q$.

Before taking a grade difference, the error summed absolutely over all coefficients after inserting heights is bounded by $(2^{55+34}+2^{36+38})/Q$, where the two terms account for polynomial error and height error, respectively. For a fixed ordered pair the normalized multiplicities in \DLT{degree_masses_contractions} sum to one before the choice of erased coordinate, since they enumerate all pairs of subsets. Consequently
\[
 |I-\widehat I|+\sum_{m,l}|U_{m,l}-\widehat U_{m,l}|
 \le 6\cdot36^2\cdot37(2^{89}+2^{74})/Q<10^{-37},
\]
where the first bound counts three grades, two cumulative products, $36^2$ ordered pairs and the full term plus $36$ erasures, and the second bound is integer arithmetic. By \DLT{degree_masses_mass_and_budget}, $\widehat I>1$ and $D_i^*\le G<2$. \DLT{degree_masses_mass_on_subinterval} now gives $|D_i^*-\widehat D_i|<3\cdot10^{-37}$ by bounding the numerator error and $D_i^*|I-\widehat I|$ separately before division by $\widehat I$. The stated rounding covers this error.
\end{proof}

\begin{definition}[Finer prices]\label{def:degree_masses_finer_prices}
Put $M:=10^9$, $r_{K_*+1}:=0$. In descending order for $K_*\ge i>e_*$ take $r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{A_iZ_{J(i)}d_i^{\rm lo}/d_{J(i)}^{\rm hi}}\rfloor-\lceil MA_i\rceil))$ and $q_i:=r_i/M$.
\end{definition}

\begin{lemma}[Refined score]\label{lem:degree_masses_refined_score}
For every fixed admissible $36$-tuple, \DHLdef{def:prime_profile} gives $P>.86372587357565130577$.
\end{lemma}
\begin{proof}
For each $e_*<i\le n_*$ sum the three grade contributions in \DHLdef{def:central_degree_masses} before division. Only $\lceil i/37\rceil\le m\le\min(N,\lceil i/37\rceil+34)$ contribute, since $w(r)=0$ outside $0\le r<1295$. Rounding $10^{32}\widehat D_i$ down to an integer gives
\[
 \sum_{i>e_*}(b_i+2)=30200469329328214415004477285650.
\]
For \DHLdef{def:degree_masses_finer_prices} take the integer square root of the floor of $M^2 A_i Z_{J(i)}d_i^{\rm lo}/d_{J(i)}^{\rm hi}$. The denominator is positive. The recursion gives nonnegative nonincreasing prices with $37018$ positive entries and
\[
 \sum r_i=319417297132708409475,\qquad
 \sum i r_i=66776364021526268897028343 .
\]
For $e_*<i\le K_*$ put
\[
 c_i:=\lfloor10^{27}d_i^{\rm lo}q_i/(A_i+q_i)\rfloor
       -\lceil10^{27}q_i d_{J(i)}^{\rm hi}/Z_{J(i)}\rceil .
\]
Starting at $e_*+1$, the sums of $c_i$ over successive blocks ending at $221000,233000,245000,256000$ are
\[
\begin{aligned}
 &90886285143719672267337933,\qquad 42596338902059958639644968,\\
 &6298689512395325632978055,\qquad 2756014597515239089096 .
\end{aligned}
\]
Thus
\[
\begin{aligned}
 10^{32}P&\ge 10^{32}G-\sum_{i>e_*}(b_i+2)+10^5\sum_{e_*<i\le K_*}c_i\\
 &> 1025946497296160978149240\cdot10^8-30200469329328214415004477285650\\
 &\qquad +10^5\cdot139784069572772471779050052\\
 &=86372587357565130577824527914350,
\end{aligned}
\]
where the first step follows from \DLT{degree_masses_prices_on_finer_degrees} with the outward bounds of \DLT{degree_masses_rounding_on_finer_degrees}, the second step inserts the sums and the strict budget bound of \DLT{degree_masses_mass_and_budget}, and the third step is integer addition.
\end{proof}

\subsection{Prime pairings with a dense divisor}\label{subsec:dense_divisor}

\begin{definition}[Retained cells]\label{def:dense_divisor_retained_cells}
Use \DHLdef{def:prime_profile} and $e=5645$, $K=6918$, $T=13837$. Define $D_*:=267$, $T':=T+D_*$ and $\delta:=.016$. Call a retained coordinate in cell $j$ small if $jh u/t\le\delta$. Let $R_0$ be the sum of the cell indices of the other retained coordinates.
\end{definition}

\begin{definition}[Selected part]\label{def:dense_divisor_selected_part}
At degree $e<i\le K$ define $b_i:=\lfloor 2((i-1)h+.00637)/(3h)\rfloor$. Select the part of retained grade zero with $R_0\le b_i$. Write $g_i$ for its mass as in \DHLdef{def:full_weight_degree_and_mass}. Define $g_i:=0$ outside this range.
\end{definition}

\begin{lemma}[Divisors of a selected root]\label{lem:dense_divisor_divisors_of_selected_root}
For a selected product $r$, if $d\mid r$ and $r/d\le x^{.00963}$ then $d\in D_1(x^\delta)$.
\end{lemma}
\begin{proof}
Let $i$ be the degree of $r$. Define $Y:=x^\delta$. By \DHLdef{def:divisor_discrepancy_dense_divisors}, membership in $D_1(Y)$ is equivalent to coverage by divisor intervals. Starting at $1$, adjoin the primes of $d$ in increasing order. If $a\in D_1(Y)$, adjoining $p\le Ya$ preserves membership. Indeed the divisor intervals $[v,Yv]$ for $v\mid a$ cover $[1,Ya]$, and their multiples by $p$ cover $[p,Yap]$.

Suppose the construction fails at $p$. Define $w:=\log_x p$, $V:=\sum_{p'\mid d,\ p'\ge p}\log_x p'$ over primes. Since the preceding product is $d/x^V$,
\[
 V+w>\log_x d+\delta>(i-1)h+.00637 .
\]
Here $r>x^{(i-1)h}$ and $.016-.00963=.00637$. We have $w>\delta$. A prime in a coordinate of cell $j$ has exponent at most $su\le jh u/t$ in the notation of Definition~\ref{def:harmonic_measure_scale}. Hence $w\le.0985$ and every prime counted by $V$ belongs to a coordinate counted by $R_0$. A single such prime would give $V+w\le.197<(i-1)h+.00637$. With at least two we have $w\le V/2$, so $3h b_i/2\ge3V/2\ge V+w$, again impossible.
\end{proof}

\begin{lemma}[Moduli for the extra pairs]\label{lem:dense_divisor_moduli_for_extra_pairs}
Pair selected degree $i$ and retained degree $j$ where $i+j\le T'$. If $q>x^{.49999}$ then $W_0q\in D_1(x^\delta)$.
\end{lemma}
\begin{proof}
Use the divisor expansion of \DLT{admissible_tuple_ordinary_pairing}. With products $d,d'$ of divisors on the two sides, $q$ is their least common multiple. Suppose $q>x^{.49999}$. Since $T'h=.5096171875$,
\[
 r/d\le rd'/q\le x^{(i+j)h}/q<x^{.00963},\qquad d\ge q/d'>x^{.49999-.296}.
\]
Apply \DLT{dense_divisor_divisors_of_selected_root}. Every prime of $d'$ has exponent at most $.1705$ by \DHLdef{def:prime_profile_cells_and_grades} on the support. Those of $W_0$ have exponent $o(1)$. All missing primes can therefore be adjoined to $d$ by the interval argument in that lemma. Only the squarefree least common multiple is used.
\end{proof}

\begin{lemma}[Distribution on the extra moduli]\label{lem:dense_divisor_distribution_on_extra_moduli}
With $\omega:=.00481$ and $\epsilon:=10^{-6}$ in \DHLdef{def:divisor_discrepancy_moduli}, we have $\Lambda\mathbf 1_{[x,2x)}\in\mathcal E_1$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:von_mangoldt_distribution_for_dense_moduli} with $\sigma:=.10001$. In the notation of Definition~\ref{def:von_mangoldt_distribution_ranges},
\[
 \begin{aligned}
 54\omega+15\delta+5\sigma&=.99979<1, &68\omega+14\delta&=.55108<1,\\
 1/18+28\omega/9+2\delta/9&<.07408<\sigma, &1/10&<\sigma<1/2.
 \end{aligned}
\]
Also $2\omega<\sigma$, $\omega<1/12$, and $.509619=1/2+2\omega-10^{-6}$. Thus the estimate of Lemma~\ref{lem:von_mangoldt_distribution_for_dense_moduli} holds at order one for one simultaneous primitive class, taking the primes through $x^{.509619}$. A boundary point in the choice of interval costs $O(\log x)$ per modulus.

Choose independently and uniformly one of the allowed residues at each prime, filling empty sets with one unit and omitting moduli with an empty choice. The Chinese remainder theorem gives a simultaneous class. If there are at most $C$ choices per prime, its expected absolute discrepancy at $Q$ is at least the maximum $M_Q$ divided by $C^{\omega(Q)}$, where $\omega(Q)$ counts distinct prime factors. Hence for fixed $k$,
\[
 (\sum_Q\tau(Q)^k M_Q)^2\le
 (\sum_Q M_Q/C^{\omega(Q)})(\sum_Q\tau(Q)^{2k} C^{\omega(Q)} M_Q).
\]
Averaging bounds the first factor by $O_A(x/(\log x)^A)$ for every fixed $A$. In the second factor use $M_Q\ll x\log x/Q$ and $C^{\omega(Q)}\le \tau(Q)^{\lceil\log_2 C\rceil}$. The divisor sum in \DLT{prime_pairing} then costs only a fixed power of $\log x$ after extracting $x$.
\end{proof}

\subsection{A prefix bound with two degree cutoffs}\label{subsec:prefix_bound}

\begin{definition}[Split matrix]\label{def:prefix_bound_split_matrix}
Split degrees $e<i\le K$ of \DHLdef{def:full_weight_prime_matrix} by selection, restricting each marginal. For each part $a$ of degree $i(a)\le K$ let $d_a$ denote its mass. Define $k_a:=i(a)-D_*$ on selected parts and $k_a:=i(a)$ otherwise.
\end{definition}

\begin{lemma}[Entries of the split matrix]\label{lem:prefix_bound_entries_of_split_matrix}
In the split limit the inner Gram matrix is $\operatorname{diag}(d_a)$ and $H_{aj}=0$ for $j>K$ with $k_a+j\le T$.
\end{lemma}
\begin{proof}
The cuts use only the retained variables. Their boundaries have zero limiting measure by \DLT{prime_profile_cell_measure}. A zero coordinate contributes nothing by \DHLdef{def:prime_profile}. By Lemma~\ref{lem:full_weight_restriction_to_prime} the sum of the parts still represents the original score. In Lemma~\ref{lem:full_weight_ordinary_majorant} multiply each part by the auxiliary sum at its own degree. The support bound is unchanged and disjoint parts have zero diagonal product. Pass to a subsequence as in \DLT{prime_pairings_limit_matrix}. Thus the limiting matrix $H$ has the same majorant on the parts with their own masses. Adding the parts recovers the original prime sum attaining $P$.

\DLT{prime_pairing} applies unchanged for degree sums at most $T$, including all inner pairs since $2K\le T$. For a selected part and $T<i(a)+j\le T'$, expand both sides. The total absolute coefficient per modulus is $O(\tau(W_0q)^C)$ for fixed $C$ by the same divisor bound. Outside $W_0$ there are at most $35$ unit choices per prime, given by the differences of shifts. At primes of $W_0$ there is one. Inconsistent pairs vanish. For $q\le x^{.49999}$ use Bombieri--Vinogradov as in \DLT{prime_pairing}, since $W_0=x^{o(1)}$. Otherwise apply Lemmas~\ref{lem:dense_divisor_moduli_for_extra_pairs} and~\ref{lem:dense_divisor_distribution_on_extra_moduli} since $W_0q\le W_0x^{.5096171875}\le x^{.509619}$ eventually.

These two estimates remove only the discrepancies. The primitive means must be summed over the full expansion. Fixed translations of endpoints cost $O(x^{.509619+o(1)})$ before normalization. The local calculation and removal of prime powers and logarithms in \DLT{prime_pairing} now give the retained inner product, zero by disjoint support. No entry beyond the two stated ranges has been prescribed.
\end{proof}

\begin{definition}[Price factors]\label{def:prefix_bound_price_factors}
Use prices $q_i$ and $j(i)$ of \DHLdef{def:prime_pairings_prices}. Define $a_i:=1-z_i$ and $F_i(t):=t/(a_i+t)$. Write $f_i(k):=F_i(q_k)$ for $e<k\le K$, and $f_i(k):=1$ for $k\le e$.
\end{definition}

\begin{definition}[Combined contribution]\label{def:prefix_bound_combined_contribution}
For $0\le l_i\le g_i$ and $b_i'\ge0$ with $l_i+b_i'\le d_i$ define
\[
 F_*:=\sum_{i\le e}d_i+\sum_{i=e+1}^K(b_i'f_i(i)+l_i f_i(i-D_*)-q_i d_{j(i)}/z_{j(i)}).
\]
\end{definition}

\begin{lemma}[Bound for the prime score]\label{lem:prefix_bound_for_prime_score}
For all choices in \DHLdef{def:prefix_bound_combined_contribution} we have $P\ge F_*$.
\end{lemma}
\begin{proof}
Write $v_a$ for the inner vectors of \DLT{prefix_bound_entries_of_split_matrix} and $C$ for the sum of the exterior vectors. Define $y_a:=\langle v_a,C\rangle/\sqrt{d_a}$ for $d_a>0$ and zero otherwise. Zero masses give zero vectors by the majorant. Projection gives $P\ge\sum_a(\sqrt{d_a}+y_a)^2$. If $k_a\le e$ then $y_a=0$.

For $e<m\le K$, restrict to $k_a\le m$ and let $C_m$ contain just the exterior degrees $j>T-m$. The omitted degrees are orthogonal to these parts. Thus $\|C_m\|^2\ge\sum_{k_a\le m}y_a^2$. Applying the majorant to $C_m+\sum_{k_a\le m} u_a v_a/\sqrt{d_a}$ on positive masses and choosing $u_a=z_{i(a)}y_a/a_{i(a)}$ as in \DLT{prime_pairings_prefix_inequality} gives
\[
 \sum_{k_a\le m} y_a^2/a_{i(a)}\le\sum_{j>T-m} d_j/z_j.
\]
Multiply by $q_m-q_{m+1}$ and sum. The charge at $j(i)$ is $q_i d_{j(i)}/z_{j(i)}$ once, even where both parts contribute. Complete the square as in \DLT{prime_pairing_lower_bound} with price $q_{k_a}$ on $k_a>e$. The inner contribution at $i>e$ is at least $d_i f_i(i)+g_i(f_i(i-D_*)-f_i(i))$. Both coefficients are nonnegative, so replacing $d_i,g_i$ by $b_i'+l_i,l_i$ gives the result.
\end{proof}

\subsection{A lower bound for the selected mass}\label{subsec:selected_mass}

\begin{definition}[Weighted retained mass]\label{def:weighted_retained_selection_mass}
Define $\rho:=9967/10000$. In $U_{m,0}$ of \DHLdef{def:degree_masses_retained_totals} multiply the integrand by $\rho^{m-R_0}$ and call the result $V_m^*$. Let $p_*(j):=D(jh/\delta)$ with the function of \DHLdef{def:limiting_harmonic_measure}.
\end{definition}

\begin{lemma}[Weighted contraction]\label{lem:selected_mass_weighted_contraction}
Compute $V_m^*$ by replacing $p_0(j)$ by $p_0(j)-(1-\rho^j)p_*(j)$ in the retained polynomials for grade zero. The erased heights are unchanged.
\end{lemma}
\begin{proof}
Each small coordinate has grade zero and contributes $j$ to $m-R_0$. By \DLT{prime_profile_cell_measure} its cell mass is $p_*(j)/N$. The remaining grade zero mass is $(p_0(j)-p_*(j))/N$. Multiplying the first mass by $\rho^j$ gives the stated replacement. This weight factors over retained coordinates. It is independent of position in each cell, so the Eulerian fractions of \DLT{prime_profile_degree_conversion} are unchanged. Apply \DLT{degree_masses_contractions} at $M=35$, leaving both erased sums outside the weighting.
\end{proof}

\begin{definition}[Integer evaluation]\label{def:selected_mass_integer_evaluation}
Use $Q:=2^{232}$, $P_j:=\lfloor Qp_0(j)\rfloor$ and $A_j:=\lfloor Qp_*(j)\rfloor$. In \DLT{degree_masses_mass_and_budget} use $(P_j-A_j+\lfloor\rho^j A_j\rfloor)/Q$ for the new probability. Denote the central values of the weighted contraction by $v_m$, extended by zero.
\end{definition}

\begin{lemma}[Weighted error]\label{lem:selected_mass_weighted_error}
We have $\sum_m|V_m^*-v_m|<10^{-39}$.
\end{lemma}
\begin{proof}
Use the Dickman recurrence of \DLT{degree_masses_mass_and_budget} on $0\le v\le18.5$, with four subdivisions per unit and $320$ binary places. At $v\le1$ take the exact value one. On each further interval keep through power $160$ and use the outward error there. With eight subdivisions and $352$ places through power $118$ the floors agree. As a check,
\[
 \lfloor10^{10}\sum_{j=1}^N A_j/Q\rfloor=7881781364541.
\]
The probability error in \DHLdef{def:selected_mass_integer_evaluation} is below $2/Q$ by subtracting the two floors before adding the last term. The coordinate products are nonnegative and $Y_aY_b/N<1$. Start each polynomial with $3(N+1)$ units of error. For each product use the error recurrence of \DLT{degree_masses_mass_and_budget} in the order of \DHLdef{def:degree_masses_product}.

For explicit summation use $r,r'$ in the order of that definition, doubling distinct pairs. For each choice of the two erased memberships and the overlap, use the multiplicity of \DLT{degree_masses_contractions}, including the factor $36$ and both binomial denominators. For the resulting polynomial of sum $A$ and error $e'$ in units, let $a,b$ be the maximum absolute entries of the two erased heights in units. Add, with the same multiplicity,
\[
 Q^{-3}(e'(a+2^{94})(b+2^{94})+A2^{94}(a+b+2^{94})).
\]
There is only one grade bound in this sum. The resulting error has floor $17000$ in units of $10^{-45}$. The corresponding floors of $10^{22}\sum_m v_m$ and $10^{25}\max_m v_m$ are $6134804463736923948$ and $1825900803170336362$.
\end{proof}

\begin{definition}[Mass retained at each degree]\label{def:selected_mass_retained_at_each_degree}
Let $d_{i,0}^-$ be the grade zero lower endpoint in \DLT{degree_masses_mass_and_budget}, $I_0:=10^{-30}\cdot1010024999999960605719421912912$ and $w_j$ as in \DLT{prime_profile_degree_conversion}. Define $V_i^+:=10^{-39}+\sum_{j=0}^{34}w_j v_{i+j}/35!$.
\end{definition}

\begin{definition}[Two lower masses]\label{def:selected_mass_two_lower_masses}
For $e<i\le K$, $l_i:=10^{-24}\lfloor10^{24}(d_{i,0}^--s\rho^{b_i-i-33}V_i^+/I_0)_+\rfloor$ and $b_i':=d_i^--l_i$ with $d_i^-$ of \DHLdef{def:degree_masses_mass_bounds}. Define $l_i:=0$ outside this range.
\end{definition}

\begin{lemma}[Retained fraction]\label{lem:selected_mass_retained_fraction}
We have $0\le l_i\le g_i$ and $b_i'\ge0$ on $e<i\le K$. The sum of the $l_i$ exceeds $.23218$.
\end{lemma}
\begin{proof}
On the unselected part of grade zero, $R_0\ge b_i+1$ and $m\le i+34$ up to a null set. Hence $\rho^{m-R_0}\ge\rho^{i+33-b_i}$. By Lemmas~\ref{lem:selected_mass_weighted_contraction} and~\ref{lem:selected_mass_weighted_error}, $V_i^+$ bounds the weighted total at this degree from above. Since $I\ge I_0$, the subtracted expression in \DHLdef{def:selected_mass_two_lower_masses} bounds the entire unselected mass of grade zero. The floor therefore gives $l_i\le g_i$. Also $l_i\le d_{i,0}^-\le d_i^-$. To evaluate the floors take the power by the integer ratio $10000^{i+33-b_i}/9967^{i+33-b_i}$ before rounding. The $1273$ positive integers $L_i:=10^{24}l_i$ give
\[
 \sum_i L_i=232180038936628145833250,\qquad
 \sum_i iL_i=1428378120419211749879895612.
\]
\end{proof}

\subsection{Prices for the enlarged set of pairings}\label{subsec:pairing_prices}

\begin{definition}[Marginal value]\label{def:pairing_prices_marginal_value}
For $e<i\le K$ define, omitting the second term for $i+D_*>K$,
\[
 H_i(t):=\frac{b_i'a_i}{(a_i+t)^2}+\frac{l_{i+D_*}a_{i+D_*}}{(a_{i+D_*}+t)^2}-\frac{d_{j(i)}^+}{z_{j(i)}}.
\]
\end{definition}

\begin{definition}[Nonincreasing prices]\label{def:nonincreasing_pairing_prices}
Take $M:=10^{12}$ and let $u_i$ be the largest integer in $[0,M^2]$ with $H_i(u_i/M)\ge0$, or zero if none exists. From $r_{K+1}:=0$ set $r_i:=\max(r_{i+1},u_i)$ in decreasing order and $q_i:=r_i/M$.
\end{definition}

\begin{lemma}[Prime score at the enlarged cutoff]\label{lem:pairing_prices_prime_score_at_enlarged_cutoff}
For every fixed admissible $36$-tuple the profile of \DHLdef{def:prime_profile} gives $P>.90658097606576690161$.
\end{lemma}
\begin{proof}
Use \DLT{prefix_bound_for_prime_score} with \DLT{selected_mass_retained_fraction} and replace $d_{j(i)}$ in each charge by $d_{j(i)}^+$. Before imposing monotonicity, the terms depending on $q_i=t$ are
\[
 b_i'F_i(t)+l_{i+D_*}F_{i+D_*}(t)-td_{j(i)}^+/z_{j(i)}.
\]
As above a term with $i+D_*>K$ is omitted. The derivative is $H_i(t)$, which is nonincreasing. The recursion gives admissible prices without requiring a claim of optimality. To compute $u_i$, bisect the integer interval, testing the sign after multiplication by $z_{j(i)}(a_i+t)^2(a_{i+D_*}+t)^2$. The $903$ positive prices give
\[
 \sum_i r_i=6046246247068145750934370,\qquad
 \sum_i i r_i=34152387657797772709394514160.
\]
For each $e<i\le K$ calculate
\[
 \begin{aligned}
 A_i&:=\lfloor10^{36}b_i'f_i(i)\rfloor,\qquad
 B_i:=\lfloor10^{36}l_i f_i(i-D_*)\rfloor,\\
 C_i&:=\lceil10^{36}q_i d_{j(i)}^+/z_{j(i)}\rceil .
 \end{aligned}
\]
For $i\le e+D_*$ the second factor $f_i(i-D_*)$ is one. Otherwise evaluate both fractions with the same $a_i$. Summing the three integers separately gives
\[
 \begin{aligned}
 \sum A_i&=15445106518581968403381863522948897,\\
 \sum B_i&=186425031136831843031421315512329484,\\
 \sum C_i&=18974905979765506493550249940367708 .
 \end{aligned}
\]
Add the early mass from \DLT{degree_masses_mass_and_budget} to get
\[
 \begin{aligned}
 10^{42}P&\ge723685744390118596671616773350620894411351\\
 &\quad+10^6\cdot182895231675648304941252929094910673\\
 &=906580976065766901612869702445531567411351 .
 \end{aligned}
\]
\end{proof}

\subsection{Prime pairings by single and double dense divisibility}
\begin{definition}[Prime factors]\label{def:dense_divisibility_prime_factors}
For the next comparison take $\Delta:=h/16$. In one coordinate use the length $v:=st/\Delta$ and the list of sizes $y:=\log_x p/\Delta$ for primes $p\mid r$. Write $F_a:=v-\sum_{y>a}y$ and add these quantities over coordinates for a list of roots.
\end{definition}
\begin{lemma}[Law of the large factors]\label{lem:dense_divisibility_law_of_large_factors}
Given $v$, the limiting law on lists of $k$ sizes $y_i>c>0$ has density $D((v-\sum y_i)/c)/(k!\prod_i y_i)$ on $\sum y_i\le v$.
\end{lemma}
\begin{proof}
The marginal measure is $\mathrm dv/(16N)$ by Lemma~\ref{lem:harmonic_measure_limit}. Remove the $k$ factors above $c$, leaving only factors of size at most $c$. Mertens' theorem gives $\mathrm dy/y$ for each removed factor, and repetitions have vanishing mass as in that lemma. At residual length $v-\sum y_i$, the smooth restriction gives the displayed Dickman factor. Translate the residual length variable and divide by $k!$ to forget the order. This includes the empty list. On bounded lengths the sum over $k$ is finite. These laws are consistent under increasing $c$ since they are limits of the same restrictions with null boundaries.
\end{proof}
\begin{definition}[Selected roots]\label{def:dense_divisibility_selected_roots}
A retained root of degree $i$ is selected if its grade is zero, $F_{16000}\ge16i-65536$ and $F_a\ge b'$ for each consecutive pair $(a,b')$ of $(40,200,1000,5000,16000)$. Call the other roots residual.
\end{definition}
\begin{definition}[Split masses]\label{def:dense_divisibility_split_masses}
Use labels $S_i,R_i$ for the selected and residual parts of degree $i$. Write $m_{S_i}=g_i$, $m_{R_i}=d_i-g_i$ for their masses in \DHLdef{def:full_weight_degree_and_mass} with the law of \DLT{dense_divisibility_law_of_large_factors}. Set $z_{S_i}=z_{R_i}=z_i$.
\end{definition}
\begin{lemma}[Split diagonal]\label{lem:dense_divisibility_split_diagonal}
Lemma~\ref{lem:full_weight_restriction_to_prime} holds for the split norms. The split prime matrix has limiting upper bound $\operatorname{diag}(m_\lambda/z_\lambda)$.
\end{lemma}
\begin{proof}
Take $c=1$ in \DLT{dense_divisibility_law_of_large_factors}. An unrecorded factor cannot exceed the grade-zero cutoff after rescaling, since $j/(Nt)\le2$ for $j\ge2$ and $jh=h$ for $j=1$. In each choice of cells and recorded lists the new boundaries lie on finitely many hyperplanes in the lengths and recorded sizes. They have zero mass by that lemma. Apply the product argument with two erased roots in Lemma~\ref{lem:full_weight_restriction_to_prime}, using Lemma~\ref{lem:harmonic_measure_products_of_coordinates} for coincidences. Split each summand in \DHLdef{def:full_weight_prime_matrix} into the two restrictions. In Lemma~\ref{lem:full_weight_ordinary_majorant} use the same auxiliary divisor sum for both parts of each degree. Their supports are disjoint on the retained diagonal, so the two diagonal terms have their respective masses and the mixed term vanishes.
\end{proof}
\begin{definition}[Dense divisibility]\label{def:dense_divisibility}
For $Y\ge1$, call $n$ singly dense if for every $1\le t'\le Yn$ it has a divisor in $[t'/Y,t']$. For double density either the divisor or its complement may be required to be singly dense, as prescribed in advance.
\end{definition}
\begin{lemma}[Insertion of primes]\label{lem:dense_divisibility_insertion_of_primes}
For squarefree $n$ put $n_{<p}:=\prod_{\ell\mid n,\,\ell<p}\ell$ over primes. Density of order $r\in\{1,2\}$ follows if $p^r\le Yn_{<p}$ for all $p\mid n$ above $Y$.
\end{lemma}
\begin{proof}
Insert primes in increasing order, passing from $m$ to $pm$. For single density use a divisor of $m$ at target $t'$ if $t'\le Ym$. Otherwise use $p$ times one at $t'/p$, which lies in $[1,Ym]$ since $p\le Ym$. For double density require the chosen divisor to be singly dense. The first case works by induction. In the second, take a singly dense divisor $d$ at $t'/p$. If $p>Y$, then $d\ge t'/(Yp)>m/p\ge p/Y$. Thus $pd$ is singly dense by the first argument, which also applies for $p\le Y$. To prescribe the complement, use target $Ypm/t'$ and interchange the factors. Both inductions start at $1$.
\end{proof}
\begin{definition}[Degree limits]\label{def:dense_divisibility_degree_limits}
Take $T_0:=T$, $T_1:=14344$, $T_2:=14427$, $\theta_1:=.51830$ and $\theta_2:=.52130$. For a modulus $q$ write $u_q:=\log_x q$.
\end{definition}
\begin{lemma}[Modulus support]\label{lem:dense_divisibility_modulus_support}
With $r\in\{1,2\}$ selected labels and degree sum $\le T_r$, each contributing $q$ with $u_q\ge w\ge.49999$ is $r$-tuply $x^{\theta_r-w+.00019}$-densely divisible.
\end{lemma}
\begin{proof}
In the expansion of \DLT{prime_pairing}, $q$ is $W_0$ times the least common multiple of the two divisor products. It is squarefree. The two retained products together have exponent at most $T_rh$, equal to $.5182890625$ or $.5212880859375$, respectively. Thus $u_q\le\theta_r$ for large $x$. Deletions and repeated factors cost at most $\theta_r-u_q+\log_x W_0$ in total exponent.

Fix $p\mid q$ with $\alpha:=\log_x p>\log_x Y>40\Delta$. If $\alpha\le16000\Delta$, take the consecutive pair with $a\Delta<\alpha\le b'\Delta$. In each selected root the factors smaller than $p$ have total exponent at least $b'\Delta\ge\alpha$. After the above deletions, $\log_x q_{<p}\ge r\alpha-\theta_r+u_q-o(1)$, as required by \DLT{dense_divisibility_insertion_of_primes}.

For $\alpha>16000\Delta$ the factors of size at least $\alpha/\Delta$ in a selected root have total exponent at most $65536\Delta=.148$ by the degree test. Each has exponent at most $.0985$ by grade zero. Any contributing root has total exponent at most $.296$ and largest exponent at most $.1705$ by \DHLdef{def:prime_profile}. For $r=1$ the quantity $u_q-\log_x q_{<p}+\alpha$ is bounded, in the three ranges ending at $.074,.0985,.1705$, by
\[
 .296+.148+.074,\qquad .296+2(.0985),\qquad .296+.1705,
\]
since above $.074$ the selected root supplies at most one such factor and above $.0985$ none. Each bound is below $\theta_1$. For $r=2$ we have $u_q-\log_x q_{<p}+2\alpha\le2(.148+.0985)<\theta_2$. Since $u_q\ge w$, \DLT{dense_divisibility_insertion_of_primes} applies again.
\end{proof}
\begin{lemma}[Distribution on the support]\label{lem:dense_divisibility_distribution_on_support}
On the support of \DLT{dense_divisibility_modulus_support} the sum of maximal absolute discrepancies over occurring classes is $O_A(x(\log x)^{-A})$ for every $A>0$.
\end{lemma}
\begin{proof}
Fix the detected shift $h_i$. Use the discrepancy of $\Lambda$ from its primitive mean on $[x,2x)$ as in \DLT{prime_pairing}. For $u_q<.49999$ use Bombieri--Vinogradov as in \DLT{prime_pairing}. Partition $[.49999,\theta_r]$ into intervals of length at most $10^{-7}$ with left endpoints $w$. Take
\[
 \varpi:=\tfrac12(w-.5)_++10^{-6},\qquad \delta:=\theta_r-w+.00019,\qquad \sigma:=.10001.
\]
Then $u_q\le1/2+2\varpi-10^{-6}$, $0<\varpi<1/12$, $0<\delta<1/4+\varpi$ and $2\varpi<\sigma$. The expressions below are affine on either side of $.5$. Substituting $.49999,.5,\theta_r$ gives
\[
\begin{aligned}
 54\varpi+15\delta+5\sigma&\le.997054 &&(r=1),\\
 56\varpi+16\delta+4\sigma&\le.999536 &&(r=2),\\
 68\varpi+14\delta&\le.726928,&
 \tfrac1{18}+\tfrac{28}9\varpi+\tfrac29\delta&<.088735<\sigma .
\end{aligned}
\]
Lemmas~\ref{lem:dense_divisibility_modulus_support} and~\ref{lem:von_mangoldt_distribution_for_dense_moduli} give the saving for each common primitive residue system. Double density implies single density for the last two estimates.

Use the prescribed class of $n+h_i$ at primes in $W_0$. At every other prime through $x$ choose independently and uniformly among $h_i-h_j$, $j\ne i$. These are units for large $x$. The Chinese remainder theorem gives one common system. Each occurring class modulo $q$ has probability at least $35^{-\omega(q)}\ge\tau(q)^{-6}$, where $\omega(q)$ counts distinct primes. Thus the maximum is at most $\tau(q)^6$ times the expected absolute discrepancy. Apply the divisor-weight argument of \DLT{prime_pairing} before taking the expectation. There are only finitely many intervals and shifts.
\end{proof}
\begin{lemma}[Known entries]\label{lem:dense_divisibility_known_entries}
Some $0\le H\le\operatorname{diag}(m_\lambda/z_\lambda)$ has $H[\mathbf1]=P$ and $H_{\lambda\mu}=\mathbf1_{\lambda=\mu}m_\lambda$ for degree sum $\le T_r$ with $r$ selected labels.
\end{lemma}
\begin{proof}
Take the subsequence of \DLT{prime_pairings_limit_matrix} for the split matrix using \DLT{dense_divisibility_split_diagonal}. Adding the two restrictions restores the original sum. For $r=0$ apply \DLT{prime_pairing} to the restricted arrays. For $r=1,2$ use \DLT{dense_divisibility_distribution_on_support} in the same expansion. Its arbitrary logarithmic saving absorbs the divisor weights and $W_0b^{36}$ as there. Endpoint changes cost $x^{.52130+o(1)}$ before normalization. The primitive local means are unchanged. On recombining the divisor sums their pointwise bounds $x^{o(1)}$ give a total normalized contribution $O(x^{-1/2+o(1)})$ from proper prime powers. \DLT{dense_divisibility_split_diagonal} bounds the diagonal entries for removing the logarithmic weight by Cauchy--Schwarz. Only identical labels have a common retained diagonal.
\end{proof}

\subsection{Projection with two degree limits}
\begin{definition}[Rows]\label{def:degree_projection_rows}
Set $k:=7172$, $D_{\rm s}:=T_1-T_0=507$, $a_i:=1-z_i$ and $e:=5645$. Assign row $i$ to $S_i$ and row $i+D_{\rm s}$ to $R_i$. Let $J_m$ consist of labels of row at most $m$.
\end{definition}
\begin{definition}[Projections]\label{def:degree_projection_projections}
Realize \DLT{dense_divisibility_known_entries} by vectors $v_\lambda$. Set $C:=\sum_{\lambda\notin J_k}v_\lambda$. For $\lambda\in J_k$ set $f_\lambda:=\langle v_\lambda,C\rangle/\sqrt{m_\lambda}$ if $m_\lambda>0$ and zero otherwise.
\end{definition}
\begin{lemma}[Two exterior sums]\label{lem:degree_projection_two_exterior_sums}
For $e<m\le k$, $\sum_{\lambda\in J_m}f_\lambda^2/(1-z_\lambda)\le\sum_{j>T_1-m}(d_j-g_j)/z_j+\sum_{j>T_2-m}g_j/z_j$.
\end{lemma}
\begin{proof}
Within $J_k$ the degree sums for two, one and zero selected labels are at most $2k$, $2k-D_{\rm s}$ and $2k-2D_{\rm s}$, respectively. These lie within the three limits. \DLT{dense_divisibility_known_entries} thus gives an orthonormal family after normalization and omission of zero masses, which give zero vectors.

Let $C_m$ sum the vectors $v_{R_j}$ with $j>T_1-m$ and $v_{S_j}$ with $j>T_2-m$. These lie outside $J_k$ since $T_2>T_1=2k$. For a selected row through $m$, the omitted terms of $C$ pair within $T_1,T_2$ respectively. For a residual row they pair within $T_1-D_{\rm s}=T_0$ and $T_2-D_{\rm s}\le T_1$. Thus $C-C_m$ is orthogonal to $J_m$. Bessel's inequality gives $\|C_m\|^2\ge\sum_{J_m}f_\lambda^2$. Apply the upper matrix bound to
\[
 C_m+\sum_{\lambda\in J_m,\ m_\lambda>0}\frac{z_\lambda f_\lambda}{1-z_\lambda}\frac{v_\lambda}{\sqrt{m_\lambda}}.
\]
As in \DLT{prime_pairings_prefix_inequality}, subtracting the inner diagonal bound leaves $\|C_m\|^2+\sum_{J_m} z_\lambda f_\lambda^2/(1-z_\lambda)$ bounded by the two exterior sums. Insert Bessel's inequality.
\end{proof}
\begin{definition}[Exterior costs]\label{def:degree_projection_exterior_costs}
For $e<i\le N$ take $0\le b_i\le\min(g_i,d_i^-)$. For $e<i\le k$ set $c_i^-:=(d_j^+-b_j)/z_j$ at $j=T_1+1-i$ and $c_i^+:=b_j/z_j$ at $j=T_2+1-i$, using zero for $j>N$. Set $c_i:=c_i^-+c_i^+$.
\end{definition}
\begin{definition}[Recovery]\label{def:degree_projection_recovery}
For $q_{e+1}\ge\cdots\ge q_k\ge0$ extend $q_j=0$ for $j>k$. Put $A_i:=b_iq_i/(a_i+q_i)$ and $B_i:=(d_i^--b_i)q_{i+D_{\rm s}}/(a_i+q_{i+D_{\rm s}})$ for $e<i\le k$.
\end{definition}
\begin{lemma}[Price bound]\label{lem:degree_projection_price_bound}
With Definitions~\ref{def:degree_projection_exterior_costs} and~\ref{def:degree_projection_recovery}, $P\ge\sum_{i\le e}d_i^-+\sum_{e<i\le k}(A_i+B_i-q_ic_i)$.
\end{lemma}
\begin{proof}
Project the full sum onto the normalized vectors in $J_k$. Both parts of degrees through $e$ belong to $J_k$ and pair with every degree within $T_0=e+N$. Thus their projections contribute $\sum_{i\le e}d_i$. For higher degrees multiply \DLT{degree_projection_two_exterior_sums} by $q_m-q_{m+1}$ and sum. This puts the price of each row on its squared correlation divided by $1-z_\lambda$. Completing squares as in \DLT{prime_pairing_lower_bound} gives the reward at degree $i$ as
\[
 g_i\frac{q_i}{a_i+q_i}+(d_i-g_i)\frac{q_{i+D_{\rm s}}}{a_i+q_{i+D_{\rm s}}}.
\]
It is at least $A_i+B_i$ by monotonicity of the prices. The summed cost at exterior degree $j>k$ is
\[
 \frac{q_{T_1+1-j}d_j-(q_{T_1+1-j}-q_{T_2+1-j})g_j}{z_j}.
\]
The price difference is nonnegative. Replacing $d_j$ by $d_j^+$ and $g_j$ by $b_j$ increases this upper bound. Reindexing the two sums gives $\sum_{e<i\le k}q_ic_i$. No entry beyond the three limits was prescribed.
\end{proof}

\subsection{Counting retained roots by their small prime factors}
\begin{definition}[Factor weights]\label{def:retained_roots_factor_weights}
Use $(a,d)=(40,12),(200,50),(1000,250),(5000,1600)$ and $(16000,d)$ for $d\in\{2400,4000,5600\}$. Set $\rho:=(d-1)/d$, $J:=43617$, and $H(y):=\rho^y$ for $0\le y\le a$, $H(y):=1$ for $a<y\le J$.
\end{definition}
\begin{definition}[One-coordinate moment]\label{def:retained_roots_one_coordinate_moment}
Let $M(v)$ be the conditional mean of $\rho^{F_a}\mathbf1_{\max y\le J}$ in one coordinate at length $v$, with empty maximum zero. Use the law of \DLT{dense_divisibility_law_of_large_factors} at cutoff $a$.
\end{definition}
\begin{lemma}[Renewal identity]\label{lem:retained_roots_renewal_identity}
For almost every $v>0$, $vM(v)=\int_0^{\min(v,J)}H(y)M(v-y)\,\mathrm dy$. For $v\le a$ one has $M(v)=\rho^v$.
\end{lemma}
\begin{proof}
At finite $x$ multiply the weight by $v=\sum_{p\mid r}\log_x p/\Delta$. For a chosen prime of size $y\le J$, removing it leaves the same weight on the remaining integer and a factor $H(y)$. Primes of larger size contribute zero. Integrate against a continuous test function of $v$ with bounded support. Restrict first to $y\ge\eta>0$. As in Lemma~\ref{lem:harmonic_measure_limit}, the coprimality condition on the remaining integer costs $o(1)$, and the marked prime has limiting measure $y\,\mathrm dy/y=\mathrm dy$. \DLT{dense_divisibility_law_of_large_factors} supplies the residual measure $M(v-y)\,\mathrm dv/(16N)$. The omitted part is $O(\eta)+o(1)$ by the bounded residual mass and
\[
 \sum_{p\le x^{\eta\Delta}}\frac{\log p}{\Delta(\log x)(p-1)}=\eta+o(1)
\]
from Mertens' theorem. Let $\eta$ decrease to zero and compare densities. If $v\le a$, every factor contributes to $F_a$ and the cap is automatic.
\end{proof}
\begin{definition}[Integer majorant]\label{def:retained_roots_integer_majorant}
Use $Q=2^{232}$, $u_j=0$ for $j<0$, $u_0=Q$, $C_0=0$. After each $u_j$ set $C_{j+1}:=u_j+\lceil\rho C_j-\lfloor Q\rho^a\rfloor u_{j-a}/Q\rceil$. For $0<j<a$ use $u_j:=\lceil\rho u_{j-1}\rceil$.
\end{definition}
\begin{definition}[Remaining cells]\label{def:retained_roots_remaining_cells}
For $a\le j<16N$ put $u_j:=\min(Q,\lceil(C_j+\sum_{i=j-J}^{j-a}u_i)/(j-1)\rceil)$. Define $p_{a,d}(l):=\max_{16(l-1)\le j<16l}u_j/Q$.
\end{definition}
\begin{lemma}[Uniform cell bound]\label{lem:retained_roots_uniform_cell_bound}
In coordinate cell $l$, $M(v)\le p_{a,d}(l)$ almost everywhere.
\end{lemma}
\begin{proof}
We bound the essential supremum $M_j$ on $[j,j+1)$ by $u_j/Q$. For $j<a$ this follows from Lemma~\ref{lem:retained_roots_renewal_identity}. The recurrence gives $C_j\ge\sum_{i=j-a}^{j-1}\rho^{j-i-1}u_i$ by induction, since the departing term is subtracted with a lower coefficient.

For $j\ge a$ split the integral in Lemma~\ref{lem:retained_roots_renewal_identity} by $i=\lfloor v-y\rfloor$. The part with $i=j$ is at most $M_j$. For $j-a<i<j$ we have $j-i-1\le y\le a$, so $H(y)\le\rho^{j-i-1}$. For the remaining cells use $H(y)\le1$ and $i\ge j-J$. Each part has length at most one. Thus
\[
 (j-1)QM_j\le C_j+\sum_{i=\max(0,j-J)}^{j-a}u_i,
\]
where counting the endpoint $i=j-a$ also in $C_j$ only increases the bound. Since $M_j\le1$, this proves the induction. Each coordinate cell spans sixteen such intervals up to null endpoints.
\end{proof}
\begin{definition}[Weighted contractions]\label{def:retained_roots_grade_zero_contractions}
Let $Z_{i,a,d}$ be the upper endpoint of the grade-zero term at degree $i$ in \DLT{degree_masses_mass_and_budget}, replacing $p_0$ by $p_{a,d}$ only in the $35$ retained coordinate polynomials. Use the error of this product sum and the original $I_-$ and erased heights.
\end{definition}
\begin{definition}[Exclusion costs]\label{def:retained_roots_exclusion_costs}
Set $V_0=Q$, $V_{j+1}=\lceil dV_j/(d-1)\rceil$. Let $X_{i,a,d}$ be $Z_{i,a,d}V_n/Q$ rounded up to $42$ decimal places, with $n$ the next cutoff after $a$ for $a<16000$ and $n=16i-65536$ otherwise, for $i>e$.
\end{definition}
\begin{definition}[Selected lower endpoint]\label{def:retained_roots_selected_lower_endpoint}
For $i>e$, let $D_i^0$ denote the lower bound for the contribution of grade zero to $d_i$ in \DLT{degree_masses_mass_and_budget}. With the pairs of \DHLdef{def:retained_roots_factor_weights} put
\[
 X_i:=\sum_{a<16000}X_{i,a,d}+\min_d X_{i,16000,d},\qquad b_i:=(D_i^0-X_i)_+ .
\]
\end{definition}
\begin{lemma}[Selected mass]\label{lem:retained_roots_selected_mass}
For $i>e$ we have $0\le b_i\le\min(g_i,d_i^-)$.
\end{lemma}
\begin{proof}
A failed test $F_a<n$ costs at most $\rho^{-n}\rho^{F_a}$ pointwise. Keep the marginal for retained grade zero fixed as a function of the cell indices. Its square is nonnegative. Grade zero implies every factor has exponent at most $.0985\le J\Delta$, so enlarging to this last cap with the same squared marginal bounds the weighted integral from above. Given the lengths, the weight and cap factor over coordinates. Apply Lemma~\ref{lem:retained_roots_uniform_cell_bound} to each before expanding the square. The resulting density bound is constant throughout the product of cells, so \DLT{prime_profile_degree_conversion} applies to this bound.

More explicitly, let $U_m^*$ be the central value from \DLT{degree_masses_contractions} with $M=35$, $l=0$ and the substitution of \DHLdef{def:retained_roots_grade_zero_contractions}. Let $E^*$ be its total absolute error from \DLT{degree_masses_mass_and_budget}, using input error $2(N+1)$ units as there. The substituted probabilities are exact multiples of $1/Q$ in $[0,1]$. With zero extension compute
\[
 Z_{i,a,d}=10^{-42}\lceil\frac{10^{42}s}{I_-}(E^*+\frac1{35!}\sum_{j=0}^{34}w_j U_{i+j}^*)\rceil.
\]
Since $V_n/Q\ge\rho^{-n}$, the costs bound the failed masses. Use the least bound for the last test and add over the five tests. This proves the lower bound on $g_i$, and $b_i\le D_i^0\le d_i^-$. With products in \DHLdef{def:degree_masses_product} the integer sums are
\[
\begin{aligned}
 10^{42}\sum_{i>e}D_i^0&=297334612291530941677763903974603484823038,\\
 10^{42}\sum_{i>e}X_i&=1591207115989227820386040502867142893749.
\end{aligned}
\]
Taking the positive part at each degree before summing gives
\[
10^{42}\sum_{i>e} b_i=295743405175541713857377863471740884234858 .
\]
\end{proof}
\begin{definition}[Prices for the split masses]\label{def:retained_roots_prices_for_split_masses}
Take $M=10^{12}$ and $r_{k+1}=0$. For $i=k,\ldots,e+1$ set $r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{a_i b_i/c_i}\rfloor-\lceil Ma_i\rceil))$, using $M^2$ for $c_i=0$. Put $q_i:=r_i/M$.
\end{definition}
\begin{lemma}[Prime score for the split masses]\label{lem:retained_roots_prime_score_for_split_masses}
For each fixed admissible $36$-tuple, \DHLdef{def:prime_profile} gives $P>.95854921031426032389$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:retained_roots_selected_mass} in \DHLdef{def:degree_projection_exterior_costs}. For $c_i>0$ take the integer square root of $\lfloor M^2a_i b_i/c_i\rfloor$. The maxima in \DHLdef{def:retained_roots_prices_for_split_masses} give nonincreasing prices. Summing over $e<i\le k$ gives $1339$ positive prices and $\sum r_i=513050262847937872532380438$. Substitution in Definitions~\ref{def:degree_projection_exterior_costs} and~\ref{def:degree_projection_recovery} gives
\[
\begin{aligned}
 \sum\lfloor10^{36}A_i\rfloor&=245365308477119896340639097309705820,\\
 \sum\lfloor10^{36}B_i\rfloor&=1146002827383621751861477843309147,\\
 \sum\lceil10^{36}q_ic_i^-\rceil&=4261131194389484169103635596655811,\\
 \sum\lceil10^{36}q_ic_i^+\rceil&=7386714185972306701654033269761376.
\end{aligned}
\]
Subtracting the last two sums from the first two and using Lemmas~\ref{lem:degree_projection_price_bound} and~\ref{lem:degree_masses_mass_and_budget} yields
\[
\begin{aligned}
 10^{42}P&\ge723685744390118596671616773350620894411351\\
 &\quad+10^6\cdot234863465924141727221742906286597780\\
 &=958549210314260323893359679637218674411351 .
\end{aligned}
\]
\end{proof}

\begin{definition}[Rescaled factors]\label{def:rescaled_factors}
Use \DHLdef{def:prime_profile}. In a retained cell $j$ write $v:=jh$, $\lambda:=\log_x p$ for each prime factor of its root and $y:=v\lambda/(st)$. Put $c:=.0985$ and $d:=.0663$. On the support, $t>0$ and $y\ge\lambda$.
\end{definition}
\begin{definition}[Cutoffs]\label{def:rescaled_factors_cutoffs}
Take $b_0,\ldots,b_{11}$ in units of $10^{-5}$ to be $13$, $42$, $125$, $410$, $1050$, $2100$, $3160$, $4170$, $5000$, $5650$, $6180$, $6630$ in order. For $0\le l\le10$ put $R_l:=3b_{l+1}/2+.0004$, $S_l:=\sum_{y\le b_l}\lambda$ and $\bar S_l:=\sum_{y\le b_l}y$ over all retained factors.
\end{definition}
\begin{definition}[Two classes]\label{def:rescaled_factors_two_classes}
Use label $A_i$ for retained degree $i$ of grade zero with at most one $y>d$ in total and $S_l\ge R_l$ for every $l$. Use $R_i'$ for the rest of degree $i$. Denote their masses in \DHLdef{def:full_weight_degree_and_mass} by $m_{i,A}:=g_i$ and $m_{i,R'}:=d_i-g_i$.
\end{definition}
\begin{lemma}[Conditional law]\label{lem:rescaled_factors_conditional_law}
The rescaled lists above $b_0$ have the law of \DLT{dense_divisibility_law_of_large_factors} at length $jh$ independently of cell position. \DLT{dense_divisibility_split_diagonal} holds for these classes.
\end{lemma}
\begin{proof}
Record physical sizes $\lambda>b_0/2$ first. For $j\ge2$ the dilation is at most two and for $j=1$ no size can reach $b_0$ after dilation. Given $t$, raise the physical cutoff to $b_0 st/v$ when $j\ge2$. Changing variables in \DLT{dense_divisibility_law_of_large_factors} preserves each $\mathrm d\lambda/\lambda$ and changes the Dickman argument to $(v-\sum y)/b_0$. For $j=1$ the law is concentrated on the empty list. This proves the assertion with the same length units for the factors and their sum.

The grade and multiplicity cuts have null boundaries by the density of the recorded sizes. Given the rescaled lists, $S_l$ is a linear form in the positions, with contribution $st(1-\sum_{y>b_l}y/v)$ per coordinate. Even an identically zero form misses the positive threshold. The degree boundaries also have measure zero. The product limit with two erased coordinates therefore applies as in \DLT{dense_divisibility_split_diagonal}. The auxiliary sum in Lemma~\ref{lem:full_weight_ordinary_majorant} depends only on the degree. The two restrictions have disjoint diagonal support, giving the claimed upper bound.
\end{proof}
\begin{lemma}[Insertion at any order]\label{lem:rescaled_factors_insertion_at_any}
For squarefree $q$ and $r\ge1$, if $p^r\le Yq_{<p}$ for all primes $p\mid q$ above $Y\ge1$, then $q\in D_r(Y)$ in \DHLdef{def:divisor_discrepancy_dense_divisors}.
\end{lemma}
\begin{proof}
We show that $m\in D_r(Y)$ and $p^r\le Ym$ imply $pm\in D_r(Y)$, by induction from the immediate case $r=0$. Fix $a+b=r-1$ and $1\le U\le Ypm$. If $U\le Ym/p^a$, split $m=lf$ at target $U$ with $l\in D_a(Y)$ and $f\in D_b(Y)$. Then $l\ge m/U\ge p^a/Y$, so $pl\in D_a(Y)$ by induction. Use $f$ as the required divisor.

Otherwise $U>Ym/p^a\ge p^{b+1}$. Split $m$ at target $U/p\in[1,Ym]$ with the same orders. Now $f\ge U/(pY)\ge p^b/Y$, so $pf\in D_b(Y)$ by induction and $U/Y\le pf\le U$. This proves the insertion rule. Start with the factors at most $Y$ by \DLT{divisor_discrepancy_adding_small_primes} and insert the others in increasing order, using $m=q_{<p}$ at each step.
\end{proof}
\begin{definition}[Pairing ranges]\label{def:rescaled_factors_pairing_ranges}
Let $k$ count the roots of type $A$ in a pairing. Put $T_0:=13837$, $T_1:=14346$, $T_2:=14527$, $r_1:=1$, $r_2:=3$, $\theta_1:=.51837$ and $\theta_2:=.52491$.
\end{definition}
\begin{lemma}[Dense divisors of the moduli]\label{lem:rescaled_factors_dense_divisors_of_moduli}
For $k=1,2$ and degree sum at most $T_k$, each contributing $q$ with $\log_x q\ge w\ge.49999$ lies in $D_{r_k}(x^{\theta_k-w+.00013})$ for large $x$.
\end{lemma}
\begin{proof}
Take two retained roots contributing to the divisor expansion of \DLT{prime_pairing}. Their total exponent is at most $T_k h$, equal to $.518361328125$ or $.5249013671875$. The squarefree modulus $q$ divides $W_0$ times their product. Thus $u:=\log_x q\le\theta_k$ for large $x$. Set $\delta:=\theta_k-w+.00013$. For $p\mid q$ with $\lambda:=\log_x p>\delta$ write $F:=\log_x(q/q_{<p})$. All primes in $W_0$ are smaller than $p$. Hence $F$ is at most the sum of the physical sizes at least $\lambda$ in the two roots, even when factors are repeated between roots or omitted from the divisors.

If $\lambda\le d$, take $b_l<\lambda\le b_{l+1}$, possible since $\delta\ge b_0$. Each label of type $A$ supplies at least $R_l$ below $p$ since $\lambda'\le y'\le b_l$ for the factors counted by $S_l$. Consequently
\[
 F+r_k\lambda\le T_kh-kR_l+r_k b_{l+1}<\theta_k,
\]
where the first step removes these factors from the total exponent and the second follows from $r_k\le3k/2$ and the definition of $R_l$.

If $\lambda>d$, each type $A$ supplies at most one factor at least $p$, of size at most $c$. For $k=2$ this gives $F+3\lambda\le5c=.4925$. For $k=1$ and $\lambda\le c$ one has $F+\lambda\le s+2c=.493$. For $k=1$ and $\lambda>c$ only the other root contributes and $F+\lambda\le s+.1705=.4665$ by \DHLdef{def:prime_profile_cells_and_grades}. All three bounds are below $.49999$. Thus $r_k\lambda\le u-F+\delta$ in every case. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}
\begin{lemma}[Prime matrix for the two classes]\label{lem:rescaled_factors_prime_matrix_for_two_classes}
There is $0\le H\le\operatorname{diag}(m_{i,a}/z_i)$ with $H[\mathbf1]=P$ and entries equal to those of $\operatorname{diag}(m_{i,a})$ for degree sums at most $T_k$.
\end{lemma}
\begin{proof}
Take the split matrix along a subsequence realizing the lower limit as in \DLT{prime_pairings_limit_matrix}, using Lemma~\ref{lem:rescaled_factors_conditional_law}. Summing the restrictions restores the original weight. For $k=0$ use \DLT{prime_pairing}. For $k>0$ partition $[.49999,\theta_k]$ into fixed intervals of length at most $10^{-7}$. At left endpoint $w$ take
\[
 \omega:=(w-.5)_+/2+10^{-6},\quad \delta:=\theta_k-w+.00013,\quad \epsilon:=10^{-6}.
\]
Then $\log_x q\le1/2+2\omega-\epsilon$ on the interval. The conditions of \DHLdef{def:divisor_discrepancy_moduli} follow from Lemma~\ref{lem:rescaled_factors_dense_divisors_of_moduli} and $0<\omega<.013$, $0<\delta<.026$. The two expressions in \DHLdef{def:divisor_discrepancy_common_ranges} are affine on either side of $.5$. Substitution at $.49999,.5,\theta_k$ gives
\[
 108\omega+30\delta\le.995988\quad(k=1),\qquad
 240\omega+80\delta\le2.99984\quad(k=2).
\]
Apply \DLT{divisor_discrepancy_products_with_sharp_cuts} at order $r_k$ with one prime, $\eta=1/2$ and no further cuts. Below $.49999$ use the same lemma at order zero with $\epsilon=10^{-6}$. This treats the prime indicator directly. At a fixed detected shift the primitive residues are prescribed on $W_0$ and come from at most $35$ shift differences per other prime. \DHLdef{def:divisor_discrepancy_distribution} absorbs the divisor weights of \DLT{admissible_tuple_ordinary_pairing} and every fixed power of $\log x$. There are finitely many intervals. Translating endpoints costs $x^{.52491+o(1)}$ before normalization.

All prime arguments on $[x,2x)$ are coprime to these moduli. Their common mean has the factor $s/b$ up to relative error $o(1)$ by the prime number theorem, with exactly the primitive local averages of \DLT{prime_pairing}. Only identical labels contribute on the retained diagonal by Lemma~\ref{lem:rescaled_factors_conditional_law}.
\end{proof}
\begin{definition}[Shifted rows]\label{def:rescaled_factors_shifted_rows}
Put $T:=13837$, $K:=6918$, $e:=5809$, $a_i:=1-z_i$. In the order $A,R'$ use offsets $u:=(345,-164)$ and $v:=(345,164)$. Give $(i,a)$ row $i-u_a$. Let $J_t$ contain all labels through row $t$, and put $j_a(t):=T+1+v_a-t$.
\end{definition}
\begin{definition}[Row coefficients]\label{def:rescaled_factors_row_coefficients}
For $q_{e+1}\ge\cdots\ge q_K\ge0$, extend by $q_t:=0$ for $t>K$. Set $h_{i,a}:=1$ through row $e$, $h_{i,a}:=q_{i-u_a}/(a_i+q_{i-u_a})$ on rows $e+1$ through $K$, and $h_{i,a}:=-q_{T+1+v_a-i}/z_i$ outside $J_K$.
\end{definition}
\begin{lemma}[Asymmetric projection]\label{lem:rescaled_factors_asymmetric_projection}
We have $P\ge\sum_{i,a}m_{i,a}h_{i,a}$ and $h_{i,A}\ge h_{i,R'}$ for every $i$.
\end{lemma}
\begin{proof}
Realize Lemma~\ref{lem:rescaled_factors_prime_matrix_for_two_classes} by vectors $V_{i,a}$. Within $J_K$ the three maximal degree sums in order of increasing $k$ are $13508,14017,14526$, within the limits. For $t\le K$ let $C_t$ be the sum of the vectors of each type $b$ at degrees $j\ge j_b(t)$. These are outside $J_K$ since $j_b(K)>K+u_b$. For each ordered pair $a,b$ we have $T+u_a+v_b\le T_k$, since the four values are
\[
 \begin{pmatrix}14527&14346\\14018&13837\end{pmatrix}.
\]
Thus the sum $C$ outside $J_K$ has the same projections onto $J_t$ as $C_t$. In particular $C_e=0$ since $T+164-e=N$.

Write $f_{i,a}:=\langle C,V_{i,a}\rangle/\sqrt{m_{i,a}}$ on $J_K$, taking zero for zero mass. Such a mass gives a zero vector by the upper matrix bound. For $e<t\le K$,
\[
 \sum_{J_t}\frac{f_{i,a}^2}{a_i}
 \le \|C_t\|^2+\sum_{J_t}\frac{z_i f_{i,a}^2}{a_i}
 \le \sum_b\sum_{j\ge j_b(t)}\frac{m_{j,b}}{z_j},
\]
where the first step follows by Bessel's inequality for the normalized nonzero vectors in $J_t$ and the second by applying the upper matrix bound to $C_t+\sum_{J_t}z_i f_{i,a} V_{i,a}/(a_i\sqrt{m_{i,a}})$, omitting zero masses and expanding the square.

Multiply by $q_t-q_{t+1}$ and sum. An inner square in row $t>e$ receives weight $q_t$, and a term $m_{j,b}/z_j$ receives weight $q_{T+1+v_b-j}$ if $j\ge j_b(K)$. Each such degree occurs once as $j_b(t)$. Project the full vector sum onto the normalized inner vectors. Rows through $e$ contribute their full masses. For other inner rows apply
\[
 (\sqrt{m_{i,a}}+f_{i,a})^2+q_t f_{i,a}^2/a_i
 \ge m_{i,a} q_t/(a_i+q_t)
\]
by completing the square. Subtracting the exterior bound proves the first assertion. The type $A$ has both the larger $u_a$ and the larger $v_a$, so its positive coefficient is no smaller and its negative charge no larger, by monotonicity of the prices. If only one label is inner it is of type $A$.
\end{proof}
\begin{definition}[Exponential weights]\label{def:rescaled_factors_exponential_weights}
Let $\epsilon:=h/32$ and $\rho_l:=1-10^{-8}\gamma_l$ for $0\le l\le10$. The successive $\gamma_l$ are $1737154$, $537691$, $207764$, $82621$, $37638$, $24734$, $17866$, $14351$, $12421$, $10992$, $10049$.
\end{definition}
\begin{definition}[One coordinate]\label{def:rescaled_factors_one_coordinate}
For fixed $l$ write $\rho:=\rho_l$, $n:=\lfloor b_l/\epsilon\rfloor$, $J:=\lceil c/\epsilon\rceil$. At length $v$ let $F(v)$ be the mean of $\mathbf1_{\max y\le c}\rho^{(v-\sum_{y>b_l}y)/\epsilon}$ under the law of Lemma~\ref{lem:rescaled_factors_conditional_law}, with empty maximum zero.
\end{definition}
\begin{definition}[Integer recurrence]\label{def:rescaled_factors_integer_recurrence}
Set $Q:=2^{232}$, $C_0:=0$, $U_0:=Q$ and $U_i:=0$ at negative indices. After each $U_i$ set $C_{i+1}:=U_i+\lceil\rho C_i\rceil-\lfloor\lfloor Q\rho^{n-1}\rfloor U_{i-n+1}/Q\rfloor$. For $0<i<n$ take $U_i:=\lceil\rho U_{i-1}\rceil$.
\end{definition}
\begin{definition}[Cell majorant]\label{def:rescaled_factors_cell_majorant}
For $n\le i\le32N$ put $W_i:=\sum_{j=\max(0,i-J)}^{i-n}U_j$ and $U_i:=\min(Q,\lceil(C_i+W_i)/(i-1)\rceil)$. Set $f_l(j):=\min(Q,1+\lfloor Qp_0(j)\rfloor,U_{32j})/Q$.
\end{definition}
\begin{lemma}[Majorant at the rescaled length]\label{lem:rescaled_length_majorant}
In cell $j$ one has $F(jh)\le f_l(j)$ for each $l$.
\end{lemma}
\begin{proof}
Write $H(y):=\rho^{y/\epsilon}$ for $y\le b_l$ and $H(y):=1$ above $b_l$. The marking argument of Lemma~\ref{lem:retained_roots_renewal_identity} gives
\[
 vF(v)=\int_0^{\min(v,c)} H(y) F(v-y)\,\mathrm dy .
\]
Indeed the chosen factor contributes $H(y)$ up to the cap, and the remaining factors carry the original weight at length $v-y$. The identity holds at every positive length. In the finite sum of integrals of \DLT{dense_divisibility_law_of_large_factors} at cutoff $b_l$, the empty list contributes a continuous term and the moving boundaries for nonempty lists have measure zero. Dominated convergence on bounded lengths proves continuity.

We bound the supremum $M_i$ of $F$ on $[i\epsilon,(i+1)\epsilon)$ by $U_i/Q$. For $i<n$ one has $F(v)=\rho^{v/\epsilon}$. Induction in \DHLdef{def:rescaled_factors_integer_recurrence} gives $C_i\ge\sum_{a=1}^{n-1}\rho^{a-1} U_{i-a}$, since the coefficient of the departing term is rounded down. For $i\ge n$ partition by the index $j$ of $v-y$. The part $j=i$ costs at most $\epsilon M_i$. For $1\le i-j<n$ we have $(i-j-1)\epsilon\le y\le n\epsilon\le b_l$, so $H(y)\le\rho^{i-j-1}$. On the rest $H\le1$ and $j\ge i-J$. Each interval has length at most $\epsilon$. Dividing by $\epsilon$ and moving the first term across gives
\[
 (i-1)QM_i\le C_i+\sum_{j=\max(0,i-J)}^{i-n}U_j .
\]
Here $n\ge115$. This proves the induction since $M_i\le1$. The length $jh$ is the left endpoint at $i=32j$ and $F(jh)\le p_0(j)$ by the grade cap.
\end{proof}
\begin{definition}[Two large factors]\label{def:two_large_rescaled_factors}
For $v:=jh$ put $A_j:=p_0(j)-D(v/d)$ and $R_j^*:=\lceil Q\min((v-2d)_+^2/(4d^2),(c^2-d^2)^2/(8d^2c^2))\rceil/Q$. Set $p^{(u)}(j):=p_0(j)+uA_j+u^2R_j^*$ for $u\ge0$.
\end{definition}
\begin{definition}[Weighted contractions]\label{def:rescaled_factor_total_contractions}
Write $T_m[*]:=s\sum_{a=0}^2 U_{m,a}/I$. Let $T_m[f]$ be $sU_{m,0}/I$ with $p_0(j)$ replaced by $f(j)$ only in the $35$ retained polynomials of \DLT{degree_masses_contractions}. Keep both erased heights unchanged.
\end{definition}
\begin{definition}[Lists]\label{def:rescaled_factors_lists}
Use arguments $0,+,++$ for $p_0,p^{(.01)},p^{(.02)}$, respectively. Set $\mathcal W_i(X):=\sum_{k=0}^{34}w_k X_{i+k}/35!$ with the weights of \DLT{prime_profile_degree_conversion}. Extend $T_m$ by zero outside $0\le m\le N$.
\end{definition}
\begin{lemma}[Cost of two large factors]\label{lem:cost_of_two_large_rescaled_factors}
The grade-zero mass at degree $i$ with at least two $y>d$ is at most $5000\mathcal W_i(T[++]-2T[+]+T[0])$.
\end{lemma}
\begin{proof}
At length $v$ the probability of grade zero with at least one such factor is $A_j$. For at least two, count unordered pairs of distinct factors of sizes in $(d,c]$, dropping the cap on the rest. The expected count is
\[
 \frac12\int_{d<y,z\le c,\ y+z\le v}\frac{\mathrm dy\,\mathrm dz}{yz}.
\]
Indeed, in the density of \DLT{dense_divisibility_law_of_large_factors} at $d$, choosing two sizes replaces $1/k!$ by $1/(2(k-2)!)$. Summation over the remaining list at length $v-y-z$ gives one. Bounding $1/(yz)$ by $1/d^2$ on the triangle gives the first bound in \DHLdef{def:two_large_rescaled_factors}. Dropping the sum constraint and bounding $\int_d^c\mathrm dy/y$ by the integral of the secant line gives the second.

In the product over retained coordinates the coefficient of $u^2$ therefore covers a pair in one coordinate or two occupied coordinates, imposing the grade cap in all other coordinates. The squared marginal at fixed indices and grade zero is nonnegative and independent of the positions by \DHLdef{def:prime_profile_erased_heights}. By Lemma~\ref{lem:rescaled_factors_conditional_law}, all weights are independent of position within each cell. Thus the coefficient of $u^2$ in $\mathcal W_i(T[p^{(u)}])$ bounds this mass. All coefficients are nonnegative before and after summing the squared marginal over cells. The second difference in the statement gives coefficient one on $u^2$, zero on lower powers and nonnegative coefficients on higher powers.
\end{proof}
\begin{definition}[Exponential multipliers]\label{def:rescaled_factors_exponential_multipliers}
For $0\le k\le34$ put $t_{lk}:=\lceil Q\rho_l^{-\lceil R_l/\epsilon\rceil-32(k+1)}\rceil/Q$ for the rates of \DHLdef{def:rescaled_factors_exponential_weights}.
\end{definition}
\begin{lemma}[Cost of a failed size test]\label{lem:rescaled_factors_cost_of_failed_size_test}
The grade-zero mass at degree $i$ with $S_l<R_l$ is at most $\sum_{k=0}^{34} w_k t_{lk}T_{i+k}[f_l]/35!$.
\end{lemma}
\begin{proof}
Fix the cell indices with sum $m=i+k$. On a failed test,
\[
 \bar S_l\le S_l+mh-\sum_\alpha st_\alpha<R_l+(k+1)h,
\]
where the first step bounds the increase by the total rescaling of all factors, and the second uses the failure and $\sum_\alpha st_\alpha>(i-1)h$. Hence $t_{lk}\rho_l^{\bar S_l/\epsilon}\ge1$ there. With grade zero imposed, the mean of the exponential at fixed positions is the product of the one-coordinate means in \DHLdef{def:rescaled_factors_one_coordinate}, by Lemma~\ref{lem:rescaled_factors_conditional_law}. Bound these by Lemma~\ref{lem:rescaled_length_majorant} before multiplying the nonnegative squared marginal. The bound is constant in the positions. Integrating them by \DLT{prime_profile_degree_conversion} and summing in $k$ proves the claim.
\end{proof}
\begin{definition}[Central values]\label{def:rescaled_factors_central_values}
Form $\widehat T_m$ by the central operations of \DLT{degree_masses_mass_and_budget}, including division by $\widehat I$ without rounding. Use $f_l$ exactly. For $p^{(u)}$ put $p:=\lfloor Qp_0(j)\rfloor$ and $p':=\lfloor QD(jh/d)\rfloor$. Use $(p+\lfloor u(p-p')\rfloor+\lfloor u^2 QR_j^*\rfloor)/Q$ in the retained factors.
\end{definition}
\begin{definition}[Integer lists]\label{def:rescaled_factors_integer_lists}
For $f\in\{*,0,+,++,f_0,\ldots,f_{10}\}$ put $b_m[f]:=\lfloor10^{34}\widehat T_m[f]\rfloor$ with zero extension. Put $\mathcal A_i(X):=10^{-6}\mathcal W_i(X)$, with scalar additions to lists made entrywise after extension.
\end{definition}
\begin{lemma}[Precision of the contractions]\label{lem:rescaled_factors_precision_of_contractions}
For every list in \DHLdef{def:rescaled_factors_integer_lists}, $b_m[f]-1\le10^{34}T_m[f]\le b_m[f]+2$.
\end{lemma}
\begin{proof}
For $D(jh/d)$ use the recurrence of \DLT{degree_masses_mass_and_budget} through $k=17$ with four subdivisions per unit. For specificity take $352$ binary places and degree $156$. Round the recurrence and Horner steps down. The coefficient tails beyond degree $156$ are at most $4^{-156}/3$. In units of $2^{-352}$ let $E$ bound the sum of absolute coefficient errors on each preceding cell and let $E'$ denote this sum on the next cell. The transition costs at most $E+2^{40}$. Summing the recurrence errors gives $E'\le E+2^{40}+(E+E')/4+156$. Starting with zero, fourteen transitions give $E'<2^{58}$. Evaluation costs at most another $2^{40}+157$ units, including the tail. For $jh\le d$ take one exactly. Otherwise adding and subtracting $2^{66}$ units before division by $2^{120}$ gives identical integer floors for every $j\le N$.

The same recurrence gives $p_0(j)\ge D(s/c)>.04$. Since $R_j^*<.083$ and $0\le A_j\le p_0(j)$, all grade-zero replacements are at most $1.021p_0(j)$, since also $f_l(j)\le p_0(j)+1/Q$. In particular $0\le T_m[f]\le1.021^{35}G<3$ by the squared marginal interpretation. For $p^{(u)}$ the input error before insertion into the coordinate polynomial is below $4/Q$, accounting for both probability floors and both summand floors. The retained polynomials and their rounded versions thus have coefficient norm below $2$ in $\ell^1$, by the mean square bound $1.001$ in \DLT{degree_masses_rounding_on_finer_degrees}. Including coefficient rounding costs at most $5(N+1)/Q$ per input in that norm.

By the product estimate in \DLT{degree_masses_rounding_on_finer_degrees}, the error for at most $36$ factors is at most $6\cdot36(N+1)2^{35}/Q<2^{56}/Q$. The two heights retain the same product bound $2^{34}$ and product error $2^{38}/Q$. Counting normalized multiplicities as there, the sum of errors in $I$ and the unnormalized contractions for any one list is at most
\[
 6\cdot36^2\cdot37(2^{90}+2^{74})/Q<10^{-37}.
\]
Since $\widehat I>1$, division contributes at most $3|I-\widehat I|$ in addition to the numerator error. This gives $|T_m[f]-\widehat T_m[f]|<10^{-34}$ before the final floor.
\end{proof}
\begin{definition}[Degree bounds]\label{def:rescaled_factors_degree_bounds}
In units of $10^{-28}$ put $D_i^-:=\max(0,\lfloor\mathcal A_i(b[*]-1)\rfloor)$, $D_i^+:=\lceil\mathcal A_i(b[*]+2)\rceil$ and $D_i^0:=\max(0,\lfloor\mathcal A_i(b[0]-1)\rfloor)$. Use $0\le i\le N$ and set the bounds to zero outside this range.
\end{definition}
\begin{definition}[Deductions]\label{def:rescaled_factors_deductions}
Put $X_i:=\sum_{l=0}^{10}\lceil\sum_{k=0}^{34}w_k t_{lk}(b_{i+k}[f_l]+2)/(35!\cdot10^6)\rceil$ and $Y_i:=\max(0,\lceil5000\mathcal A_i(b[++]-2b[+]+b[0]+6)\rceil)$. Set $G_i:=\max(0,D_i^0-X_i-Y_i)$.
\end{definition}
\begin{lemma}[Mass after the tests]\label{lem:rescaled_factors_mass_after_tests}
We have $D_i^-\le10^{28}d_i\le D_i^+$ and $0\le G_i\le\min(D_i^-,10^{28}g_i)$ for $0\le i\le N$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:prime_profile_degree_conversion} and~\ref{lem:rescaled_factors_precision_of_contractions} to the full and grade-zero masses. The contribution of grade zero is bounded below by $10^{-28}D_i^0$. The union bound costs at most $10^{-28}(X_i+Y_i)$ by Lemmas~\ref{lem:rescaled_factors_cost_of_failed_size_test} and~\ref{lem:cost_of_two_large_rescaled_factors}. In the second difference the rounding allowance is $2+2\cdot1+2=6$ because the middle list has negative sign.

For the integer evaluation use $\rho_l=(10^8-\gamma_l)/10^8$, taking the indicated floors and ceilings of rational powers before the recurrences and sums. For $l=0,\ldots,10$ the successive values of $\lceil R_l/\epsilon\rceil$ are
\[
 913,2015,5801,14303,28252,42333,55750,66776,75411,82452,88430.
\]
At each degree form the three bounds and the two deductions before clipping $G_i$. This gives $\max_{0\le i\le N}(G_i-D_i^-)=0$. As checks, summing from $5646$ through $8192$ gives
\[
\begin{aligned}
 \sum D_i^0&=2973346122915309416777637777, &\sum X_i&=22699817620410340841604636,\\
 \sum D_i^-&=3022607529060423814776236356, &\sum Y_i&=1211244404170773394657376,\\
 \sum D_i^+&=3022607529060423814776238903, &\sum G_i&=2949435060890728302546839612.
\end{aligned}
\]
\end{proof}
\begin{definition}[Masses for the price calculation]\label{def:rescaled_factors_masses_for_price_calculation}
Put $Y_{i,A}:=Z_{i,A}:=G_i$, $Y_{i,R'}:=D_i^--G_i$ and $Z_{i,R'}:=D_i^+-G_i$, with zero extension. For $e<t\le K$ take $D_t:=\sum_a Y_{t+u_a,a}$ and $C_t:=\sum_a Z_{j_a(t),a}/z_{j_a(t)}$, omitting indices above $N$.
\end{definition}
\begin{definition}[Integer prices]\label{def:rescaled_factors_integer_prices}
Set $M:=10^8$, $r_{K+1}:=0$. For $t=K,\ldots,e+1$ take $a:=a_{t+345}$ and $r_t:=\max(r_{t+1},\min(M^2,\lfloor M\sqrt{aD_t/C_t}\rfloor-\lceil Ma\rceil))$, using $M^2$ when $C_t=0$. Put $q_t:=r_t/M$.
\end{definition}
\begin{lemma}[Score with triple density]\label{lem:rescaled_factors_score_with_triple_density}
For every fixed admissible $36$-tuple, \DHLdef{def:prime_profile} gives $P>.96842663872393794427$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:rescaled_factors_asymmetric_projection} the coefficient of $g_i$ after combining the two terms is $h_{i,A}-h_{i,R'}\ge0$. Replace $10^{28}g_i$ by $G_i$ using Lemma~\ref{lem:rescaled_factors_mass_after_tests}, then replace $10^{28}d_i$ by $D_i^-$ for a nonnegative residual coefficient and $D_i^+$ for a negative one. This gives the inputs of \DHLdef{def:rescaled_factors_masses_for_price_calculation}. In particular the selected exterior mass uses the same $G_i$ as in the subtraction from $D_i^+$.

In \DHLdef{def:rescaled_factors_integer_prices} take the integer square root of $\lfloor M^2aD_t/C_t\rfloor$ for $C_t>0$. Descending through the $1109$ rows gives $897$ positive prices with $\sum r_t=105588023160480314$ and $\sum tr_t=613977305114441116726$. For each type $a$ compute
\[
\begin{aligned}
 H_a&:=\sum_{i\le e+u_a}Y_{i,a},\qquad
 U_a:=\sum_{t=e+1}^K\lfloor Y_{t+u_a,a}r_t/(Ma_{t+u_a}+r_t)\rfloor,\\
 V_a&:=\sum_{t=e+1}^K\lceil Z_{j_a(t),a}r_t/(M z_{j_a(t)})\rceil ,
\end{aligned}
\]
omitting $j_a(t)>N$. With $z_j=(512000-37j)/1024000$ the integer sums are
\[
\begin{aligned}
 H_A&=7802882144142471802689005974,& H_{R'}&=804017495003772500720812846,\\
 U_A&=1156428057562180115989589738,& U_{R'}&=28941267170952166831644639,\\
 V_A&=66721986374810659653621772,& V_{R'}&=41280590265186483854699200.
\end{aligned}
\]
Thus
\[
 10^{28}P\ge\sum_a(H_a+U_a-V_a)=9684266387239379442722732225,
\]
where the first step follows from the coefficient replacements and outward rounding, and the second by integer addition.
\end{proof}

\subsection{A profile with degree-dependent factor bounds}
\begin{definition}[Profile with table $H_{36\mathrm t}$]\label{def:degree_dependent_factor_profile}
Use \DHLdef{def:prime_profile} with $H_{36\mathrm t}$ in place of $H_{36\mathrm d}$ in \DHLdef{def:prime_profile_heights}. Use $I,d_i,G,B,P,L$ for this profile as in Definitions~\ref{def:full_weight_degree_and_mass} and~\ref{def:full_weight_prime_score_and_loss}.
\end{definition}
\begin{definition}[Mass intervals]\label{def:degree_dependent_profile_mass_intervals}
Take $I_-,I_+,E,d_i^-,d_i^+$ and the grade-zero lower endpoint $D_i^0$ by the rounding rules in the proof of \DLT{degree_masses_mass_and_budget}, with the heights of \DHLdef{def:degree_dependent_factor_profile}. Put $e:=5645$.
\end{definition}
\begin{lemma}[Budget for $H_{36\mathrm t}$]\label{lem:degree_dependent_profile_budget}
We have $I>1/5$ and $41113735376993913089014<10^{24}B<41113735376993913089015$.
\end{lemma}
\begin{proof}
The $108$ rows at the $31$ knots have entries of absolute value below $2685\cdot10^9$. After division by $10^9$, the interpolation in \DHLdef{def:prime_profile_heights} differs from linear interpolation by at most $(N+1)/Q$. Thus $|H_{l,r}|<4096$ and the erased height error in \DLT{degree_masses_mass_and_budget} still applies. The coordinate factors and the three grade probabilities are unchanged.

For each grade $l$ use the products of \DLT{degree_masses_contractions} at $p_l$, subtracting those at $p_{l-1}$ with the same heights for $l>0$. Sum the absolute errors before subtraction. With \DHLdef{def:degree_masses_product} this gives
\[
 \lfloor10^{30}I_-\rfloor=249999999970032049873448316224,
 \qquad \lceil10^{30}I_+\rceil=\lfloor10^{30}I_-\rfloor+1
\]
and $10^{39}E\le314$. For each grade use the central sum $s\sum_{j=0}^{34}w_j U_{i+j,l}/35!$ of \DLT{prime_profile_degree_conversion}, extending by zero. Subtract $sE$ and divide by $I_+$ below, and add $sE$ and divide by $I_-$ above. Clip lower endpoints at zero and round outwards at $42$ decimal places before summing the grades. The integer sums are
\[
\begin{aligned}
 10^{42}\sum_{i\le e}d_i^-&=761454115859794743345038574312501551905991,\\
 10^{42}\sum_i d_i^-&=1041113735376993913089014709997884862891114,\\
 10^{42}\sum_i d_i^+&=1041113735376993913089014709997900691735727.
\end{aligned}
\]
Subtract $10^{42}$ from the last two sums and divide by $10^{18}$ to bound $10^{24}B$.
\end{proof}
\begin{definition}[Factor thresholds]\label{def:degree_dependent_profile_factor_thresholds}
Use $F_a,\Delta$ from \DHLdef{def:dense_divisibility_prime_factors}. Take the thresholds in the order $(40,200,1000,5000,12000,21500)$. For $a<21500$ in this list set $n_i(a):=3b'/2-20$ with $b'$ the next entry.
\end{definition}
\begin{definition}[Degree cut]\label{def:profile_degree_cut}
Set $k:=7174$ and $C_i:=62776$ for $i\le k$, $C_i:=75548$ for $i>k$. Put $n_i(21500):=16i-C_i$. A retained root of degree $i$ is selected if its grade is zero and $F_a\ge n_i(a)$ for every listed $a$.
\end{definition}
\begin{definition}[Inner labels]\label{def:degree_dependent_profile_inner_labels}
Use $S_i,R_i,g_i,m_\lambda,z_\lambda$ as in \DHLdef{def:dense_divisibility_split_masses} for this selection. Put $D_{\rm s}:=511$. Give $S_i,R_i$ rows $i,i+D_{\rm s}$ respectively. Let $J_m$ comprise the labels through row $m$ and call $J_k$ the inner labels.
\end{definition}
\begin{definition}[Required pairs]\label{def:degree_dependent_profile_required_pairs}
For zero, one or two selected labels take $r=0,1,3$, respectively. Set $(T_0,T_1,T_3):=(13837,14348,14528)$ and $(\theta_1,\theta_3):=(.51844,.524938)$. Require a pair if at least one label is inner and the degree sum is at most $T_r$.
\end{definition}
\begin{lemma}[Factor bound]\label{lem:degree_dependent_profile_factor_bound}
For a required pair with $r>0$, each modulus $q$ with $\log_x q\ge w\ge.49999$ lies in $D_r(x^{\theta_r-w+.000091})$ for large $x$.
\end{lemma}
\begin{proof}
Write $u:=\log_x q$ and $\delta:=\theta_r-w+.000091$. In the divisor expansion of \DLT{prime_pairing}, $q$ is squarefree and divides $W_0$ times the two retained products. Their total exponent is at most $T_rh$, equal to $.51843359375$ or $.5249375$. Since $\log_x W_0=o(1)$ we have $u\le\theta_r$ for large $x$.

Fix $p\mid q$ with $\alpha:=\log_x p>\delta>40\Delta$. Write $F:=\log_x(q/q_{<p})$. The primes of $W_0$ lie below $p$. Hence $F$ is bounded by the total exponent of factors at least $p$ in the two products, since omissions and removal of repetitions only decrease it. If $\alpha\le21500\Delta$, take $a\Delta<\alpha\le b'\Delta$ at consecutive cutoffs. Each selected label supplies at least $(3b'/2-20)\Delta$ below $p$. For $r=1$ this is at least $\alpha$, giving $F+\alpha\le T_1h$. For $r=3$ both labels contribute, so $F+3\alpha\le T_3h+40\Delta<\theta_3+.000091$.

Now suppose $\alpha>21500\Delta$. A selected label supplies at most $C_i\Delta$ at or above $p$, since its full exponent is at most $16i\Delta$. Each of its factors has exponent at most $c:=.0985$ by \DHLdef{def:prime_profile_cells_and_grades}. Put $U_0:=62776\Delta$ and $V_0:=75548\Delta$. For $r=3$ at least one selected label has degree at most $k$. Thus
\[
 F+3\alpha\le\max\{5U_0/2+V_0,\ c+5V_0/2,\ 5c\}<.525029.
\]
Indeed, up to $U_0/2$ use both total bounds. Above $U_0/2$ through $V_0/2$ the inner label supplies at most one factor. Above $V_0/2$ each supplies at most one and $\alpha\le c$.

For $r=1$ let $C$ bound the selected tail and $A$ the residual total. Use $(C,A)=(U_0,.296)$ for an inner selected label and $(V_0,6663h)$ otherwise, since in the latter case the residual label is inner. Splitting at $C/2$ and $c$ gives
\[
 F+\alpha\le A+\max\{3C/2,2c,.1705\}<.51844.
\]
Above $C/2$ at most one selected factor remains, and above $c$ only residual factors remain, each of exponent at most $.1705$. In every case $r\alpha\le\theta_r+.000091-F\le\delta+\log_x q_{<p}$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}
\begin{lemma}[Prime matrix]\label{lem:degree_dependent_profile_prime_matrix}
There is $0\le H\le\operatorname{diag}(m_\lambda/z_\lambda)$ with $H[\mathbf1]=P$ agreeing with $\operatorname{diag}(m_\lambda)$ on all required pairs.
\end{lemma}
\begin{proof}
\DLT{degree_dependent_profile_budget} gives positive norm. In the law of \DLT{dense_divisibility_law_of_large_factors} at cutoff one, the tests in each fixed set of cells and recorded lists have boundaries in finitely many hyperplanes of measure zero. The grade boundaries are null as in \DLT{dense_divisibility_split_diagonal}. The proof of that lemma applies with both erased roots, since the restrictions are disjoint and the auxiliary divisor sum depends only on the degree. Take the subsequence realizing $P$ as in \DLT{prime_pairings_limit_matrix}. The restrictions add back to the full weight, giving the claimed quadratic form and matrix bounds.

For $r=0$ use \DLT{prime_pairing}. For $r>0$ use Bombieri--Vinogradov below $x^{.49999}$ and divide $[.49999,\theta_r]$ into fixed intervals of length at most $10^{-8}$. At left endpoint $w$ take
\[
 \omega:=(w-.5)_+/2+10^{-7},\quad \delta:=\theta_r-w+.000091,\quad \epsilon:=10^{-7}.
\]
Then $\log_x q\le1/2+2\omega-\epsilon$, $0<\omega<.013$ and $0<\delta<.026$. Both expressions below are affine on each side of $.5$. Evaluation at $.49999,.5,\theta_r$ gives
\[
 108\omega+30\delta\le.9985008\quad(r=1),\qquad
 240\omega+80\delta\le2.999864\quad(r=3).
\]
By Lemmas~\ref{lem:degree_dependent_profile_factor_bound} and~\ref{lem:prime_distribution_in_progressions} the sum of absolute discrepancies for $\Lambda$ saves every fixed power of $\log x$ for each common primitive residue system. For a detected shift $h_i$, prescribe its class on $W_0$ and choose independently at the other primes through $x$ among $h_i-h_j$ with $j\ne i$. These are units for large $x$. As in \DLT{dense_divisibility_distribution_on_support}, each occurring class has probability at least $\tau(q)^{-6}$. The divisor-weight bound of \DLT{prime_pairing} absorbs this factor and the divisor coefficients before averaging over these choices.

There are finitely many intervals. Fixed translations of endpoints and exclusion of prime powers at primes dividing $q$ cost $x^{.524938+o(1)}$ before normalization. The primitive local means are those of \DLT{prime_pairing}. Its argument for proper powers and removal of the logarithmic weight applies by the diagonal bound above. The retained inner products vanish for distinct labels and give the respective masses on the diagonal.
\end{proof}
\begin{definition}[Factor weights]\label{def:degree_dependent_profile_factor_weights}
Use $(a,d)=(40,12)$, $(200,50)$, $(1000,250)$, $(5000,1200)$, $(12000,2400)$ and $(21500,d)$ for $d\in\{3200,4600\}$. Use $\rho,J,H(y)$ of \DHLdef{def:retained_roots_factor_weights} and $p_{a,d}$ of \DHLdef{def:retained_roots_remaining_cells} for these pairs.
\end{definition}
\begin{definition}[Cost of a failed test]\label{def:degree_dependent_profile_cost_of_failed_test}
For $i>e$ use $Z_{i,a,d},V_j,X_{i,a,d}$ of Definitions~\ref{def:retained_roots_grade_zero_contractions} and~\ref{def:retained_roots_exclusion_costs} with the profile of \DHLdef{def:degree_dependent_factor_profile} and $n=n_i(a)$. Round $Z_{i,a,d}$ and then $X_{i,a,d}$ up at $42$ decimal places.
\end{definition}
\begin{definition}[Mass retained]\label{def:degree_dependent_profile_mass_retained}
For $i>e$ put $X_i:=\sum_{a<21500}X_{i,a,d}+\min_d X_{i,21500,d}$ over \DHLdef{def:degree_dependent_profile_factor_weights}. Set $b_i:=(D_i^0-X_i)_+$.
\end{definition}
\begin{lemma}[Selected mass]\label{lem:degree_dependent_profile_selected_mass}
For $e<i\le N$ we have $0\le b_i\le\min(g_i,d_i^-)$.
\end{lemma}
\begin{proof}
The proofs of Lemmas~\ref{lem:retained_roots_renewal_identity} and~\ref{lem:retained_roots_uniform_cell_bound} use only $1<a<J$, $0<\rho<1$ and integral $a,J$, all valid here. On failure of the test at $a$, $\rho^{F_a-n_i(a)}\ge1$. Holding the grade-zero squared marginal fixed, enlarge the cap on all factors to $J\Delta\ge.0985$. At given lengths the weight $\rho^{F_a}$ and this cap factor over coordinates. Bound each mean by $p_{a,d}$ before expanding the nonnegative squared marginal, as in Lemma~\ref{lem:retained_roots_selected_mass}.

Thus, in \DLT{degree_masses_contractions}, replace $p_0$ by $p_{a,d}$ in the $35$ retained polynomials alone. Keep the two erased heights and the denominator from \DLT{degree_dependent_profile_budget}. With this product's central coefficients $U_m^*$ and absolute error $E^*$ as in Lemma~\ref{lem:retained_roots_selected_mass}, use
\[
 10^{42} Z_{i,a,d}=\lceil\frac{10^{42}s}{I_-}
 (E^*+\frac1{35!}\sum_{j=0}^{34}w_j U_{i+j}^*)\rceil .
\]
As $V_n/Q\ge\rho^{-n}$, the minimum of the two bounds for the last failure is valid. Adding the six failure bounds gives $g_i\ge D_i^0-X_i$, and $D_i^0\le d_i^-$. With the first five exponents $280,1480,7480,17980,32230$ and last exponent $16i-C_i$, summing the rounded bounds gives
\[
\begin{aligned}
 10^{42}\sum_{i>e}D_i^0&=274645129773806405229942563076627126339841,\\
 10^{42}\sum_{i>e}X_i&=1535555659696805217736985687334673694854,\\
 10^{42}\sum_{i>e}b_i&=273109574114109600012205577482848106015110,
\end{aligned}
\]
where the positive part is taken separately at each degree.
\end{proof}
\begin{definition}[Exterior sums]\label{def:degree_dependent_profile_exterior_sums}
Set $a_i:=1-z_i$. For $e<i\le k$ put $c_i^-:=(d_j^+-b_j)/z_j$ at $j=T_1+1-i$ and $c_i^+:=b_j/z_j$ at $j=T_3+1-i$. Use zero for $j>N$. Put $c_i:=c_i^-+c_i^+$.
\end{definition}
\begin{definition}[Inner sums]\label{def:degree_dependent_profile_inner_sums}
For $q_{e+1}\ge\cdots\ge q_k\ge0$ put $q_j:=0$ for $j>k$. For $e<i\le k$ let $A_i:=b_iq_i/(a_i+q_i)$ and $B_i:=(d_i^--b_i)q_{i+D_{\rm s}}/(a_i+q_{i+D_{\rm s}})$.
\end{definition}
\begin{lemma}[Projection onto the inner labels]\label{lem:degree_dependent_profile_inner_projection}
We have $P\ge\sum_{i\le e}d_i^-+\sum_{e<i\le k}(A_i+B_i-q_ic_i)$.
\end{lemma}
\begin{proof}
Realize $H$ from \DLT{degree_dependent_profile_prime_matrix} by vectors $v_\lambda$. Within $J_k$ the largest degree sums for zero, one and two selected labels are $13326,13837,14348$. Thus the nonzero vectors there are orthogonal with squared norms $m_\lambda$. Zero masses give zero vectors by the upper matrix bound. Let $C$ be the sum outside $J_k$ and $f_\lambda$ its projection coefficient along $v_\lambda/\sqrt{m_\lambda}$ on $J_k$, using zero for a zero mass.

For $e<m\le k$ take $C_m$ to be the sum over $R_j$ with $j>T_1-m$ and $S_j$ with $j>T_3-m$. Both tails lie outside $J_k$ since $T_3>T_1=2k$. For a selected label in $J_m$ the terms of $C-C_m$ pair within $T_1,T_3$. For a residual label the limits are $T_1-D_{\rm s}=T_0$ and $T_3-D_{\rm s}\le T_1$. Thus only required pairs are used to conclude that $C-C_m$ is orthogonal to all vectors indexed by $J_m$. The Bessel and upper matrix inequalities in the proof of \DLT{degree_projection_two_exterior_sums} give
\[
 \sum_{\lambda\in J_m}\frac{f_\lambda^2}{1-z_\lambda}
 \le \sum_{j>T_1-m}\frac{d_j-g_j}{z_j}+\sum_{j>T_3-m}\frac{g_j}{z_j}.
\]
Both labels through degree $e$ are inner and orthogonal to $C$ since $e+N=T_0$. Project onto $J_k$ and multiply the last inequalities by $q_m-q_{m+1}$ before summing. Completing squares as in \DLT{degree_projection_price_bound} gives the lower contribution at degree $e<i\le k$ as
\[
 g_i\frac{q_i}{a_i+q_i}+(d_i-g_i)\frac{q_{i+D_{\rm s}}}{a_i+q_{i+D_{\rm s}}}\ge A_i+B_i
\]
by monotonicity and \DLT{degree_dependent_profile_selected_mass}. At degree $j>k$ the subtracted term is
\[
 \frac{q_{T_1+1-j}d_j-(q_{T_1+1-j}-q_{T_3+1-j})g_j}{z_j}.
\]
The price difference is nonnegative, so replacing $d_j,g_j$ by $d_j^+,b_j$ gives an upper bound. Reindexing gives $\sum_{e<i\le k}q_ic_i$ and proves the lemma.
\end{proof}
\begin{definition}[Prices]\label{def:degree_dependent_profile_prices}
Take $M:=10^{12}$ and $r_{k+1}:=0$. For $i=k,\ldots,e+1$ put $j:=i-D_{\rm s}$ and $w:=b_i$ plus $d_j^--b_j$ if $j>e$. Set $r_i:=\max(r_{i+1},\min(M^2,\lfloor M\sqrt{a_i w/c_i}\rfloor-\lceil Ma_i\rceil))$, using $M^2$ for $c_i=0$. Put $q_i:=r_i/M$.
\end{definition}
\begin{lemma}[Prime score for $H_{36\mathrm t}$]\label{lem:degree_dependent_profile_prime_score}
For every fixed admissible $36$-tuple, \DHLdef{def:degree_dependent_factor_profile} gives $P>.96094506748643199262$.
\end{lemma}
\begin{proof}
For $c_i>0$ take the integer square root of $\lfloor M^2a_i w/c_i\rfloor$. The descending maxima give nonincreasing prices. Exactly $1270$ are positive. The sum of the $r_i$ is $516095825269165045851688316$. Using $z_j=(512000-37j)/1024000$ in Definitions~\ref{def:degree_dependent_profile_exterior_sums} and~\ref{def:degree_dependent_profile_inner_sums} gives
\[
\begin{aligned}
 \sum\lfloor10^{36}A_i\rfloor&=210395009729150753369962322840804016,\\
 \sum\lfloor10^{36}B_i\rfloor&=1016526167152011025418495304642086,\\
 \sum\lceil10^{36}q_i c_i^-\rceil&=4129896221014676465337058136102266,\\
 \sum\lceil10^{36}q_i c_i^+\rceil&=7790688048650838652999947895576963.
\end{aligned}
\]
Subtract the last two sums from the first two. \DLT{degree_dependent_profile_inner_projection} and the bound on $\sum_{i\le e}d_i^-$ in the proof of \DLT{degree_dependent_profile_budget} yield
\[
\begin{aligned}
 10^{42} P&\ge761454115859794743345038574312501551905991\\
 &\quad+10^6\cdot199490951626637249277043812113766873\\
 &=960945067486431992622082386426268424905991.
\end{aligned}
\]
\end{proof}

\begin{definition}[Radial knots]\label{def:radial_knots}
Interpolate $\alpha_l$ linearly at the successive indices $0$, $3000$, $4500$, $5563$, $6033$, $6365$, $6670$, $6891$, $7113$, $7306$, $7500$, $7666$, $7790$, $7850$, $7915$, $7998$, $8081$, $8144$, $8192$. Use exact rational interpolation before rounding the modified height.
\end{definition}
\begin{definition}[Grade zero multiplier]\label{def:radial_grade_zero_multiplier}
The values of $\alpha_0$ at the knots of \DHLdef{def:radial_knots} are $10428$, $10787$, $10807$, $10811$, $10801$, $10804$, $10682$, $10124$, $9637$, $10122$, $9992$, $11557$, $12957$, $14250$, $16681$, $34294$, $146327$, $79724$, $49794$.
\end{definition}
\begin{definition}[Grade one multiplier]\label{def:radial_grade_one_multiplier}
The values of $\alpha_1$ at the knots of \DHLdef{def:radial_knots} are $0$, $3973$, $9861$, $9837$, $9699$, $8490$, $8785$, $8053$, $8483$, $10007$, $10597$, $11562$, $12510$, $14122$, $16953$, $33364$, $128709$, $102822$, $150254$.
\end{definition}
\begin{definition}[Grade two multiplier]\label{def:radial_grade_two_multiplier}
The values of $\alpha_2$ at the knots of \DHLdef{def:radial_knots} are $0$, $1$, $7806$, $9564$, $9680$, $8325$, $7426$, $8687$, $10642$, $11255$, $10658$, $9194$, $8539$, $8602$, $9189$, $13613$, $42880$, $60486$, $40741$.
\end{definition}
\begin{definition}[Additive corrections]\label{def:radial_additive_corrections}
Interpolate $\beta_0,\ldots,\beta_5$ linearly at indices $0$, $3000$, $5200$, $6430$, $6770$, $7000$, $7220$, $7470$, $7760$, $7960$, $8150$, $8192$. Associate $\beta_j$ with the triple $(j,j,0)$ at grade zero only.
\end{definition}
\begin{definition}[Corrections $0$ and $1$]\label{def:radial_beta_zero_and_one}
The successive values of $\beta_0$ are $799$, $1011$, $1786$, $2326$, $2570$, $2589$, $1838$, $608$, $713$, $-268$, $-581$, $36$. Those of $\beta_1$ are $-641$, $-824$, $-1276$, $-2140$, $-1964$, $-1806$, $-2379$, $-1996$, $-1025$, $-89$, $-171$, $-826$.
\end{definition}
\begin{definition}[Corrections $2$ and $3$]\label{def:radial_beta_two_and_three}
The successive values of $\beta_2$ are $-59$, $-78$, $61$, $-181$, $-472$, $-243$, $353$, $740$, $-53$, $-857$, $-496$, $-284$. Those of $\beta_3$ are $-6501$, $542$, $432$, $74$, $-114$, $-188$, $64$, $276$, $11$, $60$, $192$, $84$.
\end{definition}
\begin{definition}[Corrections $4$ and $5$]\label{def:radial_beta_four_and_five}
The successive values of $\beta_4$ are $1365$, $1392$, $1042$, $2228$, $2498$, $1744$, $1155$, $356$, $946$, $1446$, $718$, $879$. Those of $\beta_5$ are $0$, $1$, $-5$, $-16$, $11$, $8$, $-100$, $-214$, $-117$, $101$, $166$, $39$.
\end{definition}
\begin{definition}[Modified profile]\label{def:radial_modified_profile}
In \DHLdef{def:prime_profile} replace the original height $H_{l,r}(m)$ of \DHLdef{def:prime_profile_heights} by $Q^{-1}\lfloor Q(\alpha_l(m)H_{l,r}(m)+b_{l,r}(m))/10^4\rfloor$, where $b_{0,(j,j,0)}:=\beta_j$ and $b_{l,r}:=0$ otherwise. Use $Q:=2^{232}$ and $I,d_i,G,B,P,L$ for this profile.
\end{definition}
\begin{definition}[First two classes]\label{def:radial_first_two_classes}
Retain class $\mathsf A$ of \DHLdef{def:rescaled_factors_two_classes}. In class $\mathsf B$ take retained grade one, degree $i\ge6400$, at most one $y>.05$, and $S_l\ge R_l$ for $0\le l\le7$ in \DHLdef{def:rescaled_factors_cutoffs}.
\end{definition}
\begin{definition}[Three further classes]\label{def:radial_three_further_classes}
In class $\mathsf D$ take grade zero outside $\mathsf A$, with $S_l\ge R_l$ for $0\le l\le7$, at most two $y>.05$ and at most one $y>.08$. For the remaining roots use $\mathsf R$ if $\sum_{\lambda>.05}\lambda\le.2577$, and $\mathsf C$ otherwise.
\end{definition}
\begin{definition}[Four limits]\label{def:radial_four_limits}
The limits for orders $3,2,1,0$ are $14527$, $14427$, $14346$, $13837$ in order. Assign order three to $\mathsf{AA}$ and $\mathsf{AB}$, and two to $\mathsf{AD}$ and $\mathsf{BB}$. Take order one for $\mathsf{AR}$, $\mathsf{AC}$, $\mathsf{BD}$, $\mathsf{BR}$, $\mathsf{DD}$ and $\mathsf{DR}$. Use order zero otherwise.
\end{definition}
\begin{lemma}[Five classes of moduli]\label{lem:radial_five_classes_of_moduli}
At each positive order $r$ in \DHLdef{def:radial_four_limits} the contributing moduli satisfy Lemma~\ref{lem:rescaled_factors_dense_divisors_of_moduli} with $(\theta_1,\theta_2,\theta_3):=(.51837,.52130,.52491)$.
\end{lemma}
\begin{proof}
For order $r$ read $D_r(x^{\theta_r-w+.00013})$ in that lemma. The proof there applies directly to $\mathsf{AA},\mathsf{AR},\mathsf{AC}$. For the other pairs fix $p\mid q$ with $\lambda:=\log_x p>\theta_r-w+.00013$ and $w\le\log_x q$ as there. Write $F_X$ for the total physical size in a root of type $X$ of factors of size at least $\lambda$. It suffices to bound $F_X+F_Y+r\lambda$ by $\theta_r$ for a pair $X,Y$. The total size of both roots is at most the degree limit times $h$, strictly below $\theta_r$. For $\lambda\le.05$ each of $\mathsf A,\mathsf B,\mathsf D$ supplies at least $3\lambda/2$ below $p$ by the first eight tests. This suffices since pairs meeting $\mathsf R$ have order one.

Suppose $\lambda>.05$. Then $F_{\mathsf B}\le.1303$ and $F_{\mathsf R}\le.2577$. For $\mathsf D$ the two largest allowed sizes give $F_{\mathsf D}\le.1785$ and $F_{\mathsf D}+\lambda\le.2585$ when $F_{\mathsf D}>0$. Indeed with two factors $\lambda\le.08$ and with one $\lambda\le.0985$. If there are none, $\lambda\le.1705$. Likewise $F_{\mathsf B}+\lambda\le.2606$. Thus the four order-one pairs $\mathsf{BD},\mathsf{BR},\mathsf{DD},\mathsf{DR}$ cost at most $.2606+.2577=.5183$. For $\mathsf{BB}$ the bound is $4(.1303)=.5212$.

For $.05<\lambda\le.0663$ the $\mathsf A$ root supplies at least $3\lambda/2$ below $p$. In $\mathsf{AB}$ so does the $\mathsf B$ root since $6399h-.1303>.09945$. In $\mathsf{AD}$ use $s+.1785+.0663/2=.50765$ as an upper bound. Above $.0663$ only one factor in $\mathsf A$ can contribute. For $\mathsf{AD}$ this gives $.0985+.1785+2(.0985)=.474$. For $\mathsf{AB}$ use $.1303+4(.0985)=.5243$ up to $.0985$ and $4(.1303)=.5212$ above it. This exhausts the assigned pairs. The passage to $q_{<p}$ and insertion are exactly as in Lemma~\ref{lem:rescaled_factors_dense_divisors_of_moduli}.
\end{proof}
\begin{definition}[Five masses]\label{def:radial_five_masses}
Write $m_{i,a}$ for the split masses of \DHLdef{def:full_weight_degree_and_mass} in order $\mathsf A,\mathsf B,\mathsf D,\mathsf R,\mathsf C$. Use Definitions~\ref{def:rescaled_factors_shifted_rows} and~\ref{def:rescaled_factors_row_coefficients} with $e:=5400$, $u:=(345,245,164,-164,-345)$ and $v:=(345,345,245,164,-245)$.
\end{definition}
\begin{lemma}[Five-class projection]\label{lem:radial_five_class_projection}
One has $P\ge\sum_{i,a}m_{i,a}h_{i,a}$, with coefficients nonincreasing in the class order of \DHLdef{def:radial_five_masses} at every degree.
\end{lemma}
\begin{proof}
The new cuts have null boundaries by Lemma~\ref{lem:rescaled_factors_conditional_law}. For the physical cut defining $\mathsf R$ one may also record physical sizes above $.05$ in \DLT{dense_divisibility_law_of_large_factors}. The modified heights are bounded and constant on the same cells. Thus the diagonal and ordinary upper bound hold as before. Apply the interval argument of Lemma~\ref{lem:rescaled_factors_prime_matrix_for_two_classes} using Lemma~\ref{lem:radial_five_classes_of_moduli}. At order two the extra check is $280\omega+80\delta\le2.99268<3$ at $w=.49999,.5,.52130$ and hence throughout. This gives the known entries for all four limits by \DLT{divisor_discrepancy_products_with_sharp_cuts}.

The array of $T+u_a+v_b$ is
\[
 \begin{pmatrix}
 14527&14527&14427&14346&13937\\
 14427&14427&14327&14246&13837\\
 14346&14346&14246&14165&13756\\
 14018&14018&13918&13837&13428\\
 13837&13837&13737&13656&13247
 \end{pmatrix}.
\]
Each entry is within its assigned limit. Since $2K<T$ and $u_a\le v_a$, all inner pairs are known and $j_a(K)>K+u_a$. The exterior sum at $e$ is empty since $T-245-e=N$. These are the three conditions used in the proof of Lemma~\ref{lem:rescaled_factors_asymmetric_projection}, which therefore gives the stated projection. Both offset lists are nonincreasing, giving the coefficient order.
\end{proof}
\begin{definition}[Retained products]\label{def:radial_retained_products}
Write $T_m[l]:=sU_{m,l}/I$ and $T_m[*]:=\sum_l T_m[l]$. For $V_{m,l}[f]$ use \DLT{degree_masses_contractions} on $35$ positions with both erased heights at grade $l$. Insert $f$ for $p_l$ in all retained factors and multiply by $s/I$ without a grade difference.
\end{definition}
\begin{definition}[Tilted products]\label{def:radial_tilted_products}
Use Definitions~\ref{def:rescaled_factors_one_coordinate}--\ref{def:rescaled_factors_cell_majorant} with cap $c_l$ and $p_l$ in place of $c,p_0$. For test $j$ let $F_{lj}$ denote the resulting cell majorant. Use $V_{m,0}[F_{0j}]$ for $0\le j\le10$ and $V_{m,1}[F_{1j}]$ for $0\le j\le7$.
\end{definition}
\begin{definition}[Exceptional product]\label{def:radial_exceptional_product}
Use the same majorant $F_*$ with cap $c_2$, probability $p_2$, cutoff $.05$ and $\rho:=.99964$. Put $V_m[*]:=\sum_{l=0}^2 V_{m,l}[F_*]$ and $t_*:=\lceil Q\rho^{-33920}\rceil/Q$.
\end{definition}
\begin{lemma}[Exceptional mass]\label{lem:radial_exceptional_mass}
For $ih\le.2577$ one has $m_{i,\mathsf C}=0$. Otherwise $m_{i,\mathsf C}\le t_*\mathcal W_i(V[*])$.
\end{lemma}
\begin{proof}
The total physical size is at most $ih$. In class $\mathsf C$ the rescaled sizes above $.05$ sum to more than $.2577$, since $y\ge\lambda$. The sum of all rescaled sizes is at most $Nh=s$ on the support. Hence $\bar S_8<.0383$ and $\lceil.0383/\epsilon\rceil=33920$ for $\epsilon=h/32$. On this class $t_*\rho^{\bar S_8/\epsilon}\ge1$. For each grade extend its nonnegative squared marginal at fixed indices to all lists with cap $c_2$, keeping the erased heights of that grade. Apply Lemma~\ref{lem:rescaled_length_majorant} with the indicated parameters and integrate the positions by \DLT{prime_profile_degree_conversion}. Summing the three upper bounds gives the claim.
\end{proof}
\begin{definition}[Counts at one cutoff]\label{def:radial_counts_at_one_cutoff}
At length $v:=jh$ and $a<c_l$ put $D_a:=D(v/a)$, $A_a:=p_l(j)-D_a$, $J_a:=(c_l^2-a^2)/(2ac_l)$ and $R_{a,n}:=Q^{-1}\lceil Q\min((v-na)_+^n/((n!)^2a^n),J_a^n/n!)\rceil$ for $n=2,3$.
\end{definition}
\begin{definition}[Products in one variable]\label{def:radial_one_variable_products}
For $l=0$ define $U_m(a,n,u):=V_{m,0}[p_0+uA_a+\sum_{k=2}^n u^k R_{a,k}]$. Use $(a,n)=(.0663,2),(.08,2),(.05,3)$ and $u=0,\eta_n,\ldots,n\eta_n$ with $\eta_2:=.01$ and $\eta_3:=.1$.
\end{definition}
\begin{definition}[Two cutoffs]\label{def:radial_two_cutoffs}
For $l=1$ use $a:=.05$, $b':=.0985$, $R:=Q^{-1}\lceil Q\min((v-a-b')_+^2/(2ab'),J_a J_{b'})\rceil$. Put $W_m(u,w):=V_{m,1}[p_1+uA_a+wA_{b'}+uwR]$ for $u,w\in\{0,.01\}$.
\end{definition}
\begin{lemma}[Counting large factors]\label{lem:radial_counting_large_factors}
The coefficient of $u^n$ in $U_m$ bounds grade-zero mass with at least $n$ sizes above $a$. That of $uw$ in $W_m$ bounds grade-one mass with at least two above $.05$.
\end{lemma}
\begin{proof}
Fix the sum $m$ of the indices. The law of Lemma~\ref{lem:rescaled_factors_conditional_law} gives $A_a$ for the probability that the coordinate obeys the cap and has a size above $a$. For $k=2,3$ count unordered choices of $k$ sizes between $a$ and $c_l$, dropping the cap on unchosen factors. The factorial cancellation in \DLT{cost_of_two_large_rescaled_factors} gives the integral of $1/(k!\prod y_j)$ on $a<y_j\le c_l$ and $\sum y_j\le v$. Bounding each denominator below by $a$ and integrating over the translated simplex gives the first bound in $R_{a,k}$. Integrating separately with the secant bound for $1/y$ gives the second.

For the mixed event choose distinct factors in order, the first above $a$, the second above $b'$. The analogous integral has no factor $1/2$. Translating the triangle by $(a,b')$ or using both secant bounds gives $R$. A grade-one list has a factor above $b'$, so a second one above $a$ gives the required assignment. If the two factors lie in different coordinates, use the two linear terms. The coefficient of $u^n$ likewise covers every allocation of $n$ factors among the coordinates. These comparisons hold before multiplying by the squared marginal at fixed indices. For $W_m$ this marginal uses grade-one heights even on the enlarged domain. All polynomial coefficients are nonnegative after summing the squared marginal, and the bounds are independent of position.
\end{proof}
\begin{definition}[Integer evaluation]\label{def:radial_integer_evaluation}
For each list $Z$ above use $b_m[Z]:=\lfloor10^{34}\widehat Z_m\rfloor$ and zero extension as in \DHLdef{def:rescaled_factors_integer_lists}. Use the central products of \DLT{degree_masses_mass_and_budget}. For $U_m,W_m$ floor $Qp_l,QD_a,QD_{b'}$ before subtraction and floor each nonconstant summand in units of $1/Q$ before addition.
\end{definition}
\begin{lemma}[Precision for the modified profile]\label{lem:radial_precision_for_modified_profile}
For the $34$ lists in \DHLdef{def:radial_integer_evaluation}, $b_m[Z]-1\le10^{34}Z_m\le b_m[Z]+2$. Also $1.00003804<I<1.00003805$.
\end{lemma}
\begin{proof}
Use $T[*],T[0],T[1]$, the $19$ tilted lists, $V[*]$, the seven $U$ lists with $u>0$ and the four $W$ lists. At $u=0$ use $U_m(a,n,0)=T_m[0]$. The recurrence in Lemma~\ref{lem:rescaled_factors_precision_of_contractions} now goes through $k=23$ for the smallest extra Dickman cutoff $.05$. Iterating $E'\le E+2^{40}+(E+E')/4+156$ for twenty transitions gives error below $2^{62}$ units at $352$ binary places. The same additions and subtractions of $2^{66}$ units give identical floors at all required arguments, taking one exactly up to argument one.

Direct interpolation gives maximum absolute modified height below $3976$. In the retained polynomials all replacements are nonnegative and below $1.4$ by the cutoffs and the bounds $J_a^n/n!$ or $J_aJ_{b'}$. In units of $1/Q$ each replacement costs at most six in rounding error. Indeed each probability floor costs less than one, each difference loses less than one in absolute value, and at most three nonconstant summands are floored. The rounded $R_{a,n}$ and $R$ are used as defined. Hence the norm of each input is below two by \DLT{degree_masses_rounding_on_finer_degrees}, and the input error after multiplication by the coordinate factors is at most $7(N+1)/Q$ by the same mean square bound.

The product error is at most $8\cdot36(N+1)2^{35}/Q<2^{57}/Q$ by telescoping as in Lemma~\ref{lem:rescaled_factors_precision_of_contractions}. With the same erased height bounds, the total error for $I$ and any one unnormalized list is at most $6\cdot36^2\cdot37(2^{91}+2^{74})/Q<2\cdot10^{-37}$, including all three terms in $V[*]$. In the product order of \DHLdef{def:degree_masses_product}, summation over $m=0,\ldots,N$ gives
\[
\begin{aligned}
 \lfloor10^{28}\widehat I\rfloor&=10000380444433993783597223009,\\
 \max_Z\sum_m|b_m[Z]|&=10670324317158512968703591803172269.
\end{aligned}
\]
Thus $I>1$ and $|\widehat Z_m|<2$. Before the final floor the error is at most the numerator error plus $2|I-\widehat I|$, which is below $10^{-34}$.
\end{proof}
\begin{lemma}[Modified budget]\label{lem:radial_modified_budget}
The modified profile has $34379455118808065955305<10^{24}B<34379455118808065955306$.
\end{lemma}
\begin{proof}
We have $1+B=\sum_m T_m[*]$ by \DHLdef{def:full_weight_prime_score_and_loss} and \DLT{prime_profile_degree_conversion}. Summing the full list in Lemma~\ref{lem:radial_precision_for_modified_profile} gives
\[
 \sum_{m=0}^N b_m[T[*]]=10343794551188080659553050327757052 .
\]
Subtract $N+1$ below and add $2(N+1)$ above, then divide by $10^{10}$ and subtract $10^{24}$.
\end{proof}
\begin{definition}[Degree operators]\label{def:radial_degree_operators}
In units of $10^{-28}$ set $D_i[Z]:=\max(0,\lfloor\mathcal A_i(b[Z]-1)\rfloor)$ with $\mathcal A_i$ as in \DHLdef{def:rescaled_factors_integer_lists}. Write $d_i^l:=D_i[T[l]]$ for $l=0,1$. Set $D_i^-:=D_i[T[*]]$ and $D_i^+:=\lceil\mathcal A_i(b[T[*]]+2)\rceil$.
\end{definition}
\begin{definition}[Test costs]\label{def:radial_test_costs}
For a tilt $Z_m:=V_{m,l}[F_{lj}]$ set $x_{ilj}:=\lceil\sum_{k=0}^{34}w_k t_{jk}(b_{i+k}[Z]+2)/(35!\cdot10^6)\rceil$ with \DHLdef{def:rescaled_factors_exponential_multipliers}. Put $X_{il}(n):=\sum_{j=0}^{n-1}x_{ilj}$.
\end{definition}
\begin{definition}[Differences]\label{def:radial_differences}
Put $J_i(V,c'):=\max(0,\lceil c'\mathcal A_i(V)\rceil)$ for a list $V$ and $c'>0$. For fixed $(a,n)$ use $U_j:=b[U(a,n,j\eta_n)]$. For $n=2$ set $F_i(a):=J_i(U_2-2U_1+U_0+6,5000)$.
\end{definition}
\begin{definition}[Triple and mixed costs]\label{def:radial_triple_and_mixed_costs}
For $(a,n)=(.05,3)$ put $K_i:=J_i(U_3-3U_2+3U_1-U_0+12,500/3)$. For $W_{jk}:=b[W(j/100,k/100)]$ put $M_i:=J_i(W_{11}-W_{10}-W_{01}+W_{00}+6,10^4)$.
\end{definition}
\begin{definition}[Mass inputs]\label{def:radial_mass_inputs}
Set $A_i:=(d_i^0-X_{i0}(11)-F_i(.0663))_+$, $B_i:=\mathbf1_{i\ge6400}(d_i^1-X_{i1}(8)-M_i)_+$ and $D_i:=(d_i^0-X_{i0}(8)-F_i(.08)-K_i-A_i)_+$. Put $C_i:=\mathbf1_{ih>.2577}\lceil t_*\mathcal A_i(b[V[*]]+2)\rceil$.
\end{definition}
\begin{lemma}[Bounds for the split masses]\label{lem:radial_bounds_for_split_masses}
In units of $10^{-28}$, $A_i,B_i,A_i+D_i$ bound the masses of $\mathsf A,\mathsf B,\mathsf A\cup\mathsf D$ below, respectively, and $C_i$ bounds $\mathsf C$ above.
\end{lemma}
\begin{proof}
For the small-size tests use Lemma~\ref{lem:rescaled_factors_cost_of_failed_size_test} with the new erased heights. At grade one enlarge the event to the cap $c_1$ throughout, using the fixed squared marginal for grade one. This gives the costs $X_{il}$ after Lemma~\ref{lem:radial_precision_for_modified_profile}. The exceptional bound follows from Lemma~\ref{lem:radial_exceptional_mass} with the same rounding.

For the counts of Lemma~\ref{lem:radial_counting_large_factors} take the forward difference of order $n$ at zero and divide by $n!\eta_n^n$. This kills lower powers, gives one on $u^n$ and is nonnegative on higher powers, since the alternating binomial sum on the $k$th power counts surjections from $k$ objects onto $n$ places. The mixed difference divided by $.01^2$ keeps $uw$ with coefficient one and all other mixed powers with nonnegative coefficients. Integrate positions by \DLT{prime_profile_degree_conversion}. The rounding allowances are six for the second and mixed differences and twelve for the third difference, since positive terms use $+2$ and subtracted terms use $-1$ in Lemma~\ref{lem:radial_precision_for_modified_profile}.

The union bound proves the two individual claims. Every grade-zero root satisfying the first eight tests and both multiplicity conditions of class $\mathsf D$ belongs to $\mathsf A\cup\mathsf D$. Taking the maximum of the resulting lower bound and $A_i$ proves the union claim. In particular this does not charge a lower bound for $\mathsf D$ alone.
\end{proof}
\begin{definition}[Coefficient inputs]\label{def:radial_coefficient_inputs}
Put $J_i:=A_i+B_i+D_i$. Use $Y_i:=(A_i,B_i,D_i,(D_i^--J_i-C_i)_+,0)$ and $Z_i:=(A_i,B_i,D_i,(D_i^+-J_i)_+,C_i)$ in the class order of \DHLdef{def:radial_five_masses}, with zero extension beyond $0\le i\le N$.
\end{definition}
\begin{lemma}[Signed coefficients]\label{lem:radial_signed_coefficients}
One has $10^{28}P\ge\sum_{i,a}(Y_{i,a}(h_{i,a})_+-Z_{i,a}(-h_{i,a})_+)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:radial_five_class_projection} at one degree. From each coefficient of $\mathsf A,\mathsf B,\mathsf D$ subtract $h_{i,\mathsf R}$ temporarily. The three excesses are nonnegative and the first dominates the third. Thus Lemma~\ref{lem:radial_bounds_for_split_masses} allows $A_i$ on the difference of the first and third excesses, $A_i+D_i$ on the third and $B_i$ on the second. On restoring the subtracted coefficient to these inputs, the remaining mass priced at $h_{i,\mathsf R}$ is $10^{28}(d_i-m_{i,\mathsf C})-J_i$. It is nonnegative by disjointness and the union estimate. Its endpoints follow from Lemmas~\ref{lem:radial_precision_for_modified_profile} and~\ref{lem:radial_bounds_for_split_masses}. On class $\mathsf C$ use zero below and $C_i$ above. Choosing the endpoints by sign and summing proves the bound.
\end{proof}
\begin{definition}[Five-class prices]\label{def:radial_five_class_prices}
Use the recurrence of \DHLdef{def:rescaled_factors_integer_prices} with inputs $\mathcal D_t:=\sum_a Y_{t+u_a,a}$ and $\mathcal C_t:=\sum_a Z_{j_a(t),a}/z_{j_a(t)}$ for $e<t\le K$ using \DHLdef{def:radial_five_masses}. Here $M:=10^8$ and $j_a(t)>N$ is omitted.
\end{definition}
\begin{lemma}[Prime score for the modified profile]\label{lem:radial_prime_score_for_modified_profile}
For every fixed admissible $36$-tuple, \DHLdef{def:radial_modified_profile} gives $P>.96951383515302040642$.
\end{lemma}
\begin{proof}
Evaluate the mass inputs degree by degree, using the floors and ceilings of the exact rational powers. As checks, over $5646\le i\le8192$ the sums in \DHLdef{def:radial_mass_inputs} are
\[
\begin{aligned}
 \sum A_i&=2870263290336633159653783628,&\sum B_i&=29161990180063612726509530,\\
 \sum D_i&=22222613017487077887188106,&\sum C_i&=33758522707267538478.
\end{aligned}
\]
For the prices use every row $5401\le t\le6918$ in decreasing order. Take the integer square root of $\lfloor M^2 a_{t+345}\mathcal D_t/\mathcal C_t\rfloor$ for $\mathcal C_t>0$. This gives $1237$ positive prices with $\sum r_t=126399518224406105$ and $\sum tr_t=683526942754084418537$.

Use the integer sums $H_a,U_a,V_a$ in the proof of Lemma~\ref{lem:rescaled_factors_score_with_triple_density} with the five new inputs and offsets. The first sum runs through degree $5400+u_a$. The second rounds each reward down, and the third rounds each charge up. For each class in the prescribed order the differences $H_a+U_a-V_a$ are
\[
\begin{aligned}
 &8831138840322933289646682364,\qquad 981409749288016588858410,\\
 &784731714576897458962786890,\qquad 78354962429408911531891331,\\
 &-68575548323612526710692 .
\end{aligned}
\]
The three sums over classes give
\[
\begin{aligned}
 10^{28}P&\ge\sum_a(H_a+U_a-V_a)\\
 &=7691048655238939608373833398+2110604010936181336361827987\\
 &\quad-106514314644916880532153082\\
 &=9695138351530204064203508303,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:radial_signed_coefficients} with outward rounding, the second by the indicated integer sums, and the third by subtraction.
\end{proof}

\begin{definition}[Disjoint semiprime intervals]\label{def:disjoint_semiprime_intervals}
For $1\le l\le99$ put $b_l:=.5-l/1000$, $b_0:=.5$. Let $E_l(m)$ indicate $m=pq$ with primes $p<q$ and $b_l\le\log_m p<b_{l-1}$. Set $\mu_l:=\int_{b_l}^{b_{l-1}}\mathrm d y/(y(1-y))$.
\end{definition}
\begin{definition}[Rational masses]\label{def:semiprime_intervals_rational_masses}
For $0\le u\le99$ put $F(u):=2\sum_{d=0}^7 (u/500)^{2d+1}/(2d+1)$. Use $k_l:=10^{-12}\lfloor10^{12}(F(l)-F(l-1))\rfloor$ and $s_l:=\sum_{d=1}^l k_d$, with $s_0:=0$.
\end{definition}
\begin{lemma}[Mean on an interval]\label{lem:semiprime_intervals_mean_on_interval}
We have $0<k_l<\mu_l$ and $\sum_{x\le m<2x} E_l(m)\sim\mu_l x/\log x$.
\end{lemma}
\begin{proof}
An antiderivative of $1/(y(1-y))$ is $\log(y/(1-y))$. Expanding $\log((1+v)/(1-v))$ at $v=l/500$ and $v=(l-1)/500$ gives positive differences in every odd degree. The linear difference alone is $.004$. This proves the strict bounds after truncation and rounding.

For each prime $p$ in $[x^{b_l},x^{b_{l-1}})$ count primes $q$ in $[x/p,2x/p)$. Replacing $m$ by $x$ in the two cutoffs costs $O(x/(\log x)^2)$, since the affected primes lie between $x^b$ and $(2x)^b$ at an endpoint $b$ and their reciprocal sum is $O(1/\log x)$ by the prime number theorem. The upper endpoint $1/2$ imposes $p<q$ in the original count. The prime number theorem gives the inner count uniformly as $(1+o(1))x/(p\log(x/p))$. Partial summation over $p$ gives the integral with variable $y:=\log_x p$.
\end{proof}
\begin{definition}[Three degree limits]\label{def:semiprime_intervals_three_degree_limits}
For a pair starting in $\mathsf A$, use $c=3,2,1$ when the other class belongs to $\{\mathsf A,\mathsf B\}$, $\{\mathsf D\}$, $\{\mathsf R,\mathsf C\}$, respectively. Put $(d_1,d_2,d_3):=(14346,14427,14527)$.
\end{definition}
\begin{definition}[Bilinear parameters]\label{def:semiprime_intervals_bilinear_parameters}
For $0\le n\le124$ put $\theta:=(d_c+n)h+10^{-7}$, $\sigma:=l/1000+10^{-6}$. Take order $r:=c$ except that $r:=2$ for $c=3$ and $l\le55$. Set $\omega:=(w-.5)_+/2+10^{-6}$ and $\delta:=\theta-w+.00013$.
\end{definition}
\begin{definition}[Additional degrees]\label{def:semiprime_intervals_additional_degrees}
Let $n_l$ be the largest such integer $n$ satisfying \DHLdef{def:divisor_discrepancy_bilinear_ranges} at order $r$ for all three $c$ and $w\in\{.49999,.5,\theta\}$ with \DHLdef{def:semiprime_intervals_bilinear_parameters}.
\end{definition}
\begin{lemma}[Widths of the intervals]\label{lem:semiprime_interval_widths}
The $n_l$ are nonincreasing from $123$ to $2$, with $\sum_l n_l=8210$ and $\sum_l l n_l=295955$.
\end{lemma}
\begin{proof}
For $l=1,\ldots,99$ start at $124$ and decrease $n$ by one until all the indicated left sides are less than one. They are affine in $w$ on each side of $.5$, so the checks suffice on the entire interval. At the selected values the largest left sides over the applicable parameters for orders one, two and three, in the order of \DHLdef{def:divisor_discrepancy_bilinear_ranges}, are bounded above by
\[
 (.777284,.997768),\qquad (.999646,.999823),\qquad
 (.998505,.999768,.999982).
\]
The first $44$ values are $123$. For $45\le l\le55$ they are $299-4l$. The remaining values in order are
\[
\begin{gathered}
76,74,73,71,69,67,66,64,62,60,59,57,55,54,52,50,48,47,45,43,41,40,\\
38,36,35,33,31,29,28,26,24,22,21,19,17,15,14,12,10,9,7,5,3,2.
\end{gathered}
\]
Direct summation gives both integers.
\end{proof}
\begin{lemma}[Distribution for the extra degrees]\label{lem:semiprime_intervals_distribution_for_extra_degrees}
For degree sums through $d_c+n_l$ in \DHLdef{def:semiprime_intervals_three_degree_limits}, $E_l$ satisfies the estimate of \DHLdef{def:divisor_discrepancy_distribution} on the contributing moduli.
\end{lemma}
\begin{proof}
Take $n:=n_l$. For $w\ge.49999$ and $w\le\log_x Q\le\theta$ consider a contributing modulus $Q$. Its size is at most $W_0x^{(d_c+n)h}<x^\theta$ for large $x$. For $p\mid Q$ with $\lambda:=\log_x p>\delta$ write $F$ for the sum over both roots of physical sizes at least $\lambda$. We need $F+r\lambda\le\theta$.

The estimates in Lemmas~\ref{lem:rescaled_factors_dense_divisors_of_moduli} and~\ref{lem:radial_five_classes_of_moduli} apply with the increased total size. Indeed whenever the small factors in those proofs have total size at least $c\lambda$, the new bound is $F\le(d_c+n)h-c\lambda$. All other bounds there for these pairs are at most $.493$ for $c=1$, $.50765$ for $c=2$ and $.5243$ for $c=3$. Each is below the corresponding $\theta$. The small factor tests still apply since $\delta\ge.00013$. As $r\le c$, the required inequality follows. In particular
\[
 r\lambda\le\theta-F\le\theta-w+\log_x Q_{<p}\le\delta+\log_x Q_{<p},
\]
where the first step uses the bound just proved, the second uses $\log_x(Q/Q_{<p})\le F$ and $\log_x Q\ge w$, and the third uses the choice of $\delta$. Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives $Q\in D_r(x^\delta)$.

Split $[.49999,\theta]$ as in Lemma~\ref{lem:rescaled_factors_prime_matrix_for_two_classes}, using intervals of length at most $10^{-7}$ with left endpoint $w$ and $\epsilon:=10^{-6}$. We have $0<\omega<.015$, $0<\delta<.030$ and $\log_x Q\le1/2+2\omega-\epsilon$ on each interval. In \DHLdef{def:divisor_discrepancy_cuts_on_product} take two primes with $p<q$, $\eta:=.4$ and the two cuts of \DHLdef{def:disjoint_semiprime_intervals}. The smaller prime witnesses \DHLdef{def:divisor_discrepancy_large_subsum} with $v:=b_l>1/2-\sigma$. Apply Lemmas~\ref{lem:semiprime_interval_widths} and~\ref{lem:divisor_discrepancy_distribution_with_large_subsum}. Below $.49999$ apply \DLT{divisor_discrepancy_products_with_sharp_cuts} at order zero with the same $\epsilon$. The number of intervals is fixed.
\end{proof}
\begin{definition}[Split forms]\label{def:semiprime_intervals_split_forms}
Split \DHLdef{def:full_weight_prime_matrix} as in \DHLdef{def:radial_five_masses}. Put $m_\alpha:=m_{i,a}$ for $\alpha=(i,a)$. Define $H_{l,x}$ on rows above $e$ by replacing the prime indicator $\pi_i$ with $(k_l/\mu_l)E_l(n+h_i)$.
\end{definition}
\begin{lemma}[Joint upper bound]\label{lem:semiprime_intervals_joint_upper_bound}
On rows above $e$ one can take limits $H,H_l$ with $H+\sum_l H_l\le\operatorname{diag}(m_\alpha/z_i)$, keeping the full prime matrix of Lemma~\ref{lem:radial_five_class_projection}.
\end{lemma}
\begin{proof}
The least degree present is $5401-345=5056$, hence $z_i<.318$. On a prime and on every selected semiprime, each auxiliary sum of Lemma~\ref{lem:full_weight_ordinary_majorant} equals one. Indeed all prime factors of the detected argument exceed $x^{.4}$ for large $x$. The indicators are disjoint and $0<k_l/\mu_l<1$ by \DLT{semiprime_intervals_mean_on_interval}. After inserting the auxiliary sums, the total weighted square is bounded by the single ordinary square in that proof. Its limiting bound is diagonal on the split labels by Lemma~\ref{lem:radial_five_class_projection}. First take the sequence realizing $P$ for the full prime matrix as in \DLT{prime_pairings_limit_matrix}. Positivity and the ordinary bound give bounded entries of all the restricted forms. Pass to a common subsequence, then let the fixed auxiliary slack decrease to zero.
\end{proof}
\begin{lemma}[Semiprime entries]\label{lem:semiprime_interval_entries}
For pairs in \DLT{semiprime_intervals_distribution_for_extra_degrees} above row $e$, $(H_l)_{\alpha\beta}=k_l m_\alpha\mathbf1_{\alpha=\beta}$.
\end{lemma}
\begin{proof}
Expand the retained sums as in \DLT{prime_pairing}. The allowed classes at each prime are the same as for Lemma~\ref{lem:rescaled_factors_prime_matrix_for_two_classes}, and the coefficient bound is unchanged. \DLT{semiprime_intervals_distribution_for_extra_degrees} absorbs these weights and the normalizations. A fixed translation at the ends costs at most $x^{.530+o(1)}$ before normalization by counting the moduli with their divisor weights. All factors of a modulus have size at most $x^{.296}$ for large $x$, so every counted semiprime is a unit. \DLT{semiprime_intervals_mean_on_interval} gives $k_l$ times the prime mean up to relative error $o(1)$. The primitive local averages in \DLT{prime_pairing} are identical, and the diagonal in Lemma~\ref{lem:radial_five_class_projection} gives the assertion.
\end{proof}
\begin{definition}[Exterior projections]\label{def:semiprime_intervals_exterior_projections}
Use Gram vectors $V_{d,\alpha}$ for $H_d$ in separate real spaces, with $H_0:=H$ and $k_0:=1$. Write $C_{d,t}:=\sum_b\sum_{j\ge j_b(t)}V_{d,(j,b)}$ for $e<t\le K$. Write $C_d$ for the sum over all labels outside $J_K$.
\end{definition}
\begin{definition}[Coordinates of the projections]\label{def:semiprime_intervals_coordinates_of_projections}
For $\alpha=(i,a)$ in $J_K$ of row $s:=i-u_a>e$ let $f_\alpha:=\langle C_0,V_{0,\alpha}\rangle/\sqrt{m_\alpha}$. For $a=\mathsf A$ also set $g_{l,\alpha}:=\langle C_l,V_{l,\alpha}\rangle/\sqrt{k_l m_\alpha}$. Omit zero masses throughout.
\end{definition}
\begin{lemma}[Persistence of the projections]\label{lem:semiprime_intervals_persistence_of_projections}
Replacing $C_0$ by $C_{0,t}$ preserves $f_\alpha$ for $t\ge s$. Replacing $C_l$ by $C_{l,t}$ preserves $g_{l,\alpha}$ for $t\ge s-n_l$.
\end{lemma}
\begin{proof}
For primes this is the projection in Lemma~\ref{lem:radial_five_class_projection}. For $a=\mathsf A$, any omitted exterior label $(j,b)$ satisfies
\[
 i+j\le T+345+v_b+s-t\le d_c+n_l,
\]
where the first step uses $j<j_b(t)$ and $i=s+345$, and the second uses $T+345+v_b\le d_c$ and $s-t\le n_l$. Its entry vanishes by \DLT{semiprime_interval_entries}. The same lemma gives orthogonality of each inner $\mathsf A$ vector to every other inner vector of the same form, since $2K<T$ and $u_b\le v_b$. Its squared norm is $k_l m_\alpha$.
\end{proof}
\begin{definition}[Active coordinates]\label{def:semiprime_intervals_active_coordinates}
For $e<t\le K$ and $\alpha$ as in \DHLdef{def:semiprime_intervals_coordinates_of_projections}, take $g_{l,\alpha}$ in increasing $l$ for $a=\mathsf A$ and $t\ge s-n_l$. Append $f_\alpha$ if $t\ge s$. Denote this list by $x_{\alpha,t}$ with respective weights $k_l,1$.
\end{definition}
\begin{definition}[Quadratic cost]\label{def:semiprime_intervals_quadratic_cost}
For a list $x$ with weights $w_d$ put $R(x):=\sum_d\sqrt{w_d}x_d$, $S(x):=\sum_d w_d$ and $\Phi_i(x):=\sum_d x_d^2+z_iR(x)^2/(1-z_iS(x))$. Here $S(x)\le1+s_{99}<1.41$.
\end{definition}
\begin{lemma}[Cost of a prefix]\label{lem:semiprime_intervals_cost_of_prefix}
We have $\sum_\alpha\Phi_i(x_{\alpha,t})\le\sum_b\sum_{j\ge j_b(t)}m_{j,b}/z_j$.
\end{lemma}
\begin{proof}
For arbitrary real $y_\alpha$ add $\sum_\alpha y_\alpha V_{d,\alpha}/\sqrt{m_\alpha}$ to $C_{d,t}$ in each space, using the same coefficients in all spaces. Apply \DLT{semiprime_intervals_joint_upper_bound}. Project onto the normalized active vectors in each space. They are orthonormal and orthogonal to the other inner vectors there by Lemmas~\ref{lem:radial_five_class_projection} and~\ref{lem:semiprime_intervals_persistence_of_projections}. With $x:=x_{\alpha,t}$ the resulting inequality is
\[
 \sum_\alpha (\sum_d x_d^2+2y_\alpha R(x)-(1/z_i-S(x))y_\alpha^2)
 \le\sum_b\sum_{j\ge j_b(t)}m_{j,b}/z_j.
\]
Indeed Bessel's inequality retains the squares $(x_d+\sqrt{w_d}y_\alpha)^2$ by \DLT{semiprime_intervals_persistence_of_projections}, while the diagonal bound charges $y_\alpha^2/z_i$ on the inner labels. The exterior and inner supports are disjoint. Take $y_\alpha:=z_iR(x)/(1-z_iS(x))$, which is defined since $z_i<.318$.
\end{proof}
\begin{definition}[Effective price]\label{def:semiprime_intervals_effective_price}
For $\alpha=(i,\mathsf A)$ with $e<s\le K$ and $q_s>0$ put $D_l:=1-z_i/(1-z_i s_l)$ for $0\le l\le99$, $Q_l:=q_{\max(e+1,s-n_l)}$ and $U_\alpha:=D_{99}/q_s+\sum_{l=1}^{99}(D_{l-1}-D_l)/Q_l$.
\end{definition}
\begin{lemma}[Weighted cost]\label{lem:semiprime_intervals_weighted_cost}
For these labels $\sum_{t=e+1}^K(q_t-q_{t+1})\Phi_i(x_{\alpha,t})\ge f_\alpha^2/U_\alpha$.
\end{lemma}
\begin{proof}
Suppress $\alpha$. Put $R_l:=\sum_{d=1}^l\sqrt{k_d}g_d$, $B_l:=1-z_i s_l$ and $T_l:=z_iR_l/B_l$, including $R_0=T_0:=0$. Define
\[
 b_l':=\sqrt{B_{l-1}/B_l}(g_l+\sqrt{k_l}T_{l-1}),\qquad
 b_*':=(f+T_{99})/\sqrt{D_{99}}.
\]
For $x^{(l)}:=(g_1,\ldots,g_l)$, direct expansion gives
\[
\begin{aligned}
 \Phi_i(x^{(l)})-\Phi_i(x^{(l-1)})&=(b_l')^2,\\
 T_l-T_{l-1}&=\sqrt{D_{l-1}-D_l}\,b_l',\\
 \Phi_i(x^{(99)},f)-\Phi_i(x^{(99)})&=(b_*')^2.
\end{aligned}
\]
The first identity uses $B_l=B_{l-1}-z_i k_l$, the second uses $D_{l-1}-D_l=z_i^2 k_l/(B_l B_{l-1})$, and the third is the first with appended weight one and $(B_{99}-z_i)/B_{99}=D_{99}$. All denominators are positive by \DHLdef{def:semiprime_intervals_quadratic_cost}.

By \DLT{semiprime_interval_widths} the lists are prefixes of one fixed list. In the weighted sum each $(b_l')^2$ first appears at $\max(e+1,s-n_l)$, and $(b_*')^2$ first appears at $s$. Thus the sum is $\sum_l Q_l(b_l')^2+q_s(b_*')^2$ by telescoping. We have
\[
 f=\sqrt{D_{99}}\,b_*'-\sum_{l=1}^{99}\sqrt{D_{l-1}-D_l}\,b_l'
\]
by telescoping the second identity. Weighted Cauchy--Schwarz gives the claim since $Q_l\ge q_s>0$.
\end{proof}
\begin{definition}[Additional reward]\label{def:semiprime_intervals_additional_reward}
For the labels of \DHLdef{def:semiprime_intervals_effective_price} put $\rho_i:=1/(1+U_\alpha)-q_s/(a_i+q_s)$. Use $\rho_i:=0$ for all other degrees.
\end{definition}
\begin{lemma}[Restoration on the first class]\label{lem:semiprime_intervals_restoration_on_first_class}
We have $\rho_i\ge0$ and $P\ge\sum_{i,a}m_{i,a}h_{i,a}+\sum_i m_{i,\mathsf A}\rho_i$.
\end{lemma}
\begin{proof}
In \DHLdef{def:semiprime_intervals_effective_price} we have $U_\alpha\le D_0/q_s=a_i/q_s$ by $Q_l\ge q_s$ and telescoping. This proves nonnegativity. Multiply \DLT{semiprime_intervals_cost_of_prefix} by $q_t-q_{t+1}$ and sum. The right side is precisely the exterior cost in Lemma~\ref{lem:radial_five_class_projection}. For a label outside $\mathsf A$ the left side contributes $q_s f_\alpha^2/a_i$, since only the prime coordinate occurs. On $\mathsf A$ with $q_s>0$ take the lower bound of \DLT{semiprime_intervals_weighted_cost}. For $q_s=0$ retain zero.

Project the full prime sum onto $J_K$ as in Lemma~\ref{lem:rescaled_factors_asymmetric_projection}. The rows through $e$ still give their full masses. For each later inner label in $\mathsf A$ with $q_s>0$ use
\[
 (\sqrt{m_\alpha}+f_\alpha)^2+f_\alpha^2/U_\alpha\ge m_\alpha/(1+U_\alpha)
\]
by completing the square. All other labels keep their previous coefficients. Subtracting the same exterior cost gives the result.
\end{proof}
\begin{lemma}[Prime score with semiprime restoration]\label{lem:semiprime_restoration_prime_score}
For every fixed admissible $36$-tuple, \DHLdef{def:radial_modified_profile} gives $P>.96972174284037192277$.
\end{lemma}
\begin{proof}
Use the integer prices in \DHLdef{def:radial_five_class_prices} and put $W_s:=\lfloor A_{s+345}\rho_{s+345}\rfloor$ for $5400<s\le6918$. All inputs are rational. Compute $10^{12}k_l$ by flooring after subtracting the two eight-term sums. The cumulative integers $10^{12}s_l$ at $l=44,55,99$ are $176456437319$, $220893831552$, $401300170760$.

For each positive price form $D_l$ at $i=s+345$, add the $99$ consecutive differences divided by the indicated prices to $D_{99}/q_s$, and round down only after multiplying the reward difference by $A_i$. Of the $1518$ integers $W_s$, $1169$ are positive. The partial sums through $s=5900,6200,6400,6600,6918$ are respectively
\[
\begin{gathered}
 7025489302178725817347,\qquad 367914501788214453277865,\\
 1273084076143044241954867,\qquad 2042131947327637777114673,\\
 2079076873515163538391314.
\end{gathered}
\]
For this same profile and these prices,
\[
\begin{aligned}
 10^{28}P&\ge10^{28}\sum_{i,a}m_{i,a}h_{i,a}+10^{28}\sum_i m_{i,\mathsf A}\rho_i\\
 &\ge9695138351530204064203508303+10^{28}\sum_i m_{i,\mathsf A}\rho_i\\
 &\ge9695138351530204064203508303+\sum_s W_s\\
 &=9697217428403719227741899617,
\end{aligned}
\]
where the first step follows from \DLT{semiprime_intervals_restoration_on_first_class}, the second uses the rounded sum for the original coefficients in the proof of Lemma~\ref{lem:radial_prime_score_for_modified_profile}, the third uses Lemma~\ref{lem:radial_bounds_for_split_masses} and $\rho_i\ge0$, and the fourth is integer addition.
\end{proof}

\begin{definition}[Two exceptional sets]\label{def:two_exceptional_sets}
Put $v:=.405$. For $j=4,5$ let $E^{(j)}$ indicate squarefree $m$ with exactly $j$ prime factors, all in $(m^{.19},m^v)$, and no divisor in $[m^v,m^{1-v}]$. Put $A:=6E^{(4)}+36E^{(5)}$ and $F:=\mathbf1_{\mathbb P}+A$.
\end{definition}
\begin{definition}[Two divisor sums]\label{def:exceptional_sets_two_divisor_sums}
Put $U(m):=\sum_{d\mid m,\ d<m^{1-v}}\mu(d)$. For positive integers with $du_1u_2u_3=m$, $u_i<m^v$ and $u_i u_j>m^{1-v}$ for $i\ne j$, put $V(m):=\frac13\sum (\mu*\mu*\mu)(d)$ over all such ordered tuples.
\end{definition}
\begin{lemma}[Divisor identity off the central interval]\label{lem:exterior_interval_divisor_identity}
For squarefree $m>1$ with no divisor in $[m^v,m^{1-v}]$, we have $U(m)+V(m)=F(m)$.
\end{lemma}
\begin{proof}
If a prime exceeds $m^{1-v}$, then $U$ sums $\mu$ over all divisors of the complementary factor. This gives the prime indicator. The three slots of $V$ cannot contain that prime or fit in its complement, so $V=0$.

If a prime $p\mid m$ has $\log_m p\le 1-2v$, adjoining it to any divisor of $m/p$ cannot change the side of the excluded interval. Otherwise the logarithmic increase would exceed $1-2v$. For $U$ write $du=m$. The two placements of $p$ have opposite signs. For $V$ expand $d$ into three ordered slots of weight $\mu$. The three placements in these slots cancel the three in the $u_i$, since each cut is unchanged. Here $F=0$ by the lower cutoff $.19=1-2v$.

It remains to take all prime logarithms in $(.19,v)$ in base $m$. There are three to five primes. In $V$ the product of the three free slots exceeds $m^{3(1-v)/2}$ by the pair tests. Thus $d=1$ since $1-3(1-v)/2<.19$. Each unordered partition into three allowed slots contributes $6/3=2$. For three primes only the singletons give such a partition, and $U=1-3=-2$.

For four primes write their logarithms as $a\le b\le c\le d'$. We have $b+c<v$, since otherwise $b+c>1-v$ would give $d'>(1-v)/2$ and $a+d'>.19+(1-v)/2>v$, a contradiction. Hence precisely the three pairs among $a,b,c$ are below $v$, by complementation. Thus $U=1-4+3=0$. Each of the three pairs can form one slot with the two remaining primes in separate slots. This gives $V=6$.

For five primes no pair can be above $1-v$, since its complement has size above $3(.19)>v$ in logarithms. Thus all pairs are below $v$ and all triples above $1-v$. We have $U=1-5+10=6$ and $V=2\cdot5\cdot3=30$ by choosing a singleton and a matching of the other four. These values give $F$ in every case.
\end{proof}
\begin{definition}[Parameters for nine more degrees]\label{def:exceptional_sets_parameters_for_nine_more_degrees}
Use \DHLdef{def:semiprime_intervals_bilinear_parameters} with $n:=9$, $r:=c$, $\sigma:=.095001$, $\epsilon:=10^{-6}$ and $.49999\le w\le\theta$. Write $\widehat\omega:=\max(\omega,.0093)$ and $\sigma_3:=.0949$.
\end{definition}
\begin{lemma}[Ranges for the three classes of pairs]\label{lem:exceptional_sets_ranges_for_three_classes_of_pairs}
\DHLdef{def:divisor_discrepancy_bilinear_ranges} holds at order $c$. The parameters $\widehat\omega,\delta,\sigma_3$ meet the numerical conditions of \DHLdef{def:three_factor_support_range}.
\end{lemma}
\begin{proof}
At orders $1,2,3$ the upper endpoints $\theta$ are $.5186866234375$, $.52161338125$ and $.5252266625$. Evaluate the affine expressions at $.49999,.5,\theta$. In \DHLdef{def:divisor_discrepancy_bilinear_ranges} the resulting upper bounds in order are
\[
 (.637234,.981548),\quad (.736743,.987315),\quad
 (.911352,.987572,.999920).
\]
For the smooth estimates take the maximum over the two choices $\omega,.0093$ at each endpoint. We get
\[
\begin{aligned}
 4(.096)+28\widehat\omega+8\delta&<.848,\\
 1/18+28\widehat\omega/9+2\delta/9&<.09483,\\
 1/2+56\widehat\omega+4\delta&<1.207.
\end{aligned}
\]
The last expression is below $15\sigma_3$, and $108\widehat\omega\ge1.0044$. We also have $\delta<.026$, $\widehat\omega<.013$. These endpoint bounds suffice since each expression is affine on either side of $.5$ before taking the maximum.
\end{proof}
\begin{lemma}[Free variables with a small prime exclusion]\label{lem:free_variables_excluding_small_primes}
On $[x,2x)$ the functions $\mu^2 ZU$ and $\mu^2 ZV$ belong to $\mathcal E_c$ of \DHLdef{def:exceptional_sets_parameters_for_nine_more_degrees}, with $Z$ from \DHLdef{def:factor_support_small_prime_threshold}.
\end{lemma}
\begin{proof}
First insert $\Gamma$ from \DHLdef{def:factor_support_truncated_exclusion} in place of $\mu^2 Z$. Work at order one with $\widehat\omega$ and the same $\delta$. This contains the required moduli since \DHLdef{def:divisor_discrepancy_dense_divisors} at order $c$ gives the order-one divisor. Even the enlarged upper limit on the moduli is below $x^{.526}$.

For each $b$ with $\gamma(b)\ne0$ we have $b\le Y^{2K}=x^{o(1)}$. Enforce $b\mid m$ as in Lemma~\ref{lem:free_factor_exclusion} by expanding $1-\prod_{r}\mathbf1_{p\nmid r}$ at each $p\mid b$, with $r$ running over $d$ and the free slots. This imposes $b_0\mid d$ and $b_i\mid u_i$ with least common multiple $b$, using one free slot for $U$. Write $u_i=b_i u_i'$ and group at $D:=d\prod_i b_i$. Since $b\mid D$, the total absolute coefficient at $D$ is $O(\tau(D)^C)$ for a fixed $C$, including the threefold convolution in $V$.

Use the smooth partition in the proof of \DLT{divisor_discrepancy_products_with_sharp_cuts} on each $u_i'$ with logarithmic width $h':=\ell^{-B}$. On each box and at each $D$ keep the terms whose tests hold throughout, including the interval cut on $m$. Bound the variation by the same partition with unsigned coefficients for the terms meeting both sides of a test. The scale of $D$ is comparable to $x$ divided by the product of the free scales. For $U$ the free scale $N$ is at least $x^{.405-o(1)}$. For $N\le x^{1/2}$ apply Lemma~\ref{lem:single_smooth_factor_estimate} with $s:=.096$ by Lemma~\ref{lem:exceptional_sets_ranges_for_three_classes_of_pairs}.

For $N>x^{1/2}$ use the long range proof of Lemma~\ref{lem:free_integer_factor_support}. In \DHLdef{def:factor_support_divisor_of_modulus} we now have $r\ge x^{.334}$. \DLT{factor_support_reciprocal_sums} uses only the factorization, coherence and $Q\ge x^{.499}$ there. With $Q\le x^{.526}$ we have $H\le x^{.027}$ and $S\ge x^{.139}$. The two squared terms in that proof are at most $x^{-.085}$ and $O(x^{-.0725})$, respectively, by $2(.027)-.139=-.085$ and $.0035+7(.526)/2-1-3/4-.334/2=-.0725$.

For $V$ we have $N_i\ge x^{.19-o(1)}$, $N_i\ll x^{.405}$ and $N_iN_j\ge x^{.595-o(1)}$ on every relevant box. These follow by dividing a pair bound by the upper cutoff, using that cutoff directly, and using the pair test, respectively. As $2\sigma_3=.1898$ and $1/2+\sigma_3=.5949$, \DLT{factor_support_three_smooth_factors} applies. The stricter numerical inequality $1/18+28\widehat\omega/9+2\delta/9<\sigma_3$ also holds by Lemma~\ref{lem:exceptional_sets_ranges_for_three_classes_of_pairs}.

In all cases apply \DLT{divisor_weight_discrepancy} at order one. There are $\ell^{O_B(1)}$ boxes. The unsigned mass at a varying cut is $O((h'x+x^{.82})\ell^{O(1)})$. Indeed fix all factors but one free variable with nonzero exponent in the comparison. Their product $a$ is at most $O(x^{.82})$, and there are $O(1+h'x/a)$ choices left. The divisor moments of \DLT{divisor_discrepancy_convolution} absorb all grouped coefficients. Constant cuts are exact. \DLT{divisor_discrepancy_positive_majorants} now removes the boundary terms by choosing $B$ large before choosing the savings on the boxes.

Finally $|U|+|V|\ll\tau^C$ for a fixed $C$. Lemmas~\ref{lem:factor_support_local_exclusion_error} and~\ref{lem:factor_support_removing_repeated_factors} permit replacement of $\Gamma$ by $\mu^2 Z$ on every unit class and on the unit average. Their class counts hold on $[x,2x)$ with $X=x$ since they use only the upper endpoint $2X$ and interval length at most $X$. Sum with the divisor weights as in \DLT{factor_support_exclusion_in_shift_sum}.
\end{proof}
\begin{definition}[Divisor in the middle interval]\label{def:exceptional_sets_divisor_in_middle_interval}
Let $J(m)$ indicate a divisor in $[m^v,m^{1/2}]$. On squarefree $m$ with $Z(m)=1$ list the primes $t_i\ge m^{.01}$ in increasing order and write $b$ for the product of the remaining primes. Put $s_D:=\sum_{i\in D}\log_m t_i$ and $w_b:=\log_m b$.
\end{definition}
\begin{lemma}[Removing the middle interval]\label{lem:exceptional_sets_removing_middle_interval}
On $[x,2x)$ both $J\mu^2 ZU$ and $J\mu^2 ZV$ belong to $\mathcal E_c$ at the same parameters.
\end{lemma}
\begin{proof}
We have $J=1$ precisely when some $s_D\in[v-w_b,1/2]$. Necessity follows by stripping off the primes of $b$ from a witnessing divisor. For sufficiency take the first such $D$ in a fixed order. If $s_D\ge v$ use those primes alone. Otherwise multiply them by the shortest increasing prefix of primes of $b$ reaching logarithm $v$. The result has logarithm below $v+.01<1/2$. Write $b=b_-p b_+$ with $p$ the last prime used. The two tests are
\[
 s_D+\log_m b_-<v,\qquad v\le s_D+\log_m(b_-p).
\]
The primes of $b_-$ precede $p$ and those of $b_+$ follow it.

Write $m=du$ in $U$. Expand $U$ into two ordered slots and $V$ into six by expanding $\mu*\mu*\mu$. Assign each $t_i$ and, when present, $p$ to one slot. Factor $b$ in the first case, or each of $b_-,b_+$ in the second case, over the same slots, allowing units. This represents each factorization exactly once since $m$ is squarefree. A slot carrying $\mu$ gives a minus sign per assigned prime and the M\"obius weight on each of its remaining factors. The number of assignments is bounded since there are at most $100$ primes $t_i$.

Use \DHLdef{def:factor_support_intervals_for_factors} with $X=x$ and $\eta=.01$. Record the extreme prime intervals of each nonunit small factor. Besides individual restrictions, the tests are monomial comparisons on the constituent factors and the $t_i$, together with comparisons of the recorded extreme primes to $p$ or $m^{.01}$. This includes the first choice of $D$ and both prefix tests. On each whole box temporarily drop squarefreeness of the product, extending the weights by the separate slot formulas. Before the joint cuts the sums are convolutions. The chosen group has scale between $x^{.405-o(1)}$ and $x^{1/2+o(1)}$, since the box meets the tests. As in \DLT{divisor_discrepancy_distribution_with_large_subsum} reduce the scale to $x^{1/2}$ if needed, since the actual product is at most $2x$ up to a factor tending to one. The group contains an interval of primes, either a $t_i$ in the first case or $p>Y$ in the second. Thus it has property $S$ by \DLT{factor_support_prime_at_crossing}, with the same conclusion for unsigned weights.

Apply Lemmas~\ref{lem:exceptional_sets_ranges_for_three_classes_of_pairs}, \ref{lem:divisor_discrepancy_bilinear_estimate} and~\ref{lem:divisor_weight_discrepancy} with $1/2-\sigma=.404999$. The cost of repeated primes is negligible by \DLT{factor_support_removing_repeated_factors}, since all nonunit factors have primes above $Y$ and the multiplicity is divisor bounded. Bound the unsigned mass at the varying cuts by \DLT{factor_support_boundary_boxes}. Its proof applies also without a crossing prime, omitting its comparisons. In particular any varying cut uses a factor of size at least $Y$ after extracting the recorded prime if needed. \DLT{divisor_discrepancy_positive_majorants} absorbs the resulting $O(x(\ell^{-B}+1/Y)\ell^{O(1)})$ after taking the logarithmic width $\ell^{-B}$ sufficiently small. Sum the box estimates as in \DLT{factor_support_removal_of_enlarged_selection}.
\end{proof}
\begin{lemma}[Nine further degrees for the corrected weight]\label{lem:corrected_weight_additional_degrees}
For degree sums through $d_c+9$ in \DHLdef{def:semiprime_intervals_three_degree_limits}, $F$ satisfies the estimate of \DHLdef{def:divisor_discrepancy_distribution} on the contributing moduli.
\end{lemma}
\begin{proof}
On $[x,2x)$ for large $x$ we have
\[
 F=(1-J)\mu^2 Z(U+V).
\]
Indeed $F$ is supported on squarefree integers with all prime factors above $Y$ and $J=0$. A divisor above $m^{1/2}$ in the excluded interval has its complement in the lower half. Lemma~\ref{lem:exterior_interval_divisor_identity} therefore gives the identity. Apply Lemmas~\ref{lem:free_variables_excluding_small_primes} and~\ref{lem:exceptional_sets_removing_middle_interval} on each interval of the proof of \DLT{semiprime_intervals_distribution_for_extra_degrees}. The modulus argument there uses only $n$, $r\le c$, and the small-factor tests with $\delta\ge.00013$. It applies for $n=9$ and $r=c$ since the total bound is now $(d_c+9)h$ and each of the fixed large-factor bounds is still below $\theta$. Below $.49999$ apply \DLT{divisor_discrepancy_products_with_sharp_cuts} at order zero, counting primes and each of the two strictly ordered prime products separately. All divisor tests for these products are fixed monomial comparisons.
\end{proof}
\begin{definition}[Mass of the correction]\label{def:exceptional_sets_mass_of_correction}
Write $\mu_j'$ for the integral of $\mathrm d t_1\cdots\mathrm d t_{j-1}/\prod_{k=1}^j t_k$ on $t_1<\cdots<t_j$, $\sum_k t_k=1$, with the restrictions of $E^{(j)}$ on the logarithms. Set $\kappa:=36\mu_4'+1296\mu_5'$.
\end{definition}
\begin{lemma}[Second moment of the correction]\label{lem:exceptional_sets_second_moment_of_correction}
We have $\sum_{x\le m<2x}A(m)^2=(\kappa+o(1))x/\log x$ and $\kappa<.003021$.
\end{lemma}
\begin{proof}
Fix the first $j-1$ primes with product $a$. For their logarithms in base $x$ away from the boundaries, the last prime runs through $[x/a,2x/a)$ or there is no contribution. On the accepted region its count is $(1+o(1))x/(a\log(x/a))$ uniformly, since the last prime has exponent bounded away from zero. Replacing base $m$ by $x$ and the last logarithm by $1-\log_x a$ costs $O(1/\log x)$ in each cut. For fixed small boundary width, partial summation in each of the first $j-1$ primes gives the product of the measures $\mathrm d t_k/t_k$ for the reciprocal weights, first on rectangles and then on the region by upper and lower sums. The same prime count bounds the strips around the boundaries. Letting the width decrease to zero removes these strips since the boundaries lie in finitely many hyperplanes. The two sets are disjoint, giving the second moment.

For $j=4$ the three numbers $v-t_i-t_k$ for $1\le i<k\le3$ are positive by Lemma~\ref{lem:exterior_interval_divisor_identity}. Their sum is at most $3v-2(1-v)=.025$ since $t_4<v$. The absolute determinant is two and ordering takes one sixth of the simplex. Also $t_4\ge1-3v/2=.3925$ by adding the three pair bounds. Hence
\[
 \mu_4'\le\frac{.025^3}{72(.19)^3(.3925)}.
\]
For $j=5$ put $y_i:=t_{i+1}-t_i$. Solving the sum constraint gives $5t_1=1-4y_1-3y_2-2y_3-y_4$. The Jacobian for $t_1,\ldots,t_4$ in the gap variables has absolute value $1/5$. Since $t_4+t_5<v$, we have $2y_1+4y_2+6y_3+3y_4<.025$. Scaling the four axes of this simplex gives
\[
 \mu_5'\le\frac{.025^4}{5\cdot24\cdot144(.19)^5}.
\]
Substitution gives $\kappa<.003020267$.
\end{proof}
\begin{definition}[Vectors on the two exceptional sets]\label{def:vectors_on_two_exceptional_sets}
Use \DHLdef{def:semiprime_intervals_split_forms} with indicators $E^{(4)},E^{(5)}$ at the detected shift. Denote Gram vectors of their limits by $W_{4,\alpha},W_{5,\alpha}$. Put $W_\alpha:=(W_{4,\alpha},W_{5,\alpha})$ and $Z_\alpha':=(6W_{4,\alpha},36W_{5,\alpha})$.
\end{definition}
\begin{lemma}[Norms on the exceptional sets]\label{lem:norms_on_exceptional_sets}
The Gram matrix of $W_\alpha$ is at most $\operatorname{diag}(m_\alpha/.19)$. On inner $\mathsf A$ labels above row $e$, that of $Z_\alpha'$ is $\operatorname{diag}(\kappa m_\alpha)$.
\end{lemma}
\begin{proof}
Use level $.19-\epsilon$ throughout the ordinary square in Lemma~\ref{lem:full_weight_ordinary_majorant}. Every detected factor exceeds this level in logarithms for large $x$. The sum of a retained and an auxiliary exponent is at most $.296+.19=.486$. As in \DLT{semiprime_intervals_joint_upper_bound}, disjointness gives the first assertion on passing to a further common subsequence and letting $\epsilon$ decrease to zero.

For two inner $\mathsf A$ labels the degree sum is at most $2(6918+345)=14526$. Use the order-three ranges of Lemma~\ref{lem:radial_five_class_projection} with \DLT{divisor_discrepancy_products_with_sharp_cuts} on the two strictly increasing lists of primes, taking $\eta:=.18$ and imposing all the cuts. Each prime in a contributing modulus outside $W_0$ has exponent at most $.1705$ by \DHLdef{def:prime_profile_cells_and_grades}. The products counted are therefore units. The diagonal calculation of \DLT{semiprime_interval_entries} gives the second assertion using the mean of Lemma~\ref{lem:exceptional_sets_second_moment_of_correction} for $A^2$.
\end{proof}
\begin{definition}[The next nine rows]\label{def:exceptional_sets_additional_rows}
For $e<t\le K$ put $t':=\min(K,t+9)$. Let $M_t$ contain the exterior labels $(j,b)$ with $j_b(t')\le j<j_b(t)$. For inner $\alpha=(i,\mathsf A)$ of row $t<s\le t'$ put $e_{\alpha,t}:=\langle C_{0,t},V_{0,\alpha}\rangle/\sqrt{m_\alpha}-f_\alpha$.
\end{definition}
\begin{lemma}[Cost on nine rows]\label{lem:exceptional_sets_cost_on_nine_rows}
For each $t$, $\sum_\alpha e_{\alpha,t}^2\le(\kappa/.19)\sum_{\beta\in M_t}m_\beta$ on the labels of \DHLdef{def:exceptional_sets_additional_rows}.
\end{lemma}
\begin{proof}
For $\beta=(j,b)\in M_t$ we have $i+j\le T+345+v_b+s-t\le d_c+9$, by the upper cutoff on $j$ and the offsets of \DHLdef{def:radial_five_masses}, respectively. We have
\[
 \langle V_{0,\alpha},V_{0,\beta}\rangle+\langle Z_\alpha',W_\beta\rangle=0.
\]
Indeed the combined indicator at the detected shift is $F$. \DLT{corrected_weight_additional_degrees} controls the expansion exactly as in \DLT{semiprime_interval_entries}. Its mean is a constant times the prime mean up to relative error $o(1)$ by the two individual integrals in Lemma~\ref{lem:exceptional_sets_second_moment_of_correction}. All arguments counted are units by the same exponent bound as in \DLT{norms_on_exceptional_sets}. The diagonal is zero since one label is inner and the other exterior.

By \DLT{semiprime_intervals_persistence_of_projections} at $t'$ we may compute $f_\alpha$ with $C_{0,t'}$. Subtraction therefore gives
\[
 e_{\alpha,t}=\langle Z_\alpha',\sum_{\beta\in M_t} W_\beta\rangle/\sqrt{m_\alpha}.
\]
The vector on the right paired with $Z_\alpha'$ is common to all nine rows. Apply Bessel's inequality to the normalized $Z_\alpha'$ using \DLT{norms_on_exceptional_sets}, then use its bound for the squared norm of the common vector. Zero masses may be omitted by the same lemma.
\end{proof}
\begin{definition}[Shifted prices]\label{def:exceptional_sets_shifted_prices}
Use \DHLdef{def:radial_five_class_prices}. For $s>e$ put $q_s^-:=q_{\max(e+1,s-9)}$, $p_s:=(2q_s+23q_s^-)/25$ and $c_s:=.273(q_s^--q_s)$. Keep the extension $q_s:=0$ above $K$.
\end{definition}
\begin{definition}[Revised coefficient]\label{def:exceptional_sets_coefficient}
For $\alpha=(i,\mathsf A)$ with $e<s\le K$ and $p_s>0$, use $D_l,Q_l$ of \DHLdef{def:semiprime_intervals_effective_price} through $l=95$ and put $U_i':=D_{95}/p_s+\sum_{l=1}^{95}(D_{l-1}-D_l)/Q_l$. Set $r_i':=1/(1+U_i')-h_{i,\mathsf A}$ here and zero elsewhere.
\end{definition}
\begin{lemma}[Joint projection]\label{lem:exceptional_sets_joint_projection}
In \DLT{semiprime_intervals_restoration_on_first_class} we may use $r_i'$ for $\rho_i$ if we also subtract $\sum_{(j,b)\notin J_K}m_{j,b}c_{T+1+v_b-j}$.
\end{lemma}
\begin{proof}
Keep the first $95$ semiprime coordinates. Since $n_{95}=9$, these are all present for an $\mathsf A$ label when $t\ge s-9$. Also $s_{95}=.384674338392$ by \DHLdef{def:semiprime_intervals_rational_masses}. At $i\ge5746$ we have $z_i\le.292380859375$, hence $D_{95}>.67$.

In the projection of \DLT{semiprime_intervals_cost_of_prefix} add the normalized prime vectors of the $\mathsf A$ labels with $t<s\le t'$. They are orthogonal to the other inner prime vectors by Lemma~\ref{lem:radial_five_class_projection}. Their exterior projections are $f_\alpha+e_{\alpha,t}$. The maximization in that proof still applies to these longer lists. With $T_{95}$ as in \DLT{semiprime_intervals_weighted_cost}, the new final square satisfies
\[
 \frac{(f_\alpha+T_{95}+e_{\alpha,t})^2}{D_{95}}
 \ge \frac{23(f_\alpha+T_{95})^2}{25D_{95}}
       -\frac{23 e_{\alpha,t}^2}{2D_{95}}
\]
by completing the square. Since $23(.003021)/(2(.67)(.19))<.273$, Lemma~\ref{lem:exceptional_sets_cost_on_nine_rows} bounds the total error by $.273\sum_{\beta\in M_t}m_\beta$. For $t\ge s$ keep the entire square without an error.

Multiply by $q_t-q_{t+1}$ and sum. The final square with $f_\alpha$ has weight $q_s+23(q_s^--q_s)/25=p_s$. The earlier squares keep weights $Q_l\ge q_s^-$. Thus the telescoping and weighted Cauchy--Schwarz in \DLT{semiprime_intervals_weighted_cost} give $f_\alpha^2/U_i'$ when $p_s>0$, including the case $q_s=0$. Each exterior label with $k:=T+1+v_b-j\le K$ occurs in $M_t$ exactly for $\max(e+1,k-9)\le t<k$, so the extra cost is $m_{j,b}c_k$. For $k>K$ that cost vanishes since $q_{K-9}=0$ by the price count in Lemma~\ref{lem:radial_prime_score_for_modified_profile}. Complete the inner prime squares as in \DLT{semiprime_intervals_restoration_on_first_class} to obtain the assertion.
\end{proof}
\begin{definition}[Two integer sums]\label{def:exceptional_sets_two_integer_sums}
For $e<t\le K$ put $W_t':=\lfloor A_{t+345}r_{t+345}'\rfloor$ and $X_t':=\lceil c_t\sum_b Z_{j_b(t),b}\rceil$ using \DHLdef{def:radial_coefficient_inputs}.
\end{definition}
\begin{lemma}[Prime score with the two exceptional sets]\label{lem:prime_score_with_two_exceptional_sets}
For every fixed admissible $36$-tuple, \DHLdef{def:radial_modified_profile} gives $P>.97055348646897545599$.
\end{lemma}
\begin{proof}
The additional inner reward is nonnegative since $Q_l\ge p_s\ge q_s$ gives $U_i'\le a_i/p_s$ by telescoping. Only the first class gains an inner reward. For an exterior label write $k:=T+1+v_b-j$. Its total charge per unit mass is
\[
 (1/z_j-.273)q_k+.273q_k^-.
\]
Both multipliers are positive. The charge is nondecreasing in the class order since $v_b$ is nonincreasing and both price lists are nonincreasing in $k$. All inner coefficients are nonnegative and the inner classes come first at any given degree. Consequently the proof of Lemma~\ref{lem:radial_signed_coefficients} applies to the combined coefficients in Lemma~\ref{lem:exceptional_sets_joint_projection}. In particular the old rounded sum can be used with the two changes of \DHLdef{def:exceptional_sets_two_integer_sums} after the mass substitution.

For each of the $1518$ rows take the two prices at $t$ and $\max(5401,t-9)$. When $p_t>0$ form $D_l$ at $i=t+345$ from the cumulative integers $10^{12}s_l$, divide the $95$ consecutive differences by $Q_l$ and add $D_{95}/p_t$. Compute $W_t'$ with a single floor after taking the difference of rewards. Use a single ceiling for all five exterior classes combined. Through $t=6000,6300,6600$ the partial sums of $W_t'$ are
\[
\begin{gathered}
 154408345780622855447459,\quad 3573005655182538539368509,\\
 10310676694925796196688732.
\end{gathered}
\]
The corresponding sums of $X_t'$ are
\[
\begin{gathered}
 10316056326145233506768,\quad 206657578066169974567990,\\
 606518724627093177158739.
\end{gathered}
\]
There are $1178$ positive rewards and $1064$ positive costs after rounding. We obtain
\[
\begin{aligned}
 10^{28}P&\ge9695138351530204064203508303+\sum_t W_t'-\sum_t X_t'\\
 &=9695138351530204064203508303+11053137583088230427132448\\
 &\quad-656624423537734723874893\\
 &=9705534864689754559906765858,
\end{aligned}
\]
where the first step uses the preceding mass substitution with the integer bound in Lemma~\ref{lem:radial_prime_score_for_modified_profile}, the second sums through $t=6918$, and the third is integer arithmetic.
\end{proof}

\subsection{A mixed comparison with three classes on each side}\label{subsec:mixed_comparison}

\begin{definition}[Profile]\label{def:mixed_comparison_profile}
In \DHLdef{def:prime_profile} replace the heights by $H_{36\mathrm m}$ with the convention of \DHLdef{def:prime_profile_heights}. Use $I,d_i,G,B,P,L$ for this choice. Write $t_i:=ih$, $e:=5645$, $K:=7174$ and $T:=13837$.
\end{definition}

\begin{definition}[Small factors]\label{def:mixed_comparison_small_factors}
On retained roots use $\lambda=\log_x p$ and $y$ from \DHLdef{def:rescaled_factors}. In millionths take
$(b_l)_{0\le l\le8}=(40,200,1000,5000,12000,21000,31600,41700,50000)$.
Set $R_0:=32$, $R_l:=16$ otherwise and $\epsilon_l:=h/R_l$.
\end{definition}
\begin{definition}[Size tests]\label{def:mixed_comparison_size_tests}
Let $S_l$ sum the $\lambda\le\epsilon_l\lfloor b_l/\epsilon_l\rfloor$ over the list. Write $J(r,b)$ for the nine conditions $S_l\ge r b_{l+1}/2$, with $b_9=b$. Let $n(u)$ count the $y>u$ in the list.
\end{definition}

\begin{definition}[Short classes]\label{def:mixed_comparison_short_classes}
For $e<i\le K$ use $A$ for grade zero passing $J(3,.059)$ and $n(.059)\le1$. Of the rest use $B'$ for $\max y\le .1085$, $J(2,.0663)$ and $n(.0663)\le1$. Use $Z$ for the remainder.
\end{definition}
\begin{definition}[Exterior classes]\label{def:mixed_comparison_exterior_classes}
For $i>K$ use $U$ for grades $l=0,1$ passing $J(3,.059)$, $n(.059)\le2$ and $n(f_l)\le1$, where $(f_0,f_1):=(.0818,.074)$. Of the rest take $V$ of grade at most one passing $J(1,.059)$ and $S_8\ge t_i-.2255$. Call the rest $W$.
\end{definition}
\begin{definition}[Mass and forms]\label{def:mixed_comparison_mass_and_forms}
Use $m_{i,g}$ for \DHLdef{def:full_weight_degree_and_mass} restricted to class $g$. In \DHLdef{def:full_weight_prime_matrix} take the same restrictions and write $[F]$ for the form with $F(n+h_i)$ in place of $\pi_i$ at shift $i$. Denote the prime form by $[p]$.
\end{definition}
\begin{lemma}[Splitting the lists]\label{lem:mixed_comparison_splitting_lists}
These classes partition the degree masses and prime sums. Their diagonal measures are the restricted integrals of \DHLdef{def:mixed_comparison_mass_and_forms}.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:dense_divisibility_law_of_large_factors}, \ref{lem:rescaled_factors_conditional_law} and~\ref{lem:dense_divisibility_split_diagonal} with a fixed lower cutoff smaller than all nine rounded thresholds. For the rescaled tests one can decrease it further. Indeed for $j\ge2$ the rescaling factor is at most two, and for $j=1$ the rescaled list has total $h$. The size sums are the total physical size minus the sum of the recorded larger factors. Equality in a size sum has measure zero by integration in the physical lengths with the larger factors fixed. The remaining cuts are cell boundaries or equalities of continuous factor variables with fixed thresholds. The finite erasure sums split by indicators, and the limiting conditional laws therefore give precisely the restricted masses. Different restrictions have disjoint diagonals.
\end{proof}

\begin{definition}[Ranges]\label{def:mixed_comparison_ranges}
Index $W,V,U$ by $r=1,2,3$. Set $C=(14419,14482,14623)$ and $P^*=(14348,14427,14528)$.
\end{definition}
\begin{definition}[Exponents]\label{def:mixed_comparison_exponents}
In the same order use $\theta=(.521001,.52328,.528375)$ for the signed estimate and $\theta^*=(.51844,.52131,.52494)$ for primes.
\end{definition}
\begin{definition}[Density condition]\label{def:mixed_comparison_density_condition}
Write $D(r,H)$ for $q\in D_r(x^{H-w+.0000402})$ on all retained moduli of \DLT{prime_pairing} with $\log_x q\ge w\ge.49999$. Only moduli in the stated pairing are considered.
\end{definition}
\begin{lemma}[One side of the pairing]\label{lem:mixed_comparison_one_side_of_pairing}
At degree sum $\le H/h$, a side $A$ or $B'$ gives $D(1,H)$ for $H\ge.51844$. A side $U$ gives it for $H=.521001$ against a side of size at most $(K-646)h$.
\end{lemma}
\begin{proof}
For a prime of exponent $\lambda>H-w+.0000402$ let $F$ be the exponent of the part of $q$ supported at primes at least this large. Presieving contributes nothing to $F$. It suffices that $F+\lambda\le H$ by Lemma~\ref{lem:rescaled_factors_insertion_at_any}. Bound $F$ by the two inclusive physical tails, counting repeats. Up to the last threshold of $J$ the tested side supplies at least $\lambda$ strictly below this prime, by taking the first $b_{l+1}\ge\lambda$.
Above that threshold a contributing $A$ or $B'$ has just one possible factor, so $F+\lambda\le .296+2(.1085)=.513$. For $U$ the corresponding bound is
\[
 (K-646)h+\max\{.0985+2(.0818),.1303+2(.074),2(.1303)\}<.521001,
\]
using the smaller factor to bound $\lambda$ when there are two. If the tested side contributes nothing use $.296+.1705$.
\end{proof}

\begin{lemma}[Two sides of the pairing]\label{lem:mixed_comparison_two_sides_of_pairing}
Against $A$, a side $V$ gives $D(2,H)$ and a side $A$ or $U$ gives $D(3,H)$ for $H\in\{\theta_r,\theta_r^*\}$ at degree sum $\le H/h$.
\end{lemma}
\begin{proof}
Through $.059$ the tests together remove $r\lambda$ below the prime. For larger $\lambda$ against $V$, the exterior tail is at most $.2255$. Thus $F+2\lambda\le .2255+3(.0985)=.521$ if $A$ contributes, and at most $.2255+2(.1303)$ otherwise. Against $A$ or $U$, two factors on the second side give
\[
 F+3\lambda\le .0985+\max\{.0985+4(.0818),.1303+4(.074)\}=.5248.
\]
With at most one there the bound is $\max\{4(.0985)+.1303,4(.1303)\}=.5243$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}

\subsection{Distribution on the mixed ranges}\label{subsec:mixed_distribution}
\begin{definition}[Five prime factors]\label{def:mixed_distribution_five_prime_factors}
Put $a:=.41365$, $c:=.41366$, $I_0:=.35$. Let $b(n)$ be $24$ on products of five distinct primes with all pair products below $x^a$ and zero elsewhere. Use $\varrho:=\mathbf1_{\mathbb P}-b$.
\end{definition}
\begin{definition}[Distribution parameters]\label{def:mixed_distribution_parameters}
For $H\in\{\theta_r,\theta_r^*\}$ subdivide $[.49999,H]$ at spacing at most $10^{-8}$, including $.5$ and $.52$ when present. At left endpoint $w$ put $\omega:=(w-.5)_+/2+10^{-7}$ and $\delta:=H-w+.0000405$.
\end{definition}
\begin{lemma}[Bilinear estimates]\label{lem:mixed_distribution_bilinear_estimates}
At $H=\theta_r$ under $D(r,H)$, the bilinear input of Definition~\ref{def:harman_bilinear_input} holds for shorter exponents in $[a,1/2]$ with fixed slack at $a$.
\end{lemma}
\begin{proof}
Take $\eta=10^{-7}$ and $\sigma=1/2-a+\eta$. Use the coefficient bounds and Siegel--Walfisz conditions there. The upper level $1/2+2\omega$ exceeds the top of each subdivision by at least $10^{-7}$. The density width leaves $3\cdot10^{-7}$ slack. For all three orders $68\omega+14\delta<.966$. For orders one and two respectively,
\[
 54\omega+15\delta+5\sigma<.9995,\qquad
 56\omega+16\delta+4\sigma<.999.
\]
These are the tests in \DHLdef{def:divisor_discrepancy_bilinear_ranges} for \DLT{divisor_discrepancy_bilinear_estimate}. At order three use its order-two estimate down to $.45-\eta$, since $56\omega+16\delta+4(.05+\eta)<.996$. Lowering an order is permitted by induction in \DHLdef{def:divisor_discrepancy_dense_divisors}. For $a-\eta\le\gamma\le.45+\eta$ we have
\[
\begin{aligned}
 \max\{12\omega+6\delta,16\omega+7\delta,(1.5+40\omega+16\delta)/5\}&<.41364,\\
 2\gamma+4\omega+2\delta&<.958,\\
 .25+14\omega+4\delta&<.449.
\end{aligned}
\]
Each bound follows by substitution at $w=.49999,.5,H$, since the expressions are affine on each interval. Apply \DLT{divisor_discrepancy_incidence} with density width $H-w+.0000402$ and intermediate width $D:=H-w+.0000403$. The fixed divisor weights and bounded residue choices follow by \DLT{divisor_weight_discrepancy}.
\end{proof}

\begin{lemma}[Prime and signed estimates]\label{lem:mixed_distribution_prime_and_signed_estimates}
On $D(r,H)$ up to exponent $H$ the discrepancy bound of \DHLdef{def:divisor_discrepancy_distribution} holds for primes at $H=\theta^*_r$ and for $\varrho$ at $H=\theta_r$.
\end{lemma}
\begin{proof}
For primes the three expressions in \DHLdef{def:divisor_discrepancy_common_ranges} are respectively below $.998$, $2.988$, $2.997$ by evaluation at $.49999,.5,H$. Use \DLT{prime_distribution_in_progressions}. For the signed estimate apply the decomposition of Lemma~\ref{lem:harman_decomposition}. Take $I:=I_0$. With $\eta=10^{-7}$ and $\bar\omega=\max(\omega,.01)$,
\[
\begin{aligned}
 .1<1-2a<1-I_0-a<I_0<a<c<.5,\quad &.4<a<5/12,\\
 2I_0+3a<2,\quad 3I_0+7a<4,\quad &2I_0+a>1,\\
 I_0-\eta>.25+7\omega+2\delta,\quad &a+.5+2\omega<1,\\
 .5-c-\eta>1/30+56\bar\omega/15+4\delta/15,\quad &108\bar\omega+2\delta>1.
\end{aligned}
\]
For the last two lines the right sides involving both parameters are at most $.34941$ and $.08632$ respectively by the same endpoint calculation, including $.52$. Thus Lemmas~\ref{lem:single_smooth_factor_estimate} and~\ref{lem:factor_support_three_smooth_factors} give the smooth estimates, enlarging $\omega$ only in the latter. Lemma~\ref{lem:mixed_distribution_bilinear_estimates} supplies the bilinear band. Below $.49999$ apply \DLT{divisor_discrepancy_bilinear_estimate} at order zero to the initial convolutions in Lemma~\ref{lem:harman_decomposition}.

In the two ordered errors of Lemma~\ref{lem:harman_decomposition} add back every labeling with some pair of exponent at least $a$, assigning the first such pair as in Definition~\ref{def:harman_decomposition_uniformity}. Its exponent is at most $1-3(1-2a)+o(1)<.5$. Both groups have the required Siegel--Walfisz property by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Separate the ordering and size cuts by the same partition. In boxes of relative width $(\log x)^{-D}$ use the bilinear band just verified. The boundary boxes have total unrestricted count $O(x(\log x)^{5-D})$ by fixing four variables and summing over the fifth in a relative interval of length $O((\log x)^{-D})$. For these positive boxes apply the same estimate to their complete convolutions and use this count for the primitive main terms, increasing $D$ for the desired saving. With all pairs below $a$ every triple exceeds $1-a$ and every exponent exceeds $1-2a$. The first error has four choices for the fifth prime, with the smallest in fourth position. The second has $\binom53\cdot2=20$ choices since the third label is least among labels $2,3,4$ and the last pair is ordered. The upper bound $8a-3$ in \DHLdef{def:second_ordered_five_prime_count} follows from the other four lower bounds. This gives $b$. A repeated prime in these five factors lies between $x^{1-2a}$ and $2x^{8a-3}$. On a primitive progression its square costs at most $2x/(p^2q)+1$ integers. Summing over these primes and $q\le x^{.529}$ costs $O(x^{.84+o(1)})$ with divisor weights, and the primitive averages obey the same bound. Apply \DLT{divisor_weight_discrepancy}.
\end{proof}

\begin{definition}[Rows]\label{def:mixed_distribution_rows}
Assign offsets $o_A=0$, $o_{B'}=204$, $o_Z=646$. Keep a short class of degree $i$ in the rows if $i+o_g\le K$. Assign price zero to the remaining short classes.
\end{definition}
\begin{lemma}[Short matrix]\label{lem:mixed_distribution_short_matrix}
On the rows the prime matrix tends to $\operatorname{diag}(m_{i,g})$. The $b$ matrix tends to $\mu$ times that diagonal, where $0\le\mu\le(5a-2)^4/(720(1-2a)(a/2)^4)$.
\end{lemma}
\begin{proof}
Two $Z$ rows sum to at most $2(K-646)<T$. Every other pair has a side $A$ or $B'$ and sum at most $2K=14348$. Thus Lemmas~\ref{lem:mixed_comparison_one_side_of_pairing} and~\ref{lem:mixed_distribution_prime_and_signed_estimates} give both prime and signed estimates. Use the expansion of \DLT{prime_pairing} with the restricted diagonals of Lemma~\ref{lem:mixed_comparison_splitting_lists}. All five prime factors in $b$ exceed $x^{1-2a}$ since the other four split into two pairs. They are coprime to the moduli, whose prime factors have exponent at most $.1705$ for large $x$. Thus the primitive main terms have identical local factors. Bounded changes of endpoints at fixed shifts cost $x^{o(1)}$ in the original sums. Subtraction gives the stated multiple, with $\mu$ the mean of $b$ relative to primes.

By prime partial summation on the ordered simplex of exponents $v_1<\cdots<v_5$ of sum one, $\mu$ has density $24/\prod_i v_i$ in the first four variables. Indeed fix the four smaller primes, count the fifth by the prime number theorem off boundary strips, then shrink the strips, whose densities are bounded since $v_i\ge1-2a$. For the four successive gaps $u_i$, the cutoff becomes
$2u_1+4u_2+6u_3+3u_4<5a-2$ with Jacobian $1/5$.
The concavity of $\sum\log v_i$ gives the minimum product at a vertex. Substitution gives
\[
 5^{-5},\quad (1-2a)(a/2)^4,\quad
 ((1-3a/2)/2)^2(a/2)^3,\quad
 ((1-a)/3)^3(a/2)^2,\quad ((1-a)/3)^4(4a-1)/3.
\]
The second is least. Multiplying the volume $(5a-2)^4/(5\cdot24\cdot2\cdot4\cdot6\cdot3)$ by $24$ divided by that product proves the bound.
\end{proof}

\begin{lemma}[Mixed matrix]\label{lem:mixed_distribution_matrix}
For a row $(i,g)$ and exterior degree $j>K$ of order $r$, the limiting entry vanishes on $[\varrho]$ if $i+o_g+j\le C_r$, and on $[p]$ if $i+o_g+j\le P_r^*$.
\end{lemma}
\begin{proof}
For $A$ use Lemmas~\ref{lem:mixed_comparison_one_side_of_pairing} and~\ref{lem:mixed_comparison_two_sides_of_pairing} at the indicated order. For $B'$ use order one, since $14623-204=14419$ and $14528-204<14348$. For $Z$ against $U$ use the last assertion of Lemma~\ref{lem:mixed_comparison_one_side_of_pairing} for the signed estimate. For primes the same tail calculation gives $(K-646)h+.2783<.51844$. Against the other classes $14482-646<T$. Apply Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates} and the main term argument of Lemma~\ref{lem:mixed_distribution_short_matrix}. The diagonal is empty.
\end{proof}

\subsection{Ordinary upper bounds for the mixed comparison}\label{subsec:mixed_upper_bounds}
\begin{definition}[Completion]\label{def:mixed_upper_bounds_completion}
Let $M N' =x$, $Q'\asymp RV'$, $q=rv\asymp Q'$ squarefree, $r\asymp R$, $v\asymp V'$ with one split per modulus. Take coherent units $a_q$, coefficients $\alpha_m$ at scale $M$, a fixed smooth compactly supported $\psi$ on $(0,\infty)$ and $H'=x^\epsilon\max(1,Q'/N')$.
\end{definition}
\begin{definition}[Completion error]\label{def:mixed_upper_bounds_completion_error}
For a modulus $q$ as above write $E_q$ for the difference between $\sum_{mb\equiv a_q\bmod q}\alpha_m\psi(mb/x)$ and $\sum_{(m,q)=1}\alpha_m x\int\psi/(mq)$.
\end{definition}
\begin{lemma}[Completion estimate]\label{lem:mixed_upper_bounds_completion_estimate}
For fixed $\epsilon>0$, $(x^{-1}\sum_q|E_q|)^2\ll x^{o(1)}(H'^2Q'/(M\sqrt R)+H'^2/R+H'/V')+O(x^{-10})$.
\end{lemma}
\begin{proof}
Use Poisson summation in $b$. The zero frequency cancels and the others have phases $e_q(ha_q\overline m)$ with amplitudes $x\widehat\psi(hx/(mq))/(mq)$. At $|h|>H'$ rapid decay gives a total $O(x^{-10})$. The same holds for all nonzero frequencies if $N'>Q'x^{2\epsilon}$. After extracting $N'/Q'$ the derivatives of order $j$ are $O_j(M^{-j})$.

Take a unit phase per modulus to realize the absolute values. For each $r$ apply Cauchy--Schwarz in $m$ to remove $\alpha_m$, paying $M x^{o(1)}$ in the square. Majorize the interval in the resulting square by a smooth cutoff. Frequencies $(v,h),(w,j)$ give an inverse phase $e_k(c\overline m)$ on units modulo $k=r[v,w]$. Poisson summation bounds the sum by
\[
 x^{o(1)}(\sqrt k+M(c,k)/k).
\]
Indeed the zero mode uses a Ramanujan sum. For a nonzero mode $l$, factor the complete sum over $p\mid k$ by the Chinese remainder theorem. If $p\nmid l$, invert the summation variable and apply Lemma~\ref{lem:weil_kloosterman_bound}. If $p\mid l$, use the bound $p$. Multiplication gives $\tau(k)^{O(1)}\sqrt{k(l,k)}$. Use $\sum_{1\le l\le Y}\sqrt{(l,k)}\le Y\sum_{d\mid k}d^{-1/2}$ and rapid decay.

Coherence gives $(c,r)=(hw-jv,r)$ since $v,w$ are units modulo $r$. Thus $(c,k)/k\le(hw-jv,r)/r$. Each nonzero signed product of size $O(H'V')$ has $x^{o(1)}$ representations. For fixed $hw$, equality costs $r$, and the gcd sum over distinct other values is $O(H'V'\tau(r))$ by summing over divisors. Since $k\ll Q'^2/R$, the bound at fixed $r$ before restoring the Cauchy factor is
\[
 x^{o(1)}((H'V')^2Q'/\sqrt R+M H'V'(1+H'V'/R)).
\]
Multiply by $x^{o(1)}R^2/(Q'^2M)$ after summing in $r$ and normalizing to obtain the assertion.
\end{proof}

\begin{definition}[Levels]\label{def:mixed_upper_bounds_levels}
Put $z(t):=\min(.414,1.2494-3.5t)$ and $z'(t):=.489-t$. Give rows $A$ and exterior $U$ level $z(t_i)$ and all others $z'(t_i)$. Denote these levels by $z_{i,g}$.
\end{definition}
\begin{definition}[Ordinary lift]\label{def:mixed_upper_bounds_ordinary_lift}
Use the Selberg factor of Lemma~\ref{lem:full_weight_ordinary_majorant} at each prescribed level on the detected shift. For exterior $U$ use the ordinary comparison only for $j>C_3-K$. Let $[O]$ denote the resulting ordinary form with the prime restriction omitted.
\end{definition}

\begin{lemma}[Reduction to a smooth sum]\label{lem:mixed_upper_bounds_reduction_to_smooth_sum}
For these classes the limit of $[O]$ is $\operatorname{diag}(m_{i,g}/z_{i,g})$ if the completion errors of \DHLdef{def:mixed_upper_bounds_completion_error} have arbitrary logarithmic saving on each dyadic block.
\end{lemma}
\begin{proof}
Expand both retained sums first. Their compatible divisors impose coherent unit choices on the detected shift, with boundedly many options per prime and a fixed divisor power in the sum, as in \DLT{prime_pairing}. Expand the two auxiliary sums separately and group by the least common multiple $m$ of the auxiliary divisibility conditions. For an auxiliary divisor $d$ the absolute coefficient is bounded by
\[
 Z^{-1}d\sum_{d\mid r,\ r\le x^z}\mu^2(r)/\varphi(r)\le d/\varphi(d),
\]
by removing $d$ in the sum defining $Z$. The coefficient at $m$ is therefore divisor bounded and independent of the retained assignments. Its support is $m\le x^{z_{i,g}+z_{j,g'}}$. Smooth upper and lower approximations to the interval on the detected shift suffice by positivity of the squares for each fixed vector, followed by polarization. The error sums absorb the weights by the residue selection and divisor argument of \DLT{divisor_weight_discrepancy}. For completion with power saving, even a factor $x^{o(1)}$ suffices. The main term has ordinary density $1/(mq)$ if $(m,q)=1$ and zero otherwise. Thus the local calculation of Lemma~\ref{lem:full_weight_ordinary_majorant} applies unchanged, including its summable overlap errors. Taking the integrals of the smooth bounds to one and using Lemma~\ref{lem:mixed_comparison_splitting_lists} proves the assertion.
\end{proof}

\begin{lemma}[Ordinary comparison]\label{lem:mixed_upper_bounds_ordinary_comparison}
In \DHLdef{def:mixed_upper_bounds_ordinary_lift}, $[O]-[p]$ is positive semidefinite and the limit of $[O]$ is $\operatorname{diag}(m_{i,g}/z_{i,g})$.
\end{lemma}
\begin{proof}
The lifts are one on primes. Write $t,y$ for the two size bounds, $T'=t+y$, $u=\log_x Q'$, $\nu=\log_x N'$. Then $u\le T'+o(1)$ and $\nu\ge1-z_{i,g}-z_{j,g'}-o(1)$. Two levels $z'$ allow direct counting since $T'+z'(t)+z'(y)=.978$. For $u<.499995$ use direct decay when $\nu>u+2\epsilon$, with $\epsilon=10^{-8}$. Otherwise $\nu<.5$, and \DLT{divisor_discrepancy_bilinear_estimate} applies with the shorter factor smooth. Separate $\psi(mb/x)$ on dyadic blocks by Fourier inversion in the logarithm, truncating at a sufficiently large power of $\log x$ by rapid decay. The truncated factors have polylogarithmic derivatives and the smooth one has the required Siegel--Walfisz estimate by \DLT{divisor_discrepancy_smooth_cutoffs}. Replacing the primitive mean by the zero mode costs $O(x^{o(1)}M)$ after summing in $q$, by inclusion and exclusion. Here $M\le x^{.828+o(1)}$.

For $u\ge.499995$ there is single density with width exponent $\delta=T'-u+g+2\cdot10^{-7}$. Take $g=.000041$ with a side $A$ or two sides $U$. Otherwise take $g=.0092$ with a side $U$ at size $t$. Indeed for $A$ the inclusive tail plus $\lambda$ above $.059$ is at most $.197<t$. For $U$ it is at most $.2783<t+.0092$ since $t\ge7450h$. With two $U$ sides and $\lambda>.059$, the two tails plus $\lambda$ are at most $2(.1303+.074)+.074$ when both have two factors. If one has at most one, use $.1303+.2043+.1303$. For smaller primes the size tests suffice. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} as in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}.
In every case
\[
 z_{i,g}+z_{j,g'}+3.5T'+2g<2.4999
\]
since $z(t)+3.5t\le1.2494$ and $z'(y)+3.5y\le1.229$. Thus for $\nu\le.5$ we have $\nu>.25+7\omega+2\delta$ with $\omega=(u-.5)_+/2+10^{-7}$. Apply Lemma~\ref{lem:single_smooth_factor_estimate} to the separated smooth factor as above.

For $\nu>.5$ put $B_0=(u-\nu)_+$. Unless direct decay applies choose $v$ by single density with $\log_x v$ between $B_0+.00002$ and $B_0+.00002+\delta$, up to dyadic errors. The upper target is smaller than $u$. The three exponents of Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} are at most
\[
 3T'-1.5\nu-1+(g+.000021)/2,\qquad
 2T'-3\nu+g+.000021,\qquad -.00002
\]
up to $8\epsilon+o(1)$, by substitution of $R\asymp Q'/V'$. For $T'\le.58$ use $\nu>.5$ and otherwise $\nu\ge3.5T'-1.4999-o(1)$. Both give negative exponents. Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} completes the proof.
\end{proof}

\begin{lemma}[Two marked primes]\label{lem:mixed_upper_bounds_two_marked_primes}
Let $Y$ be a sum of exterior classes of degrees $>K$. Then $\limsup[Y,Y]_b\le (24/10)2305(125/48)(a-.4)^2\sum_{Y}m_{j,g}$.
\end{lemma}
\begin{proof}
For any two signal primes of exponents $y\le z$ we have
\[
 1-3a/2\le y+z\le a,\qquad 2z-y\le3a-1.
\]
Indeed the other three have sum at most $3a/2$ and each is at most $a-z$. Partition this polygon into small fixed cells. If $\xi$ is the upper sum in a cell, impose divisibility by the two primes and attach an auxiliary lift at level $.217-\xi/2>0$. This is below $1-2a$, so the lift is one on the signal. There are ten unordered pairs. Summing the nonnegative squares with multiplier $24/10$ majorizes the $b$ square.

Group the two primes with the auxiliary least common multiple in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. They are distinct, above the retained and auxiliary caps, and contribute reciprocal factors in the main term. The grouped coefficient is still divisor bounded, and $\nu\ge1-2(.217)-o(1)=.566-o(1)$. We have $u\le.592+o(1)$. Outside direct decay, select a divisor of exponent between $B_0+.00002$ and $.1705$, with $B_0=(u-\nu)_+$. A prime this large suffices if present, and otherwise successive multiplication first crosses the lower endpoint before twice that endpoint. In Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} the exponents are bounded above, up to $8\epsilon+o(1)$, by
\[
 2.5(.592)+.1705/2-1-.566,\qquad .592-2(.566)+.1705,\qquad -.00002.
\]
All are negative. Thus after prime partial summation and refinement the multiplier besides $24/10$ is at most the integral of $1/(yz(.217-(y+z)/2))$ over the polygon. Subtracting $.2$ and dividing by $a-.4$ in each coordinate gives vertices
$(-3/4,-3/4),(1/2,1/2),(-1/3,4/3),(-2,1/2)$ of area $125/48$ by determinants. The original integrand is log convex and substitution at these vertices gives values below $2305$.
\end{proof}

\subsection{The price inequality}\label{subsec:price_inequality}
\begin{definition}[Price schedule]\label{def:price_inequality_schedule}
Let $q_i$ be nonnegative and nonincreasing on $e<i\le K$, extended by zero above $K$ and by $q_{e+1}$ below. Put $H_{i,g}:=q_{i+o_g}$ on short classes. Use $\tau:=.015$ and $\beta:=.00044$.
\end{definition}
\begin{definition}[Rewards and charges]\label{def:price_inequality_rewards_and_charges}
For short classes put $R_{i,g}:=H_{i,g}/(1-z_{i,g}+H_{i,g})$. For exterior class $g$ of order $r$ let $A_j:=q_{C_r+1-j}$, $B_j:=q_{P_r^*+1-j}$ and $F_{j,g}:=(1+\tau)A_j/z_{j,g}+(1+1/\tau)\beta(B_j-A_j)$.
\end{definition}

\begin{lemma}[Weighted projection]\label{lem:price_inequality_weighted_projection}
We have $P\ge\sum_{i\le e}d_i+\sum_{i,g}R_{i,g}m_{i,g}-\sum_{j,g}F_{j,g}m_{j,g}$ with the latter sums over short and exterior classes.
\end{lemma}
\begin{proof}
Pass to a subsequence attaining $P$ and limiting Gram matrices. The prime diagonals are bounded by Lemma~\ref{lem:full_weight_ordinary_majorant} on each class and the $b$ diagonals by Lemmas~\ref{lem:mixed_distribution_short_matrix} and~\ref{lem:mixed_upper_bounds_two_marked_primes} on the pieces used. The prime comparison also removes zero masses. The early pieces have their full prime mass and no cross terms since $e+N=T$. Each row is orthogonal on primes to every other short piece, including those beyond the rows. Indeed with $A$ or $B'$ use order one through $2K$, and for a $Z$ row against a short $Z$ use $2K-646<T$. Normalize rows of positive mass to unit prime vectors $S_i$, suppressing the class index. For the prime entry $w_i$ against the entire exterior, Bessel's inequality beyond the early mass gives at least
\[
 \sum_i(\sqrt{m_i}+w_i)^2
 \ge\sum_i(R_i m_i-H_i w_i^2/(1-z_i)),
\]
by completing squares.

For $v>0$ keep rows with $H_i\ge v$. Sum the exterior classes with $A_j\ge v$ as $Y$ and those with $A_j<v\le B_j$ as $Z'$. Lemma~\ref{lem:mixed_distribution_matrix} shows $w_i=[S_i,Y]_p+[S_i,Z']_b$ on the kept rows. In fact all entries in the second part vanish on $[\varrho]$ and those beyond both parts vanish on primes. Each $U$ in $Y$ has degree $>C_3-K$. By Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} the complementary positive form $[O]-[p]$ has row diagonals $1/z_i-1$, zero row cross terms and entries $-[S_i,Y]_p$ against $Y$. Adding Bessel's inequalities on the two forms yields
\[
 \sum_{H_i\ge v}\frac{[S_i,Y]_p^2}{1-z_i}\le\sum_Y m_j/z_j .
\]
In the $b$ form the row matrix is $\mu$ times the identity. By Cauchy--Schwarz against a unit row combination and Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes},
\[
 \sum_{H_i\ge v}\frac{[S_i,Z']_b^2}{1-z_i}
 \le\frac{\mu}{.586}[Z',Z']_b\le\beta\sum_{Z'}m_j,
\]
since $(5a-2)^4(24/10)2305(125/48)(a-.4)^2/(720(1-2a)(a/2)^4\cdot.586)<.00044$.
Use $(x+y)^2\le(1+\tau)x^2+(1+1/\tau)y^2$ and integrate in $v$. The three lengths of the price intervals are $H_i,A_j,B_j-A_j$ respectively.
\end{proof}

\subsection{Evaluation of the mixed comparison}\label{subsec:mixed_evaluation}

\begin{definition}[Scale and sums]\label{def:mixed_evaluation_scale_and_sums}
Put $M_0:=10^{36}$. In units $1/M_0$ use lower and upper endpoints $l_i,u_i$ of $d_i$ and lower endpoints $g_i,h_i',h_i''$ for grade zero, grade one and grade one with $\max y\le.1085$, respectively. Use $g_i\leftarrow\min(g_i,l_i-h_i')$.
\end{definition}
\begin{definition}[Retained product]\label{def:mixed_evaluation_retained_product}
Let $D_{i,l}(v)$ denote the grade $l$ squared marginal of degree $i$ with retained probabilities replaced throughout by a single list $v$. Use the erased heights for grade $l$, the factor $s/I$ and the slice weights of \DLT{prime_profile_degree_conversion}.
\end{definition}

\begin{lemma}[Mass endpoints]\label{lem:mixed_evaluation_mass_endpoints}
We have $I>.99$ and $\lfloor10^{24}B\rfloor=36197321383609974728483$.
\end{lemma}
\begin{proof}
Use \DLT{degree_masses_contractions} with the rounding in the proof of \DLT{degree_masses_mass_and_budget}. The absolute heights are below $4096$ by checking the knots and the one-step floor errors of at most $N/Q$. Round only after forming the requested linear combination of products. Explicitly, for central retained coefficients $U_m^*$ with sum of absolute errors at most $E^*$, form the integer bounds
\[
 \lfloor\frac{M_0s}{I_+}(\frac{\sum_{k=0}^{34}w_k U^*_{i+k}}{35!}-E^*)\rfloor,\qquad
 \lceil\frac{M_0s}{I_-}(\frac{\sum_{k=0}^{34}w_k U^*_{i+k}}{35!}+E^*)\rceil
\]
and replace negative bounds by zero for nonnegative quantities. Here $w_k$ are the slice integers of \DLT{prime_profile_degree_conversion}. For grade zero take $D_{i,0}(p_0)$, and for grade one take $D_{i,1}(p_1)-D_{i,1}(p_0)$. For $h_i''$ replace $p_1(j)$ by $D(jh/.1085)$. Include the analogous grade-two difference for total mass. The reduction of $g_i$ is by at most one unit. The integer sums give
\[
\begin{aligned}
 \lfloor10^{30}I_-\rfloor&=999999999650690868031816084357=\lceil10^{30}I_+\rceil-1,\\
 \sum_i l_i&=1036197321383609974728483101586944938,\qquad
 \sum_i (u_i-l_i)=10279.
\end{aligned}
\]
\end{proof}

\begin{definition}[Testing probabilities]\label{def:mixed_evaluation_testing_probabilities}
Use $d=(10,50,250,1100,2200,2900,3750,4600,5200)$. At test $k$ and grade $l$ take $\rho=1-1/d_k$, $a'=\lfloor b_k/\epsilon_k\rfloor$, $J=\lceil c_l/\epsilon_k\rceil$. In Definitions~\ref{def:retained_roots_integer_majorant} and~\ref{def:retained_roots_remaining_cells} use $a',R_k$ for $a,16$.
\end{definition}
\begin{definition}[Failure sums]\label{def:mixed_evaluation_failure_sums}
Let $X_{ikl}$ be the upper integer for $D_{i,l}$ from the cell bounds capped at $(1+\lfloor Qp_l(j)\rfloor)/Q$. Put $v_0=Q$, $v_{m+1}=\lceil v_m/\rho\rceil$. Charge $\lceil X_{ikl}v_{\lceil t/\epsilon_k\rceil}/Q\rceil$ at threshold $t$.
\end{definition}
\begin{lemma}[Size charges]\label{lem:mixed_evaluation_size_charges}
At each grade $l=0,1$, the sum of the nine charges bounds the mass failing the size tests, in units $1/M_0$.
\end{lemma}
\begin{proof}
Use $t=r b_{k+1}/2$ for $J(r,b)$, increasing the last threshold to $\max(t,t_i-.2255)$ for $V$. Failure implies $\rho^{S_k/\epsilon_k}v_{\lceil t/\epsilon_k\rceil}/Q\ge1$. For the given coordinate lengths the factors of this weight separate. For their upper mean enlarge the rescaled cap to the physical bound $J\epsilon_k$, valid since $\lambda\le y$. Lemmas~\ref{lem:retained_roots_renewal_identity} and~\ref{lem:retained_roots_uniform_cell_bound} apply since $1<a'<J$. Before enlarging the cap the mean is also bounded by $p_l(j)$. Thus either bound can be used at each coordinate. Holding the squared grade marginal fixed, discard the lower grade restriction as in \DLT{degree_dependent_profile_selected_mass} and apply the retained product formula. The union bound proves the claim.
\end{proof}

\begin{definition}[Count polynomial]\label{def:mixed_evaluation_count_polynomial}
For grade $l$ and cutoff $f$, set $p^-:=\lfloor QD(jh/f)\rfloor/Q$, $p^+:=\min(1,(1+\lfloor Qp_l(j)\rfloor)/Q)$ and $s_f:=(c_l^2-f^2)/(2fc_l)$. For $k=2,3$ put $r_k:=\min\{(jh-kf)_+^k/((k!)^2 f^k),s_f^k/k!\}$.
\end{definition}
\begin{definition}[Count charges]\label{def:mixed_evaluation_count_charges}
Set $v_j(z)=p^++(p^+-p^-)z+r_2z^2+r_3z^3$. Write $N_{il}(f,k)$ for the upper integer for $100^k\Delta_{.01}^k D_{i,l}(v(0))/k!$, using forward differences in $z$.
\end{definition}
\begin{lemma}[Large factor counts]\label{lem:mixed_evaluation_large_factor_counts}
The mass in grade $l$ with $n(f)\ge k$ is at most $N_{il}(f,k)/M_0$ for $k=2,3$ and $0<f<c_l$.
\end{lemma}
\begin{proof}
In one coordinate the constant term bounds the mass under cap $c_l$ and the linear coefficient bounds the part with at least one factor above $f$. For $k$ such factors the conditional law of Lemma~\ref{lem:rescaled_factors_conditional_law} bounds the probability by the integral of $1/(k!\prod y_i)$ on $f<y_i\le c_l$, $\sum y_i\le jh$. Bounding the integrand by $1/(k! f^k)$ and using simplex volume gives the first term in $r_k$. Dropping the sum constraint gives the second since $\log u\le(u-u^{-1})/2$ for $u\ge1$.

For each list with at least $k$ factors, distribute $k$ among the coordinates without exceeding their counts. The product coefficient of degree $k$ therefore suffices by the union bound. Integrate against the nonnegative squared marginal with the lower grade restriction dropped. Higher coefficients are nonnegative, so the forward difference divided by $k!(.01)^k$ dominates this coefficient, by expanding monomials. At positive nodes round $Qv_j$ up, and at zero use $\lfloor Qp_l(j)\rfloor$. The error is at most one unit at every node. Thus the input and product errors of Lemma~\ref{lem:mixed_evaluation_mass_endpoints} apply, adding absolute errors with the absolute difference multipliers before rounding the upper endpoint.
\end{proof}

\begin{definition}[Individual floors]\label{def:mixed_evaluation_individual_floors}
For each test defining $A,B',U,V$ use the starting integers $g_i$ in grade zero and $h_i'$ in grade one, using $h_i''$ for $B'$ and omitting grade one for $A$. Subtract the nine size charges and $N_{il}(f,k)$ for each required $n(f)<k$, then take the positive part.
\end{definition}
\begin{definition}[Cumulative floors]\label{def:mixed_evaluation_cumulative_floors}
Write $a_i,u'_i$ for the summed floors of $A,U$. Write $b_i',v'_i$ for the sums over grades of the grade-wise maximum for $A,B'$ and $U,V$ respectively. Use short lists $a_i,b_i'-a_i,l_i-b_i'$ and exterior lists $u'_i,v'_i-u'_i,u_i-v'_i$.
\end{definition}
\begin{lemma}[Cumulative bounds]\label{lem:mixed_evaluation_cumulative_bounds}
In the indicated orders the first and first two cumulative entries are lower bounds on the corresponding masses in units $1/M_0$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:mixed_evaluation_size_charges} and~\ref{lem:mixed_evaluation_large_factor_counts} to each individual test before removing earlier classes. The union within each grade has mass at least the larger floor. The lists are nonnegative since $g_i+h_i'\le l_i\le u_i$ and $h_i''\le h_i'$ by the endpoint calculation. Summing gives
\[
\begin{aligned}
 \sum_{e<i\le K}a_i&=277167486465909796058658593607036677,\\
 \sum_{e<i\le K}b_i'&=279839176641507550533216701910336157,\\
 \sum_{i>K}u_i'&=17682594017865540249703251490507049,\\
 \sum_{i>K}v_i'&=17816237677281172913382189512504073.
\end{aligned}
\]
\end{proof}

\begin{definition}[Linear coefficients]\label{def:mixed_evaluation_linear_coefficients}
Write $s_{ig},t_{jg}'$ for the short and exterior lists of \DHLdef{def:mixed_evaluation_cumulative_floors}. For $e<i\le K$ put $A_i'=1-z(t_i)$ and $B_i'=\sum_g s_{i-o_g,g}$, using zero outside the short range. Let $D_i'$ be the coefficient of $q_i$ in $\sum_{j,g}F_{j,g}t_{jg}'$.
\end{definition}
\begin{definition}[Integer prices]\label{def:mixed_evaluation_integer_prices}
Use $J=10^{10}$. For $D_i'>0$ set $n_i:=\lfloor\sqrt{J^2A_i'B_i'/D_i'}\rfloor-\lceil JA_i'\rceil$ and otherwise take $n_i=12000J$. Set $Jq_i:=\min(12000J,\max(0,n_i,Jq_{i+1}))$ backwards from $q_{K+1}=0$.
\end{definition}

\begin{lemma}[Prime score]\label{lem:mixed_evaluation_prime_score}
We have $P>.982170644203142018427005$.
\end{lemma}
\begin{proof}
Rewards decrease from $A$ to $B'$ to $Z$ since the prices and levels decrease. Charges increase from $U$ to $V$ to $W$ since both exterior price indices decrease, the levels do not increase and $(1+\tau)/z_{j,g}>(1+1/\tau)\beta$. Thus summation by parts in \DLT{price_inequality_weighted_projection} allows the lists in \DHLdef{def:mixed_evaluation_cumulative_floors}, using the total lower endpoint for rewards and upper endpoint for charges.

For each exterior entry add $((1+\tau)/z_{j,g}-(1+1/\tau)\beta)t_{jg}'$ at index $C_r+1-j$ and $(1+1/\tau)\beta t_{jg}'$ at $P_r^*+1-j$ to obtain $D_i'$, ignoring indices above $K$. The recursion gives $\sum_{i=e+1}^K Jq_i=74011102914089048$ with final positive index $7128$. For the early degrees we have
\[
 \sum_{i\le e}l_i=736682431984872358217332852417821377.
\]
Rounding each product before summing gives
\[
\begin{array}{crcr}
g&\sum_i\lfloor R_{i,g}s_{ig}\rfloor & g&\sum_j\lceil F_{j,g}t'_{jg}\rceil\\
 A&253328592473954204386363726663118002&U&9671556770700175505909245777321547\\
 B'&1876199091535822422185008760565589&V&426760923944825866269820848285075\\
 Z&521656388166253706043608758004797&W&139918040741618932740530644426530
\end{array}
\]
Adding the first numeric column to the early sum and subtracting the second gives $10^{36}P\ge982170644203142018427005599329476613$.
\end{proof}

\begin{definition}[Widths for the mixed comparison]\label{def:mixed_comparison_widths}
Use the profile and classes of Definitions~\ref{def:mixed_comparison_profile}--\ref{def:mixed_comparison_mass_and_forms}. Take the intervals and masses of Definitions~\ref{def:disjoint_semiprime_intervals} and~\ref{def:semiprime_intervals_rational_masses} for $1\le l\le86$. Write $L_l:=b_l$, $U_l:=b_{l-1}$ and $\sigma_l:=.5-L_l+10^{-6}$.
\end{definition}
\begin{definition}[Endpoint tests]\label{def:mixed_widths_endpoint_tests}
For $0\le n\le400$ integral and $r=1,2,3$ set $H:=(C_r+n)h+10^{-7}$ with $C_r$ from \DHLdef{def:mixed_comparison_ranges}. Use $\omega,\delta$ of \DHLdef{def:mixed_distribution_parameters} with this $H$ at $w=.49999,.5,H$.
\end{definition}
\begin{definition}[Orders one and two]\label{def:mixed_widths_orders_one_and_two}
Require $54\omega+15\delta+5\sigma_l<1$ at $r=1$ and $56\omega+16\delta+4\sigma_l<1$ at $r=2$. At both orders require $68\omega+14\delta<1$ for $n\le28$ and $U_l+2\omega+10^{-6}<.5$ for $n>28$.
\end{definition}
\begin{definition}[Order three]\label{def:mixed_widths_order_three}
For $n\le28$ require $68\omega+14\delta<1$, $56\omega+16\delta+4(.043001)<1$ and put $G_l:=\min(U_l,.457)$. For $n>28$ put $G_l:=U_l$. When $L_l\le G_l$ require \DHLdef{def:divisor_discrepancy_incidence_range} throughout $[L_l-10^{-6},G_l+10^{-6}]$ with outer width $\delta$ and inner width $H-w+.0000402$.
\end{definition}
\begin{definition}[Order of the intervals]\label{def:mixed_widths_order_of_intervals}
Let $n_l$ be the largest $n$ passing Definitions~\ref{def:mixed_widths_endpoint_tests}--\ref{def:mixed_widths_order_three}. Sort by decreasing $n_l$, breaking ties by increasing $l$. Write $l_d$ for the index at position $d$, $s_d:=\sum_{j=1}^d k_{l_j}$ and $s_0:=0$.
\end{definition}
\begin{lemma}[Additional mixed entries]\label{lem:additional_mixed_width_entries}
Against a row $(i,g)$ of type $A$ or $B'$, the form $[(k_l/\mu_l)E_l]$ has zero limiting exterior entries of order $r$ for $i+o_g+j\le C_r+n_l$.
\end{lemma}
\begin{proof}
For the endpoint tests one can check $n$ in decreasing order from $400$, taking the lower and upper endpoints for the lower and upper restrictions on $\gamma$, respectively. Every interval passes at $n=0$. The resulting integers satisfy
\[
 \sum_l n_l=6512,\quad \sum_l l n_l=302262,\quad
 \min_l n_l=2,\quad \max_l n_l=n_{37}=197.
\]
The first thirty widths equal $28$. The last seven are $27,23,19,15,11,7,2$. Each test extends to the intervening $w$ by affinity on either side of $.5$.

For $A$ use order $r$. For $B'$ use order one, since $C_r-204\le C_1$. The proofs of Lemmas~\ref{lem:mixed_comparison_one_side_of_pairing} and~\ref{lem:mixed_comparison_two_sides_of_pairing} apply with the enlarged degree limit. Indeed below the last size threshold the same tests remove $r\lambda$ from the total size at the chosen order. Above it the fixed bounds in those proofs are below $H$, since at the three orders $H$ exceeds $.51844,.52131,.52494$, respectively. Hence the inner width $H-w+.0000402$ suffices. Subdivide as in \DHLdef{def:mixed_distribution_parameters}, using $\epsilon:=10^{-8}$ in \DHLdef{def:divisor_discrepancy_moduli}. The strict size margin covers the fixed presieve and each subdivision.

Use the two prime factors of $E_l$ on the boxes of \DLT{divisor_discrepancy_distribution_with_large_subsum}. The smaller scale has exponent $\gamma$ between $L_l-o(1)$ and $U_l+o(1)$, reduced to $.5$ if needed. It has property $S$ by \DLT{divisor_discrepancy_prime_intervals}. At orders one and two apply \DLT{divisor_discrepancy_bilinear_estimate} for $n_l\le28$. Above $28$ apply \DLT{divisor_discrepancy_shorter_factor} with $c:=5\cdot10^{-7}$. At order three with $n_l\le28$ and $\gamma\ge.457$, lower the order to two as in Lemma~\ref{lem:mixed_distribution_bilinear_estimates} and use $\sigma:=.043001$. In every remaining order-three case use \DLT{divisor_discrepancy_incidence} with $D:=\delta$ and the smaller density width just verified. The strict margins are uniform since there are finitely many endpoints. Use \DLT{divisor_weight_discrepancy} and the unsigned boundary argument of \DLT{divisor_discrepancy_distribution_with_large_subsum}. Below $.49999$ use \DLT{divisor_discrepancy_products_with_sharp_cuts} at order zero.

All counted factors have exponent at least $.414-o(1)$ and are units on the relevant moduli. The expansion in \DLT{semiprime_interval_entries} now applies, with zero diagonal since the two labels are disjoint. A fixed shift of the endpoints costs $O(x^{.54+o(1)})$ before normalization, since the maximum degree sum is at most $14623+197$.
\end{proof}
\begin{lemma}[Joint forms]\label{lem:mixed_widths_joint_forms}
In \DHLdef{def:mixed_upper_bounds_ordinary_lift}, $[O]\ge[p]+\sum_{l=1}^{86}[(k_l/\mu_l)E_l]$ in the limit. Each semiprime form restricts to $\operatorname{diag}(k_l m_{i,g})$ on the rows.
\end{lemma}
\begin{proof}
Use levels reduced by a common positive $\epsilon$ and then let $\epsilon$ decrease to zero. All levels are at most $.414$. Both factors of each accepted semiprime therefore exceed the auxiliary divisor bound for large $x$. The lifts are one on these events and on primes. The events are disjoint and $0<k_l/\mu_l<1$ by \DLT{semiprime_intervals_mean_on_interval}. Positivity gives the first assertion by Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}.

For two rows with an $A$ or $B'$ side, the degree sum is at most $14348<C_1$. Use the order-one argument of \DLT{additional_mixed_width_entries}. Two $Z$ rows have degree sum below $T$ and use order zero. \DLT{semiprime_intervals_mean_on_interval} gives the main term multiplier $k_l$, and the restricted diagonal calculation of Lemma~\ref{lem:mixed_comparison_splitting_lists} gives the result. All limits can be taken along a common subsequence by the ordinary bound.
\end{proof}
\begin{definition}[An auxiliary level for two marked primes]\label{def:mixed_widths_auxiliary_level_for_two_marked_primes}
Use $a,b$ of \DHLdef{def:mixed_distribution_five_prime_factors}. Put $d:=a-.4$, $m_*:=(5a-2)^4/(720(1-2a)(a/2)^4)$ and $c_j:=\min(.74995-1.75t_j,.95730-2.5t_j)$ for $j>K$.
\end{definition}
\begin{definition}[Pair weights]\label{def:mixed_widths_pair_weights}
For ordered exponents $y\le z$ put $u:=(y-.2)/d$, $v:=(z-.2)/d$, $w:=(1+u+v)_+$ and $f_j:=1/(yz(c_j-(y+z)/2))$. Let $\mathcal R$ be the polygon in $(u,v)$ with vertices $(-1/2,-1/2),(1/2,1/2),(-1/3,4/3),(-5/3,2/3)$ in this order. Set $I_j':=\int_{\mathcal R}w f_j\,\mathrm d u\,\mathrm d v$.
\end{definition}
\begin{lemma}[Weighted pairs]\label{lem:mixed_widths_weighted_pairs}
For any sum $Z'$ of exterior classes, the limiting form satisfies $[Z',Z']_b\le(12/5)d^2\sum_{Z'}m_{j,g}I'_j$.
\end{lemma}
\begin{proof}
On a five-prime product the ten weights have sum at least ten in the limit, since the sum of the ten pair sums is four times the total exponent. More precisely, use exponents to base $x$ on $[x,2x)$ so that the total exponent is at least one. The inequalities $y+z\le a$, $2z-y\le3a-1$ and $y\le z$ hold as in Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes}. Intersecting with $w>0$ gives the stated polygon up to boundaries. Fixed translations at the two endpoints contribute $o(1)$ after normalization as in Lemma~\ref{lem:mixed_distribution_short_matrix}.

Partition the polygon into small fixed cells. In each use the supremum of $w$, and for upper pair sum $\xi$ take the auxiliary level $c_j-\xi/2$ separately at every exterior degree. These levels are positive and below $1-2a$ since $.2173\le c_j<.297$ and $1-3a/2\le\xi\le a$. All lifts are one on the signal. Thus summing the marked squares over pairs with multiplier $24/10$ gives a majorant. As in Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes}, include the marked primes in the auxiliary product. They exceed the retained and auxiliary prime bounds. For two degrees $i,j$ their joint exponent is counted only once, so the total auxiliary exponent is at most $c_i+c_j$.

Put $T':=t_i+t_j$, $u':=\log_x Q'$ and $\nu:=\log_x N'$ in Lemma~\ref{lem:mixed_upper_bounds_completion_estimate}. Up to $o(1)$ we have
\[
 T'>.518,\quad u'\le T',\quad
 \nu\ge\max(1.75T'-.49990,2.5T'-.91460).
\]
Indeed $i,j>K$, the retained modulus has size at most $x^{T'+o(1)}$, and $\nu\ge1-c_i-c_j-o(1)$. Use $\epsilon:=10^{-8}$. Outside direct decay we have $\nu\le u'+2\epsilon$. Set $B_0:=(u'-\nu)_+$ and choose the divisor of exponent $v'$ in the range
\[
 B_0+.00002\le v'\le\max(.1705,2B_0+.00004).
\]
The target is below $u'$ since $\nu>.406$. Take one prime if it reaches the target, and otherwise multiply primes until first crossing it. The upper bound uses the prime cap in \DHLdef{def:prime_profile_cells_and_grades}.

The three exponents in the completion estimate are at most
\[
 2.5u'-1-\nu+v'/2,\qquad u'-2\nu+v',\qquad -.00002
\]
up to $12\epsilon+o(1)$ by $R\asymp Q'/V'$ and $B_0\le u'-\nu+2\epsilon$. At $v'=.1705$ the first two are at most $-.00015$ and $1.1703-2.5T'$. At the other upper endpoint they are at most $-.00018$ and $1.99964-4T'$ up to the same slack. These bounds follow by substituting the two lower bounds on $\nu$. Hence all errors have a power saving. Use Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} as in Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes}. The two reciprocal prime factors give $\mathrm d y\,\mathrm d z/(yz)$ by partial summation. Refining the cells and changing variables gives the stated integral.
\end{proof}
\begin{definition}[Triangular subdivision]\label{def:mixed_widths_triangular_subdivision}
Split $\mathcal R$ along the first to third vertex. Divide each triangle into nine congruent triangles by the parallels through the trisection points. For a small triangle $D$ write $[D]$ for its area and let $\sum_D'$ sum over its three vertices.
\end{definition}
\begin{definition}[Charge by degree]\label{def:mixed_widths_charge_by_degree}
Put $J_j:=\sum_D [D]((\sum_D' w)(\sum_D' f_j)+\sum_D' w f_j)/12$ and $\beta_j:=10^{-10}\lceil10^{10}m_*(24/10)d^2J_j/.516\rceil$.
\end{definition}
\begin{lemma}[Five-prime charge]\label{lem:mixed_widths_five_prime_charge}
We have $0<\beta_j<.000265$ and $\mu[Z',Z']_b/.516\le\sum_{Z'}\beta_jm_{j,g}$.
\end{lemma}
\begin{proof}
The logarithm of $f_j$ is a sum of negative logarithms of positive affine functions, so $f_j$ is convex. On each triangle bound it by its affine interpolant and multiply by the nonnegative affine weight $w$. The mean products of barycentric coordinates are $1/6$ for equal and $1/12$ for unequal indices by integration on the unit simplex. Thus $J_j$ bounds the integral from above. Apply Lemma~\ref{lem:mixed_widths_weighted_pairs} with $\mu\le m_*$ from Lemma~\ref{lem:mixed_distribution_short_matrix}. The charge increases weakly with $j$ since $c_j$ decreases. As checks, the vertex sums give $10^{10}\beta_{7175}=406937$, $10^{10}\beta_{8192}=2643290$ and $10^{10}\sum_{j>K}\beta_j=853095199$.
\end{proof}
\begin{definition}[Exterior sums at a row]\label{def:mixed_widths_exterior_sums_at_row}
For $e<t\le K$ let $Y_t$ sum the exterior labels of order $r$ with $j>C_r-t$ over all $r$. Let $Z_t$ sum those with $P_r^*-t<j\le C_r-t$. Write $s:=i+o_g$ for the row of $\alpha=(i,g)$ and $z_\alpha:=z_{i,g}$.
\end{definition}
\begin{definition}[Normalized entries]\label{def:mixed_widths_normalized_entries}
Omit zero masses. Put $S_\alpha:=\mathbf e_\alpha/\sqrt{m_\alpha}$ and let $f_\alpha$ be its prime entry against the entire exterior. Put $H_d:=[(k_{l_d}/\mu_{l_d})E_{l_d}]$ and $g_{\alpha d}:=H_d(S_\alpha,Y_K)/\sqrt{k_{l_d}}$.
\end{definition}
\begin{definition}[Lists for the projection]\label{def:mixed_widths_lists_for_projection}
On $A,B'$ take $g_{\alpha d}$ for $t\ge s-n_{l_d}$ in the order of \DHLdef{def:mixed_widths_order_of_intervals}, with weights $k_{l_d}$. On $Z$ start with the empty list. In every class append $f_\alpha$ of weight one for $t\ge s$. Call the list $x_{\alpha t}$ and use $\Phi_\alpha$ of \DHLdef{def:semiprime_intervals_quadratic_cost} at $z_\alpha$.
\end{definition}
\begin{lemma}[Cost at a fixed row]\label{lem:mixed_widths_cost_at_fixed_row}
For $\tau>0$ we have $\sum_\alpha\Phi_\alpha(x_{\alpha t})\le (1+\tau)\sum_{Y_t}m_\beta/z_\beta+(1+1/\tau)\sum_{Z_t}\beta_j m_{j,g}$.
\end{lemma}
\begin{proof}
Each semiprime entry in the list can be computed with $Y_t$ in place of $Y_K$. Indeed an omitted exterior degree satisfies $i+o_g+j\le C_r+s-t\le C_r+n_{l_d}$, where the first step uses $j\le C_r-t$ and the second is the entry test. Apply \DLT{additional_mixed_width_entries}. For $s\le t$ we have
\[
 f_\alpha=[S_\alpha,Y_t]_p+e_{\alpha t},\qquad e_{\alpha t}:=[S_\alpha,Z_t]_b
\]
by the two vanishing ranges in Lemma~\ref{lem:mixed_distribution_matrix}. Here $[\cdot,\cdot]_p$ denotes the prime form. Replace $f_\alpha$ in each list containing it by $[S_\alpha,Y_t]_p$ to form $x'_{\alpha t}$.

Apply Lemma~\ref{lem:mixed_widths_joint_forms} to $Y_t+\sum_\alpha y_\alpha S_\alpha$ with arbitrary real $y_\alpha$. The ordinary comparison is available since every $U$ in $Y_t$ has $j>C_3-K$. In each form project onto the normalized rows selected for that form. The row Gram matrices in Lemmas~\ref{lem:mixed_distribution_short_matrix} and~\ref{lem:mixed_widths_joint_forms} are diagonal. Thus an entry $x$ of weight $w$ contributes $(x+\sqrt w y_\alpha)^2$. The ordinary diagonal charges $y_\alpha^2/z_\alpha$ by Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. Maximizing over the $y_\alpha$ as in \DLT{semiprime_intervals_cost_of_prefix} gives
\[
 \sum_\alpha\Phi_\alpha(x'_{\alpha t})\le\sum_{Y_t}m_\beta/z_\beta.
\]
Indeed $s_{86}=.347453815708$ by \DHLdef{def:semiprime_intervals_rational_masses}, and $.414(1+s_{86})<1$.

The form $\Phi_\alpha$ on the error alone is $e_{\alpha t}^2/D$ with $D:=1-z_\alpha/(1-z_\alpha s_{86})$ on $A,B'$ and $D:=1-z_\alpha$ on $Z$. Both exceed $.516$. The $b$ form of the rows $S_\alpha$ is $\mu$ times the identity. Applying Bessel's inequality there gives $\sum_{s\le t} e_{\alpha t}^2\le\mu[Z_t,Z_t]_b$, also valid for $\mu=0$. Use Lemma~\ref{lem:mixed_widths_five_prime_charge} and the quadratic inequality $\Phi(x+y)\le(1+\tau)\Phi(x)+(1+1/\tau)\Phi(y)$ to conclude.
\end{proof}
\begin{definition}[Reward for a short label]\label{def:mixed_widths_reward_for_short_label}
Use the prices of \DHLdef{def:price_inequality_schedule}, allowing a different $\tau$ for each $t$. For $A,B'$ put $D_d:=1-z_\alpha/(1-z_\alpha s_d)$ and $m:=86$. For $Z$ put $m:=0$, $D_0:=1-z_\alpha$. Put $R_\alpha:=0$ if $q_s=0$.
\end{definition}
\begin{definition}[Positive price]\label{def:mixed_widths_positive_price}
For $q_s>0$ set $U_\alpha:=D_m/q_s+\sum_{d=1}^m(D_{d-1}-D_d)/q_{s-n_{l_d}}$ and $R_\alpha:=1/(1+U_\alpha)$.
\end{definition}
\begin{lemma}[Mixed projection]\label{lem:mixed_width_projection}
For the bounds $F_t$ in Lemma~\ref{lem:mixed_widths_cost_at_fixed_row} at $\tau_t>0$, $P\ge\sum_{i\le e}d_i+\sum_\alpha R_\alpha m_\alpha-\sum_{e<t\le K}(q_t-q_{t+1})F_t$.
\end{lemma}
\begin{proof}
The lists are prefixes since $n_{l_d}$ decreases weakly. Multiply Lemma~\ref{lem:mixed_widths_cost_at_fixed_row} by $q_t-q_{t+1}$ and sum. For each label of positive price the weighted sum of its quadratic costs is at least $f_\alpha^2/U_\alpha$ by the identities of \DLT{semiprime_intervals_weighted_cost} with $m$ in place of $99$. Indeed the first appearances of the semiprime squares and the final prime square give weights $q_{\max(e+1,s-n_{l_d})}$ and $q_s$, respectively. For $m=0$ the cost is exactly $q_s f_\alpha^2/(1-z_\alpha)$.

The early degrees contribute their masses. Projection of the entire prime sum onto the rows gives the additional lower bound $\sum_\alpha(\sqrt{m_\alpha}+f_\alpha)^2$ by the orthogonality in \DLT{price_inequality_weighted_projection}, including orthogonality to the unpriced short pieces. Add the weighted cost bound and complete each square as in \DLT{semiprime_intervals_restoration_on_first_class}, retaining zero for unpriced labels. Subtracting the weighted exterior charges proves the claim.
\end{proof}
\begin{lemma}[Ordering at fixed degree]\label{lem:mixed_widths_ordering_at_fixed_degree}
The rewards decrease weakly from $A$ to $B'$ to $Z$. For $\tau_t\ge.001$ the charges in $F_t$ increase weakly from $U$ to $V$ to $W$.
\end{lemma}
\begin{proof}
For a common level $z$ the reciprocal price expression $U_\alpha$ increases weakly with $s$ since its coefficients are nonnegative. To compare levels, put $p_d:=q_{s-n_{l_d}}$ for $1\le d\le m$, $p_{m+1}:=q_s$. For $m>0$ and $q_s>0$ collect terms to get
\[
 U_\alpha=D_0/p_1+\sum_{d=1}^m D_d(1/p_{d+1}-1/p_d).
\]
All multipliers are nonnegative and each $D_d$ decreases with $z$. Thus $A$ dominates $B'$. Also $U_\alpha\le(1-z_\alpha)/q_s$ by telescoping, which gives the comparison with $Z$. Prices zero beyond the rows preserve this order.

At any exterior degree the charge can only pass from zero to the $Z_t$ rate and then to the $Y_t$ rate, possibly skipping a rate, since both thresholds decrease. The latter rate increases weakly in class order by \DHLdef{def:mixed_upper_bounds_levels}. It dominates the former since $\beta_j z_{j,g}<.001\le\tau_t$.
\end{proof}
\begin{definition}[Central values for the mixed profile]\label{def:mixed_profile_central_values}
Use $Q=2^{232}$, $M_0=10^{36}$ and the products of \DLT{degree_masses_contractions} in the order of \DHLdef{def:degree_masses_product}. Use the input and product floors of \DLT{degree_masses_mass_and_budget}. Write $I_0'$ for the resulting central norm.
\end{definition}
\begin{definition}[Central retained sums]\label{def:mixed_widths_central_retained_sums}
Compute the linear combinations of \DHLdef{def:mixed_evaluation_scale_and_sums} and Lemmas~\ref{lem:mixed_evaluation_mass_endpoints}, \ref{lem:mixed_evaluation_size_charges} and~\ref{lem:mixed_evaluation_large_factor_counts} before final rounding. Use $I_0'$ for normalization and the specified input lists for each product. Keep $100^k/k!$ exact, in particular $500000/3$ for $k=3$.
\end{definition}
\begin{definition}[Directed endpoints]\label{def:mixed_widths_directed_endpoints}
For a central sum $u$ use $(\lfloor M_0u\rfloor-1)_+$ below and $(\lceil M_0u\rceil+1)_+$ above. Use these integers for $l_i,u_i,g_i,h_i',h_i'',X_{ikl},N_{il}(f,k)$ and then reduce $g_i$ as in \DHLdef{def:mixed_evaluation_scale_and_sums}.
\end{definition}
\begin{lemma}[Precision of the central sums]\label{lem:mixed_widths_precision_of_central_sums}
The integers in \DHLdef{def:mixed_widths_directed_endpoints} are valid lower and upper endpoints in units of $1/M_0$.
\end{lemma}
\begin{proof}
For the Dickman floors include the additional caps $.059,.0663,.0818,.074,.1085$ in the recurrence of \DLT{degree_masses_mass_and_budget}, continuing to $jh/c$ at the indicated cap $c$. For the size tests use \DHLdef{def:mixed_evaluation_testing_probabilities} and the exact cell maxima. At the positive count nodes round the probability inputs upwards to multiples of $1/Q$, keeping the zero node rounded down as in Lemma~\ref{lem:mixed_evaluation_large_factor_counts}. In all products the input error relative to the specified list is at most $1/Q$ per entry, including the zero node. The nominal count polynomial has $s_f<1$, $p^+\le1$ and $0\le z\le.03$, so every input is below $1.04$.

Squaring and summing each of the sixteen integer factor lists gives $\sum_jY_a(j)^2<1.001N$ for every $a$. By Cauchy--Schwarz the exact and rounded coordinate polynomials have sums of absolute coefficients below $1.05$. The input error including the coefficient floor is below $2^{15}/Q$ per polynomial since $Y_a(j)<32$. Each truncated product floor costs at most $(N+1)/Q$. Telescoping through the product tree gives total error below
\[
 (36\cdot2^{15}+35\cdot2^{14})(1.05)^{36}/Q<2^{24}/Q,
\]
where each local error is multiplied only by disjoint sibling products, and truncation does not increase the sum of absolute values.

The heights have absolute value below $4096$. The erased heights have absolute value below $2^{18}$ since the grade probabilities telescope to at most one at each erased index. Their error is below $2^{20}/Q$ since at most five probability floors enter each index, the factor is below $32$ and only the final average is rounded. The absolute coefficient sum of a product is below $(1.05)^{36}<6$. Thus a contracted term with both heights, before multiplicities, has error below
\[
 (2^{24}2^{36}+12\cdot2^{18}2^{20})/Q<2^{61}/Q
\]
by expanding first the product error and then the two height errors. For a fixed ordered pair of triples the normalized multiplicities sum to one before the factor $36$ for erasure, by the counting in \DLT{degree_masses_contractions}. Hence one grade at one retained list costs below $2^{77}/Q$ after summing over $36^2$ pairs. The slice average and multiplication by $37/125$ cannot enlarge this bound. For $I$ the five signed products have combined error below $2^{80}/Q$.

The absolute multipliers of any requested numerator sum to less than $2^{21}$, including $2^3\cdot100^3/6$ for the third difference. In the same finite summations $\lfloor10^{30}I_0'\rfloor=999999999650690868031816084357$ and $|u|<2$ for each central sum. The latter check compares the absolute numerator with $2I_0'$ before division. Since $I>.99$, the normalized error is at most $(2^{98}+2\cdot2^{80})/(.99Q)<10^{-36}$ by subtracting the two quotients over the true denominator. This proves the directed endpoint assertion. The reduction of $g_i$ only lowers a lower bound.
\end{proof}
\begin{definition}[Three input lists on each side]\label{def:mixed_widths_three_input_lists_on_each_side}
Use Definitions~\ref{def:mixed_evaluation_failure_sums}, \ref{def:mixed_evaluation_individual_floors} and~\ref{def:mixed_evaluation_cumulative_floors} with \DHLdef{def:mixed_widths_directed_endpoints}. Write $s_{ig}'$ and $t_{jg}'$ for the resulting short and exterior integers, respectively.
\end{definition}
\begin{lemma}[Cumulative masses with directed endpoints]\label{lem:mixed_widths_cumulative_mass_bounds}
The lists in \DHLdef{def:mixed_widths_three_input_lists_on_each_side} are nonnegative and have the cumulative bounds of Lemma~\ref{lem:mixed_evaluation_cumulative_bounds}.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:mixed_widths_precision_of_central_sums} before multiplying by the tilt factors. For test $k$ the common exponent in \DHLdef{def:mixed_evaluation_failure_sums} is $\lceil r b_{k+1}/(2\epsilon_k)\rceil$, with $b_9$ from the individual test. For $V$ at the last test maximize this exponent with $iR_8-\lfloor .2255/\epsilon_8\rfloor$. Use the upward recurrence for $v_m$ and take the ceiling separately at each test. For each count subtract the upper endpoint of the entire forward difference with its exact multiplier. Lemmas~\ref{lem:mixed_evaluation_size_charges} and~\ref{lem:mixed_evaluation_large_factor_counts} justify these subtractions. Taking the larger floor in each grade gives the two-class lower bound by inclusion in the union.

For explicit checks on the integer sums, the total lower and upper lists give
\[
\begin{aligned}
 \sum_i l_i&=1036197321383609974728483101586937852,\\
 \sum_i u_i&=1036197321383609974728483101586962378.
\end{aligned}
\]
At each degree $0\le g_i$, $0\le h_i''\le h_i'$ and $g_i+h_i'\le l_i\le u_i$ by the indicated floors and reduction. Summing the first and the first two entries over the indicated degrees gives
\[
\begin{aligned}
 \sum_{e<i\le K}s_{iA}'&=277167486465909785286407858998819313,\\
 \sum_{e<i\le K}(s_{iA}'+s_{iB'}')&=279839176641512118361295540572221910,\\
 \sum_{j>K}t_{jU}'&=17682594017879149978555811622485929,\\
 \sum_{j>K}(t_{jU}'+t_{jV}')&=17816237677281172913382189487832740.
\end{aligned}
\]
The totals for the three entries use $l_i$ on the short side and $u_i$ on the exterior side, as required for the two signs.
\end{proof}
\begin{definition}[Two exterior integers]\label{def:mixed_widths_two_exterior_integers}
Put $X_t:=\sum_{Y_t}\lceil t_{jg}'/z_{j,g}\rceil$ and $B_t':=\sum_{Z_t}\lceil\beta_j t_{jg}'\rceil$. Define $V_t:=X_t+B_t'+2\lceil\sqrt{X_t B_t'}\rceil$.
\end{definition}
\begin{lemma}[Integer comparison]\label{lem:mixed_widths_integer_comparison}
If $10^6 B_t'\ge X_t$ at every price drop, then $M_0 P\ge\sum_{i\le e}l_i+\sum_{i,g}\lfloor R_{i,g}s_{ig}'\rfloor-\sum_{e<t\le K}\lceil(q_t-q_{t+1})V_t\rceil$.
\end{lemma}
\begin{proof}
For $\tau_t\ge.001$, apply summation by parts at each degree in Lemma~\ref{lem:mixed_width_projection}. Lemmas~\ref{lem:mixed_widths_ordering_at_fixed_degree} and~\ref{lem:mixed_widths_cumulative_mass_bounds} allow the short and exterior lists with the indicated signs. In particular the cost in integer units is bounded above by $(1+\tau_t)X_t+(1+1/\tau_t)B_t'$, with the two upward roundings taken after the class substitution. At a positive price drop with $X_t>0$ take $\tau_t:=\sqrt{B_t'/X_t}$. This is at least $.001$ and gives $X_t+B_t'+2\sqrt{X_t B_t'}$. For $X_t=0$ let $\tau_t$ tend to infinity. Rounding the square root and the weighted charge upwards and the short rewards downwards gives the assertion.
\end{proof}
\begin{lemma}[Prime score on the mixed profile]\label{lem:mixed_profile_prime_score}
For every fixed admissible $36$-tuple, \DHLdef{def:mixed_comparison_profile} gives $P>.982757127923852935683749$.
\end{lemma}
\begin{proof}
Use the following consecutive pairs $(t,10^6 q_t)$ as knots. Interpolate $1/(q_t+3/4)$ linearly between neighboring knots, extending the prices constantly before the first and after the last.
\[
\begin{array}{rr|rr|rr}
6247&12000000000&6264&2587141464&6310&933858058\\
6317&712766503&6354&270778926&6382&177727503\\
6409&126818447&6447&83300680&6451&78796373\\
6455&71210257&6460&60769257&6470&45022802\\
6494&26949635&6513&19945049&6524&17055035\\
6535&14683166&6546&12695319&6558&10868063\\
6575&8813842&6594&7118931&6617&5622859\\
6641&4479376&6665&3624767&6691&2928819\\
6718&2373262&6752&1841386&6800&1309327\\
6829&1069752&6863&843240&6898&655696\\
6938&482515&7106&46659&7125&20190\\
7140&4282&7148&423&7163&0
\end{array}
\]
The prices are nonnegative and nonincreasing. Start the two exterior sums at zero at $t=e$. For each $(j,g)$ enter $\lceil\beta_j t_{jg}'\rceil$ into $B_t'$ at $t=P_r^*+1-j$. Remove it at $t=C_r+1-j$ and then add $\lceil t_{jg}'/z_{j,g}\rceil$ to $X_t$. Ignore changes above $K$. The integer comparisons give $10^6B_t'\ge X_t$ for $6247\le t<7163$, precisely the positive drops. Round $\sqrt{X_tB_t'}$ by taking the least integer whose square is at least $X_tB_t'$.

For each positive short price form the consecutive differences of $D_d$ at the short level in the sorted order, divide by the earlier prices of \DHLdef{def:mixed_widths_positive_price} and add the final quotient before taking the reciprocal of $1+U_\alpha$. For $Z$ use the single quotient. Through $t=6500,6750,7000$ the partial sums of the rounded charges are
\[
\begin{gathered}
 119039599603687661267816771008587,\\
 1765333853438781447262797241651691,\\
 6556952858242109421407233489441643.
\end{gathered}
\]
Write $H_g$ for the sum of rounded rewards in class $g$ and $V'$ for the total rounded charge. Then
\[
\begin{aligned}
 10^{36}P&\ge\sum_{i\le e}l_i+H_A+H_{B'}+H_Z-V'\\
 &=736682431984872358217332852417816481\\
 &\quad+253813940507954078881827601873277355\\
 &\quad+1879989379353471899823870942888153\\
 &\quad+522810977680541352537514999493911\\
 &\quad-10142044926007514667772832606327653\\
 &=982757127923852935683749007627148247,
\end{aligned}
\]
where the first step follows from Lemma~\ref{lem:mixed_widths_integer_comparison}, the second evaluates the five integer sums up to $e=5645$ and $K=7174$, and the third is integer arithmetic.
\end{proof}

\begin{definition}[Earlier rows for the second and third classes]\label{def:dense_pair_earlier_rows_for_second_and_third_classes}
Keep \DHLdef{def:mixed_comparison_profile} and the classes of Definitions~\ref{def:mixed_comparison_short_classes} and~\ref{def:mixed_comparison_exterior_classes}. In \DHLdef{def:mixed_distribution_rows} take $(o_A,o_{B'},o_Z):=(0,141,645)$. Keep the intervals and their order from \DHLdef{def:mixed_widths_order_of_intervals}.
\end{definition}
\begin{lemma}[A doubly dense pair]\label{lem:doubly_dense_pair}
A pair $B',U$ of degree sum at most $H/h$ satisfies $D(2,H)$ of \DHLdef{def:mixed_comparison_density_condition} whenever $H\ge.52131$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:mixed_comparison_two_sides_of_pairing}, let $F$ be the exponent of the inclusive tail of the modulus at a prime of exponent $\lambda>H-w+.0000402$. For $\lambda\le.059$ the two sides remove at least $\lambda$ and $3\lambda/2$ below the prime by their respective size tests. For $.059<\lambda\le.0663$ they remove at least $\lambda$ and $.0885$, respectively. In both cases $F+2\lambda\le H$ by the total size bound.

For $\lambda>.0663$ the first side has at most one contributing factor, of size at most $.1085$ in logarithms. If two factors contribute on the other side, the smaller bounds $\lambda$ by $.0818$. Thus $F+2\lambda\le.1085+.1303+3(.0818)=.4842$. With at most one factor there, $F+2\lambda\le.1085+3(.1303)=.4994$ since $\lambda\le.1303$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} as in Lemma~\ref{lem:mixed_comparison_two_sides_of_pairing}.
\end{proof}
\begin{lemma}[Revised mixed ranges]\label{lem:dense_pair_mixed_ranges}
Lemmas~\ref{lem:mixed_distribution_short_matrix}, \ref{lem:mixed_distribution_matrix} and~\ref{lem:additional_mixed_width_entries} hold with \DHLdef{def:dense_pair_earlier_rows_for_second_and_third_classes}.
\end{lemma}
\begin{proof}
For short pairs a side $A$ or $B'$ gives order one up to $2K=14348$. A $Z$ row against any short $Z$ has total degree at most $2K-645<T$. Thus all row diagonals, row orthogonality and prime orthogonality against the unpriced short pieces used in \DLT{price_inequality_weighted_projection} persist.

The exterior ranges of $A$ are unchanged. Against $U$ the second class uses order two since $C_3-141=C_2$ and $P_3^*-141=14387\le P_2^*$. Lemma~\ref{lem:doubly_dense_pair} applies both at the two original order-two limits and at the order-two endpoints for $C_2+n_l$ in \DLT{additional_mixed_width_entries}. Against $V,W$ use order one since $C_2-141=14341<C_1$ and $P_2^*-141=14286<P_1^*$. The signed and semiprime comparisons use the same subtraction of $141$, including after adding $n_l$.

Against $V,W$ a $Z$ row uses $C_2-645=T$ and $P_2^*<C_2$. Here $Th=.4999697265625<.49999$, so order zero suffices even at equality. Against $U$ both $C_3-645<C_1$ and $P_3^*-645<P_1^*$ hold. The single density proof of Lemma~\ref{lem:mixed_comparison_one_side_of_pairing} from the $U$ side still applies since $(K-645)h+.2783<.51844$. Thus the same distribution estimates and diagonal computations apply to all the required pairs.
\end{proof}
\begin{definition}[Levels on short rows]\label{def:dense_pair_levels_on_short_rows}
Write $c(y):=\min(.74995-1.75y,.95730-2.5y)$. At size $y=t_i$ use the level $z_{i,g}:=\min(.414,1.24590-3.5y)$ on $A,B'$ and $z_{i,Z}:=c(y)$ on $Z$.
\end{definition}
\begin{definition}[Levels on the exterior]\label{def:dense_pair_levels_on_exterior}
For $e<t\le K$ put $d_0:=.27785$, $m_t:=(C_3+1-t)h$ and $a_t(y):=\min(.004,1.5(y+\min(m_t,d_0)-2d_0)_+)$. At $y=t_j$ put $z_{j,U}(t):=1.24990-3.5y+a_t(y)$.
\end{definition}
\begin{definition}[Other exterior levels]\label{def:dense_pair_other_exterior_levels}
At $y=t_j$ use $z_{j,V}(t):=\min(c(y),1.24590-3.5y)$ and $z_{j,W}(t):=\min(c(y),1.22750-3.5y)$. Use the exterior levels only on $Y_t$ in \DHLdef{def:mixed_widths_exterior_sums_at_row}.
\end{definition}
\begin{lemma}[Two exterior labels of the first class]\label{lem:dense_pair_two_exterior_labels_of_first_class}
For $U$ labels of sizes $x_1,x_2$ in $Y_t$, $a_t(x_1)+a_t(x_2)\le1.5(x_1+x_2-2d_0)_+$.
\end{lemma}
\begin{proof}
Both sizes are at least $m_t$. For $m_t\ge d_0$, each summand is at most $1.5(x_i-d_0)$. Otherwise a single positive summand is bounded by the right side since the other size is at least $m_t$. If both are positive, their sum is at most $1.5(x_1+x_2+2m_t-4d_0)$, giving the bound since $m_t<d_0$.
\end{proof}
\begin{definition}[Parameters for a pair of levels]\label{def:dense_pair_level_parameters}
For two labels among the rows and $Y_t$ write $y_1,y_2$ for their sizes and $z_1,z_2$ for their levels. Set $T':=y_1+y_2$, $b_i':=z_i+3.5y_i$, $u:=\log_x Q'$ and $\nu:=\log_x N'$ in \DHLdef{def:mixed_upper_bounds_completion}.
\end{definition}
\begin{lemma}[Density for the ordinary sum]\label{lem:dense_pair_density_for_ordinary_sum}
For $u\ge.499995$ with at least one $A,B'$ or $U$ side, single density holds at width $\delta:=T'-u+g+2\cdot10^{-7}$ for the choices of $g$ below.
\end{lemma}
\begin{proof}
Use $g:=.000041$ for $A$. For $B'$ at size $y$ take $g:=\max(.000041,.217-y)$. Through the last tested threshold the respective tests supply at least $\lambda$ below each prime of exponent $\lambda>\delta$. Above that threshold the inclusive tail on the selected side plus $\lambda$ is at most $.197$ for $A$ and $.217$ for $B'$ when it contributes. If it does not contribute, use $\lambda\le.1705<y$. Thus the two tails together plus $\lambda$ are at most $T'+g$. The density criterion follows by Lemma~\ref{lem:rescaled_factors_insertion_at_any}, using $u$ for the dyadic lower endpoint as in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}.

For the remaining pairs with a $U$ side use $g:=.000041$ against $U,V$, and $g:=.0092$ against $Z,W$. For two $U$ sides use the tail calculation of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. Through $.059$ one $U$ side suffices by its size tests. Above $.059$ its tail plus $\lambda$ is at most $.2783$ if it contributes, while its size is at least $7450h>.2783-.0092$. Against $V$ the other tail is at most $.2255$, so their bound $.2783+.2255$ is less than $T'$ since both degrees exceed $K$. A missing $U$ contribution again uses $\lambda\le.1705$.
\end{proof}
\begin{lemma}[Level sums with single density]\label{lem:dense_pair_level_sums_with_single_density}
For the pairs of \DLT{dense_pair_density_for_ordinary_sum}, $b_1'+b_2'+2g<2.4999$ except possibly on $U,U$ with $T'>2d_0$. There $z_1+z_2\le1.66625-2T'$.
\end{lemma}
\begin{proof}
On $A,B',V$ we have $b_i'\le1.24590$, on $U$ we have $b_i'\le1.25390$, and on $W$ we have $b_i'\le1.22750$. A $Z$ row has $b_i'\le.74995+1.75(K-645)h<1.163$. For a $B'$ side with $g>.000041$ the cap gives $b_i'+2g\le.414+3.5y+2(.217-y)<1.174$. Thus outside $U,U$ the remaining maxima are bounded by $1.24590+1.25390+.000082$ and $1.25390+1.22750+.0184$, both below $2.4999$.

For $U,U$ apply \DLT{dense_pair_two_exterior_labels_of_first_class}. Up to $2d_0$ the two increments vanish. Above it,
\[
 z_1+z_2\le2(1.24990)-3.5T'+1.5(T'-2d_0)=1.66625-2T',
\]
where the first step uses the bound on the increments and the second substitutes $d_0=.27785$.
\end{proof}
\begin{lemma}[Ordinary limit]\label{lem:dense_pair_ordinary_limit}
On the rows and $Y_t$ the ordinary limit $\operatorname{diag}(m_\alpha/z_\alpha)$ dominates the sum in Lemma~\ref{lem:mixed_widths_joint_forms}.
\end{lemma}
\begin{proof}
Fix $t$. Use Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} at these levels. We have $u\le T'+o(1)$ and $\nu\ge1-z_1-z_2-o(1)$. For $u<.499995$ the small modulus argument in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} applies since every level is at most $.414$. Throughout use $\epsilon:=10^{-8}$ and direct decay for $\nu>u+2\epsilon$.

Suppose $u\ge.499995$. For two sides in $\{Z,V,W\}$ we have $z_i\le c(y_i)$, so
\[
 \nu\ge\max(1.75T'-.49990,2.5T'-.91460)-o(1).
\]
Use the divisor selection of Lemma~\ref{lem:mixed_widths_weighted_pairs} with $B_0:=(u-\nu)_+$. Here $T'\ge.499995-o(1)$ still gives $\nu>.375$ and $B_0+.00002<u$. Thus a divisor crosses the target with exponent at most $\max(.1705,2B_0+.00004)$. At the two upper endpoints the first completion exponent is at most $-.00015$ and $-.00018$, respectively, up to $12\epsilon+o(1)$. The second is bounded by $1.1703-2.5T'$ and $1.99964-4T'$, respectively, up to the same slack. These and the third exponent $-.00002$ still give a power saving.

For all other pairs use \DLT{dense_pair_density_for_ordinary_sum}. When $b_1'+b_2'+2g<2.4999$ we have $\nu>3.5T'-1.4999+2g-o(1)$. For $\nu\le.5$ this implies $\nu>.25+7\omega+2\delta$ with $\omega:=(u-.5)_+/2+10^{-7}$, since $u\ge.499995$ and $u\le T'+o(1)$. Use Lemma~\ref{lem:single_smooth_factor_estimate} with the separation and primitive mean estimate of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. For $\nu>.5$ the same completion proof there works with $g\le.013$. Specifically, the first two exponents are at most
\[
 3T'-1.5\nu-1+(g+.000021)/2,\qquad 2T'-3\nu+g+.000021
\]
up to $8\epsilon+o(1)$. At $T'\le.58$ use $\nu>.5$ and otherwise $\nu>3.5T'-1.4999-o(1)$. Both bounds are strictly negative. The target interval lies below $u$ since $T'\le.592$ and $u\ge.499995$.

For the remaining $U,U$ pairs we have $T'>.5557$ and $\nu\ge2T'-.66625-o(1)$ by \DLT{dense_pair_level_sums_with_single_density}. Use completion also when $\nu\le.5$. Indeed $B_0+.00002+\delta<.112<u$, so single density supplies a divisor with exponent between $B_0+.00002$ and $B_0+.00002+\delta$ up to dyadic errors. Substitution in Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} gives the same two exponents above and third exponent $-.00002$ up to $8\epsilon+o(1)$. Now $g=.000041$ and the first two are at most $-.0005935$ and $1.998812-4T'$ up to this slack. This completes the error estimates. All levels are at most $.414$, so the domination follows as in Lemma~\ref{lem:mixed_widths_joint_forms} by decreasing them first by a common arbitrarily small amount.
\end{proof}
\begin{definition}[Exterior cost at each price drop]\label{def:dense_pair_exterior_cost_at_each_price_drop}
Use $Y_t,Z_t$ of \DHLdef{def:mixed_widths_exterior_sums_at_row} and $R_{i,g}$ of Definitions~\ref{def:mixed_widths_reward_for_short_label} and~\ref{def:mixed_widths_positive_price} with the revised rows and short levels. In \DHLdef{def:mixed_widths_two_exterior_integers} take $X_t:=\sum_{Y_t}\lceil t_{jg}'/z_{j,g}(t)\rceil$. Keep $B_t'$ and form $V_t$ with this $X_t$.
\end{definition}
\begin{lemma}[Comparison with varying exterior levels]\label{lem:dense_pair_comparison_with_varying_exterior_levels}
Lemma~\ref{lem:mixed_widths_integer_comparison} holds with \DHLdef{def:dense_pair_exterior_cost_at_each_price_drop} under the same price drop test.
\end{lemma}
\begin{proof}
At fixed $t$ use Lemmas~\ref{lem:dense_pair_mixed_ranges} and~\ref{lem:dense_pair_ordinary_limit} for the vanishing entries and the ordinary comparison in Lemma~\ref{lem:mixed_widths_cost_at_fixed_row}. The prime and semiprime entries in each list use the original sums without auxiliary divisors. They are therefore independent of the exterior levels. The quadratic form on the left depends only on the fixed short levels, with $D>.516$ since $z_\alpha\le.414$. Thus only the ordinary charge on $Y_t$ changes with the choice of exterior levels. Lemma~\ref{lem:mixed_widths_five_prime_charge} still bounds the error on $Z_t$. The summation over price differences in Lemma~\ref{lem:mixed_width_projection} consequently uses the same lists and gives the rewards just defined.

For each degree the two first classes have equal levels and ordered offsets. If $Z$ has positive price, then $5646h\le t_i\le6529h<.236$. Here $c(t_i)<.394$ and both other levels are $.414$. The bound $U_\alpha\le(1-z_\alpha)/q_s$ in Lemma~\ref{lem:mixed_widths_ordering_at_fixed_degree} therefore gives the reward order also for $Z$. Zero prices preserve this order. At each $t$, the exterior levels decrease weakly from $U$ to $V$ to $W$ at a common degree. The thresholds are unchanged and $\beta_j z_{j,g}(t)<.001$, so the charges increase weakly in the same order for $\tau_t\ge.001$. Apply summation by parts with Lemma~\ref{lem:mixed_widths_cumulative_mass_bounds}, then choose $\tau_t$ and round as in Lemma~\ref{lem:mixed_widths_integer_comparison} separately at each positive drop.
\end{proof}
\begin{lemma}[Prime score with earlier rows]\label{lem:dense_pair_prime_score_with_earlier_rows}
For every fixed admissible $36$-tuple, \DHLdef{def:mixed_comparison_profile} gives $P>.983054686965498624819929$.
\end{lemma}
\begin{proof}
Use the $36$ knots, interpolation and constant extensions in the proof of Lemma~\ref{lem:mixed_profile_prime_score}. Retain the integers of \DHLdef{def:mixed_widths_three_input_lists_on_each_side}. For each short degree $e<i\le K$ use $s=i,i+141,i+645$ in the three classes, respectively. For each positive price on $A,B'$ evaluate $D_d$ at the revised short level with the $86$ intervals ordered as in \DHLdef{def:mixed_widths_order_of_intervals}. Divide the successive differences by $q_{s-n_{l_d}}$ and the final term by $q_s$ as in \DHLdef{def:mixed_widths_positive_price}. Use the single quotient for $Z$ and zero reward at zero price. Put $H_g:=\sum_{e<i\le K}\lfloor R_{i,g}s_{ig}'\rfloor$.

At each of the $916$ drops $6247\le t<7163$ start $X_t$ at zero. For each $r$ sum from $j=\max(K+1,C_r+1-t)$ through $8192$, taking the ceiling separately at each $j$ with the level at $t$. For $B_t'$ use $\max(K+1,P_r^*+1-t)\le j\le\min(8192,C_r-t)$. Comparing integers gives $10^6B_t'\ge X_t$ throughout and
\[
 \sum_{t=6247}^{7162} X_t=3377942753342015587889144520528146945.
\]
Take the least nonnegative integer with square at least $X_tB_t'$ in $V_t$. Put $V':=\sum_{t=6247}^{7162}\lceil(q_t-q_{t+1})V_t\rceil$. The partial sums through $6500,6750,7000$ are respectively
\[
\begin{gathered}
 108097330157555870966114721389506,\\
 1702097215157065217815843725902451,\\
 6392539378239797214487410060378985.
\end{gathered}
\]
We obtain
\[
\begin{aligned}
 10^{36}P&\ge\sum_{i\le e}l_i+H_A+H_{B'}+H_Z-V'\\
 &=736682431984872358217332852417816481\\
 &\quad+253753415897904224417136353711251699\\
 &\quad+2023868353677614217574818138143820\\
 &\quad+538007348379915334459601160719019\\
 &\quad-9943036619335487366573979775762074\\
 &=983054686965498624819929645652168945,
\end{aligned}
\]
where the first step follows from \DLT{dense_pair_comparison_with_varying_exterior_levels}, the second evaluates the five rounded sums, and the third is integer arithmetic.
\end{proof}

\subsection{An incidence estimate with two freely chosen divisors}\label{subsec:divisor_incidence}

\begin{definition}[Coefficients]\label{def:divisor_incidence_coefficients}
Fix $c>0$ and let $MN\asymp x$ with $x^c\le N\le x^{1/2}$. Take divisor-bounded coefficients $\alpha,\beta$ at $M,N$, respectively, as in \DHLdef{def:coefficient_sequences}. Assume $\beta$ has property $S$ of \DHLdef{def:siegel_walfisz_property}. Let $a$ be a coherent primitive class.
\end{definition}

\begin{definition}[Moduli]\label{def:divisor_incidence_moduli}
Let $\mathcal D$ be a set of squarefree moduli $rq$ with one such split chosen for each. Take $r\asymp R$, $q\asymp Q$, $R\le Nx^{-c}$, $Q\le N$, $RQ^2\le x^{1-c}$ and $RQ\ge x^{1/2+c}$.
\end{definition}

\begin{definition}[Divisors]\label{def:divisor_incidence_divisors}
Choose one $d\mid r$ per $r$ of size $\Delta$, and $v_*,w_*\mid q$ of sizes $V_*,W_*$, respectively. All sizes are up to constant factors. The choices may coincide. Write $S_*:=V_*W_*$, $H_0:=RQ^2/M$, $K:=MH_0S_*/\Delta$ and $J:=1+H_0 S_*\Delta/N$.
\end{definition}

\begin{definition}[Scale conditions]\label{def:divisor_incidence_scale_conditions}
Require each of the quantities
$H_0/S_*$, $\Delta H_0^2/N$, $J K^{1/2}H_0^2/N$ and $J K^{3/2}H_0^2/(N\Delta)$ to be at most $x^{-c}$.
\end{definition}

\begin{definition}[Conventions]\label{def:divisor_incidence_conventions}
Write $e_b(t):=\exp(2\pi it/b)$, with modular division. Take $0<\varepsilon\ll c$ small enough. Allow $x^{O(\varepsilon)+o(1)}$ in $\ll_*$. Use $D(\alpha*\beta;a,b)$ for the progression sum at $a\bmod b$ minus its coprime mean.
\end{definition}

\begin{lemma}[Two divisors]\label{lem:divisor_incidence_two_divisors}
For $A>0$, the data of Definitions~\ref{def:divisor_incidence_coefficients}--\ref{def:divisor_incidence_conventions} give $\sum_{b\in\mathcal D}|D(\alpha*\beta;a,b)|\ll_A x(\log x)^{-A}$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:divisor_incidence_dispersion_reduction} and~\ref{lem:divisor_incidence_second_cauchy_inequality}, it suffices to apply \DLT{divisor_incidence_saving_for_reduced_sum}. Its inputs include the window and fraction estimates of Lemmas~\ref{lem:incidence_window_bound} and~\ref{lem:incidence_fraction_bound}. The four strict scale inequalities absorb $x^{O(\varepsilon)+o(1)}$ after decreasing $\varepsilon$.
\end{proof}

\begin{definition}[Paired moduli]\label{def:divisor_incidence_paired_moduli}
For $rq_1,rq_2$ in a common block let $q_0:=(q_1,q_2)$, $m_i:=q_i/q_0$, $D_0:=rq_0m_1m_2$ and $H:=x^\varepsilon H_0/q_0$. For a nonzero integer $\ell$ with $|\ell|\ll N/R$ let $\kappa:=(q_0,\ell)$ and $n':=n+\ell r$.
\end{definition}

\begin{definition}[Compatibility]\label{def:divisor_incidence_compatibility}
For coherent primitive classes $c_1,c_2$, let $C(n)$ indicate that $a/n$, $c_1/n$, $c_2/n'$ exist and agree on overlaps modulo $r,q_1,q_2$, respectively. Denote their common lift modulo $D_0$ by $\rho(n)$.
\end{definition}

\begin{definition}[Nonzero frequencies]\label{def:divisor_incidence_nonzero_frequencies}
Fix $q_0,\ell$ and a nonnegative majorant $\psi$ on the normalized support of $\alpha$, with $\psi$ smooth and compactly supported. Set $P_h(D):=(H_0/q_0)(M/D)\widehat\psi(hM/D)$, with the Fourier convention $e^{-2\pi it\xi}$. Let $|\theta_i(r,q_i)|\le1$ be supported on the chosen splits.
\end{definition}

\begin{definition}[Dispersion sum]\label{def:divisor_incidence_dispersion_sum}
Over the paired moduli and the nonzero modes define
\[
 \mathcal S:=\sum_{r,q_1,q_2}\theta_1\overline{\theta_2}
 \sum_n\beta(n)\overline{\beta(n')} C(n)
 \sum_{0<|h|\le H} P_h(D_0)e_{D_0}(h\rho(n)).
\]
\end{definition}

\begin{lemma}[Dispersion reduction]\label{lem:divisor_incidence_dispersion_reduction}
For \DLT{divisor_incidence_two_divisors} it suffices to save a fixed power of $x$ over $RN\kappa(Q/q_0)^2$ in $|\mathcal S|$, uniformly after moving small primes from $q$ into $r$.
\end{lemma}
\begin{proof}
Use the averaging in \DHLdef{def:incidence_dispersion} with the specified splits. Discard moduli whose part on primes up to $D_*:=\exp((\log x)^{1/3})$ exceeds $\exp((\log x)^{2/3})$. Such moduli have at least $(\log x)^{1/3}$ distinct prime factors. The progression and total divisor moments of \DLT{divisor_moment_bounds} give an arbitrary logarithmic saving. Move the remaining small primes of $q$ into $r$, replacing $v_*,w_*$ by their intersections with the new $q$. Subdivide all sizes dyadically. The scales change by $x^{o(1)}$, so we can first decrease $c$. Each enlarged $r$ retains a divisor of size $\Delta$. Fix one anew per enlarged $r$.

Replace the coprime mean at $rq$ by the average over unit classes modulo $q$ at the prescribed class modulo $r$. The cost summed over the block is $\ll_A x(\log x)^{-A}$ by \DLT{classical_bilinear_range} at $r\ll x^{1/2-c}$, with weights $1/\varphi(q)$. Indeed the extra restriction $(mn,q)=1$ can first be dropped in both terms of this difference. For $p\mid q$ the cost before the weight is
$\ll (x/(rp))\tau(r)^{O(1)}(\log x)^{O(1)}$
by the progression divisor bound at $rp$ and the ordinary divisor bound in the mean. Here $rp\le rq\ll x^{1-c}$ and $p>D_*$. Summing saves every logarithmic power.

Average the auxiliary class coherently by choosing one independent unit at each prime. For each fixed choice, take signs and apply Cauchy--Schwarz over $r$ and the argument of $\alpha$, majorizing its support by $\psi$. The first squared factor is $\ll RM(\log x)^{O(1)}$. In the second factor expand the difference of the two classes. The two arguments of $\beta$ differ by $\ell r$. When $\ell=0$, count $mn$ in one progression modulo $D_0\ll RQ^2\ll x^{1-c}$. The resulting bound is $\ll_* x$, since
$\sum_{r,q_1,q_2}D_0^{-1}\ll(\log x)^{O(1)}$
by grouping by $q_0$. This saves a power against $MN^2/R$.

When $\ell\ne0$, Poisson summation on the class $\rho(n)$ gives the weight $(M/D_0)\widehat\psi(hM/D_0)$. Rapid decay permits the truncation in \DHLdef{def:divisor_incidence_dispersion_sum}. At frequency zero the terms with $q_0=1$ cancel between the four choices of classes. For $q_0>1$ use the compatibility congruence. For each $n$ it fixes $\ell\bmod q_0$, when the unit masks hold. Thus there are $O(N(1+N/(Rq_0)))$ pairs. The unrestricted sum of $|\beta(n)\beta(n')|^2$ over these ranges is $\ll (N^2/R)(\log x)^{O(1)}$ by Cauchy and fourth moments. A further Cauchy gives a saving of $(R/N+1/D_*)^{1/2}$ against $N^2/R$ up to logarithms. Sum the weights $M/D_0$ as above.

For the other modes the multiplier of $|\mathcal S|$ is $q_0/H_0$. Summing $\kappa$ over $1\le|\ell|\ll N/R$ gives $O((N/R)\tau(q_0))$ by divisor expansion. With $|\mathcal S|$ replaced by its benchmark the total is bounded by
\[
 \frac{MN^2}{R}\sum_{q_0\le 2Q}\frac{\tau(q_0)}{q_0}
 \ll\frac{MN^2}{R}(\log x)^2
\]
up to a constant. 
\end{proof}

\begin{definition}[Inner divisors]\label{def:divisor_incidence_inner_divisors}
Take $b_1:=(v_*(q_1),m_1)$ and $b_2:=(w_*(q_2),m_2)$, on the respective moduli. Set $m_i=a_i b_i$, $b=b_1b_2$. Use dyadic scales $A,S$ for $a_1a_2,b$ so $AS\asymp (Q/q_0)^2$ and $S_*/q_0^2\ll S\ll S_*$.
\end{definition}

\begin{definition}[Doubled variables]\label{def:divisor_incidence_doubled_variables}
Use primes to denote the second copy of the inner variables, with the outer variables $r,a_1,a_2,n$ shared. Suppose $(m_i^{\vphantom\prime}m_i',m_j^{\vphantom\prime}m_j')=1$ for $i\ne j$. Let $v:=(b,b')$, $y:=(hb'-h'b)/v$, $r=d r_1$ and $m:=r_1 q_0 a_1a_2[b,b']$, with brackets denoting least common multiple.
\end{definition}

\begin{definition}[Local phases]\label{def:divisor_incidence_local_phases}
Let $A_0$ agree with $a,c_1,c_2$ on $r_1,q_0a_1[b_1,b'_1],a_2[b_2,b'_2]$, respectively. On those same factors let $B$ agree with $0,0,\ell r_1$. Let $\mathcal C_d(n)$ denote compatibility for both copies and let $\Psi$ be a fixed smooth majorant at scale one for the normalized support of $\beta$.
\end{definition}

\begin{definition}[Frequency weights]\label{def:divisor_incidence_frequency_weights}
For fixed $r_1,a_1,a_2,b_1,b_2,b'_1,b'_2$ let $c_y$ be the sum of arbitrary coefficients of modulus at most one over pairs $0<|h|,|h'|\le H$ giving $y$.
\end{definition}

\begin{definition}[Reduced sum]\label{def:divisor_incidence_reduced_sum}
Define
\[
 T:=\sum_{d\asymp\Delta}^{*}|\sum_{y\ne0}c_y\sum_n\Psi(n/N)\mathcal C_d(n)
 e_d(\frac{a(d)y}{mn})e_m(\frac{A_0 y}{d(n+Bd)})|.
\]
\end{definition}

\begin{definition}[Star convention]\label{def:divisor_incidence_star_convention}
The star requires $d$ squarefree and $(d,m)=1$. All $c_y$ are independent of $d$. The integer $m$ is squarefree, with $m\asymp MH_0 S/(q_0 v\Delta)$.
\end{definition}

\begin{lemma}[Second Cauchy inequality]\label{lem:divisor_incidence_second_cauchy_inequality}
For \DLT{divisor_incidence_dispersion_reduction} it suffices to save a fixed power over $\Delta q_0\kappa vN$ in $T$.
\end{lemma}
\begin{proof}
Color the primes independently in two colors. Require the prime divisors of $m_1$ to have the first color and those of $m_2$ the second. Multiplication by $2^{\omega(m_1m_2)}$ and averaging recovers every original term because $(m_1,m_2)=1$. This multiplier is $x^{o(1)}$. For fixed colors, both copies in a subsequent square obey the cross-coprimality of \DHLdef{def:divisor_incidence_doubled_variables}.

Apply Cauchy over $r,a_1,a_2,n$, keeping the factors $b_1,b_2,h$ inside. Keep the congruence and unit masks inside as well. Compatibility at $q_0$ gives at most $\kappa$ classes of $n$, since $(c_2-c_1,q_0)$ must divide $\ell$. Thus the first squared factor costs $\ll_* RAN\kappa/q_0$ by $q_0\ll N$. In the second use $\Psi(n/N)$ and expand. When $y=0$, choosing $h,b'$ determines $h',b$ up to divisor multiplicity. The contribution to the square divided by the squared benchmark is
$\ll_* H/(q_0^2 S)\ll_*H_0/S_*$.

For $y\ne0$ combine the two phases over $dm$. Their numerators acquire multipliers $b'/v,b/v$ upon passing to this common denominator. At primes occurring in only one modulus the other multiplier vanishes. At every common prime the two residues agree by compatibility and the color restriction. The Chinese remainder theorem gives the two characters in $T$. The size of $m$ follows from $a_1a_2 b\asymp(Q/q_0)^2$ and $[b,b']=bb'/v$.

Choose one $d$ for each $r$. Remove all frequency-independent outer coefficients by taking the absolute value for fixed $d$ outside the frequency sum. The remaining product of two $P$ weights has size $O(1)$ and derivative $O(1/\Delta)$ as a function of $d$, by rapid decay of $\widehat\psi$ and its derivative. Write this product as its left endpoint value plus the integral of its derivative against a common half-interval indicator. For each integration point the coefficients are now independent of $d$ after scaling the derivative by $\Delta$. Taking the triangle inequality outside the frequency sum gives the reduction to $T$.

On a dyadic block $v\asymp v_0$ there are $\ll_* S^2/v_0$ pairs $b,b'$ by counting multiples. Summing the proposed bound over these pairs, $O(A)$ choices up to divisor factors, and $O(R/\Delta)$ choices of $r_1$, then multiplying by the first squared factor, gives $\ll_* (RN\kappa AS)^2$. A fixed power saving therefore suffices.
\end{proof}

\begin{definition}[Frequency sectors]\label{def:divisor_incidence_frequency_sectors}
Restrict $y$ to one sign and $|y|\asymp Y$. Let $w:=(d,y)$, $e:=d/w$, $\lambda:=y/w$ and $C_w:=\sum_{w\mid y}|c_y|^2$ on this block.
\end{definition}

\begin{lemma}[Energy]\label{lem:divisor_incidence_energy}
One has $\sum_w C_w\ll_* q_0vH^2$.
\end{lemma}
\begin{proof}
The solutions to a fixed nonzero $y$ form a progression with steps $b/v,b'/v$ in the two coordinates. Their number is $\ll 1+Hv/S\ll_* q_0v$ by $S\gg S_*/q_0^2$ and $S_*\ge H_0$. Cauchy on each fiber and the $O(H^2)$ pairs give the bound, since each $y$ has $x^{o(1)}$ positive divisors.
\end{proof}

\begin{definition}[Positive sum]\label{def:divisor_incidence_positive_sum}
For squarefree $w$ coprime to $m$, use squarefree $e\asymp\Delta/w$ coprime to $mw$ and all residues $j\bmod e$. Define
\[
 U_w:=\sum_{e,j}|\sum_{(\lambda,e)=1}c_{w\lambda}
 \sum_{n\equiv j\lambda\bmod e}\Psi(n/N)\mathcal C_{we}(n)
 e_m(\frac{A_0\lambda}{e(n+Bwe)})|^2.
\]
\end{definition}

\begin{lemma}[Divisor sectors]\label{lem:incidence_divisor_sectors}
On a signed block $T\ll \sum_w (\Delta/w)\sqrt{U_w}$.
\end{lemma}
\begin{proof}
The first character of $T$ is $e_e(a(we)\lambda/(mn))$. Since $(\lambda,e)=1$ and $n$ is a unit modulo $e$, the congruence $n\equiv j\lambda\bmod e$ makes this $e_e(a(we)/(mj))$. Take absolute values separately for each $w,e,j$. The number of pairs $e,j$ is $O((\Delta/w)^2)$, so Cauchy gives the result. Nonunit $j$ contribute zero.
\end{proof}

\begin{definition}[Input fractions]\label{def:divisor_incidence_input_fractions}
For $f\mid w$, set $V:=Nw/(f q_0\Delta)$. Let $w_2$ be the full part of $|\lambda|$ supported on primes dividing $m$. Write $g:=(w_2,m/q_0)$, $q':=m/(q_0g)$, $\lambda=t w_2 u$ and $e=t E$ for $t\mid (e,\lambda/w_2)$.
\end{definition}

\begin{lemma}[Incidence coordinates]\label{lem:divisor_incidence_coordinates}
After expanding unit masks the rows are $E,j$ with input $(k+\widehat B)/(w_2 u)$ modulo $q'$.
\end{lemma}
\begin{proof}
First remove $(n,e)=1$ by enlarging the sum over $j$ to all residues without that mask. For each unit $j$ the inner sum is unchanged. Expand $(n,w)=1$ by summing $\mu(f)$ over $f\mid(n,w)$, and write $n=f n_1$. Apply divisor Cauchy in $f$. The shared congruence at $q_0$ gives at most $\kappa$ lines $n_1=\zeta e+q_0 n_2$, with $0\le\zeta<q_0$. They are independent of $e$, since after division by $e$ the equation is
$(c_2-c_1)f\zeta\equiv c_1\ell w r_1\bmod q_0$
with the two unit conditions there. Fix also $e\bmod q_0$ and apply Cauchy over the lines. The character modulo $q_0$ now depends on $\lambda$ and the fixed data alone.

Relabel $j$ by multiplication by $(f q_0)^{-1}\bmod e$, and take $n_2=j\lambda+ek$ with $0\le j<e$. On $m/q_0$ define $\widehat B:=(\zeta+Bw/f)/q_0$. Before removing $g$ the character on $m/q_0$ has argument
\[
 \frac{A_0\lambda}{f q_0^2 e(j\lambda+e(k+\widehat B))}.
\]
At primes of $g$ its phase is zero and the mask is $(k+\widehat B,g)=1$, independent of the row. There are $x^{o(1)}$ possible $w_2$. Indeed for $|\lambda|\le x^L$ their number is at most $x^{L\delta}\prod_{p\mid m}(1-p^{-\delta})^{-1}=x^{L\delta+o(1)}$ for every fixed $\delta>0$.

After Cauchy over $w_2$, expand $(e,\lambda/w_2)=1$ by summing $\mu(t)$ over the common divisors. Cauchy costs at most $\tau(e)$ per row. Now $(t,mw)=1$. Removing $g$ and using \DHLdef{def:divisor_incidence_input_fractions} gives
\[
 e_{q'}(\frac{A_0/(f q_0^2 g t)}
 {E j+E^2(k+\widehat B)/(w_2 u)}).
\]
The denominator must be a unit, exactly the remaining pole condition. In each positive square we may now drop the restrictions on $E$ apart from its fixed class modulo $q_0$ and the unit mask in the operator. This last enlargement is made after all row-dependent coprimality tests have been separated.
\end{proof}

\begin{lemma}[Window estimate]\label{lem:divisor_incidence_window_estimate}
$U_w\ll_*\kappa^2(Nw/\Delta) C_w ((\Delta/w)^2+J K^{1/2}\Delta/w+J K^{3/2})$.
\end{lemma}
\begin{proof}
Use the variables of \DLT{divisor_incidence_coordinates}. The range is $|u|\asymp U:=Y/(w w_2 t)$. At most $O(H^2)$ different denominators occur. Since $H\ge1$ in a nonempty block, $q_0\le x^\varepsilon H_0$ and
\[
 \frac{H^2}{V} \le \frac{x^{2\varepsilon}H_0^2\Delta}{q_0N}<1,\qquad
 \frac{UV}{q'}=\frac{YNg}{f w_2 t\Delta m}
 \ll \frac{x^\varepsilon N}{M}.
\]
The second estimate uses $Y\ll HS/v$, the size of $m$ in \DHLdef{def:divisor_incidence_star_convention} and $g\le w_2$. In particular $V\ge1$.

Subdivide $j/e\in[0,1]$ into $O(J_f)$ intervals of width at most $1/J_f$, where $J_f:=1+Y/(wV)\ll x^\varepsilon J$ by $f\le w$, $S\ll S_*$ and $v\ge1$. On an interval of center $\tau$, $k+\tau\lambda+\zeta/q_0=O(V)$. The weight $\Psi(n/N)$ can be separated into bounded row weights and bounded input weights at constant total cost. Indeed, on a fixed compact box its argument before applying $\Psi$ equals
\[
 \frac{we}{\Delta}(\frac{k+\tau\lambda+\zeta/q_0}{V}
    +J_f(j/e-\tau)\frac{w\lambda}{Y}\frac{Y}{w V J_f}).
\]
The last scalar is at most one. Insert smooth compact cutoffs equal to one on the occurring ranges and take a Fourier series in the four bounded variables. Uniform bounds for derivatives of order up to six give a bounded sum of absolute Fourier coefficients. The allowed $k$ intervals depend only on $\lambda$ and the center.

For each separated term the fraction bound in Lemma~\ref{lem:incidence_fraction_bound} gives squared input norm
$\ll_* V\sum_u|c_{w t w_2 u}|^2$,
where $w_2$ is fixed at its exact value. The constant unit $w_2^{-1}$ merely permutes the residues. Sum over $t,w_2$ using uniqueness of $w_2$ and the divisor bound for $t$, giving $\ll_* V C_w$.

Parametrize $E$ in its progression modulo $q_0$. The affine change has determinant $q_0$, a unit modulo $q'$. A nonnegative smooth majorant for the rows has sheared lengths
$\Delta/(w t q_0)$ and $\Delta/(wJ_f)$, since $|j-\tau tE|\ll\Delta/(wJ_f)$. Apply Lemma~\ref{lem:incidence_window_bound}. The areas sum to $O((\Delta/w)^2)$, while the remaining terms cost $\ll_*J(K^{1/2}\Delta/w+K^{3/2})$ since $q'\ll K$. This estimate also covers $q'=1$ by direct row counting. The $e$ classes and the line sums cost at most $q_0\kappa^2$, including Cauchy. Since $q_0V\le Nw/\Delta$, summing over $f\mid w$ proves the bound.
\end{proof}

\begin{lemma}[Saving for the reduced sum]\label{lem:divisor_incidence_saving_for_reduced_sum}
Under \DHLdef{def:divisor_incidence_scale_conditions}, $T\ll x^{-c/4}\Delta q_0\kappa vN$.
\end{lemma}
\begin{proof}
For each signed block apply Lemma~\ref{lem:incidence_divisor_sectors} and Cauchy with weights $1/w$. The resulting square is $\ll_*\Delta^2\sum_w U_w/w$. Divide by $(\Delta q_0\kappa vN)^2$ and insert \DLT{divisor_incidence_window_estimate}. The quotient is
\[
 \ll_*\frac{\sum_w C_w}{q_0^2 v^2 N\Delta}
 (\Delta^2+J K^{1/2}\Delta+J K^{3/2}).
\]
\DLT{divisor_incidence_energy} gives $\sum_w C_w\ll_* q_0 vH^2\ll_* v H_0^2/q_0$. Dropping the favorable $1/(q_0^3 v)$ leaves the last three terms of \DHLdef{def:divisor_incidence_scale_conditions}. The logarithmic number of blocks and the losses allowed by $\ll_*$ are absorbed by half the power saving before taking square roots.
\end{proof}

\subsection{A second profile and its distribution ranges}\label{subsec:distribution_ranges}
\begin{definition}[Profile]\label{def:distribution_ranges_profile}
In Definitions~\ref{def:prime_profile_heights} and~\ref{def:prime_profile} take $H_{36\mathrm v}$. Keep $I,d_i,G,B,P,L$ and set $t_i=ih$, $e=5645$, $K=7135$.
\end{definition}
\begin{definition}[Thresholds]\label{def:distribution_ranges_thresholds}
Keep $S_l,n(u)$ of Definitions~\ref{def:mixed_comparison_small_factors} and~\ref{def:mixed_comparison_size_tests}. Write $J_r(b)$ for the nine inequalities $S_l\ge r b_{l+1}$, with $b_9=b$.
\end{definition}
\begin{definition}[Short classes]\label{def:distribution_ranges_short_classes}
At $e<i\le K$ take $A$ of grade zero passing $J_{1.58}(.059)$ with $n(.059)\le1$. Of the rest take $B'$ of grade at most one passing $J_1(.0669)$ with $n(.0663)\le1$. Call the rest $Z$.
\end{definition}
\begin{definition}[Exterior classes]\label{def:distribution_ranges_exterior_classes}
For $j>K$ take $U$ as in \DHLdef{def:mixed_comparison_exterior_classes} with $J_{1.42}(.059)$ replacing its size test. Of the rest take $V$ of grade at most one passing $J_{.42}(.059)$ and $S_8\ge t_j-.2255$.
\end{definition}
\begin{definition}[Remaining classes]\label{def:distribution_ranges_remaining_classes}
On the remaining exterior take $W$ where $S_8\ge t_j-.2578$ and $W'$ elsewhere. Use masses $m_{ig}$ and forms $[F]$ as in \DHLdef{def:mixed_comparison_mass_and_forms}.
\end{definition}
\begin{definition}[Ranges]\label{def:distribution_ranges}
In order $U,V,W,W'$ put $C=(14664,14482,14394,14019)$, $D=(14623,14482,14394,14019)$ and $E=(14528,14427,14348,14019)$. Assign offsets $o=(0,182,646)$ to $A,B',Z$. Use as rows those with $i+o_g\le K$.
\end{definition}
\begin{lemma}[Partition]\label{lem:distribution_ranges_partition}
These classes split the masses and forms with the stated diagonal measures.
\end{lemma}
\begin{proof}
The change of thresholds in Lemma~\ref{lem:mixed_comparison_splitting_lists} introduces only comparisons of the same sizes and counts with constants or with $t_j$ minus a constant. The same null boundary argument applies.
\end{proof}
\begin{lemma}[Density from two lists]\label{lem:distribution_ranges_density_from_two_lists}
Against $A$, the classes $U,V,W,W'$ give $D(r,H)$ of \DHLdef{def:mixed_comparison_density_condition} for $r=3,2,1,1$, respectively, when $t_i+t_j\le H$ and $H\ge E_g h$.
\end{lemma}
\begin{proof}
At a pivot of exponent $\lambda$ bound the inclusive tail $F$ as in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}. Up to $.059$ the two tests together remove at least $r\lambda$. For higher pivots with $U$ or $V$ the bounds in Lemma~\ref{lem:mixed_comparison_two_sides_of_pairing} are $.5248$ and $.521$ for $F+r\lambda$, respectively. With $W,W'$ use $.296+2(.0985)$ when $A$ contributes and $.296+.1705$ otherwise. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}
\begin{lemma}[Other rows]\label{lem:distribution_ranges_other_rows}
For rows with $t_i+t_j\le H$, $B'U$ gives $D(2,H)$ at $H\ge.52131$. The pairs $B'V,B'W,ZU$ give $D(1,H)$ at $H\ge.51844$.
\end{lemma}
\begin{proof}
Against $B'$ the two tests for $U$ suffice through $.059$. For $.059<\lambda\le.0663$ use
\[
 F+2\lambda\le (K-182)h-.0669+.2043+2(.0663)<.52131.
\]
Here $.2043$ bounds either tail on $U$ above $.059$. At higher pivots use
$\max(4(.1303),.1303+.1303+3(.074),.1303+.0985+3(.0818))=.5212$ when $B'$ contributes, and $.2043+2(.1303)$ otherwise.

For $V,W$ use $B'$ alone through $.0663$. For larger pivots the exterior tail is at most $.2578$, giving $F+\lambda\le .2578+2(.1303)=.5184$ if $B'$ contributes and at most $.296+.1705$ otherwise. Against a $Z$ row, $U$ suffices through $.059$, and the upper bound at larger pivots is $\max((K-646)h+.2783,.296+.1705)<.51844$ by the two-factor calculation of Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}.
\end{proof}
\begin{lemma}[Short moduli]\label{lem:distribution_ranges_short_moduli}
A row against any short piece has degree sum at most $13837$ or satisfies $D(1,.51844)$.
\end{lemma}
\begin{proof}
Two $Z$ pieces have sum at most $2K-646<13837$. A side $A$ or $B'$ suffices through $.059$ or $.0663$, respectively. Above this threshold with a contribution from that side, the tail plus pivot is at most $Kh+2(.1303)<.51844$. Otherwise use $Kh+.1705$.
\end{proof}
\begin{definition}[Tests]\label{def:distribution_ranges_tests}
Take the thirty positions $n$ and tests $\chi_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} with its coefficients and cuts. Append $175,192,209$ with $\chi_n=\psi_n$ from \DHLdef{def:extended_shifts_six_multipliers}. Write $\nu_n$ for the respective ceilings in Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds}.
\end{definition}
\begin{definition}[Sizes]\label{def:distribution_ranges_sizes}
For these positions and $n=0$ use $H_g=(C_g+n)h$, $a=.41959+4nh$, $\lambda_0=1-2a$ and $I_0=.2502+3.5(H_U-.5)$. For short pairs use $H=.51844$, $a=.4$, $\lambda_0=.2$ and $I_0=.35$.
\end{definition}
\begin{definition}[Subdivisions]\label{def:distribution_ranges_subdivisions}
Use $H=H_g$ on the exterior. Subdivide $[.49999,H]$ at spacing at most $10^{-8}$, including $.5,.501$ when present. At a left endpoint $v$ use $\omega=(v-.5)_+/2+10^{-6}$ and $\delta=H-v+.000041$.
\end{definition}
\begin{definition}[Coefficient hypotheses]\label{def:distribution_ranges_coefficient_hypotheses}
Use the discrepancy of \DHLdef{def:divisor_discrepancy_distribution} with coherent units, divisor-bounded coefficients and the auxiliary Siegel--Walfisz condition on the shorter bilinear factor. Smooth factors have derivatives of logarithmic size after scaling.
\end{definition}

\begin{lemma}[Bilinear range]\label{lem:distribution_ranges_bilinear_range}
With the densities of Lemmas~\ref{lem:distribution_ranges_density_from_two_lists} and~\ref{lem:distribution_ranges_short_moduli}, the bilinear estimate holds for $a-10^{-7}\le\gamma\le1/2$ at the levels of \DHLdef{def:distribution_ranges_sizes}.
\end{lemma}
\begin{proof}
For moduli below $x^{.49999}$ use \DLT{divisor_discrepancy_bilinear_estimate}. In each higher cell the density width is smaller than $\delta$ by at least $5\cdot10^{-7}$, allowing dyadic errors. Set $\epsilon=10^{-6}$, $\sigma=.5000001-a$. At order one, use \DLT{divisor_discrepancy_bilinear_estimate}. The bounds for $68\omega+14\delta$ and $54\omega+15\delta+5\sigma$ are $.941$ and $.999$, including short pairs. At order two use the same lemma if $n\le45$ or $v\le.501$. At order three lower to order two for $v\le.501$. On these cells the bounds for $68\omega+14\delta$ and $56\omega+16\delta+4\sigma$ are $.848$ and $.994$.

For the other cells write $\theta$ for the modulus exponent, $|\theta-v|\le\epsilon$. Choose $r$ singly dense at exponent target $\gamma-\epsilon$, with $q$ also singly dense at order three. Put $\log_x r=\gamma-e'$, $h_0=2\theta-1+e'$. Choose $d\mid r$ at target $\gamma-2h_0-\epsilon$, writing its exponent as $\gamma-2h_0-\rho$. Thus $\epsilon\le e',\rho\le\delta+\epsilon$. These choices are interior since $0<2h_0-e'$ and $2h_0+\delta+\epsilon<\gamma$. Subdivide sizes dyadically, fixing the target for $d$ per $r$ in each block up to $O(1/\log x)$.

Write $h_0+\xi$ for the exponent of $v_*w_*$. At order three take both divisors of $q$ at target $h_0/2+\delta+\epsilon$ or both equal to $q$ if smaller. Thus $\epsilon\le\xi\le2(\delta+\epsilon)$ since the whole choice gives $\xi=1-2\gamma+e'$. At order two take $v_*=q$ and take $w_*=1$ for $\gamma\le1-v-.00001$, giving $\xi=1-\theta-\gamma$. Otherwise use $w_*=q$. In both cases $\xi\ge\epsilon$.

Substitution in \DHLdef{def:divisor_incidence_scale_conditions} gives upper exponents for the last two quantities
\[
 4h_0-2\gamma+.5+(3\xi+\rho)/2,\qquad
 10h_0-5\gamma+1.5+2.5(\xi+\rho).
\]
Indeed $J$ costs at most $x^\xi$ up to constants. At orders three and two the pairs are bounded above by $(-.1000,-.00016)$ and $(-.079,-.0098)$. For these checks use $e'=\rho=\delta+\epsilon$, $\theta=v\pm\epsilon$, the lower endpoint of each $\gamma$ interval and the stated upper bounds on $\xi$. All tests are affine on each piece, so evaluate at the subdivision boundaries $.49999,.5,.501,H$ when present and the endpoints in $n$ of each range. Also $\theta-\gamma+e'<\gamma$ and $2\theta-\gamma+e'<.69$. \DLT{divisor_incidence_two_divisors} now applies, since the first two savings are $\xi,\rho$.
\end{proof}

\begin{lemma}[One smooth variable]\label{lem:distribution_ranges_one_smooth_variable}
One smooth factor of exponent $\ge I_0$ suffices, with auxiliary cancellation on its complement for exponents in $(.5,.54]$.
\end{lemma}
\begin{proof}
Through exponent $1/2$ apply Lemma~\ref{lem:single_smooth_factor_estimate}, since
$.25+7\omega+2\delta\le .25+3.5(H_U-.5)+.000089<I_0$ on mixed pairs, and the short bound is below $.315$. For a smooth exponent from $1/2$ to $.54$ apply \DLT{distribution_ranges_bilinear_range} on the complement. Above $.54$ count directly as in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}, using $H_U<.538$. Below the classical cutoff use \DLT{divisor_discrepancy_bilinear_estimate} or direct counting.
\end{proof}

\begin{definition}[Residual limits]\label{def:distribution_profile_residual_limits}
For $n=0$ set $w_*=.129395$. For the thirty positions set $w_*=l_n-\lambda_0+.00001$ with $l_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, and for $175,192,209$ set $w_*=.199-\lambda_0+.00001$. Use $.10001$ on shorts.
\end{definition}
\begin{definition}[Extraction]\label{def:distribution_ranges_extraction}
Take $s_0=.265$ except on $U$, where $s_0=.26173$ for $n=0$ and $s_0=.26142+.000043n$ otherwise. Set $s_0-\delta\le s\le s_0$, $u=\theta-s$, $l=u-s$, $k=1-\theta-s-w$, with $|\theta-v|\le10^{-6}$.
\end{definition}
\begin{lemma}[Power savings]\label{lem:distribution_ranges_power_savings}
For $0\le w\le w_*$ the central and moving powers in the proof are negative, using $\mathcal D_6$ on $U$ and $\mathcal D_4$ otherwise.
\end{lemma}
\begin{proof}
For each choice take the maxima
\[
 \max\{(w+3\theta+s_0)/2-1,w+3\theta/2-1\},\qquad
 \max_{\substack{z\in\{0,2w-s\}\\ d\in\mathcal D_i}}
 (\theta-\tfrac12-\tfrac s4+(2w+z+d)/12).
\]
At each position evaluate both expressions for $v=.49999,.5,H$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$ and $w=0,w_*$. The powers at fixed indices are affine, so these endpoints suffice. The upper bounds in millionths for the first and second maxima are
\[
\begin{array}{c|rr}
U&-6030&-89\\
V&-17399&-5171\\
W,W'&-22168&-8350\\
\text{short}&-30000&-10000
\end{array}
\]
For example, on $U$ at zero the second maximum is $-51827/576000000$. The same substitutions give $k>.079$ and on $U$ give $u-6w/7>.127$.
\end{proof}

\begin{lemma}[Three smooth variables]\label{lem:distribution_ranges_three_smooth_variables}
For three smooth factors with pair sums $\ge1-a-o(1)$ and residual exponent $0\le w\le w_*$ the discrepancy estimate holds on the same families.
\end{lemma}
\begin{proof}
Below the classical cutoff group one smooth factor against the others. Above it use the Fourier scales and extraction of Definitions~\ref{def:fourier_scales} and~\ref{def:fourier_divisor_extraction}. Each smooth exponent is between $1-2a-o(1)$ and $a+o(1)$. Thus the lengths and the three complementary Fourier lengths are positive powers. We specify the extractions and powers to apply the calculation at these levels.

For modulus size $Q=x^\theta$ extract the factor at upper exponent $s_0$ before removing the Fourier radical $b$. Its reduced size $V$ satisfies $x^{s_0-\delta}/b\ll V\ll x^{s_0}$. For the moving terms write $M=x^w$ for the short length, $g$ for the shared gcd, $U'=Q/(bVg)$, $W_1=Vg$ and $K_1=xP U'/(bQ^2M)$ with $P$ the removed prime-power product there.

On the triply dense family leave a doubly dense complement. The original complement exceeds $M^{6/7}$ by \DLT{distribution_ranges_power_savings}. Choose its divisor at this target and divide out the intersection with $bgf$ for the frequency divisor $f$. This supplies a divisor $D'$ in the reduced factor with
\[
 (D')^{-1}+(D'/M)^6\ll bgf x^\delta M^{-6/7}.
\]
Thus Lemma~\ref{lem:sixth_moment_bound} applies with the stated loss, choosing one divisor per reduced modulus before enlarging the positive moments. Elsewhere use the fourth moment on the unique primes in Lemma~\ref{lem:fourth_moment_bound}, requiring only the first extraction.

In the moving terms of Lemmas~\ref{lem:fourth_moment_bound} and~\ref{lem:sixth_moment_bound}, substitute $C=K_1$ in the density monomials. With $b=P=g=1$, the exponents of $U',W_1,K_1$ are $u,s,k$. The two equal-row terms give $2w-k-2l,2w-s-2l$. The zero determinant gives the remaining terms without $j$ in Definitions~\ref{def:distribution_ranges_fourth_moment_powers} and~\ref{def:distribution_ranges_sixth_moment_powers}. Expanding the nonzero determinant term gives the two terms for each $j$ there. The factor $M^2(1+M^2/W_1)$ gives $2w+z$. The prefactor $x^{-1/2}QV^{-1/4}$ and twelfth root now give precisely the moving powers of \DLT{distribution_ranges_power_savings}. For the central terms use the two bounds in \DLT{central_fourier_terms} with the upper extraction $s_0$.

The divisor summations retain their savings. Before the final square root the exponent of $g$ is at most $-5/3$ and the removed-prime powers are at most $-14/9$ or $-37/24$. By Lemma~\ref{lem:frequency_divisor_bound} the frequency gcd carries $e^{-1/6}e_s^{-5/6}$ with $e/e_s\mid g$. These bounds use the two endpoints for $V$ above. \DLT{distribution_ranges_power_savings} absorbs the arbitrarily small Fourier retreats. Fixed divisor weights are permitted by \DLT{divisor_weight_discrepancy}.
\end{proof}

\subsection{Factorizations of the auxiliary tests}\label{subsec:auxiliary_factorizations}
\begin{definition}[Rough factors]\label{def:auxiliary_factorizations_rough_factors}
Put $R_b(m)=\mathbf1_{P^-(m)>x^b}$ with $R_b(1)=1$. In $\chi_n$ take $b=b_n$, $u_n$ from the corresponding row and use sizes $\log_x p$ for primes of the detected integer $m$. Use zero on nonsquarefree integers.
\end{definition}
\begin{definition}[Marked factors]\label{def:auxiliary_factorizations_marked_factors}
Before the cut at $[u_n,1-u_n]$, take the one-, two- and three-block terms of $\chi_n$ with at most two prime factors marked. A mark has exponent $\le.199$ and the marks have total exponent $\le.29$.
\end{definition}
\begin{definition}[Convolution pieces]\label{def:auxiliary_factorizations_convolution_pieces}
Write each block as its marked factors times a rough factor. Split each rough factor into one unrestricted smooth factor and parts of exponent $\le b$. Use $\lambda_0$ of \DHLdef{def:distribution_ranges_sizes} to distinguish large parts, of exponent $>\lambda_0$.
\end{definition}
\begin{lemma}[Mixed alternatives]\label{lem:auxiliary_factorizations_mixed_alternatives}
Each mixed piece admits a subset in $[a,1-a]$, a smooth factor at least $I_0$, or three smooth factors with pair sums above $1-a$ and remainder below $w_*$.
\end{lemma}
\begin{proof}
Normalize the exponents to sum to one. The argument allows $o(1)$ perturbations of endpoints, with the first interval enlarged by $o(1)$. Put $L_0=1-a-I_0$. For the first thirty rows write $t,c,l$ for $t_n,c_n,l_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Direct substitution gives
\[
 b<\lambda_0,\quad t<L_0,\quad l<2\lambda_0,\quad
 c<\min(2L_0,3\lambda_0).
\]
The five gaps exceed $.00018$, $.00018$, $.0025$, $.00051$ and $.00056$, respectively. In the last three tests the smaller two block sums satisfy $x_1<t$, $x_2<2b$ with $t=.17,.17,.16$, respectively, by \DHLdef{def:extended_shifts_counts}. Again $b<\lambda_0$ and $t<\min(L_0,2\lambda_0)$. In all rows $.199<2\lambda_0$ and $.29<\min(3b,2L_0,1-3a/2)$.

Exclude the first two alternatives. A sum below $a$ stays below $a$ on adding any unused small parts, since $a+\lambda_0=1-a$. Thus at least three parts are large. Each block has at most one unmarked large part. With three large parts, each plus the remainder $w$ is below $a$. Each pair therefore exceeds $1-a$ and each part exceeds $\lambda_0+w$. For a marked prime expand its rough indicator as well, counting its unrestricted factor as marked and its other parts as small. If any large part is marked it is at most $.199$. Otherwise three distinct blocks contain the large parts, and the smallest has size at most $l$ or $t$. Since $.199<l$ in the first thirty rows and $t<.199$ in the last three, $w<w_*$.

With four large parts exactly one pair in each complementary pairing exceeds $1-a$ by the small addition rule. These three pairs form a triangle or star. In a triangle each vertex is below $a-\lambda_0$ by pairing with the fourth part, hence above $2\lambda_0$ by its other edges. All three are unmarked, forcing the smallest block above $2\lambda_0$. In a star every part exceeds $L_0$, so at most one is marked. Each of three blocks contains an unmarked large part and one contains at least two large parts. Thus $x_1>L_0$ and the largest block exceeds $2L_0$, excluding both branches in \DHLdef{def:factorization_weights_two_and_three_blocks} and the later pairs.

With five large parts, three unmarked parts occupy distinct blocks. A pair among them exceeds $1-a$, since otherwise summing the three pair bounds after adding the small remainder would give total size below $3a/2+.29$. Each endpoint has a pair below $a$ with at least one mark since two marked neighbors above $L_0$ are impossible. Both endpoints are therefore below $a-\lambda_0$ and above $2\lambda_0$. The middle block exceeds $2\lambda_0$ and the largest exceeds $3\lambda_0$, since either a mark joins an endpoint or both join the third block. This again excludes both branches. More parts are impossible.
\end{proof}

\begin{lemma}[Rough factor expansion]\label{lem:auxiliary_factorizations_rough_factor_expansion}
Products of at most nine rough factors with $b\ge.10$ in the tests below reduce to the stated smooth and small parts with the required auxiliary estimates.
\end{lemma}
\begin{proof}
For Dirichlet convolution define $C_b(p^j)=-1/j$ for $p\le x^b$, $j\ge1$, with zero elsewhere. Euler factors give
\[
 R_b=\mathbf1*\exp_* C_b,\qquad \exp_*|C_b|=\mathbf1_{P^+\le x^b}.
\]
Thus each absolute coefficient after convolution with the constant sequence $\mathbf1$ is divisor bounded. Discard labels $p^j>x^b$, since the integer then has a divisor $p^i$ with $i\ge2$ in $(x^b,x^{2b}]$. There are $O(Y^{1/2}\log x)$ such powers at size $Y$. Summing $2x/(q p^i)+1$ over these powers and the moduli costs $x^{o(1)}(x^{1-b/2}+x^{.538+b})$ including the means.

Separate the labels above $x^{.02}$ by the exponential addition formula. In the ordered list of smaller ones close a block when its product first reaches $x^{.02}$ and restart. Every closed block has exponent at most $.04$. Keep one final piece below $.02$ per rough factor. For lengths $h_i$ of these successive pieces the conditions are internal. Use $1/h_i!$ on each and an outside multiplier $\prod h_i!/(\sum h_i)!\le1$. There are boundedly many blocks and only logarithmic powers of choices of lengths. Their absolute coefficients are at most one.

A separated label or closed block at scale $N'$ has the auxiliary Siegel--Walfisz property. For large logarithmic moduli use the trivial interval bound. For the others set $y=\exp(\sqrt{\log x})$. Contributions with all bases below $y$ are at most
\[
 O((N')^{1-1/\log y}\prod_{p<y}(1-p^{-1+1/\log y})^{-1})
 \ll N'\exp(-.018\sqrt{\log x})
\]
by the prime harmonic sum. Mark the first base at least $y$. Higher powers cost $O(N'\sum_{p\ge y}p^{-2})$ up to logarithmic factors. At exponent one fix the other labels of product $d$. The crossing tests restrict the prime to an interval. The prime Siegel--Walfisz theorem gives every logarithmic saving since $N'/d\gg y$, and removing primes dividing an auxiliary integer costs at most its divisor count. Summing over marked positions replaces $1/h_i!$ by $1/(h_i-1)!$, so the absolute remaining coefficient is at most one and the sum of $1/d$ is logarithmic.

A group of exponent at least $.39$ contains a closed block, separated label or unrestricted factor of exponent at least $.019$, since final pieces total at most $.18$ and there are at most nine unrestricted factors. Fixing complementary factors transfers the estimate to that group. The same argument works with a smooth factor by \DLT{divisor_discrepancy_smooth_cutoffs}.
\end{proof}

\begin{lemma}[Boxes and repeated primes]\label{lem:auxiliary_factorizations_boxes_and_repeated_primes}
In these discrepancy estimates one may use squarefree products, separate the product cuts and pass to the limiting ordered measures.
\end{lemma}
\begin{proof}
All rough thresholds are at least $.10$. On integers with a repeated prime $p>x^{.10}$, sum $2x/(qp^2)+1$ through $p\le x^{.32}$. Above it write $m=vp^2$ with $v\le 2x^{.36}$. For fixed $v$ each primitive residue has at most $2^{\omega(q)}$ roots modulo squarefree $q$. Counting along each progression, including the means, costs at most
\[
 x^{o(1)}(x^{.90}+x^{.538+.32}+x^{.68}+x^{.538+.36}).
\]
This also permits allowing repeated factors between blocks before expanding rough factors.

Subdivide dyadic variables at relative width $\xi=(\log x)^{-A}$ with $A$ arbitrarily large. Smooth partitions and partial summation cost fixed logarithmic powers, absorbed by increasing the discrepancy saving. For the total product use the interval bound $O(x\xi+x^{.538})$ after summing moduli. A boundary involving a proper subproduct can be counted on its smaller side. Here each cut has exponent at most $.458$ or at least $.542$. Indeed the nonzero bins on the smaller arguments end by $.45$, the balanced endpoints satisfy $u_n\le.45$, and the lift cuts are at most $.414$. Reorder equal bins by summing the permutation alternatives, using the original multiplicities. For a lower-side threshold $v'\le.458$ count as follows. There are $O(x^{v'}\xi+1)$ boundary divisors. Fixing one and counting the cofactor costs, up to logarithms,
\[
 x\xi+x^{1-v'}+x^{v'+.538}+x^{.538}.
\]
Use Cauchy--Schwarz and the progression divisor moment of \DLT{divisor_moment_bounds} for fixed divisor weights. All nontrivial thresholds are fixed positive exponents. The absolute majorants in Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} apply before summing boxes. For an upper-side threshold $v\ge .542$ fix each of $O(x^{1-v})$ complementary factors and count the larger product in its relative $\xi$ interval, costing $O(x\xi+x^{1-v+.538})$ up to logarithms. All cuts use base $x$. Only in the ordered mean may we pass to base $m$ by shrinking fixed boundary strips. In the coprime mean a prime $p\mid q$ above $x^{.10}$ costs $O(x^{1+o(1)}/(p\varphi(q)))$. There are boundedly many such primes per modulus. Prime partial summation as in Lemma~\ref{lem:mixed_distribution_short_matrix} gives mass one at the prime and the densities of \DHLdef{def:factorization_weights_ordered_density}.
\end{proof}

\subsection{Signed prime entries and ordinary lifts}\label{subsec:ordinary_lifts}
\begin{definition}[Two corrections]\label{def:ordinary_lifts_two_corrections}
Let $b_1$ be the five-prime weight of \DHLdef{def:mixed_distribution_five_prime_factors} with pair cutoff $.41959$. Let $b_2$ be that definition's original weight. Use $p$ for the prime indicator and put $\beta_1=.00124$, $\beta_2=.00044$.
\end{definition}
\begin{lemma}[Signed estimate]\label{lem:ordinary_lifts_signed_estimate}
On the $A,U$ range through $14664h$ the discrepancy estimate holds for $p-b_1$.
\end{lemma}
\begin{proof}
Put $b=.1606$, $D_b=R_b-\mathbf1_{\{1\}}$ and use the coefficient
\[
 Z_0=\sum_{j=1}^4(-1)^{j-1}D_b^{*j}/j .
\]
Apply Lemmas~\ref{lem:auxiliary_factorizations_rough_factor_expansion} and~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} with $n=0$. A terminal unit can be fixed separately. In the absence of a balanced subset or a smooth factor above $I_0$, at most four parts exceed $\lambda_0=.16082$. There are at least three by the small addition rule of Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives}. With four, a star would have center above $1-3a/2>I_0$. In a triangle each vertex is below $a-\lambda_0$, and $2(a-\lambda_0)<1-a$. With three, their pair sums exceed $1-a$, so the remainder is below $(3a-1)/2=.129385$. Thus Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} give the discrepancy estimate.

On a squarefree product of $k$ primes above $x^b$ the value of $D_b^{*j}$ counts surjections onto $j$ boxes, hence is $\sum_{l=0}^j(-1)^{j-l}\binom jl l^k$. Substitution gives $1,0,0,0,-24,-240$ for $1\le k\le6$. Seven factors cannot occur. Six factors split into complementary triples of size at least $3b>a$. Among five, if any pair reaches $a$, take such a pair against the other three. The shorter group satisfies the auxiliary estimate by fixing all but one prime in its box and using \DLT{divisor_discrepancy_prime_intervals}. Lemmas~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} and~\ref{lem:distribution_ranges_bilinear_range} therefore remove both contributions. All remaining five-prime products have minimum exponent at least $1-2a-o(1)>b$ by deleting two pairs. This gives $p-b_1$.
\end{proof}

\begin{lemma}[Short entries]\label{lem:ordinary_lifts_short_entries}
On rows the prime matrix has limiting diagonal $m_{ig}$ and zero off the diagonal, including against other short pieces. The $b_l$ matrices on rows have limits $\mu_l\operatorname{diag}(m_{ig})$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:distribution_ranges_short_moduli}, \ref{lem:mixed_distribution_prime_and_signed_estimates} and~\ref{lem:prime_pairing}, as in Lemma~\ref{lem:mixed_distribution_short_matrix}. For either $b_l$, the largest pair has size in $[.4-o(1),.41959]$, so Lemmas~\ref{lem:distribution_ranges_bilinear_range} and~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} on short pairs apply with a prime in the shorter group. Below the classical cutoff the same grouping works without density. In the notation of Lemma~\ref{lem:mixed_distribution_short_matrix}, with $a_l$ the respective cutoff, its calculation yields
\[
 0\le\mu_l\le (5a_l-2)^4/(720(1-2a_l)(a_l/2)^4).
\]
The correction to the primitive mean for $b_1$ is covered by Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}, since its five primes have exponent at least $.16082-o(1)$.
\end{proof}

\begin{lemma}[Exterior entries]\label{lem:ordinary_lifts_exterior_entries}
For a row $(i,g)$ against $(j,s)$ on the exterior, $[p-b_1],[p-b_2],[p]$ vanish in the limit up to $i+o_g+j\le C_s,D_s,E_s$, respectively.
\end{lemma}
\begin{proof}
For $A$ use Lemmas~\ref{lem:distribution_ranges_density_from_two_lists}, \ref{lem:ordinary_lifts_signed_estimate} and~\ref{lem:mixed_distribution_prime_and_signed_estimates} on $U,V,W$ and the prime estimate of order one for $W'$. At order one through $.521001$ or order two through $.52328$, replace $b_2$ by $b_1$ by grouping the largest pair of size in $[.41365,.41959]$ and using Lemma~\ref{lem:mixed_distribution_bilinear_estimates}. For $W'$ the largest pair from $.4-o(1)$ suffices by \DLT{distribution_ranges_bilinear_range} at $n=0$ with the short parameters, since $14019h<.51844$ and $A$ supplies the density.

For $B'$ against $U$ use \DLT{distribution_ranges_other_rows}, since $14664-182=14482$ and $14528-182<14427$. Against $V,W$ use the order-one prime range, as $14482-182<14348$, and the same short-parameter largest-pair estimate. Against $W'$ the bound is $13837$. For $Z$ against $U$ use the same order-one argument, and otherwise $14482-646<13837$. At or below $13837$ no density is needed. In every case the main term is zero by disjointness in \DLT{distribution_ranges_partition}, using the primitive means of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}.
\end{proof}

\begin{definition}[Levels]\label{def:ordinary_lifts_levels}
Use $z_A(t)=\min(.414,1.23783-3.5t)$, $z_U(t)=\min(.29,1.26183-3.5t,.83318-2t)$ and $z'(t)=\min(.489-t,1.2185-3.5t)$ otherwise. Write $z_{ig}$ for the level at $t_i$.
\end{definition}
\begin{definition}[Exterior lift]\label{def:ordinary_lifts_exterior_lift}
In Lemma~\ref{lem:full_weight_ordinary_majorant} use level $y=z_{js}$ on the exterior. In the normalizer and its subsums require prime factors $\le x^\eta$, $\eta=.199$. Keep the short lifts unrestricted.
\end{definition}
\begin{definition}[Effective level]\label{def:ordinary_lifts_effective_level}
Use $g(y)=y$ for $y\le\eta$. For $y>\eta$ put $r=(y-\eta)/(y+\eta)$ and
$g(y)=2y-\eta-2y(r+r^3/3+r^5/5+r^7/(7(1-r^2)))$.
\end{definition}
\begin{lemma}[Ordinary comparison]\label{lem:ordinary_lift_comparison}
For rows and $j>C_s-K$ the ordinary limit is diagonal with row entries $m_{ig}/z_{ig}$ and exterior entries $\le m_{js}/g(z_{js})$.
\end{lemma}
\begin{proof}
The divisor set is closed under taking divisors. Writing $G_A=\sum_{d\in A}1/\varphi(d)$ on the squarefree, presieved set, the coefficients $\lambda_d$ satisfy
\[
 \mu(r)\varphi(r)\sum_{r\mid d}\lambda_d/d=\mathbf1_{r\in A}/G_A
\]
by summing $\mu(d)$ over $r\mid d\mid a$. Expanding $(d,e)$ by divisors gives ordinary density $G_{A\cap B}/(G_A G_B)$ for two lifts before normalization. The bounds on the coefficients in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} persist by divisor closure, as do the overlap errors since these transformed coefficients are bounded by $1/G_A$. The normalized sum for $y>\eta$ tends to
\[
 y-\int_\eta^y(y-v)\frac{dv}{v}=2y-\eta-y\log(y/\eta)\ge g(y).
\]
Indeed $y<2\eta$, so there is at most one excluded prime. Use partial summation on it and monotonicity for the uniform harmonic limit on the cofactor. The inequality follows by summing the positive series for $\log((1+r)/(1-r))$ with a geometric upper tail. Here $0<r<.19$.

For the errors use Lemmas~\ref{lem:mixed_upper_bounds_completion_estimate} and~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. With the notation $T',u,\nu$ of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}, two $z'$ levels give direct counting. On every other pair use that proof with width addition $.000041$ when there is an $A$ or two $U$ sides and $.0092$ otherwise. Indeed $U$ has $t_j\ge7530h$ and the small-factor test on either $A$ or $U$ removes more than one pivot. The remaining tail bounds in that proof are unchanged. Except on two $U$ sides,
\[
 z_{ig}+z_{js}+3.5T'+2g_0<2.4999
\]
for the stated width addition $g_0$, since $1.23783+1.26183+.000082<2.4999$ and $1.2185+1.26183+.0184<2.4999$. Thus the same smooth and completion estimates apply. For two $U$ sides use completion also when $\nu\le.5$. Here $T'>.544$ and $\nu\ge 2T'-.66636-o(1)$. Consequently the first two exponents of that proof are at most
\[
 1.5(.66636)-1+.000031,\qquad -4T'+3(.66636)+.000062
\]
up to $8\cdot10^{-8}+o(1)$, both negative. The divisor target fits since $\nu>.421$ and the width is $T'-u+.0000412$. Below $.499995$ the same classical argument suffices. Every lift is one on primes.
\end{proof}

\begin{lemma}[Correction costs]\label{lem:ordinary_lifts_correction_costs}
For an exterior sum $Y$, restricted to $U$ when $l=1$, we have $\limsup\mu_l[Y,Y]_{b_l}\le .586\beta_l\sum_Y m_{js}$.
\end{lemma}
\begin{proof}
For $l=2$ repeat the proof of Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes}. Its completion uses only the retained cap $.1705$ and $j\le N$, so the lower endpoint $K+1$ is permitted. With $a_2=.41365$ Lemma~\ref{lem:ordinary_lifts_short_entries} gives
\[
 \mu_2 (24/10)2305(125/48)(a_2-.4)^2
 \le \frac{(5a_2-2)^4 (24/10)2305(125/48)(a_2-.4)^2}
 {720(1-2a_2)(a_2/2)^4}<.586(.00044).
\]
 For $l=1$ use the two-prime argument of Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes} with $a_1=.41959$ and $.241$ replacing $.217$. The marked primes exceed the retained cap $.1303$ and the auxiliary level. In completion $\nu\ge.518-o(1)$, $u\le.592+o(1)$. With two $U$ sides and $u\ge.499995$ the width addition $.000041$ still applies even at $j=K+1$, since the two large-factor tails plus pivot are bounded by $\max(2(.2043)+.074,.1303+.2043+.1303)<2Kh$. Below $.499995$ use direct decay. The first two exponents of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} are bounded by $3(.592)-1.5(.518)-1+.000031$ and $2(.592)-3(.518)+.000062$, both negative.

At the four vertices in Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes} the integrand with $.241$ is below $733$. Log convexity and Lemma~\ref{lem:ordinary_lifts_short_entries} give
\[
 \frac{(5a_1-2)^4(24/10)\,733(125/48)(a_1-.4)^2}
 {720(1-2a_1)(a_1/2)^4}<.586(.00124).
\]
\end{proof}

\subsection{Auxiliary moments on the retained pieces}\label{subsec:auxiliary_moments}
\begin{definition}[Auxiliary vectors]\label{def:auxiliary_moment_vectors}
Use the ordinary inner product of Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} with multipliers on the detected integer in each component. For a short or exterior piece let $\sigma$ denote the piece times its lift. On $A$ let $\tau_n$ denote the piece times $\chi_n$.
\end{definition}
\begin{lemma}[Marked expansion]\label{lem:auxiliary_moments_marked_expansion}
In the pairing of $\tau_n$ with an exterior lift the part before removal of balanced subsets has the pieces of \DHLdef{def:auxiliary_factorizations_convolution_pieces}.
\end{lemma}
\begin{proof}
On the $b$-rough support every divisor $d$ contributing to a lift of level $y$ has coefficient
\[
 \mu(d)\mathbf1_{P^+(d)\le x^\eta}G(y-\log_x d)/G(y)+O(x^{-b}),
\]
where $G$ is the normalizing sum with fixed cap $\eta$ and zero at negative arguments. Indeed $d/\varphi(d)=1+O(x^{-b})$ and excluding the primes of $d$ costs $O(x^{-b}G(y))$ by summing the contributions from multiples. The approximation error is negligible by the progression divisor moment of \DLT{divisor_moment_bounds}. Keep the exact monotone ratio and use partial summation. The same formula holds on shorts without the cap.

In the exterior case take zero, one or two ordered distinct prime labels with product $d$, using multiplier $(-1)^k/k!$ for $k$ labels. There are at most two since $3b>.29$. Each lies in $(x^b,x^{.199}]$, where $R_b$ is precisely the prime indicator as $.199<2b$. Assign each label to its original block. The remaining factors in each block carry $R_b$, allowing the unit when the resulting block is nontrivial. Retain the original cuts on the block products. This enumerates the unordered partitions of \DHLdef{def:factorization_weights_two_and_three_blocks} by dividing ordered counts by the block factorial. For the last three positions use the two singleton blocks of Lemma~\ref{lem:extended_shifts_support_of_pair_correction} since their sizes are below $2b$ and their complement exceeds $1-u_n$. Apply Lemmas~\ref{lem:auxiliary_factorizations_rough_factor_expansion} and~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} to all rough factors, including the labels.
\end{proof}
\begin{lemma}[Mixed moments]\label{lem:auxiliary_mixed_moments}
For $A$ at degree $i$ and class $s$ at exterior degree $j$, $\langle\tau_n,\sigma_{js}\rangle\to0$ when $i+j\le C_s+n$.
\end{lemma}
\begin{proof}
Before the balanced cut use Lemmas~\ref{lem:auxiliary_moments_marked_expansion} and~\ref{lem:auxiliary_factorizations_mixed_alternatives}, followed by Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables}. For the removed products label all prime factors, grouping a witnessing subset against its complement. The number of primes is bounded by roughness. From Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} and \DHLdef{def:six_further_shifts}, $u_n\ge a$ at every position. Apply \DLT{distribution_ranges_bilinear_range} and the prime box argument of Lemma~\ref{lem:ordinary_lifts_signed_estimate}. All cuts, including choices of a witnessing subset, are resolved by Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}. In particular the full test is grouped before removing balanced products, so no unrestricted primality estimate at the larger level is required.

The density is \DLT{distribution_ranges_density_from_two_lists}. The progression expansion of \DLT{prime_pairing} and the primitive means in Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} give the independent retained pairing times the ordered mean of the two multipliers. The latter is bounded by partial summation, since $b\ge.10$. The retained pairing vanishes by \DLT{distribution_ranges_partition}. The same argument works for exterior pieces never selected in the ordinary square, defining their lifts at the same levels.
\end{proof}
\begin{lemma}[Short moments]\label{lem:auxiliary_short_moments}
On distinct rows all the vectors of \DHLdef{def:auxiliary_moment_vectors} are asymptotically orthogonal. For an $A$ row, $\limsup\|\tau_n\|^2\le \nu_n m_{iA}$.
\end{lemma}
\begin{proof}
Two ordinary lifts are covered by Lemma~\ref{lem:ordinary_lift_comparison}. For two tests use the larger of their roughness thresholds. Before the balanced cuts intersect the blocks of the two ordered factorizations. On squarefree products this gives at most nine rough factors including units, with all block conditions on products of rows and columns. For a test against a short lift split each of at most three blocks into the part on the lift divisor and its complement. The former carries $\mu R_b$. With $\delta_1$ the convolution unit, on this range use
\[
 \mu R_b=\sum_{j\ge0}(-1)^j(R_b-\delta_1)^{*j},
\]
since $(\mu R_b)*R_b=\delta_1$. There are at most four nonunit factors in these series together since $5b>.414$. Thus the expansion uses at most seven rough factors. For both pairings restore the balanced cuts by grouping each removed product once at a witnessing subset as in Lemma~\ref{lem:auxiliary_mixed_moments}.

After Lemmas~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} and~\ref{lem:auxiliary_factorizations_rough_factor_expansion}, the short alternatives follow from \DLT{block_factorization_short_refinements}. Every nonsmooth part has exponent at most $.16<.2$. Thus Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} apply by \DLT{distribution_ranges_short_moduli}. The argument for the mean in Lemma~\ref{lem:auxiliary_mixed_moments} gives orthogonality on distinct rows. On an $A$ diagonal it gives the mass times the ordered integral including the prime atom. For a test squared apply Lemmas~\ref{lem:extended_factor_weights_thirty_squared_norms} and~\ref{lem:extended_shifts_six_norm_bounds}.
\end{proof}

\subsection{Projection on the price intervals}\label{subsec:price_projection}
\begin{definition}[Price table]\label{def:projected_price_table}
For $e<k\le K$ read $(k,10^{10}q_k,10^8s_{1k},10^8s_{2k})$ from $Q_{36\mathrm v}$. Extend $q$ by zero above $K$ and constantly below $e+1$. Set $s_{0k}=1$, $F_k=\sum_{l=0}^2s_{lk}$ and $\rho_k=q_k-q_{k+1}$.
\end{definition}
\begin{definition}[Three selections]\label{def:price_projection_three_selections}
On interval $k$ select rows with $i+o_g\le k$. Split the exterior by $k+j>C_s$, $D_s<k+j\le C_s$ and $E_s<k+j\le D_s$ into sums $Y_0,Y_1,Y_2$ respectively, omitting the rest.
\end{definition}
\begin{definition}[Costs]\label{def:price_projection_costs}
Write $X_{0k}=\sum_{Y_0}m_{js}/g(z_{js})$, $X_{lk}=\beta_l\sum_{Y_l}m_{js}$ for $l=1,2$. Set $\mathcal C=\sum_k\rho_k F_k\sum_{l=0}^2 X_{lk}/s_{lk}$.
\end{definition}
\begin{definition}[Row vectors]\label{def:price_projection_row_vectors}
Pass to a limiting Gram matrix at the lower prime score. On each positive row divide the piece and all its vectors by $\sqrt{m_{ig}}$, writing $S_i$ for the normalized piece and suppressing the class index. Put $d_i'=1-z_i$ and $H_i=q_{i+o_g}$.
\end{definition}
\begin{definition}[Primary square]\label{def:price_projection_primary_square}
Let $Y_0^*$ be the lifted sum of $Y_0$. For arbitrary real $r_i$ put
$W_k=Y_0^*+\sum_{\rm selected} r_i (pS_i-z_i\sigma_i)/(F_k d_i')$,
where $p$ denotes restriction to the detected prime.
\end{definition}
\begin{lemma}[Comparison before recovery]\label{lem:price_projection_comparison_before_recovery}
Writing $U_i=H_i/d_i'$, the lower bound for $P$ in the proof holds for every choice of $r_i$.
\end{lemma}
\begin{proof}
The bound is
\[
 P\ge\sum_{i\le e}d_i-\mathcal C+
 \sum_{\rm rows}\{m_i-(\sqrt{m_i}-U_i r_i)^2-U_i r_i^2\}
 +\sum_k\rho_k F_k\|W_k\|^2.
\]
Use Lemmas~\ref{lem:ordinary_lift_comparison}, \ref{lem:ordinary_lifts_short_entries}, \ref{lem:ordinary_lifts_correction_costs} and~\ref{lem:auxiliary_short_moments} for boundedness and take a common subsequence. Include exterior ordinary lifts only for $j>C_s-K$ and exterior $b_1$ vectors only on $U$, since these are the only ones selected in the respective sums. Unlifted prime components are bounded by Lemma~\ref{lem:full_weight_ordinary_majorant}. Zero-mass terms therefore drop out. The early pieces have their full mass and zero prime cross terms by $e+N=13837$. If $w_i$ is the prime pairing of $S_i$ with the entire exterior, Bessel's inequality on the other prime pieces gives at least $\sum_i(\sqrt{m_i}+w_i)^2$. This is bounded below by
\[
 \sum_i\{m_i-(\sqrt{m_i}-U_i r_i)^2+2U_i r_i w_i\}.
\]

By Lemma~\ref{lem:ordinary_lifts_exterior_entries} on selected rows,
$w_i=[S_i,Y_0]_p+\sum_{l=1}^2[S_i,Y_l]_{b_l}$. For each $l=1,2$ the squared norm of the selected entries $[S_i,Y_l]_{b_l}/\sqrt{d_i'}$ is at most $X_{lk}$ by Lemmas~\ref{lem:ordinary_lifts_short_entries} and~\ref{lem:ordinary_lifts_correction_costs}, using $d_i'\ge.586$. Thus
\[
 2\sum_{\rm selected}\frac{r_i[S_i,Y_l]_{b_l}}{d_i'}
 \ge-\frac{F_k X_{lk}}{s_{lk}}-
 \sum_{\rm selected}\frac{s_{lk}r_i^2}{F_k d_i'}.
\]
On the ordinary side $\|pS_i-z_i\sigma_i\|^2=d_i'$ and these differences are mutually orthogonal by Lemmas~\ref{lem:ordinary_lift_comparison} and~\ref{lem:ordinary_lifts_short_entries}. Their entries against $Y_0^*$ equal $[S_i,Y_0]_p$. Expanding $F_k\|W_k\|^2$ therefore gives the same inequality for $l=0$ with the square added back. Sum with weights $\rho_k$, using $\sum_{k\ge i+o_g}\rho_k=H_i$.
\end{proof}
\begin{definition}[Cumulative prices]\label{def:price_projection_cumulative_prices}
Set $X_i=\sum_{k\ge i}\rho_k F_k$ and $Y_i'=\sum_{k\ge i}\rho_k/F_k$. For $A$ at $i$ with $q_i>0$ and each position $n$ set $b(i,n)=\max(e+1,i-n)$.
\end{definition}
\begin{definition}[Increments]\label{def:price_projection_increments}
Set $V_{in}=Y_i'-q_i^2/X_{b(i,n)}$ with successive differences $\Delta_{in}$ from zero. Write $J_i=\sum_n(1/\nu_n-z_i)\Delta_{in}$, using zero on other rows.
\end{definition}
\begin{lemma}[Recovery]\label{lem:price_projection_recovery}
The last sum of \DLT{price_projection_comparison_before_recovery} is at least $\sum_i r_i^2J_i/(d_i')^2$.
\end{lemma}
\begin{proof}
Use the interval space of masses $\rho_k F_k$, discarding zero masses. Fix an $A$ row with $q_i>0$. Project $t(k)=\mathbf1_{k\ge i}/F_k$ onto the functions of mean zero supported on $k\ge b(i,n)$. The projection subtracts $q_i/X_{b(i,n)}$ on that set. Its squared norm is $V_{in}$. The spaces are nested, so the successive projection differences $v_n$ are orthogonal, have mean zero and satisfy $(v_n,t)=\|v_n\|^2=\Delta_{in}$.

Write $z=z_i$, $\sigma=\sigma_i$, $\tau=\tau_{in}$ and $m=\langle\sigma,\tau\rangle$. Then $\langle W_k,\sigma\rangle=0$. On the support of $v_n$ any piece omitted from $Y_0$ has $i+j\le C_s+n$. Thus its entry against $\tau$ vanishes by Lemma~\ref{lem:auxiliary_mixed_moments}. Differences of selected exterior sums have limiting entry zero there, since every term in the difference is omitted at one of the two indices. By Lemma~\ref{lem:auxiliary_short_moments} and the prime value one,
\[
 \langle W_k,\tau\rangle=\text{constant}+r_i t(k)(1-zm)/d_i'.
\]
Use $Z_{in}(k)=r_i v_n(k)(\tau/\nu_n-z\sigma)/d_i'$. In the integrated inner product,
\[
 2(W,Z_{in})-\|Z_{in}\|^2
 \ge\frac{r_i^2\Delta_{in}}{(d_i')^2}
 (\frac{2(1-zm)}{\nu_n}-\frac{1}{\nu_n}
                 +\frac{2zm}{\nu_n}-z).
\]
The vectors $Z_{in}$ are orthogonal within each row by the interval differences, and across rows by Lemma~\ref{lem:auxiliary_short_moments}. Expand $\|W-\sum Z_{in}\|^2\ge0$.
\end{proof}
\begin{lemma}[Row rewards]\label{lem:price_projection_row_rewards}
For $R_i=H_i^2/(H_i(H_i+d_i')-J_i)$ when $H_i>0$ and zero otherwise, $P\ge\sum_{i\le e}d_i+\sum_{\rm rows} R_i m_i-\mathcal C$.
\end{lemma}
\begin{proof}
Since $1<\nu_n<2$ and $z_i\le.414$ on $A$, $0\le J_i<d_i'H_i$ when $H_i>0$, using $\sum_n\Delta_{in}\le Y_i'\le q_i$ there. Maximize each quadratic from Lemmas~\ref{lem:price_projection_comparison_before_recovery} and~\ref{lem:price_projection_recovery} at $r_i=H_i d_i'\sqrt{m_i}/(H_i(H_i+d_i')-J_i)$ on positive rows, taking zero elsewhere.
\end{proof}

\subsection{Evaluation for the second profile}\label{subsec:profile_evaluation}
\begin{definition}[Rounding]\label{def:profile_evaluation_rounding}
Use Definitions~\ref{def:mixed_evaluation_scale_and_sums} and~\ref{def:mixed_evaluation_retained_product} with $H_{36\mathrm v}$ and $M_0=10^{36}$. In \DHLdef{def:mixed_evaluation_testing_probabilities} take $d=(10,50,250,1100,2200,1900,2200,2530,3300)$.
\end{definition}
\begin{lemma}[Mass bounds]\label{lem:distribution_profile_mass_bounds}
For $g_*=1031262722904764944273238055460533593$ we have $g_*\le M_0G\le g_*+9905$.
\end{lemma}
\begin{proof}
Use the integer products and slice weights in Lemma~\ref{lem:mixed_evaluation_mass_endpoints} with the changed height entries. The absolute heights are below $4096$ by the knots and the floor errors. Summing the lower and upper ordinary products and then the degree floors gives
\[
\begin{aligned}
\lfloor10^{30}I_-\rfloor&=1000000000131385203876617802118
                         =\lceil10^{30}I_+\rceil-1,\\
\sum_{i\le e}l_i&=726065881940506794757042809447714418,\\
\sum_{i> e}l_i&=305196840964258149516195246012819175,\qquad
\sum_i(u_i-l_i)=9905 .
\end{aligned}
\]
The grade-zero floors after reduction sum to $1027970576168213325317199661585550433$. The grade-one sum is $3102811478801651700077762069278318$.
\end{proof}
\begin{definition}[Two distinct factors]\label{def:distribution_profile_distinct_factors}
Take $l=1$, $a=.0985$, $f=.0663,.074$. Write $p^-_v=\lfloor QD(jh/v)\rfloor/Q$ and $s_v=(c_1^2-v^2)/(2vc_1)$. Put $r=\min((jh-a-f)_+^2/(2af),s_a s_f)$.
\end{definition}
\begin{definition}[Bivariate charge]\label{def:distribution_profile_bivariate_charge}
At $(0,0)$ bound $10^4\Delta_{.01,x}\Delta_{.01,y}D_{i,1}(v)$ above using $v_j(x,y)=p^++(p^+-p^-_a)x+(p^+-p^-_f)y+rxy$. Use the node rounding of Lemma~\ref{lem:mixed_evaluation_large_factor_counts}.
\end{definition}
\begin{lemma}[Grade-one count]\label{lem:profile_evaluation_grade_one_count}
For $n(f)\ge2$ in grade one the smaller of this charge and $N_{i1}(f,2)$ bounds the mass in units of $1/M_0$.
\end{lemma}
\begin{proof}
One factor must exceed $a$, and a distinct factor exceeds $f$. In different coordinates use the linear terms. In a single coordinate count ordered pairs under the law of Lemma~\ref{lem:rescaled_factors_conditional_law}. The integral of $1/(uv)$ on $a<u\le c_1,f<v\le c_1,u+v\le jh$ is bounded by the area of the translated triangle divided by $af$ and by $\log(c_1/a)\log(c_1/f)\le s_as_f$. The mixed coefficient suffices on multiplying the coordinate bounds. All higher terms have nonnegative coefficients. Apply the mixed difference and the original count bound of Lemma~\ref{lem:mixed_evaluation_large_factor_counts}.
\end{proof}
\begin{definition}[Size charges]\label{def:profile_evaluation_size_charges}
Use \DHLdef{def:mixed_evaluation_failure_sums} with the thresholds of each class, taking the larger final threshold for $V$. For $W'$ use test eight alone with $d_8=1600$ at threshold $t_j-.2578$, summing over all three grades. Write $w_j$ for this last charge.
\end{definition}
\begin{definition}[Mass lists]\label{def:profile_evaluation_mass_lists}
Use Definitions~\ref{def:mixed_evaluation_individual_floors} and~\ref{def:mixed_evaluation_cumulative_floors} for the new classes with $h_i'$ also for $B'$, the size charges of \DHLdef{def:profile_evaluation_size_charges} and the smaller pair charges of \DLT{profile_evaluation_grade_one_count}. Append $w_j$ to the exterior list.
\end{definition}
\begin{lemma}[Cumulative bounds]\label{lem:profile_evaluation_cumulative_bounds}
In units $1/M_0$ the first two partial sums bound cumulative masses below, and $w_j$ bounds $W'$ above.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:mixed_evaluation_size_charges}, \ref{lem:mixed_evaluation_large_factor_counts} and~\ref{lem:profile_evaluation_grade_one_count}. With the lower grade restriction removed the size argument applies also to grade two with its own cap. For every third difference multiply by $10^6$ and divide by $6$ before the final upward rounding. Subtract the individual charges within each grade, take positive parts and use the larger floor for the union. Summing the first and second partial sums gives
\[
\begin{array}{c|rr}
 &\text{first}&\text{second}\\
\text{short}&283580468030688510232175401539839779&
287143128864642094637188226701525369\\
\text{exterior}&17712283892701343606005998713280667&
17741456057744553009709280106887599
\end{array}
\]
Here $\sum_{j>K}w_j=1171844802761224159306894$. The third exterior entry uses the total upper endpoint after subtracting the first two entries, thus allowing all remaining mass at the cost of $W$ before paying for $W'$.
\end{proof}
\begin{definition}[Directed increments]\label{def:profile_evaluation_directed_increments}
Round down and up at $24$ decimal places by $\lfloor\,\cdot\,\rfloor_*$ and $\lceil\,\cdot\,\rceil_*$. At position $n$ put $x_n=1/X_{b(i,n)}$. Start $D_0=\lfloor Y_i'\rfloor_*$, then use $D_n=q_i^2\lfloor x_n\rfloor_*$.
\end{definition}
\begin{definition}[Lower rewards]\label{def:profile_evaluation_lower_rewards}
In \DLT{price_projection_row_rewards} replace each $\Delta_{in}$ by $(D_{n^-}-q_i^2\lceil x_n\rceil_*)_+$ with $n^-$ the preceding position, starting at zero. Give unpriced pieces reward zero.
\end{definition}
\begin{lemma}[Prime score]\label{lem:profile_evaluation_prime_score}
We have $10^{36}P\ge993972486177886709469303950113643829$.
\end{lemma}
\begin{proof}
The directed differences are lower bounds by \DHLdef{def:price_projection_increments} and nonnegativity. Sum the price differences backwards with multipliers $F_k,1/F_k,F_k/s_{1k},F_k/s_{2k}$ to obtain $X,Y',T,V$, respectively. Extend these sums constantly below $e+1$ and by zero beyond $K$. The price table has $q_k\ge q_{k+1}\ge0$, positive $s_{lk}$ and $\sum10^{10}q_k=79671626184576132$ by summation. For $(j,s)$ put $c=C_s+1-j$, $d=D_s+1-j$, $b=E_s+1-j$. The upper unit cost from \DHLdef{def:price_projection_costs} is
\[
 \lceil X_c/g(z_{js})+\beta_1(T_d-T_c)+\beta_2(V_b-V_d)\rceil_* .
\]
At each degree substitution gives nonincreasing lower rewards in order $A,B',Z$ and nondecreasing upper costs in order $U,V,W,W'$. Multiply by the lists of \DHLdef{def:profile_evaluation_mass_lists}, rounding each reward product down to an integer and each cost product up. The resulting sums are
\[
\begin{array}{crcr}
 A&272074008402388201314255611598039926&U&6552736876875961580524262951404029\\
 B'&2634517647370481939976407868957999&V&145144951866740430276624526334416\\
 Z&61989597405634380410232870025457&W&165996255759382420107157161992126\\
 &&W'&33325282318491473067031363400
\end{array}
\]
By \DLT{profile_evaluation_cumulative_bounds} and summation by parts, the first column of amounts gives a lower reward and the second an upper cost. Adding the early floor of \DLT{distribution_profile_mass_bounds} to their difference proves the bound by \DLT{price_projection_row_rewards}.
\end{proof}

\begin{definition}[Exterior partition for two families of tests]\label{def:exterior_partition_for_two_families_of_tests}
Use \DHLdef{def:distribution_ranges_profile} and the classes of Definitions~\ref{def:distribution_ranges_short_classes}--\ref{def:distribution_ranges_remaining_classes}. Allow grade two also in $V$, keeping both size tests. Form $W,W'$ after this change.
\end{definition}
\begin{definition}[Entry indices]\label{def:exterior_partition_entry_indices}
Keep \DHLdef{def:distribution_ranges} with $C_{W'}:=D_{W'}:=E_{W'}:=13810$. Write $r:=i+o_g$ for a row $(i,g)$. Use all positions of \DHLdef{def:distribution_ranges_tests} on $A,B'$ and none on $Z$.
\end{definition}
\begin{definition}[Lift levels]\label{def:exterior_partition_lift_levels}
In Definitions~\ref{def:ordinary_lifts_levels}--\ref{def:ordinary_lifts_effective_level} put $z_{B'}(t):=z_A(t)$ and $z_{W'}(t):=.05$. Keep the exterior prime cutoff $.199$ and the unrestricted short lifts.
\end{definition}
\begin{lemma}[Enlarged class]\label{lem:enlarged_exterior_partition_class}
Lemmas~\ref{lem:distribution_ranges_partition}, \ref{lem:ordinary_lifts_short_entries} and~\ref{lem:ordinary_lifts_exterior_entries} hold with Definitions~\ref{def:exterior_partition_for_two_families_of_tests} and~\ref{def:exterior_partition_entry_indices}.
\end{lemma}
\begin{proof}
The boundary argument of \DLT{distribution_ranges_partition} and the short pieces are unchanged. The added part of $V$ has physical tail above $.059$ at most $.2255$ by its last test. For $A,V$ the two tests remove at least $(1.58+.42)\lambda$ strictly below the pivot through $.059$. Above this, if $A$ contributes to the inclusive tail $F$, it supplies at most one factor and
\[
 F+2\lambda\le .2255+3(.0985)=.521.
\]
Without that contribution use $2(.2255)$ for two or more factors, since $2\lambda\le F$, and $3(.1705)$ for one. All these bounds are below $14427h$. Thus Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives the same order two density as in \DLT{distribution_ranges_density_from_two_lists}.

For $B',V$ the proof of \DLT{distribution_ranges_other_rows} uses only the exterior tail bound $.2578$ and the cap $.1705$. For $Z,V$ use $14482-646<13837$. The primitive averages of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} still apply to all three grades. This proves the asserted entries by the argument of Lemma~\ref{lem:ordinary_lifts_exterior_entries}, since the ranges on $W'$ only decrease.
\end{proof}
\begin{lemma}[Two classes of rows]\label{lem:exterior_partition_ordinary_entries}
Lemma~\ref{lem:ordinary_lift_comparison} holds with Definitions~\ref{def:exterior_partition_for_two_families_of_tests}--\ref{def:exterior_partition_lift_levels}.
\end{lemma}
\begin{proof}
For any ordinary pair with $W'$ use direct counting, since the sum of its degree exponent and level is at most $.346$ and every other such sum is below $.650$. Except for pairs with $B'$ the proof of Lemma~\ref{lem:ordinary_lift_comparison} now applies unchanged. In particular $U$ has degree at least $7530$ when selected for the ordinary sum. The proof against $V$ uses only its level and the cap $.1705$.

Use $T',u,\nu$ of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. Below $u=.499995$ use its small modulus argument, covering $B',Z$ since $(2K-182-646)h<.499995$. Otherwise use width $T'-u+g_0+2\cdot10^{-7}$. With $B'$ against $A,B',U$ take $g_0:=.000041$. The side $A$ suffices by \DLT{dense_pair_density_for_ordinary_sum}. On the other pairs $B'$ removes one pivot through $.0663$. Above it, two $B'$ sides give $F+\lambda\le3(.1303)$, and against $U$ use $.2043+2(.1303)$, since its tail above $.059$ is at most $.2043$.

Against $V,W$ take $g_0:=.019$. Above $.0663$ use $.2578+2(.1303)=.5184<T'+g_0$ when $B'$ contributes, and $.296+.1705$ otherwise. Lemma~\ref{lem:rescaled_factors_insertion_at_any} therefore supplies the divisor width throughout. With the first choice of $g_0$ the two bounds for $z+3.5t$ sum to at most $1.23783+1.26183$ and with the second to at most $1.23783+1.2185$. Adding $2g_0$ still gives less than $2.4999$.

The smooth estimate of \DLT{dense_pair_ordinary_limit} applies for $\nu\le.5$. For larger $\nu$ the completion argument there has $T'\le(K-182)h+.296<.548$. Its first two powers are at most
\[
 3(.548)-.75-1+.019021/2,\qquad 2(.548)-1.5+.019021
\]
up to $8\cdot10^{-8}+o(1)$, and the third is $-.00002$ up to the same error. All are negative. The ordinary main terms follow from Lemma~\ref{lem:ordinary_lift_comparison} with these levels.
\end{proof}
\begin{lemma}[Mixed entries at the shifted degree]\label{lem:exterior_partition_mixed_entries_at_shifted_degree}
Lemma~\ref{lem:auxiliary_short_moments} extends to the tests on $B'$. On $A,B'$ we have $\langle\tau_n,\sigma_{js}\rangle\to0$ for $r+j\le C_s+n$.
\end{lemma}
\begin{proof}
Use the vectors of \DHLdef{def:auxiliary_moment_vectors} on both classes. \DLT{distribution_ranges_short_moduli} applies on all short pairs with a row. Every short lift has level at most $.414$, so the expansion with at most seven rough factors in Lemma~\ref{lem:auxiliary_short_moments} remains valid. The test against test expansion is unchanged. Apply that proof with Lemma~\ref{lem:exterior_partition_ordinary_entries} for the ordinary entries. This gives the asserted orthogonality and the same norm ceiling $\nu_n$ on each normalized row.

On $A$ use Lemma~\ref{lem:auxiliary_mixed_moments} with the order two calculation of Lemma~\ref{lem:enlarged_exterior_partition_class} for the new $V$. The smaller level on $W'$ only restricts the marked expansion. On $B'$ against $U$ the actual degree sum satisfies $i+j\le14482+n$. \DLT{distribution_ranges_other_rows} supplies order two density at $(14482+n)h>.52131$, precisely the range used for $V$ in Lemma~\ref{lem:auxiliary_mixed_moments}. Against $V,W$ we have $i+j\le14300+n$. Use the same density lemma at order one with $(14394+n)h>.51844$, the range used for $W$. In each case the mark restrictions are common to the exterior lifts and the alternatives of Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} depend only on the test. Hence Lemmas~\ref{lem:auxiliary_moments_marked_expansion}, \ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} apply exactly as in Lemma~\ref{lem:auxiliary_mixed_moments}.

Against $W'$ use $i+j\le13810-182+209=13837$. This lies below $.49999/h$, so only the classical parts of those estimates are needed. The limiting retained pairings vanish by disjointness in all cases.
\end{proof}
\begin{definition}[Two degree dependent levels]\label{def:exterior_partition_two_degree_dependent_levels}
For $b_1,b_2$ of \DHLdef{def:ordinary_lifts_two_corrections} take respectively $a:=.41959,.41365$ and $d:=a-.4$. Put $c_{1j}:=.83318-2t_j$ and $c_{2j}:=\min(.74995-1.75t_j,.95730-2.5t_j)$.
\end{definition}
\begin{definition}[Average over five vertices]\label{def:exterior_partition_average_over_five_vertices}
Put $M(a):=(5a-2)^4\sum_{v}v^{-1}/3600$, where $v$ runs over the five vertex products in the proof of Lemma~\ref{lem:mixed_distribution_short_matrix} at cutoff $a$.
\end{definition}
\begin{definition}[Two exterior charges]\label{def:two_exterior_partition_charges}
Use $J_j$ of \DHLdef{def:mixed_widths_charge_by_degree} with $c_{lj}$ and $d$ for the chosen cutoff, dividing each original triangle into sixteen by quartering the edges. Set $\beta_{lj}:=10^{-10}\lceil10^{10}M(a)(12/5)d^2J_j/.586\rceil$.
\end{definition}
\begin{lemma}[Pair charges for the two corrections]\label{lem:exterior_partition_pair_charges_for_two_corrections}
For an exterior sum $Y$, restricted to $U$ for $l=1$, we have $\limsup\mu_l[Y,Y]_{b_l}\le .586\sum_Y\beta_{lj}m_{js}$.
\end{lemma}
\begin{proof}
In the gap simplex of Lemma~\ref{lem:mixed_distribution_short_matrix} the reciprocal product is convex, since its logarithm is a sum of negative logarithms of positive affine functions. Its affine interpolant at the five vertices has integral equal to the volume times the mean vertex value, by symmetry in barycentric coordinates. Hence $\mu_l\le M(a)$ by that lemma's Jacobian and density.

Use the weight $(1+u+v)_+$ and polygon of \DHLdef{def:mixed_widths_pair_weights} at the corresponding $d$. The ten weights sum to at least ten, by the pair sum identity of Lemma~\ref{lem:mixed_widths_weighted_pairs}. For a cell with upper pair sum $\xi$ use level $c_{lj}-\xi/2$. For $l=1$ we have $.24118\le c_{1j}<.318$ and $.37<1-3a/2\le\xi\le a$. The levels are positive and below $.134$, and the two primes exceed both this and the retained cap $.1303$ on $U$. For $l=2$ we have $.21730\le c_{2j}<.299$ and $1-2a>.1705$. Again the levels are positive and smaller than $1-2a$. Thus the marked lifts equal one on the signal after imposing the pair divisibilities.

For $l=2$ the argument of Lemma~\ref{lem:mixed_widths_weighted_pairs} works with $T'\ge2(K+1)h>.515$, since $1.1703-2.5T'$ and $1.99964-4T'$ remain negative, and $\nu>.40$ up to vanishing errors. For $l=1$ we have $\nu\ge2T'-.66636-o(1)$ by counting the marked product once. For $u<.499995$ use the small modulus argument of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} with the divisor bounded grouped coefficient. For larger $u$ the two $U$ sides give width $T'-u+.0000412$ also from degree $K+1$ by Lemma~\ref{lem:ordinary_lifts_correction_costs}. Outside direct decay the divisor target $(u-\nu)_++ .00002$ plus this width is below $.153<u$. In the completion calculation of \DLT{dense_pair_ordinary_limit} the first two powers are at most
\[
 1.5(.66636)-1+.000031,\qquad -4T'+3(.66636)+.000062
\]
up to $8\cdot10^{-8}+o(1)$. These and the third power $-.00002$ are strictly negative.

Consequently the pair integrals of Lemma~\ref{lem:mixed_widths_weighted_pairs} bound both exterior forms. On the smaller triangles the affine interpolation and barycentric integration of Lemma~\ref{lem:mixed_widths_five_prime_charge} give the stated charges. For $K<j\le N$ the first, last and summed values of $10^{10}\beta_{lj}$ are respectively
\[
 (2551335,7720170,4455140691),\qquad(346425,2294719,757991054).
\]
\end{proof}
\begin{definition}[Price multipliers]\label{def:exterior_partition_price_multipliers}
Interpolate $a_k,b_k',c_k'$ linearly from the nodes in the proof of Lemma~\ref{lem:exterior_partition_shifted_score}, extending constantly at the ends. Multiply $\rho_k,s_{1k},s_{2k}$ of \DHLdef{def:projected_price_table} respectively by $a_k/100,b_k'/100,c_k'/100$.
\end{definition}
\begin{definition}[Interval sums]\label{def:exterior_partition_interval_sums}
With the modified data put $F_k:=1+s_{1k}+s_{2k}$. Write $q_r,X_r,Y'_r,T_{lr},A_{lr}$ for the sums over $k\ge r$ of $\rho_k$ times $1,F_k,1/F_k,F_k/s_{lk},s_{lk}/F_k$, respectively, using $e<k\le K$.
\end{definition}
\begin{definition}[Row penalty]\label{def:exterior_partition_row_penalty}
Put $D_r:=q_r-A_{1,r+136}-A_{2,r+95}$. Form $J_i$ from Definitions~\ref{def:price_projection_cumulative_prices} and~\ref{def:price_projection_increments} on $A,B'$ with price index $r$ in place of $i$, retaining $z_i$ at the actual degree. Set $J_i:=0$ on $Z$.
\end{definition}
\begin{definition}[Interval cost]\label{def:exterior_partition_interval_cost}
Keep the selections of \DHLdef{def:price_projection_three_selections} at the revised indices. In \DHLdef{def:price_projection_costs} put $X_{lk}:=\sum_{Y_l}\beta_{lj}m_{js}$ for $l=1,2$. Use the modified prices and levels throughout $\mathcal C$.
\end{definition}
\begin{lemma}[Support of the correction entries]\label{lem:exterior_partition_support_of_correction_entries}
For a selected row the entry $[S_i,Y_l]_{b_l}$ vanishes in the limit for $k-r\ge136$ if $l=1$ and for $k-r\ge95$ if $l=2$.
\end{lemma}
\begin{proof}
For $Y_1$ only $U$ occurs and $k+j\le14664$. Thus $r+j\le14528$ in the first range. For $Y_2$ we have $k+j\le D_s$ and $D_s-E_s\le95$, hence $r+j\le E_s$ in the second range. In both cases the prime entry and the corresponding signed entry vanish by Lemma~\ref{lem:enlarged_exterior_partition_class}. Subtract them and sum over the selected exterior pieces.
\end{proof}
\begin{definition}[Rewards at the shifted degree]\label{def:exterior_partition_rewards_at_shifted_degree}
For $q_r>0$ put $R_i:=q_r^2/(q_r^2+(1-z_i)D_r-J_i)$, suppressing the class index. Give all other pieces above $e$ reward zero.
\end{definition}
\begin{lemma}[Projection with shorter correction ranges]\label{lem:shorter_correction_range_projection}
We have $P\ge\sum_{i\le e}d_i+\sum_{\rm rows}m_i R_i-\mathcal C$.
\end{lemma}
\begin{proof}
Use the normalized vectors of \DHLdef{def:price_projection_row_vectors} along a common limiting subsequence as in \DLT{price_projection_comparison_before_recovery}. All relevant norms are bounded by Lemmas~\ref{lem:enlarged_exterior_partition_class}, \ref{lem:exterior_partition_ordinary_entries}, \ref{lem:exterior_partition_mixed_entries_at_shifted_degree} and~\ref{lem:exterior_partition_pair_charges_for_two_corrections} and the marked square bounds in the last proof. Omit zero masses. Write $d_i':=1-z_i$, and take real coefficients $a_i'$ in place of the row coefficients of \DHLdef{def:price_projection_primary_square}. The prime Bessel estimate of \DLT{price_projection_comparison_before_recovery} uses the linear term $2q_r a_i'w_i/d_i'$ on each row.

At interval $k$ decompose $w_i$ on the selected rows as in that lemma using Lemma~\ref{lem:enlarged_exterior_partition_class}. For $l=1,2$ write $I_l$ for the selected rows with $k-r<136,95$, respectively. Bessel in the $b_l$ form gives
\[
 \sum_{i\in I_l}[S_i,Y_l]_{b_l}^2/d_i'\le X_{lk},
\]
by the short diagonal $\mu_l$, Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections} and $d_i'\ge.586$. Lemma~\ref{lem:exterior_partition_support_of_correction_entries} allows us to apply the quadratic bound only on $I_l$. This costs $F_kX_{lk}/s_{lk}$ and $s_{lk}(a_i')^2/(F_k d_i')$ for each active row. The ordinary square $W_k$ costs $F_kX_{0k}$ and $(a_i')^2/(F_kd_i')$ on all selected rows, with $F_k\|W_k\|^2$ added back by expansion. Summing against $\rho_k$ gives the row coefficient
\[
 Y'_r+\sum_{r\le k<r+136}\rho_k s_{1k}/F_k+
 \sum_{r\le k<r+95}\rho_k s_{2k}/F_k=D_r
\]
by $1+s_{1k}+s_{2k}=F_k$.

For each tested row project $\mathbf1_{k\ge r}/F_k$ in the interval measure $\rho_k F_k$ as in \DLT{price_projection_recovery}. A piece omitted from $Y_0$ for $k\ge r-n$ has $r+j\le C_s+n$. Lemma~\ref{lem:exterior_partition_mixed_entries_at_shifted_degree} thus gives the constant exterior entry on this support and the orthogonality across rows. Lemma~\ref{lem:exterior_partition_ordinary_entries} gives $\langle W_k,\sigma_i\rangle=0$. The projection differences therefore recover at least $\sum_i (a_i')^2J_i/(d_i')^2$ from the integrated square.

The resulting contribution per row, apart from the exterior cost, is
\[
 m_i-(\sqrt{m_i}-q_r a_i'/d_i')^2-(d_i'D_r-J_i)(a_i')^2/(d_i')^2.
\]
For $q_r>0$ we have $D_r\ge Y'_r>0$ and $J_i<d_i'Y'_r$ by the norm ceilings and the sum of the projection increments. Maximization of this quadratic gives $m_iR_i$. Zero prices allow $a_i'=0$.
\end{proof}
\begin{definition}[Central endpoints at all three grades]\label{def:exterior_partition_central_endpoints}
Use Definitions~\ref{def:mixed_profile_central_values}--\ref{def:mixed_widths_directed_endpoints} for \DHLdef{def:profile_evaluation_rounding}, including the mixed differences of \DHLdef{def:distribution_profile_bivariate_charge}. Use $(\lfloor M_0u\rfloor-1)_+$ also on the grade two difference $D_{i,2}(p_2)-D_{i,2}(p_1)$ with central value $u$.
\end{definition}
\begin{definition}[Exterior floors]\label{def:exterior_partition_floors}
Use \DHLdef{def:profile_evaluation_mass_lists} with these endpoints. Add to its second exterior partial sum the positive part of the grade two floor less the nine $V$ size charges at grade two. Subtract the same amount from its third entry.
\end{definition}
\begin{lemma}[Bounds for the new lists]\label{lem:exterior_partition_bounds_for_lists}
Both lists bound the first two partial sums below. The exterior total through the third entry and the extra $W'$ charge are upper bounds.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with the new heights. Their absolute values are below $4096$ at the knots and after interpolation. At the mixed nodes the two increments are at most $.01$ each and the cross term is at most $.0001$ since $s_a s_f<1$. Thus the inputs remain below $1.04$ and the absolute difference multipliers sum to $40000<2^{21}$. The three separate charges for $W'$ use one list each. In the central products of \DLT{degree_masses_contractions}, summing before normalization gives
\[
 \lfloor10^{30}I_0'\rfloor=1000000000131385203876617802118.
\]
Each requested numerator has absolute value below $2I_0'$ by the same finite sums. Hence the error bound $10^{-36}$ of Lemma~\ref{lem:mixed_widths_precision_of_central_sums} applies. The summed endpoints are
\[
\begin{aligned}
 \sum_i l_i&=1031262722904764944273238055460526348,\\
 \sum_i u_i&=1031262722904764944273238055460550874,\\
 \sum_{i\le e}l_i&=726065881940506794757042809447709432.
\end{aligned}
\]
For the additional floor subtract the nine charges of \DHLdef{def:mixed_evaluation_failure_sums} using the grade two erased heights and cap $.1705$. The thresholds are $.42b_{k+1}$ for $k<8$ and $\max(.42(.059),t_j-.2255)$ at $k=8$. Dropping the lower grade restriction in the nonnegative square gives the upper charges by the proof of Lemma~\ref{lem:mixed_evaluation_size_charges}. The extra mass belongs to $V$ disjointly from both earlier grades. The upper charge for $W'$ is unchanged in form, since every such piece fails $S_8\ge t_j-.2578$. Sum its three separately rounded charges as in \DHLdef{def:profile_evaluation_size_charges}.

For the other entries use \DLT{profile_evaluation_cumulative_bounds}, including $10^6/6$ exactly at order three. Summing the first two cumulative bounds over $e<i\le K$ and $K<j\le N$ respectively gives
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&283580468030688510222508574837355586&287143128864642094637187810640289889\\
 U,V&17712283892701343605292967851324275&17804224154315064885812048247467451
\end{array}
\]
The added grade two floor sums to $62768096570511876102768151848355$ and the $W'$ charge sums to $1171844802761224170996876$. The third exterior entry completes the degree upper endpoint, allowing the whole remainder at the cost of $W$ before charging $W'$ separately.
\end{proof}
\begin{definition}[Rounded rewards and costs]\label{def:exterior_partition_rounded_rewards_and_costs}
Use Definitions~\ref{def:profile_evaluation_directed_increments} and~\ref{def:profile_evaluation_lower_rewards} at $r$ for both tested classes, retaining $z_i$ in $J_i$. At $(j,s)$ put $c:=C_s+1-j$, $d:=D_s+1-j$ and $b:=E_s+1-j$.
\end{definition}
\begin{lemma}[Shifted score]\label{lem:exterior_partition_shifted_score}
We have $10^{36}P\ge994643161049281328097915366403064122$.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:exterior_partition_price_multipliers}.
\[
\begin{array}{c|rrrrrrrrr}
 k&6252&6380&6472&6550&6640&6770&6890&7000&7135\\ \hline
 a_k&750&71&117&107&107&103&102&101&101\\
 b'_k&54&49&78&71&63&52&45&39&33\\
 c'_k&168&54&58&49&41&34&29&26&22
\end{array}
\]
All multipliers are positive. Form the original differences first and sum the modified differences backwards. There are $884$ positive differences and $10^{12}q_{7000}=358982711977$. Use exact interval sums in \DHLdef{def:exterior_partition_interval_sums}. For the first projection difference start at $\lfloor Y'_r\rfloor_*$ and subtract $q_r^2\lceil 1/X_{\max(e+1,r-n)}\rceil_*$. At subsequent positions start at $q_r^2$ times the corresponding downward reciprocal for the preceding position. Taking positive parts gives lower increments by nonnegativity of the true differences. Each coefficient $1/\nu_n-z_i$ is positive. Use the resulting lower $J_i$ in \DHLdef{def:exterior_partition_rewards_at_shifted_degree}.

By summing the three selections in \DHLdef{def:exterior_partition_interval_cost} the upper unit cost is
\[
 \lceil X_c/g(z_{js})+\beta_{1j}(T_{1d}-T_{1c})+\beta_{2j}(T_{2b}-T_{2d})\rceil_*.
\]
At each degree the three lower rewards are nonincreasing and the four upper costs nondecreasing in the stated class orders, by substitution. Hence Lemma~\ref{lem:exterior_partition_bounds_for_lists} and summation by parts allow the lower reward list and upper cost list. In units of $10^{-36}$ round each reward times its integer mass down and each cost times its integer mass up. Summing over degrees gives
\[
\begin{array}{c|r@{\qquad}c|r}
 A&272368523839138162181634611483329063&U&6474672084320566162812231084937245\\
 B'&2841734290344309818462562731227639&V&207927361980445486607020384137965\\
 Z&62175016139565513253570824933424&W&11416573629380617505284821758785\\
 &&W'&1138016917111905553651793301441
\end{array}
\]
Adding the three rewards to the early floor of Lemma~\ref{lem:exterior_partition_bounds_for_lists} and subtracting the four costs proves the claim by \DLT{shorter_correction_range_projection}.
\end{proof}

\begin{definition}[Adjusted heights]\label{def:adjusted_profile_heights}
At each original knot $m$ replace an integer entry $v$ of $H_{36\mathrm v}$ at grade $l$ and triple $r$ by $\lfloor(A_l(m)v+10^9D_{lr}(m))/10^6\rfloor$. Use \DHLdef{def:prime_profile_heights} on the resulting integers.
\end{definition}
\begin{definition}[Adjustment functions]\label{def:adjusted_profile_adjustment_functions}
For the first six triples $(r,r,0)$ use $0\le r\le5$. Set $D_{lr}:=0$ outside these triples and for $l=2$. Interpolate $A_l$ and the remaining $D_{lr}$ linearly at the nodes in the proof of Lemma~\ref{lem:ordinary_norm_of_adjusted_profile}.
\end{definition}
\begin{definition}[Adjusted profile]\label{def:adjusted_profile}
Use Definitions~\ref{def:distribution_ranges_profile} and~\ref{def:exterior_partition_for_two_families_of_tests}--\ref{def:exterior_partition_lift_levels} with the heights of \DHLdef{def:adjusted_profile_heights}. Keep the same coordinate factors, triples and $31$ original knots.
\end{definition}
\begin{lemma}[Ordinary norm of the adjusted profile]\label{lem:ordinary_norm_of_adjusted_profile}
The heights have absolute value below $4096$ and $I>.99$.
\end{lemma}
\begin{proof}
Take the following values of $m,A_0,A_1,A_2$ in order.
\[
\begin{array}{r|rrr}
0&1009802&768407&-820925\\
5258&997029&979245&998200\\
6199&992503&1111766&1007012\\
6781&976508&1501072&993675\\
7223&1020968&1397666&1003566\\
7583&992928&1233400&1151950\\
7832&1048074&1679805&1639527\\
8081&1038308&2591230&2828480\\
8192&886274&433207&3160124
\end{array}
\]
In the same order of nodes take the six entries $D_{0r}$ in increasing $r$ to be
\[
\begin{array}{rrrrrr}
-11913&-4211&-5263&35192&34905&2101956\\
-1811&-18338&4145&19758&17333&-34037077\\
-1220&-31275&6358&14683&25979&8751766\\
-15659&-89630&-16167&16005&125604&-58620755\\
51433&-6308&-6338&-10147&28023&19566176\\
12022&-30512&17376&2078&6567&-115739262\\
33051&-16861&-15053&-8368&52819&-6154462\\
-2031&8823&-18985&25&23888&438837969\\
-7540&11866&379&1375&-4988&331975049
\end{array}
\]
and take $D_{1r}$ in the same order to be
\[
\begin{array}{rrrrrr}
306238&106281&41667&-9966314&-163192&1952\\
-63380&-65816&-16073&247519&104352&986430\\
-51093&11029&-925&42887&6808&-2378507\\
112118&65487&7254&-153752&-38663&11577229\\
245042&82866&9795&-131973&-63164&19204219\\
155315&-57719&-25928&-51696&88180&5872293\\
257007&110146&-11950&-95939&-15885&73716549\\
-7806&54422&-1607&-67235&-18174&353051216\\
5362&-6966&-251&-49893&3408&206168686
\end{array}
\]
Apply the floor of \DHLdef{def:adjusted_profile_heights} only at the original knots. The $3348$ integers have sum $180688467797002$ and maximum absolute value $3000657013625$ by substitution. The slope floors introduce an error at most $N/Q$ from interpolation of the scaled knot heights. Thus the asserted height bound holds. In the $36$ coordinate contraction of \DLT{degree_masses_contractions} take the three grade differences with these heights and the floors of \DHLdef{def:mixed_profile_central_values}. Summing over the triples, overlaps and degrees gives
\[
 \lfloor10^{30}I_0'\rfloor=1000000044648115790600670188328.
\]
The ordinary error bound $2^{80}/Q$ in the proof of Lemma~\ref{lem:mixed_widths_precision_of_central_sums} uses only the height bound and the unchanged coordinate factors, so $I>.99$.
\end{proof}
\begin{definition}[Polynomial on a pair]\label{def:adjusted_profile_polynomial_on_pair}
With $u,v$ of \DHLdef{def:mixed_widths_pair_weights} at the respective cutoffs of \DHLdef{def:exterior_partition_two_degree_dependent_levels}, put $f(t):=(-17+83t+259t^2-70t^3-69t^4)/100$ and $R(u,v):=1+(u+4v)f(u)+(v+4u)f(v)$.
\end{definition}
\begin{lemma}[Sum over the ten pairs]\label{lem:adjusted_profile_sum_over_ten_pairs}
On either five-prime signal the ten weights $R(u,v)_+$ sum to at least $10-o(1)$ uniformly.
\end{lemma}
\begin{proof}
For prime exponents $y_i$ put $u_i:=(y_i-.2)/d$ and $S:=\sum_{i=1}^5u_i$. Then
\[
 \sum_{i<j} R(u_i,u_j)_+\ge\sum_{i<j}R(u_i,u_j)
 =10+4S\sum_{i=1}^5f(u_i),
\]
where the first step follows by taking positive parts and the second by collecting the coefficient $4u_i+4\sum_{j\ne i}u_j$ of each $f(u_i)$. The exponent sum is $1+O(1/\log x)$ and $d>0$ is fixed. Thus $S=O(1/\log x)$ and $f$ is bounded on the occurring compact interval. Fixed translations of the endpoints have the same negligible cost as in Lemma~\ref{lem:mixed_widths_weighted_pairs}.
\end{proof}
\begin{definition}[Full pair polygon]\label{def:adjusted_profile_full_pair_polygon}
Use vertices $(-3/4,-3/4)$, $(1/2,1/2)$, $(-1/3,4/3)$ and $(-2,1/2)$ in order. Join the first vertex to the third. Divide each edge into $24$ equal parts and subdivide each triangle by the parallels through these points.
\end{definition}
\begin{definition}[Positive coefficients]\label{def:adjusted_profile_positive_coefficients}
On a small triangle $T$ with vertices $p_i$ use the unique coefficients $b_\alpha$ such that $R(\sum_{i=1}^3x_i p_i)=\sum_{|\alpha|=5} b_\alpha\binom5\alpha x^\alpha$ for $\sum_i x_i=1$. Here $\binom5\alpha:=5!/\prod_i\alpha_i!$.
\end{definition}
\begin{definition}[Pair integral]\label{def:adjusted_profile_polynomial_pair_integral}
Use $f_j$ of \DHLdef{def:mixed_widths_pair_weights} with $c_{lj}$ of \DHLdef{def:exterior_partition_two_degree_dependent_levels}. Set $J_{lj}^*:=\sum_T |T|\sum_{|\alpha|=5}(b_\alpha)_+\sum_{i=1}^3(\alpha_i+1)f_j(p_i)/168$, where $|T|$ is area.
\end{definition}
\begin{definition}[Charges for the adjusted profile]\label{def:charges_for_adjusted_profile}
Set $\gamma_{lj}:=10^{-10}\lceil10^{10} M(a)(12/5)d^2J_{lj}^*/.586\rceil$ with $M(a)$ from \DHLdef{def:exterior_partition_average_over_five_vertices}. Use $\gamma_{lj}$ in place of $\beta_{lj}$ in \DHLdef{def:exterior_partition_interval_cost}.
\end{definition}
\begin{lemma}[Polynomial pair bound]\label{lem:adjusted_profile_polynomial_pair_bound}
For \DHLdef{def:adjusted_profile}, Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections} holds with $\gamma_{lj}$ in place of $\beta_{lj}$. We have $\gamma_{lj}<.685\beta_{lj}$ at every exterior degree.
\end{lemma}
\begin{proof}
For $y\le z$ the constraints $1-3a/2\le y+z\le a$ and $2z-y\le3a-1$ give exactly the polygon of \DHLdef{def:adjusted_profile_full_pair_polygon} after rescaling, as in Lemma~\ref{lem:mixed_upper_bounds_two_marked_primes}. Use the full polygon since $R_+$ can be positive even when $1+u+v\le0$. In the proof of Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections} majorize the signal by the sum of the marked squares with the new weights and multiplier $24/(10-o(1))$ by \DLT{adjusted_profile_sum_over_ten_pairs}. The levels are valid on this entire polygon. The two completion estimates there use only the retained caps and the exterior tests. Taking suprema on fixed cells and refining as in Lemma~\ref{lem:mixed_widths_weighted_pairs} leaves the integral of $R_+ f_j$.

To compute $b_\alpha$, homogenize each monomial of degree $r$ after substitution by multiplying by $(x_1+x_2+x_3)^{5-r}$ and divide the resulting coefficient by $\binom5\alpha$. This also proves uniqueness by homogeneity. Replacing negative coefficients by zero majorizes $R_+$ since each basis monomial is nonnegative on the simplex. Convexity bounds $f_j$ by $\sum_i x_i f_j(p_i)$. The average on $T$ of $\binom5\alpha x^\alpha x_i$ is
\[
 \frac{5!}{\prod_k\alpha_k!}\frac{2(\alpha_i+1)\prod_k\alpha_k!}{8!}
 =\frac{\alpha_i+1}{168}
\]
by integration in barycentric coordinates. Thus the integral is at most $J_{lj}^*$. The same vertex estimate for $\mu_l$ as in Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections} completes the bound.

Sum the $21$ terms on each of the $1152$ triangles and round once per degree. The first, last and summed integers $10^{10}\gamma_{lj}$ over $K<j\le N$ are, for $l=1,2$ respectively,
\[
 (1746639,5220695,3032925029),\qquad (236979,1539829,514197711).
\]
Subtracting the two integer lists degree by degree gives
\[
 \min_{K<j\le N}10^{10}(685\beta_{lj}-1000\gamma_{lj})
 =\begin{cases}1025475&l=1,\\322125&l=2.\end{cases}
\]
Both minima occur at $j=7136$, proving the strict comparison.
\end{proof}
\begin{definition}[Prices for the adjusted profile]\label{def:prices_for_adjusted_profile}
Apply \DHLdef{def:exterior_partition_price_multipliers} to the original data of \DHLdef{def:projected_price_table}, using divisor $1000$ instead of $100$ and the nodes in the proof of \DLT{adjusted_profile_score}. Form the sums and rewards of Definitions~\ref{def:exterior_partition_interval_sums}--\ref{def:exterior_partition_rewards_at_shifted_degree} with \DHLdef{def:charges_for_adjusted_profile}.
\end{definition}
\begin{lemma}[Transfer to the adjusted profile]\label{lem:transfer_to_adjusted_profile}
The projection inequality of \DLT{shorter_correction_range_projection} holds with Definitions~\ref{def:adjusted_profile}, \ref{def:charges_for_adjusted_profile} and~\ref{def:prices_for_adjusted_profile}.
\end{lemma}
\begin{proof}
The heights are fixed and bounded and the norm is positive by Lemma~\ref{lem:ordinary_norm_of_adjusted_profile}. The cell boundaries, support and grades are unchanged. Thus the profile satisfies \DHLdef{def:full_weight_outer_profile}. In the expansion at each detected shift the new heights change only the coefficients multiplying the same cell indicators. The retained tests and the degree inequalities in Lemmas~\ref{lem:enlarged_exterior_partition_class}--\ref{lem:exterior_partition_mixed_entries_at_shifted_degree} are unchanged. Their proofs therefore give the same moment estimates with the new masses and normalization. The early range is unchanged by $e+N=13837$. The charge estimate is now \DLT{adjusted_profile_polynomial_pair_bound}. The price multipliers are strictly positive, so the support calculation in Lemma~\ref{lem:exterior_partition_support_of_correction_entries} and the projection in \DLT{shorter_correction_range_projection} apply without any change of index.
\end{proof}
\begin{lemma}[Mass bounds]\label{lem:adjusted_profile_mass_bounds}
For $g_*:=1031113090445492872272783433383250159$ we have $g_*\le10^{36}G\le g_*+24525$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:exterior_partition_central_endpoints} and~\ref{def:exterior_partition_floors}. The bounds of Lemma~\ref{lem:ordinary_norm_of_adjusted_profile} suffice for Lemma~\ref{lem:mixed_widths_precision_of_central_sums}. With the same input lists, recompute the erased heights by \DHLdef{def:prime_profile_erased_heights} and the $35$ coordinate products by \DLT{degree_masses_contractions}. In the central sums the erased heights have absolute value below $919$ and each requested numerator has absolute value below $2I_0'$ by substitution. The proof of Lemma~\ref{lem:exterior_partition_bounds_for_lists} therefore gives valid endpoints, including the mixed differences.

Summation gives $\sum_i l_i=g_*$, $\sum_i(u_i-l_i)=24525$ and
\[
 \sum_{i\le e}l_i=727980427345003645904300770955165528.
\]
For the short list the sums of the first and second partial sums are
\[
 280888367986375320594861285113355108,\qquad
 285320412177432480505569403051077457.
\]
For the exterior they are
\[
 17440293884646304160821469862601503,\qquad
 17550744626046144343307918193157080.
\]
The latter includes $83240127495891412207157132041983$ at grade two. The separate upper charge for $W'$ sums to $893157871654138389915112$.
\end{proof}
\begin{lemma}[Adjusted score]\label{lem:adjusted_profile_score}
We have $10^{36}P\ge994949171219309565360323693634337064$.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:prices_for_adjusted_profile}.
\[
\begin{array}{c|rrrrrrrrr}
 k&6252&6380&6472&6550&6640&6770&6890&7000&7135\\ \hline
 a_k&5706&1269&1164&1327&1172&1032&1016&996&976\\
 b'_k&539&484&551&593&537&428&368&321&270\\
 c'_k&1590&496&454&449&359&275&240&212&181
\end{array}
\]
Start from the original $884$ positive price differences, apply the interpolated multipliers and sum backwards as in \DHLdef{def:exterior_partition_interval_sums}. For example $67500000000000q_{7000}=23642387796863$. Use \DHLdef{def:exterior_partition_rounded_rewards_and_costs} for the lower increments and the upper cost of Lemma~\ref{lem:exterior_partition_shifted_score} with $\gamma_{lj}$ for the two charges. Substitution gives nonincreasing lower rewards in order $A,B',Z$ and nondecreasing upper costs in order $U,V,W,W'$ at each degree.

By summation by parts use the lists of \DLT{adjusted_profile_mass_bounds}. Round the products down for the three rewards and up for the four costs as in Lemma~\ref{lem:exterior_partition_shifted_score}. In units of $10^{-36}$ the sums are
\[
\begin{array}{c|r@{\qquad}c|r}
 A&269927496788986768789123084188129176&U&6303831971346059363469005618844469\\
 B'&3532962277763174309036039961946621&V&246016724885686687215529765987698\\
 Z&67820027065346640248156434308613&W&8967649358448474993640760064873\\
 &&W'&718873919175756706181760315834
\end{array}
\]
Add the three rewards to the early floor and subtract all four costs. Lemma~\ref{lem:transfer_to_adjusted_profile} gives the result.
\end{proof}
\begin{definition}[Nested prime cutoffs]\label{def:nested_prime_cutoffs}
Keep \DHLdef{def:adjusted_profile}. For the positions of \DHLdef{def:distribution_ranges_tests} put $\eta_m:=l_m$ through $155$ and $\eta_m:=2b_m-.00001$ at $175,192,209$, with $b_m$ from \DHLdef{def:six_further_shifts} there. Write $m^+$ for the next position, using $\eta_{209^+}:=.199$.
\end{definition}
\begin{definition}[Nested exterior vectors]\label{def:nested_exterior_vectors}
At an exterior piece $(j,s)$ of level $y:=z_{js}$ put $c:=C_s+1-j$. For $c\le K$ denote its ordinary lift vector with prime cutoff $\eta$ by $S(\eta)$ as in \DHLdef{def:ordinary_lifts_exterior_lift}. Put $D_m:=S(\eta_{m^+})-S(\eta_m)$.
\end{definition}
\begin{definition}[Harmonic lengths]\label{def:nested_cutoffs_harmonic_lengths}
Put $H_\eta(y):=y$ for $y\le\eta$ and $H_\eta(y):=2y-\eta-y\log(y/\eta)$ otherwise. Write $g_\eta$ for \DHLdef{def:ordinary_lifts_effective_level} with this cutoff. Set $h_m:=1/H_{\eta_m}(y)$, including $209^+$.
\end{definition}
\begin{lemma}[Orthogonal differences]\label{lem:nested_cutoffs_orthogonal_differences}
The $D_m$ are mutually orthogonal in the limit over all pieces and positions. Each vanishes on primes and is orthogonal to all short lifts. Its squared norm and pairing with $S(.199)$ both equal $m_{js}(h_{m^+}-h_m)$.
\end{lemma}
\begin{proof}
The new divisor sets are closed under taking divisors and have the same level bounds as in Lemma~\ref{lem:exterior_partition_ordinary_entries}. Its completion estimates use only these bounds and the uniform divisor majorants in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. The main term calculation in Lemma~\ref{lem:ordinary_lift_comparison} therefore applies to any two of the lifts. Distinct pieces give zero by disjointness. At one piece and cutoffs $\eta\le\eta'$ the intersection of the divisor sets is the smaller set. Thus its normalizer cancels in the ordinary density, giving $m_{js}/H_{\eta'}(y)$ since $y\le.29<2\eta$. Subtracting the pairings gives the assertions, since both lifts have multiplier one on primes. Also $H_\eta(y)\ge g_\eta(y)>0$ by the same series bound.
\end{proof}
\begin{lemma}[Residual range at the last three positions]\label{lem:nested_cutoffs_terminal_residual_range}
At $m=175,192,209$ \DLT{distribution_ranges_three_smooth_variables} holds through $w=\eta_m-\lambda_0+.00001$, with $\lambda_0$ evaluated at $m$.
\end{lemma}
\begin{proof}
Use $C_s$ of \DHLdef{def:exterior_partition_entry_indices} and the extraction in \DHLdef{def:distribution_ranges_extraction}. For each $m$ take $H:=(C_s+m)h$. Evaluate the two maxima of \DLT{distribution_ranges_power_savings} at $v=.49999,.5,H$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$ and $w=0,2b_m-\lambda_0$, using $s$ here for the extraction exponent. For each of the three values of $m$, the upper bounds in millionths, uniform over the four classes, are
\[
\begin{array}{c|rr}
 &\text{central}&\text{moving}\\ \hline
 U&-6380&-869\\
 V&-18217&-5225\\
 W,W'&-22987&-8405
\end{array}
\]
These follow by taking each term of Definitions~\ref{def:distribution_ranges_fourth_moment_powers} and~\ref{def:distribution_ranges_sixth_moment_powers} in turn with $z=0,2w-s$. The same endpoints give $k>.085$ and $u-6w/7>.136$ on $U$. Affinity on each piece gives the bounds throughout. These are the residual checks in the proof of \DLT{distribution_ranges_three_smooth_variables}.
\end{proof}
\begin{lemma}[Mixed entries for the nested cutoffs]\label{lem:mixed_entries_for_nested_cutoffs}
On either tested row of shifted degree $r$ the limiting entry $\langle\tau_n,D_m\rangle$ is zero for $r+j\le C_s+\min(m,n)$.
\end{lemma}
\begin{proof}
Set $a_0:=\min(m,n)$ and use the parameters $a,\lambda_0,I_0$ of \DHLdef{def:distribution_ranges_sizes} at position $a_0$. It suffices to treat either lift in the difference, whose cutoff is at most $\eta_{a_0}$. In the proof of Lemma~\ref{lem:auxiliary_moments_marked_expansion} retain roughness $b_n$ on the original blocks. There are still at most two prime labels since $3b_n>.29$. For labels through $.199$ use $R_{b_n}$ as before. A label above $.199$ must be the only one since $.199+b_n>.29$. On its range use $R_{b_{a_0}}$ instead. Indeed
\[
 b_{a_0}<.199,\qquad \eta_{a_0}<2b_{a_0},\qquad b_n\le b_{a_0}<\lambda_0.
\]
Thus the latter indicator selects exactly primes there, and every small part in Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} stays below $\lambda_0$. The expansion applies separately to each rough factor. The number of factors and the boundary ranges of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} are unchanged.

For clarity, in Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} the marked large parts now have size at most $\eta_{a_0}<2\lambda_0$. With three large parts and one marked, the remainder is below $\eta_{a_0}-\lambda_0$. If none is marked, each of the three blocks contains one, and the smallest block is bounded by $l_{a_0}$ through position $155$ and by $.17$ thereafter. Indeed $l_n\le l_{a_0}$ in the first branch of \DHLdef{def:factorization_weights_two_and_three_blocks}. Its other bound satisfies $c_n<\min(2L_n,3\lambda_n)\le\min(2L_{a_0},3\lambda_{a_0})$, where $L_n,\lambda_n$ denote $L_0,\lambda_0$ at $n$ in Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives}. This follows from that lemma and \DHLdef{def:distribution_ranges_sizes}. In the other branch the two smaller sizes satisfy the bounds at $a_0$ by monotonicity of $t_n,2b_n$, using $.17,.17,.16$ for the last three first bounds. This also applies to the pairs of Lemma~\ref{lem:extended_shifts_support_of_pair_correction}.

With four or five large parts the exclusions in Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} use only these upper bounds. A triangle forces the smallest block above $2\lambda_0$, a star forces the smallest above $L_0:=1-a-I_0$ and the largest above $2L_0$, and five parts force the middle above $2\lambda_0$ and the largest above $3\lambda_0$. Each contradicts the corresponding branch at $a_0$. The marked total is still at most $.29$. Thus the three alternatives hold at $a_0$ with the residual bound of \DHLdef{def:distribution_profile_residual_limits} through $155$ and \DLT{nested_cutoffs_terminal_residual_range} thereafter.

The removed balanced products have smaller exponent at least $u_n\ge u_{a_0}\ge a$. Use Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} at $a_0$ with the enlarged residual range just checked. The density arguments of Lemma~\ref{lem:exterior_partition_mixed_entries_at_shifted_degree} use only $r+j\le C_s+a_0$. The retained pairing is zero as in Lemma~\ref{lem:auxiliary_mixed_moments}.
\end{proof}
\begin{definition}[Interval measure]\label{def:nested_cutoffs_interval_measure}
Use \DHLdef{def:prices_for_adjusted_profile} with the nodes of \DLT{nested_cutoff_score}. Write $\omega_k:=\rho_k F_k$ and use the interval sums of \DHLdef{def:exterior_partition_interval_sums}, with indices below $e+1$ replaced by $e+1$. Ignore intervals of zero mass.
\end{definition}
\begin{definition}[Exterior coefficients]\label{def:nested_cutoffs_exterior_coefficients}
For $c\le K$ put $p_m:=c-209+m$, $a_m:=X_c/X_{p_m}$ and $Q_m:=a_m X_c$. Write $Q_{m^-}$ for the preceding value, starting at zero. For $c>K$ put every $Q_m:=0$.
\end{definition}
\begin{definition}[Modified ordinary sum]\label{def:nested_cutoffs_modified_ordinary_sum}
In the lifted exterior sum $Y_0^*$ of \DHLdef{def:price_projection_primary_square}, replace the contribution of each piece with $c\le K$ by $\mathcal T_k:=\mathbf1_{k\ge c}S(.199)-\sum_m a_m\mathbf1_{k\ge p_m}D_m$. Denote the resulting sum by $Y_k^*$.
\end{definition}
\begin{lemma}[Exterior cost and support]\label{lem:nested_cutoffs_exterior_cost_and_support}
For a tested row, $\langle Y_k^*,\tau_n\rangle$ is constant for $k\ge r-n$. In the integrated ordinary square the cost per unit exterior mass is at most $\sum_m(Q_m-Q_{m^-})/g_{\eta_m}(y)$.
\end{lemma}
\begin{proof}
If a piece is omitted at some $k\ge r-n$, then $r+j\le C_s+n$. Lemma~\ref{lem:exterior_partition_mixed_entries_at_shifted_degree} treats its original lift. For a nonzero entry of $D_m$, Lemma~\ref{lem:mixed_entries_for_nested_cutoffs} gives
\[
 r-n\ge c+\min(m,n)-n\ge p_m,
\]
where the first inequality follows by integrality and the second from $n\le209$ and $m\le209$. Thus the correction coefficient is constant on this support.

For $c\le K$ and positive mass, \DLT{nested_cutoffs_orthogonal_differences} gives orthogonality across pieces. On a single piece we obtain
\[
\begin{aligned}
 \sum_k\omega_k\|\mathcal T_k\|^2/m_{js}
 &=X_c h_{209^+}-\sum_m(2a_m X_c-a_m^2 X_{p_m})(h_{m^+}-h_m)\\
 &=X_c h_{209^+}-\sum_m Q_m(h_{m^+}-h_m)\\
 &=\sum_m(Q_m-Q_{m^-})h_m\\
 &\le\sum_m(Q_m-Q_{m^-})/g_{\eta_m}(y),
\end{aligned}
\]
where the first step follows by expansion with $p_m\le c$, the second from the choice of $a_m$, the third by summation by parts with $Q_{209}=X_c$ and the fourth from $H_{\eta_m}\ge g_{\eta_m}$ since $Q_m$ is nondecreasing. For $c>K$ the piece is absent. Zero masses contribute zero by the ordinary diagonal.
\end{proof}
\begin{definition}[Row factors]\label{def:nested_cutoffs_row_factors}
Put $d_i':=1-z_i$. On $A,B'$ use $\alpha_i:=1-1/\nu_1$ and $f_n:=1/\nu_n$ with $f_{209^+}:=z_i$. Set $J_i^*:=\sum_n(f_n-f_{n^+})/X_{r-n}$ for $r\le K$. On $Z$ use $\alpha_i:=d_i'$ and $J_i^*:=0$.
\end{definition}
\begin{definition}[Variable row coefficients]\label{def:nested_cutoffs_variable_row_coefficients}
For $r\le K$ put $D_{ik}:=\alpha_i+d_i'(s_{1k}\mathbf1_{k<r+136}+s_{2k}\mathbf1_{k<r+95})$, $T_i:=\sum_{k\ge r}\omega_k/D_{ik}$ and $R_i^*:=(1+1/T_i+J_i^*)^{-1}$. Use zero reward for $r>K$.
\end{definition}
\begin{definition}[Total unit charge]\label{def:nested_cutoffs_total_unit_charge}
With $b,d,c$ of \DHLdef{def:exterior_partition_rounded_rewards_and_costs}, add $\gamma_{1j}(T_{1d}-T_{1c})+\gamma_{2j}(T_{2b}-T_{2d})$ to the ordinary unit cost bound of \DLT{nested_cutoffs_exterior_cost_and_support}. Denote the result by $C_{js}^*$.
\end{definition}
\begin{lemma}[Comparison with variable coefficients]\label{lem:nested_cutoffs_comparison_with_variable_coefficients}
We have $P\ge\sum_{i\le e}d_i+\sum_{\rm rows}m_i R_i^*-\sum_{j,s}m_{js}C_{js}^*$, with the last sum over exterior pieces.
\end{lemma}
\begin{proof}
Use the normalized rows and common limiting subsequence in Lemma~\ref{lem:transfer_to_adjusted_profile}. All additional ordinary vectors are bounded by \DLT{nested_cutoffs_orthogonal_differences}. Consider rows of positive mass with $r\le K$. Choose a real $u_i$ and a function $t_i(k)$ supported on $k\ge r$ with $\sum_k\omega_k t_i(k)=1$. In the prime Bessel bound of \DLT{price_projection_comparison_before_recovery} use the linear term $2u_i w_i$, written as the sum of $2\omega_k u_i t_i(k) w_i$ over $k$.

The new ordinary vector has the same prime restriction and the same entries against short lifts as the original one by \DLT{nested_cutoffs_orthogonal_differences}. Expand the integrated square of
\[
 W_k^*:=Y_k^*+\sum_i u_i t_i(k)(pS_i-z_i\sigma_i).
\]
Its exterior cost is bounded by \DLT{nested_cutoffs_exterior_cost_and_support}. On each interval apply the two correction inequalities in \DLT{shorter_correction_range_projection} with $a_i':=F_k d_i' u_i t_i(k)$, using \DLT{adjusted_profile_polynomial_pair_bound}. This gives precisely the two additional charges of \DHLdef{def:nested_cutoffs_total_unit_charge}. Write $Y_i:=\sum_k\omega_k t_i(k)^2$. Before adding the square back, the row penalty besides $(\sqrt{m_i}-u_i)^2$ is
\[
 u_i^2\{d_i'Y_i+\sum_k\omega_k t_i(k)^2(D_{ik}-\alpha_i)\},
\]
by the ordinary diagonal and the two support lengths of Lemma~\ref{lem:exterior_partition_support_of_correction_entries}.

For each tested row project $t_i$ onto the mean zero spaces on $k\ge r-n$ in measure $\omega$. The squared norms are $V_n:=Y_i-1/X_{r-n}$, since the subtracted mean is $1/X_{r-n}$. Let $v_n$ denote successive projection differences, starting from zero. As in \DLT{price_projection_recovery} use $u_i v_n(\tau_n/\nu_n-z_i\sigma_i)$. These vectors are orthogonal by nesting within a row and by Lemma~\ref{lem:exterior_partition_mixed_entries_at_shifted_degree} across rows. We have $\langle W_k^*,\sigma_i\rangle=0$, and the exterior entry against $\tau_n$ drops out by \DLT{nested_cutoffs_exterior_cost_and_support} and the zero mean. Thus the recovered square on this row is at least
\[
 u_i^2\sum_n(f_n-z_i)(V_n-V_{n^-})
 =u_i^2\{(f_1-z_i)Y_i-J_i^*\},
\]
where $V_{1^-}:=0$ and the equality follows by summation by parts. There is no recovery term on $Z$.

The remaining penalty is $u_i^2(J_i^*+\sum_k\omega_k D_{ik}t_i(k)^2)$. Every $D_{ik}$ is positive. Cauchy--Schwarz gives minimum $1/T_i$ for the sum, attained by $t_i(k):=\mathbf1_{k\ge r}/(T_i D_{ik})$. Choosing $u_i:=\sqrt{m_i}R_i^*$ gives the claimed reward after subtracting both penalties from $m_i$.
\end{proof}
\begin{lemma}[Nested score]\label{lem:nested_cutoff_score}
We have $10^{36}P\ge995124319175325595004410498918623715$.
\end{lemma}
\begin{proof}
Use the following consecutive nodes in \DHLdef{def:exterior_partition_price_multipliers} with divisor $1000$ on the original differences and levels.
\[
\begin{array}{c|rrrrrrr}
 k&6252&6320&6390&6431&6472&6540&6610\\ \hline
 a_k&12845&599&1864&1183&1131&1295&1238\\
 b'_k&534&432&366&445&589&585&585\\
 c'_k&1903&388&578&471&465&464&404\\ \hline
 k&6700&6800&6900&7000&7060&7134&7135\\ \hline
 a_k&1088&1025&1031&1015&1009&1026&1057\\
 b'_k&492&421&374&331&307&278&277\\
 c'_k&321&273&246&218&205&187&185
\end{array}
\]
Sum the $884$ positive differences backwards. This gives
\[
 3700000000000000q_{7000}=1344368258972347.
\] Use exact $X,T_{1},T_{2}$ from \DHLdef{def:exterior_partition_interval_sums}. Round each summand of $T_i$ down and each summand of $J_i^*$ up at $24$ decimal places before forming the reward. For the upper charge round each of the $33$ ordinary summands up at the same precision and add the upward rounding of the sum of the two other charges. This gives lower rewards and upper costs since every rounded $T_i$ is positive and $J_i^*\ge0$.

For each degree substitution gives nonincreasing lower rewards on $A,B',Z$ and nondecreasing upper charges on $U,V,W,W'$. Apply summation by parts with \DLT{adjusted_profile_mass_bounds}. Multiply by the integer masses of the successive classes, rounding each product down on the short side and up on the exterior. Through degree $6570$ the sum of the short products is
\[
 224352260669034375548516650085178451.
\] The full sums in units of $10^{-36}$ are
\[
\begin{array}{c|r@{\qquad}c|r}
 A&270082488740376472719356309094028075&U&6287827445684374276869433680241156\\
 B'&3539341124791891075218259906766361&V&248797482290315297199108139465322\\
 Z&68139006853185182953361993799614&W&8522771519587846556830103618723\\
 &&W'&929342205322456792831107810662
\end{array}
\]
Adding the three rewards to the early floor of \DLT{adjusted_profile_mass_bounds} and subtracting the four charges gives the result by \DLT{nested_cutoffs_comparison_with_variable_coefficients}.
\end{proof}

\subsection{Separate degree limits for the three short classes}\label{subsec:separate_limits}

\begin{definition}[Profile with separate limits]\label{def:profile_with_separate_limits}
Use \DHLdef{def:distribution_ranges_profile} with $H_{36\mathrm w}$ and $K=7250$. Keep $e=5645$, set $J=7098$ and retain the classes of Definitions~\ref{def:distribution_ranges_short_classes}--\ref{def:distribution_ranges_remaining_classes}, testing short labels through $K$ and exterior labels above $J$.
\end{definition}
\begin{definition}[Pieces]\label{def:separate_limits_pieces}
Take as short all pieces through $J$ and class $A$ through $K$. Use rows $A,B',Z$ above $e$ through $7250,6953,6489$, respectively. The exterior consists of the other pieces above $J$ after removing $A$ through $K$.
\end{definition}
\begin{definition}[Selections]\label{def:separate_limits_selections}
Use the offsets and cuts of \DHLdef{def:distribution_ranges} with $C_{W'}=D_{W'}=E_{W'}=13810$. Write $s_i=i+o_g$ on a row of class $g$. In \DHLdef{def:price_projection_three_selections} select only rows of \DHLdef{def:separate_limits_pieces} with $s_i\le k$.
\end{definition}
\begin{lemma}[Mixed ranges]\label{lem:separate_limits_mixed_ranges}
Lemmas~\ref{lem:distribution_ranges_partition}, \ref{lem:distribution_ranges_density_from_two_lists}, \ref{lem:distribution_ranges_other_rows} and \ref{lem:ordinary_lifts_exterior_entries} apply to these selections.
\end{lemma}
\begin{proof}
On the overlap $J<j\le K$, every $A$ piece passes the $U$ tests, since the thresholds decrease and at most one factor exceeds $.059$. Subtracting these pieces from $U$ preserves every required density condition. The null boundaries are the same as in \DLT{distribution_ranges_partition}. For $A$ the bound $.5248$ in \DLT{distribution_ranges_density_from_two_lists} uses only the factor cuts. The $B',Z$ arguments in \DLT{distribution_ranges_other_rows} use $6953$ and $6489$, which are unchanged. The smaller cuts for $W'$ are below the classical cutoff. Hence the proof of Lemma~\ref{lem:ordinary_lifts_exterior_entries} applies. In particular any remaining $U$ piece at $j\le K$ has zero prime pairing with every row, since $s_i+j\le14500<14528$.
\end{proof}

\begin{definition}[Ordinary levels]\label{def:separate_limits_ordinary_levels}
Use Definitions~\ref{def:ordinary_lifts_levels}--\ref{def:ordinary_lifts_effective_level} with $z_{B'}=z_A$ and $z_{W'}=.05$ as in \DHLdef{def:exterior_partition_lift_levels}.
\end{definition}
\begin{lemma}[Short ranges]\label{lem:separate_limits_short_ranges}
With \DHLdef{def:separate_limits_ordinary_levels}, Lemmas~\ref{lem:ordinary_lifts_short_entries} and~\ref{lem:auxiliary_short_moments} hold on rows, including the $B'$ tests.
\end{lemma}
\begin{proof}
For any pair with a row and another short piece, except for two $A$ pieces, the degree sum is at most $J+K=14348$. Two $Z$ pieces have sum at most $6489+J<13837$. With $A$ or $B'$ use \DLT{distribution_ranges_short_moduli}, choosing $A$ first when present. For the higher pivots the bound with $A$ is $.296+2(.0985)$ and the bound with $B'$ and no $A$ is $Jh+2(.1303)<.51844$. A pivot with no contribution from that side costs at most $Kh+.1705$.

For two $A$ pieces the two small-factor tests remove at least $3.16\lambda$ through $.059$, and at larger pivots the two tails plus $3\lambda$ are bounded by $5(.0985)$. Thus Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives order three at both $.524$ and $.52494$, as $2Kh<.524$. Apply Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates} at the latter level for primes.

For the two corrections and the short moments use $H=.524$, $a=.4$, $I_0=.35$, $w_*=.10001$ on these pairs. In \DLT{distribution_ranges_bilinear_range} the low cells through $.501$ have $68\omega+14\delta<.36$ and $56\omega+16\delta+4\sigma<.81$. On the others the two upper exponents there are at most $-33649/312500$ and $-38489/2000000$, by inserting $\gamma=.3999999$, $e'=\rho=\delta+10^{-6}$, $\xi=2\rho$ at $v=.501,.524$ with $\theta=v\pm10^{-6}$. Also $.25+7\omega+2\delta<.335$. With $s_0=.26173$ and $\mathcal D_6$, the substitutions of \DLT{distribution_ranges_power_savings} give central and moving maxima
\[
 -66257/2000000,\qquad -59519/4500000
\]
at $v=.524$, with $k>.110$ and $u-6w/7>.14$. Thus Lemmas~\ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} still apply. The largest-pair argument of Lemma~\ref{lem:ordinary_lifts_short_entries} and the refinements of Lemmas~\ref{lem:block_factorization_short_refinements} and~\ref{lem:auxiliary_short_moments} now give the claims. On $B'$ the lift level is at most $.414$, so the same bound on the number of rough factors applies.
\end{proof}

\begin{lemma}[Mixed moments on two classes]\label{lem:separate_limits_mixed_moments_on_two_classes}
For $A,B'$ at $i$ the entry of $\tau_n$ against the exterior lift at $(j,s)$ tends to zero if $s_i+j\le C_s+n$.
\end{lemma}
\begin{proof}
For $A$ use Lemmas~\ref{lem:separate_limits_mixed_ranges} and~\ref{lem:auxiliary_mixed_moments}. For $B'$ against $U$ use the order-two argument for $V$ there, since $14664-182=14482$. Against $V,W$ use the order-one argument at $(14394+n)h$, since $14482-182=14300$ and $14394-182=14212$. The levels exceed $.52131$ and $.51844$, respectively, as required by \DLT{distribution_ranges_other_rows}. The marked factors obey the same cuts in Lemma~\ref{lem:auxiliary_moments_marked_expansion}. For $W'$ against $A$ use Lemma~\ref{lem:auxiliary_mixed_moments} at the original higher level. Against $B'$ the bound $13810-182+209=13837$ allows the classical estimate as in Lemma~\ref{lem:exterior_partition_mixed_entries_at_shifted_degree}.
\end{proof}

\begin{lemma}[Ordinary lifts]\label{lem:separate_limits_ordinary_lifts}
The comparison of Lemma~\ref{lem:ordinary_lift_comparison} holds with the new endpoints.
\end{lemma}
\begin{proof}
Use \DHLdef{def:separate_limits_ordinary_levels}. All pairs with $W'$ use direct counting by Lemma~\ref{lem:exterior_partition_ordinary_entries}. Its argument for $B'$ still applies since the $B',Z$ limits are unchanged, the $A$ pivot test is unchanged and the bound on the exterior tail in $V,W$ remains $.2578$. In particular $T'\le6953h+.296<.548$ for pairs with $B'$. A selected ordinary $U$ piece has $j\ge7415$. For its pairing with a $z'$ piece use the width addition
$g_0=\max(.0092,.278301-t_j)$
in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. This covers the tail $.2783$. If $t_j<.269101$ then
\[
 z_U(t_j)+3.5t_j+2g_0
 \le .846602+1.5(.269101)<1.251 .
\]
Otherwise use $1.26183+2(.0092)$. Adding $1.2185$ gives less than $2.4999$ in either case. A side $A$ retains its old width by the bound $.197<(e+1)h$. For two ordinary $U$ pieces use $T'\ge14830h>.5358$ and $\nu\ge 2T'-.66636-o(1)>.405$. In particular the extraction target in Lemma~\ref{lem:ordinary_lift_comparison} fits, and the first two powers are at most
\[
 1.5(.66636)-1+.000031,\qquad -4(.5358)+3(.66636)+.000062
\]
up to $8\cdot10^{-8}+o(1)$. Both are negative. All remaining pairs use the unchanged direct or smooth estimates there.
\end{proof}

\subsection{Polynomial charges with separate degree limits}\label{subsec:polynomial_charges}

\begin{definition}[Degree charges]\label{def:polynomial_degree_charges}
Use the two levels of \DHLdef{def:exterior_partition_two_degree_dependent_levels} and the polynomial charges $\gamma_{lj}$ of \DHLdef{def:charges_for_adjusted_profile} at every $J<j\le N$.
\end{definition}
\begin{lemma}[Correction estimate]\label{lem:polynomial_charges_correction_estimate}
For $l=1,2$ we have $\limsup\mu_l[Y_l,Y_l]_{b_l}\le .586\sum_{Y_l}\gamma_{lj}m_{js}$.
\end{lemma}
\begin{proof}
The levels satisfy
\[
 .24118\le c_{1j}<.321,\qquad .2173\le c_{2j}<.302.
\]
On the full polygon of \DHLdef{def:adjusted_profile_full_pair_polygon} we have $1-3a/2\le\xi\le a$ for the pair sum. Hence both levels $c_{lj}-\xi/2$ are positive and below $.136<1-2a$. For $l=2$ the marked primes exceed the retained cap. For $l=1$ only $U$ occurs, since $C_s=D_s$ elsewhere. Its marked primes exceed $.1608>.1303$.

For $l=2$ apply the argument of Lemma~\ref{lem:mixed_widths_weighted_pairs} with $T'\ge2(J+1)h>.513$. In fact $\nu\ge1.75T'-.49990-o(1)>.397$, so the same first-crossing choice fits. At the two upper endpoints for the divisor exponent the bounds $1.1703-2.5T'$ and $1.99964-4T'$ are still negative. The other powers are unchanged.

For $l=1$ both degrees are at least $14623-K+1=7374$. Thus $T'>.532$ and $\nu\ge 2T'-.66636-o(1)$. Use the two-$U$ density calculation of Lemma~\ref{lem:ordinary_lifts_correction_costs} with width addition $.000041$. The first two powers of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} are bounded up to $8\cdot10^{-8}+o(1)$ by
\[
 1.5(.66636)-1+.000031,\qquad -4(.532)+3(.66636)+.000062 ,
\]
both negative. The target fits since $\nu>.397$.

These estimates permit the weighted squares in \DLT{adjusted_profile_polynomial_pair_bound}. Apply \DLT{adjusted_profile_sum_over_ten_pairs} and the coefficient calculation in \DLT{adjusted_profile_polynomial_pair_bound} on the same $1152$ triangles. For the additional $37$ indices the first and summed integers $10^{10}\gamma_{lj}$ are
\[
 (1707069,63868206),\qquad (231410,8661599),
\]
by summing the $21$ terms of \DHLdef{def:adjusted_profile_polynomial_pair_integral} on each triangle before rounding.
\end{proof}

\begin{definition}[Interval data]\label{def:polynomial_charges_interval_data}
Use \DHLdef{def:projected_price_table} with $Q_{36\mathrm w}$ and no further multipliers. Put $r=s_i$ and $\omega_k=\rho_k F_k$. Use the sums of \DHLdef{def:exterior_partition_interval_sums} with these data.
\end{definition}
\begin{definition}[Endpoint indices]\label{def:polynomial_charges_endpoint_indices}
Use the cutoffs and coefficients of Definitions~\ref{def:nested_prime_cutoffs}--\ref{def:nested_cutoffs_harmonic_lengths} and~\ref{def:nested_cutoffs_exterior_coefficients}--\ref{def:nested_cutoffs_total_unit_charge} with our pieces and levels. Replace $p_m$ by $c$ if $c+m>K$.
\end{definition}
\begin{lemma}[Nested entries]\label{lem:polynomial_charges_nested_entries}
The differences $D_m$ satisfy \DLT{nested_cutoffs_orthogonal_differences} for the chosen row lifts, and $\langle\tau_n,D_m\rangle$ tends to zero for $r+j\le C_s+\min(m,n)$.
\end{lemma}
\begin{proof}
Use \DLT{separate_limits_ordinary_lifts} at the same levels for each pair of prime cutoffs. The intersection is again the smaller divisor set, so the argument of \DLT{nested_cutoffs_orthogonal_differences} applies. For the mixed entry use \DLT{separate_limits_mixed_moments_on_two_classes} at position $a_0=\min(m,n)$ with the marked expansion of Lemma~\ref{lem:mixed_entries_for_nested_cutoffs}. In the first branch of \DHLdef{def:factorization_weights_two_and_three_blocks} only $l_n\le l_{a_0}$ and
\[
 c_n<\min(2L_n,3\lambda_n)\le\min(2L_{a_0},3\lambda_{a_0})
\]
are needed, where $\lambda_n,L_n$ are $\lambda_0,L_0$ of Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} at $n$. The strict bounds are in that lemma and the weak inequalities follow from the table of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} and \DHLdef{def:distribution_ranges_sizes}. In the other branch both smaller size bounds are nonincreasing, including the last three positions. Thus the exclusions and the residual bounds of Lemmas~\ref{lem:nested_cutoffs_terminal_residual_range} and~\ref{lem:mixed_entries_for_nested_cutoffs} hold unchanged.
\end{proof}

\begin{lemma}[Endpoint support]\label{lem:polynomial_charges_endpoint_support}
\DLT{nested_cutoffs_exterior_cost_and_support} holds with coefficients from Definition~\ref{def:polynomial_charges_endpoint_indices}.
\end{lemma}
\begin{proof}
For a nonzero limiting entry against $D_m$ Lemma~\ref{lem:polynomial_charges_nested_entries} gives
\[
 K\ge r\ge c+\min(m,n).
\]
If $c+m>K$, then $n<m$, so $r-n\ge c=p_m$. Otherwise $r-n\ge c+m-209=p_m$ for $n\ge m$, and $r-n\ge c\ge p_m$ for $n<m$. Thus the difference coefficient is constant on $k\ge r-n$. The original lift has the same property in the pairing by \DLT{separate_limits_mixed_moments_on_two_classes}. For $c\le K$ the new indices are nondecreasing with $p_{209}=c$, so $Q_m=X_c^2/X_{p_m}$ increases weakly to $X_c$. The expansion and summation by parts in \DLT{nested_cutoffs_exterior_cost_and_support} give the cost bound.
\end{proof}

\begin{definition}[Disjoint corrections]\label{def:polynomial_charges_disjoint_corrections}
Put $\widetilde b_1=b_1-b_2$, $\widetilde b_2=b_2$, $\widetilde Y_1=Y_1$ and $\widetilde Y_2=Y_1+Y_2$. Set $h_1(g),h_2(g)$ to $(41,136),(0,55),(0,0)$ on $A,B',Z$, respectively.
\end{definition}
\begin{lemma}[Correction supports]\label{lem:polynomial_charges_correction_supports}
For selected rows $[S_i,\widetilde Y_l]_{\widetilde b_l}$ tends to zero when $k-r\ge h_l(g)$.
\end{lemma}
\begin{proof}
For $A$ the first sum uses only $U$. At $k-r\ge41$ we have $r+j\le14664-41=D_U$, so the two signed entries agree by \DLT{separate_limits_mixed_ranges}. In the second sum $k-r\ge136$ implies $r+j\le E_s$, giving zero by the prime and second signed estimates.

For $B'$ against $U$ we have $i+j\le14664-182=14482$. Both signed estimates hold to this point by the order two case of Lemma~\ref{lem:ordinary_lifts_exterior_entries}, using \DLT{distribution_ranges_other_rows}. At $k-r\ge55$ the bound becomes $14427$, within the prime range. Against $V,W$ we have $i+j\le14482-182<14348$. For $Z$ against $U$ the bound is $14664-646<14348$, and otherwise $14482-646<13837$. Hence the prime and both signed entries vanish by the order one and classical estimates in Lemma~\ref{lem:ordinary_lifts_exterior_entries}. There are no corrections on $W'$.
\end{proof}
\begin{definition}[Correction costs]\label{def:polynomial_charges_correction_costs}
Put $X_{1k}^*=.767\sum_{\widetilde Y_1}\gamma_{1j}m_{js}$ and $X_{2k}^*=\sum_{\widetilde Y_2}\gamma_{2j}m_{js}$.
\end{definition}
\begin{lemma}[Squared entries]\label{lem:polynomial_charges_correction_squares}
On the normalized selected rows $\limsup\sum_i[S_i,\widetilde Y_l]_{\widetilde b_l}^2\le .586 X_{lk}^*$.
\end{lemma}
\begin{proof}
By \DLT{separate_limits_short_ranges} the limiting row diagonals for the nonnegative signals are $\mu_1-\mu_2$ and $\mu_2$. The first is positive since the cutoffs bound strictly nested simplexes. In Lemma~\ref{lem:mixed_distribution_short_matrix} the five prime exponents sum to one. The arithmetic and geometric mean inequality and the simplex volume give
\[
 \mu_2\ge\frac{(5\cdot.41365-2)^4}{720(.2)^5}
 =\frac{617174649}{6553600000000}>.000094035.
\]
At $.41959$ the ceilings of the five reciprocal vertex products there are $3125,3210,3154,3138,3157$. Hence by Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections},
\[
 .233\mu_1\le .233M(.41959)
 \le .233\cdot15784(.09795)^4/3600<.000094035.
\]
Thus $\mu_1-\mu_2\le.767\mu_1$. Bessel's inequality in each limiting form bounds the sum by the corresponding diagonal times the exterior square. For the first form use $0\le b_1-b_2\le b_1$ on that square. Lemma~\ref{lem:polynomial_charges_correction_estimate} applies to $Y_1$ and to $Y_1+Y_2$ for the second signal, since its proof for $l=2$ uses only $j>J$. This proves both bounds.
\end{proof}
\begin{definition}[Row penalties]\label{def:polynomial_charges_row_penalties}
In \DHLdef{def:nested_cutoffs_variable_row_coefficients} use $D_{ik}=\alpha_i+.586\sum_{l=1}^2s_{lk}\mathbf1_{k<r+h_l(g)}$. In \DHLdef{def:nested_cutoffs_total_unit_charge} use the addition $.767\gamma_{1j}(T_{1d}-T_{1c})+\gamma_{2j}(T_{2b}-T_{2c})$.
\end{definition}
\begin{lemma}[Price comparison]\label{lem:polynomial_charges_price_comparison}
We have $P\ge\sum_{i\le e}d_i+\sum_{\rm rows}R_i^*m_i-\sum_{\rm exterior}C_{js}^*m_{js}$.
\end{lemma}
\begin{proof}
Use the limiting subsequence of \DLT{nested_cutoffs_comparison_with_variable_coefficients} with Lemmas~\ref{lem:separate_limits_mixed_ranges}--\ref{lem:separate_limits_ordinary_lifts} for the row entries. The two corrections in the expansion of $w_i$ in \DLT{price_projection_comparison_before_recovery} sum to $\sum_l[S_i,\widetilde Y_l]_{\widetilde b_l}$ by linearity. On each interval Lemmas~\ref{lem:polynomial_charges_correction_supports} and~\ref{lem:polynomial_charges_correction_squares} and Cauchy--Schwarz give in the limit
\[
 2\sum_{\rm selected}u_i t_i(k)[S_i,\widetilde Y_l]_{\widetilde b_l}
 \ge -X_{lk}^*/s_{lk}-.586s_{lk}
 \sum_{\substack{\rm selected\\ k<r+h_l(g)}}u_i^2t_i(k)^2 .
\]
After multiplying by $\omega_k$ and summing, the first term gives the correction costs of Definition~\ref{def:polynomial_charges_row_penalties} since the strips are $d\le k<c$ and $b\le k<c$. By Lemma~\ref{lem:polynomial_charges_endpoint_support} the exterior term drops out of each mean zero projection. The calculation of \DLT{nested_cutoffs_comparison_with_variable_coefficients} now gives the row penalty
\[
 u_i^2(J_i^*+\sum_{k\ge r}\omega_k D_{ik}t_i(k)^2).
\]
The same minimizer gives $u_i^2(J_i^*+1/T_i)$. Taking $u_i=\sqrt{m_i}R_i^*$ gives the assertion.
\end{proof}

\subsection{Evaluation for the profile with separate degree limits}\label{subsec:separate_limit_evaluation}
\begin{definition}[Mass bounds]\label{def:separate_limit_evaluation_mass_bounds}
Apply Definitions~\ref{def:profile_evaluation_rounding} and~\ref{def:distribution_profile_distinct_factors}--\ref{def:profile_evaluation_mass_lists} to $H_{36\mathrm w}$. Take the short lists through $K$ and the full exterior lists above $J$ before removing $A$. Set $w_j=0$ for $t_j\le .2578$.
\end{definition}
\begin{lemma}[Normalization]\label{lem:separate_limit_evaluation_normalization}
For $b_*=29728497449050523635664643324559602$ we have $b_*\le 10^{36}B\le b_*+10659$.
\end{lemma}
\begin{proof}
The heights are below $4096$ in absolute value by the knots and the $N/Q$ error of the slopes. Use the integer products and slice weights in Lemma~\ref{lem:mixed_evaluation_mass_endpoints}. Summing the ordinary products and then the lower and upper endpoints by degree gives
\[
\begin{aligned}
 \lfloor10^{30}I_-\rfloor&=639999999812062482417155381327
                        =\lceil10^{30}I_+\rceil-1,\\
 \sum_{i\le e}l_i&=726830247011400692655314921299733107,\\
 \sum_{i>e}l_i&=302898250437649830980349722024826495,\qquad
 \sum_i(u_i-l_i)=10659 .
\end{aligned}
\]
In the node bounds the normalization $I>.63$ suffices since $(2^{98}+2\cdot2^{80})/(.63\cdot2^{232})<10^{-36}$. Subtracting $10^{36}$ from the total lower and upper amounts gives the stated bounds.
\end{proof}
\begin{lemma}[Partial sums]\label{lem:separate_limit_evaluation_partial_sums}
\DLT{profile_evaluation_cumulative_bounds} holds for \DHLdef{def:separate_limit_evaluation_mass_bounds} before the removal of $A$.
\end{lemma}
\begin{proof}
The size and count tests are unchanged. The exceptional test for $W'$ is empty when $t_j\le.2578$ since $S_8\ge0$. For larger $t_j$ apply the same three grade bounds. Using the positive parts and the grade-wise maxima in the proof of \DLT{profile_evaluation_cumulative_bounds} gives the following sums of cumulative floors, in units of $10^{-36}$, for $e<i\le K$ and $J<j\le N$, respectively.
\[
\begin{array}{@{}c|r@{\quad}r@{}}
 &\text{first}&\text{second}\\
 \text{short}&286421806786205276250954877036852278&291249147090661507194061510306924034\\
 \text{outer}&19268014042733172899050262625393780&19302235489852900429144189758209349
\end{array}
\]
The sum of the separate upper charges $w_j$ is 1135612556866645723891736. The first two entries on the second line include the removed $A$ terms as members of $U$.
\end{proof}

\begin{lemma}[Prime score]\label{lem:separate_limit_evaluation_prime_score}
We have $10^{36}P\ge 995665017470923370457853594840412934$.
\end{lemma}
\begin{proof}
In $Q_{36\mathrm w}$ the $q_k$ are positive and nonincreasing, the $s_{lk}$ are positive and the $999$ positive differences give $\sum_k10^{10}q_k=427249807701876564$. Use the exact sums $X_r,T_{1r},T_{2r}$ from \DHLdef{def:exterior_partition_interval_sums}. At $24$ places round each summand of $T_i$ down and each summand of $J_i^*$ up. Substitute these values in the reward of Definition~\ref{def:polynomial_charges_row_penalties} and round down at the same precision. This gives a lower reward since each rounded $T_i$ is positive. Use zero outside the stated row limits.

For $c=C_s+1-j$, $d=D_s+1-j$, $b=E_s+1-j$ an upper bound for $C_{js}^*$ is the sum of the following $34$ terms rounded up separately at $24$ places.
\[
 (Q_m-Q_{m^-})/g_{\eta_m}(z_{js})\quad(m\text{ as in \DHLdef{def:distribution_ranges_tests}}),\qquad
 .767\gamma_{1j}(T_{1d}-T_{1c})+\gamma_{2j}(T_{2b}-T_{2c}).
\]
The $U$ cost vanishes for $j\le K$ since $2K\le E_U$. Thus retaining the full exterior lists on the overlap changes no cost. Substitution at each degree gives nonincreasing rewards in order $A,B',Z$ and nondecreasing costs in order $U,V,W,W'$. Multiply by the successive differences of the cumulative floors, using the total lower endpoint on the short side and the total upper endpoint on the exterior side for the last difference. Add the separate cost for $w_j$. Rounding each reward down and each cost up to integer units gives
\[
\begin{array}{crcr}
 A&272130666276830031918287255265275737&U&6771705677011979529076841356073381\\
 B'&3698078980231327921798075216034237&V&179407728820603520415265184948582\\
 Z&72164426069772148029981554949933&W&113772057784437968490694638693538\\
 &&W'&1253759991433167593837315864579
\end{array}
\]
By \DLT{separate_limit_evaluation_partial_sums} and summation by parts the first three amounts bound the rewards below, and the other four bound the costs above. Add the early floor of \DLT{separate_limit_evaluation_normalization} to the rewards and subtract the costs in Lemma~\ref{lem:polynomial_charges_price_comparison}.
\end{proof}

\begin{definition}[Five-prime cutoffs]\label{def:five_prime_cutoffs}
Use Definitions~\ref{def:profile_with_separate_limits}--\ref{def:separate_limits_selections}. On a row of class $g$ write $r:=s_i$. Put $a_1:=.41959$, $a_2:=.41365$. Write $b(a)$ for \DHLdef{def:mixed_distribution_five_prime_factors} with pair cutoff $a$ and $b(.4):=0$.
\end{definition}
\begin{definition}[Six intervals]\label{def:five_prime_six_intervals}
Keep $Y_1$ as one piece. In $Y_2$ take the pieces $Y_{2,q}$ on which $q\le D_s-k-j<q^+$ for $q\in\mathcal Q:=\{0,27,46,60,70,77\}$. Here $q^+$ denotes the next value, ending at $95$.
\end{definition}
\begin{definition}[Pair cutoff on a row]\label{def:five_prime_pair_cutoff_on_row}
For $Y_1$ put $(l,q):=(1,0)$ and for $Y_{2,q}$ put $l:=2$. Denote the piece by $Y$. Set $a:=a_l-4hq$, $d:=a-.4$ and $v:=k-r\ge0$. Put $u:=v$ on $Y_1$ and $u:=41+q+v$ on $Y_{2,q}$.
\end{definition}
\begin{definition}[Class cutoffs]\label{def:five_prime_class_cutoffs}
Set $a_A(v):=\max(.4,a-4hv)$ and $a_Z(v):=.4$. For $u<55$ put $a_{B'}(v):=a_2-4hu$ and otherwise $a_{B'}(v):=.4$. These cutoffs lie in $[.4,a]$.
\end{definition}
\begin{lemma}[Bilinear range for a selected piece]\label{lem:five_prime_bilinear_range_for_selected_piece}
For a selected row against a summand of $Y$, the bilinear estimate of \DLT{distribution_ranges_bilinear_range} holds for shorter exponents from $a_g(v)-10^{-7}$ through $1/2$.
\end{lemma}
\begin{proof}
Write $t:=q+v$. Since $k+j\le C_s$ on $Y_1$ and $k+j\le D_s-q$ on $Y_{2,q}$, the following choices give density of the indicated order at height $H$.
\[
\begin{array}{c|c|c}
 \text{pair}&\text{order}&H\\ \hline
 A,U\ (l=1)&3&\max(14528,14664-t)h\\
 A,U\ (l=2)&3&\max(14528,14623-t)h\\
 A,V&2&\max(.52131,(14482-t)h)\\
 B',U&2&\max(.52131,(14482-u)h)\\
 A,W&1&\max(.51844,(14394-t)h)
\end{array}
\]
Indeed use Lemmas~\ref{lem:distribution_ranges_density_from_two_lists}, \ref{lem:distribution_ranges_other_rows} and~\ref{lem:separate_limits_mixed_ranges}. On $B',U$ subtract $182$ from the degree sum, giving $14482-u$ as the upper bound. On $B',V$, $B',W$ and $Z,U$ use order one at $.51844$ by the offsets. The remaining $Z$ pairs lie below $13837h$. There are no $W'$ terms.

In \DHLdef{def:distribution_ranges_subdivisions} use the displayed $H$ and write $w$ for the subdivision endpoint. Take $\sigma:=.5000001-a_g(v)$. Use the order two tests also at order three for $w\le.501$. On the cells tested this way or at orders one and two, the bounds of \DLT{distribution_ranges_bilinear_range} become
\[
\begin{aligned}
 68\omega+14\delta&<.793,\\
 54\omega+15\delta+5\sigma&<.99855\qquad(\text{order one}),\\
 56\omega+16\delta+4\sigma&<.99783\qquad(\text{order two}).
\end{aligned}
\]
For the remaining order three cells take the two divisors of \DLT{distribution_ranges_bilinear_range}. With its notation the upper bounds are
\[
\begin{aligned}
 4h_0-2\gamma+.5+(3\xi+\rho)/2&<-.10001,\\
 10h_0-5\gamma+1.5+2.5(\xi+\rho)&<-.000092.
\end{aligned}
\]
For these checks run $t$ (or $u$ on $B',U$) from $0$ through $136$ in integers. Both height and cutoff are constant thereafter. For $B',U$ use $.4$ from $u=55$ onward. On the other order one pairs with fixed height use $.4$ throughout. Evaluate at $w=.49999,.5,.501,H$ in the relevant ranges. In the last two tests use $\theta=w\pm10^{-6}$, $e'=\rho=\delta+10^{-6}$, $\xi=2e'$ as an upper bound and $\gamma=a_g(v)-10^{-7},1/2$. The maximum of the second expression over these choices is $-2949/32000000$. The same substitutions give $2h_0+\rho<\gamma$, $\theta+e'<2\gamma$ and $2\theta-\gamma+e'<.65$. All expressions are affine on each subdivision range. The divisor choices and the classical range now follow as in \DLT{distribution_ranges_bilinear_range}.
\end{proof}
\begin{lemma}[Restriction on the largest pair]\label{lem:five_prime_restriction_on_largest_pair}
On normalized selected rows we have $[S_i,Y]_p=[S_i,Y]_{b(a_g(v))}$ in the limit.
\end{lemma}
\begin{proof}
\DLT{separate_limits_mixed_ranges} gives the identity with $b(a_l)$. The difference from $b(a_g(v))$ is supported on products whose largest pair has exponent between $a_g(v)$ and $a_l$, up to a vanishing boundary change. For $a_g(v)=.4$ use that the two largest exponents sum to at least two fifths of the total. Group this pair against its complement. It is the shorter group and satisfies the auxiliary estimate by the prime box argument of Lemma~\ref{lem:ordinary_lifts_signed_estimate}. The boundary and repetition estimates of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} apply since the exponents exceed $.1608$ and the upper pair cutoff is below $.42$. Apply \DLT{five_prime_bilinear_range_for_selected_piece} on each box. The retained main term vanishes by disjointness, as in Lemma~\ref{lem:ordinary_lifts_exterior_entries}.
\end{proof}
\begin{definition}[Charges on one interval]\label{def:five_prime_charges_on_one_interval}
Write $\Gamma_{lq,js}$ for the charge of \DHLdef{def:charges_for_adjusted_profile} with $a,d$ of \DHLdef{def:five_prime_pair_cutoff_on_row}. In the integral of \DHLdef{def:adjusted_profile_polynomial_pair_integral} use $c_{1j}$ on $U$ and $c_{2j}$ elsewhere, with both levels as in \DHLdef{def:exterior_partition_two_degree_dependent_levels}.
\end{definition}
\begin{lemma}[Two levels on one exterior sum]\label{lem:five_prime_two_levels_on_one_exterior_sum}
For each piece we have $\limsup M(a)[Y,Y]_{b(a)}\le.586\sum_Y\Gamma_{lq,js}m_{js}$.
\end{lemma}
\begin{proof}
Use the ten positive parts in \DLT{adjusted_profile_sum_over_ten_pairs}. Its sum identity holds for each of the fixed positive $d$ here. After rescaling, the same polygon of \DHLdef{def:adjusted_profile_full_pair_polygon} contains the ordered pairs. For upper pair sum $\xi$ use the level $c_{1j}-\xi/2$ on $U$ and $c_{2j}-\xi/2$ on the other classes. The inequalities $1-3a/2\le\xi\le a$ give positive levels below $.136$. On $Y_1$ the two primes exceed $.1608$ and the retained cap is $.1303$. On every other piece they exceed $.1726$, above all retained caps. The marked squares therefore give the same majorant as in Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections}. For two terms outside $U$ the second-level argument of Lemma~\ref{lem:polynomial_charges_correction_estimate} applies since both degrees exceed $J$. For two $U$ terms both degrees are at least $14529-K=7279$, giving $T'>.526$ for their summed exponent. The two-$U$ argument of Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections} applies with this lower bound. Indeed the two tails plus pivot above $.059$ are bounded by $\max(2(.2043)+.074,2(.1303)+.2043)<.526$. Thus the width addition $.0000412$ still suffices. Counting the marked product once gives $\nu\ge 2T'-.66636-o(1)$ and the two completion powers are at most $1.5(.66636)-1+.000031$ and $3(.66636)-4(.526)+.000062$ up to $8\cdot10^{-8}+o(1)$, both negative.

For a mixed pair denote by $T'$ the sum of the two degree exponents and by $t_j$ the exponent on the side outside $U$. The degrees are at least $7279$ on $U$ and $J+1=7099$ on the other side, so $T'\ge14378h>.519$. Write $u$ for the modulus exponent as in \DLT{dense_pair_ordinary_limit}. We have
\[
 \nu\ge 2T'-.66636+.08323-.25t_j-o(1)
 \ge 2T'-.65713-o(1),
\]
where the first step counts the marked product once and uses $c_{2j}\le.74995-1.75t_j$, and the second uses $t_j\le.296$.

For $u<.499995$ use the small modulus argument of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. Otherwise take $g:=.0175$. Through $.059$ the $U$ test suffices. Above it, a contributing $U$ side has tail plus pivot at most $.2783$, and the other tail is at most $.2578$. Their sum is at most $.5361<T'+g$. If $U$ does not contribute, use $.2578+.1705$. Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives width $T'-u+g+2\cdot10^{-7}$.

Outside direct decay the divisor target $(u-\nu)_++ .00002$ plus this width is below $.157<u$. The first two completion exponents in the proof of \DLT{dense_pair_ordinary_limit} are bounded above, up to $8\cdot10^{-8}+o(1)$, by
\[
 1.5(.65713)-1+.017521/2,\qquad
 3(.65713)-4(.519)+.017521
\]
by substituting these bounds for $\nu,T'$ in the completion estimate of Lemma~\ref{lem:mixed_upper_bounds_completion_estimate}. These and the third power $-.00002$ are negative. This proves the required mixed estimate. The ordinary diagonal, integration of the positive polynomial majorant and upward rounding now give the assertion by the argument of \DLT{adjusted_profile_polynomial_pair_bound}, retaining its factor $M(a)$.
\end{proof}
\begin{definition}[Fourth powers]\label{def:five_prime_fourth_powers}
For each $(l,q)$ put $\Phi_{lq,g}(v):=((a_g(v)-.4)/d)^4$. Write $\sigma_{10,k}:=s_{1k}$ and $\sigma_{2q,k}:=(d/.01365)^3s_{2k}$, with $d$ evaluated on the indicated piece.
\end{definition}
\begin{lemma}[Row penalty on a single piece]\label{lem:five_prime_row_penalty_on_single_piece}
On selected rows, for $x_i\in\mathbb R$, $\sigma:=\sigma_{lq,k}$, in the limit
\[
 2\sum_i x_i[S_i,Y]_p\ge -.586\sigma\sum_i \Phi_{lq,g}(k-r)x_i^2-\sigma^{-1}\sum_Y\Gamma_{lq,js}m_{js}.
\]
\end{lemma}
\begin{proof}
In the $b(a)$ form restrict $S_i$ to the support of $b(a_g(k-r))$, writing $Z_i$ for the result. Its entry against $Y$ is the required prime entry by \DLT{five_prime_restriction_on_largest_pair}. Two restrictions intersect at the smaller cutoff. The short ranges of \DLT{separate_limits_short_ranges} include two $A$ rows through $2K=14500$. The argument of Lemma~\ref{lem:ordinary_lifts_short_entries} gives orthogonality on distinct rows for every such intersection, since the largest pair still has exponent between $.4-o(1)$ and $.41959$. The squared norm of $Z_i$ is the corresponding ordered mean, or zero for cutoff $.4$.

The gap simplex in Lemma~\ref{lem:mixed_distribution_short_matrix} at the smaller cutoff is the image of that at $a$ under dilation by $\lambda:=(a_g(k-r)-.4)/d$ about equal exponents. Its four-dimensional volume is multiplied by $\lambda^4$. The reciprocal product cannot increase under this contraction since it is convex and is minimized at equal exponents by the arithmetic and geometric mean inequality. Thus
\[
 \|Z_i\|_{b(a)}^2\le \lambda^4 M(a)=\Phi_{lq,g}(k-r)M(a),
\]
where the bound follows from the vertex integration in Lemma~\ref{lem:exterior_partition_pair_charges_for_two_corrections} and the equality from \DHLdef{def:five_prime_fourth_powers}. Expand the nonnegative squared norm of
\[
 \sqrt{.586\sigma/M(a)}\sum_i x_i Z_i+\sqrt{M(a)/(.586\sigma)}Y
\]
in the same form. Apply the row bound and \DLT{five_prime_two_levels_on_one_exterior_sum} to its two diagonal terms.
\end{proof}
\begin{definition}[Mass endpoints for the seven pieces]\label{def:five_prime_mass_endpoints_for_seven_pieces}
Use \DHLdef{def:separate_limit_evaluation_mass_bounds} with Definitions~\ref{def:mixed_profile_central_values}--\ref{def:mixed_widths_directed_endpoints} for the endpoints. Also form the differences of \DHLdef{def:distribution_profile_bivariate_charge} before final rounding. Keep the original two grades for $V$.
\end{definition}
\begin{lemma}[Directed sums for the profile]\label{lem:five_prime_directed_sums_for_profile}
\DLT{separate_limit_evaluation_partial_sums} holds with the rounding of \DHLdef{def:five_prime_mass_endpoints_for_seven_pieces}. We have $b_*\le10^{36}B\le b_*+24526$ for $b_*$ below.
\end{lemma}
\begin{proof}
Use the height bound of \DLT{separate_limit_evaluation_normalization} and the finite products in Lemma~\ref{lem:mixed_widths_precision_of_central_sums}. The mixed nodes are below $1.04$ with absolute difference multipliers summing to $40000$ as in Lemma~\ref{lem:exterior_partition_bounds_for_lists}. Summing before division gives $\lfloor10^{30}I_0'\rfloor=639999999812062482417155381327$ and every requested numerator has absolute value below $2I_0'$. Thus the normalized error is at most $(2^{98}+2\cdot2^{80})/(.63\cdot2^{232})<10^{-36}$ since $I>.63$ by \DLT{separate_limit_evaluation_normalization}.

Put $b_*:=29728497449050523635664643324552722$. The totals of $l_i,u_i$ are $10^{36}+b_*$ and $10^{36}+b_*+24526$, respectively, giving the bounds since $B=G-1$. The sum of $l_i$ through $e$ is $726830247011400692655314921299728383$. For the remaining entries use the grade maxima and positive parts of \DLT{profile_evaluation_cumulative_bounds}, retaining $10^6/6$ exactly at order three. Summing the first two cumulative floors over $e<i\le K$ and $J<j\le N$, respectively, gives
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&286421806786205276240541952971495312&291249147090661507194061062134519475\\
 U,V&19268014042733172898312445476000436&19302235489852900429144189746721190
\end{array}
\]
The separate upper charges for $W'$ sum to $1135612556866645735581753$. These bounds hold before the removal of $A$ on the overlap by the argument of \DLT{separate_limit_evaluation_partial_sums}.
\end{proof}
\begin{definition}[Prices for the seven pieces]\label{def:five_prime_prices_for_seven_pieces}
Apply \DHLdef{def:exterior_partition_price_multipliers} to $Q_{36\mathrm w}$ in Definition~\ref{def:polynomial_charges_interval_data} with divisor $1000$ and the nodes of \DLT{five_prime_seven_piece_score}. Recompute $F_k:=1+s_{1k}+s_{2k}$, $\omega_k:=\rho_k F_k$ and all sums of \DHLdef{def:exterior_partition_interval_sums}.
\end{definition}
\begin{definition}[Revised rewards]\label{def:five_prime_rewards}
Write $R_i^\circ$ for the reward of \DHLdef{def:nested_cutoffs_variable_row_coefficients}, zero outside the limits of \DHLdef{def:separate_limits_pieces}. For $k\ge r$ take the sum over all seven pieces in
\[
 D_{ik}:=\alpha_i+.586\sum_{l,q}\sigma_{lq,k}\Phi_{lq,g}(k-r).
\]
\end{definition}
\begin{definition}[Revised exterior costs]\label{def:five_prime_exterior_costs}
Let $C_{js}^\circ$ be the ordinary cost bound of Lemma~\ref{lem:polynomial_charges_endpoint_support} plus $\omega_k\Gamma_{lq,js}/\sigma_{lq,k}$ for each $k$ where column $(j,s)$ belongs to piece $(l,q)$.
\end{definition}
\begin{lemma}[Seven pieces]\label{lem:five_prime_seven_pieces}
We have $P\ge\sum_{i\le e}d_i+\sum_{\rm rows}m_i R_i^\circ-\sum_{j,s}m_{js}C_{js}^\circ$.
\end{lemma}
\begin{proof}
Use the normalized rows of Lemma~\ref{lem:polynomial_charges_price_comparison} and the coefficients of \DLT{nested_cutoffs_comparison_with_variable_coefficients} denoted by $u_i,t_i(k)$. For $k\ge r$ the omitted columns satisfy $r+j\le E_s$, so their prime entries vanish by \DLT{separate_limits_mixed_ranges}. Decompose the remaining prime entry into the ordinary selection and the seven pieces of Definitions~\ref{def:five_prime_six_intervals} and~\ref{def:five_prime_pair_cutoff_on_row}. The latter split is disjoint since $D_s-E_s\le95$.

Apply \DLT{five_prime_row_penalty_on_single_piece} separately on each piece with $x_i:=u_i t_i(k)$ and multiply by $\omega_k$. This gives the added costs of \DHLdef{def:five_prime_exterior_costs}. The ordinary square and its projections use exactly the same $Y_k^*$, row levels and support as in Lemma~\ref{lem:polynomial_charges_price_comparison}, with the new positive levels $s_{lk}$. The mean zero projection still removes the exterior entry by Lemma~\ref{lem:polynomial_charges_endpoint_support}. Thus after the projections the coefficient of $u_i^2$ in the penalty beyond $(\sqrt{m_i}-u_i)^2$ is
\[
 J_i^*+\sum_{k\ge r}\omega_k t_i(k)^2
 \{\alpha_i+.586\sum_{l,q}\sigma_{lq,k}\Phi_{lq,g}(k-r)\}.
\]
All factors in braces are positive. The minimizing choice of $t_i$ and the subsequent choice $u_i:=\sqrt{m_i}R_i^\circ$ follow by the same Cauchy--Schwarz calculation as in \DLT{nested_cutoffs_comparison_with_variable_coefficients}.
\end{proof}
\begin{lemma}[Seven-piece score]\label{lem:five_prime_seven_piece_score}
We have $10^{36}P\ge995736265970553215002158452279539684$.
\end{lemma}
\begin{proof}
For the price multipliers use these consecutive nodes.
\[
\begin{array}{c|rrrrrrrr}
 k&6252&6320&6390&6460&6520&6600&6700&6800\\ \hline
 a_k&999&987&1012&1013&1017&1013&1003&1001\\
 b'_k&1647&1595&1585&1394&1408&1379&1386&1396\\
 c'_k&1353&983&384&396&365&461&556&698\\ \hline
 k&6900&7000&7080&7135&7180&7249&7250\\ \hline
 a_k&1000&1000&1001&998&1003&984&1010\\
 b'_k&1394&1393&1390&1390&1396&1392&1391\\
 c'_k&808&875&914&929&926&929&918
\end{array}
\]
Summing the modified differences gives $607200000000000000q_{7000}=265955366370971051$. The multipliers are positive, so the price differences remain nonnegative with a positive final term.

For each cutoff sum the $21$ terms per triangle of \DHLdef{def:adjusted_profile_polynomial_pair_integral} and round as in \DHLdef{def:charges_for_adjusted_profile}. For $Y_1$ the sum of $10^{10}\Gamma_{10,jU}$ over $J<j\le N$ is $3096793235$. For $l=2$ the sums of $10^{10}\Gamma_{2q,js}$ over the same range before selection are
\[
\begin{array}{c|rr}
 q& U & V,W\\ \hline
 0&349972601&522859310\\
 27&46124467&68192479\\
 46&6312808&9278744\\
 60&814326&1192411\\
 70&104370&152268\\
 77&14244&20545
\end{array}
\]
Use exact interval sums. In the reward round each summand of $T_i$ down and of $J_i^*$ up at $24$ decimal places as in \DLT{nested_cutoff_score}. All used lower $T_i$ are positive. Round the reward down at the same precision. Round each ordinary cost summand and the combined correction cost up separately at the same precision. For the latter, the indices for $Y_{2,q}$ satisfy
\[
 \max(E_s,D_s-q^+)<k+j\le D_s-q,
\]
with an empty sum if the upper bound does not exceed the lower one. At every degree substitution gives decreasing or equal lower rewards in order $A,B',Z$ and increasing or equal upper costs in order $U,V,W,W'$.

For $j\le K$ the $U$ cost is zero since $2K<E_U$, so we can retain the entire $U$ list. Apply summation by parts to the cumulative floors of \DLT{five_prime_directed_sums_for_profile}. Use $l_i$ and $u_j$ to complete the short and exterior lists at $Z$ and $W$, respectively, and charge $w_j$ separately at the $W'$ rate. Round each product with the corresponding integer mass down for rewards and up for costs. The totals in units of $10^{-36}$ are
\[
\begin{array}{crcr}
 A&272177217340711479967148833486337523&U&6747500064790802940257988365891238\\
 B'&3699158909422684425815042696000725&V&179825986101643861078366252154984\\
 Z&72183304171662637138893234084477&W&113960183793178253182376439221802\\
 &&W'&1254360467679628740507379343400
\end{array}
\]
Adding the three rewards to the early floor of \DLT{five_prime_directed_sums_for_profile} and subtracting the four costs gives the result by \DLT{five_prime_seven_pieces}.
\end{proof}

\subsection{Two divisors in the ordinary estimate}\label{subsec:ordinary_divisors}

\begin{definition}[Divisor choices]\label{def:ordinary_divisors_divisor_choices}
In Definitions~\ref{def:mixed_upper_bounds_completion} and~\ref{def:mixed_upper_bounds_completion_error} suppose $|\alpha_m|\le x^{o(1)}$. Write $N=N'$, $V=V'$, $Q=Q'$, $H=\max(1,Q/N)$. Choose one $d\mid r$ per $r$ with $d\asymp\Delta$ and set $K_0=QV/\Delta$.
\end{definition}
\begin{definition}[Scale bounds]\label{def:ordinary_divisors_scale_bounds}
Fix $c>0$ and suppose that $H/V$, $\Delta HV/M$, $K_0^{1/2}H^2/M$, $K_0^{3/2}H^2/(\Delta M)$ and $HV/K_0$ are at most $x^{-c}$. Use $\ll_*$ to allow a factor $x^{O(\epsilon)+o(1)}$ with $0<\epsilon\ll c$.
\end{definition}
\begin{definition}[Frequency differences]\label{def:ordinary_divisors_frequency_differences}
Write $r=d r_0$, $\ell=(v,v')$, $L_0=r_0[v,v']$ and $y=(hv'-h'v)/\ell$. Here $v,v'\asymp V$ and $0<|h|,|h'|\le x^\epsilon H$. Use $e_q(t)$ as in \DHLdef{def:divisor_incidence_conventions}.
\end{definition}
\begin{definition}[Difference sum]\label{def:ordinary_divisors_difference_sum}
For fixed $r_0,v,v'$ let $T$ be the sum over squarefree $d\asymp\Delta$ coprime to $L_0$ of the absolute value of
$\sum_{y\ne0}c_y\sum_{(m,dL_0)=1}\Psi(m/M)e_d(a_d y/(L_0m))e_{L_0}(A y/(dm))$.
Here $A$ and $a_d$ are units at the indicated moduli.
\end{definition}
\begin{lemma}[Reduction to differences]\label{lem:ordinary_divisors_reduction_to_differences}
It suffices for a power saving in $\sum_q|E_q|/x$ to save a power over $\Delta M\ell$ in $T$ for the weights below.
\end{lemma}
\begin{proof}
Use the first Cauchy--Schwarz step in Lemma~\ref{lem:mixed_upper_bounds_completion_estimate}. After normalizing by $x$ and squaring, the factor outside the sum in $r,v,v',h,h',m$ is
\[
 x^{o(1)} R M (N/Q)^2/x^2=x^{o(1)}R/(Q^2M).
\]
Thus the comparison size is $RV^2M$ up to constant factors. The terms $hv'=h'v$ cost $\ll_* RVHM$ by counting factorizations of each common product. This saves a power by \DHLdef{def:ordinary_divisors_scale_bounds}. For the other terms lift the phases to $dL_0$. Coherence gives numerator $y$ times the common residue, which splits by the Chinese remainder theorem as in \DHLdef{def:ordinary_divisors_difference_sum}. In particular $A$ depends only on $r_0,v,v'$.

For fixed $r_0,v,v'$ separate the smooth Poisson weights in $d/\Delta,m/M,h/(x^\epsilon H),h'/(x^\epsilon H)$ on bounded boxes. It suffices to consider $N\le Qx^{2\epsilon}$ by rapid decay. After extracting $N/Q$ in each weight, derivatives of any fixed order cost $x^{O(\epsilon)}$. A smooth extension and integration by parts give a Fourier series of total absolute weight $\ll_*$, also with any fixed required number of derivatives on the compactly supported $m$ weight $\Psi$. The modulus choices and the phases realizing the absolute values depend only on $d$ here, so they disappear on taking absolute values for each $d$.

For each separated term take $c_y$ to be the sum of the bounded frequency weights at $y$. The number of pairs there is $O(1+x^\epsilon H\ell/V)$, by the spacing $v/\ell$ in $h$. Consequently
\[
 |y|\ll_* HV/\ell,\quad |c_y|\ll_*\ell,\qquad
 \sum_y|c_y|^2\ll_*\ell H^2.
\]
For $\ell\asymp l$ there are $O(V^2/l)$ pairs, by summing $(V/\ell)^2$. There are $O(R/\Delta)$ choices for $r_0$. Multiplying by the proposed bound and summing dyadically proves the reduction.
\end{proof}

\begin{definition}[Fraction variables]\label{def:ordinary_divisors_fraction_variables}
Write $w=(d,y)$, $d=we$, $y=w\lambda$, $g=(\lambda,L_0)$, $\lambda=g a$, $L'=L_0/g$. For $f\mid w$, $b\mid g$ put $D=Mw/(\Delta fb)$ and $C_w=\sum_{w\mid y}|c_y|^2$.
\end{definition}
\begin{lemma}[Reduction to centered sums]\label{lem:ordinary_divisors_reduction_to_centered_sums}
With the centered sums below, $T\ll_*\Delta MHV/L_0+\sum_w(\Delta/w)U_w^{1/2}$.
\end{lemma}
\begin{proof}
Since $(a,e)=(g,e)=1$, split $m\equiv j_0\lambda\bmod e$ over units $j_0$. The first phase is $e_e(a_d/(L_0 j_0))$. Expand the remaining coprimality conditions at $w,g$ by inclusion and exclusion and put $m=fb n$. Relabel $j=j_0g/(fb)\bmod e$. Then $n=ja+ek$ and the second phase, with value zero at nonunits, becomes
\[
 \mathbf1_{(n,L')=1}e_{L'}(\frac{A/(fb)}{ej+e^2 k/a}).
\]
Here $L_0$ is squarefree, so $fb$ is a unit modulo $L'$. For each residue of $k\bmod L'$ subtract from its smooth sum the constant $M\int\Psi/(fb e L')$. Indeed, for $\Psi_{a,j}(v):=\Psi(fb(ja+ev)/M)$, translation and dilation give $\int\Psi_{a,j}=M\int\Psi/(fb e)$, independently of $a,j$. Thus each residue has the same term removed even after writing $e=tE$, $a=tu$ below. The complete phase sum is $\mu(L')$ by inversion on the units, also at $L'=1$. This subtraction is made before estimating the sum over $j_0$ and before dropping any restrictions. Its total cost is
\[
 \ll_*\frac{\Delta M}{L_0}\sum_y |c_y|(y,L_0)
 \ll_*\Delta M HV/L_0,
\]
since the number of $j_0$ is at most $e$, the choices of $f,b$ cost divisor factors and $\sum_{1\le n\le Y}(n,L_0)\le Y\tau(L_0)$.

Separate $w$ and use Cauchy--Schwarz in $e,j_0$ on the remaining part. There are $O((\Delta/w)^2)$ pairs. Inside the square separate $g,f,b$ by divisor Cauchy--Schwarz. Let $U_w$ be the resulting sum over $g,f,b,e$ and unit $j$ of the squared absolute values of the centered sums over $a,k$ with coefficients $c_{wga}$. The smooth factor is $\Psi(fb(ja+ek)/M)$ and the restrictions on $a$ are $(a,eL')=1$. This proves the bound.
\end{proof}

\begin{definition}[Centered input]\label{def:ordinary_divisors_centered_input}
For a smooth compactly supported $\Phi$ and coefficients $B_u$ on units $0<|u|\le D$ modulo $L'$ set $R(z)=\sum_u B_u(\sum_{k\equiv uz\bmod L'}\Phi(k/D)-D\int\Phi/L')$.
\end{definition}
\begin{lemma}[Input norm]\label{lem:ordinary_divisors_input_norm}
We have $\sum_{z\bmod L'}|R(z)|^2\ll_*D\sum_u|B_u|^2$.
\end{lemma}
\begin{proof}
Poisson summation gives
\[
 R(z)=\frac{D}{L'}\sum_{u,\,h\ne0}B_u\widehat\Phi(hD/L')e_{L'}(huz).
\]
On $Y\le |h|<2Y$ put $Z=YD/L'$. Each residue of $hu$ comes from $O(1+Z)$ nonzero integers and each permits $O_\epsilon((YD)^\epsilon)$ factorizations. Apply Parseval and Cauchy--Schwarz on each residue using $|\widehat\Phi(hD/L')|\ll(1+Z)^{-2}$. The norm of this block is
\[
 \ll_\epsilon \sqrt{D}\,(YD)^{\epsilon/2} Z^{1/2}(1+Z)^{-3/2}\|B\|_2.
\]
Since $YD=L'Z$ and $L'$ is polynomially bounded, summing over dyadic $Y\ge1$ proves the claim, also for $L'=1$.
\end{proof}

\begin{lemma}[Ordinary completion]\label{lem:ordinary_divisor_completion}
Under Definitions~\ref{def:ordinary_divisors_divisor_choices} and~\ref{def:ordinary_divisors_scale_bounds}, $\sum_q|E_q|\ll x^{1-c'}$ for some $c'>0$.
\end{lemma}
\begin{proof}
In $U_w$ enlarge to all $0\le j<e$ in the positive square. Expand $(a,e)=1$ by inclusion and exclusion over $t\mid(a,e)$ and apply divisor Cauchy--Schwarz for each $e$. Put $e=tE$, $a=t u$. Both $t,u$ are units modulo $L'$. The phase becomes
\[
 e_{L'}(\frac{A/(fbt)}{E j+E^2 k/u})
\]
with the same convention at poles. By \DHLdef{def:ordinary_divisors_scale_bounds} and $fb\le wg$,
\[
 |u|\le |a|\ll_* HV/(\ell wg)\le D x^{-c}/\ell
\]
up to the allowed losses. Separate the smooth weight with argument
\[
 \frac{e w}{\Delta}(\frac{k}{D}+\frac je\frac aD)
\]
in the four bounded variables $ew/\Delta,k/D,j/e,a/D$ by the Fourier argument of Lemma~\ref{lem:ordinary_divisors_reduction_to_differences}, with smooth compact cutoffs. Use the same separation for its integral in $k$ by linearity. Thus the input coefficients have absolute values at most $|c_{wgtu}|$ after extracting the summable weights. They are independent of $E,j$ for fixed $w,g,f,b,t$.

Use Lemma~\ref{lem:incidence_window_bound} on the resulting operator with smooth majorants of row lengths $\Delta/(wt),\Delta/w$. The unit restriction on $E$ is part of the operator. Lemma~\ref{lem:ordinary_divisors_input_norm}, $D\le Mw/\Delta$ and $L'\ll K_0/\ell$ give
\[
 U_w\ll_*\frac{Mw}{\Delta} C_w
 ((\Delta/w)^2+\sqrt{K_0}\Delta/w+K_0^{3/2}).
\]
Indeed for each $y$ the choices of $g,f,b,t$ cost at most a divisor factor. Also $\sum_w C_w\ll_*\ell H^2$. Apply Cauchy--Schwarz with harmonic weights in Lemma~\ref{lem:ordinary_divisors_reduction_to_centered_sums}. After division by $(\Delta M\ell)^2$ the centered contribution squared is
\[
 \ll_*\frac{H^2}{\ell M\Delta}
 (\Delta^2+\sqrt{K_0}\Delta+K_0^{3/2}).
\]
This saves a power since $\Delta H^2\le\Delta HV$. The constant contribution divided by $\Delta M\ell$ is $\ll_* HV/K_0$ since $L_0\asymp K_0/\ell$. Apply Lemma~\ref{lem:ordinary_divisors_reduction_to_differences}.
\end{proof}

\subsection{Ordinary levels for the separate degree limits}\label{subsec:ordinary_levels}
\begin{definition}[Degree levels]\label{def:ordinary_degree_levels}
In \DHLdef{def:separate_limits_ordinary_levels} take $z_A=z_{B'}=\min(.414,.84985-2t)$ and $z_U=\min(.29,.84985-2t)$. Put $z_V=z_W=\min(.29,.8162-2t,.74995-1.75t,.95730-2.5t)$. Keep $z_Z,z_{W'}$.
\end{definition}
\begin{definition}[Exponents]\label{def:ordinary_levels_exponents}
For two pieces write $T$ for the sum of their degree bounds and $u,\nu$ for $\log_x Q,\log_x N$ in \DHLdef{def:ordinary_divisors_divisor_choices}. Put $\rho=T-u$, $\delta=\rho+.0000412$ and $b=(u-\nu)_+$.
\end{definition}
\begin{lemma}[Choice of two divisors]\label{lem:ordinary_levels_choice_of_two_divisors}
For $.499995\le u\le T\le .592$, $\nu\ge2T-.6997$ and $q\in D_2(x^\delta)$, the ordinary errors have a power saving.
\end{lemma}
\begin{proof}
Allow $o(1)$ at the endpoints and use direct decay if $\nu>u+2\cdot10^{-8}$. Otherwise $b\le u-\nu+2\cdot10^{-8}$. By \DHLdef{def:divisor_discrepancy_dense_divisors} take $v$ at upper target $b+.00002+\delta$, leaving a singly dense $r$. After dyadic subdivision write $\beta=\log_x V$. Then
\[
 b+.00002\le\beta\le b+.00002+\delta<.201.
\]
Choose $d\mid r$ once per $r$ at upper target $.3$, writing $\lambda=\log_x\Delta$. This is possible since $u-\beta\ge .300228-o(1)$. We have $.3-\delta\le\lambda\le.3$ up to dyadic errors.

Write $m_0=1-\nu$. In \DHLdef{def:ordinary_divisors_scale_bounds} the first saving follows from $\beta>b$. The other four inequalities with strict power savings are equivalent to
\[
 \max\{u+\beta+4b-2m_0,\frac{3u+3\beta+4b-2m_0}{5}\}
 <\lambda<\min\{m_0-b-\beta,u-b\}.
\]
Substitution bounds the two lower endpoints by $.099162-5\rho$ and $.299737-1.4\rho$. For example the numerator in the second is at most $10u-5\nu-2+3\delta+.000061$. Both endpoints are below $.3-\delta$. The upper endpoints are at least $.300238+\rho$ and $.300289$, respectively, up to $o(1)$. Apply Lemma~\ref{lem:ordinary_divisor_completion}.
\end{proof}

\begin{lemma}[Density with an exterior $U$ piece]\label{lem:ordinary_levels_density_with_exterior_piece}
At $u\ge.499995$ an ordinary $U$ gives $D_1(x^\delta)$. Against $A,U$ or against $B'$ with $T\ge.52131$ it gives $D_2(x^\delta)$.
\end{lemma}
\begin{proof}
An ordinary $U$ has $j\ge7415$. As in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing} use the inclusive tail $F$ at pivot $\lambda$ and Lemma~\ref{lem:rescaled_factors_insertion_at_any}. The width allows for the missing degree $T-u$ and the cell errors of \DHLdef{def:mixed_comparison_density_condition}. Through $.059$ use the size tests. Through $.0818$ a $U$ piece removes at least $1.42(.059)=.08378$ by $S_8$. Above $.0818$ it has at most one factor, so if it contributes, its tail plus $\lambda$ is at most $.2606<7415h$. Otherwise $F+\lambda\le.296+.1705$. This proves the single density. For two such pieces the same removal through $.0818$ gives twice the pivot. Above it $F+2\lambda\le4(.1303)<2(7415h)$.

Against $A$ the two tests suffice through $.059$. Above it, two factors on $U$ give
\[
 F+2\lambda\le .0985+\max\{.0985+3(.0818),.1303+3(.074)\}<.451.
\]
With at most one, either both sides contribute and the bound is $.1303+3(.0985)$, or the bound is $3(.1303)$. These bounds are below $T$. Against $B'$ use \DLT{distribution_ranges_other_rows} with $H=T$.
\end{proof}

\begin{lemma}[Pairs with $U$]\label{lem:ordinary_levels_pairs}
Every ordinary pair with $U$ and without $W'$ admits the error estimate required in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}.
\end{lemma}
\begin{proof}
Use the small modulus argument of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} below $.499995$ and direct decay for $\nu>u+2\cdot10^{-8}$. In the remaining cells $\nu\ge1-z_1-z_2-o(1)$. With $A,B',U$ this gives $\nu\ge2T-.6997-o(1)$. Apply Lemmas~\ref{lem:ordinary_levels_choice_of_two_divisors} and~\ref{lem:ordinary_levels_density_with_exterior_piece} except with $B'$ at $T<.52131$. In that case
$2T-.6997>3.5T-1.4999+2(.000041)$,
so the smooth and completion arguments in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} apply with width addition $.000041$.

Against $V,W$ we have $T>.513$ and $\nu\ge2T-.66605-o(1)$. Against $Z$ use $z_Z+2t\le.489+6489h<.724$, so $\nu\ge2T-.574-o(1)$. By single density take $\beta$ between $b+.00002$ and $b+.00002+\delta$ as in Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. The upper target is less than $.17$ in both cases. With $a_0=.66605,.574$, respectively, the three exponents in Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} are at most
\[
 1.5a_0-1+.000031,\qquad -4T+3a_0+.000062,\qquad -.00002
\]
up to $8\cdot10^{-8}+o(1)$. These bounds are negative, using $T\ge.499995-o(1)$ in the second case.
\end{proof}

\begin{lemma}[Remaining pairs]\label{lem:ordinary_levels_remaining_pairs}
The same ordinary estimate holds for every other pair of rows and selected exterior pieces.
\end{lemma}
\begin{proof}
With $W'$ use direct counting since $t+z_{W'}\le.346$ and all degree plus level sums are below $.64$. For pairs in $\{Z,V,W\}$ apply the first divisor crossing in \DLT{dense_pair_ordinary_limit}. Indeed every level at $t$ is at most $\min(.74995-1.75t,.95730-2.5t)$, including $Z$ since $t\le6489h$. Pairs of $A,B'$ with $Z$ have $T\le(7250+6489)h<.499995$.

Use the small modulus argument of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} below $.499995$. Otherwise with $A$ or two $B'$ pieces use width addition $g=.000041$. The tests through $.059$ suffice, using $.0663$ for two $B'$ pieces. At larger pivots an $A$ contribution has tail plus pivot at most $.197$ on that side, and without it $F+\lambda\le.296+.1705$. On two $B'$ pieces the bound is $3(.1303)$. Against $V,W$ with $B'$ use $g=\max(.000041,.518401-T)$ by the tail bound $.2578+2(.1303)=.5184$ in \DLT{distribution_ranges_other_rows} and Lemma~\ref{lem:rescaled_factors_insertion_at_any}.

In each case $z_1+z_2+3.5T+2g<2.4999$. Indeed on $A,B'$ use $z+3.5t\le.84985+1.5(7250h)<1.243$ and on $V,W$ use $.95730+.296=1.25330$. If $g>.000041$, instead use $z+1.5t<.741$ on $B'$ and $z+1.5t<.68425$ on $V,W$, by intersecting the constant and decreasing bounds. Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} now gives the smooth estimate through $\nu=.5$. Above this point its two completion powers are negative since $T<.558$ and $g<.019$.
\end{proof}

\begin{definition}[Trial with two divisors]\label{def:ordinary_levels_trial_with_two_divisors}
Use Definitions~\ref{def:profile_with_separate_limits}--\ref{def:separate_limits_selections} and~\ref{def:ordinary_degree_levels}. Take $Q_{36\mathrm{w3}}$ in Definition~\ref{def:polynomial_charges_interval_data} with no multipliers. In Definitions~\ref{def:five_prime_rewards} and~\ref{def:five_prime_exterior_costs} use these prices and levels, keeping the seven pieces and their marked levels.
\end{definition}
\begin{lemma}[Comparison at the new levels]\label{lem:ordinary_level_comparison}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:ordinary_levels_trial_with_two_divisors}.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:ordinary_levels_pairs} and~\ref{lem:ordinary_levels_remaining_pairs} give the errors in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. Its coherent residue selection and divisor bounds apply on each block. The diagonal and intersections of divisor sets follow from Lemmas~\ref{lem:ordinary_lift_comparison} and~\ref{lem:nested_cutoffs_orthogonal_differences} at these levels. The ordinary exterior levels are at most $.29$, so the same logarithmic bound applies for every cutoff. Short levels are at most $.414$, preserving the bound on the number of rough factors in Lemma~\ref{lem:auxiliary_short_moments}. Thus the arguments of Lemmas~\ref{lem:separate_limits_short_ranges}, \ref{lem:separate_limits_mixed_moments_on_two_classes} and~\ref{lem:polynomial_charges_nested_entries} still give the row and mixed estimates.

Neither the cutoffs in \DLT{five_prime_restriction_on_largest_pair} nor the marked levels in \DLT{five_prime_two_levels_on_one_exterior_sum} change. Hence \DLT{five_prime_row_penalty_on_single_piece} gives the same penalty on each piece. Apply Lemma~\ref{lem:polynomial_charges_endpoint_support} to the ordinary cost and the mean zero projection, then repeat the minimization in \DLT{five_prime_seven_pieces}.
\end{proof}

\begin{lemma}[Prime score]\label{lem:ordinary_levels_prime_score}
We have $10^{36}P\ge 996027457249606480627685606022098692$.
\end{lemma}
\begin{proof}
In $Q_{36\mathrm{w3}}$ the $q_k$ are positive and nonincreasing, the $s_{lk}$ are positive and the $999$ positive differences give $\sum_k10^{10}q_k=438799554522070975$. Use the exact sums $X_r,T_{1r},T_{2r}$ from \DHLdef{def:exterior_partition_interval_sums}. At $24$ places round each summand of $T_i$ down and each summand of $J_i^*$ up. Substitute these values in the reward of \DHLdef{def:five_prime_rewards} and round down at the same precision. This gives a lower reward since each rounded $T_i$ is positive. Use zero outside the stated row limits.

For $c=C_s+1-j$, round up the $33$ terms $(Q_m-Q_{m^-})/g_{\eta_m}(z_{js})$ of \DLT{nested_cutoffs_exterior_cost_and_support} individually at $24$ places. For the remaining cost take the charges computed in \DLT{five_prime_seven_piece_score}. Put $d_q=.01365-4hq$. By \DHLdef{def:five_prime_fourth_powers}, the combined addition on $U$ is
\[
 \Gamma_{10,jU}(T_{1,D_U+1-j}-T_{1c})+
 \sum_{q\in\mathcal Q}\Gamma_{2q,jU}
 (\frac{.01365}{d_q})^3
 (T_{2,\max(E_U,D_U-q^+)+1-j}-T_{2,D_U-q+1-j}).
\]
Indeed the indices of the second term satisfy $\max(E_U,D_U-q^+)<k+j\le D_U-q$. On other classes replace $U$ by $s$, omit the first term and sum only where $D_s-q>E_s$. Round the combined addition up at the same precision.

The $U$ cost vanishes for $j\le K$ since $2K\le E_U$. Thus retaining the full exterior lists on the overlap changes no cost. Substitution at each degree gives nonincreasing rewards in order $A,B',Z$ and nondecreasing costs in order $U,V,W,W'$. Multiply by the successive differences of the cumulative floors, using the total lower endpoint on the short side and the total upper endpoint on the exterior side for the last difference. Add the separate cost for $w_j$. Rounding each reward down and each cost up to integer units gives
\[
\begin{array}{crcr}
 A&272391458690825730462969619153796189&U&6715353602013029331566381599286997\\
 B'&3705382575582664133724041196617148&V&159117255960158681543895852073335\\
 Z&72581528610074812009476272365628&W&96444749210897677877543196663455\\
 &&W'&1296949628595745344631252389593
\end{array}
\]
By \DLT{separate_limit_evaluation_partial_sums} and summation by parts the first three amounts bound the rewards below, and the other four bound the costs above. Add the early floor of \DLT{separate_limit_evaluation_normalization} to the rewards and subtract the costs in Lemma~\ref{lem:ordinary_level_comparison}.
\end{proof}

\begin{definition}[Radial adjustments]\label{def:radial_adjustments}
Number the $108$ coefficient rows of $H_{36\mathrm w}$ from zero in their given order. For row $r$ put $l:=\lfloor r/36\rfloor$. At each original knot $t$ replace its entry $v$ by
\[
 v':=\lfloor(A_l(t)v+10^9 B_r(t))/10^4\rfloor .
\]
\end{definition}
\begin{definition}[Interpolation]\label{def:radial_adjustment_interpolation}
Use the values in the proofs of Lemmas~\ref{lem:first_radial_adjustment_interval} and~\ref{lem:remaining_radial_adjustment_interval} in increasing knot order. Interpolate $A_l,B_r$ linearly between successive specified knots, with $B_r:=0$ on unlisted rows. Apply \DHLdef{def:prime_profile_heights} to the new integers at all $31$ original knots.
\end{definition}
\begin{lemma}[First radial interval]\label{lem:first_radial_adjustment_interval}
For knots $t\le7002$ in \DHLdef{def:radial_adjustments} we have $|v'|<4091\cdot10^9$.
\end{lemma}
\begin{proof}
Take the following five values for each indicated function.
\[
\begin{array}{r|rrrrr}
 &0&5258&6199&6670&7002\\ \hline
 A_{0}&10283&10273&10299&10372&10489\\
 A_{1}&9599&10448&9509&9720&10256\\
 A_{2}&729&9042&9676&9562&9773\\
 B_{0}&2799&11740&13600&29912&37292\\
 B_{2}&-12&-56&-104&-242&-391\\
 B_{4}&359&339&536&1176&1857\\
 B_{7}&-42597&-80043&-88243&-176601&-212448\\
 B_{16}&124481&108260&108364&199282&229061\\
 B_{19}&55231&-190097&-231381&-503613&-596078\\
 B_{23}&-23338&39428&40098&59159&63433\\
 B_{24}&-16781&-27337&-30198&-66623&-82009\\
 B_{26}&-5238&-2243&-1941&-5607&-6855\\
 B_{27}&-336&3725&4299&6899&8040\\
 B_{29}&761&-2056&-3153&-5498&-8832\\
 B_{30}&-2580&624&1682&4037&7630\\
 B_{32}&-542&-375&-290&584&1692\\
 B_{34}&1533&-1396&-3079&-8280&-17279\\
 B_{35}&-3967&3380&5782&10839&21722\\
 B_{38}&-204&41&-10&-126&-9\\
 B_{40}&1406&-618&-301&313&-218\\
 B_{46}&-199498&138978&168306&166048&55282\\
 B_{48}&-92963&-83575&-21964&5224&-10805\\
 B_{58}&-401326&1078454&339021&-126054&184085\\
 B_{60}&44847&-65537&-63967&-57815&-18042\\
 B_{61}&-65043&11179&13240&19957&5630\\
 B_{62}&244595&-26432&-31501&-38702&-9044\\
 B_{63}&-200595&-13471&-20280&-14131&-2296\\
 B_{65}&-4187&3741&2745&589&1905\\
 B_{69}&1937&1190&402&34&348
\end{array}
\]
For consecutive columns $s,u$ and $s\le t\le u$ put $D:=10^4(u-s)$ and $F(x):=v A_l(x)+10^9 B_r(x)$. For each of the $108$ rows and each original knot in this range, integer substitution gives
\[
 (1-4091\cdot10^9)D\le (u-t)F(s)+(t-s)F(u)<4091\cdot10^9 D.
\]
Division by $D$ and the floor give the assertion.
\end{proof}
\begin{lemma}[Remaining radial interval]\label{lem:remaining_radial_adjustment_interval}
The adjusted heights satisfy $|H_{l,r}(m)|<4096$ throughout.
\end{lemma}
\begin{proof}
Complete the interpolation with the following values.
\[
\begin{array}{r|rrrrr}
 &7223&7500&7749&7998&8192\\ \hline
 A_{0}&10475&10196&10375&11018&14232\\
 A_{1}&8841&10235&12974&11500&12427\\
 A_{2}&9555&10025&11056&10432&10269\\
 B_{0}&19414&7158&4290&4510&2062\\
 B_{2}&-189&-77&-299&58&-26\\
 B_{4}&856&254&995&-262&20\\
 B_{7}&-122390&-59459&-39639&-27894&-16430\\
 B_{16}&142330&80040&54156&36156&22482\\
 B_{19}&-312987&-252020&-218255&180102&-62835\\
 B_{23}&48324&40903&6120&2619&4986\\
 B_{24}&-44091&-16769&-8581&-16787&-5831\\
 B_{26}&-3005&-103&671&-3747&-559\\
 B_{27}&5161&3149&2541&275&525\\
 B_{29}&-4688&-560&-3009&-310&541\\
 B_{30}&4505&788&1764&1369&247\\
 B_{32}&1020&-297&-358&-1413&650\\
 B_{34}&-9983&-236&-1860&-4420&-219\\
 B_{35}&13630&334&2244&9811&-1560\\
 B_{38}&47&-109&-126&58&-4\\
 B_{40}&-139&214&93&-230&39\\
 B_{46}&39355&23168&168575&83715&-11090\\
 B_{48}&5095&-960&-1019&18046&-662\\
 B_{58}&-55897&-9062&-48400&-361193&17380\\
 B_{60}&-13028&-8842&-44454&-19746&2771\\
 B_{61}&2719&7413&22518&9658&-973\\
 B_{62}&-9989&-9476&-36775&-20333&1943\\
 B_{63}&-5107&1920&445&-7568&528\\
 B_{65}&1043&695&1426&567&-140\\
 B_{69}&-894&-762&1325&2284&-270
\end{array}
\]
Start with the column at $7002$ from Lemma~\ref{lem:first_radial_adjustment_interval}. Use the same numerator and divisor for the five remaining intervals. Over all $3348$ entries the maximum of $|v'|$ is $4090990253112$ and the sum of the entries including the unchanged knot indices is $132624532837869$. The floor at a knot costs less than $1/Q$ and the slope floor costs less than $N/Q$ throughout an interval. This gives the stated bound.
\end{proof}
\begin{definition}[Adjusted profile]\label{def:radial_adjustment_adjusted_profile}
Use Definitions~\ref{def:profile_with_separate_limits}--\ref{def:separate_limits_selections} with the heights of \DHLdef{def:radial_adjustment_interpolation} and the ordinary levels of \DHLdef{def:ordinary_degree_levels}. Keep $e:=5645$, $J:=7098$, $K:=7250$ and the masses and rounding of \DHLdef{def:five_prime_mass_endpoints_for_seven_pieces} for this profile.
\end{definition}
\begin{lemma}[Directed mass bounds]\label{lem:radial_adjustment_directed_mass_bounds}
The cumulative bounds of \DLT{separate_limit_evaluation_partial_sums} hold for \DHLdef{def:radial_adjustment_adjusted_profile}, with $b_*\le10^{36}B\le b_*+24526$ for $b_*:=29764972637602317746923627515020155$.
\end{lemma}
\begin{proof}
Use the products and erasures of Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with the height bound of Lemma~\ref{lem:remaining_radial_adjustment_interval}. The coordinate lists, mixed nodes and difference multipliers are unchanged from \DLT{five_prime_directed_sums_for_profile}. Summing before normalization gives
\[
 \lfloor10^{30}I_0'\rfloor=639946767447316462007091062957.
\]
Each requested numerator has absolute value below $2I_0'$ by integer comparison. The error in $I$ is at most $2^{80}/Q$, so $I>.63$. The error of any normalized sum is at most $(2^{98}+2\cdot 2^{80})/(.63Q)<10^{-36}$. Apply \DHLdef{def:mixed_widths_directed_endpoints}, forming all differences before rounding and retaining the factor $10^6/6$ at order three.

Summing the $8193$ endpoints gives $\sum_i l_i=10^{36}+b_*$ and $\sum_i(u_i-l_i)=24526$. Since $B=G-1$, this proves the budget bounds. The early sum is
\[
 \sum_{i\le e}l_i=725241018076349135820786367592587469.
\]
Use the grade maxima and positive parts of \DLT{profile_evaluation_cumulative_bounds}. The two successive cumulative lower sums on $e<i\le K$ and $J<j\le N$, respectively, are
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&288360834269963914840008042804379315&292949491938162065800357594759306015\\
 U,V&19238328286542075558733707826010493&19263864698924767711626340246593929
\end{array}
\]
The separate upper sum for $W'$ is $511057539767072172163395$. These are the full exterior lists before removing $A$ on the overlap as in \DLT{separate_limit_evaluation_partial_sums}.
\end{proof}
\begin{definition}[Interval prices]\label{def:radial_adjustment_interval_prices}
Apply \DHLdef{def:exterior_partition_price_multipliers} to $Q_{36\mathrm w}$ with divisor $1000$ and the nodes of Lemma~\ref{lem:radial_adjustment_comparison_for_adjusted_trial}. Recompute $F_k:=1+s_{1k}+s_{2k}$, $\omega_k:=\rho_k F_k$ and all sums of \DHLdef{def:exterior_partition_interval_sums}.
\end{definition}
\begin{definition}[Adjusted trial]\label{def:radial_adjustment_adjusted_trial}
For \DHLdef{def:radial_adjustment_adjusted_profile} use \DHLdef{def:radial_adjustment_interval_prices} and the rewards and costs in Definitions~\ref{def:five_prime_rewards} and~\ref{def:five_prime_exterior_costs}. Keep all seven pieces, the marked levels and the row limits of Lemma~\ref{lem:ordinary_level_comparison}.
\end{definition}
\begin{lemma}[Comparison for the adjusted trial]\label{lem:radial_adjustment_comparison_for_adjusted_trial}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:radial_adjustment_adjusted_trial}.
\end{lemma}
\begin{proof}
Use the following consecutive nodes, with linear interpolation and constant endpoint extensions.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&1313&1742&1655&701&1484&2050&1568&2319\\
 b_k'&1450&1417&1408&1391&1395&1441&2889&2669\\
 c_k'&1241&1131&1070&646&459&500&626&631\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1391&1385&1235&1052&1025&1030&1021&1027\\
 b_k'&2124&1858&1659&1481&1448&1445&1441&1440\\
 c_k'&487&521&539&531&577&648&715&777\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&1028&1054&1050&1049&1050&1047&1035&1036\\
 b_k'&1439&1436&1427&1417&1411&1401&1398&1397\\
 c_k'&831&870&896&918&923&931&938&917\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1029&1050&1013&1014&1005&1065\\
 b_k'&1404&1398&1403&1381&1389&1394\\
 c_k'&935&934&932&927&922&919
\end{array}
\]
All multipliers are positive. The $999$ positive differences in $Q_{36\mathrm w}$ therefore keep their support, including $K$. Summing the modified differences gives $3000000000000000q_{7000}=1373835097185239$.

The new heights are fixed and bounded by Lemma~\ref{lem:remaining_radial_adjustment_interval}. They change neither the support of the allowed grades and degrees nor any test on the factors. The ordinary estimates of Lemmas~\ref{lem:ordinary_levels_pairs} and~\ref{lem:ordinary_levels_remaining_pairs} and the short and mixed estimates used in Lemma~\ref{lem:ordinary_level_comparison} thus apply on every piece. The row normalization uses only positive masses, with zero masses omitted by the ordinary diagonal. The cutoffs of \DLT{five_prime_restriction_on_largest_pair} and the charges of \DLT{five_prime_two_levels_on_one_exterior_sum} are unchanged. The projection in Lemma~\ref{lem:polynomial_charges_endpoint_support} uses the new suffix sums, positive through $K$. Applying \DLT{five_prime_row_penalty_on_single_piece} and minimizing the row penalties as in \DLT{five_prime_seven_pieces} gives the assertion.
\end{proof}
\begin{lemma}[Prime score with adjusted heights]\label{lem:radial_adjustment_prime_score_with_adjusted_heights}
For \DHLdef{def:radial_adjustment_adjusted_trial} we have $10^{36}P\ge 996107840527229134062344314997034456$.
\end{lemma}
\begin{proof}
Keep the exact sums of \DHLdef{def:exterior_partition_interval_sums}. For the reward use zero outside the respective limits $7250,6953,6489$. At each remaining row round each summand of $T_i$ down and each summand of $J_i^*$ up to $24$ decimal places. The lower $T_i$ are positive, so rounding $(1+1/T_i+J_i^*)^{-1}$ down at the same precision gives a lower reward.

For the ordinary cost use the $33$ positions of Lemma~\ref{lem:polynomial_charges_endpoint_support}, rounding each summand up to $24$ decimal places. Use the charges computed in \DLT{five_prime_seven_piece_score} with the new price sums. For the second family take precisely the indices $\max(E_s,D_s-q^+)<k+j\le D_s-q$ for each $q$ as in Lemma~\ref{lem:ordinary_levels_prime_score}. Round the combined correction up once to $24$ decimal places.

Comparison at each degree gives nonincreasing lower rewards on $A,B',Z$ and nondecreasing upper costs on $U,V,W,W'$. On $j\le K$ the $U$ cost is zero since $2K<E_U$. Hence the removal on the overlap changes no charge. Apply summation by parts to Lemma~\ref{lem:radial_adjustment_directed_mass_bounds}, completing the short lists by $l_i$ and the exterior lists by $u_j$ at $W$, with the separate upper charge for $W'$. Round the products with successive integer mass differences down for rewards and up for costs to whole units. Summation over $1605$ short degrees and $1094$ exterior degrees gives
\[
\begin{array}{crcr}
 A&274299109369133368916725059082621631&U&6813876959056545759692813322985622\\
 B'&3512269491529077032208640039631167&V&93672021106482980558923908299884\\
 Z&65527690542821003798363203212588&W&101770616572081780237905771286056\\
 &&W'&764503590158190684471918446837
\end{array}
\]
Add the three rewards to the early sum in Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} and subtract the four costs. Lemma~\ref{lem:radial_adjustment_comparison_for_adjusted_trial} gives the bound.
\end{proof}

\begin{definition}[Two further positions]\label{def:two_further_positions}
Append $227,242$ to \DHLdef{def:distribution_ranges_tests}. At these positions take $\psi_{227},\psi_{244}$, respectively, of \DHLdef{def:extended_shifts_six_multipliers}, with their original cuts and squared norm bounds $1.918913,2.019963$. Use the position for the shift and for \DHLdef{def:distribution_ranges_sizes}.
\end{definition}
\begin{definition}[Exterior limits]\label{def:extended_positions_exterior_limits}
Keep \DHLdef{def:radial_adjustment_adjusted_profile} with $C_W:=D_W:=14386$ and $C_{W'}:=D_{W'}:=E_{W'}:=13775$. Keep $E_W:=14348$. Use these limits also in the selection of \DHLdef{def:price_projection_three_selections} and the six intervals of \DHLdef{def:five_prime_six_intervals}.
\end{definition}
\begin{definition}[Restricted divisors]\label{def:extended_positions_restricted_divisors}
In every exterior lift of \DHLdef{def:nested_exterior_vectors} require at most two prime factors above $x^{.09}$ in each auxiliary divisor, including in its normalizer. Keep the cutoffs through $209$ and set $\eta_{227}:=.18999$, $\eta_{242}:=\eta_{242^+}:=.17999$. Write $S^\circ(\eta)$ for this lift vector.
\end{definition}
\begin{lemma}[Cost of the restriction]\label{lem:extended_positions_cost_of_restriction}
At each exterior level $y$ the restricted limiting harmonic length $H_\eta^\circ(y)$ is at least $g_\eta(y)-1/600000>0$.
\end{lemma}
\begin{proof}
The unrestricted length at cutoff $\eta$ is $H_\eta(y)$ of \DHLdef{def:nested_cutoffs_harmonic_lengths}, since $y\le.29<2\eta$. The series estimate of Lemma~\ref{lem:ordinary_lift_comparison} still holds since $0\le(y-\eta)_+/(y+\eta)<.235$. The divisor restriction removes nothing for $y\le.27$. Otherwise there are exactly three primes above $x^{.09}$ on a removed divisor and each has exponent at most $.11$. The cofactor has exponent at most $.02$. Thus the cutoff $\eta$ does not affect the removed part.

For prime exponents $t_1,t_2,t_3$ put $R:=y-t_1-t_2-t_3$. The loss, with Lebesgue measure in the three exponents, is
\[
 \frac16\int_{t_i>.09,\ R>0}\frac{R}{t_1t_2t_3} .
\]
Indeed the normalizing sum of Lemma~\ref{lem:full_weight_ordinary_majorant} on the cofactor has limiting length $R$ in base $x$ by Lemma~\ref{lem:harmonic_measure_limit}. The cofactor is smaller than each of the three primes. Partial summation on the primes gives the integral, with coincident primes negligible by $\sum_{p>x^{.09}}1/(p-1)^2=o(1)$ and division by six for the orders. One can first use a fixed mesh and bound the cofactor sum at both endpoints of each box, then let the mesh tend to zero. The integral including its prefactor is at most
\[
 \frac{(y-.27)^4}{6\cdot24\cdot(.09)^3}\le \frac{(.02)^4}{144(.09)^3}<\frac1{600000},
\]
where the first bound follows by integrating $R$ on the translated simplex and bounding each denominator from below. Positivity follows from $y\ge.05$, with $g_\eta(y)=y$ through $\eta$ and $g_\eta(y)\ge y-2y(.235)/(1-.235^2)$ above it.
\end{proof}
\begin{lemma}[Nested ordinary entries]\label{lem:extended_positions_nested_ordinary_entries}
\DLT{nested_cutoffs_orthogonal_differences} holds with $S^\circ(.17999)$ in place of $S(.199)$ and $h_m:=1/H^\circ_{\eta_m}(y)$.
\end{lemma}
\begin{proof}
The sets are closed under divisors and nested in $\eta$. Their normalizers are bounded below on the original scale by Lemma~\ref{lem:extended_positions_cost_of_restriction}. Thus the divisor bounds of Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} and its summable overlap errors persist. The ordinary estimates of Lemmas~\ref{lem:ordinary_levels_pairs} and~\ref{lem:ordinary_levels_remaining_pairs} use only these bounds and the unchanged levels. The ordinary main term at two cutoffs on the same piece uses the smaller divisor set in the numerator by Lemma~\ref{lem:ordinary_lift_comparison}. Its normalizer cancels, leaving the mass times the reciprocal length at the larger cutoff. Distinct pieces are orthogonal. Subtraction now gives all the difference identities, including the zero final difference. Each lift is one on primes before multiplication by its retained piece.
\end{proof}
\begin{lemma}[Rough factors down to $.09$]\label{lem:extended_positions_rough_factors}
Lemmas~\ref{lem:auxiliary_factorizations_rough_factor_expansion} and~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} apply to the additional tests with the mixed levels of \DHLdef{def:extended_positions_exterior_limits}.
\end{lemma}
\begin{proof}
Here all moduli are below $x^{.539}$ for large $x$. For the progression divisor moments one can group the prime factors of an integer $m\asymp x$ as follows. Keep the factors exceeding $x^{.1}$ separately. Group the others, closing a group when it first reaches $x^{.1}$. There are at most $24$ groups including the final remainder and the separate primes. The grouped products other than the separate primes are at most $x^{.2}$. Hence for every fixed $B>0$,
\[
 \tau(m)^B\ll_B\sum_{d\mid m,\ d\le x^{.2}}\tau(d)^{24B}
\]
by submultiplicativity and the largest divisor count among the small groups. In a primitive progression modulo $q$, only $(d,q)=1$ occurs and the count is $O(x/(dq))$. The Euler product bound in \DLT{prime_pairing} therefore gives the required logarithmic losses, also after summing with fixed divisor weights on $q$.

In the expansion of Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} the discarded powers cost at most $x^{o(1)}(x^{.955}+x^{.539+.16})$, since $.09\le b\le.16$. The grouping at $.02$ and the bound of nine final pieces do not change. For repeated primes the four exponents of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} are now $.91,.859,.68,.899$, by splitting at $x^{.32}$. The loss in the coprime mean uses $p>x^{.09}$. In the pair weights use only the two smaller singleton bins. In a two-block weight truncate its smaller argument at $u$ before deleting balanced factorizations, as this does not change the retained value. Thus the new cuts are at most $.455$ or at least $.545$. The old boundary estimate still saves since $.458+.539<1$. The same box separation and primitive means follow.
\end{proof}
\begin{lemma}[Short entries with two further tests]\label{lem:extended_positions_short_entries}
The orthogonality and norm bounds of Lemma~\ref{lem:exterior_partition_mixed_entries_at_shifted_degree} on short rows hold for \DHLdef{def:two_further_positions}.
\end{lemma}
\begin{proof}
Keep the tests themselves unchanged at the indices $227,244$ of \DHLdef{def:six_further_shifts}. The two smaller blocks in a pair term are singletons by Lemma~\ref{lem:extended_shifts_support_of_pair_correction}. The norm bounds are those of Lemma~\ref{lem:extended_shifts_six_norm_bounds}. For two tests take the larger roughness threshold before intersecting the two partitions, as in Lemma~\ref{lem:auxiliary_short_moments}. There are at most nine intersections. For a test and a short lift at most four nonunit factors occur in the expansion of the divisor part since $5(.09)>.414$. This gives at most seven rough factors. In each case Lemma~\ref{lem:extended_positions_rough_factors} applies. The deleted products have a balanced split with smaller sum at least $.4$. All small parts are below $.2$, so the short alternatives of \DLT{block_factorization_short_refinements} and the distribution bounds of \DLT{separate_limits_short_ranges} give the same diagonal and orthogonality argument as in Lemma~\ref{lem:auxiliary_short_moments}.
\end{proof}
\begin{definition}[Additional mixed levels]\label{def:extended_positions_additional_mixed_levels}
For $n:=227,242$ take $H_s:=(C_s+n)h$ and use Definitions~\ref{def:distribution_ranges_sizes}, \ref{def:distribution_ranges_subdivisions} and~\ref{def:distribution_ranges_extraction} at position $n$. Put $w_*:=2b_n-\lambda_0$ with $b_{227}:=.095$, $b_{242}:=.09$. Use orders $3,2,1,1$ for $U,V,W,W'$.
\end{definition}
\begin{lemma}[Additional bilinear ranges]\label{lem:extended_positions_additional_bilinear_ranges}
The estimates of Lemmas~\ref{lem:distribution_ranges_bilinear_range} and~\ref{lem:distribution_ranges_one_smooth_variable} hold at the levels of \DHLdef{def:extended_positions_additional_mixed_levels} with the corresponding densities.
\end{lemma}
\begin{proof}
The heights on $U$ are $.5380537109375$ and $.538595703125$. At order one the maximum of $68\omega+14\delta$ and $54\omega+15\delta+5\sigma$ is below $.99871$. At orders two and three through $v=.501$ the maximum of $68\omega+14\delta$ and $56\omega+16\delta+4\sigma$ is below $.812$. Here $\sigma:=.5000001-a$. These bounds follow by inserting $.49999,.5,.501,H_s$ when in the respective intervals.

For the remaining cells take $h_0,\xi,\rho,e'$ as in \DLT{distribution_ranges_bilinear_range}. The two exponents of that lemma, in order, are bounded above in millionths by
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{U}&\multicolumn{2}{c}{V}\\
 n&1&2&1&2\\ \hline
 227&-100044&-163&-90481&-54923\\
 242&-100044&-163&-83436&-38664
\end{array}
\]
For each entry set $v:=.501,H_s$, $\theta:=v\pm10^{-6}$ and $e'=\rho=\delta+10^{-6}$ for the upper bound. At order three use $\xi\le2e'$. At order two split the $\gamma$ interval $[a-10^{-7},1/2]$ at $1-v-.00001$, using $1-\theta-\gamma$ on the first part and $1-2\gamma+e'$ on the second. Insert both endpoints of each part into
\[
 4h_0-2\gamma+.5+(3\xi+\rho)/2,\qquad
 10h_0-5\gamma+1.5+2.5(\xi+\rho).
\]
The expressions are affine on each range. The same endpoint checks give $2h_0+\delta+10^{-6}<\gamma$, $\theta+e'<2\gamma$ and $2\theta-\gamma+e'<.69$. Thus the divisor choices and \DLT{divisor_incidence_two_divisors} apply as in \DLT{distribution_ranges_bilinear_range}. For one smooth factor, $.25+7\omega+2\delta<I_0$ by the same substitution. The complement through smooth exponent $.54$ has exponent at least $.46>a$, and above $.54$ direct counting suffices since $H_U<.539$.
\end{proof}
\begin{lemma}[Residual powers at the two positions]\label{lem:residual_powers_at_two_further_positions}
\DLT{distribution_ranges_three_smooth_variables} holds for $0\le w\le w_*$ in \DHLdef{def:extended_positions_additional_mixed_levels}.
\end{lemma}
\begin{proof}
The extraction targets on $U$ are $.271181,.271826$, respectively. For each of the two positions and the four heights use $v=.49999,.5,H_s$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$ and $w=0,w_*$. Insert $u:=\theta-s$, $l:=u-s$, $k:=1-\theta-s-w$ in Definitions~\ref{def:distribution_ranges_fourth_moment_powers} and~\ref{def:distribution_ranges_sixth_moment_powers}. The upper bounds for the central and moving maxima of \DLT{distribution_ranges_power_savings}, rounded up in millionths, are
\[
\begin{array}{c|rr|rr}
 &\multicolumn{2}{c|}{227}&\multicolumn{2}{c}{242}\\
 &\text{central}&\text{moving}&\text{central}&\text{moving}\\ \hline
 U&-9928&-3481&-11625&-4413\\
 V&-22883&-6465&-24902&-7103\\
 W&-28086&-9933&-30105&-10571\\
 W'&-61202&-32010&-63221&-32648
\end{array}
\]
For the moving maximum use both $z=0,2w-s$ and each term of $\mathcal D_6$ on $U$ or $\mathcal D_4$ elsewhere. These substitutions suffice by affinity for each term. They also give $k>.095$ on every class and $u-6w/7>.147$ on $U$. Thus the original complementary factor on $U$ permits the additional divisor extraction. The three smooth exponents lie between $\lambda_0-o(1)$ and $a+o(1)$, with $a<.455$, so the Fourier lengths above the classical range are positive powers. The reduction and divisor summations of \DLT{distribution_ranges_three_smooth_variables} now give the assertion.
\end{proof}
\begin{lemma}[Restricted mixed entries]\label{lem:extended_positions_restricted_mixed_entries}
On an $A,B'$ row of shifted degree $r$, $\langle\tau_n,S^\circ(\eta_m)\rangle\to0$ if $r+j\le C_s+\min(m,n)$ for the enlarged list.
\end{lemma}
\begin{proof}
Write $p:=\min(m,n)$. On the rough support a contributing divisor $d$ of the lift contains $k\le2$ primes, by \DHLdef{def:extended_positions_restricted_divisors}. For $0\le i\le2$ let $G_i(z)$ be the normalizing sum through $x^z$ with cutoff $\eta_m$ and at most $i$ prime factors above $x^{.09}$. For $P^+(d)\le x^{\eta_m}$ the coefficient is
\[
 \mu(d)G_{2-k}(y-\log_x d)/G_2(y)+O(x^{-.09}).
\]
Indeed expand the product of Lemma~\ref{lem:full_weight_ordinary_majorant} and remove $d$ from the auxiliary root. The omitted coprimality and the factor $d/\varphi(d)$ cost $O(x^{-.09})$ by summing multiples of the at most two primes. The ratio is monotone in $d$ for fixed $k$, so partial summation and Lemma~\ref{lem:extended_positions_rough_factors} apply.

Keep $R_{b_n}$ on the original factors. For a marked prime through $x^{.17999}$ use $R_{b_n}$ above its lower cutoff. For a larger label use $R_{b_p}$ instead, retaining its range. This is exact since $b_p\le.16$, $b_n\le b_p$ and $\eta_m\le\eta_p<2b_p$. Thus small parts have exponent below $\lambda_0$ evaluated at $p$. The number of marks is at most two and their total exponent at most $.29$.

For $p\le209$ the argument of Lemma~\ref{lem:mixed_entries_for_nested_cutoffs} applies. Indeed the new pair terms have smaller block sizes below $.16$ and $2b_n$ by Lemma~\ref{lem:extended_shifts_support_of_pair_correction}, within the old bounds. Put $L_0:=1-a-I_0$. At the new positions the values are
\[
\begin{array}{r|rr}
 p&\lambda_0&L_0\\ \hline
 227&.0952028125&.16421341796875\\
 242&.090866875&.1601484765625
\end{array}
\]
Thus
\[
 b_p<\lambda_0,\qquad .16<\min(L_0,2\lambda_0),\qquad
 .29<\min(2L_0,1-3a/2).
\]
Exclude a balanced split and a smooth factor of size at least $I_0$. With three large parts each exceeds $\lambda_0+w$ by the small addition argument of Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives}. A marked one has size at most $\eta_p$. If none is marked the three original blocks each contain one, so the smallest part is below $.16$. Either way $w<2b_p-\lambda_0$. With four large parts a triangle needs three unmarked parts above $2\lambda_0$ since $\eta_p<2\lambda_0$. A star needs three unmarked parts above $L_0$ since two marks cannot exceed $L_0$ each. Both contradict the smallest block bound. With five large parts Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} forces the middle block above $2\lambda_0$, contradicting its bound $2b_n$. There can be at most three unmarked large parts, one per block, and at most two marked ones. This exhausts the cases.

The deleted balanced products have shorter exponent at least $a$ at $p$, since $.4525>.45239859375$ and $.455>.4545665625$ at the two new positions. For $n=242$ it is the balanced cutoff of $\psi_{244}$ that is used here. On $A$ apply \DLT{distribution_ranges_density_from_two_lists} at height $(C_s+p)h$. For the reduced $W'$ limit its proof works above $.49999$ since $.296+2(.0985)<.49999$. On $B'$ against $U$ use the order two height for $V$, and against $V,W$ use the order one height for $W$, by \DLT{distribution_ranges_other_rows} and $14482-182<14386$. Against $W'$ use $13775-182+242=13835<13837$. For the old positions one can retain all previous upper heights. Apply Lemmas~\ref{lem:extended_positions_additional_bilinear_ranges} and~\ref{lem:residual_powers_at_two_further_positions} at the new positions and the original estimates otherwise. The scalar mean is bounded by the ordered measure with all prime exponents at least $.09$. Its product with the retained pairing vanishes by \DLT{distribution_ranges_partition}, as in Lemma~\ref{lem:auxiliary_mixed_moments}.
\end{proof}
\begin{definition}[Extended ordinary sum]\label{def:extended_position_ordinary_sum}
Use Definitions~\ref{def:nested_cutoffs_exterior_coefficients} and~\ref{def:nested_cutoffs_modified_ordinary_sum} with the restricted lifts, base vector $S^\circ(.17999)$ and $D_m:=S^\circ(\eta_{m^+})-S^\circ(\eta_m)$. For $c\le K$ set $p_m:=c$ if $c+m>K$ and $p_m:=c-242+m$ otherwise.
\end{definition}
\begin{definition}[Extended comparison]\label{def:extended_position_comparison}
Use Definitions~\ref{def:two_further_positions}--\ref{def:extended_positions_restricted_divisors} and~\ref{def:extended_position_ordinary_sum} in \DHLdef{def:radial_adjustment_adjusted_trial}. Use the nodes in Lemma~\ref{lem:thirty_five_position_bound}. End \DHLdef{def:nested_cutoffs_row_factors} at $f_{242^+}:=z_i$. In the ordinary cost sum use all $35$ positions and replace $g_{\eta_m}(y)$ by $g_{\eta_m}(y)-1/600000$.
\end{definition}
\begin{lemma}[Thirty-five positions]\label{lem:thirty_five_position_bound}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:extended_position_comparison}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&1174&1854&1335&634&1673&1728&1583&2204\\
 b_k'&1412&1356&1350&1343&1344&1406&2964&2588\\
 c_k'&1459&1090&954&726&419&481&651&596\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1370&1346&1204&1017&990&995&984&997\\
 b_k'&2068&1798&1603&1430&1398&1400&1399&1404\\
 c_k'&479&500&523&512&556&628&695&757\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&986&1039&957&1137&988&1076&1031&1056\\
 b_k'&1407&1410&1413&1426&1405&1404&1400&1400\\
 c_k'&811&853&888&922&922&933&933&930\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1050&1085&1050&1064&1029&1126\\
 b_k'&1405&1400&1395&1399&1394&1394\\
 c_k'&931&934&938&925&921&920
\end{array}
\]
The multipliers are positive. Summing the modified differences gives $600000000000000q_{7000}=276092964459647$.

For $c\le K$ and a nonzero limiting entry of $D_m$ against $\tau_n$, Lemma~\ref{lem:extended_positions_restricted_mixed_entries} gives $K\ge r\ge c+\min(m,n)$. If $c+m>K$ then $n<m$ and $r-n\ge c$. Otherwise $r-n\ge c+m-242$ since $m,n\le242$. Thus the difference coefficient is constant on $k\ge r-n$ in every contributing entry. For the base lift a nonzero entry requires $r\ge c+n$ by the same lemma at $m=242$. This proves the support needed for the mean zero projection. Since $p_m$ increases weakly to $c$, the values $Q_m:=X_c^2/X_{p_m}$ increase weakly to $X_c$. Here indices below $e+1$ use the full interval sum. The orthogonal expansion and summation by parts of \DLT{nested_cutoffs_exterior_cost_and_support} now apply by Lemmas~\ref{lem:extended_positions_nested_ordinary_entries} and~\ref{lem:extended_positions_cost_of_restriction}.

The two reduced exterior limits preserve the prime identities in Lemma~\ref{lem:ordinary_lifts_exterior_entries} by restriction. For $W$ on $Y_{2,q}$ we have $k+j\le14386-q$, so the previous upper height in \DLT{five_prime_bilinear_range_for_selected_piece} still suffices. There is no correction piece on $W'$. The marked levels and charges of \DLT{five_prime_two_levels_on_one_exterior_sum} remain valid, and \DLT{five_prime_row_penalty_on_single_piece} gives the same row penalties. Finally use the nested interval projections of \DLT{nested_cutoffs_comparison_with_variable_coefficients} with Lemma~\ref{lem:extended_positions_short_entries}. The $35$ reciprocal norm bounds decrease to $1/2.019963>.414$, so the last increment down to $z_i$ is nonnegative. Minimizing with these increments proves the comparison.
\end{proof}
\begin{lemma}[Prime score with restricted divisors]\label{lem:restricted_divisor_prime_score}
For \DHLdef{def:extended_position_comparison} we have $10^{36}P\ge 996153684148470654620583761682991056$.
\end{lemma}
\begin{proof}
Use the directed rounding of Lemma~\ref{lem:radial_adjustment_prime_score_with_adjusted_heights}. In the $35$ summands of $J_i^*$ for a tested row use the successive differences $f_n-f_{n^+}$ divided by $X_{r-n}$. For the ordinary costs at $c\le K$ use the successive differences of $Q_m$ starting from zero, divided by $g_{\eta_m}(y)-1/600000$. At $c>K$ the ordinary cost vanishes. In the second correction family use widths $D_s-E_s$ equal to $95,55,38,0$ in exterior order. The first family remains confined to $U$ with width $41$.

With the exact sums of \DHLdef{def:exterior_partition_interval_sums}, round each term of $T_i$ down, each term of $J_i^*$ and of the ordinary cost up, and the combined correction cost up, all to $24$ decimal places. The lower $T_i$ are positive on used rows. Round the reward down to the same precision. At every degree the lower rewards are nonincreasing in short order and the upper costs are nondecreasing in exterior order. The $U$ cost still vanishes through $K$. Apply summation by parts to the lists of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds}, rounding the mass products in whole units as in Lemma~\ref{lem:radial_adjustment_prime_score_with_adjusted_heights}. The sums are
\[
\begin{array}{crcr}
 A&274387781259650759459746452980603798&U&6851029731802874540577889215742592\\
 B'&3514418927534154417255214256133214&V&92293840728913722291422097386882\\
 Z&65436618303263630274848461581556&W&110903940854274677033507115055478\\
 &&W'&743219980595767576303179730029
\end{array}
\]
Add the three rewards to $725241018076349135820786367592587469$ and subtract the four costs in Lemma~\ref{lem:thirty_five_position_bound}.
\end{proof}

\begin{definition}[Last position of a row]\label{def:shortened_projection_last_position_of_row}
For integers $r$ let $d(r)$ take the successive values $242,227,209,192,175$, changing at $7088,7155,7206,7245$, respectively, with the new value at each endpoint. Put $b(r):=r-d(r)$ and $b_n(r):=\max(r-n,b(r))$.
\end{definition}
\begin{definition}[Row cutoffs]\label{def:shortened_projection_row_cutoffs}
Use \DHLdef{def:extended_position_comparison} with the nodes of Lemma~\ref{lem:variable_last_position_comparison}. In $J_i^*$ replace $X_{r-n}$ by $X_{b_n(r)}$. For $c\le K$ take $p_m:=\min(c,b(c+m))$ if $c+m\le K$ and $p_m:=c$ otherwise. Recompute $a_m$ and $Q_m$ as in \DHLdef{def:nested_cutoffs_exterior_coefficients}.
\end{definition}
\begin{lemma}[Exterior support for shortened projections]\label{lem:exterior_support_for_shortened_projections}
On a tested row the limiting entry of $Y_k^*$ against $\tau_n$ is constant for $k\ge b_n(r)$. The ordinary cost bound of Lemma~\ref{lem:thirty_five_position_bound} holds with the new $Q_m$.
\end{lemma}
\begin{proof}
The function $b$ increases since $d$ is nonincreasing. Fix a piece with $c\le K$. A nonzero limiting entry against the base lift requires $r\ge c+n$ by Lemma~\ref{lem:extended_positions_restricted_mixed_entries} at $m=242$. Hence $b_n(r)\ge c$ in this case. A nonzero limiting entry against $D_m$ requires $r\ge c+\min(m,n)$ by the same lemma applied to both lifts. If $n<m$ then $b_n(r)\ge r-n\ge c$. Otherwise $c+m\le r\le K$ and
\[
 b_n(r)\ge b(r)\ge b(c+m)\ge p_m,
\]
where the first step follows from the maximum, the second from monotonicity and the third from the minimum in \DHLdef{def:shortened_projection_row_cutoffs}. Thus every contributing coefficient is constant on the required support.

For fixed $c$ the indices $p_m$ are nondecreasing with $p_{242}=c$ since $d\le242$. As $X$ is a nonincreasing tail sum, the $Q_m$ increase weakly from the initial zero to $X_c$. With $p_m\le c$, the coefficient of each squared difference norm subtracted in the integrated square is $2a_m X_c-a_m^2X_{p_m}=Q_m$. Thus the summation by parts in \DLT{nested_cutoffs_exterior_cost_and_support} with Lemmas~\ref{lem:extended_positions_nested_ordinary_entries} and~\ref{lem:extended_positions_cost_of_restriction} gives the sum of $(Q_m-Q_{m^-})/(g_{\eta_m}(y)-1/600000)$. Pieces with $c>K$ are absent.
\end{proof}
\begin{lemma}[Comparison with a variable last position]\label{lem:variable_last_position_comparison}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:shortened_projection_row_cutoffs}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&1147&1997&1326&596&1670&1745&1579&2220\\
 b_k'&1373&1292&1295&1297&1290&1373&2973&2540\\
 c_k'&1494&1044&943&703&423&482&648&586\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1361&1347&1205&1016&991&993&991&977\\
 b_k'&2046&1798&1604&1430&1399&1399&1400&1405\\
 c_k'&476&503&522&513&557&629&696&759\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&997&1018&1042&1071&1052&1083&1033&1101\\
 b_k'&1416&1423&1428&1421&1405&1405&1397&1395\\
 c_k'&817&862&896&918&924&930&936&926\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1019&1119&947&1133&1056&1009\\
 b_k'&1400&1394&1395&1393&1397&1392\\
 c_k'&925&930&934&922&928&920
\end{array}
\]
The multipliers are positive and summation gives $1500000000000000q_{7000}=694604986285993$.

In the proof of Lemma~\ref{lem:thirty_five_position_bound} keep the seven correction pieces and the short functions $t_i$ supported on $k\ge r$. On $A,B'$ project $t_i$ in measure $\omega$ onto the mean zero spaces supported on $k\ge b_n(r)$. Since $b_n(r)\le r$ and $\sum_k\omega_k t_i(k)=1$, the projection is
\[
 t_i-\mathbf1_{k\ge b_n(r)}/X_{b_n(r)}.
\]
Its squared norm is $V_n:=Y_i-1/X_{b_n(r)}$, with $Y_i:=\sum_k\omega_k t_i(k)^2$. The supports increase with $n$, so successive differences are orthogonal and have mean zero on the new support. Repeated supports give zero differences. Lemma~\ref{lem:exterior_support_for_shortened_projections} cancels the exterior entry in each such product. With $V_{1^-}:=0$ the square recovered on this row is at least
\[
 u_i^2\sum_n(f_n-z_i)(V_n-V_{n^-})
 =u_i^2\{(f_1-z_i)Y_i-J_i^*\},
\]
where the bound uses the projections of \DLT{nested_cutoffs_comparison_with_variable_coefficients} with Lemma~\ref{lem:extended_positions_short_entries}, and the equality follows by summation by parts with $f_{242^+}=z_i$. On $Z$ there is no projection term. The ordinary cost follows from Lemma~\ref{lem:exterior_support_for_shortened_projections}. Minimizing the remaining row penalty as in \DLT{five_prime_seven_pieces} proves the claim.
\end{proof}
\begin{lemma}[Score with shortened projections]\label{lem:score_with_shortened_projections}
For \DHLdef{def:shortened_projection_row_cutoffs} we have $10^{36}P\ge 996169057330482434173708169764216144$.
\end{lemma}
\begin{proof}
Use the exact interval sums and directed rounding of Lemma~\ref{lem:restricted_divisor_prime_score}. In all $35$ positions round $(f_n-f_{n^+})/X_{b_n(r)}$ up separately on each tested row. For $c\le K$ round each ordinary summand of Lemma~\ref{lem:exterior_support_for_shortened_projections} up separately. Retain $24$ decimal places in both operations. Keep the row limits and the correction widths unchanged.

The lower $T_i$ are positive on used rows. At each degree the rounded rewards decrease weakly in short order and the rounded costs increase weakly in exterior order. The $U$ charge is zero through $K$. With the masses of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds}, rounding each product to whole units as in Lemma~\ref{lem:radial_adjustment_prime_score_with_adjusted_heights} gives
\[
\begin{array}{crcr}
 A&274369187836436519847333269697919807&U&6817907201529174007238356769254960\\
 B'&3514992615971864683289036114309267&V&92255228082268054585612881057065\\
 Z&65474112146940675642584678910472&W&110709007339301897213621974884857\\
 &&W'&743873471282894305496694313989
\end{array}
\]
Add the three rewards to $725241018076349135820786367592587469$ and subtract the four costs in Lemma~\ref{lem:variable_last_position_comparison}.
\end{proof}

\begin{definition}[Reassigned positions]\label{def:reassigned_positions}
Keep the ordered tests, cuts, ceilings and lift cutoffs of Definitions~\ref{def:two_further_positions}--\ref{def:extended_positions_restricted_divisors}. For mixed entries and interval sums use positions
\[
\begin{gathered}
3,8,13,20,27,37,46,54,61,65,71,76,80,86,89,92,97,101,\\
103,106,112,117,121,125,131,136,141,146,151,156,176,193,210,227,243.
\end{gathered}
\]
\end{definition}
\begin{definition}[Parameters for mixed entries]\label{def:reassigned_positions_parameters_for_mixed_entries}
At position $p$ put $H_s:=(C_s+p)h$, $a:=.41956+4ph$, $\lambda:=1-2a$, $I:=.25010+3.5(H_U-.5)$ and $L_0:=1-a-I$. Take $w_*:=\eta_p-\lambda+.00001$. Use Definitions~\ref{def:distribution_ranges_subdivisions} and~\ref{def:distribution_ranges_extraction} with $n:=p$ and the limits of \DHLdef{def:extended_positions_exterior_limits}.
\end{definition}
\begin{lemma}[Distribution at the reassigned positions]\label{lem:distribution_at_reassigned_positions}
The bilinear, one-factor and three-factor estimates of Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} hold with \DHLdef{def:reassigned_positions_parameters_for_mixed_entries} at orders $3,2,1,1$ on $U,V,W,W'$, respectively.
\end{lemma}
\begin{proof}
Below $.49999$ keep the classical estimate. In each remaining range put $\epsilon:=10^{-6}$, $\sigma:=.5000001-a$ and use $H:=H_s$. At order one the maximum of $68\omega+14\delta$ and $54\omega+15\delta+5\sigma$ is below $.99912$. Use the direct order two estimate on $V$ through $p=37$ and on $U,V$ through $v=.501$. On these cells the maximum of $68\omega+14\delta$ and $56\omega+16\delta+4\sigma$ is below $.99023$. These checks use each listed $p$ and the endpoints $.49999,.5,.501,H$ in the corresponding ranges. As in Lemma~\ref{lem:extended_positions_additional_bilinear_ranges}, the order three density may be lowered to order two.

On the remaining $U,V$ cells use the divisors of \DLT{distribution_ranges_bilinear_range}. Take $v=.501,H$, $\theta=v\pm\epsilon$, $e'=\rho=\delta+\epsilon$ for upper bounds and $h_0:=2\theta-1+e'$. For $U$ bound $\xi$ by $2(\delta+\epsilon)$ and take $\gamma=a-10^{-7}$. For $V$ split $[a-10^{-7},1/2]$ at $1-v-.00001$ and use $1-\theta-\gamma$ and $1-2\gamma+e'$, respectively, at both ends of the two intervals. For the exponents
\[
 4h_0-2\gamma+.5+(3\xi+\rho)/2,\qquad
 10h_0-5\gamma+1.5+2.5(\xi+\rho)
\]
the upper bounds in millionths are $(-99984,-13)$ on $U$ and $(-79439,-9613)$ on $V$. Each expression is affine on each piece. For instance, the second expression on $U$ at $v=H_U$, $\theta=v+\epsilon$ is $20H_U-8.5-5a+.0007555=-.00001325$. The endpoints also give $2h_0+\delta+\epsilon<\gamma$, $\theta+e'<2\gamma$ and $2\theta-\gamma+e'<.69$. We have $2h_0>e'$ since $\theta\ge.501-\epsilon$. \DLT{divisor_incidence_two_divisors} gives the bilinear estimate.

For the smooth factor the excess of $.25+7\omega+2\delta$ over $I$ is at most $-.000011$. The remaining cases of \DLT{distribution_ranges_one_smooth_variable} apply since $a<.455$ and $H_U\le.5386318359375$. For three factors take the same subdivision endpoints, $\theta=v\pm\epsilon$, $s=s_0-\delta,s_0$ and $w=0,w_*$. Insert $u:=\theta-s$, $l:=u-s$, $k:=1-\theta-s-w$ into the maxima of \DLT{distribution_ranges_power_savings}. For each of $z=0,2w-s$ take each member of $\mathcal D_6$ on $U$ or $\mathcal D_4$ elsewhere. Maximizing over the positions and rounding up in millionths gives
\[
\begin{array}{c|rrrr}
 &U&V&W&W'\\ \hline
 \text{central}&-5840&-17236&-22439&-55555\\
 \text{moving}&-87&-5087&-8556&-29544
\end{array}
\]
The endpoints suffice by affinity and give $k>.079$ and $u-6w/7>.127$ on $U$, with $k>.082$ elsewhere. The extraction and divisor summations therefore apply as in \DLT{distribution_ranges_three_smooth_variables}.
\end{proof}
\begin{lemma}[Larger shifts in the mixed entries]\label{lem:reassigned_positions_larger_shifts_in_mixed_entries}
With \DHLdef{def:reassigned_positions}, on a tested row of shifted degree $r$ the entry $\langle\tau_n,S^\circ(\eta_m)\rangle$ tends to zero if $r+j\le C_s+\min(m,n)$.
\end{lemma}
\begin{proof}
Set $p:=\min(m,n)$ and use \DHLdef{def:reassigned_positions_parameters_for_mixed_entries} at $p$. Denote the original rough and balanced cutoffs at each reassigned position by $b_p,u_p$. For the first thirty positions keep $t_p,c_p,l_p$ from Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}, so $l_p=\eta_p$. For the last five take $t_p$ successively equal to $.17,.17,.16,.16,.16$. Substitution at the $35$ positions gives the following lower bounds in millionths.
\[
\begin{array}{c|rrrrr}
 &\lambda-b_p&u_p-a&L_0-t_p&2b_p-\eta_p&\eta_p-t_p\\ \hline
 &5&2&7&10&19990
\end{array}
\]
For the first thirty, $\min(2L_0,3\lambda)-c_p\ge.000015$. For instance at $112$ one has $\lambda-b_p=.000005$ and $3\lambda-c_p=.000015$. Also $2L_0-.29>.030$, $1-3a/2-.29>.027$ and $2\lambda-t_p>.021$ throughout.

Use the restricted expansion in Lemma~\ref{lem:extended_positions_restricted_mixed_entries}. Its two labels have total exponent at most $.29$ when both occur. The rough cutoff $b_p$ still selects primes exactly on the label range above $.17999$ since $b_p\le.16$ and $\eta_m\le\eta_p<2b_p$. All small parts have exponent below $\lambda$. Lemma~\ref{lem:extended_positions_rough_factors} applies since the new heights remain below $.539$ and the actual tests have not changed.

In the absence of a balanced group and a smooth factor of size at least $I$, the small addition argument in Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} gives at least three large parts. For three, each exceeds $\lambda+w$ with $w$ the remainder. A marked one is at most $\eta_p$. Without a marked one all three blocks are used and the smallest has size at most $\eta_p$, by the decrease of $\eta_n,t_n$ and Lemma~\ref{lem:extended_shifts_support_of_pair_correction}. Thus $w<w_*$. For four, a triangle forces three unmarked parts above $2\lambda$, whereas a star forces the smallest block above $L_0$ and the largest above $2L_0$. For five the middle block exceeds $2\lambda$ and the largest exceeds $3\lambda$ by the same pair argument in Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives}. These are impossible. Indeed, the first branch in \DHLdef{def:factorization_weights_two_and_three_blocks} has smallest size below $\eta_n$ and largest below $c_n$, whose upper bound $\min(2L_0,3\lambda)$ decreases with position. In the other branch and the late pairs the smallest is below $t_n\le t_p$ and the middle below $2b_n<2\lambda$. At most three unmarked and two marked parts can be large.

Removed products split at $u_n\ge u_p\ge a$. On $A$ apply \DLT{distribution_ranges_density_from_two_lists} as in Lemma~\ref{lem:extended_positions_restricted_mixed_entries} for $W'$ above $.49999$. For $B'$ against $U$ use the $V$ height and against $V,W$ the $W$ height by \DLT{distribution_ranges_other_rows}, since $14664-182=14482$ and $14482-182<14386$. Against $W'$ we have $13775-182+243=13836<13837$. Apply \DLT{distribution_at_reassigned_positions} to these alternatives and to the removed products. The primitive mean vanishes by \DLT{distribution_ranges_partition} as in Lemma~\ref{lem:extended_positions_restricted_mixed_entries}.
\end{proof}
\begin{definition}[Revised cutoffs]\label{def:reassigned_positions_cutoffs}
Use Definitions~\ref{def:shortened_projection_last_position_of_row} and~\ref{def:shortened_projection_row_cutoffs} with \DHLdef{def:reassigned_positions} and the nodes of Lemma~\ref{lem:reassigned_positions_comparison_after_reassignment}. Start with $d(r):=243$. At $7086$, $7150$, $7202$ and $7240$ reset it to $227$, $210$, $193$ and $176$, respectively. Use $f_3$ as the first reciprocal and set $f_{243^+}:=z_i$.
\end{definition}
\begin{lemma}[Comparison after reassignment]\label{lem:reassigned_positions_comparison_after_reassignment}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:reassigned_positions_cutoffs}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&1126&2109&1298&553&1718&1708&1599&2200\\
 b_k'&1272&1128&1158&1183&1155&1286&2966&2553\\
 c_k'&1567&1011&920&705&418&484&647&587\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1364&1348&1203&1016&990&991&990&974\\
 b_k'&2046&1802&1600&1428&1397&1397&1397&1402\\
 c_k'&476&502&522&511&556&628&695&757\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&996&1018&1042&1070&1054&1077&1043&1084\\
 b_k'&1413&1421&1424&1416&1403&1399&1391&1389\\
 c_k'&816&861&894&914&920&927&931&922\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1026&1110&949&1243&792&1011\\
 b_k'&1391&1387&1386&1386&1380&1383\\
 c_k'&921&926&927&918&913&911
\end{array}
\]
The prices satisfy $3000000000000000q_{7000}=1387975689954353$.

The short vectors, including their pairwise products, are unchanged, so Lemma~\ref{lem:extended_positions_short_entries} applies. In Lemma~\ref{lem:exterior_support_for_shortened_projections} use Lemma~\ref{lem:reassigned_positions_larger_shifts_in_mixed_entries} at $m=243$ for the base and at $m,m^+$ for the difference. A nonzero difference entry requires $r\ge c+\min(m,n)$. Thus $b_n(r)\ge p_m$ by monotonicity of $b$ when $m\le n$ and by $r-n\ge c$ otherwise. Also $p_{243}=c$ as $d(r)\le243$, so the cost calculation is unchanged in form. The projection differences of Lemma~\ref{lem:variable_last_position_comparison} now begin at $3$ and end at $243$. The seven corrections involve no reassigned test and keep their original prime ranges. This proves the comparison.
\end{proof}
\begin{lemma}[Score at the reassigned positions]\label{lem:score_at_reassigned_positions}
For \DHLdef{def:reassigned_positions_cutoffs} we have $10^{36}P\ge 996209496218699627365841198909817503$.
\end{lemma}
\begin{proof}
Use the $35$ new positions in both $b_n(r)$ and $p_m$ of \DHLdef{def:shortened_projection_row_cutoffs}. In order use $\eta_m=l_m$ on the first thirty tests with their original cuts and $\eta_m=2b_m-.00001$ on the last five. Form the exact interval sums of \DHLdef{def:exterior_partition_interval_sums}. Apply the directed rounding of Lemma~\ref{lem:score_with_shortened_projections} with each term of $T_i$ rounded down and each term of $J_i^*$ rounded up. The lower $T_i$ are positive on used rows. Round the ordinary terms separately up and the combined correction up, all at $24$ decimal places.

The rounded rewards decrease weakly in short order and the rounded costs increase weakly in exterior order at every degree. The $U$ cost vanishes through $K$. For the mass differences of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds}, rounding reward products down and charge products up to whole units gives
\[
\begin{array}{crcr}
 A&274397826210337403848605685050659963&U&6807299177831701440908978654300874\\
 B'&3515951623366162596948363975889808&V&92157244536655942271781068607795\\
 Z&65462550852159870326297583927143&W&110562081164439028468476080838360\\
 &&W'&743738672438359176279489499851
\end{array}
\]
Add the three rewards to $725241018076349135820786367592587469$ and subtract the four costs in Lemma~\ref{lem:reassigned_positions_comparison_after_reassignment}.
\end{proof}

\begin{definition}[Additional short pieces]\label{def:additional_short_pieces}
Use \DHLdef{def:radial_adjustment_adjusted_profile}. Denote the old $A$ by $A_0$. For $e<i\le J$ take $A_1$ in grade one passing $J_{1.58}(.059)$ with $n(.059)\le1$ and $n(.1273)=0$. Use $A:=A_0\cup A_1$ with offset zero. On the rest take $B',Z$ in the order of \DHLdef{def:distribution_ranges_short_classes}.
\end{definition}
\begin{definition}[Exterior restriction]\label{def:additional_short_pieces_exterior_restriction}
Keep $U$. On the remainder use the $V$ test of \DHLdef{def:distribution_ranges_exterior_classes}, requiring also $n(.0818)\le1$ in grade one. Split the rest as in \DHLdef{def:distribution_ranges_remaining_classes}. In \DHLdef{def:extended_positions_exterior_limits} put $C_{W'}:=D_{W'}:=E_{W'}:=13594$.
\end{definition}
\begin{definition}[Comparison with the additional pieces]\label{def:additional_short_piece_comparison}
Use \DHLdef{def:reassigned_positions_cutoffs} with Definitions~\ref{def:additional_short_pieces} and~\ref{def:additional_short_pieces_exterior_restriction} and the prices of \DLT{short_piece_grade_one_comparison}. Keep the short and exterior degree ranges and all row limits of \DHLdef{def:separate_limits_pieces}.
\end{definition}
\begin{definition}[Heights for $A_1,U$]\label{def:additional_short_pieces_heights}
Take $H:=H_U$ and $a$ as in \DHLdef{def:reassigned_positions_parameters_for_mixed_entries} at every position. Also use $H:=\max(14528,c-t)h$ and $a:=\max(.4,a_l-4th)$ for integers $0\le t\le136$, with $(c,a_l):=(14664,.41959),(14623,.41365)$ in turn.
\end{definition}
\begin{lemma}[Removal of the large primes]\label{lem:additional_short_pieces_removal_of_large_primes}
For $A_1,U$ with degree sum at most $H/h$ we have $D(2,H)$. Removing the primes above $x^{.059}$ gives order three at the same width.
\end{lemma}
\begin{proof}
Write $Q$ for the squarefree modulus and $F$ for its product of primes above $x^{.059}$. Use $Y:=x^{H-v+.0000402}$ with $v$ as in \DHLdef{def:mixed_comparison_density_condition}. For a pivot prime $p>Y$ of exponent $\lambda\le.059$, the two size tests put at least $1.58\lambda$ and $1.42\lambda$ strictly below the pivot on the respective lists. As in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}, the inclusive physical tails count even repeated factors. Hence $p^3\le YQ_{<p}$. Removing $F$ preserves every smaller prime at this pivot. Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives $Q/F\in D_3(Y)$.

The inequality $y\ge\lambda$ puts at most one factor from $A_1$ in $F$, of exponent at most $.1273$. On $U$ there are at most two. Their exponents in decreasing order are bounded by $(.0985,.0818)$ or $(.1303,.074)$ by \DHLdef{def:mixed_comparison_exterior_classes}. Thus $\log_x F\le.3316$, the two largest exponents sum to at most $.2606$ and the third is at most $.0818$. For a pivot above $.059$ with at most two primes in its inclusive tail, the tail exponent plus $2\lambda$ is at most $4(.1303)=.5212$. For three it is at most $.3316+2(.0818)$. Both are below $14528h=.5249375$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} at order two.
\end{proof}
\begin{lemma}[Bilinear estimate after removal]\label{lem:additional_short_piece_bilinear_bound}
For the pairs of \DLT{additional_short_pieces_removal_of_large_primes}, the bilinear estimate of \DLT{distribution_ranges_bilinear_range} holds for $a-10^{-7}\le\gamma\le1/2$ at all heights of \DHLdef{def:additional_short_pieces_heights}.
\end{lemma}
\begin{proof}
Keep the classical range of \DLT{distribution_ranges_bilinear_range}. In \DHLdef{def:distribution_ranges_subdivisions} include $.5165$ as a subdivision point. Set $\epsilon:=10^{-6}$ and $\sigma:=.5000001-a$. Through $v=.5165$ the direct order two test applies by \DLT{additional_short_pieces_removal_of_large_primes}. Indeed the maximum of $68\omega+14\delta$ and $56\omega+16\delta+4\sigma$ is at most $.9980974$ by substitution at $.49999,.5,.5165$ for each height.

Above this point take $\theta:=\log_x Q$, $|\theta-v|\le\epsilon$. Split $Q/F=r_0q$ with both factors singly dense at width $x^\delta$, using target $\gamma-\epsilon-\log_x F$ in exponent units for $r_0$. This is positive since $\log_x F\le.3316$, and at most $\log_x(Q/F)$ since $\theta>.51649$. Put $r:=Fr_0$, $e':=\gamma-\log_x r$ and $h_0:=2\theta-1+e'$. We have $\epsilon\le e'\le\delta+\epsilon$ and $2h_0>e'$.

Let $T:=\gamma-2h_0-\epsilon$. If $\log_x F\le T$, include all of $F$ in $d\mid r$ and fill from $r_0$ up to target $T$. Otherwise $F$ has three factors since $T>.3000$. Include its two largest primes and fill from $r_0$ up to target $\min(T,\gamma-e'-z)$, where $z$ is the third exponent. Both arguments exceed $.3000$. In each case subtract the included exponent before using single density. The residual target lies between zero and $\log_x r_0$. Taking $z:=0$ in the first case, we obtain
\[
 \epsilon\le\rho:=\gamma-2h_0-\log_x d\le\delta+\max(\epsilon,z+e'-2h_0).
\]
In each dyadic block of $r,q$ freeze the sizes in the targets up to $O(1/\log x)$ as in \DLT{distribution_ranges_bilinear_range}. The large part $F$ is determined by $r$, so a single $d$ works per $r$. Choose both divisors of $q$ at target $h_0/2+\delta+\epsilon$, using $q$ itself if smaller. For $\xi:=\log_x(v_*w_*)-h_0$ we get $\epsilon\le\xi\le2(\delta+\epsilon)$ up to the same error, since the whole choice gives $1-2\gamma+e'$.

For each $(H,a)$ evaluate at $v=.5165,H$, $\theta=v\pm\epsilon$, $e'=\epsilon,\delta+\epsilon$ and $\gamma=a-10^{-7},1/2$. Use $z=.0818$ in the upper bound for $\rho$ and take the upper bound for $\xi$. For upper bounds the expressions are maxima of affine functions. For lower bounds use their negatives. Interpolating between the listed endpoints therefore suffices. The resulting bounds are
\[
\begin{aligned}
 \min(T,\gamma-e'-.0818)&>.30006,\\
 \theta+e'-2\gamma&<-.275,\qquad 2\theta-\gamma+e'<.65,\\
 4h_0-2\gamma+.5+(3\xi+\rho)/2&\le-.0999843,\\
 10h_0-5\gamma+1.5+2.5(\xi+\rho)&\le-.00001325.
\end{aligned}
\]
The last two bounds are for the exponents before dyadic errors. The first two savings in \DHLdef{def:divisor_incidence_scale_conditions} are $\xi,\rho$, and the last two exponents are bounded as in \DLT{distribution_ranges_bilinear_range}. These strict margins permit dyadic subdivision of all divisor sizes. Apply \DLT{divisor_incidence_two_divisors}.
\end{proof}
\begin{lemma}[Three factors after removal]\label{lem:additional_short_pieces_three_factors_after_removal}
The one- and three-factor estimates hold on $A_1,U$ at zero and at every mixed position.
\end{lemma}
\begin{proof}
At zero use $H:=14664h$ and $a:=.41959$. Elsewhere use \DHLdef{def:reassigned_positions_parameters_for_mixed_entries}. The one-factor proof in \DLT{distribution_ranges_one_smooth_variable} uses only single density through exponent $1/2$, the bilinear estimate on the complement through $.54$ and then direct counting. Lemmas~\ref{lem:additional_short_pieces_removal_of_large_primes} and~\ref{lem:additional_short_piece_bilinear_bound} supply these inputs, with the smooth threshold checked in Lemmas~\ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_at_reassigned_positions}.

For the first extraction of \DLT{distribution_ranges_three_smooth_variables}, put the largest two primes of $F$ in the extracted factor, using all of $F$ if there are fewer. Let $f$ be their combined exponent and $z$ the remaining exponent, zero if absent. Then $f\le.2606<s_0$ and $s_0+z\le.271869+.0818<.49999$. Use order three on $Q/F$ at target $s_0-f$ in exponent units, leaving a doubly dense complement $m$. The extracted factor has exponent $s\in[s_0-\delta,s_0]$.

If a prime remains, insert it into $m$. In fact
\[
 3z\le3(.0818)<14664h-.271869\le\theta+\delta-s,
\]
where the first step uses the third prime bound, the second is arithmetic and the third uses $\theta\ge v-10^{-6}$ and $s\le s_0$. Thus $2z\le\delta+\log_x m$. The insertion step in the proof of Lemma~\ref{lem:rescaled_factors_insertion_at_any} preserves order two. This gives the full second extraction at $M^{6/7}$ before deleting the frequency factors. All powers in \DLT{distribution_ranges_three_smooth_variables} now have the original ranges, so Lemmas~\ref{lem:distribution_ranges_power_savings} and~\ref{lem:distribution_at_reassigned_positions} give the required savings.
\end{proof}
\begin{lemma}[Prime and signed entries for $A_1,U$]\label{lem:additional_short_pieces_prime_and_signed_entries}
The three vanishing ranges of Lemma~\ref{lem:ordinary_lifts_exterior_entries} and the restriction of \DLT{five_prime_restriction_on_largest_pair} hold for $A_1,U$ with offset zero.
\end{lemma}
\begin{proof}
The cuts in Definitions~\ref{def:additional_short_pieces} and~\ref{def:additional_short_pieces_exterior_restriction} have null boundaries by Lemma~\ref{lem:mixed_comparison_splitting_lists}. The exterior is disjoint from the rows, so the primitive main terms vanish by \DLT{distribution_ranges_partition}. For $p-b_1$ use the expansion in Lemma~\ref{lem:ordinary_lifts_signed_estimate} with Lemmas~\ref{lem:additional_short_piece_bilinear_bound} and~\ref{lem:additional_short_pieces_three_factors_after_removal} at $14664h$. This keeps the remainder below $.129395$ in the three-factor case.

In passing to $p-b_2$ group the two largest primes of the difference against the other three. Their sum of exponents lies between $.41365$ and $.41959$ up to boundary errors. \DLT{additional_short_piece_bilinear_bound} at $14623h$ applies with the auxiliary estimate and boundary treatment of Lemmas~\ref{lem:ordinary_lifts_signed_estimate} and~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}. For the prime entry through $14528h$ do the same with $b_2$ down to $.4-o(1)$, since the two largest exponents sum to at least two fifths of the total.

On each piece of \DHLdef{def:five_prime_six_intervals} take $t:=q+v$ in the notation of \DHLdef{def:five_prime_pair_cutoff_on_row}. The degree sum is at most $c-t$ and the smaller cutoff is $\max(.4,a_l-4th)$. At $t\ge136$ both parameters of \DHLdef{def:additional_short_pieces_heights} have reached their terminal values. \DLT{additional_short_piece_bilinear_bound} therefore permits the same grouping for the difference in \DLT{five_prime_restriction_on_largest_pair}.
\end{proof}
\begin{lemma}[Other entries for the new classes]\label{lem:additional_short_pieces_other_entries_for_classes}
Lemmas~\ref{lem:separate_limits_short_ranges}, \ref{lem:ordinary_lifts_exterior_entries}, \ref{lem:five_prime_restriction_on_largest_pair} and~\ref{lem:reassigned_positions_larger_shifts_in_mixed_entries} hold for \DHLdef{def:additional_short_piece_comparison}.
\end{lemma}
\begin{proof}
The overlap $J<j\le K$ is unchanged since $A_1$ stops at $J$. In a short pair involving $A_1$ the degree sum is at most $J+K=14348$. Its size tests suffice for order one through $.059$. At larger pivots use $Kh+2(.1273)<.51844$ for the inclusive tail plus pivot when $A_1$ contributes and $Kh+.1705$ otherwise. This gives the short range by Lemma~\ref{lem:rescaled_factors_insertion_at_any}. Thus the short prime and correction calculations in \DLT{separate_limits_short_ranges} and the moment calculation in Lemma~\ref{lem:extended_positions_short_entries} apply. The two grades have disjoint diagonals, so their limits add.

For $A_1,V$ use order two at $H\ge.52131$ when the degree sum is at most $H/h$. The two size tests suffice through $.059$. At a higher pivot $\lambda\le.0818$ the inclusive tail plus $2\lambda$ is at most $.1273+.2255+2(.0818)=.5164$. Above $.0818$, grade zero on $V$ contributes at most two factors since $3(.0818)>.2255$. With both sides present the bound is $.1273+4(.0985)=.5213$. In grade one the new count test leaves at most one factor on $V$, giving $4(.1303)=.5212$. With only one side present use $\max(3(.1273),.2255+2(.1303))$. For $A_1,W$ use order one at $H\ge.51844$. Above $.059$ the corresponding bounds are $.2578+2(.1273)$ and $.296+.1705$. These estimates give the required densities by Lemma~\ref{lem:rescaled_factors_insertion_at_any}.

For $V$ use $.52131$ for primes and $.52328$ for $p-b_2$. For $W$ use $.51844$ and $.521001$, respectively. Lemmas~\ref{lem:mixed_distribution_prime_and_signed_estimates}, \ref{lem:mixed_distribution_bilinear_estimates} and~\ref{lem:five_prime_bilinear_range_for_selected_piece} give the entries as in Lemmas~\ref{lem:ordinary_lifts_exterior_entries} and~\ref{lem:five_prime_restriction_on_largest_pair}. The restriction on $V$ transfers rejected pieces to $W$ since $.2255<.2578$. They meet every $W$ hypothesis. For $W'$ even $13594+243=13837$ lies in the classical range.

Use \DLT{additional_short_pieces_prime_and_signed_entries} on $A_1,U$. For the mixed entries of that pair apply Lemmas~\ref{lem:additional_short_piece_bilinear_bound} and~\ref{lem:additional_short_pieces_three_factors_after_removal} at $p:=\min(m,n)$. At the other heights the densities just proved suffice for \DLT{distribution_at_reassigned_positions}. The rough expansions, alternatives and primitive means in Lemma~\ref{lem:reassigned_positions_larger_shifts_in_mixed_entries} are unchanged. All other row classes are restrictions of their former classes.
\end{proof}
\begin{lemma}[Ordinary products with the new pieces]\label{lem:additional_short_piece_ordinary_products}
Lemmas~\ref{lem:ordinary_levels_pairs} and~\ref{lem:ordinary_levels_remaining_pairs} hold for the ordinary products of \DHLdef{def:additional_short_piece_comparison}.
\end{lemma}
\begin{proof}
Use their small modulus and direct decay estimates. For $A_1,U$ use the $B',U$ argument with the same level at the same degree. The single density comes from $U$, whose ordinary degree is still at least $7415$. For $T\ge.52131$ the proof of \DLT{additional_short_pieces_removal_of_large_primes} gives order two with height $T$ since the large pivot bound is at most $.5212$. At lower $T$ keep the single density calculation of Lemma~\ref{lem:ordinary_levels_pairs}.

Against $V,W$ use $g:=\max(.000041,.518401-T)$. For a pivot through $.059$ use the $A_1$ size tests. Above that threshold the tail plus pivot is at most $\max(.2578+2(.1273),.296+.1705)$. This is within the allowance of Lemma~\ref{lem:ordinary_levels_remaining_pairs}. Its smooth and completion bounds hold since $z_A=z_{B'}$ and $z_A+1.5t\le.7408875$ by intersecting the two level bounds. The direct argument for $W'$ uses only the levels and degree bounds of Lemma~\ref{lem:ordinary_levels_remaining_pairs}.

With $Z$ the degree sum is at most $J+6489<13837$. With $A$ or $B'$ use $g:=.000041$. Above $.059$ against $A$ the tail plus pivot is at most $3(.1273)$. Against $B'$ use $.1273+Jh+.0663$ through $.0663$ and $3(.1303)$ above it. All three bounds are below $.499995$. The short calculation of Lemma~\ref{lem:ordinary_levels_remaining_pairs} applies. Pieces transferred from $V$ to $W$ have the same ordinary level and meet the same tail requirement.
\end{proof}
\begin{lemma}[Comparison with grade one on short rows]\label{lem:short_piece_grade_one_comparison}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:additional_short_piece_comparison}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&844&730&744&685&1446&1157&1183&1724\\
 b_k'&1202&1033&1104&1144&1105&1245&2372&2257\\
 c_k'&2341&568&783&800&372&401&549&519\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1239&1275&1187&1014&989&993&988&979\\
 b_k'&1874&1710&1581&1418&1387&1388&1385&1389\\
 c_k'&443&482&515&508&550&624&690&749\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&992&1017&1039&1066&1057&1116&925&1097\\
 b_k'&1398&1404&1405&1398&1377&1383&1379&1382\\
 c_k'&805&848&880&896&906&918&913&933\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1018&1098&956&1239&779&1003\\
 b_k'&1392&1384&1390&1400&1384&1383\\
 c_k'&921&920&921&916&913&911
\end{array}
\]
The prices satisfy $1500000000000000q_{7000}=690279604149451$.

At each degree sum over disjoint pieces in \DLT{additional_short_pieces_other_entries_for_classes}. Thus the prime diagonal and the short norm bounds in Lemma~\ref{lem:extended_positions_short_entries} use the total mass. For the ordinary errors in Lemma~\ref{lem:ordinary_level_comparison}, apply \DLT{additional_short_piece_ordinary_products}.

For the projection support in Lemma~\ref{lem:exterior_support_for_shortened_projections}, use the inequalities in $r,c,m,n$ of Lemma~\ref{lem:reassigned_positions_comparison_after_reassignment} with the new $C_s$. The last position still gives $p_{243}=c$.

The pieces of \DHLdef{def:five_prime_six_intervals} contain no $W'$. Their marked estimates in \DLT{five_prime_two_levels_on_one_exterior_sum} use the same $U$ and the same lower degrees and tail bounds elsewhere. \DLT{additional_short_pieces_prime_and_signed_entries} and the other entries of \DLT{additional_short_pieces_other_entries_for_classes} give the restricted pairings and intersections for \DLT{five_prime_row_penalty_on_single_piece}. The penalty is therefore unchanged in form, including the factor $.586$. Apply the minimization of \DLT{five_prime_seven_pieces}.
\end{proof}
\begin{definition}[Additional mass endpoints]\label{def:additional_short_piece_mass_endpoints}
Put $p_c(j):=D(jh/c)$. Let $h_i^*$ be the lower endpoint of $D_{i,1}(p_{.1273})-D_{i,1}(p_{.0985})$ in \DHLdef{def:mixed_evaluation_retained_product}. Write $R_i(f)$ for the upper integer of \DHLdef{def:distribution_profile_bivariate_charge} with $a:=.0985$ and $f:=.059,.0818$ in turn.
\end{definition}
\begin{lemma}[Cumulative masses after the change of classes]\label{lem:short_piece_cumulative_masses}
The revised floors in the proof give the cumulative bounds of \DLT{separate_limit_evaluation_partial_sums} in units of $10^{-36}$.
\end{lemma}
\begin{proof}
The cap on $A_1$ gives $h_i^*$ by \DLT{prime_profile_cell_measure}, since both terms use the same grade-one erased heights. To fail either count test in grade one there must be a prime above $.0985$ and a distinct prime above $f$. Here the thresholds refer to $y$. For different coordinates the linear terms of \DHLdef{def:distribution_profile_bivariate_charge} suffice. In one coordinate the ordered pair bound of \DLT{profile_evaluation_grade_one_count} applies with
\[
 r:=\min((jh-.0985-f)_+^2/(2\cdot.0985 f),s_{.0985}s_f).
\]
Indeed the translated triangle and the rectangular integral there require only $0<f<.0985<c_1$. Thus $R_i(f)$ suffices, also when a coordinate contains further large primes.

Use Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} with the additional cap $.1273$ in the recurrence of \DLT{degree_masses_mass_and_budget}. At each new mixed node the input is below $1.04$ since both single increments are at most $.01$ and $s_{.0985}s_f<1$. The absolute multipliers sum to at most $40000$ in each added difference. Each added central numerator has absolute value below $2I_0'$ by integer comparison. Thus the same error bound of Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with $I>.63$ gives \DHLdef{def:mixed_widths_directed_endpoints} after differencing.

For $e<i\le J$ subtract from $h_i^*$ the nine grade-one charges of \DHLdef{def:profile_evaluation_size_charges} at $J_{1.58}(.059)$ and $R_i(.059)$. Take the positive part and use zero beyond $J$. The starting integers, count charges and resulting floors sum respectively to
\[
\begin{gathered}
 2937354985688758596497403188486792,\qquad 2685922420438912292691324887850,\\
 1787319508204196530047714996405395.
\end{gathered}
\]
In the grade-one $V$ floor subtract also $R_j(.0818)$ before taking the positive part. This charge sums to $272063861541509510613032600570$ over $J<j\le N$. Use the grade-wise maxima of \DHLdef{def:mixed_evaluation_cumulative_floors} with the original individual $B'$ and $U$ floors. Each maximum bounds the union below even when the tests overlap. The first two cumulative lower sums in short and exterior order are
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&290148153778168111370055757800784710&292949491938162065800357594759306015\\
 U,V&19238328286542075558733707826010493&19263592635063226202115727213993438
\end{array}
\]
As in \DLT{separate_limit_evaluation_partial_sums} the exterior sums precede removal of $A_0$ on the overlap. The separate upper sum for $W'$ remains $511057539767072172163395$.
\end{proof}
\begin{lemma}[Prime score with grade one]\label{lem:additional_short_pieces_prime_score_with_grade_one}
For \DHLdef{def:additional_short_piece_comparison} the prime score satisfies
\[
 10^{36}P\ge 996517441522271277964636794366924912.
\]
\end{lemma}
\begin{proof}
Take the exact interval sums of \DHLdef{def:exterior_partition_interval_sums} with the nodes of \DLT{short_piece_grade_one_comparison}. Use the $35$ positions and the rounding of Lemma~\ref{lem:score_at_reassigned_positions}. At $24$ decimal places round the terms of $T_i$ down and those of $J_i^*$ up. Round each ordinary cost summand and the combined correction up separately. The lower $T_i$ are positive on all used rows. At each degree the rounded rewards decrease weakly in short order and the costs increase weakly in exterior order. The $U$ charge vanishes through $K$.

Use successive differences of the floors of \DLT{short_piece_cumulative_masses}, completing the short mass with $l_i$ and the exterior mass with $u_j$ as in \DLT{profile_evaluation_cumulative_bounds}. Charge $W'$ separately. Rounding each product down for rewards and up for costs to whole units gives
\[
\begin{array}{crcr}
 A&275967244757358308045262354577513566&U&6776434975157770806521052191370952\\
 B'&2233095737890160824566810278982007&V&85303777488271142065340937018169\\
 Z&65405743504384535785016477093678&W&127021349592049746452008394793649\\
 &&W'&562690592619566725353036069038
\end{array}
\]
In \DLT{short_piece_grade_one_comparison} add the three rewards to the early sum $725241018076349135820786367592587469$ of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} and subtract the four costs.
\end{proof}

\subsection{Cancellation over placements of marked factors}\label{subsec:marked_placements}
\begin{definition}[Positions]\label{def:marked_placements_positions}
Extend \DHLdef{def:distribution_ranges_tests} by $227,244$. Use $u_n,b_n$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} through $155$ and \DHLdef{def:six_further_shifts} thereafter. Set $\eta_n:=l_n$ through $155$ and $\eta_n:=2b_n-.00001$ thereafter. Put $\ell_n:=\lfloor2000\eta_n\rfloor/2000$.
\end{definition}
\begin{definition}[Parameters]\label{def:marked_placements_parameters}
Use the exterior indices in \DHLdef{def:extended_positions_exterior_limits}. At position $n$ write $a_n,\lambda_n,I_n$ for $a,\lambda_0,I_0$ in \DHLdef{def:distribution_ranges_sizes} and $L_n:=1-a_n-I_n$. Suppress the index when fixed.
\end{definition}
\begin{definition}[Coefficients]\label{def:marked_placements_coefficients}
Write $[x]:=\lfloor200x\rfloor$. In $A_{36\mathrm c}$ read $(n,d,r,s,v)$ as the value $10^{-5}v$ of $k_n(r),f_n(r),g_n(r,s)$ for $d=1,2,3$, respectively. Take unlisted values to be zero, with $k_n(r)=0$ if $r+1>200\ell_n$.
\end{definition}
\begin{definition}[Three block sizes]\label{def:marked_placements_three_block_sizes}
For $x\le y\le z$ put $r:=[x]$, $s:=[y]$, $x_0:=r/200$, $y_0:=s/200$, $x_1:=x_0+.005$, $y_1:=y_0+.005$, $z_i:=1-x_{1-i}-y_{1-i}$. Write $C$ for $z_0<u_n$ and $D$ for $z_1>1-u_n$.
\end{definition}
\begin{definition}[Star condition]\label{def:marked_placements_star_condition}
Let $S$ mean $2I>2-3a$, $x_1>L$ and either of the following. On $D$ require $y_0<I-\lambda$. On $C$ require either $y_1>2L$, $z_1>x_0+\lambda$ or $z_1>2L$, $y_1>x_0+\lambda$.
\end{definition}
\begin{definition}[Five parts]\label{def:marked_placements_five_parts}
Let $F$ mean $3\lambda<a$, $2x_0<3a-1$, $y_1>\max(x_0+\lambda,.686-a)$ and either of the following. On $D$ require $4\lambda<z_1$ and $z_0<a+.157$. On $C$ require $y_1>x_0+2\lambda$.
\end{definition}
\begin{definition}[Block weights]\label{def:marked_placements_block_weights}
Keep \DHLdef{def:factorization_weights_two_and_three_blocks} through $45$ and its two-block rule everywhere, with \DHLdef{def:marked_placements_coefficients}. From $54$ use three blocks only for $x<\ell_n$, $y<u_n$ and either $z<u_n$ or $z>1-u_n$. Use $g_n(r,s)$ except on $S\cup F$.
\end{definition}
\begin{definition}[Signed entries]\label{def:marked_placements_signed_entries}
On $S\cup F$ in \DHLdef{def:marked_placements_block_weights} take $k_n(r)$ on $C$ and $-k_n(r)-k_n(s)$ on $D$. Give all excluded partitions weight zero. Apply \DHLdef{def:factorization_weights_multiplier} with these weights to obtain $\chi_n^0$.
\end{definition}
\begin{definition}[Four primes]\label{def:marked_placements_four_primes}
For four prime exponents $x\le y\le z\le t$ let $X,Y,Z,T$ be their floors after multiplication by $2000$. Put $U_0:=2000u_n$, $D_0:=2000b_n$. Require $T+2Z>2U_0$ for deletion.
\end{definition}
\begin{definition}[Deletion]\label{def:marked_placements_deletion}
From $54$ also require $X+Y+D_0>U_0$, $T>\max(628,U_0-D_0)$ and either $T>2000(3I-2+3a)$ or $X+1<2000L$. Set $\chi_n:=0$ on the deleted four-prime products and $\chi_n:=\chi_n^0$ elsewhere.
\end{definition}

\begin{lemma}[Parameter bounds]\label{lem:marked_placements_parameter_bounds}
At all positions $b<\lambda$, $\ell\le\eta<2b$, $u>a$, $.314<\min(2L,1-3a/2)$ and $I-\lambda<.30$.
\end{lemma}
\begin{proof}
For the thirty positions in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} and the first five in \DHLdef{def:six_further_shifts} substitute
\[
 a=.41959+4nh,\quad \lambda=1-2a,\quad I=.2502+3.5((14664+n)h-.5).
\]
The minima of $u-a,\lambda-b,2b-\eta$ are $.00010140625$, $.0001871875$, $.00001$, respectively. For the first minimum use $n=227$. The last two inequalities in the statement follow at $244$ by monotonicity. On the list $u$ is nondecreasing and $b,\eta$ are nonincreasing. Through $45$ we also have $3b>u$, $3\lambda>a$ and $I<1-3a/2$, by substitution at $45$.

The tests in Definitions~\ref{def:marked_placements_star_condition} and~\ref{def:marked_placements_five_parts} use fixed bin endpoints. At each listed position none of
\[
 200L,\ 400L,\ 200(I-\lambda),\ 200\lambda,\ 400\lambda,\
 800\lambda,\ 100(3a-1),\ 200(.686-a),\ 200(a+.157)
\]
is integral, by the same substitution, and $3\lambda\ne a$, $2I\ne2-3a$. The two branch conditions are disjoint since $z_1-z_0=.01<1-2u$. Thus strict tests forced by the geometry below persist under the vanishing changes in total exponent. The actual floor indices are kept throughout.
\end{proof}

\begin{definition}[Exterior lifts]\label{def:marked_placements_exterior_lifts}
Use the ordinary levels of \DHLdef{def:ordinary_degree_levels} with $.314$ in place of $.29$ on $U,V,W$. Take the restriction of \DHLdef{def:extended_positions_restricted_divisors} at the cutoffs in \DHLdef{def:marked_placements_positions}, ending with $\eta_{244^+}:=.1799$.
\end{definition}
\begin{definition}[Harmonic lower bound]\label{def:marked_placements_harmonic_lower_bound}
Put $\gamma_\eta(y):=g_\eta(y)-(y-.27)_+^4/.104976$ with $g_\eta$ of \DHLdef{def:nested_cutoffs_harmonic_lengths}. Denote the normalizing sum with at most $j$ primes above the exponent $.09$ by $G_{\eta,j}(y)$, zero for $y<0$.
\end{definition}
\begin{lemma}[Ordinary entries]\label{lem:marked_placements_ordinary_entries}
The intersection identities in Lemma~\ref{lem:extended_positions_nested_ordinary_entries} hold at the new levels and cutoffs, with $H_\eta^\circ(y)\ge\gamma_\eta(y)>0$.
\end{lemma}
\begin{proof}
For $y\le.314<2\eta$ the series in Lemma~\ref{lem:ordinary_lift_comparison} still bounds the logarithm, since $(y-\eta)_+/(y+\eta)\le1341/4939<.272$. In the removed part of Lemma~\ref{lem:extended_positions_cost_of_restriction} each of the three primes has exponent at most $.134<\eta$ and the cofactor has exponent at most $.044<.09$. The same simplex integral therefore costs at most
\[
 (y-.27)_+^4/(144\cdot.09^3)=(y-.27)_+^4/.104976<.000036 .
\]
This applies also for $y\le\eta$. There $g_\eta(y)=y\ge.05$. Otherwise the series gives $g_\eta(y)\ge y(1-2(.272)/(1-.272^2))$.

The proof of Lemma~\ref{lem:ordinary_levels_pairs} uses the decreasing affine bounds, all unchanged. In Lemma~\ref{lem:ordinary_levels_remaining_pairs} the degree plus level remains below $.64$ by intersecting the constant and affine bounds. On $V,W$ the bound for $z+1.5t$ is now $.8162-.5(7099h)<.688$, so for the larger width the sum is at most $.741+.688+2(.518401)<2.466$. The other inequalities there use the unchanged affine bounds. Thus the ordinary estimates still hold. Use $S^\circ(.1799)$ as base. The last difference need not vanish. Apply the intersection calculation of Lemma~\ref{lem:extended_positions_nested_ordinary_entries} with these normalizers, so its squared norm per unit mass is $h_{244^+}-h_{244}$.
\end{proof}

\begin{lemma}[Mixed estimates at the last position]\label{lem:marked_placements_mixed_estimates_at_last_position}
Lemmas~\ref{lem:extended_positions_additional_bilinear_ranges} and~\ref{lem:residual_powers_at_two_further_positions} hold also at $244$, using $w_*=.18-\lambda_{244}$.
\end{lemma}
\begin{proof}
Take the four heights $(C_s+244)h$, the largest being $.53866796875$. Use the endpoints of Lemma~\ref{lem:extended_positions_additional_bilinear_ranges}. At order one the upper bounds on $68\omega+14\delta$ and $54\omega+15\delta+5\sigma$ are $.974$ and $.99922$. For the low cells at the other orders the bounds on $68\omega+14\delta$ and $56\omega+16\delta+4\sigma$ are $.848$ and $.994$. On the remaining cells insert $v=.501,H_s$, $\theta=v\pm10^{-6}$, $e'=\rho=\delta+10^{-6}$ and the two endpoints on each side of $1-v-.00001$ in the $\gamma$ range of Lemma~\ref{lem:extended_positions_additional_bilinear_ranges}. With its values of $\xi$ the bounds on its two incidence exponents are
\[
 U:\ (-.10004,-.000163),\qquad V:\ (-.0817,-.01345).
\]
The same substitutions give $2h_0+\rho<\gamma$, $\theta+e'<2\gamma$, $2\theta-\gamma+e'<.641$ and $.25+7\omega+2\delta<I$. The complement through exponent $.54$ is at least $.46>a$.

For the three-factor calculation set $s_0=.271912$ on $U$ and $.265$ elsewhere. In the two maxima of \DLT{distribution_ranges_power_savings} take $v=.49999,.5,H_s$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$ and $w=0,.18-\lambda_{244}$. Taking each listed term and $z=0,2w-s$ gives upper bounds $-.0099,-.00348$, respectively, with $k>.095$ and $u-6w/7>.147$ on $U$. These endpoint checks suffice by affinity as in Lemma~\ref{lem:residual_powers_at_two_further_positions}. Its proof now applies.
\end{proof}
\begin{definition}[Paired positions]\label{def:marked_placements_paired_positions}
For $\chi_n^0$ against $S^\circ(\eta_m)$ put $p:=\min(m,n)$, taking $m=244$ at the final cutoff. Use the large parts of \DHLdef{def:auxiliary_factorizations_convolution_pieces} at $p$. Denote the total of the other parts by $w$.
\end{definition}
\begin{lemma}[Ordered assignments]\label{lem:marked_placements_ordered_assignments}
Before the balanced deletion each term at a paired position has at most two marks. Their total is at most $.314$ and each large marked part is at most $\eta_p$.
\end{lemma}
\begin{proof}
The product is $b_n$-rough. By \DHLdef{def:marked_placements_exterior_lifts} at most two primes occur in the auxiliary divisor $d$. If there are $j$ such primes, the multiplier at $d$ is
\[
 \mu(d)\mathbf1_{P^+(d)\le x^{\eta_m}}
 \frac{G_{\eta_m,2-j}(y-\log_x d)}{G_{\eta_m,2}(y)}
 +O(x^{-.09}).
\]
Indeed, after removing $d$ in the normalizing sum, excluding its primes and replacing $d/\varphi(d)$ by one have the indicated cost by Lemmas~\ref{lem:auxiliary_moments_marked_expansion} and~\ref{lem:marked_placements_ordinary_entries}. Partial summation uses the monotone numerator. The error is negligible by Lemma~\ref{lem:extended_positions_rough_factors}.

Order the blocks and labels as in Lemma~\ref{lem:auxiliary_moments_marked_expansion}. For a label of exponent at most $.1799$ use $R_{b_n}$, and above that value use $R_{b_p}$, even if there is another label. These select primes since $.1799<2b_n$ and $b_p<.1799<\eta_p<2b_p$. Use $R_{b_n}$ on each remaining factor. Lemma~\ref{lem:extended_positions_rough_factors} supplies one unrestricted factor per expansion and other parts of size at most $b_p<\lambda_p$. Fixing the expansions, the order factorials, divisor multiplier, full product and progression data are independent of the assignment of the labels to blocks. Only the block cuts and weights and the requirement of nonempty blocks depend on this assignment.
\end{proof}

\begin{lemma}[Large parts]\label{lem:marked_placements_large_parts}
Outside the first two alternatives of Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives} at $p$, the third holds or there is a star or there are five large parts.
\end{lemma}
\begin{proof}
Evaluate $a,\lambda,I,L$ at $p$. Sums below $a$ stay below $a$ on adding unused small parts by Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives}. A subset meeting a balanced endpoint up to $o(1)$ uses the bilinear estimate. There must be at least three large parts, since two or fewer would allow all parts to be grouped into two sums below $a$. Each block has at most one unmarked large part, so there are at most five.

With three large parts each exceeds $\lambda+w$ and each pair exceeds $1-a$ by the same addition rule. A marked one is at most $\eta_p$. Otherwise one large part lies in each block, and the smallest block is below $\ell_n\le\eta_p$, also in both early branches. Thus $w<\eta_p-\lambda$, within the range of Lemmas~\ref{lem:distribution_ranges_power_savings}, \ref{lem:nested_cutoffs_terminal_residual_range}, \ref{lem:residual_powers_at_two_further_positions} and~\ref{lem:marked_placements_mixed_estimates_at_last_position} at the respective positions.

With four large parts exactly one pair in each complementary pairing exceeds $1-a$. If the three high pairs form a triangle its vertices are below $a-\lambda$ by pairing with the remaining part. Thus all three exceed $2\lambda$ by their high pairs. They are unmarked and force every block above $2\lambda$, contradicting the bound on the smallest block. This leaves a star.
\end{proof}

\begin{lemma}[Star cancellation]\label{lem:marked_placements_star_cancellation}
The sum over the placements of the marks in the star case of \DLT{marked_placements_large_parts} is zero.
\end{lemma}
\begin{proof}
Let $A$ be the central part and $R,S',T'$ the leaves. Use the parameters at $p$. Each leaf pair plus $w$ is below $a$. Summing all three inequalities and then just those involving $R$ gives
\[
 A>1-3a/2+w/2,\qquad L<R,\qquad R+w<A-\lambda<I-\lambda .
\]
Indeed $A$ is unmarked by \DLT{marked_placements_parameter_bounds}, so $A<I$, and $A+R>1-a$. Thus $p>45$. Since $2L>.314$, exactly one leaf is marked and three distinct blocks contain the three unmarked parts. The unmerged leaf blocks have sizes below $.30$, smaller than the central block and any merged pair of leaves.

Fix any other marked label with its assignment. If the distinguished label joins the center, the largest block exceeds $1-a$ and both unmerged leaf blocks have sizes in $(L,I-\lambda)$. If two leaves join, their block $B$ satisfies $2L<B<a$. The central block $E$ is also below $a$. Write $x$ for the remaining block. Adding the two bounds for its leaf paired with each merged leaf gives $B+2x<2a$, so $E=1-B-x>x+\lambda$. These are precisely sufficient to force $S$ in \DHLdef{def:marked_placements_star_condition}. Indeed the tests only weaken from $p$ to $n$, as $a,I$ increase and $L,\lambda$ decrease. The branch is fixed by $a_p<u_n$.

Let $X',Y'$ be the two leaf block sizes before assignment of the distinguished label, and put $K(v):=k_n([v])$. The three coefficients are
\[
 -K(X')-K(Y'),\qquad K(Y'),\qquad K(X').
\]
This includes a failed smallest-block cut, since $K(v)=0$ for $v\ge\ell_n$. All three blocks contain unmarked parts, so all placements are available. The common factors of \DLT{marked_placements_ordered_assignments} give the cancellation.
\end{proof}

\begin{lemma}[Five-part cancellation]\label{lem:marked_placements_five_part_cancellation}
The sum over placements in the five-large-part case of \DLT{marked_placements_large_parts} is zero.
\end{lemma}
\begin{proof}
At $p$ write $A,B,E$ for the unmarked large parts and $P,Q$ for the marked ones. Some unmarked pair, say $A+B$, exceeds $1-a$. Otherwise the three low pair inequalities with $w$ give $1<3a/2+.314$, which is impossible. Each endpoint pairs below $a$ with at least one mark since two high neighbors would both exceed $L$ and $2L>.314$. Hence $A,B<a-\lambda$ and the high pair gives $A,B>2\lambda$.

For a nonzero placement the smallest block contains $E$ and neither mark since $\ell_n<2\lambda$. Call its size $x$. It stays fixed in the four placements on the two endpoints. Both $E$ and the marked parts are below $2\lambda$, so each pairs below $1-a$ with either endpoint. All six pairs are therefore below $a$ even with $w$ added. In particular
\[
 A+x<a,\quad B+x<a,\quad A,B>x+\lambda,\quad 2x<3a-1 .
\]
The complement of $A+B$ gives $3\lambda<a$, forcing $p>45$. The other block sizes satisfy $y>x+\lambda$ and $z<a-x+.314$ by the low pairs with $E$. Hence $y>.686-a$.

Separated marks give two endpoint blocks below $a$ and above $x+2\lambda$. With both labels on $B$ the complementary sum is below $a$, so $z>1-a$, and
\[
 4\lambda<z\le B+P+Q+w<a+\min(P,Q)\le a+.157 .
\]
The same holds on $A$. Thus $F$ holds, again by monotonicity from $p$ to $n$. In every placement $y>2\lambda>\ell_n$, so $k_n([y])=0$. \DHLdef{def:marked_placements_signed_entries} gives $k_n([x])$ twice and its negative twice. Apply \DLT{marked_placements_ordered_assignments}.
\end{proof}

\begin{lemma}[Splitting a deleted product]\label{lem:marked_placements_splitting_deleted_product}
On the unbalanced support of a deletion, splitting any of the four labels into factors of sizes at least $b_n$ produces a balanced subset.
\end{lemma}
\begin{proof}
Write $u=u_n,b=b_n$. We first show
\[
 t<u,\qquad t>.314,\qquad t+b>u,\qquad x+y+b>u,\qquad t+2z>2u.
\]
From $54$ these follow by the floor tests and the balanced veto, since $x+y+z>u$. Through $45$, substitution gives $3b-u\ge.016$ and $1-u-2(u-b)\ge.0155$. Thus every label is below $u$. In each complementary pairing one pair exceeds $1-u$. If the three high pairs formed a triangle, its vertices would be below $u-b$ by pairing with the isolated vertex, impossible by the second inequality. The three low leaf pairs of the star give a center above $1-3u/2\ge.36025$, larger than any leaf and necessarily $t$. This proves the inequalities also here.

If a smaller label splits, take one of its factors together with the entire label of size $t$. Their sum is above $u$, and the complement has size at least $x+y+b>u$. If only the largest splits, divide its factors into two nonempty groups. The larger group together with the label of size $z$ gives a sum above $u$, with complement again at least $x+y+b$. All bounds tolerate the vanishing changes allowed in Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}.
\end{proof}

\begin{lemma}[Four rough factors]\label{lem:marked_placements_four_rough_factors}
After rough expansion of the four deleted labels, a balanced subset or a single smooth factor suffices at every paired position and on short pairs.
\end{lemma}
\begin{proof}
Use $a,\lambda,I$ at $p$ on mixed pairs and $.4,.2,.35$ on short pairs. By Lemma~\ref{lem:extended_positions_rough_factors} each label has at most one large part and this part is smooth. In the absence of either alternative, there are at least three large parts by the addition argument of \DLT{marked_placements_large_parts}. With three, each plus $w$ is below $a$. Summing gives $w<(3a-1)/2<.183$. Thus the largest label has a large part. Another entire label is small parts only. Adding all the small parts to the large part of the largest label gives at least $t+b_n>u_n$, a contradiction.

With four large parts denote the one in the largest label by $C$. Its pair with every other large part is high, since otherwise we could add all their small parts and obtain a low sum at least $t+b_n$. The three complementary low pairs can each absorb $w$, so
\[
 2(1-C-w)+3w<3a,\qquad C>1-3a/2+w/2.
\]
This contradicts $C<I$ on short pairs and through $45$. Otherwise the last display and the high pair with the smallest label imply
\[
 t\le C+w<3I-2+3a\le3I_n-2+3a_n,\qquad
 x>1-a-I\ge L_n .
\]
Both possibilities in \DHLdef{def:marked_placements_deletion} are excluded.
\end{proof}

\begin{lemma}[Deletion terms]\label{lem:marked_placements_deletion_terms}
Each term involving a four-prime deletion has the independent mean in the mixed and short ranges.
\end{lemma}
\begin{proof}
On four distinct prime labels evaluate all tests, including any second deletion, on those labels. A lift divisor is a subset of the labels. Use the coefficient of \DLT{marked_placements_ordered_assignments} for exterior lifts and the unrestricted normalizing sum for short lifts, by Lemma~\ref{lem:auxiliary_moments_marked_expansion}. Keep these coefficients as functions of the four sizes, including the sign fixed by the chosen subset. Extend each prime indicator on its label range to $R_{b_n}$. Terms to subtract have at least one split label. Factor each such label into ordered primes and divide by the factorial of their number, discarding repetitions by Lemma~\ref{lem:extended_positions_rough_factors}. Apply \DLT{marked_placements_splitting_deleted_product} and take the first witnessing subset of the indexed factors. This uses only tests of each side against $u_n$. \DLT{marked_placements_four_rough_factors} treats the extended product.

Use the bilinear and single-factor estimates of Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable}, \ref{lem:extended_positions_additional_bilinear_ranges} and~\ref{lem:marked_placements_mixed_estimates_at_last_position} at the respective heights, and \DLT{separate_limits_short_ranges} for short pairs. For the cuts, sort the integer bins with their multiplicities. The four labels are below $u_n\le.455$. On unbalanced products only the smaller argument of two blocks and the two smaller arguments of three blocks need bins, all below the corresponding veto threshold. Truncate the last bin there. The deletion tests compare integers after fixing those bins of width $1/2000$. A lift uses a subset cut through $.414$ and partial summation. Hence every proper-subproduct boundary is at most $.458$ or at least $.542$, and Lemma~\ref{lem:extended_positions_rough_factors} gives the box and mean estimates.
\end{proof}

\begin{definition}[Test vectors]\label{def:marked_placements_test_vectors}
Use $\tau_n$ of \DHLdef{def:auxiliary_moment_vectors} with the tests $\chi_n$ on each $A,B'$ row. Write $\nu_n$ for the ceilings of \DLT{marked_placements_norm_ceilings} below.
\end{definition}
\begin{lemma}[Mixed entries]\label{lem:marked_placements_mixed_entries}
On an $A,B'$ row of shifted degree $r$, $\langle\tau_n,S^\circ(\eta_m)\rangle\to0$ if $r+j\le C_s+\min(m,n)$.
\end{lemma}
\begin{proof}
On $A$ use \DLT{distribution_ranges_density_from_two_lists} at height $(C_s+p)h$, with the reduced $W'$ limit as in Lemma~\ref{lem:extended_positions_restricted_mixed_entries}. On $B'$ the shift $182$ gives order two against $U$ and order one against $V,W$ by \DLT{distribution_ranges_other_rows}, since $14664-182=14482$ and $14482-182<14386$. Against $W'$ use $(13775-182+244)h=13837h<.49999$.

For $\chi_n^0$ expand first without the balanced veto. In the ordering of \DLT{marked_placements_ordered_assignments} sum over all placements before applying the distribution estimates. Lemmas~\ref{lem:marked_placements_large_parts}--\ref{lem:marked_placements_five_part_cancellation} leave only the three alternatives of Lemma~\ref{lem:auxiliary_factorizations_mixed_alternatives}. Use the estimates in Lemmas~\ref{lem:auxiliary_mixed_moments}, \ref{lem:mixed_entries_for_nested_cutoffs}, \ref{lem:extended_positions_restricted_mixed_entries} and~\ref{lem:marked_placements_mixed_estimates_at_last_position} at their respective positions. The removed balanced products use the bilinear estimate since $u_n>a_p$. For the new block cuts one may restrict the smaller bin arguments to sizes below $u_n$ by \DHLdef{def:marked_placements_block_weights}. All proper-subproduct boundaries thus obey Lemma~\ref{lem:extended_positions_rough_factors}. Include the four-prime correction by \DLT{marked_placements_deletion_terms}. As in Lemma~\ref{lem:auxiliary_mixed_moments}, partial summation gives a bounded ordered mean since $b_n\ge.09$, multiplied by the zero retained pairing of \DLT{distribution_ranges_partition}.
\end{proof}

\begin{lemma}[Short entries]\label{lem:marked_placements_short_entries}
On distinct short rows the vectors are asymptotically orthogonal. On an $A,B'$ row of mass $m$, $\limsup\|\tau_n\|^2\le\nu_n m$.
\end{lemma}
\begin{proof}
For the ordinary vectors use \DLT{marked_placements_ordinary_entries}. Before deletions intersect two ordered partitions at the greater roughness threshold, giving at most nine rough factors as in Lemma~\ref{lem:auxiliary_short_moments}. With a short lift the convolution there uses at most four nonunit factors on the divisor since $5(.09)>.414$. Together with the three remainders this gives at most seven. Use Lemmas~\ref{lem:extended_positions_rough_factors} and~\ref{lem:block_factorization_short_refinements} as in Lemma~\ref{lem:extended_positions_short_entries}, restoring balanced cuts by a witnessing subset of shorter size at least $.4$. The new deletion terms have the same factorization of the mean by \DLT{marked_placements_deletion_terms}. The independent means thus give zero across rows and the ordered integral of the squared test times $m$ on its diagonal.
\end{proof}

\begin{lemma}[Norm ceilings]\label{lem:marked_placements_norm_ceilings}
For the ceilings below, $1+\sum_{p\ge2}\int\chi_n^2\,d\mu_p\le\nu_n$.
\end{lemma}
\begin{proof}
The $15727$ entries of $A_{36\mathrm c}$ consist of $390$, $2151$ and $13186$ entries of the three kinds, respectively, with $\sum v=-1291557409$. For $n\ge54$ fill the table in \DHLdef{def:marked_placements_signed_entries} for $r\le s<100$, $r<200\ell_n$. Substitution gives $9715$ further nonzero entries. Since $12b_n>1$, take $p=2,\ldots,11$ with respective denominators
\[
 40000,\ 8000,\ 2000,\ 1000,\ 600,\ 400,\ 400,\ 400,\ 400,\ 200 .
\]
Use the cells, volumes and denominator bounds of \DLT{factorization_weights_squared_norms}. For $p=4$ skip a deleted cell using the four integer indices, before its possible subdivision into eight regions. Use the balanced veto in that lemma. Through $45$ apply the two support conditions there. From $54$, off the veto, $y<u_n$ and either $z<u_n$ or $z>1-u_n$ automatically, since two blocks above $1-u_n$ cannot occur. Thus for the three-block weight take the least and greatest table entries over the possible ordered bin indices. Take zero for $x\ge\ell_n$, including zero in the interval when this cut is undecided.

Round each resulting cell or region contribution up in units $10^{-17}$ and sum to obtain $V_n$. For instance, the four nonzero amounts at $n=1$ are
\[
4824621008058911,\quad6201594222521808,\quad597076498282243,\quad408684123971200.
\]
The sums and $10^6\nu_n=10^6+\lceil V_n/10^{11}\rceil$ are
\[
\begin{array}{@{}r|rr@{\qquad}r|rr@{}}
 n&V_n&10^6\nu_n&n&V_n&10^6\nu_n\\ \hline
1&12031975852834162&1120320&102&30438832329413477&1304389\\
6&12716816215120779&1127169&105&31134908078335173&1311350\\
12&13365451796273198&1133655&110&32534132799880689&1325342\\
19&14456920998017278&1144570&115&34283989053495903&1342840\\
26&15340622345415750&1153407&120&35518688959226230&1355187\\
36&16868290924838731&1168683&125&36909169308773566&1369092\\
45&18522752162286953&1185228&130&37337130270292246&1373372\\
54&19569438780722298&1195695&135&39339815948249642&1393399\\
60&20952974035584775&1209530&140&40132211621238622&1401323\\
64&21463141758020419&1214632&145&41578280393064384&1415783\\
70&22663983654717829&1226640&150&42481315702975869&1424814\\
75&23849841323117055&1238499&155&44618650602617597&1446187\\
80&25251876621212616&1252519&175&49819706568646283&1498198\\
84&25939319281581473&1259394&192&55754818945454649&1557549\\
88&26703675198666986&1267037&209&62796082859881717&1627961\\
92&27442950233651177&1274430&227&71301834233412357&1713019\\
96&29584251901530213&1295843&244&80626316551926252&1806264\\
100&30278787067560790&1302788&&&\\
\end{array}
\]
Adding the unit atom gives the result.
\end{proof}

\begin{definition}[Difference coefficients]\label{def:marked_placements_difference_coefficients}
Use Definitions~\ref{def:nested_exterior_vectors} and~\ref{def:nested_cutoffs_exterior_coefficients} with $S^\circ$ of \DHLdef{def:marked_placements_exterior_lifts}. For $c\le K$ set $p_m:=c-244+m$ if $c+m\le K$ and $p_m:=c$ otherwise. Use $244^+$ for the last successor.
\end{definition}

\subsection{A smaller initial threshold in the order three estimate}\label{subsec:initial_threshold}
\begin{definition}[Profile]\label{def:initial_threshold_profile}
Use \DHLdef{def:profile_with_separate_limits} with $H_{36\mathrm{wide}}$ and $Y_{36\mathrm d}$. Set $K:=7264$, $J:=7084$ and $e:=5645$. Keep the split in \DHLdef{def:separate_limits_pieces} with row limits $K,6953,6489$.
\end{definition}
\begin{definition}[Additional threshold]\label{def:additional_initial_threshold}
Extend \DHLdef{def:mixed_comparison_small_factors} by $b_{-1}:=.000006$, $R_{-1}:=128$ and $\epsilon_{-1}:=h/128$. Use $S_{-1}$ from \DHLdef{def:mixed_comparison_size_tests}, summing physical exponents through $21h/128$. Write $J_r^+$ for $J_r(.059)$ of \DHLdef{def:distribution_ranges_thresholds} together with $S_{-1}\ge r b_0$.
\end{definition}
\begin{definition}[Joint conditions]\label{def:initial_threshold_joint_conditions}
Write $T(f,b,a)$ for $n(.059)\le2$, $n(b)\le1$ and $\max y\le a$ if $n(f)\ge2$, with the first two conditions always imposed. Use $T_A:=T(.059,.062,.0725)$, $T_0:=T(.0818,.084,.0903)$ and $T_1:=T(.074,.078,.1143)$.
\end{definition}
\begin{definition}[Classes]\label{def:initial_threshold_classes}
Take $A$ in grade zero passing $J_{1.613}^+$ and $T_A$. Take $U$ in grades $l=0,1$ passing $J_{1.387}^+$ and $T_l$. Take $V$ in grades $0,1,2$ passing $J_{.387}(.059)$ and $S_8\ge t_j-.2255$.
\end{definition}
\begin{definition}[Priority and limits]\label{def:initial_threshold_priority_and_limits}
Keep the priority rules and classes $B',Z,W,W'$ of Definitions~\ref{def:distribution_ranges_short_classes}--\ref{def:distribution_ranges_remaining_classes}. Test exterior classes above $J$ before removing short $A$. In \DHLdef{def:extended_positions_exterior_limits} change only $(C_U,D_U,E_U)$ to $(14665,14624,14529)$.
\end{definition}

\begin{lemma}[Large prime factors]\label{lem:initial_threshold_large_prime_factors}
Above a pivot $\lambda>.059$, the inclusive tails on $A,U$ satisfy $F_A+\lambda\le.197$ and $F_U\le.2043$, $F_U+\lambda\le.2783$ when present.
\end{lemma}
\begin{proof}
The rescaled sizes dominate the physical exponents. When two factors contribute on $A$, the larger is at most $.0725$ and the smaller at most $.062$, so
\[
 F_A+\lambda\le.1965,\qquad F_A+3\lambda\le.3205 .
\]
Otherwise use $2(.0985)=.197$. On $U$ there are also at most two. With two, the upper bounds for the ordered sizes are
\[
 (.0985,.0818),\quad(.0903,.084),\quad(.1303,.074),\quad(.1143,.078),
\]
by taking the two possibilities in each grade. The maxima of the first entry plus one, two, three and four times the second are at most $.2043,.2783,.3643,.4263$, respectively. With one factor use the cap $.1303$. For $\lambda>.0818$ only the second pair can contribute twice, so $F_U+\lambda\le\max(.2583,.2606)=.2606$.
\end{proof}

\begin{lemma}[Divisor density]\label{lem:initial_threshold_divisor_density}
Lemmas~\ref{lem:distribution_ranges_density_from_two_lists} and~\ref{lem:distribution_ranges_other_rows} hold. On $AU,AA$ of degree sum at most $H/h$, $H\ge.5248$, order three admits width $H-w+.0000061$.
\end{lemma}
\begin{proof}
Take a degree sum at most $H/h$. Use Lemma~\ref{lem:rescaled_factors_insertion_at_any} as in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}. On $AU,AA$ each pivot through $.059$ above the new width has at least three times its exponent removed by the tests immediately below it, since $1.613+1.387=3$ and $2(1.613)>3$. The extra test covers the interval from $.0000061$ to $.00004$. For larger pivots on $AU$, two $A$ factors give $F+3\lambda\le.3205+.2043=.5248$ by Lemma~\ref{lem:initial_threshold_large_prime_factors}. With at most one on $A$ and two on $U$ use $.0985+.4263=.5248$. With at most one on each use $\max(4(.0985)+.1303,4(.1303))=.5243$. On $AA$ use $\max(.3205+.1345,5(.0985))$.

On $AV$ the original nine thresholds give order two through $.059$ since $1.613+.387=2$. Above this point the $V$ tail is at most $.2255$. With two factors on $A$ use $.3205-.059+.2255=.487$, and with one use $.2255+3(.0985)=.521$. With no such factor use $\max(3(.1705),2(.2255))=.5115$, distinguishing one and several factors on $V$. For $W,W'$ the bound with a contribution from $A$ is $.296+.197=.493$, and otherwise $.296+.1705$.

On $B'U$ use the old widths. From $.059$ through $.0663$ the bound is
\[
 6953h-.0669+.2043+2(.0663)<.52131.
\]
Above $.0663$ with a contribution from $B'$ use $\max(4(.1303),.1303+.3643)$ and otherwise $.2043+2(.1303)$. On $ZU$ use $6489h+.2783<.51844$ when $U$ contributes and $.296+.1705$ otherwise. The argument on $B'V,B'W$ uses the unchanged upper tail $.2578$.
\end{proof}

\begin{lemma}[Ordinary estimates]\label{lem:initial_threshold_ordinary_estimates}
\DLT{marked_placements_ordinary_entries} applies to the new classes and limits.
\end{lemma}
\begin{proof}
The ordinary $U$ minimum is now $14666-K=7402$. Through $.0818$ the one-sided test removes one pivot since $1.387(.059)=.081833$. Above $.0818$ use $.2606<7402h$ from Lemma~\ref{lem:initial_threshold_large_prime_factors} on each side of $UU$ when both contribute. With one contributing side use $F+2\lambda\le.2043+2(.1303)<2(7402h)$. On $AU$ with two factors on $A$ use
$F+2\lambda\le.3205-.059+.2043=.4658$
above $.059$. With at most one on $A$ and two on $U$ use $.0985+.3643=.4628$. With at most one on each use the bounds of Lemma~\ref{lem:ordinary_levels_density_with_exterior_piece}. Thus both order two arguments there still apply, including $B'U$ at $T\ge.52131$ by Lemma~\ref{lem:initial_threshold_divisor_density}. In Lemma~\ref{lem:ordinary_levels_pairs} the sum for $U$ against $V,W$ is at least $(7402+7085)h>.513$.

For Lemma~\ref{lem:ordinary_levels_remaining_pairs} the pairs with $Z$ and either $A$ or $B'$ have $T\le(7264+6489)h<.499995$. The $A$ bound uses $F_A+\lambda\le.197$. With width addition $.000041$ use
\[
 z_A+3.5t\le .84985+1.5Kh<1.244,\qquad
 1.244+1.25330+.000082<2.4999 .
\]
For the larger width on $B'$ against $V,W$ use $z+1.5t\le.8162-7085h/2<.689$ on the latter. Then $.741+.689+2(.518401)<2.467$. For $\nu>.5$ the completion powers there are at most $3(.559)-.75-1+.019021/2$ and $2(.559)-1.5+.019021$ up to $8\cdot10^{-8}+o(1)$, since $Kh+.296<.559$. Both are negative. The other bounds in \DLT{marked_placements_ordinary_entries} are unchanged.
\end{proof}

\begin{definition}[Subdivision]\label{def:initial_threshold_subdivision}
Use Definitions~\ref{def:distribution_ranges_subdivisions} and~\ref{def:distribution_ranges_extraction}. At order three put $\delta:=H-v+.0000062$ and use $\epsilon:=10^{-7}$ in $\omega$, $|\theta-v|$ and the divisor choices of \DLT{distribution_ranges_bilinear_range}. Keep $\gamma\ge a-10^{-7}$ throughout.
\end{definition}
\begin{definition}[Mixed heights]\label{def:initial_threshold_mixed_heights}
At $n$ use $(14665+n)h$ on $AU$, $(14483+n)h$ on $AV,B'U$, $(14386+n)h$ on $AW,B'V,B'W$ and $14019h$ on $AW'$. Keep $a_n,I_n$ of \DHLdef{def:marked_placements_parameters}, in particular $I_n=.2502+3.5((14664+n)h-.5)$.
\end{definition}

\begin{lemma}[Mixed powers]\label{lem:initial_threshold_mixed_powers}
At the heights in \DHLdef{def:initial_threshold_mixed_heights}, Lemmas~\ref{lem:distribution_ranges_bilinear_range}, \ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} hold, including $n=0$ on $AU$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:initial_threshold_divisor_density} each density width is strictly below $\delta$, with room for the mesh $10^{-8}$ and dyadic errors. Use orders three, two and one in the respective ranges. For the thirty-five positions take $w_*=\eta_n-\lambda_n+.00001$, with $w_*=.129395$ at zero. For each order use $v=.49999,.5,.501,H$ in the corresponding ranges, with $\theta=v\pm\epsilon$. As in \DLT{marked_placements_mixed_estimates_at_last_position}, use order two on the low cells through $.501$ at orders two and three and throughout at order two for $n\le45$. The maxima of $68\omega+14\delta$, $54\omega+15\delta+5\sigma$ and $56\omega+16\delta+4\sigma$ on the respective cells are below $.974,.99922,.99459$.

On the incidence cells set $e'=\rho=\delta+\epsilon$. Use $\xi=2e'$ at order three and the two values in \DLT{distribution_ranges_bilinear_range} on the two sides of $1-v-.00001$ at order two. Evaluate at the lower $\gamma$ endpoints. The two incidence powers there are at most
\[
 (-.100030,-.000083),\qquad(-.081478,-.012819)
\]
at orders three and two, respectively. The same substitutions give $0<2h_0-e'$, $2h_0+\rho<\gamma$, $\theta+e'<2\gamma$, $2\theta-\gamma+e'<.69$ and $.25+7\omega+2\delta<I_n-.000060$. All heights are at most $.5387041015625<.539$.

For three factors insert $s=s_0-\delta,s_0$ and $w=0,w_*$ into \DLT{distribution_ranges_power_savings}, using $z=0,2w-s$ and each member of $\mathcal D_6$ at order three or $\mathcal D_4$ elsewhere. The central and moving upper bounds in millionths are
\[
\begin{array}{c|rr}
 \text{order}&\text{central}&\text{moving}\\ \hline
 3&-5977&-59\\
 2&-17344&-5135\\
 1&-22602&-8640
\end{array}
\]
These endpoint evaluations suffice by affinity. They give $k>.0789$ throughout and $u-6w/7>.127$ at order three. Thus the same extractions, divisor summations and positive lengths in \DLT{distribution_ranges_three_smooth_variables} apply.
\end{proof}

\begin{lemma}[Test pairings]\label{lem:initial_threshold_test_pairings}
Lemmas~\ref{lem:marked_placements_mixed_entries} and~\ref{lem:marked_placements_short_entries} hold for Definitions~\ref{def:initial_threshold_profile}--\ref{def:initial_threshold_priority_and_limits}.
\end{lemma}
\begin{proof}
The $A$ tests imply the grade zero $U$ tests, since at most one factor exceeds $.062$. Use the null boundary argument of \DLT{distribution_ranges_partition} also at the finitely many new size and count thresholds. The shift $182$ gives $14665-182=14483$, $14482-182<14386$ and $13775-182+244=13837$. Use the classical range in the last case and Lemma~\ref{lem:initial_threshold_mixed_powers} otherwise. All inequalities controlling assignments and deletions use the unchanged $a_n,I_n$ and $\eta_n$. Thus Lemmas~\ref{lem:marked_placements_ordered_assignments}--\ref{lem:marked_placements_deletion_terms} give the mixed assertion.

For two $A$ pieces take $H=2Kh=.5249375$ at order three by Lemma~\ref{lem:initial_threshold_divisor_density}. Use $a=.4,I=.35,w_*=.10001,s_0=.26173$. Substitution as in Lemma~\ref{lem:initial_threshold_mixed_powers} gives the low bounds $.370,.812$, the incidence bounds $-.10045,-.001137$ and the smooth threshold below $.338$. The central and moving powers are at most $-.03172,-.01230$ with $k>.113$ and $u-6w/7>.152$. For primes use Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates} at $.52494$. On other short pairs with a row, $J+K=14348$, $6489+J<13837$, $Jh+2(.1303)<.51844$ and $.296+.197<.51844$. Hence \DLT{separate_limits_short_ranges} still applies with the tail estimate of Lemma~\ref{lem:initial_threshold_large_prime_factors}. Apply the proof of \DLT{marked_placements_short_entries} with Lemma~\ref{lem:initial_threshold_ordinary_estimates}.
\end{proof}

\begin{lemma}[Signed estimates]\label{lem:initial_threshold_signed_estimates}
The discrepancy estimate holds for $p-b_1$ on $AU$ through $14665h$ and $p-b_2$ on $AV,B'U$ through $14483h$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:ordinary_lifts_signed_estimate} with Lemma~\ref{lem:initial_threshold_mixed_powers} at zero for $AU$. At order two use the same four convolutions with $b=.1606$, $a=.41365$, $I=.35$, $w_*=.120485$ and $s_0=.265$. Indeed $7b>1$, $3b>a$, $1-2a=.1727>b$ and
\[
 1-3a/2>I,\qquad 2(a-(1-2a))<1-a,\qquad (3a-1)/2=.120475<w_* .
\]
Thus the star and triangle exclusions and the residual bound there apply. At $H=14483h$ use the order two calculation throughout with the endpoints of Lemma~\ref{lem:initial_threshold_mixed_powers}. The two bilinear tests are below $.794,.998836$, and the smooth threshold is below $.332$. The central and moving powers are below $-.02228,-.00926$ with $k>.091$. The convolution values of Lemma~\ref{lem:ordinary_lifts_signed_estimate} therefore give the five-prime correction with precisely the new pair cutoff.
\end{proof}

\begin{lemma}[Prime entries]\label{lem:initial_threshold_prime_entries}
Lemmas~\ref{lem:ordinary_lifts_exterior_entries} and~\ref{lem:five_prime_restriction_on_largest_pair} hold at the new limits.
\end{lemma}
\begin{proof}
For the largest-pair estimate of \DLT{five_prime_bilinear_range_for_selected_piece}, use its variables $t,u$ and these heights.
\[
\begin{array}{c|c}
 AU\ (l=1)&\max(14529,14665-t)h\\
 AU\ (l=2)&\max(14529,14624-t)h\\
 AV&\max(.52131,(14482-t)h)\\
 B'U&\max(.52131,(14483-u)h)\\
 AW&\max(.51844,(14386-t)h)
\end{array}
\]
At each integer from $0$ through $136$ use the cutoffs of \DLT{five_prime_bilinear_range_for_selected_piece}, including $.4$ from $u=55$ on $B'U$. Apply \DHLdef{def:initial_threshold_subdivision} and the substitutions of Lemma~\ref{lem:initial_threshold_mixed_powers}. For the low and direct cells the three upper bounds in the same order as there are $.794,.99855,.998836$. For the incidence cells the two powers are at most $-.10000175,-.00001225$. For example the latter bound at $t=0$ on the second line follows by inserting $H=14624h$, $\gamma=.41365-10^{-7}$ and $e'=\rho=.0000063$ into the second power with $\theta=H+10^{-7},\xi=2e'$. The three upper inequalities for $h_0,\theta,\gamma$ there persist.

Starting from Lemma~\ref{lem:initial_threshold_signed_estimates}, group the largest pair as in \DLT{five_prime_restriction_on_largest_pair}. On $AU$ this gives $p-b_2$ through $14624h$ and removes every correction through $14529h$, since the largest pair reaches $.4-o(1)$. On $AV,B'U$ the same grouping gives $p-b_1$ through $14483h$ and removes every correction through $14428h$ on $B'U$ and $14427h$ on $AV$. On $B'V,B'W,ZU$ use order one at $.51844$ since $14482-182<14348$ and $14665-646=14019<14348$. On $ZV,ZW,ZW'$ use $14482-646=13836$. For $W'$ against the tested classes use Lemma~\ref{lem:ordinary_lifts_exterior_entries} by restriction. The widths $41,95,136,55$ used for the row penalties are unchanged.
\end{proof}

\begin{lemma}[Marked squares]\label{lem:initial_threshold_marked_squares}
Lemmas~\ref{lem:five_prime_two_levels_on_one_exterior_sum} and~\ref{lem:five_prime_row_penalty_on_single_piece} hold for the seven pieces with the new limits.
\end{lemma}
\begin{proof}
Now $j\ge14530-K=7266$ on marked $U$ and $j\ge7085$ elsewhere. Thus $c_{1j}<.309$ on the first class and $c_{2j}<.302$ elsewhere, with positive levels after subtraction of half the pair sum. For two pieces outside $U$ take $T'\ge14170h>.512$. Then $1.75T'-.49990>.396$ and the bounds $1.1703-2.5T'$ and $1.99964-4T'$ in Lemma~\ref{lem:polynomial_charges_correction_estimate} remain negative.

For two $U$ pieces use $T'\ge14532h>.525$. Above $.059$ two tails and a pivot cost at most $.2043+.2783<.525$. For one $U$ piece with $V,W$ take $T'\ge14351h>.5185$ and $g=.0177$, since $.2783+.2578=.5361<.5185+g$. If $U$ does not contribute use $.2578+.1705$. The lower bounds $\nu\ge2T'-a-o(1)$ of \DLT{five_prime_two_levels_on_one_exterior_sum} still apply. Substitute
\[
 (a,t,g)=(.66636,.525,.000041),\quad(.65713,.5185,.0177)
\]
in the two cases. Then $a-t+g+.000021<.157$ and
\[
 1.5a-1+(g+.000021)/2<-.0004,\qquad
 3a-4t+g+.000021<-.08.
\]
This allows the same completion errors. The marked primes exceed the $U$ cap on the first piece and all caps on the others. Thus the diagonal calculation of \DLT{five_prime_two_levels_on_one_exterior_sum} applies. Use the short estimates of Lemma~\ref{lem:initial_threshold_test_pairings} on the row side as in \DLT{five_prime_row_penalty_on_single_piece}.
\end{proof}

\begin{definition}[Mass endpoints]\label{def:initial_threshold_mass_endpoints}
Use Definitions~\ref{def:profile_evaluation_rounding} and~\ref{def:separate_limit_evaluation_mass_bounds} with the new profile, using the full grade-one floor for $B'$. Use the grade-two lower endpoint for $V$, reduced if necessary to $l_i-g_i-h_i'$. At the added threshold take $d_{-1}=7$.
\end{definition}
\begin{lemma}[Normalization]\label{lem:initial_threshold_normalization}
For $b_*=29364532402453025219746195521017184$ we have $b_*\le10^{36}B\le b_*+17857$.
\end{lemma}
\begin{proof}
The largest absolute knot numerator is $2366245075082$. Thus the heights are below $4096$ including the interpolation error $N/Q$. Use the coefficient products and error sums of \DLT{degree_masses_mass_and_budget} with the outward rounding of Lemma~\ref{lem:mixed_evaluation_mass_endpoints}. The three grade differences use the same slice integers. Summing gives
\[
\begin{aligned}
 \lfloor10^{30}I_-\rfloor&=62499999948884619697119926212=\lceil10^{30}I_+\rceil-1,\\
 \sum_{i\le e}l_i&=724441640655733860797688022908948554,\\
 \sum_{i>e}l_i&=304922891746719164422058172612068630,\qquad \sum_i(u_i-l_i)=17857.
\end{aligned}
\]
In particular $I_->.062$. Subtract $10^{36}$ from the two total endpoints.
\end{proof}

\begin{definition}[Factor intervals]\label{def:initial_threshold_factor_intervals}
In cell $j$ put $p_v^-:=\lfloor QD(jh/v)\rfloor/Q$, $p_v^+:=\min(1,p_v^-+1/Q)$ and $s(v,w):=(w^2-v^2)/(2vw)$. For grade $l$ write $c:=c_l$ and $R:=\min((jh-a-f)_+^2/(2af),s(a,c)s(f,b))$.
\end{definition}
\begin{definition}[Mixed difference]\label{def:initial_threshold_mixed_difference}
Let $M_{il}(a,f,b)$ be the upper integer in units of $10^{-36}$ for $10^4$ times the mixed forward difference of $D_{i,l}$ at zero, step $.01$, using cell inputs $p_c^++z(p_c^+-p_a^-)+w(p_b^+-p_f^-)+zwR$.
\end{definition}
\begin{lemma}[Joint failures]\label{lem:initial_threshold_joint_failures}
The charge for failing $T(f,b,a)$ is at most $N_{il}(.059,3)+N_{il}(b,2)+M_{il}(a,f,b)$ units.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:mixed_evaluation_large_factor_counts} treats $n(.059)\ge3$ and $n(b)\ge2$. In grade one, since one factor exceeds $.0985$, the latter event can instead be charged by $M_{i1}(.0985,b,c_1)$ as in \DLT{profile_evaluation_grade_one_count}. Use this replacement on $T_1$. For $B'$ keep the smaller of these two bounds at $b=.0663$.

On the remaining failure choose distinct factors with exponents above $a$ and in $(f,b]$ respectively. For distinct coordinates the second coordinate has maximum at most $b$, since the first already contains the unique factor above $b$. Thus the two linear terms bound the indicated probabilities. In one coordinate apply the ordered integral of \DLT{profile_evaluation_grade_one_count} over $a<x\le c$, $f<y\le b$, $x+y\le jh$. Its two bounds are the translated triangle area divided by $af$ and the product of logarithms, bounded by $s(a,c)s(f,b)$. The mixed coefficient therefore suffices. The other coefficients are nonnegative, so the mixed forward difference gives an upper bound.

At each positive node round the input upward to a multiple of $1/Q$, using $p_c^-$ at the origin. The error at every node is at most $1/Q$ relative to the polynomial input there. Apply the product bounds of \DLT{degree_masses_mass_and_budget}, adding absolute errors with absolute multipliers before the final division and rounding. In particular the multiplier for the third difference is $10^6/6$.
\end{proof}

\begin{definition}[Restricted size tests]\label{def:initial_threshold_restricted_size_tests}
For $k=7,8$ take $b=.062$ on $A$, $.0663$ on $B'$ and $.084,.078$ on $U$ in grades zero and one, respectively. Write $T(v)$ for the cell input in \DHLdef{def:mixed_evaluation_failure_sums} using cap $v$.
\end{definition}
\begin{definition}[Conditional inputs]\label{def:initial_threshold_conditional_inputs}
Put $U_0:=T(c_l)$, $L_0:=\min(U_0,T(b))$, $\delta:=1/1024$. Take $V_0:=U_0-L_0$ in grade zero and $V_0:=\min(U_0,p_{c_1}^+-p_{c_0}^-)$ in grade one. Write $F:=D_{i,l}$.
\end{definition}
\begin{lemma}[Restricted charge]\label{lem:initial_threshold_restricted_charge}
After charging the count failures one may also bound the tilted mass by $1024F(L_0+\delta V_0)-(1023+l)F(L_0)$.
\end{lemma}
\begin{proof}
Only lists with $n(b)\le1$ remain. For fixed coordinate lengths let $L_j^*,U_j^*$ denote the tilted probabilities through $b,c_l$, indexing coordinates by $j$. They are bounded by $L_0,U_0$ at their cells by Lemma~\ref{lem:mixed_evaluation_size_charges}, since $b_k<b$. In grade zero the weight is at most
\[
 \prod_jL_j^*+\sum_j(U_j^*-L_j^*)\prod_{i\ne j}L_i^* .
\]
This expression increases in each argument on $0\le L_j^*\le U_j^*$. In the coefficient of $L_j^*$ the term with the same index cancels the derivative of the product. Use the upper bounds, and bound the resulting linear coefficient in $F(L_0+zV_0)$ by the forward difference divided by $\delta$.

In grade one the exceptional coordinate must have a factor above $c_0$. Its weight is bounded by $V_0$, since the tilt is at most one. Thus only the linear coefficient is required. In both cases higher coefficients are nonnegative. Round the positive node up in units $1/Q$ and use the exact lower node $L_0$. Combine the two error sums with absolute multipliers as in Lemma~\ref{lem:initial_threshold_joint_failures}.
\end{proof}

\begin{lemma}[Cumulative masses]\label{lem:initial_threshold_cumulative_masses}
\DLT{separate_limit_evaluation_partial_sums} holds for \DHLdef{def:initial_threshold_mass_endpoints} with the bounds in the proof.
\end{lemma}
\begin{proof}
Use the rates in \DHLdef{def:profile_evaluation_rounding} and the new rate for $k=-1$. In Lemma~\ref{lem:mixed_evaluation_size_charges} take the actual threshold $r b_{k+1}$ of the relevant test and retain the maximum with $t_j-.2255$ on the last $V$ test. The grade-two argument uses its own cap as in \DLT{profile_evaluation_cumulative_bounds}. Before multiplying by $v_{\lceil t/\epsilon_k\rceil}/Q$ in \DHLdef{def:mixed_evaluation_failure_sums}, take the smaller of the ordinary upper integer and the one from Lemma~\ref{lem:initial_threshold_restricted_charge} where available. For instance the added $A$ test has $\lceil 1.613b_0/\epsilon_{-1}\rceil=229$ and charges 4111488957761828067820189402 units over $e<i\le K$.

Together the products use $28$ count inputs, $27$ ordinary size inputs, $20$ inputs from \DHLdef{def:initial_threshold_conditional_inputs}, two at $k=-1$ and three for $W'$. Apply Lemma~\ref{lem:initial_threshold_joint_failures} and subtract the individual charges before taking positive parts. Use \DHLdef{def:mixed_evaluation_cumulative_floors}, adding the grade-two $V$ floor to the second exterior sum. Summation over $e<i\le K$ and $J<j\le N$ gives
\[
 \begin{array}{@{}c|r@{\quad}r@{}}
 &\text{first}&\text{second}\\
 \text{short}&289512975981190733494492900962053851&294162190661912261665071754467071849\\
 \text{exterior}&19918931332880224626216211752241328&20023080921407180009557766454171625
 \end{array}
\]
The separate upper charges $w_j$ of \DHLdef{def:profile_evaluation_size_charges} sum to 1100585003289791240850757. The overlap entries include $A$ in $U$.
\end{proof}

\begin{definition}[Prices]\label{def:initial_threshold_prices}
Take $Q_{36\mathrm x}$ without multipliers in Definition~\ref{def:polynomial_charges_interval_data} for the profile, classes and limits of Definitions~\ref{def:initial_threshold_profile}--\ref{def:initial_threshold_priority_and_limits}. Use the lifts and tests of Definitions~\ref{def:marked_placements_exterior_lifts} and~\ref{def:marked_placements_test_vectors}.
\end{definition}
\begin{definition}[Rewards and costs]\label{def:initial_threshold_rewards_and_costs}
In Definitions~\ref{def:five_prime_rewards} and~\ref{def:five_prime_exterior_costs} use \DHLdef{def:marked_placements_difference_coefficients} and the reciprocal ceilings of \DLT{marked_placements_norm_ceilings} ending at $f_{244^+}:=z_i$ on tested rows. Take the ordinary cost $\sum_m(Q_m-Q_{m^-})/\gamma_{\eta_m}(z_{js})$.
\end{definition}
\begin{lemma}[Comparison]\label{lem:initial_threshold_comparison}
\DLT{five_prime_seven_pieces} holds for Definitions~\ref{def:initial_threshold_prices} and~\ref{def:initial_threshold_rewards_and_costs}.
\end{lemma}
\begin{proof}
For $c\le K$ a nonzero limiting entry of $D_m$ against $\tau_n$ requires $K\ge r\ge c+\min(m,n)$ by Lemma~\ref{lem:initial_threshold_test_pairings}. If $c+m>K$, then $n<m$ and $r-n\ge c$. Otherwise $r-n\ge c+m-244$ since $m,n\le244$. For the base lift $S^\circ(\eta_{244^+})$ we have $r-n\ge c$. Hence all contributing coefficients are constant for $k\ge r-n$. As $p_m$ increases weakly to $c$, the values $Q_m$ increase weakly to $X_c$. Lemma~\ref{lem:initial_threshold_ordinary_estimates} gives the ordinary intersections and lower bounds. Apply the orthogonal expansion of \DLT{nested_cutoffs_exterior_cost_and_support}, ending with $Q_{244}=X_c$, to obtain the ordinary cost in \DHLdef{def:initial_threshold_rewards_and_costs}. Pieces with $c>K$ have zero ordinary cost.

Lemmas~\ref{lem:initial_threshold_prime_entries} and~\ref{lem:initial_threshold_marked_squares} give the seven penalties, including the width $14386-14348=38$ on $W$ and no correction on $W'$. Lemma~\ref{lem:initial_threshold_test_pairings} gives the orthogonality for the projections of \DLT{nested_cutoffs_comparison_with_variable_coefficients}. The reciprocal ceilings decrease to $1/1.806264>.414$, so all increments are nonnegative. Apply the minimization of \DLT{five_prime_seven_pieces}.
\end{proof}

\begin{lemma}[Correction sums]\label{lem:initial_threshold_correction_sums}
Over $J<j\le N$ the sum of $10^{10}\Gamma_{10,jU}$ is $3120583104$. The proof gives the sums for $l=2$.
\end{lemma}
\begin{proof}
As in \DLT{five_prime_seven_piece_score}, for each degree use the $21$ terms per triangle of \DHLdef{def:adjusted_profile_polynomial_pair_integral} with upward rounding as in \DHLdef{def:charges_for_adjusted_profile}. The first sum gains $23789869$ from $7085\le j\le7098$, giving $3096793235+23789869=3120583104$. With the same additional indices, summation of $10^{10}\Gamma_{2q,js}$ before selection gives
\[
\begin{array}{c|rr}
 q&U&V,W\\ \hline
 0&352678647&526083719\\
 27&46482424&68618697\\
 46&6361915&9337188\\
 60&820673&1199959\\
 70&105184&153236\\
 77&14356&20685
\end{array}
\]
\end{proof}

\begin{lemma}[Prime score]\label{lem:initial_threshold_prime_score}
We have $10^{36}P\ge 997087147965567780331459207966144735$.
\end{lemma}
\begin{proof}
In $Q_{36\mathrm{x}}$ the $q_k$ are positive and nonincreasing, the $s_{lk}$ are positive and the $1013$ positive differences give $\sum_k10^{10}q_k=419081902756019011$. Use the exact sums $X_r,T_{1r},T_{2r}$ from \DHLdef{def:exterior_partition_interval_sums}. At $24$ places round each summand of $T_i$ down and each summand of $J_i^*$ up. Substitute these values in the reward of \DHLdef{def:five_prime_rewards} and round down at the same precision. This gives a lower reward since each rounded $T_i$ is positive. Use zero outside the stated row limits.

For $c=C_s+1-j$, round up the $35$ terms $(Q_m-Q_{m^-})/\gamma_{\eta_m}(z_{js})$ of \DLT{nested_cutoffs_exterior_cost_and_support} individually at $24$ places. For the remaining cost take the charges computed in Lemma~\ref{lem:initial_threshold_correction_sums}. Put $d_q=.01365-4hq$. By \DHLdef{def:five_prime_fourth_powers}, the combined addition on $U$ is
\[
 \Gamma_{10,jU}(T_{1,D_U+1-j}-T_{1c})+
 \sum_{q\in\mathcal Q}\Gamma_{2q,jU}
 (\frac{.01365}{d_q})^3
 (T_{2,\max(E_U,D_U-q^+)+1-j}-T_{2,D_U-q+1-j}).
\]
Indeed the indices of the second term satisfy $\max(E_U,D_U-q^+)<k+j\le D_U-q$. On other classes replace $U$ by $s$, omit the first term and sum only where $D_s-q>E_s$. Round the combined addition up at the same precision.

The $U$ cost vanishes for $j\le K$ since $2K\le E_U$. Thus retaining the full exterior lists on the overlap changes no cost. Substitution at each degree gives nonincreasing rewards in order $A,B',Z$ and nondecreasing costs in order $U,V,W,W'$. Multiply by the successive differences of the cumulative floors, using the total lower endpoint on the short side and the total upper endpoint on the exterior side for the last difference. Add the separate cost for $w_j$. Rounding each reward down and each cost up to integer units gives
\[
\begin{array}{crcr}
 A&275926693271762865014418601949941545&U&6753735938084762474589556728426394\\
 B'&3641600581487976470175678544288582&V&216423449959365493271822366632705\\
 Z&59592575011553512266167718479693&W&10958502845840637325599052686897\\
 &&W'&1261227538506857902285007767643
\end{array}
\]
By Lemma~\ref{lem:initial_threshold_cumulative_masses} and summation by parts the first three amounts bound the rewards below, and the other four bound the costs above. Add the early floor of Lemma~\ref{lem:initial_threshold_normalization} to the rewards and subtract the costs in Lemma~\ref{lem:initial_threshold_comparison}.
\end{proof}

\begin{definition}[Grade one with cancellation of marked terms]\label{def:grade_one_marked_cancellation}
Keep the profile, classes, degrees and offsets of \DHLdef{def:additional_short_piece_comparison}. Put $C_{W'}:=D_{W'}:=E_{W'}:=13593$. Use the lifts and tests of Definitions~\ref{def:marked_placements_exterior_lifts} and~\ref{def:marked_placements_test_vectors} at the positions of \DHLdef{def:marked_placements_positions}. Use the prices of \DLT{marked_cancellation_projection_comparison}.
\end{definition}
\begin{definition}[Projection limits]\label{def:marked_cancellation_projection_limits}
In Definitions~\ref{def:shortened_projection_last_position_of_row} and~\ref{def:shortened_projection_row_cutoffs} start $d(r)$ at $244$ and reset it to $227,209,192,175$ at $7086,7150,7202,7240$, respectively. Use $f_n:=1/\nu_n$ from \DLT{marked_placements_norm_ceilings}, $f_{244^+}:=z_i$ and $\alpha_i:=1-f_1$ on tested rows.
\end{definition}
\begin{definition}[Costs with shortened projections]\label{def:marked_cancellation_costs_with_shortened_projections}
Keep Definitions~\ref{def:five_prime_rewards} and~\ref{def:five_prime_exterior_costs} with \DHLdef{def:marked_cancellation_projection_limits}. Use $X_{b_n(r)}$ in $J_i^*$ and the ordinary cost $\sum_m(Q_m-Q_{m^-})/\gamma_{\eta_m}(z_{js})$ with \DHLdef{def:marked_placements_harmonic_lower_bound}. Keep the marked levels of \DHLdef{def:exterior_partition_two_degree_dependent_levels}.
\end{definition}
\begin{lemma}[Mixed estimates with the added grade]\label{lem:marked_cancellation_mixed_estimates_with_added_grade}
Lemmas~\ref{lem:marked_placements_mixed_entries} and~\ref{lem:marked_placements_short_entries} hold for Definition~\ref{def:grade_one_marked_cancellation}.
\end{lemma}
\begin{proof}
The short ranges of \DLT{additional_short_pieces_other_entries_for_classes} include all four-prime deletions by \DLT{marked_placements_deletion_terms}. The ordinary intersections follow from Lemmas~\ref{lem:additional_short_piece_ordinary_products} and~\ref{lem:marked_placements_ordinary_entries}. Indeed the decreasing affine bounds are unchanged. In the larger width case on $A_1$ against $V,W$ we have $z_A+1.5t<.741$ and $z_{js}+1.5t_j\le.8162-7099h/2<.688$. Hence the required sum is below $.741+.688+2(.518401)<2.466$. This proves the short assertion by the partition argument of \DLT{marked_placements_short_entries}.

For the mixed entries keep $p:=\min(m,n)$ with $m:=244$ for the base lift. At $W'$ we have $13593+244=13837$, so the classical range suffices. At $V,W$ the densities in \DLT{additional_short_pieces_other_entries_for_classes} suffice for $A_1$. On $A_0,B'$ use the same arguments as in \DLT{marked_placements_mixed_entries}.

For $A_1,U$ use $H:=(14664+p)h$ and $a:=.41959+4ph$ with $p$ in \DHLdef{def:marked_placements_positions}. The proof of \DLT{additional_short_pieces_removal_of_large_primes} is unchanged. In \DLT{additional_short_piece_bilinear_bound} evaluate the two low tests at $v=.49999,.5,.5165$. Their maximum is below $.99804$. For the other cells evaluate at $v=.5165,H$, $\theta=v\pm10^{-6}$, $e'=10^{-6},\delta+10^{-6}$ and $\gamma=a-10^{-7},1/2$. Use $\xi=2(\delta+10^{-6})$ and $\rho=\delta+\max(10^{-6},.0818+e'-2h_0)$ for upper bounds. The two incidence powers are below $-.10001,-.000092$, respectively, and the same substitutions give
\[
 \min(T,\gamma-e'-.0818)>.30008,\qquad
 \theta+e'<2\gamma,\qquad 2\theta-\gamma+e'<.65 .
\]
Thus the divisor construction still applies. In \DLT{additional_short_pieces_three_factors_after_removal} now $s_0\le.271912$. The bound $3(.0818)<14664h-.271912$ still permits insertion of the remaining prime. This supplies the extractions for the one- and three-factor estimates at the positions used in \DLT{marked_placements_mixed_entries}, including \DLT{marked_placements_mixed_estimates_at_last_position} at $244$.

The placement sums of Lemmas~\ref{lem:marked_placements_star_cancellation} and~\ref{lem:marked_placements_five_part_cancellation} are taken with the retained roots fixed. The additional grade test therefore leaves each cancellation intact. Apply \DLT{marked_placements_deletion_terms} to the deletions and the vanishing primitive pairing of \DLT{additional_short_pieces_prime_and_signed_entries} to the remaining mean, as in \DLT{marked_placements_mixed_entries}.
\end{proof}
\begin{lemma}[Comparison with the shortened projections]\label{lem:marked_cancellation_projection_comparison}
\DLT{five_prime_seven_pieces} holds with Definitions~\ref{def:grade_one_marked_cancellation}--\ref{def:marked_cancellation_costs_with_shortened_projections}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&869&655&771&728&1309&1260&1134&1717\\
 b_k'&1149&971&1057&1099&1055&1207&2322&2161\\
 c_k'&1807&553&734&707&385&395&522&506\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1224&1264&1171&997&977&961&993&925\\
 b_k'&1864&1721&1561&1398&1361&1357&1350&1342\\
 c_k'&441&482&509&501&540&609&670&723\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&980&949&1012&1032&1068&1090&938&1123\\
 b_k'&1351&1357&1372&1372&1362&1364&1366&1373\\
 c_k'&779&822&861&885&892&905&913&914\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1035&1167&1027&1395&793&1237\\
 b_k'&1385&1385&1390&1386&1381&1386\\
 c_k'&921&926&929&915&922&915
\end{array}
\]
In particular $750000000000000q_{7000}=346206065999197$.

Write $c:=C_s+1-j$. For $c\le K$ a nonzero limiting entry against $D_m$ requires $r\ge c+\min(m,n)$ by \DLT{marked_cancellation_mixed_estimates_with_added_grade}. If $n<m$ then $b_n(r)\ge r-n\ge c$. Otherwise $c+m\le K$ and $b_n(r)\ge b(c+m)\ge p_m$ since $b$ increases. For the base lift $r\ge c+n$ is necessary. All contributing coefficients are therefore constant on $k\ge b_n(r)$.

As $d(r)\le244$, the $p_m$ increase weakly to $p_{244}=c$. Hence $Q_m$ increases weakly to $X_c$. Use the intersections of \DLT{marked_placements_ordinary_entries} in the expansion of \DLT{nested_cutoffs_exterior_cost_and_support}. The coefficient of the final reciprocal length is zero since $X_c-Q_{244}=0$. The other differences are nonnegative, giving the ordinary cost of \DHLdef{def:marked_cancellation_costs_with_shortened_projections}. For $c>K$ the piece is absent.

The change of the $W'$ cutoff affects no marked piece. Lemmas~\ref{lem:additional_short_pieces_prime_and_signed_entries} and~\ref{lem:additional_short_pieces_other_entries_for_classes} still give the signed entries and the seven penalties of \DLT{short_piece_grade_one_comparison}. Apply the projections of Lemma~\ref{lem:variable_last_position_comparison} with \DLT{marked_cancellation_mixed_estimates_with_added_grade}. The reciprocals decrease to $1/1.806264>.414$, so the increments through $f_{244^+}$ are nonnegative. The minimization in \DLT{five_prime_seven_pieces} gives the claim.
\end{proof}
\begin{lemma}[Prime score with shortened projections]\label{lem:marked_cancellation_prime_score}
For Definition~\ref{def:grade_one_marked_cancellation} we have
\[
 10^{36}P\ge 997150720425645597567548938778114447.
\]
\end{lemma}
\begin{proof}
Use the sums of \DHLdef{def:exterior_partition_interval_sums} with the nodes of \DLT{marked_cancellation_projection_comparison}. Use all $35$ positions in \DHLdef{def:marked_cancellation_projection_limits}. In units of $10^{-24}$ round each term of $T_i$ down and each term of $J_i^*$ up, then round the resulting reward down. The lower $T_i$ are positive on used rows. Round the ordinary cost terms up individually and the combined correction up once per degree and class, with the same precision. The seven charges are those of \DLT{short_piece_grade_one_comparison} since $J=7098$ and the marked levels are unchanged.

At each degree the rounded rewards are nonincreasing in short order and the costs are nondecreasing in exterior order. The $U$ cost is zero through $K$. Use the mass differences and separate $W'$ charge of \DLT{short_piece_cumulative_masses} as in \DLT{additional_short_pieces_prime_score_with_grade_one}. Rounding the products to integer units of $10^{-36}$ down on the short side and up on the exterior gives
\[
\begin{array}{crcr}
 A&276512594119894164379046690886087852&U&6695933691020122852023724645013172\\
 B'&2238317289171729430760181814167676&V&84240628690550431641764010583440\\
 Z&65359004837954450905112218899473&W&125827684124500294246405652578268\\
 &&W'&566060772212936037519425453143
\end{array}
\]
Add the three rewards to $725241018076349135820786367592587469$ from Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} and subtract the four costs in \DLT{marked_cancellation_projection_comparison}.
\end{proof}

\begin{definition}[Short rows through the last degree]\label{def:terminal_short_rows}
For $e<i\le K$ take $A$ passing $J_{1.58}(.059)$ in grades zero and one. Require $n(.059)\le2$ and $n(.0657)\le1$ in grade zero and $n(.059)\le1$ in grade one. On the rest use $B',Z$ in the order of \DHLdef{def:distribution_ranges_short_classes}.
\end{definition}
\begin{definition}[Exterior tests on the two grades]\label{def:terminal_short_rows_exterior_tests_on_two_grades}
For $j>J$ use \DHLdef{def:additional_short_pieces_exterior_restriction} with the additional condition $n(.0974)\le1$ on grade zero of $V$. Remove $A$ through $K$ as in \DHLdef{def:separate_limits_pieces}.
\end{definition}
\begin{definition}[Comparison with the enlarged short class]\label{def:enlarged_short_class_comparison}
Use Definitions~\ref{def:grade_one_marked_cancellation}--\ref{def:marked_cancellation_costs_with_shortened_projections} with Definitions~\ref{def:terminal_short_rows} and~\ref{def:terminal_short_rows_exterior_tests_on_two_grades} and the prices of Lemma~\ref{lem:enlarged_short_class_comparison}. Keep the row limits and offsets, in particular offset zero on both grades of $A$.
\end{definition}
\begin{lemma}[Four large primes]\label{lem:terminal_short_rows_four_large_primes}
For $i+j\le H/h$, $H\ge.52131$, $A,U$ gives $D(2,H)$ and order three after removing primes above $x^{.059}$.
\end{lemma}
\begin{proof}
Use $Q,F,Y$ as in \DLT{additional_short_pieces_removal_of_large_primes}. The tests through $.059$ remove at least $(1.58+1.42)\lambda$ strictly below a pivot of exponent $\lambda$ in that range. The same argument gives $Q/F\in D_3(Y)$ and suffices for the small pivots of $Q$ at order two.

Write $f_1\ge f_2\ge f_3\ge f_4$ for the prime exponents in $F$, padding with zeros. Since $y\ge\lambda$, their bounds are obtained by sorting the union of one pair from each of the two lists
\[
 A:\quad (.0985,.0657),\ (.1303,0),\qquad
 U:\quad (.0985,.0818),\ (.1303,.074).
\]
Repeated factors in the lists only enlarge these bounds. Thus $f_1+f_2\le.2606$, $f_3\le.0818$, $f_4\le.0657$, and the first three sum to at most $.3346$. When four occur the first two sum to at most $.1303+.0985$. In particular
\[
 f_1+f_2+f_4\le.2945,\qquad \log_x F\le.1642+.2043=.3685.
\]
For one, two, three or four primes in the inclusive tail, the bounds for its exponent plus twice the pivot exponent are respectively
\[
 3(.1303),\quad 4(.1303),\quad .3346+2(.0818),\quad .3685+2(.0657).
\]
Each is at most $.5212$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}. Both grades of $A$ meet the tests for $U$ irrespective of degree, so this also treats $A,A$.
\end{proof}
\begin{lemma}[Omitting the third prime]\label{lem:terminal_short_rows_omitting_third_prime}
\DLT{additional_short_piece_bilinear_bound} holds on $A,U$ at the heights of Lemmas~\ref{lem:additional_short_pieces_prime_and_signed_entries} and~\ref{lem:marked_cancellation_mixed_estimates_with_added_grade}.
\end{lemma}
\begin{proof}
Keep the degree restriction at each height. Use \DLT{terminal_short_rows_four_large_primes} at order two for $v\le.5165$. For larger $v$ put $F$ in $r$ as in \DLT{additional_short_piece_bilinear_bound}. Since $\gamma\ge.3999999$ and $\theta>.51649$, the target $\gamma-\epsilon-\log_x F$ lies between zero and $\log_x(Q/F)$. This gives singly dense $r_0$ and $q$.

If $\log_x F\le T$, take all of $F$ in $d$ and put $z:=0$. Otherwise there are at least three primes. Omit just the third largest from $d$, retaining the fourth if present, and put $z:=f_3$. Fill from $r_0$ to the total target $\min(T,\gamma-e'-z)$. This target exceeds $.30006$ by Lemmas~\ref{lem:additional_short_piece_bilinear_bound} and~\ref{lem:marked_cancellation_mixed_estimates_with_added_grade}, whereas the included exponent is at most $.2945$ in the omission case. When $z=0$ the target is $T$ since $2h_0>e'$. Subtracting the included exponent leaves a target in $[0,\log_x r_0]$. Hence
\[
 \epsilon\le\rho\le\delta+\max(\epsilon,z+e'-2h_0).
\]
The large part is determined by $r$. Freeze sizes on the same dyadic blocks and take one $d$ per $r$ as in \DLT{additional_short_piece_bilinear_bound}. The two divisors of $q$ and the bound for $\xi$ are unchanged. Since $z\le.0818$, the endpoint calculations there and in \DLT{marked_cancellation_mixed_estimates_with_added_grade} give the same strict savings.
\end{proof}
\begin{lemma}[Second extraction from a singly dense complement]\label{lem:singly_dense_complement_second_extraction}
The one- and three-factor estimates hold on $A,U$ at zero and all mixed positions and on short $A,A$ pairs.
\end{lemma}
\begin{proof}
Use $H:=(14664+n)h$ on $A,U$ and $H:=.524$ on the short pair. Take $s_0$ from \DHLdef{def:distribution_ranges_extraction} on $U$ and $.26173$ on the short pair. \DLT{distribution_ranges_one_smooth_variable} uses only single density and the bilinear estimate, with the smooth thresholds of Lemmas~\ref{lem:separate_limits_short_ranges}, \ref{lem:distribution_ranges_one_smooth_variable}, \ref{lem:extended_positions_additional_bilinear_ranges} and~\ref{lem:marked_placements_mixed_estimates_at_last_position}. For the short bilinear estimate we may take the terminal height $14528h$ and $a:=.4$ in \DLT{terminal_short_rows_omitting_third_prime}, since $2K=14500$ and either side passes the $U$ tests.

Above the classical cutoff start the first extraction in \DLT{distribution_ranges_three_smooth_variables} with the largest two primes in $F$ or all of $F$ if fewer occur. The target fits because
\[
 f_1+f_2\le.2606<s_0,\qquad s_0+f_3+f_4\le.419412<.49999.
\]
Fill to $s_0$ from $Q/F$ by \DLT{terminal_short_rows_four_large_primes}, leaving a doubly dense factor $m$ of $Q/F$. Put $Y':=x^\delta$ and denote the extracted exponent by $s\in[s_0-\delta,s_0]$.

It suffices to retain order one in the full complement. We have
\[
 \max(2f_4+f_3,2f_3)\le.2132<.524-.271912\le\theta+\delta-s,
\]
where the first step follows from \DLT{terminal_short_rows_four_large_primes}, the second is numerical and the third uses $\theta\ge v-10^{-6}$ and $s\le s_0$. Thus the fourth prime, if present, is at most $Y'm$ since $\log_x m=\theta-s-f_3-f_4$. After its insertion the third is at most $Y'$ times the enlarged factor. The order-one insertion rule in Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives a singly dense complement.

In the sixth moment of \DLT{distribution_ranges_three_smooth_variables} the only further choice is a divisor at target $M^{6/7}$ before removing frequency factors. The complementary exponent $u=\theta-s$ exceeds $6w/7$ by the power checks of Lemmas~\ref{lem:distribution_ranges_power_savings}, \ref{lem:separate_limits_short_ranges}, \ref{lem:residual_powers_at_two_further_positions} and~\ref{lem:marked_placements_mixed_estimates_at_last_position}. Choose this divisor in $[M^{6/7}/Y',M^{6/7}]$. Removing its intersection with $bgf$ gives $D'$ with
\[
 (D')^{-1}+(D'/M)^6\le (bgfY'+1)M^{-6/7}.
\]
No density of the quotient is used thereafter. The central and moving powers and divisor summations in Lemmas~\ref{lem:distribution_ranges_three_smooth_variables} and~\ref{lem:marked_cancellation_mixed_estimates_with_added_grade} therefore apply without a change in the width.
\end{proof}
\begin{lemma}[Prime and correction entries on the enlarged rows]\label{lem:enlarged_rows_prime_and_correction_entries}
Lemmas~\ref{lem:ordinary_lifts_short_entries}, \ref{lem:ordinary_lifts_exterior_entries} and~\ref{lem:five_prime_restriction_on_largest_pair} hold for Definition~\ref{def:enlarged_short_class_comparison}.
\end{lemma}
\begin{proof}
The new cuts have null boundary by Lemma~\ref{lem:mixed_comparison_splitting_lists}. On $A,U$ use Lemmas~\ref{lem:terminal_short_rows_omitting_third_prime} and~\ref{lem:singly_dense_complement_second_extraction} at $14664h$ for $p-b_1$ as in Lemma~\ref{lem:ordinary_lifts_signed_estimate}. For $b_1-b_2$ group the largest pair down to $.41365$ at $14623h$ and for $b_2$ down to $.4-o(1)$ at $14528h$. Use the intermediate cutoffs in \DHLdef{def:additional_short_pieces_heights} on each of the seven pieces, exactly as in \DLT{additional_short_pieces_prime_and_signed_entries}. For two $A$ pieces the same discrepancy estimates hold through $2K$, retaining the primitive main terms of Lemma~\ref{lem:ordinary_lifts_short_entries} on the diagonal.

All other short pairs involving $A$ have degree sum at most $K+J=14348$. In the inclusive tail argument of Lemma~\ref{lem:mixed_comparison_one_side_of_pairing} the $A$ test suffices through $.059$. At higher pivots a contributing $A$ side costs at most $\max(2(.1303),.0985+2(.0657))=.2606$ including the pivot. Thus the tail plus pivot is at most $Jh+.2606$ or, without such a contribution, $Kh+.1705$. Both are below $.51844$. This gives $D(1,.51844)$ and the short argument of \DLT{separate_limits_short_ranges} applies.

For $A,V$ use order two at $H\ge.52131$ when the degree sum is at most $H/h$. Through $.059$ the two tests suffice. Above it the $V$ tail is at most $.2255$. If $A$ contributes twice, the inclusive tail plus twice the pivot is at most $.0985+3(.0657)+.2255=.5211$. With no $A$ contribution use $.2255+2(.1303)$. With one and $\lambda\le.0818$ use $.1303+.2255+2(.0818)$. Above $.0818$ at most two factors come from $V$ since $3(.0818)>.2255$. Two require grade zero, with the smaller at most $.0974$, giving $.1303+.0985+3(.0974)=.521$. Otherwise use $4(.1303)=.5212$.

On $A,W$ use order one for $H\ge.51844$. The higher pivot bounds are $.2578+.2606=.5184$ and $.296+.1705$. The new pieces rejected from $V$ pass the $W$ tail test. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} and use the prime and signed ranges of \DLT{additional_short_pieces_other_entries_for_classes} with \DLT{five_prime_bilinear_range_for_selected_piece} for the restricted differences. For $W'$ even $13593+244=13837$ is classical. The remaining $B',Z$ rows are restrictions of the former rows. The exterior main terms vanish by disjointness and \DLT{distribution_ranges_partition}.
\end{proof}
\begin{lemma}[Intersections and mixed tests]\label{lem:terminal_short_rows_intersections_and_mixed_tests}
Lemmas~\ref{lem:marked_placements_ordinary_entries}, \ref{lem:marked_placements_mixed_entries} and~\ref{lem:marked_placements_short_entries} hold with Definition~\ref{def:enlarged_short_class_comparison}.
\end{lemma}
\begin{proof}
First consider the ordinary intersections. Against an ordinary $U$ we have $j\ge7415$. Apply the $B',U$ calculation of Lemma~\ref{lem:ordinary_levels_pairs} to $A,U$ since $z_A=z_{B'}$ at the same degree. For $T\ge.52131$ use \DLT{terminal_short_rows_four_large_primes} at $H:=T$, and below it use the single density from $U$ in Lemma~\ref{lem:ordinary_levels_density_with_exterior_piece}.

Against $V,W$ take $g:=\max(.000041,.518401-T)$ by the tail estimates of Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries}. With the larger width the required sum is below $.741+.688+2(.518401)<2.466$ as in \DLT{marked_cancellation_mixed_estimates_with_added_grade}. For $W'$ use direct counting and for $Z$ use $K+6489<13837$. On $A,A$ and $A,B'$ take $g:=.000041$. At $T\ge.499995$ and pivots above $.059$ the tail plus pivot on $A,A$ is bounded by $2(.1642)+.1303$. Against $B'$ use $.1642+Jh+.0663$ through $.0663$ and $3(.1303)$ above it. All three are below $.499995$. The tests of $A$ suffice at smaller pivots. The remaining level inequalities and harmonic lengths of Lemmas~\ref{lem:ordinary_levels_remaining_pairs} and~\ref{lem:marked_placements_ordinary_entries} are unchanged.

Use the short ranges of Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries}. On two $A$ pieces take $a:=.4$ in the short alternatives and apply Lemmas~\ref{lem:terminal_short_rows_omitting_third_prime} and~\ref{lem:singly_dense_complement_second_extraction}. The rough partitions and deletion terms in \DLT{marked_placements_short_entries} are independent of the class restrictions. Hence distinct rows are orthogonal in the limit, with the same squared norm bounds per unit mass on each diagonal.

For mixed tests take $p:=\min(m,n)$ as in \DLT{marked_cancellation_mixed_estimates_with_added_grade}. The placement sums in Lemmas~\ref{lem:marked_placements_star_cancellation} and~\ref{lem:marked_placements_five_part_cancellation} are still taken at fixed retained roots. On $A,U$ use Lemmas~\ref{lem:terminal_short_rows_omitting_third_prime} and~\ref{lem:singly_dense_complement_second_extraction} at $(14664+p)h$. For $A,V$ and $A,W$ the respective orders two and one proved in Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries} suffice at $(C_s+p)h$. On $B'$ keep the shift $182$. Thus the alternatives, balanced cuts and deletions in \DLT{marked_placements_mixed_entries} apply. The retained mean vanishes by \DLT{distribution_ranges_partition}.
\end{proof}
\begin{definition}[Size charges after the count tests]\label{def:terminal_short_rows_size_charges_after_count_tests}
For $k=6,7,8$ use \DHLdef{def:initial_threshold_conditional_inputs} with the cap $b$ in $n(b)\le1$ for each grade of $A,B',U$ and grade one of $V$. Use the smaller of $X_{ikl}$ and the upper integer for Lemma~\ref{lem:initial_threshold_restricted_charge} in \DHLdef{def:mixed_evaluation_failure_sums}.
\end{definition}
\begin{lemma}[Cumulative bounds for the enlarged classes]\label{lem:enlarged_class_cumulative_bounds}
\DLT{separate_limit_evaluation_partial_sums} holds with the floors below before removal of $A$.
\end{lemma}
\begin{proof}
Start each individual test with $g_i,h_i'$ in grades zero and one, respectively, from Lemma~\ref{lem:radial_adjustment_directed_mass_bounds}. Use \DHLdef{def:profile_evaluation_mass_lists} on $B',U$. On $A$ subtract the count charges $N_{i0}(.059,3)+N_{i0}(.0657,2)$ in grade zero and $R_i(.059)$ in grade one. On $V$ subtract $N_{i0}(.0974,2)$ and $R_i(.0818)$, respectively. These suffice by Lemmas~\ref{lem:mixed_evaluation_large_factor_counts} and~\ref{lem:short_piece_cumulative_masses}, since grade one already contains a factor above $.0985$.

Subtract the nine size charges of \DHLdef{def:profile_evaluation_size_charges} with \DHLdef{def:terminal_short_rows_size_charges_after_count_tests} and take positive parts. Indeed $b_k\le.05<b$ in every added test, so the cell majorants apply at both caps. After the count exclusions at most one factor exceeds $b$. In grade zero the constant and linear terms suffice, and in grade one only the linear term is needed, exactly as in Lemma~\ref{lem:initial_threshold_restricted_charge}. Use its forward difference with the positive node rounded up to units of $1/Q$. Take the minimum before multiplying by the threshold factor.

Include $.0657,.0974$ in the recurrence of \DLT{degree_masses_mass_and_budget}. All new inputs are below $1.04$ since the tilted nodes are at most $1+1/1024+1/Q$ and the two new count polynomials have $s_f<1$ at $z\le.02$. Each new central numerator has absolute value below $2I_0'$ by integer comparison, with absolute multipliers summing to at most $20000$ for each new difference. Apply Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with $I>.63$ as in Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} and round by \DHLdef{def:mixed_widths_directed_endpoints}.

In units of $10^{-36}$ the two $A$ floors on $e<i\le K$ sum separately to
\[
 288754360155487116455450050207661687,\qquad 2421656102821821835357831338754941.
\]
Taking the grade-wise maxima in \DHLdef{def:mixed_evaluation_cumulative_floors} gives the cumulative lower sums on $e<i\le K$ and $J<j\le N$, respectively,
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&291176016258308938290807881546416628&292963015860386770321605762287928957\\
 U,V&19242030198133817609990504190378182&19263599256424149230627620220496271
\end{array}
\]
Each maximum bounds the union below. Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} gives the same separate upper sum $511057539767072172163395$ for $W'$.
\end{proof}
\begin{lemma}[Comparison on the enlarged short class]\label{lem:enlarged_short_class_comparison}
\DLT{five_prime_seven_pieces} holds with Definition~\ref{def:enlarged_short_class_comparison}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&881&621&778&762&1322&1258&1164&1739\\
 b_k'&1103&920&1014&1057&1011&1172&2347&2191\\
 c_k'&2009&556&725&720&375&400&525&513\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1243&1275&1183&1000&979&961&996&920\\
 b_k'&1891&1732&1569&1399&1360&1356&1349&1340\\
 c_k'&445&484&511&501&540&608&669&722\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&980&947&1013&1039&1059&1065&951&1144\\
 b_k'&1352&1359&1378&1379&1371&1372&1370&1378\\
 c_k'&779&822&864&889&898&908&914&918\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1067&1208&1076&1466&797&1345\\
 b_k'&1390&1389&1392&1390&1386&1387\\
 c_k'&923&928&931&921&916&916
\end{array}
\]
For example $300000000000000q_{7000}=139741640230231$. The projection limits and the support condition $r+j\le C_s+\min(m,n)$ for vanishing mixed entries are unchanged by \DLT{terminal_short_rows_intersections_and_mixed_tests}. Thus the support argument and the expansion in nonnegative differences of \DLT{marked_cancellation_projection_comparison} give the ordinary cost, with $Q_{244}=X_c$ for $c\le K$.

Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries} gives the restricted signed entries. Every marked $U$ piece has degree at least $14529-K=7279>K$ and is unaffected by the removal of $A$. The other marked pieces still have degree above $J$ and tail at most $.2578$. Hence \DLT{five_prime_two_levels_on_one_exterior_sum} applies with the same seven penalties. Use \DLT{five_prime_row_penalty_on_single_piece} and the minimization in \DLT{marked_cancellation_projection_comparison}.
\end{proof}
\begin{lemma}[Prime score with two short grades through $K$]\label{lem:two_short_grades_prime_score}
For Definition~\ref{def:enlarged_short_class_comparison} we have $10^{36}P\ge 997326626965665969531009847604067703$.
\end{lemma}
\begin{proof}
Use the sums of \DHLdef{def:exterior_partition_interval_sums} at the nodes of Lemma~\ref{lem:enlarged_short_class_comparison}, with all $35$ positions in \DHLdef{def:marked_placements_positions}. In units of $10^{-24}$ round each term of $T_i$ down, each term of $J_i^*$ up and the resulting reward down. The used lower $T_i$ are positive. Round the ordinary cost terms up separately and the combined correction up once per degree and class as in \DLT{marked_cancellation_prime_score}.

The $4{,}815$ rounded rewards are nonincreasing in class order at each degree, and the $4{,}376$ costs are nondecreasing. Both grades of $A$ pass the $U$ tests, and $2K\le E_U$ makes the $U$ cost zero on the overlap. Thus use the full cumulative bounds of Lemma~\ref{lem:enlarged_class_cumulative_bounds}. Take successive differences, completing with $l_i$ on the short side and $u_j$ on the exterior, and charge $W'$ separately. Rounding each product down for rewards and up for costs in units of $10^{-36}$ gives
\[
\begin{array}{crcr}
 A&277325466851578075871631949113624145&U&6764724329984646995865561895333038\\
 B'&1673146940792786577213361204836963&V&77878068908122018236775556487164\\
 Z&56526279014202453361775721099027&W&126358170398221858421886948789398\\
 &&W'&570612777240319459381627470301
\end{array}
\]
In Lemma~\ref{lem:enlarged_short_class_comparison} use the early sum of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds}. Add the three rewards and subtract the four costs.
\end{proof}

\begin{definition}[All short positions]\label{def:all_short_positions}
Let $\mathcal M$ be the list in \DHLdef{def:marked_placements_positions}. For $1\le n\le244$ put $M(n):=\min\{m\in\mathcal M:m\ge n\}$ and $a_n:=.41959+4nh$. Use $\chi_{M(n)}$ of \DHLdef{def:marked_placements_deletion}, setting it to zero also when a nonempty proper subset has size in $[a_n,1-a_n]$. Denote the result by $\psi_n$.
\end{definition}
\begin{definition}[Tests on the enlarged short class]\label{def:enlarged_short_class_position_tests}
Use Definition~\ref{def:enlarged_short_class_comparison} with $\psi_n$ on $A,B'$ in \DHLdef{def:marked_placements_test_vectors}. Write $\tau'_n$ for this vector. Keep the exterior lifts at $m\in\mathcal M$ and the final cutoff, using $m:=244$ for its support bound.
\end{definition}
\begin{lemma}[Intermediate bilinear estimates]\label{lem:all_short_positions_intermediate_bilinear_estimates}
In \DLT{terminal_short_rows_intersections_and_mixed_tests} the bilinear estimate holds for $1\le p\le244$, $r+j\le C_s+p$ and $a_p-10^{-7}\le\gamma\le1/2$.
\end{lemma}
\begin{proof}
On $A,U$ take $H:=(14664+p)h$. On $A,V$ and $B',U$ take $H:=(14482+p)h$, and on the other pairs with $V,W$ take $H:=(14386+p)h$. These are admissible by Lemmas~\ref{lem:terminal_short_rows_four_large_primes}, \ref{lem:enlarged_rows_prime_and_correction_entries} and~\ref{lem:distribution_ranges_other_rows}, since $B'$ has offset $182$. For $W'$ use $13593+244=13837$ as in Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries}.

Take $v,\omega,\delta$ as in \DHLdef{def:distribution_ranges_subdivisions}, including $.5165$ on $A,U$. Write $\epsilon:=10^{-6}$, $\sigma:=.5000001-a_p$. In order of the three heights use the direct tests of \DLT{distribution_ranges_bilinear_range} through $.5165$, through $H$ for $p\le45$ and $.501$ otherwise, and through $H$, respectively. For each integer $p$ insert $.49999,.5$ and the upper endpoint for $v$. The maxima of $68\omega+14\delta$ and the respective second tests $56\omega+16\delta+4\sigma$ at order two or $54\omega+15\delta+5\sigma$ at order one are bounded by $.99798,.99358,.99922$.

For the first two heights above the direct range put $h_0:=2\theta-1+e'$. Use the divisors of \DLT{terminal_short_rows_omitting_third_prime} at the first height and those of \DLT{distribution_ranges_bilinear_range} at order two at the second. Evaluate at both endpoints for $v$, $\theta=v\pm\epsilon$, $e'=\epsilon,\delta+\epsilon$ and both endpoints for $\gamma$. In the first case take the upper bounds
\[
 \xi\le2(\delta+\epsilon),\qquad
 \rho\le\delta+\max(\epsilon,.0818+e'-2h_0).
\]
In the second take $\rho\le\delta+\epsilon$, splitting at $\gamma=1-v-.00001$ and including both values $1-\theta-\gamma,1-2\gamma+e'$ of $\xi$ there, respectively from below and above. The bounds in the two cases are
\[
\begin{array}{r|rr}
 &14664&14482\\ \hline
 4h_0-2\gamma+.5+(3\xi+\rho)/2&<-.10004&<-.07954\\
 10h_0-5\gamma+1.5+2.5(\xi+\rho)&<-.000163&<-.00983
\end{array}
\]
The same substitutions give $\theta+e'<2\gamma$, $2\theta-\gamma+e'<.641$ and $2h_0+\delta+\epsilon<\gamma$. At the first height $\min(\gamma-2h_0-\epsilon,\gamma-e'-.0818)>.30009$, sufficient for retaining the fourth prime. Each upper test is affine or a maximum of affine functions on each piece, so the endpoint checks suffice. The remaining savings and the dyadic choices follow as in Lemmas~\ref{lem:additional_short_piece_bilinear_bound} and~\ref{lem:distribution_ranges_bilinear_range}.
\end{proof}
\begin{lemma}[Mixed entries at each integer]\label{lem:all_short_positions_mixed_entries_at_each_integer}
\DLT{terminal_short_rows_intersections_and_mixed_tests} holds for $\tau'_n$ with mixed cutoff $C_s+\min(m,n)$ and diagonal factor $1+\sum_{q\ge2}\|\psi_n\|_{L^2(\mu_q)}^2$.
\end{lemma}
\begin{proof}
The parent mixed entry vanishes since $M(n)\ge n$. In the difference there is a witnessing subset in $[a_n,1-a_n]$. On distinct prime factors choose the first such subset in index order. Evaluate every other multiplier on these same labels. There are at most eleven labels by $12b_{M(n)}>1$. For a lift use its subset expansion as in \DLT{marked_placements_deletion_terms}. The prime atom never contributes to the difference.

Group the witnessing subset against its complement, taking the smaller side for $\gamma$. At $p:=\min(m,n)$ this gives $\gamma\ge a_p-o(1)$. Use Lemma~\ref{lem:all_short_positions_intermediate_bilinear_estimates} on mixed pairs and the short bilinear estimates of \DLT{terminal_short_rows_intersections_and_mixed_tests} on short pairs, since $a_n>.4$. For two changed tests expand both differences, choosing a witness from either required change in the product of the differences. Every new boundary is at most $.455$ or at least $.545$. The old block weights and four-prime deletions use their original cuts, so Lemma~\ref{lem:extended_positions_rough_factors} permits box separation and removal of repetitions as in \DLT{marked_placements_short_entries}. The independent mean vanishes on distinct rows and on the exterior by \DLT{distribution_ranges_partition}. On a diagonal the expansion gives the squared modified multiplier times the row mass in the ordered mean.
\end{proof}
\begin{definition}[Cell weights for a parent]\label{def:all_short_positions_cell_weights_for_parent}
Set $m:=M(n)$ and $D:=2000$. For $q=2,3,4$ take the regions of \DHLdef{def:restricted_multipliers_regions_on_slice} with $D\alpha_i=A_i+\xi_i$, $A_i:=\lfloor D\alpha_i\rfloor$, $k:=\sum_i\xi_i$. Let $V$ be the region volume, $d_A$ the tie factorial and $v:=10^5\chi_m$.
\end{definition}
\begin{definition}[Upper and lower sums]\label{def:all_short_positions_upper_and_lower_sums}
Use the block of \DHLdef{def:restricted_multipliers_choice_of_block} with cut $a_n$, writing $\lambda$ for the fraction above it. For $m\le45$ let $U_n$ sum $(1-\lambda)\lceil10^7DVv^2/(d_A\prod_i(A_i+\mathbf1_{i>q-k}))\rceil$. For $m\ge54$ let $R_n$ sum $\lambda\lfloor10^7DVv^2/(d_A\prod_i(A_i+1))\rfloor$.
\end{definition}
\begin{lemma}[First three composite orders]\label{lem:all_short_positions_first_three_composite_orders}
In units $10^{-17}$, $U_n$ bounds the retained mass above and $R_n$ bounds the removed mass below at orders two through four in their respective ranges.
\end{lemma}
\begin{proof}
For each $1\le k<q$ enumerate nondecreasing $A_i\ge Db_m$ with sum $D-k$, stopping each index at the floor of the remaining average. The vertices in Lemma~\ref{lem:restricted_multipliers_simplex_regions} give constant block floors on each interior. All cuts in $\chi_m$ use those floors, including \DHLdef{def:marked_placements_deletion}. In \DHLdef{def:marked_placements_coefficients} a floor $j$ corresponds to bin $\lfloor j/10\rfloor$. Thus $v$ is constant. Evaluate it with the signed entries of \DHLdef{def:marked_placements_signed_entries}, retaining all the parent deletions.

The largest block floor below $D/2$ with the prescribed tie rule gives the fraction $\lambda$ by the edge recursion in Lemma~\ref{lem:restricted_multipliers_fraction_above_cut}. Since $a_n\le a_m<u_m$, this counts only removed points where the parent is nonzero. Before ordering within ties, the retained fraction is at most $1-\lambda$. The product denominator is between $\prod_i(A_i+\mathbf1_{i>q-k})$ and $\prod_i(A_i+1)$ by \DLT{factorization_weights_squared_norms}. Use the first for an upper bound and the second for a lower bound. The original integrands with their exact restrictions are symmetric within ties, so division by $d_A$ is valid after summing over all regions, as in Lemma~\ref{lem:restricted_multipliers_norm_after_cut}. Rounding the coefficients outwards before multiplying by the fractions preserves both bounds.
\end{proof}
\begin{definition}[Fifth order through position $45$]\label{def:short_position_fifth_order_terms}
For $m\le45$ use Definitions~\ref{def:five_factor_cells}--\ref{def:five_factor_slices_magnitude_on_cell} at $b_m,u_m$ with $A_{36\mathrm c}$ and bins $\lfloor j/10\rfloor$. Put $s:=A_4+A_5$ and write $C(A)$ for the resulting magnitude in units $10^{-5}$.
\end{definition}
\begin{lemma}[Fifth order after the cut]\label{lem:all_short_positions_fifth_order_after_cut}
For $n\le45$ the fifth order is at most $10^{-17}Y_n$ as computed below. Higher orders vanish.
\end{lemma}
\begin{proof}
We have $3b_m>u_m$ by \DLT{marked_placements_parameter_bounds}. Every pair has size below $a_n$ on the new five-factor support, since its complementary triple exceeds $a_n$. At any higher order a triple and its complement both exceed $a_n$, which is excluded.

Enumerate the same floors with $q=5$ and $k=1,2,3,4$. Apply \DLT{five_factor_slices_partition_bounds} with $c_m,l_m,t_m$ of Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms} and the coefficients and bins of \DHLdef{def:short_position_fifth_order_terms}. Indeed every singleton is below $u_m-b_m<2b_m$, every pair has its floor in \DHLdef{def:five_factor_slices_admissible_pair_floors} and every triple exceeds $1-u_m$. Thus the singleton and pair rules there apply, taking the allowed floors of two disjoint pairs independently. With $V_k,F_k$ from \DHLdef{def:five_coordinate_slice_fraction} take
\[
 Y_n:=\sum_{k,A} F_k(Da_n-s)
 \lceil\frac{10^7 D V_k C(A)^2}{24d_A\prod_i(A_i+\mathbf1_{i>5-k})}\rceil .
\]
The fixed pair of indices $4,5$ must satisfy the cut even within ties. Lemmas~\ref{lem:five_factor_slices_pair_integral} and~\ref{lem:five_factor_slices_partial_cells} give the claimed volume bound and rounding direction.
\end{proof}
\begin{lemma}[Integer norm ceilings]\label{lem:all_short_positions_integer_norm_ceilings}
The diagonal factor of Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer} is at most $10^{-9}v_n$ with the strictly increasing integers below.
\end{lemma}
\begin{proof}
For $1\le n\le244$ take
\[
 v_n:=\begin{cases}
 10^9+\lceil(U_n+Y_n)/10^8\rceil & n\le45,\\
 10^9\nu_{M(n)}-\lfloor R_n/10^8\rfloor & n\ge46.
 \end{cases}
\]
The first bound includes the prime atom and follows from Lemmas~\ref{lem:all_short_positions_first_three_composite_orders} and~\ref{lem:all_short_positions_fifth_order_after_cut}. For the second subtract only the removed mass through order four from \DLT{marked_placements_norm_ceilings}. The rest of the squared mass cannot increase.

For each parent through $45$, summing the rounded upper coefficients once per region or cell before applying the fractions gives
\[
\begin{array}{r|rr}
 m&q=2,3,4&q=5\\ \hline
 1&11626434533980110&346431084693473\\
 6&12340412747131315&359596731550824\\
 12&12933948162767079&370202144468222\\
 19&13992295513359069&401083949071209\\
 26&14838712180183664&435531599001619\\
 36&16367535387482783&470944417361416\\
 45&17969714309843755&500946908751523
\end{array}
\]
Substitute $Da_n=41959/50+37n/128$ in the two fraction formulas. In increasing order, accumulate $v_n,nv_n$ and take the minimum successive difference. This gives
\[
\begin{gathered}
 v_1=1117772853,\qquad v_{45}=1181572903,\qquad v_{244}=1804809351,\\
 \sum_n v_n=340126259300,\qquad \sum_n n v_n=45075139015190,\\
 \min_{n<244}(v_{n+1}-v_n)=314283.
\end{gathered}
\]
\end{proof}
\begin{definition}[Comparison at every short position]\label{def:all_short_positions_comparison}
Use Definition~\ref{def:enlarged_short_class_position_tests} with the prices of Lemma~\ref{lem:all_short_positions_recovery}. In \DHLdef{def:marked_cancellation_projection_limits} take $f_n:=10^9/v_n$ for every $1\le n\le244$, with successor $n+1$ through $243$. Keep $f_{244^+}:=z_i$, $d(r)$ and the $35$ exterior positions unchanged.
\end{definition}
\begin{lemma}[Recovery at all integer positions]\label{lem:all_short_positions_recovery}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:all_short_positions_comparison}.
\end{lemma}
\begin{proof}
Use these nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&884&616&780&760&1317&1265&1156&1741\\
 b_k'&1088&904&1000&1043&997&1161&2351&2201\\
 c_k'&1948&556&731&714&378&399&526&515\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1241&1275&1182&999&979&959&996&916\\
 b_k'&1894&1731&1570&1399&1360&1354&1347&1336\\
 c_k'&445&484&511&502&540&608&668&719\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&979&944&1011&1036&1058&1058&951&1140\\
 b_k'&1348&1354&1372&1373&1364&1364&1363&1370\\
 c_k'&777&819&861&885&894&903&910&912\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1065&1213&1050&1487&800&1340\\
 b_k'&1382&1380&1382&1379&1377&1377\\
 c_k'&917&922&923&916&910&908
\end{array}
\]
In particular $3000000000000000q_{7000}=1393901541029593$.

For an exterior class $s$ of degree $j$ let $c:=C_s+1-j$. By Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer} a nonzero limiting entry requires $r\ge c+\min(m,n)$. When $n<m$ this implies $b_n(r)\ge c$. When $m\le n$ we have $c+m\le K$ and $b_n(r)\ge b(c+m)\ge p_m$ by \DHLdef{def:shortened_projection_row_cutoffs}. For the base lift $b_n(r)\ge c$ in either case. Thus the constant coefficient argument in \DLT{marked_cancellation_projection_comparison} applies with the same exterior index set. No intermediate exterior charge is required.

On $A,B'$ take the successive orthogonal differences of Lemma~\ref{lem:variable_last_position_comparison} at every integer $n$. Pair each difference with $\tau'_n$ at that position. Its support cancels the exterior entry just proved constant. By Lemmas~\ref{lem:all_short_positions_mixed_entries_at_each_integer} and~\ref{lem:all_short_positions_integer_norm_ceilings} the square argument in \DLT{price_projection_recovery} applies with reciprocal $f_n$. Summation by parts now uses
\[
 J_i^*:=\sum_{n=1}^{244}\frac{f_n-f_{n^+}}{X_{b_n(r)}},
 \qquad \alpha_i:=1-f_1.
\]
All differences are nonnegative since $f_{244}>.414$. The $Z$ rows and the seven signed pieces of Lemma~\ref{lem:enlarged_short_class_comparison} are unchanged. Apply its minimization with the new $J_i^*$ and $\alpha_i$.
\end{proof}
\begin{lemma}[Prime score at all short positions]\label{lem:prime_score_at_all_short_positions}
For \DHLdef{def:all_short_positions_comparison} we have $10^{36}P\ge 997387830621026354451403813317550566$.
\end{lemma}
\begin{proof}
Form the interval sums of \DHLdef{def:exterior_partition_interval_sums} at the nodes of Lemma~\ref{lem:all_short_positions_recovery}. In units of $10^{-24}$ round the terms of $T_i$ down, the $244$ terms of $J_i^*$ on each tested row up and each resulting reward down. The used lower sums for $T_i$ are positive. In \DHLdef{def:marked_cancellation_costs_with_shortened_projections} round each ordinary term up over $m\in\mathcal M$ and the combined correction up once per exterior degree and class.

Checking the $4{,}815$ rewards and $4{,}376$ costs in class order at each degree gives nonincreasing rewards and nondecreasing costs. The $U$ cost on the overlap vanishes since $2K\le E_U$. Apply the cumulative bounds of Lemma~\ref{lem:enlarged_class_cumulative_bounds} by successive differences, completing with $l_i$ and $u_j$ as in Lemma~\ref{lem:two_short_grades_prime_score}. Round each reward product down and each cost product up in units of $10^{-36}$. The sums are
\[
\begin{array}{crcr}
 A&277370459215394557954543131410896303&U&6749054628781146322810393559868524\\
 B'&1673365948895424759701322045819936&V&77772797954006129737238903641532\\
 Z&56503142595928407502997475533783&W&126117033842038672345060906017068\\
 &&W'&571301631501366237311837759801
\end{array}
\]
In Lemma~\ref{lem:all_short_positions_recovery} add the three rewards to the early sum of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} and subtract the four costs.
\end{proof}

\begin{definition}[Extended short rows]\label{def:extended_short_rows}
Use \DHLdef{def:all_short_positions_comparison} with the prices of Lemma~\ref{lem:extended_short_row_recovery}. In Definitions~\ref{def:separate_limits_pieces} and~\ref{def:five_prime_rewards} take the row limits $7250,7068,6587$ for $A,B',Z$, respectively. Keep the short pieces, the exterior and the offsets unchanged.
\end{definition}

\begin{lemma}[Removal below a pivot]\label{lem:extended_short_rows_joint_removal_below_pivot}
\DLT{distribution_ranges_other_rows} holds on the rows of \DHLdef{def:extended_short_rows}.
\end{lemma}
\begin{proof}
Let $T:=t_i+t_j\le H$. Bound the inclusive tail $F$ as in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}. For $B',U$ the two tests of \DHLdef{def:distribution_ranges_thresholds} suffice through $.059$. For $.059<\lambda\le.0663$ use index $8$ on both sides. All factors counted by $S_8$ have exponent at most $.05$. Thus
\[
 F+2\lambda\le T-.0669-1.42(.059)+2\lambda
 \le T-.01808,
\]
where the first step follows by subtracting the two lower portions from their respective lists before combining the tails, and the second from $\lambda\le.0663$. This counts repetitions between lists before passing to the modulus. At higher pivots \DLT{distribution_ranges_other_rows} gives $.5212$ when $B'$ contributes and $.2043+2(.1303)$ otherwise, independently of $i$.

For $B',V$ and $B',W$ the single test through $.0663$ and the bound $\max(.2578+2(.1303),.296+.1705)$ above it are unchanged. For $Z,U$ use the $U$ test through $.059$. Above it the two possible grades on a contributing $U$ give a tail plus pivot on that side at most $\max(.0985+2(.0818),.1303+2(.074),2(.1303))=.2783$. Hence $F+\lambda\le\max(6587h+.2783,.296+.1705)<.51844$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} in every case.
\end{proof}

\begin{lemma}[Pairings for the additional rows]\label{lem:additional_short_row_pairings}
Lemmas~\ref{lem:enlarged_rows_prime_and_correction_entries} and~\ref{lem:all_short_positions_mixed_entries_at_each_integer} hold for \DHLdef{def:extended_short_rows}.
\end{lemma}
\begin{proof}
The additional rows were already short since $7068<J$. On $Z$ against any short piece the degree sum is at most $6587+K=13837$. For $B'$ against $A$ use the bound $Jh+.2606$ of Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries} when $A$ contributes above $.059$ and $Kh+.1705$ otherwise. Against another short piece outside $A$ both degrees are at most $J$. The $B'$ test suffices through $.0663$ and above it use $Jh+.2606$ or $Jh+.1705$. All these bounds are below $.51844$, and $K+J=14348$. Thus the short prime and largest-pair arguments of Lemmas~\ref{lem:ordinary_lifts_short_entries} and~\ref{lem:enlarged_rows_prime_and_correction_entries} apply.

For exterior entries put $r:=i+o_g$. We still have $r\le K$. On $B',U$ the unshifted sum at the first cutoff is at most $14664-182=14482$. On $B'$ against $V,W$ and on $Z$ against $U$ it is at most $\max(14482-182,14664-646)=14300$. The other new pairs are classical since $14482-646<13837$ and $C_{W'}=13593$. Apply Lemma~\ref{lem:extended_short_rows_joint_removal_below_pivot} at the heights of Lemmas~\ref{lem:ordinary_lifts_exterior_entries} and~\ref{lem:five_prime_bilinear_range_for_selected_piece}. The restricted differences in \DLT{five_prime_restriction_on_largest_pair} use only $k-r$ and the same offsets. For a mixed test at position $p$ the upper sums on $B'$ increase by at most $p$, so the second and third heights of Lemma~\ref{lem:all_short_positions_intermediate_bilinear_estimates} suffice. No mixed test is assigned to $Z$.

For ordinary intersections on $B',U$ use Lemma~\ref{lem:extended_short_rows_joint_removal_below_pivot} with $H:=T$ when $T\ge.52131$ and the single density from $U$ otherwise, as in Lemma~\ref{lem:ordinary_levels_pairs}. On $Z,U$ we have $z_Z+2t\le.489+6587h<.728$, so $\nu\ge2T-.578-o(1)$. In that lemma use $a_0:=.578$. The upper divisor target is at most $.578-T+.000062+o(1)<.079$ for $T\ge.499995-o(1)$, and the first two exponents are at most $-.132969$ and $-.265918$ before the stated error. The third stays $-.00002$.

On $Z$ the bound $.489-t$ is below both $.74995-1.75t$ and $.95730-2.5t$ through $6587h$. Against $A,B'$ use $13837h<.499995$. For the remaining $B'$ pairs the estimates of Lemmas~\ref{lem:ordinary_levels_remaining_pairs}, \ref{lem:marked_placements_ordinary_entries} and~\ref{lem:terminal_short_rows_intersections_and_mixed_tests} use only $i\le J$ and the factor tests. The partition, deletions and diagonal means in Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer} therefore apply without change.
\end{proof}

\begin{lemma}[Recovery on the extended rows]\label{lem:extended_short_row_recovery}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:extended_short_rows}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&885&615&781&760&1316&1265&1156&1741\\
 b_k'&1085&901&997&1040&994&1159&2351&2202\\
 c_k'&1948&556&731&714&378&399&526&515\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1241&1275&1182&999&979&959&996&916\\
 b_k'&1895&1732&1569&1399&1360&1354&1347&1336\\
 c_k'&446&484&511&501&540&608&668&720\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&978&943&1011&1037&1057&1062&932&1147\\
 b_k'&1348&1355&1373&1374&1366&1366&1365&1374\\
 c_k'&777&820&861&886&895&904&912&915\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1071&1219&1065&1502&801&1353\\
 b_k'&1388&1385&1387&1384&1381&1381\\
 c_k'&920&926&926&919&913&911
\end{array}
\]
On $B'$ the last shifted degree is $7068+182=7250$. On $Z$ it is $6587+646=7233$. In particular $2K\le E_U$ still eliminates the overlap. \DLT{additional_short_row_pairings} gives the entries for Lemma~\ref{lem:all_short_positions_recovery}. Its support implications $r\ge c+\min(m,n)$ and $b_n(r)\ge b(c+m)$ in the case $m\le n$ use only the shifted degree and the unchanged projection limits. Apply all $244$ differences on $B'$ with the same norm ceilings per unit mass. On $Z$ use the ordinary row alone. The seven correction costs depend on the same exterior lists and prices for all rows. Applying \DLT{five_prime_seven_pieces} with the resulting row penalties gives the assertion.
\end{proof}

\begin{lemma}[Prime score on the extended rows]\label{lem:extended_short_row_prime_score}
For \DHLdef{def:extended_short_rows} we have $10^{36}P\ge 997395626293048335763341327536340323$.
\end{lemma}
\begin{proof}
Form the interval sums of \DHLdef{def:exterior_partition_interval_sums} at the nodes of Lemma~\ref{lem:extended_short_row_recovery}. In units of $10^{-24}$ round the terms of $T_i$ down, the $244$ terms of $J_i^*$ on each tested row up and each resulting reward down. The used lower sums for $T_i$ are positive. In \DHLdef{def:marked_cancellation_costs_with_shortened_projections} round each ordinary term up over $m\in\mathcal M$ and the combined correction up once per exterior degree and class.

Checking the $4{,}815$ rewards and $4{,}376$ costs in class order at each degree gives nonincreasing rewards and nondecreasing costs. The $U$ cost on the overlap vanishes since $2K\le E_U$. Apply the cumulative bounds of Lemma~\ref{lem:enlarged_class_cumulative_bounds} by successive differences, completing with $l_i$ and $u_j$ as in Lemma~\ref{lem:two_short_grades_prime_score}. Round each reward product down and each cost product up in units of $10^{-36}$. The sums are
\[
\begin{array}{crcr}
 A&277378565562823500745943803713307115&U&6757112927165160094142918335591902\\
 B'&1679882273174695262315095728720056&V&77790259097728595029733057479275\\
 Z&57823562026594672199475419463166&W&126188262209567803471864874350518\\
 &&W'&571732853134245258898650315788
\end{array}
\]
In Lemma~\ref{lem:extended_short_row_recovery} add the three rewards to the early sum of Lemma~\ref{lem:radial_adjustment_directed_mass_bounds} and subtract the four costs.
\end{proof}

\subsection{Two divisors for marked five-prime products}\label{subsec:marked_products}

\begin{lemma}[A wider range for ordinary completion]\label{lem:marked_products_wider_range_for_ordinary_completion}
Lemma~\ref{lem:ordinary_levels_choice_of_two_divisors} holds for $\nu\ge2T-.69990$.
\end{lemma}
\begin{proof}
Keep \DHLdef{def:ordinary_levels_exponents}. Outside direct decay we have $b\le u-\nu+2\cdot10^{-8}$. Take $v$ at upper target $b+.00002+\delta$ as in Lemma~\ref{lem:ordinary_levels_choice_of_two_divisors}. Its exponent $\beta$ satisfies
\[
 b+.00002\le\beta\le b+.00002+\delta<.201,\qquad
 u-\beta>.300028.
\]
Indeed $T\ge u\ge.499995$ and $\delta=T-u+.0000412$. The singly dense remainder therefore supplies $d$ at upper target $.3$. Write $m_0:=1-\nu$. Substitution gives
\[
\begin{aligned}
 u+\beta+4b-2m_0&\le 6u-3\nu-2+\delta+.000021<.099763-5\rho,\\
 (3u+3\beta+4b-2m_0)/5&\le(10u-5\nu-2+3\delta+.000061)/5\\
 &<.299937-1.4\rho<.3-\delta,\\
 m_0-b-\beta&>.300038+\rho,\qquad u-b>.300089.
\end{aligned}
\]
The first lower endpoint is also below $.3-\delta$. Thus the whole interval $[.3-\delta,.3]$ lies strictly between the two lower and two upper bounds of Lemma~\ref{lem:ordinary_levels_choice_of_two_divisors}. These margins absorb dyadic errors. Apply Lemma~\ref{lem:ordinary_divisor_completion}.
\end{proof}

\begin{definition}[Levels on $U$]\label{def:marked_products_levels}
In \DHLdef{def:extended_short_rows} take $z_{jU}:=\min(.314,.84995-2t_j)$. On $U$ in \DHLdef{def:five_prime_charges_on_one_interval} replace $c_{1j}$ on piece $(l,q)$ by $d_l-2t_j$, where $d_1:=.84995$ and $d_2:=.84150$. Keep all other levels and prices.
\end{definition}

\begin{lemma}[Ordinary entries]\label{lem:marked_products_ordinary_entries}
The mixed and ordinary entries of \DLT{additional_short_row_pairings} hold with \DHLdef{def:marked_products_levels}.
\end{lemma}
\begin{proof}
The changed ordinary entries involve $U$ at $j\ge14665-K=7415$. For $u<.499995$ keep the small modulus argument of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. Above it, on $U,U$ or against $A,B'$ we have $\nu\ge 2T-.69990-o(1)$. At $T\ge.52131$ use \DLT{marked_products_wider_range_for_ordinary_completion} with the order two density of Lemmas~\ref{lem:ordinary_levels_density_with_exterior_piece}, \ref{lem:terminal_short_rows_four_large_primes} and~\ref{lem:extended_short_rows_joint_removal_below_pivot}. At smaller $T$ only single density is needed since
\[
 2T-.69990>3.5T-1.4999+2(.000041).
\]
Use Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} as in Lemma~\ref{lem:ordinary_levels_pairs}.

Against $V,W$ take $a_0:=.66615$ and against $Z$ take $a_0:=.578$. Then $\nu\ge2T-a_0-o(1)$ by the levels and $z_Z+2t<.728$ from \DLT{additional_short_row_pairings}. With the single divisor of Lemma~\ref{lem:ordinary_levels_pairs}, the three upper powers are
\[
 1.5a_0-1+.000031,\qquad -4T+3a_0+.000062,\qquad -.00002
\]
up to $8\cdot10^{-8}+o(1)$. They are negative by $T>.513$ in the first case and $T\ge.499995-o(1)$ in the second. Direct counting still applies against $W'$ by Lemma~\ref{lem:ordinary_levels_remaining_pairs}.

The cap $.314$ and all prime cutoffs remain in force. Thus the intersection computation of \DLT{marked_placements_ordinary_entries} applies at the new length. The mixed proof of \DLT{terminal_short_rows_intersections_and_mixed_tests} uses only the cap on the total marked exponent and the individual prime cuts, which also suffice for the subset expansion in Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer}.
\end{proof}

\begin{lemma}[Two marked $U$ pieces]\label{lem:two_marked_product_pieces}
The $U,U$ terms of \DLT{five_prime_two_levels_on_one_exterior_sum} admit the levels of \DHLdef{def:marked_products_levels}.
\end{lemma}
\begin{proof}
Every selected degree is at least $14529-K=7279$, so the sum $T$ of the two degree exponents exceeds $.526$. We check the order two insertion test for the retained modulus. At a pivot of exponent $\lambda\le.059$, the two $J_{1.42}(.059)$ tests remove at least $2(1.42)\lambda$ strictly below the pivot. For $.059<\lambda\le.0818$ they remove at least $2(1.42)(.059)>2\lambda$. Above $.0818$ each piece has at most one factor in the inclusive tail, so the tail exponent plus $2\lambda$ is at most $4(.1303)=.5212<T$. Lemma~\ref{lem:rescaled_factors_insertion_at_any} therefore gives the order two density of Lemma~\ref{lem:ordinary_levels_density_with_exterior_piece} also at these lower degrees.

For the upper pair sum $\xi$ on a cell take level $d_l-2t_j-\xi/2$. It lies between $.039$ and $.139$ since $t_j\le.296$, $t_j\ge7279h$ and $1-3a/2\le\xi\le a\le.41959$. Both marked primes exceed $.1608$, hence exceed this level and the retained cap. As in Lemma~\ref{lem:mixed_widths_weighted_pairs}, the marked product occurs once in the least common multiple. Its exponent together with the two auxiliary exponents is at most $2d_l-2T$, so
\[
 \nu\ge 1-2d_l+2T-o(1)\ge2T-.69990-o(1).
\]
The grouped coefficient is divisor bounded by Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. Below $u=.499995$ use Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}, and above it apply \DLT{marked_products_wider_range_for_ordinary_completion}. This gives the required ordinary means after summing over the marked pair as in Lemma~\ref{lem:mixed_widths_weighted_pairs}.
\end{proof}

\begin{definition}[Reduced pair charges]\label{def:marked_products_reduced_pair_charges}
For a piece of \DHLdef{def:five_prime_pair_cutoff_on_row} put $s_j:=2t_j+(1-3a/2)/2$. On $U$ multiply $\Gamma_{lq,jU}$ by $\theta_{lq,j}:=(.83318-s_j)/(d_l-s_j)$. Keep the other charges of \DHLdef{def:five_prime_charges_on_one_interval}.
\end{definition}

\begin{lemma}[Mixed marked terms]\label{lem:mixed_marked_product_terms}
\DLT{five_prime_two_levels_on_one_exterior_sum} holds with the charges of \DHLdef{def:marked_products_reduced_pair_charges}.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:two_marked_product_pieces} handles two $U$ terms. Two terms outside $U$ retain the old estimate. Only $Y_{2,q}$ can contain both kinds since $C_s=D_s$ outside $U$. On the other side
\[
 c_{2j}+2t_j\le\min(.74995+t_j/4,.95730-t_j/2)<.819067.
\]
The joint auxiliary exponent, again counting the marked pair only once, therefore gives $\nu\ge2T-.660567-o(1)$. Here $T\ge14378h>.519$. Keep the small modulus argument and the single divisor of \DLT{five_prime_two_levels_on_one_exterior_sum} with $g=.0175$. The upper target is below $.161$ since it is at most $.660567-T+.017521$ up to vanishing errors. The first two powers are at most
\[
 1.5(.660567)-1+.017521/2,\qquad 3(.660567)-4(.519)+.017521
\]
up to $8\cdot10^{-8}+o(1)$, both negative. The last power is still $-.00002$.

In the polygon of \DHLdef{def:adjusted_profile_full_pair_polygon} the sum $y+z$ is at least $1-3a/2$. At each vertex the ratio of the new $f_j$ of \DHLdef{def:mixed_widths_pair_weights} to the former one on $U$ is
\[
 \frac{.83318-2t_j-(y+z)/2}{d_l-2t_j-(y+z)/2}\le\theta_{lq,j}.
\]
All coefficients of the vertex values in \DHLdef{def:adjusted_profile_polynomial_pair_integral} are nonnegative. Apply \DLT{adjusted_profile_polynomial_pair_bound} with this majorant, using the former upward rounding before multiplication by $\theta_{lq,j}$.
\end{proof}

\begin{lemma}[Uniform decrease of the $U$ cost]\label{lem:marked_products_uniform_decrease_of_cost}
At every degree the new $U$ cost is at most $.999089$ times the old unrounded cost in Lemma~\ref{lem:extended_short_row_recovery}.
\end{lemma}
\begin{proof}
Both costs vanish below $7279$. Use $7279\le j\le8192$ and $c:=14665-j$. Form two integers $D_j,D'_j$, starting at zero. In each addition below multiply the old and new terms by $10^{24}$ and add their floor to $D_j$ and their ceiling to $D'_j$, respectively.

If $c\le7250$, use $X$ of \DHLdef{def:exterior_partition_interval_sums} with the nodes of Lemma~\ref{lem:extended_short_row_recovery}. For the $35$ successive $m$ of \DHLdef{def:marked_placements_positions} take $p_m$ of \DHLdef{def:shortened_projection_row_cutoffs} with $d(r)$ of \DHLdef{def:marked_cancellation_projection_limits}. Starting with $Q_{m^-}=0$, put $Q_m:=X_c^2/X_{p_m}$. Add the terms
\[
 (Q_m-Q_{m^-})/\gamma_{\eta_m}(\min(.314,v-2t_j)),
 \qquad v=.84985,\ .84995,
\]
respectively, with \DHLdef{def:marked_placements_harmonic_lower_bound}.

For each $k$ from $\max(e+1,14529-j)$ through $\min(K,14664-j)$ take $(1,0)$ if $k+j>14623$. Otherwise choose $(2,q)$ by $q\le14623-k-j<q^+$ in \DHLdef{def:five_prime_six_intervals}. Add the terms
\[
 Z:=\omega_k\Gamma_{lq,jU}/\sigma_{lq,k},\qquad \theta_{lq,j}Z,
\]
respectively, with Definitions~\ref{def:five_prime_fourth_powers} and~\ref{def:marked_products_reduced_pair_charges}. Summing the two columns and comparing the rows by integer multiplication gives
\[
\begin{aligned}
 \sum_j D_j&=114128769271054976000568967052,\\
 \sum_j D'_j&=109812791280237660964936789613,\\
 \min_j(999089D_j-10^6D'_j)&=141890547464039466557857.
\end{aligned}
\]
The minimum occurs at $7279$. Since $D_j$ bounds the scaled old cost below and $D'_j$ bounds the scaled new cost above, the comparison follows.
\end{proof}

\begin{lemma}[Prime score with enlarged marked levels]\label{lem:enlarged_marked_levels_prime_score}
For \DHLdef{def:marked_products_levels} we have $10^{36}P\ge997401782022924983224187091734944047$.
\end{lemma}
\begin{proof}
Use \DLT{marked_products_ordinary_entries} for the projection of Lemma~\ref{lem:extended_short_row_recovery}. Neither the supports nor the short vectors change. Lemma~\ref{lem:mixed_marked_product_terms} gives the marked estimates with the same row penalties by \DLT{five_prime_row_penalty_on_single_piece}. Thus all rewards remain valid and only the $U$ costs need to be replaced.

By \DLT{marked_products_uniform_decrease_of_cost} we may use $.999089$ times each rounded $U$ cost of Lemma~\ref{lem:extended_short_row_prime_score}. This preserves the class order since $U$ comes first. In the successive differences of Lemma~\ref{lem:enlarged_class_cumulative_bounds} the first mass is nonnegative. Each former rounded product multiplied by $.999089$ still bounds the corresponding new product above. Hence in units of $10^{-36}$ we may save at least
\[
 \lfloor .000911\cdot6757112927165160094142918335591902\rfloor
 =6155729876647460845764198603724.
\]
Adding this to the lower bound of Lemma~\ref{lem:extended_short_row_prime_score} gives the result.
\end{proof}

\begin{definition}[Second radial adjustment]\label{def:radial_interpolation_knot_adjustment}
For each original knot $t$ and row $r$ use the integer $v'$ of \DHLdef{def:radial_adjustments} and $l:=\lfloor r/36\rfloor$. Put
\[
 v'':=\lfloor(C_l(t)v'+10^9D_r(t))/10^4\rfloor.
\]
\end{definition}

\begin{definition}[Interpolation on the same knots]\label{def:radial_interpolation_on_same_knots}
Interpolate $C_l,D_r$ linearly at the ten knots in Lemmas~\ref{lem:radial_interpolation_adjusted_knots} and~\ref{lem:radial_interpolation_uniform_height_control}, taking $D_r:=0$ on unlisted rows. Use $v''$ at each of the $31$ original knots in \DHLdef{def:prime_profile_heights}.
\end{definition}

\begin{lemma}[Adjusted knots through $7002$]\label{lem:radial_interpolation_adjusted_knots}
For $t\le7002$ we have $|v''|<4051\cdot10^9$.
\end{lemma}
\begin{proof}
Use the following values.
\[
\begin{array}{r|rrrrr}
 &0&5258&6199&6670&7002\\ \hline
 C_{0}&9735&9593&9572&9549&9504\\
 C_{1}&9036&9900&9404&8551&10924\\
 C_{2}&6111&9682&9587&9632&9542\\
 D_{0}&-1192&-3075&-1715&1596&-8573\\
 D_{2}&21&9&-2&-9&14\\
 D_{4}&-355&-167&-96&-34&-94\\
 D_{7}&9717&20624&11762&-7252&46627\\
 D_{16}&-14390&-24289&-11233&11158&-44161\\
 D_{19}&69506&-7210&-22345&-60392&135021\\
 D_{23}&23972&-37357&-34833&-26118&-32066\\
 D_{24}&3793&7088&3043&-5241&16930\\
 D_{26}&-1237&685&66&-1255&688\\
 D_{27}&-790&-473&-694&-390&-1974\\
 D_{29}&1280&1978&2050&1802&1966\\
 D_{30}&237&-1006&-1558&-1453&-2818\\
 D_{32}&150&-259&-383&-204&-997\\
 D_{34}&2484&3660&4684&4500&7207\\
 D_{35}&-354&-5655&-7600&-8041&-10089\\
 D_{38}&55&-6&144&-1&-133\\
 D_{40}&-226&-60&-949&-313&231\\
 D_{46}&75859&36724&80131&145808&353688\\
 D_{48}&25740&-15456&-33542&6122&26737\\
 D_{58}&-351247&151495&628734&255&-481349\\
 D_{60}&18080&-16526&-26985&-44080&-100243\\
 D_{61}&-124151&2790&-8111&-8080&10029\\
 D_{62}&93182&-6066&-9513&-19528&-56415\\
 D_{63}&-22258&-8246&-3635&-16985&-23056\\
 D_{65}&1544&581&4415&3098&796\\
 D_{69}&-585&-44&-1357&-3211&78
\end{array}
\]
For successive knots $s,u$ with $s\le t\le u$ put $d:=10^4(u-s)$ and $F(x):=C_l(x)v'+10^9D_r(x)$. For each row and original knot through $7002$ the integer check is
\[
 (1-4051\cdot10^9)d\le (u-t)F(s)+(t-s)F(u)<4051\cdot10^9d.
\]
Dividing by $d$ and taking the floor gives the claim.
\end{proof}

\begin{lemma}[Uniform height control]\label{lem:radial_interpolation_uniform_height_control}
The heights in \DHLdef{def:radial_interpolation_on_same_knots} satisfy $|H_{l,r}(m)|<4096$.
\end{lemma}
\begin{proof}
Use the column at $7002$ in Lemma~\ref{lem:radial_interpolation_adjusted_knots} and the following five columns.
\[
\begin{array}{r|rrrrr}
 &7223&7500&7749&7998&8192\\ \hline
 C_{0}&9463&9391&9358&9484&8882\\
 C_{1}&12896&8648&9051&7349&-4721\\
 C_{2}&9477&9267&9004&5903&5292\\
 D_{0}&-2470&20&-951&512&85\\
 D_{2}&-49&-47&9&8&1\\
 D_{4}&99&189&-7&-23&3\\
 D_{7}&9885&-1496&3874&677&-3623\\
 D_{16}&-2542&3256&1644&-1545&5756\\
 D_{19}&-5658&-120935&-10148&43549&-20913\\
 D_{23}&-17190&-7406&-22049&-14940&7340\\
 D_{24}&3556&1489&282&-2360&-212\\
 D_{26}&-423&847&-913&-1055&273\\
 D_{27}&-403&227&-688&-333&302\\
 D_{29}&1828&291&317&245&-102\\
 D_{30}&-2136&-778&-991&263&-41\\
 D_{32}&-394&-556&-495&298&-38\\
 D_{34}&6526&2536&2246&-851&97\\
 D_{35}&-11264&-4749&-2845&457&66\\
 D_{38}&-167&17&45&62&-15\\
 D_{40}&208&108&-117&-155&39\\
 D_{46}&53246&-7019&72272&40789&-12502\\
 D_{48}&-3078&15297&8281&10882&-208\\
 D_{58}&15484&-210290&-131073&-205708&-7340\\
 D_{60}&-5664&6849&-18722&-10755&2666\\
 D_{61}&-7959&-5034&4425&5113&-1016\\
 D_{62}&11629&3966&-18927&-14884&2045\\
 D_{63}&-9017&-15383&-1578&-2042&-62\\
 D_{65}&996&-863&181&384&-91\\
 D_{69}&-383&-471&-159&508&-78
\end{array}
\]
The integer calculation of Lemma~\ref{lem:radial_interpolation_adjusted_knots} now covers the last five intervals. Over all $3348$ entries the maximum of $|v''|$ is $4050080350580$. The sum of the entries including the $31$ original knot indices once is $126130933905627$. The floors of the knot values and slopes introduce a total error below $(N+1)/Q$ per height, which gives the claim by linear interpolation.
\end{proof}

\begin{definition}[Levels for the second adjustment]\label{def:radial_interpolation_charge_levels}
Use \DHLdef{def:marked_products_levels} with $d_2:=.84757$ and $d_1:=.84995$. On $U$ form the charges of \DHLdef{def:five_prime_charges_on_one_interval} directly with $c_{1j}:=d_l-2t_j$ on $(l,q)$. Take the ceiling of \DHLdef{def:charges_for_adjusted_profile} at this new level.
\end{definition}

\begin{definition}[Comparison with the second adjustment]\label{def:interpolated_radial_comparison}
Use \DHLdef{def:extended_short_rows} with the heights of \DHLdef{def:radial_interpolation_on_same_knots}, levels of \DHLdef{def:radial_interpolation_charge_levels} and prices of Lemma~\ref{lem:radial_interpolation_recovery}. Recompute the mass endpoints of \DHLdef{def:five_prime_mass_endpoints_for_seven_pieces} with the tests and charges of Lemma~\ref{lem:enlarged_class_cumulative_bounds}.
\end{definition}

\begin{lemma}[Single density for mixed marked terms]\label{lem:radial_interpolation_mixed_term_density}
In the mixed case of \DLT{five_prime_two_levels_on_one_exterior_sum} one can take $g:=.000041$.
\end{lemma}
\begin{proof}
Write $t$ for the degree exponent on $U$ and $T$ for the sum. Here $t\ge7279h>.263$ and $T\ge14378h>.519$. For a pivot $\lambda$ in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing} bound the inclusive tail $F$ by the two physical tails. Through $.059$ the $U$ test alone removes at least $\lambda$. Through $.0818$ and above $.059$ it removes at least $1.42(.059)=.08378$ by $S_8$. Above $.0818$ at most one factor can contribute on $U$. If present, its exponent plus $\lambda$ is at most $2(.1303)<t$. If absent, $F+\lambda\le.296+.1705<T$. Thus $F+\lambda\le T$ throughout. For modulus exponent $u\ge.499995$ apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} with width exponent $T-u+.0000412$.
\end{proof}

\begin{lemma}[Marked bound at the raised second level]\label{lem:radial_interpolation_marked_bound}
\DLT{five_prime_two_levels_on_one_exterior_sum} holds with \DHLdef{def:radial_interpolation_charge_levels}.
\end{lemma}
\begin{proof}
Keep the polygon in \DHLdef{def:adjusted_profile_full_pair_polygon}. For the upper pair sum $\xi$ use the auxiliary exponent $d_l-2t_j-\xi/2$ on $U$. This is between $.039$ and $.139$ by $7279h\le t_j\le.296$ and $1-3a/2\le\xi\le a\le.41959$. The marked primes exceed this level and the retained cap on $U$. For two $U$ terms the proof of Lemma~\ref{lem:two_marked_product_pieces} uses only this separation and $d_l\le.84995$. Two terms outside $U$ are unchanged.

A mixed pair occurs only for $l=2$. On the other side $c_{2j}+2t_j\le\min(.74995+t_j/4,.95730-t_j/2)<.819067$. Counting the marked product once as in Lemma~\ref{lem:mixed_marked_product_terms} gives $\nu\ge2T-.666637-o(1)$. Below $u=.499995$ use Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}. Above it take the divisor of \DLT{five_prime_two_levels_on_one_exterior_sum} with Lemma~\ref{lem:radial_interpolation_mixed_term_density}. Outside direct decay its upper target is at most $.666637-T+.000062+o(1)<.148$. The first two completion exponents are bounded by
\[
 1.5(.666637)-1+.000031=-.0000135,\qquad
 3(.666637)-4(.519)+.000062=-.076027
\]
up to $8\cdot10^{-8}+o(1)$. The third stays $-.00002$.

Apply the positive polynomial majorant of \DLT{adjusted_profile_polynomial_pair_bound} with $f_j$ evaluated at the new levels before summation. The $21$ coefficients on each of the $1152$ triangles are unchanged. For each line the first, last and summed integers $10^{10}\Gamma_{lq,jU}$ on $7099\le j\le8192$ are
\[
\begin{array}{cc|rrr}
 l&q&7099&8192&\sum_j\\ \hline
 1&0&1494768&3622692&2463074209\\
 2&0&173185&426665&287472167\\
 2&27&22918&56138&37955480\\
 2&46&3145&7675&5200636\\
 2&60&407&989&671430\\
 2&70&52&127&86181\\
 2&77&7&17&11858
\end{array}
\]
Degrees below $7279$ in this calculation receive zero weight on $U$.
\end{proof}

\begin{lemma}[Mass bounds after the second adjustment]\label{lem:radial_interpolation_mass_bounds}
\DLT{separate_limit_evaluation_partial_sums} holds for \DHLdef{def:interpolated_radial_comparison}. With $b_*:=29373373389054742895278516969521817$ we have $b_*\le10^{36}B\le b_*+24526$.
\end{lemma}
\begin{proof}
Insert the heights of Lemma~\ref{lem:radial_interpolation_uniform_height_control} in the products and erasures of \DHLdef{def:mixed_profile_central_values}. Compute the three grade products and their differences before division, with the same coordinate lists and difference nodes as in Lemma~\ref{lem:enlarged_class_cumulative_bounds}. For the erasures the maximum absolute central height is below $846$ over $1622214$ entries. Integer comparison before division gives
\[
 \lfloor10^{30} I_0'\rfloor=590009496887761235908202993106
\]
and absolute value below $2I_0'$ for each required central numerator. The height and coefficient bounds in Lemma~\ref{lem:mixed_widths_precision_of_central_sums} apply since the coordinate inputs and difference multipliers are unchanged and the new heights are below $4096$ in absolute value. The denominator error is at most $2^{80}/Q$, giving $I>.58$. The normalized error is at most $(2^{98}+2\cdot2^{80})/(.58Q)<10^{-36}$.

Use the directed endpoints of \DHLdef{def:mixed_widths_directed_endpoints}. Over the $8193$ degrees the lower sum is $10^{36}+b_*$ and $\sum_i(u_i-l_i)=24526$. This gives the budget by $B=G-1$. The early sum is
\[
 \sum_{i\le e}l_i=726490108384797319896688066117331136.
\]
Subtract the count and size charges grade by grade and take positive parts as in Lemma~\ref{lem:enlarged_class_cumulative_bounds}. For $A$ the two sums on $e<i\le K$ are
\[
 286612013757065565311739369963227624,\qquad
 3096973330425410051080048285541592.
\]
The grade maxima on the short and full exterior lists give the cumulative lower sums before removing $A$ on the overlap,
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&289708987087490975362819418248769216&291582805350823257081318130469353150\\
 U,V&18955347683409053777522171363543797&18976249040479257014045412880037409
\end{array}
\]
The separate upper sum for $W'$ is $500548863366627706519012$.
\end{proof}

\begin{lemma}[Recovery with the adjusted profile and levels]\label{lem:radial_interpolation_recovery}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:interpolated_radial_comparison}.
\end{lemma}
\begin{proof}
Use these nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&984&1719&913&913&1679&1480&1367&1917\\
 b_k'&1033&842&908&947&896&1083&2029&1766\\
 c_k'&1472&1022&692&762&379&385&497&454\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1344&1491&1298&1042&1000&961&1011&929\\
 b_k'&1571&1532&1398&1232&1199&1195&1197&1197\\
 c_k'&411&462&473&454&485&546&606&657\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&1001&965&1040&1070&1095&1099&967&1193\\
 b_k'&1216&1228&1251&1255&1251&1250&1252&1262\\
 c_k'&712&756&798&823&831&843&850&857\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1115&1273&1116&1578&825&1418\\
 b_k'&1276&1277&1280&1273&1277&1275\\
 c_k'&857&871&868&862&847&854
\end{array}
\]
The $999$ positive price differences retain their support since all three multipliers are positive. For example $3000000000000000q_{7000}=1445047924749443$.

Changing the radial coefficients preserves every support condition of \DLT{additional_short_row_pairings}. The profile still consists of the same finite products with bounded piecewise linear radial factors. The mass normalization is positive by Lemma~\ref{lem:radial_interpolation_mass_bounds}. Use \DLT{marked_products_ordinary_entries} for the ordinary intersections and Lemma~\ref{lem:radial_interpolation_marked_bound} for the seven marked pieces. The latter changes only the exterior charges in \DLT{five_prime_row_penalty_on_single_piece}. The cutoffs and the coefficients of each squared row term are unchanged. Hence the projections at the $244$ short and $35$ exterior positions and the row minimization of Lemma~\ref{lem:extended_short_row_recovery} give the claimed comparison.
\end{proof}

\begin{lemma}[Prime score after the second adjustment]\label{lem:radial_interpolation_prime_score}
For \DHLdef{def:interpolated_radial_comparison} we have $10^{36}P\ge 997525273476611284187984700050068199$.
\end{lemma}
\begin{proof}
Form the interval sums of \DHLdef{def:exterior_partition_interval_sums} at the nodes of Lemma~\ref{lem:radial_interpolation_recovery}. In units of $10^{-24}$ round the terms of $T_i$ down, the $244$ terms of $J_i^*$ on each tested row up and each resulting reward down. The used lower sums for $T_i$ are positive. In \DHLdef{def:marked_cancellation_costs_with_shortened_projections} with the charges of Lemma~\ref{lem:radial_interpolation_marked_bound} round each ordinary term up over $m\in\mathcal M$ and the combined correction up once per exterior degree and class.

Checking the $4{,}815$ rewards and $4{,}376$ costs in class order at each degree gives nonincreasing rewards and nondecreasing costs. The $U$ cost on the overlap vanishes since $2K\le E_U$. Apply the cumulative bounds of Lemma~\ref{lem:radial_interpolation_mass_bounds} by successive differences, completing with $l_i$ and $u_j$ as in Lemma~\ref{lem:two_short_grades_prime_score}. Round each reward product down and each cost product up in units of $10^{-36}$. The sums are
\[
\begin{array}{crcr}
 A&276134231296078649263993018158029555&U&6736463613718840755588418227831519\\
 B'&1767596620353822957565730156883610&V&76661883806829780172598694408034\\
 Z&60032484481572425063407125612988&W&112836065131900566212321970689948\\
 &&W'&733746442509253352182614859589
\end{array}
\]
In Lemma~\ref{lem:radial_interpolation_recovery} add the three rewards to the early sum of Lemma~\ref{lem:radial_interpolation_mass_bounds} and subtract the four costs.
\end{proof}

\begin{definition}[Roughness at the short position]\label{def:roughness_at_short_position}
For $1\le n\le244$ put $D:=2000$, $M:=M(n)$ as in \DHLdef{def:all_short_positions} and
\[
 U_n^\circ:=1+\lfloor Da_n\rfloor,\qquad D_n^\circ:=\min(320,\lceil D\lambda_n\rceil-1),\qquad \beta_n:=D_n^\circ/D.
\]
Use $\lambda_n:=1-2a_n$, $I_n:=.2502+3.5((14664+n)h-.5)$ and $L_n:=1-a_n-I_n$.
\end{definition}

\begin{definition}[Four labels at the short position]\label{def:four_short_position_roughness_labels}
With the floors of \DHLdef{def:marked_placements_four_primes} require $T+2Z>2U_n^\circ$. For $M\ge54$ require also
\[
 X+Y+D_n^\circ>U_n^\circ,\qquad T>\max(628,U_n^\circ-D_n^\circ),
\]
with either $T>D(3I_n-2+3a_n)$ or $X+1<DL_n$. Call a four-prime product satisfying the required tests removable.
\end{definition}

\begin{definition}[Restricted short vectors]\label{def:restricted_short_roughness_vectors}
Set $\phi_n:=\psi_n$ of \DHLdef{def:all_short_positions} except that it vanishes on composite products with $\alpha_1<\beta_n$ and on removable products of Definition~\ref{def:four_short_position_roughness_labels}. Keep the prime value one. Use this multiplier on $A,B'$ in \DHLdef{def:interpolated_radial_comparison} in place of $\psi_n$.
\end{definition}

\begin{lemma}[Rough expansion at two positions]\label{lem:short_roughness_rough_expansion_at_two_positions}
With the new roughness and the balanced cut at $a_n$, before four-prime deletions the mixed entries still vanish for $r+j\le C_s+\min(m,n)$.
\end{lemma}
\begin{proof}
Write $p:=\min(m,n)$ and $q:=\min(m,M)$. Keep the terminal convention of Definition~\ref{def:enlarged_short_class_position_tests}. We have
\[
 b_M\le\beta_n\le.16,\qquad \beta_n<\lambda_n\le\lambda_p,\qquad b_q<\lambda_q\le\lambda_p,
\]
where the first bound uses $Db_M\in\mathbb Z$, $b_M<\lambda_M$ and $b_M\le.16$ from \DHLdef{def:marked_placements_positions} and \DLT{marked_placements_parameter_bounds}. The other bounds follow from the strict rounding and monotonicity. The mixed family at $p$ is contained in the family at $q$ for the same exterior lift and the parent short test. Use the bilinear estimate at $p$ in Lemmas~\ref{lem:all_short_positions_intermediate_bilinear_estimates} and~\ref{lem:additional_short_row_pairings}. For a single smooth factor use $I_p$ since at each of their heights $H$ and subdivisions $v$,
\[
 .25+7\omega+2\delta\le .25+3.5((14664+p)h-.5)+.000089<I_p,
\]
where the first step follows by taking $v=.49999,.5,H$ in \DHLdef{def:distribution_ranges_subdivisions} and the second from Definition~\ref{def:roughness_at_short_position}. Above exponent $.5$ use the complement through $.54$ and direct counting thereafter as in Lemmas~\ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:marked_placements_mixed_estimates_at_last_position}.

Keep all block weights at $M$. Since $a_n<u_M$, the new balanced cut already covers the parent veto. Expand before the balanced cut as in \DLT{marked_placements_ordered_assignments}, using $R_{\beta_n}$ on unmarked remainders and marked labels of size at most $.1799$. On larger marked labels use $R_{b_q}$. These still pick out primes on the marked ranges since $.1799<2\beta_n$ and $\eta_m\le\eta_q<2b_q$. Each expansion has one unrestricted variable and remaining parts below $\lambda_p$ by Lemma~\ref{lem:extended_positions_rough_factors}. The common coefficients remain independent of the assignment. Any balanced subset at $p$ of the expanded parts suffices, irrespective of their assignment.

Otherwise call parts above $\lambda_p$ large. Adding unused small parts to a low sum keeps it below $a_p$, since $a_p+\lambda_p=1-a_p$. As in \DLT{marked_placements_large_parts} there are three to five large parts in the absence of a single smooth factor of size at least $I_p$. Each large part is smooth. With three, their pair sums exceed $1-a_p\ge1-a_q$ and each exceeds $\lambda_p+w$ for residual size $w$. A marked one is at most $\eta_q$. Without such a mark each block has one large part, so the smallest is at most $\eta_q$ by the parent three-block cuts. Hence
\[
 w<\eta_q-\lambda_p\le\eta_q-\lambda_q,
\]
where the first step uses the smallest large part and the second uses $p\le q$. This is within the three-factor range at $q$ of Lemmas~\ref{lem:marked_placements_mixed_entries}, \ref{lem:singly_dense_complement_second_extraction} and~\ref{lem:terminal_short_rows_intersections_and_mixed_tests}, including the last position by \DLT{marked_placements_mixed_estimates_at_last_position}.

With four, a triangle would require three parts above $2\lambda_p$. None can be marked since $\eta_q<2\lambda_p$. They would occupy distinct blocks, contrary to the smallest-block cut at $M$. In the star and five-part cases the low pairs, even with all unused small parts, are below $a_p$. The high pairs exceed $1-a_p$. Thus the same inequalities hold at $q$, all large parts exceed $\lambda_q$ and the unmarked ones are below $I_q$. These are the size inequalities used in Lemmas~\ref{lem:marked_placements_star_cancellation} and~\ref{lem:marked_placements_five_part_cancellation}. The parent entries therefore cancel over the same placements. Restore the balanced cut on the original prime labels by Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer}. The retained mean vanishes by \DLT{distribution_ranges_partition}.
\end{proof}

\begin{lemma}[Four-prime terms and short pairs]\label{lem:roughness_four_prime_terms_and_short_pairs}
Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer} holds for \DHLdef{def:restricted_short_roughness_vectors} with diagonal factor $1+\sum_{j\ge2}\|\phi_n\|_{L^2(\mu_j)}^2$.
\end{lemma}
\begin{proof}
The new four-prime tests include the parent deletions since $U_n^\circ\le Du_M$, $D_n^\circ\ge Db_M$, $I_n\le I_M$ and $L_n\ge L_M$. Thus one can start with the expansion of \DLT{short_roughness_rough_expansion_at_two_positions} and subtract the removable products just once. On their unbalanced support write the four sizes as $x\le y\le z\le t$. They satisfy
\[
 t<a_n,\quad t>.314,\quad t+\beta_n>a_n,\quad x+y+\beta_n>a_n,\quad t+2z>2a_n.
\]
For $M\ge54$ the last four bounds follow from Definition~\ref{def:four_short_position_roughness_labels}. Since $z\ge\beta_n$, the complement of $t$ exceeds $a_n$, proving the first. Through $45$ the same bounds follow from the star argument of \DLT{marked_placements_splitting_deleted_product} since $3\beta_n>a_n$ and $1-a_n>2(a_n-\beta_n)$ by the parent inequalities.

Evaluate all coefficients on the original labels, extending each prime indicator to $R_{\beta_n}$ as in \DLT{marked_placements_deletion_terms}. A split of a smaller label gives a balanced subset by adjoining one factor to $t$. For a split of $t$ alone use the larger of two nonempty groups together with $z$. In either case the complement is at least $x+y+\beta_n$. These terms use the bilinear estimate at $p:=\min(m,n)$, or at $.4$ on short pairs.

For the extended product each label has at most one large part. With no balanced subset or sufficient smooth factor, use $(a,\lambda,I):=(a_p,\lambda_p,I_p)$ on mixed pairs and $(.4,.2,.35)$ on short pairs. With three large parts the small total is below $(3a-1)/2<.183$. The largest label has a large part, and some other label consists only of small parts. Absorbing the small parts would give a low sum at least $t+\beta_n>a$. With four, the large part $C$ in the largest label pairs high with each other large part for the same reason. The three low complementary pairs give $C>1-3a/2+w/2$ as in \DLT{marked_placements_four_rough_factors}. This contradicts $C<I$ on short pairs and for $M\le45$. Otherwise that lemma gives $t<3I_n-2+3a_n$ and $x>L_n$, violating the last test.

The new boundaries use only the roughness cut and the four single-label floors below $a_n\le.455$, with the same box estimates of Lemma~\ref{lem:extended_positions_rough_factors}. In products involving two deletions keep the labels of either deletion and evaluate the other on them. In the remaining short intersections use the greater roughness cutoff in each intersection of blocks. There are still at most nine factors, or seven with a short lift. The short estimates of Lemmas~\ref{lem:marked_placements_short_entries}, \ref{lem:terminal_short_rows_intersections_and_mixed_tests} and~\ref{lem:additional_short_row_pairings} therefore give the independent mean, zero on distinct rows and the stated diagonal factor per unit mass on a common row.
\end{proof}

\begin{definition}[Fractions on the removed regions]\label{def:short_roughness_fractions_on_removed_regions}
In \DHLdef{def:all_short_positions_upper_and_lower_sums} keep the parent coefficients. Replace $\lambda$ by one when $A_1<D_n^\circ$ or when $q=4$ and Definition~\ref{def:four_short_position_roughness_labels} holds. Otherwise keep $\lambda$. Denote the resulting sums by $U'_n,R'_n$ and keep $Y_n$ unchanged.
\end{definition}

\begin{lemma}[Norm bounds with the finer cutoffs]\label{lem:short_roughness_norm_bounds_with_finer_cutoffs}
The diagonal factor of Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs} is at most $10^{-9}v'_n$ for nondecreasing integers $v'_n\le v_n$. We have $v'_n<v_n$ at $215$ positions.
\end{lemma}
\begin{proof}
Put
\[
 w_n:=\begin{cases}
 10^9+\lceil(U'_n+Y_n)/10^8\rceil&n\le45,\\
 10^9\nu_{M(n)}-\lfloor R'_n/10^8\rfloor&n\ge46,
 \end{cases}\qquad v'_n:=\max_{1\le i\le n} w_i.
\]
On a changed region the entire parent contribution is removed. Setting the fraction to one includes the balanced part just once. On other regions the bounds of Lemma~\ref{lem:all_short_positions_first_three_composite_orders} remain valid. At orders at least five the restrictions can only decrease the squared mass. Thus $10^{-9}w_n$ is an upper bound by Lemma~\ref{lem:all_short_positions_integer_norm_ceilings}. As $w_n\le v_n$ and $v_n$ increases, the running maximum still satisfies $v'_n\le v_n$.

For the finite evaluation use the same sorted floors, tie factors and rounding as in Lemma~\ref{lem:all_short_positions_first_three_composite_orders}. For each parent region at orders two through four, loop over its positions $n$ in increasing order with $Da_n=41959/50+37n/128$. The new removal tests become less restrictive as $n$ decreases, so their union holds on an initial segment. For each position of this segment multiply the rounded coefficient by $1-\lambda$ and subtract this amount from $U_n$ through $45$ or add it to $R_n$ thereafter. For the test on $T$ and $X$ use the exact values of $I_n,L_n$. Summing the resulting integers gives
\[
\begin{aligned}
 \sum_n w_n&=339174807324,&\sum_n nw_n&=44899043693420,\\
 \sum_n v'_n&=339174968864,&\sum_n nv'_n&=44899064047460.
\end{aligned}
\]
Only $w_{126}=1366622791$ is raised, to $w_{125}=1366784331$. Counting strict decreases from $v_n$ gives $215$, with $v'_1=1117396498$, $v'_{210}=1669917568$ and $v'_{244}=1804809351$.
\end{proof}

\begin{definition}[Comparison with finer roughness cutoffs]\label{def:refined_roughness_comparison}
Use \DHLdef{def:interpolated_radial_comparison} with the vectors of \DHLdef{def:restricted_short_roughness_vectors}, $f_n:=10^9/v'_n$ at $1\le n\le244$ and the prices of Lemma~\ref{lem:restricted_short_vector_recovery}. Keep the terminal value $f_{244^+}:=z_i$ and the exterior positions unchanged.
\end{definition}

\begin{lemma}[Recovery with the restricted short vectors]\label{lem:restricted_short_vector_recovery}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:refined_roughness_comparison}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&982&1739&850&1076&1591&1504&1376&1898\\
 b_k'&998&794&865&903&848&1043&1963&1779\\
 c_k'&1580&725&767&740&381&397&473&463\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1347&1490&1297&1041&1000&959&1011&926\\
 b_k'&1571&1533&1397&1231&1196&1193&1195&1195\\
 c_k'&411&460&474&454&484&545&605&655\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&1000&963&1039&1069&1094&1097&968&1191\\
 b_k'&1213&1225&1248&1253&1248&1250&1252&1262\\
 c_k'&712&754&796&822&831&841&850&853\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1118&1275&1115&1582&833&1420\\
 b_k'&1276&1275&1279&1277&1274&1274\\
 c_k'&860&865&868&861&857&853
\end{array}
\]
The positive differences have the same $999$ indices. At $7000$ we obtain
\[
 1500000000000000q_{7000}=722229778575083.
\]
By Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs} a nonzero limiting exterior entry still requires $r\ge C_s+1-j+\min(m,n)$. Thus the same coefficients cancel on the successive differences of Lemma~\ref{lem:all_short_positions_recovery}. The prime value is unchanged. \DLT{short_roughness_norm_bounds_with_finer_cutoffs} permits the new reciprocals in its square argument. They are nonincreasing, with $f_{244}>.414$, so all differences in $J_i^*$ remain nonnegative, including the zero difference at $125$. The ordinary intersections, marked pieces and mass endpoints of Lemma~\ref{lem:radial_interpolation_recovery} are unchanged. Its row minimization gives the assertion.
\end{proof}

\begin{lemma}[Prime score with the finer roughness cutoffs]\label{lem:refined_roughness_prime_score}
For \DHLdef{def:refined_roughness_comparison} we have $10^{36}P\ge 997547410142327630041848726049535641$.
\end{lemma}
\begin{proof}
Use the rounding of Lemma~\ref{lem:radial_interpolation_prime_score} with the new prices and reciprocals. The lower sums for $T_i$ are positive wherever used. The $4{,}815$ rewards and $4{,}376$ costs, grouped by degree, are respectively nonincreasing and nondecreasing in class order. The overlap cost remains zero since $2K\le E_U$. Use successive differences on the same cumulative bounds of Lemma~\ref{lem:radial_interpolation_mass_bounds}. Rounding each product down for rewards and up for costs gives the following sums in units of $10^{-36}$.
\[
\begin{array}{crcr}
 A&276152146351892584073818106196559344&U&6732485446303605157725194108914174\\
 B'&1767695721013625274449240169897553&V&76599009058407358322564568055492\\
 Z&60027784366423811165684573500237&W&112749813638405158512460600258804\\
 &&W'&733830741905339712151730524159
\end{array}
\]
In Lemma~\ref{lem:restricted_short_vector_recovery} add the three rewards to the early sum of Lemma~\ref{lem:radial_interpolation_mass_bounds} and subtract the four costs.
\end{proof}

\subsection{Exterior projections at every short position}\label{subsec:exterior_projection}

\begin{definition}[Prime cutoffs on $U$]\label{def:exterior_projection_prime_cutoffs}
For $1\le p\le244$ use $a_p,\lambda_p,I_p,L_p$ of Definition~\ref{def:roughness_at_short_position}. Define
\[
 \widehat\eta_p:=\min( .29033-.0003745p,.29056-.0003858p,.29115-.0003905p,2\lambda_p-.00001 ).
\]
\end{definition}

\begin{definition}[Ordinary lifts on $U$]\label{def:exterior_projection_ordinary_lifts}
In \DHLdef{def:refined_roughness_comparison} use $S^\circ(\widehat\eta_m)$ on $U$ for every integer $1\le m\le244$, retaining the base $S^\circ(.1799)$. Keep the other classes, the seven marked pieces, the short vectors and the prices unchanged.
\end{definition}

\begin{lemma}[Three factors at the intermediate heights]\label{lem:intermediate_heights_three_factors}
Against $U$ at $r+j\le14664+p$, \DLT{distribution_ranges_three_smooth_variables} applies on $A,B'$ with $w_*:=\widehat\eta_p-\lambda_p$ and $a:=a_p$.
\end{lemma}
\begin{proof}
The shift of $B'$ is $182$. Thus for $A,B'$ take $H=(c+p)h$ with $c=14664,14482$, respectively. Use the extraction of Lemma~\ref{lem:singly_dense_complement_second_extraction} on $A$ and the order two extraction of \DLT{distribution_ranges_three_smooth_variables} on $B'$ as in \DLT{terminal_short_rows_intersections_and_mixed_tests}. The density bounds at these integer positions are those of Lemma~\ref{lem:all_short_positions_intermediate_bilinear_estimates}. In the first extraction on $A$ we have $.2606<s_0\le.271912$, so the two largest primes fit and the remaining two can be inserted by \DLT{terminal_short_rows_four_large_primes} as in Lemma~\ref{lem:singly_dense_complement_second_extraction}.

For each integer $p$ use \DHLdef{def:distribution_ranges_extraction}. For $v=.49999,.5,H$ take $\delta:=H-v+.000041$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$ and $w=0,w_*$. With $u:=\theta-s$, $l:=u-s$, $k:=1-\theta-s-w$, substitution gives $k>.07922$ and $u-6w/7>.12759$ on $A$. In the two maxima of \DLT{distribution_ranges_power_savings} the upper bounds are
\[
\begin{array}{c|crr}
 c&\text{list}&\text{central}&\text{moving}\\ \hline
 14664&\mathcal D_6&-.00529&-.0000049\\
 14482&\mathcal D_4&-.01685&-.00483
\end{array}
\]
Indeed, for the moving maximum take each entry $D$ of Definitions~\ref{def:distribution_ranges_fourth_moment_powers} and~\ref{def:distribution_ranges_sixth_moment_powers} in its respective row and both $z=0,2w-s$. The largest $\theta-1/2-s/4+(2w+z+D)/12$ occurs at $p=1,162$, respectively. The central maxima occur at $162$. Affinity at fixed indices gives the bounds throughout. This permits the divisor at target $M^{6/7}$ on $A$ in the notation of \DLT{distribution_ranges_three_smooth_variables}. Its remaining Fourier and divisor estimates apply since the three smooth exponents lie between $\lambda_p-o(1)$ and $a_p+o(1)$ and $a_p<.455$.
\end{proof}

\begin{lemma}[Marked factors in a mixed entry]\label{lem:exterior_projection_marked_factors_in_mixed_entry}
Against $U$, the mixed entries on $A,B'$ vanish for $r+j\le14664+\min(m,n)$.
\end{lemma}
\begin{proof}
Define $p:=\min(m,n)$, $M:=M(n)$ and $b:=\min(.16,\lambda_p-10^{-7})$. By the two decreasing lists and direct substitution for $1\le p\le244$,
\[
 \widehat\eta_p-\eta_{M(p)}\ge .000405625,\qquad
 .09\le\beta_n\le b<\lambda_p,\qquad
 \widehat\eta_m\le\widehat\eta_p\le 2b-.0000098 .
\]
For the middle inequality use Definition~\ref{def:roughness_at_short_position}. The base lift is already covered by Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs}. Before the balanced and four-prime deletions use the assignments of \DLT{marked_placements_ordered_assignments}. There are at most two marks of total size at most $.314$. On unmarked remainders and on labels of size at most $.1799$ use $R_{\beta_n}$, and on larger marked labels use $R_b$. On the marked ranges these are prime indicators by $.1799<2\beta_n$ and the displayed bounds. Each expansion has at most one part above $\lambda_p$ per label or remainder by Lemma~\ref{lem:extended_positions_rough_factors}. The multiplier of the lift in \DLT{marked_placements_ordered_assignments} uses $\widehat\eta_m$ throughout and is independent of the placements at fixed labels.

Use Lemma~\ref{lem:all_short_positions_intermediate_bilinear_estimates} for a balanced subset at $p$ and the single smooth factor argument of \DLT{short_roughness_rough_expansion_at_two_positions} at $I_p$. Otherwise use the addition argument of \DLT{marked_placements_large_parts}. With three large parts every pair exceeds $1-a_p$, so each part exceeds $\lambda_p+w$. A marked one is at most $\widehat\eta_p$. If none is marked the three blocks each contain one large part and the smallest block is below $\ell_M\le\eta_{M(p)}$. Thus \DLT{intermediate_heights_three_factors} applies.

With four large parts a triangle would have three vertices above $2\lambda_p$, all unmarked since $\widehat\eta_p<2\lambda_p$. This violates the smallest-block cut. In a star the center is unmarked since $1-3a_p/2>.314$. In the five-part case the high unmarked pair has both endpoints above $2\lambda_p$. In both cases use Lemmas~\ref{lem:marked_placements_star_cancellation} and~\ref{lem:marked_placements_five_part_cancellation} at $p$ with block weights at $M$. Indeed $2L_p>.314$, $I_p-\lambda_p<.30$, $\ell_M<2\lambda_p$ and $a_p<u_M$. The star requires $I_p>1-3a_p/2$ and five parts require $3\lambda_p<a_p$, so $p>45$ and $M\ge54$. The tests $S,F$ only weaken from $p$ to $M$. Thus the same placements are available and their coefficients sum to zero.

For the balanced deletion on the original labels use Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer}. For the four-prime deletion use the split and unsplit cases of Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs}. The new auxiliary subset cut is below $.29$, so the boundary and partial summation estimates of \DLT{marked_placements_deletion_terms} still apply. The resulting independent mean vanishes by the disjoint retained pieces as in \DLT{short_roughness_rough_expansion_at_two_positions}.
\end{proof}

\begin{lemma}[The ordinary charge at all positions]\label{lem:exterior_projection_ordinary_charge_at_all_positions}
Lemma~\ref{lem:restricted_short_vector_recovery} holds with the ordinary $U$ sum over $1\le m\le244$ at $\widehat\eta_m$.
\end{lemma}
\begin{proof}
Write $c:=14665-j$. If $c>K$ the ordinary charge vanishes. Otherwise the level is $y:=\min(.314,.84995-2t_j)$. The new divisor sets are nested and closed under divisors. \DLT{marked_products_ordinary_entries} uses only the levels and divisor bounds for ordinary intersections. Since $\widehat\eta_{244}=.1805675>.1799$ and $y\le.314$, the normalizer and intersection calculations of Lemmas~\ref{lem:marked_placements_ordinary_entries} and~\ref{lem:extended_positions_nested_ordinary_entries} apply, with the same base lift. Thus the successive differences are orthogonal and vanish on primes.

Use $p_m$ of \DHLdef{def:shortened_projection_row_cutoffs} with $d$ of \DHLdef{def:marked_cancellation_projection_limits}. By Lemma~\ref{lem:exterior_projection_marked_factors_in_mixed_entry}, a nonzero limiting entry against a difference at $m$ requires $r\ge c+\min(m,n)$. For $n<m$ this implies $b_n(r)\ge c$. Otherwise $c+m\le K$ and $b_n(r)\ge b(c+m)\ge p_m$. Thus the exterior coefficient is constant on the support of the mean zero projection of Lemma~\ref{lem:all_short_positions_recovery}. For the base use $b_n(r)\ge c$ as before.

The indices $p_m$ increase weakly to $c$. Take $Q_0:=0$, $Q_m:=X_c^2/X_{p_m}$. The square expansion of \DLT{nested_cutoffs_exterior_cost_and_support} gives the ordinary cost bound
\[
 \sum_{m=1}^{244}(Q_m-Q_{m-1})/\gamma_{\widehat\eta_m}(y).
\]
The short row minimization and marked terms in Lemma~\ref{lem:restricted_short_vector_recovery} are unchanged, proving the assertion.
\end{proof}

\begin{definition}[Two ordinary sums]\label{def:exterior_projection_two_ordinary_sums}
For $7279\le j\le8192$ define $A_j,B_j$ by summing the old and new ordinary $U$ terms multiplied by $10^{24}$ and rounded down and up, respectively, term by term. Define $D_j:=A_j-B_j$.
\end{definition}

\begin{definition}[An upper bound for the old charge]\label{def:exterior_projection_upper_bound_for_old_charge}
Sum over the marked pieces containing $(j,U)$ at $k$ in \DHLdef{def:five_prime_exterior_costs} and define
\[
 H_j:=A_j+35+\lceil 10^{24}\sum_{k,l,q}\omega_k\Gamma_{lq,8192,U}/\sigma_{lq,k}\rceil.
\]
\end{definition}

\begin{lemma}[Directed differences on $U$]\label{lem:exterior_projection_directed_differences}
We have $D_j\ge0$ and $H_j$ bounds the old rounded cost in units of $10^{-24}$.
\end{lemma}
\begin{proof}
Use the nodes of Lemma~\ref{lem:restricted_short_vector_recovery} in \DHLdef{def:exterior_partition_interval_sums}. Both ordinary sums vanish through $7414$. Thereafter use $c=14665-j$ and compute $Q_m$ as in Lemma~\ref{lem:exterior_projection_ordinary_charge_at_all_positions}. In the old sum take the $35$ indices in \DHLdef{def:marked_placements_positions}, replacing $Q_{m-1}$ by the preceding value, initially zero, and using $\eta_m$ in \DHLdef{def:marked_placements_harmonic_lower_bound}. For the second sum take all $244$ indices. Taking the floor and ceiling in \DHLdef{def:exterior_projection_two_ordinary_sums} gives
\[
\begin{aligned}
 \sum_j A_j&=103992137969749180971612687789,\\
 \sum_j B_j&=103438836799206889034098395786,\\
 \min_{7415\le j\le8192}D_j&=19802845033782009678.
\end{aligned}
\]
The minimum occurs at $7415$. The old sum of ceilings exceeds $A_j$ by at most $35$.

In \DHLdef{def:adjusted_profile_polynomial_pair_integral} all weights of $f_j$ are nonnegative and $c_{1j}=d_l-2t_j$ decreases on $U$. Thus $f_j$ of \DHLdef{def:mixed_widths_pair_weights} increases, and the last charge of each line of Lemma~\ref{lem:radial_interpolation_marked_bound} bounds that line above. The combined marked ceiling in Lemma~\ref{lem:refined_roughness_prime_score} is therefore bounded by the ceiling in \DHLdef{def:exterior_projection_upper_bound_for_old_charge}.
\end{proof}

\begin{lemma}[The saving from the ordinary differences]\label{lem:exterior_projection_saving_from_ordinary_differences}
For \DHLdef{def:exterior_projection_ordinary_lifts} we have $10^{36}P\ge997574212412643637988489506756483410$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:exterior_projection_ordinary_charge_at_all_positions} and the successive differences in Lemma~\ref{lem:refined_roughness_prime_score}. Subtract $10^{-24}D_j$ from each old rounded $U$ cost on $7279\le j\le8192$. This still bounds the new cost above, and preserves the class ordering by Lemma~\ref{lem:exterior_projection_directed_differences} since $U$ comes first. The overlap lies below $7279$. Write $m_j$ for the first allocated mass in units of $10^{-36}$, so $0\le m_j\le u_j$ with the integer upper endpoint of Lemma~\ref{lem:radial_interpolation_mass_bounds}.

The old $U$ sum $C:=6732485446303605157725194108914174$ uses one product ceiling per degree. Since the costs vanish below $7279$, Lemma~\ref{lem:exterior_projection_directed_differences} gives $\sum_j m_jH_j/10^{24}\ge C-914$. Define $Z_j:=(63H_j-10000D_j)_+$. In units of $10^{-36}$ the saving is at least
\[
 \sum_j m_jD_j/10^{24}\ge
 (63(C-914)-\sum_j\lceil u_jZ_j/10^{24}\rceil)/10000.
\]
Indeed $10000D_j\ge63H_j-Z_j$ and the negative term uses only the upper mass bound.

To evaluate $H_j$ sum from $k=14529-j$ through $\min(K,14664-j)$. Take $(1,0)$ if $k+j\ge14624$ and otherwise $(2,q)$ for $q\le14623-k-j<q^+$ in \DHLdef{def:five_prime_six_intervals}. With \DHLdef{def:five_prime_fourth_powers} and the last entries of Lemma~\ref{lem:radial_interpolation_marked_bound}, addition over these $914$ degrees gives
\[
\begin{aligned}
 \sum_j H_j&=122244304580615604555922157381,\\
 \sum_j\lceil u_jZ_j/10^{24}\rceil&=156123879957047658528880159383841191.
\end{aligned}
\]
The floor of the displayed saving is $26802270316007946640780706947769$. Add it to Lemma~\ref{lem:refined_roughness_prime_score}.
\end{proof}

\begin{definition}[Two terminal heights]\label{def:two_terminal_heights}
Use the classes of \DHLdef{def:exterior_projection_ordinary_lifts}. On $A,U$ and $B',U$ take respectively $(H,s_0):=(14665h,.261747),(14482h,.265)$, with $i+j\le H/h$. Put $a_*:=.419696$, $\lambda_*:=1-2a_*=.160608$, $w_*:=(3a_*-1)/2=.129544$ and $\epsilon:=10^{-8}$. Use \DHLdef{def:distribution_ranges_subdivisions} with mesh at most $10^{-9}$, including $.5165$. Set $\theta:=\log_x Q$ for modulus size $Q$, with $|\theta-v|\le\epsilon$ above the classical cutoff.
\end{definition}

\begin{lemma}[Bilinear estimate at the terminal heights]\label{lem:bilinear_estimate_at_terminal_heights}
In \DHLdef{def:two_terminal_heights} the bilinear estimate of \DLT{distribution_ranges_bilinear_range} holds for $a_*-10^{-7}\le\gamma\le1/2$.
\end{lemma}
\begin{proof}
Keep the classical range of \DLT{distribution_ranges_bilinear_range}. Use Lemmas~\ref{lem:terminal_short_rows_four_large_primes} and~\ref{lem:extended_short_rows_joint_removal_below_pivot} for order two, taking the width $x^\delta$ of \DHLdef{def:distribution_ranges_subdivisions}. For $B',U$ throughout and $A,U$ through $v=.5165$ we have
\[
 \max\{68\omega+14\delta,56\omega+16\delta+4(.5000001-a_*)\}<.998132
\]
by substitution at $.49999,.5$ and the respective upper endpoint. This gives the direct estimate.

For $A,U$ above $.5165$ put $F:=\prod_{p\mid Q,\ p>x^{.059}}p$ on the individual modulus, writing $Q$ also for that modulus. Split $Q/F=r_0q$ with both factors singly dense at width $x^\delta$ by \DLT{terminal_short_rows_four_large_primes}, taking $r_0$ at upper exponent $\gamma-\epsilon-\log_x F$. The target fits since $\log_x F\le.3685$ and $\theta>.51649$. Put
\[
 r:=Fr_0,\qquad e':=\gamma-\log_x r,\qquad h_0:=2\theta-1+e',\qquad T:=\gamma-2h_0-\epsilon.
\]
Here $\epsilon\le e'\le\delta+\epsilon$. Take all of $F$ in $d\mid r$ if $\log_x F\le T$. Otherwise omit the third largest prime alone. Write $z$ for the omitted exponent, zero if none. Fill from $r_0$ to upper exponent $\min(T,\gamma-e'-z)$ for $d$ as in \DLT{terminal_short_rows_omitting_third_prime}. Indeed $\min(T,\gamma-e'-.0818)>.300063$ by the endpoint check below. Two primes have sum at most $.2606$, so the omitted prime exists when required. In that case the included exponent is at most $.2945$. In the other case $2h_0>e'$ gives the target $T$. The residual target thus lies between zero and $\log_x r_0$.

For $\rho:=\gamma-2h_0-\log_x d$ and $\xi$ of \DLT{additional_short_piece_bilinear_bound} we get, up to dyadic errors,
\[
 \epsilon\le\rho\le\delta+\max(\epsilon,.0818+e'-2h_0),\qquad
 \epsilon\le\xi\le2(\delta+\epsilon).
\]
The first bounds follow from single density and $z\le.0818$. For the second choose both divisors of $q$ at target $h_0/2+\delta+\epsilon$, taking $q$ itself if smaller, in which case $\xi=1-2\gamma+e'$. Freeze the targets in each dyadic block as in \DLT{additional_short_piece_bilinear_bound}, since $r$ determines $F$.

At $v=.5165,H$, take $\theta=v\pm\epsilon$, $e'=\epsilon,\delta+\epsilon$ and $\gamma=a_*-10^{-7},1/2$. Substitution of the upper endpoints for $\xi,\rho$ gives
\[
\begin{aligned}
 \theta+e'-2\gamma&<-.3094,\qquad 2\theta-\gamma+e'<.64013,\\
 4h_0-2\gamma+.5+(3\xi+\rho)/2&<-.099982,\\
 10h_0-5\gamma+1.5+2.5(\xi+\rho)&\le-247/32000000.
\end{aligned}
\]
These upper bounds and the negative of the minimum used for $d$ are maxima of affine expressions, so the endpoint check suffices. The first two savings of \DHLdef{def:divisor_incidence_scale_conditions} are $\xi,\rho$. The displayed strict margins for the other conditions absorb the dyadic errors. Apply \DLT{divisor_incidence_two_divisors} with sufficiently small internal losses.
\end{proof}

\begin{lemma}[Smooth factors at the terminal heights]\label{lem:smooth_factors_at_terminal_heights}
In \DHLdef{def:two_terminal_heights} the estimates of Lemmas~\ref{lem:distribution_ranges_one_smooth_variable} and~\ref{lem:distribution_ranges_three_smooth_variables} hold with smooth threshold $.355$, pair sums at least $1-a_*-o(1)$ in the three-factor estimate and residual exponent $0\le w\le w_*$ there.
\end{lemma}
\begin{proof}
At $v=.49999,.5,H$ we have $.25+7\omega+2\delta<.354696$. Thus the single-factor argument of \DLT{distribution_ranges_one_smooth_variable} applies, using \DLT{bilinear_estimate_at_terminal_heights} on the complement through smooth exponent $.54$ above $1/2$, and direct counting beyond it.

For the three-factor estimate keep the classical range of \DLT{distribution_ranges_three_smooth_variables}. Above it use $s,u,l,k$ of \DHLdef{def:distribution_ranges_extraction} with the new $s_0$ and $|\theta-v|\le\epsilon$. In the two maxima of \DLT{distribution_ranges_power_savings} use $\mathcal D_6$ on $A,U$ and $\mathcal D_4$ on $B',U$. At each of $v=.49999,.5,H$ take the two endpoints of each of $\theta\in[v-\epsilon,v+\epsilon]$, $s\in[s_0-\delta,s_0]$, $w\in[0,w_*]$. For the moving power take both $z=0,2w-s$ and every entry of Definitions~\ref{def:distribution_ranges_fourth_moment_powers} and~\ref{def:distribution_ranges_sixth_moment_powers} as appropriate. The resulting upper bounds are
\[
\begin{array}{c|rr}
 &\text{central}&\text{moving}\\ \hline
 A,U&-.00952294&-67973/38400000000\\
 B',U&-.01781489&-.00552088
\end{array}
\]
The same substitutions give $k>.07882$ and on $A,U$ give $u-6w/7>.12720$. Each fixed choice is affine after taking the indicated endpoints successively. In particular on $A,U$ the moving term with $2w-k-2l$ attains the stated bound.

For $B',U$ use the first extraction of \DLT{distribution_ranges_three_smooth_variables} by Lemma~\ref{lem:extended_short_rows_joint_removal_below_pivot}. For $A,U$ start with the largest two primes of $F$ or all if fewer occur. In the notation of \DLT{terminal_short_rows_four_large_primes} we have $f_1+f_2\le.2606<s_0$ and $s_0+f_3+f_4\le.409247$. Thus the target fits in the stripped product. Fill from it to upper exponent $s_0$, retaining a doubly dense factor. Since $\max(2f_4+f_3,2f_3)\le.2132<\theta+\delta-s$, the insertion of $f_4,f_3$ in Lemma~\ref{lem:singly_dense_complement_second_extraction} leaves a singly dense complement. The bound on $u-6w/7$ permits its divisor choice at $M^{6/7}$. The divisor losses and Fourier retreats of \DLT{distribution_ranges_three_smooth_variables} are therefore covered by the strict savings above.
\end{proof}

\begin{lemma}[The residual exponent without a block cutoff]\label{lem:terminal_heights_residual_exponent}
At the heights of \DHLdef{def:two_terminal_heights} the signed expansion of Lemma~\ref{lem:ordinary_lifts_signed_estimate} and the mixed expansion of \DLT{marked_placements_ordered_assignments} admit the bilinear or smooth estimates of Lemmas~\ref{lem:bilinear_estimate_at_terminal_heights} and~\ref{lem:smooth_factors_at_terminal_heights} on every term. In the mixed expansion allow marked labels up to $.314$ with total at most $.314$.
\end{lemma}
\begin{proof}
Use roughness $.1606$ on the signed side. On the mixed side use $R_{\beta_n}$ on unmarked remainders and labels through $.1799$, and $R_{.16}$ on larger marked labels. These select primes on the marked ranges, since $\beta_n\ge.09$, $\beta_n\le.16<.1799$ and $.314<2(.16)$. In Lemmas~\ref{lem:auxiliary_factorizations_rough_factor_expansion} and~\ref{lem:extended_positions_rough_factors} all small factors from the expansion have exponent below $\lambda_*$. Thus every part above $\lambda_*$ is smooth. There are at most four such parts on the signed side. On the mixed side there are at most three unmarked and two marked, by the block expansion of \DLT{marked_placements_large_parts}.

Work with limiting exponents of total one, using Lemmas~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} and~\ref{lem:extended_positions_rough_factors} for the boundaries. A subset with sum in $[a_*,1-a_*]$ gives the bilinear estimate, including an $o(1)$ error at either endpoint. A smooth part of size at least $.355$ gives the single-factor estimate. Otherwise a sum below $a_*$ stays below it on adding any unused part of size at most $\lambda_*$, since $a_*+\lambda_*=1-a_*$. Call parts above $\lambda_*$ large and let $w$ be the total of the small parts. There must be at least three large parts, since otherwise the whole list splits into two low sums.

With three large parts each together with $w$ is below $a_*$. Hence each complementary pair exceeds $1-a_*$ and $1+2w<3a_*$. This gives $w<w_*$ and the three-factor estimate. With four, exactly one pair of each complementary pairing is high, since a low pair stays low on adding $w$. In a star the three low pairs among the leaves have sum below $3a_*$ even after adding $w$ to each pair. The center therefore exceeds $1-3a_*/2+w/2\ge.370456$, a contradiction. In a triangle each vertex is below $a_*-\lambda_*$ by pairing with the fourth part, whereas $2(a_*-\lambda_*)<1-a_*$.

With five large parts every pair is low since its complementary triple exceeds $3\lambda_*>a_*$. Let $S$ be the sum of the three unmarked large parts. The two marked ones sum to at most $.314$, so $S+w\ge.686$. Adding $w$ to each of the three unmarked pairs gives $2S+3w<3a_*$, contradicting $2(.686)>3a_*$. This exhausts the alternatives.
\end{proof}

\begin{lemma}[Signed comparison through degree $14665$]\label{lem:terminal_heights_signed_comparison}
For $A,U$ the limiting exterior entry for $p-b(a_*)$ vanishes when $i+j\le14665$.
\end{lemma}
\begin{proof}
Set $b:=.1606$ and $D_b:=R_b-\mathbf1_{\{1\}}$. Apply \DLT{terminal_heights_residual_exponent} to $\sum_{t=1}^4(-1)^{t-1}D_b^{*t}/t$, fixing any terminal units. On a squarefree product of $k$ primes above $x^b$ the coefficient is
\[
 \sum_{t=1}^4\frac{(-1)^{t-1}}t\sum_{j=0}^t(-1)^{t-j}\binom tj j^k
\]
by counting ordered nonempty boxes. For $1\le k\le6$ this gives $1,0,0,0,-24,-240$ respectively, and $7b>1$. Split six primes into triples since $3b>a_*$. For five remove the products with a pair reaching $a_*$ by grouping the first such pair against the complementary triple. Each group has size at least $a_*-o(1)$. Use \DLT{bilinear_estimate_at_terminal_heights} with the prime box argument of Lemma~\ref{lem:ordinary_lifts_signed_estimate}. In the remaining five-prime products deleting two disjoint pairs leaves an exponent at least $\lambda_*-o(1)>b$, so the coefficient is exactly that of $p-b(a_*)$ off negligible boundaries. Repetitions and separation of cuts use Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}. The independent mean is zero by \DLT{distribution_ranges_partition}.
\end{proof}

\begin{definition}[First band and rows]\label{def:terminal_heights_first_band_and_rows}
In \DHLdef{def:exterior_projection_ordinary_lifts} take $C_U:=14665$, keeping $D_U:=14623$, $E_U:=14528$. Set $r:=i+o_g$ with offsets $(0,183,646)$ and row limits $(7250,7067,6587)$ in order $A,B',Z$. On $Y_1$ take $a:=a_*$, $d:=a_*-.4$, $a_A(0):=a_*$ and $a_A(v):=\max(.4,.41959-4h(v-1))$ for $v\ge1$. Keep all other cutoffs of Definitions~\ref{def:five_prime_pair_cutoff_on_row} and~\ref{def:five_prime_class_cutoffs} in $v:=k-r$, with $a_2:=.41365$.
\end{definition}

\begin{lemma}[Restriction and charge on the longer band]\label{lem:terminal_heights_long_band_charge}
\DLT{five_prime_row_penalty_on_single_piece} holds for \DHLdef{def:terminal_heights_first_band_and_rows} with the new fourth powers of \DHLdef{def:five_prime_fourth_powers} and charges of \DHLdef{def:five_prime_charges_on_one_interval} at the levels of \DHLdef{def:radial_interpolation_charge_levels}.
\end{lemma}
\begin{proof}
Only $U$ occurs on $Y_1$, where $14624\le k+j\le14665$. On $A$ at $v=0$ use \DLT{terminal_heights_signed_comparison}. For $v\ge1$ the degree sum is at most $14664-(v-1)$, so use the first range of \DHLdef{def:additional_short_pieces_heights} at $v-1$, stopping at the terminal cutoff. On $B'$ the unshifted degree sum is at most $14482-v$ and on $Z$ it is at most $14019$. Thus the original row restrictions of Lemmas~\ref{lem:five_prime_bilinear_range_for_selected_piece}, \ref{lem:enlarged_rows_prime_and_correction_entries} and~\ref{lem:additional_short_row_pairings} apply. For the second band and omitted terms the upper degree bounds have only decreased on $B'$ and are unchanged otherwise. In particular on $B',U$ in the second band we have $i+j\le14440-q-v\le14482-(41+q+v)$.

In the form for $b(a_*)$ restrict each row to $b(a_g(v))$ as in \DLT{five_prime_row_penalty_on_single_piece}. For intersections use the smaller cutoff. The short calculation of Lemmas~\ref{lem:ordinary_lifts_short_entries} and~\ref{lem:additional_short_row_pairings} uses the largest pair between $.4-o(1)$ and $a_*<.42$ and smallest exponent at least $\lambda_*-o(1)$. Thus distinct rows remain orthogonal. Dilation about equal exponents multiplies volume by $\Phi_{10,g}(v)$, and convexity bounds the reciprocal product as in \DLT{five_prime_row_penalty_on_single_piece}. This gives the diagonal bound $M(a_*)\Phi_{10,g}(v)$.

For a marked pair with upper sum $\xi$ on the new polygon, $1-3a_*/2\le\xi\le a_*$. Since $7279h\le t_j\le.296$, the level $.84995-2t_j-\xi/2$ lies between $.039$ and $.139$. Each marked prime exceeds this level and the retained cap since $\lambda_*>.16$. The two-piece completion of Lemma~\ref{lem:two_marked_product_pieces} applies with the same bound $\nu\ge2T-.69990-o(1)$. The rescaled polygon of \DHLdef{def:adjusted_profile_full_pair_polygon} is unchanged. In \DHLdef{def:adjusted_profile_polynomial_pair_integral} sum the $21$ terms on each of the $1152$ triangles with $d=.019696$ and $c_{1j}=.84995-2t_j$. Taking the ceiling once per degree in \DHLdef{def:charges_for_adjusted_profile} gives
\[
 10^{10}(\Gamma_{10,7099U},\Gamma_{10,8192U},\sum_{j=7099}^{8192}\Gamma_{10,jU})
 =(1544144,3743023,2544608465).
\]
Use Lemma~\ref{lem:radial_interpolation_marked_bound} unchanged for the second band. Expanding the square in \DLT{five_prime_row_penalty_on_single_piece} proves the claim.
\end{proof}

\begin{definition}[Exterior cutoffs and projection supports]\label{def:terminal_heights_projection_supports}
On $U$ take $\eta_1:=.314$ and $\eta_m:=\widehat\eta_m$ of \DHLdef{def:exterior_projection_prime_cutoffs} for $2\le m\le244$. Retain the base lift and the other exterior lists. Put $\delta_s:=\mathbf1_{s=U}$, $c:=C_s+1-j$ and $t:=c+m-\delta_s$. With $b,b_n$ of Definitions~\ref{def:shortened_projection_last_position_of_row} and~\ref{def:marked_cancellation_projection_limits} put
\[
 b'_n(r):=b_n(r)+1,\qquad p_m:=\begin{cases}\min(c,b(t)+1)&t\le K,\\ c&t>K.\end{cases}
\]
\end{definition}

\begin{lemma}[Mixed entries with the full first lift]\label{lem:terminal_heights_mixed_entries_with_full_first_lift}
For Definitions~\ref{def:terminal_heights_first_band_and_rows} and~\ref{def:terminal_heights_projection_supports} the limiting mixed entry on $A,B'$ vanishes through $r+j\le C_s+\min(m,n)-\delta_s$, with $m:=244$ for the base.
\end{lemma}
\begin{proof}
Except at the first lift on $U$ this follows from Lemmas~\ref{lem:roughness_four_prime_terms_and_short_pairs} and~\ref{lem:exterior_projection_marked_factors_in_mixed_entry}. Indeed $C_s-\delta_s$ is the former cutoff and the former row index is at most $r$.

At that lift $r+j\le14665$, so $i+j\le14665$ on $A$ and $i+j\le14482$ on $B'$. In the ordered assignments of \DLT{marked_placements_ordered_assignments} use $\eta_1=.314$ throughout the multiplier. The lift divisor has at most two primes, all above the short roughness threshold and their total exponent is at most $.314$. On its marked labels and the unmarked remainders apply \DLT{terminal_heights_residual_exponent}. The numerator of the multiplier is monotone in the remaining length, so partial summation is unchanged.

For the balanced deletion on the original prime labels choose the first witnessing subset as in Lemma~\ref{lem:all_short_positions_mixed_entries_at_each_integer}. Its shorter side is at least $a_n-o(1)$ and $a_n\ge.41959+4h>a_*$. For the four-prime deletion evaluate the multiplier on the original labels and extend them as in Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs}. Any split there gives a subset with both sides at least $a_n-o(1)$, so \DLT{bilinear_estimate_at_terminal_heights} applies in both deletions. The extended four rough factors have at most four large parts and use the same alternatives as in \DLT{terminal_heights_residual_exponent}. The lift subset cut is at most $.314$, within the range of \DLT{marked_placements_deletion_terms}. Lemma~\ref{lem:extended_positions_rough_factors} handles the boundaries and repetitions. The independent mean vanishes by disjointness of the retained pieces.
\end{proof}

\begin{definition}[Comparison through degree $14665$]\label{def:terminal_heights_comparison}
Apply \DHLdef{def:exterior_projection_ordinary_lifts} with Definitions~\ref{def:terminal_heights_first_band_and_rows} and~\ref{def:terminal_heights_projection_supports} and the prices of \DLT{terminal_heights_recovery_with_longer_first_band}. Replace $b_n$ by $b'_n$ in $J_i^*$ of Lemma~\ref{lem:all_short_positions_recovery}. Recompute $a_m,Q_m$ by \DHLdef{def:nested_cutoffs_exterior_coefficients} at the new $p_m$. Use the costs of \DHLdef{def:marked_cancellation_costs_with_shortened_projections} with the new lists and \DLT{terminal_heights_long_band_charge}.
\end{definition}

\begin{lemma}[Recovery with the longer first band]\label{lem:terminal_heights_recovery_with_longer_first_band}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:terminal_heights_comparison}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&967&1827&809&1092&1582&1515&1366&1882\\
 b_k'&946&726&805&837&783&989&1963&1819\\
 c_k'&1547&797&727&750&386&389&474&469\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1389&1491&1323&1068&1024&977&1030&940\\
 b_k'&1617&1581&1455&1285&1245&1237&1238&1233\\
 c_k'&420&467&486&466&495&555&614&663\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&1012&972&1051&1077&1109&1100&978&1201\\
 b_k'&1250&1262&1285&1289&1283&1285&1287&1297\\
 c_k'&719&762&803&828&838&847&856&860\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1126&1288&1118&1607&747&1446\\
 b_k'&1312&1311&1314&1313&1310&1311\\
 c_k'&865&872&873&867&861&860
\end{array}
\]
There are $999$ positive differences and $15625000000000q_{7000}=7591554805301$.

A nonzero limiting entry against the ordinary difference at $m$ requires $r\ge c+\min(m,n)-\delta_s$ by \DLT{terminal_heights_mixed_entries_with_full_first_lift} applied to the two lifts. If $n<m$, then $b'_n(r)\ge r-n+1\ge c$. This bound also holds for the base lift for every $n$. If $m\le n$, then $t\le r\le K$, so $b'_n(r)\ge b(t)+1\ge p_m$ by monotonicity. Thus the coefficient is constant on the support of each mean zero difference as in Lemma~\ref{lem:exterior_support_for_shortened_projections}.

Here $b'_1(r)=r$ and $b'_n(r)$ decreases weakly with $n$. The projection of Lemma~\ref{lem:variable_last_position_comparison} is $t_i-\mathbf1_{k\ge b'_n(r)}/X_{b'_n(r)}$, with squared norm $Y_i-1/X_{b'_n(r)}$. Take successive differences and apply Lemmas~\ref{lem:roughness_four_prime_terms_and_short_pairs} and~\ref{lem:short_roughness_norm_bounds_with_finer_cutoffs} on the short side. Summation by parts gives the stated $J_i^*$ as in Lemma~\ref{lem:all_short_positions_recovery}.

For $c\le K$ the $p_m$ increase weakly to $c$ since $d\le244$ and $\delta_s\le1$. Thus $Q_m$ increases weakly to $X_c$. The first lift still has level $y\le.314$, and the divisor sets are nested. Lemmas~\ref{lem:marked_products_ordinary_entries} and~\ref{lem:marked_placements_ordinary_entries} apply also to $\eta_1=.314$ since $y\le\eta_1$ on $U$. The square calculation of Lemma~\ref{lem:exterior_projection_ordinary_charge_at_all_positions} gives the ordinary cost with the new $Q_m$, zero for $c>K$. Use \DLT{terminal_heights_long_band_charge} on the seven pieces and minimize the row penalty as in \DLT{five_prime_seven_pieces}.
\end{proof}

\begin{lemma}[Prime score for the longer first band]\label{lem:terminal_heights_prime_score_for_longer_first_band}
For \DHLdef{def:terminal_heights_comparison} we have $10^{36}P\ge 997601624484792039650268464518139677$.
\end{lemma}
\begin{proof}
Use the rounding of Lemma~\ref{lem:radial_interpolation_prime_score} at the new prices with the charges of \DLT{terminal_heights_long_band_charge}. Round the ordinary terms up separately at all $244$ positions on $U$ and at the original $35$ positions elsewhere. The lower sums for $T_i$ are positive wherever used. The $4{,}815$ rewards and $4{,}376$ costs, grouped by degree, are respectively nonincreasing and nondecreasing in class order. The overlap cost remains zero since $2K\le E_U$. Use successive differences on the same cumulative bounds of Lemma~\ref{lem:radial_interpolation_mass_bounds}. Rounding each product down for rewards and up for costs gives the following sums in units of $10^{-36}$.
\[
\begin{array}{crcr}
 A&276190193202765937623799408906200908&U&6713789048879373938805969644849742\\
 B'&1767507103882057774828527288884740&V&77722933207691399908267542816227\\
 Z&60145202225321037939971732249045&W&114083910150648483864438865315786\\
 &&W'&733516640882860408833473544397
\end{array}
\]
In \DLT{terminal_heights_recovery_with_longer_first_band} add the three rewards to the early sum of Lemma~\ref{lem:radial_interpolation_mass_bounds} and subtract the four costs.
\end{proof}

\begin{definition}[Short tests with an earlier last pivot]\label{def:earlier_pivot_short_tests}
In \DHLdef{def:terminal_heights_comparison} retain the grades, degree ranges, offsets and order of selection. On $A$ use $J_{1.55}(.055)$. In grade zero require $n(.055)\le2$ and $n(.0657)\le1$, and in grade one require $n(.055)\le1$. On $B'$ use $J_1(.0669)$ with $n(.0728)\le1$ in grade zero and $n(.0663)\le1$ in grade one. Keep the remaining short class $Z$.
\end{definition}

\begin{definition}[Exterior tests at the new pivot]\label{def:earlier_pivot_exterior_tests}
On $U$ use $J_{1.45}(.055)$ with $n(.055)\le2$ and $n(f_l)\le1$ for $(f_0,f_1):=(.0818,.074)$. Retain the grades and counts on $V$, requiring $S_k\ge.45b_{k+1}$ for $0\le k<8$ and $S_8\ge\max(.03275,t_j-.2255)$. Keep \DHLdef{def:distribution_ranges_remaining_classes} on the remainder. Remove $A$ from the exterior through $K$ as in \DHLdef{def:separate_limits_pieces}.
\end{definition}

\begin{lemma}[Stripping at $.055$]\label{lem:earlier_pivot_stripping}
\DLT{terminal_short_rows_four_large_primes} holds for Definitions~\ref{def:earlier_pivot_short_tests} and~\ref{def:earlier_pivot_exterior_tests} with the primes above $x^{.055}$ removed for order three. The bilinear and three-factor estimates on $A,U$ remain valid at all the heights used in \DLT{terminal_heights_recovery_with_longer_first_band}.
\end{lemma}
\begin{proof}
Every $A$ passes the $U$ tests, since the size bounds on $A$ are stronger and its count cutoffs imply both exterior counts. Thus this covers two $A$ pieces as well. As in Lemma~\ref{lem:mixed_comparison_one_side_of_pairing}, for an inclusive pivot of exponent $\lambda\le.055$ take the first test whose upper endpoint is at least $\lambda$. The two lists supply at least $(1.55+1.45)\lambda=3\lambda$ strictly below the pivot. These factors all survive stripping. Bound the modulus tail by the two physical tails before removing any repetitions. Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives order three on the stripped factor with the same width, and the small pivots suffice for order two on the original modulus.

Since $y\ge\lambda$ for each individual factor, the sorted upper lists for the removed primes are still
\[
 A:\quad (.0985,.0657),\ (.1303,0),\qquad
 U:\quad (.0985,.0818),\ (.1303,.074).
\]
Consequently the large pivot bound for order two is still $.5212$ by \DLT{terminal_short_rows_four_large_primes}. All bounds there on $f_1,f_2,f_3,f_4$ and their sums hold unchanged. In particular the sum of the largest two is at most $.2606$, and including the fourth costs at most $.2945$ in total. Hence the third-prime omission and the two-prime extraction in Lemmas~\ref{lem:terminal_short_rows_omitting_third_prime}, \ref{lem:singly_dense_complement_second_extraction}, \ref{lem:bilinear_estimate_at_terminal_heights} and~\ref{lem:smooth_factors_at_terminal_heights} work with this stripped product. The removed primes are determined by the same fixed threshold on every modulus. The exponents in those estimates depend only on the displayed caps, heights and widths.
\end{proof}

\begin{lemma}[Two factors in the second short class]\label{lem:earlier_pivot_two_factors_in_second_short_class}
The density bounds for $A,V$ and $A,W$ of Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries} and those for $B',U$, $B',V$, $B',W$ and $Z,U$ of Lemma~\ref{lem:extended_short_rows_joint_removal_below_pivot} hold for Definitions~\ref{def:earlier_pivot_short_tests} and~\ref{def:earlier_pivot_exterior_tests}.
\end{lemma}
\begin{proof}
Write $F$ for the exponent of the inclusive tail at pivot $\lambda$ and $T$ for the degree sum in exponent units. For $A,V$ the first eight tests supply $2\lambda$ through $.05$. From $.05$ to $.059$ the ninth tests supply at least $.08525+.03275=2(.059)$ below the pivot. Above $.059$ the former tail calculation in Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries} applies, since the new $A$ count at $.055$ implies the former count at $.059$ and the $V$ tail is at most $.2255$. This proves order two for $H\ge.52131$. On $A,W$ the $A$ tests suffice through $.059$. At higher pivots the tail plus the pivot on a contributing $A$ is at most $\max(.0985+2(.0657),2(.1303))=.2606$. Thus $F+\lambda\le\max(.2606+.2578,.296+.1705)=.5184$.

On $B',U$ the first eight tests suffice through $.05$. Up to $.0663$ the ninth tests then supply at least $.0669+.07975>2(.0663)$. Above $.0663$ a grade-zero $B'$ can contribute at most two factors. Indeed its tail exponent is at most $Kh-.0669<3(.0663)$ by the size test. If two occur, the smaller is at most $.0728$ by the count test, and the larger is at most $.0985$ by the grade. Thus
\[
 F+2\lambda\le .0985+.0728+.2043+2(.0728)=.5212,
\]
where the inequality uses the two bounds on $B'$ and the larger of the two tail sums on $U$. If at most one occurs, including in grade one, \DLT{distribution_ranges_other_rows} gives the same upper bound. This proves order two for $H\ge.52131$.

For $B'$ against $V,W$ use the $B'$ tests through $.0663$. Above this point the two-factor case gives $F+\lambda\le .0985+2(.0728)+.2578=.5019$. Otherwise use $\max(.2578+2(.1303),.296+.1705)=.5184$. On $Z,U$ use the $U$ tests through $.055$. At higher pivots its tail plus pivot when contributing is at most $.2783$ by the upper lists in Lemma~\ref{lem:earlier_pivot_stripping}. The bound $\max(6587h+.2783,.296+.1705)<.51844$ suffices. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} in each case.
\end{proof}

\begin{lemma}[Short and exterior pairings at the new pivot]\label{lem:earlier_pivot_short_and_exterior_pairings}
The short entries, ordinary intersections, mixed estimates and seven marked bounds used in \DLT{terminal_heights_recovery_with_longer_first_band} hold with Definitions~\ref{def:earlier_pivot_short_tests} and~\ref{def:earlier_pivot_exterior_tests}.
\end{lemma}
\begin{proof}
For two $A$ pieces use Lemma~\ref{lem:earlier_pivot_stripping} through $2K$. In any other short pair with $A$ or $B'$ the size test of that side suffices through $.055$ or $.0663$, respectively. At a higher pivot that side contributes at most $.2606$ including the pivot, even with two factors since $.0985+2(.0728)<.2606$. If the other degree is at most $J$, use $Jh+.2606<.51844$ when the tested side contributes and $Kh+.1705$ otherwise. For $A,B'$ choose $A$ as tested side. A $Z$ row against a short $Z$ piece has degree sum at most $6587+J<13837$. These are the short bounds of \DLT{additional_short_row_pairings}.

For ordinary intersections of two pieces from $A,B'$ use single density at $T\ge.499995$. Up to $.0663$ either short test supplies the pivot. Above $.0663$ the inclusive tail plus pivot is at most $2(.0985+.0728)+.1303<.499995$. Against $V,W$ use the bound $.5184$ of Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class}, using also the $A,W$ argument for $A,V$. Thus the widths in \DLT{terminal_short_rows_intersections_and_mixed_tests} suffice. Pairs with $Z$ or $W'$ retain the degree and level bounds of Lemmas~\ref{lem:additional_short_row_pairings} and~\ref{lem:ordinary_levels_remaining_pairs}.

On $U$ at $j\ge7279$ the tests give single density through $.074$ since $.07975>.074$. At higher pivots a contributing side costs at most
\[
 \max(.0985+2(.0818),2(.1303))=.2621<7279h
\]
including the pivot, since two factors are possible only in grade zero. If the side does not contribute use $.296+.1705$. Thus the single density arguments of Lemmas~\ref{lem:ordinary_levels_density_with_exterior_piece} and~\ref{lem:radial_interpolation_mixed_term_density} apply. For $U,U$ add the two removals through $.074$. Above it, when both contribute, each tail plus pivot costs at most $.2621$. If just one contributes use $.2043+2(.1303)<2(7279h)$. Hence order two holds for the marked and ordinary pairs of Lemmas~\ref{lem:two_marked_product_pieces} and~\ref{lem:marked_products_ordinary_entries}. Against $A,B'$ take order two at $T\ge.52131$ by Lemmas~\ref{lem:earlier_pivot_stripping} and~\ref{lem:earlier_pivot_two_factors_in_second_short_class} with $H:=T$.

The signed estimates and mixed expansions of Lemmas~\ref{lem:additional_short_row_pairings}, \ref{lem:roughness_four_prime_terms_and_short_pairs}, \ref{lem:exterior_projection_marked_factors_in_mixed_entry}, \ref{lem:terminal_heights_signed_comparison} and~\ref{lem:terminal_heights_mixed_entries_with_full_first_lift} use just these densities and the unchanged degree sums, divisor levels and short vectors. In particular the three-factor extraction on $A,U$ now uses the primes above $x^{.055}$. The cuts have null boundaries by Lemma~\ref{lem:mixed_comparison_splitting_lists}, and the overlap is removed inside $U$ by Lemma~\ref{lem:earlier_pivot_stripping}. Thus the independent means and the restriction argument of \DLT{terminal_heights_long_band_charge} are unchanged per unit mass.
\end{proof}

\begin{lemma}[Mass bounds with the revised counts]\label{lem:earlier_pivot_mass_bounds_with_counts}
\DLT{separate_limit_evaluation_partial_sums} holds for Definitions~\ref{def:earlier_pivot_short_tests} and~\ref{def:earlier_pivot_exterior_tests}. The total mass endpoints, the early sum and the budget bounds of Lemma~\ref{lem:radial_interpolation_mass_bounds} are unchanged.
\end{lemma}
\begin{proof}
Keep the products and erasures of Lemma~\ref{lem:radial_interpolation_mass_bounds}. For each grade start with $g_i,h_i'$ as in Lemma~\ref{lem:enlarged_class_cumulative_bounds}. Before the nine size charges subtract the following count charges in grades zero and one, respectively. Write $N_l(f,k):=N_{il}(f,k)$ and $R(f):=R_i(f)$ at the current degree.
\[
\begin{array}{c|ll}
 A&N_0(.055,3)+N_0(.0657,2)&R(.055)\\
 B'&N_0(.0728,2)&\min(N_1(.0663,2),R(.0663))\\
 U&N_0(.055,3)+N_0(.0818,2)&N_1(.055,3)+\min(N_1(.074,2),R(.074))\\
 V&N_0(.0974,2)&R(.0818)
\end{array}
\]
Indeed Lemma~\ref{lem:mixed_evaluation_large_factor_counts} covers the separate counts. In grade one the factor above $.0985$ supplies the first member of a distinct ordered pair whenever the two-factor test fails, so \DLT{short_piece_cumulative_masses} gives the second bound.

For each size charge use \DHLdef{def:mixed_evaluation_failure_sums} with the new thresholds. In particular for $k=8$ take $.08525,.0669,.07975,\max(.03275,t_i-.2255)$ in the displayed class order. Use the unrestricted cell bound on grade zero of $B'$ at every test. Elsewhere retain \DHLdef{def:terminal_short_rows_size_charges_after_count_tests} with the former caps for $k=6,7,8$, taking the smaller upper integer before multiplying by the threshold factor. In grade one of $A$ the new count implies $n(.059)\le1$, so the former cap $.059$ still applies. The other required counts for Lemma~\ref{lem:initial_threshold_restricted_charge} are unchanged. Take positive parts after all charges.

For the new inputs include $.055,.0728$ in the recurrence of \DLT{degree_masses_mass_and_budget}. At $.055$ take the first three positive nodes of \DHLdef{def:mixed_evaluation_count_charges} in both grades and the two nodes involving the new cutoff in \DHLdef{def:distribution_profile_bivariate_charge}. At $.0728$ take the first two positive nodes in grade zero. The count inputs are below $1.04$ since $(.1303^2-.055^2)/(2(.1303)(.055))<1$. The sum of absolute multipliers is at most $8\cdot10^6/6$ in a third difference and at most $40000$ otherwise. Integer comparison gives absolute numerator below $2I_0'$ for each new central sum. Thus Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with $I>.58$ as in Lemma~\ref{lem:radial_interpolation_mass_bounds} permits the directed rounding of \DHLdef{def:mixed_widths_directed_endpoints}.

On $e<i\le K$ the two $A$ floors sum separately to
\[
 287162156652197868847918880626206896,\qquad
 3602188017514114747676320571565017.
\]
Taking the grade-wise maxima in \DHLdef{def:mixed_evaluation_cumulative_floors} gives the cumulative lower sums on $e<i\le K$ and $J<j\le N$, before removing $A$,
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&290764344669711983595595201197771913&291639638261111083407875594250743958\\
 U,V&18959770851745568948733866905215941&18976248361532641240258718668246749
\end{array}
\]
Each maximum bounds the union below. \DHLdef{def:profile_evaluation_size_charges} charges $W'$ over all three grades without the earlier exclusions. Its upper sum remains $500548863366627706519012$.
\end{proof}

\begin{definition}[Projection length varying with degree]\label{def:earlier_pivot_projection_length_varying_with_degree}
Apply \DHLdef{def:terminal_heights_comparison} with Definitions~\ref{def:earlier_pivot_short_tests} and~\ref{def:earlier_pivot_exterior_tests} and the prices of Lemma~\ref{lem:earlier_pivot_recovery}. In \DHLdef{def:terminal_heights_projection_supports} replace the length of \DHLdef{def:marked_cancellation_projection_limits} by
\[
 d(r):=244-\lfloor21(r-7152)_+/50\rfloor\qquad(r\le K).
\]
Recompute $b(r),b'_n(r),p_m$ and the exterior coefficients at these lengths.
\end{definition}

\begin{lemma}[Recovery at the revised pivot]\label{lem:earlier_pivot_recovery}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:earlier_pivot_projection_length_varying_with_degree}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&962&1871&821&1039&1491&1468&1305&1712\\
 b_k'&937&715&795&826&772&979&1847&1707\\
 c_k'&1531&829&763&752&392&386&457&446\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1316&1429&1299&1069&1015&995&988&995\\
 b_k'&1546&1538&1437&1280&1243&1234&1235&1238\\
 c_k'&406&456&481&464&494&553&612&666\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&989&989&1011&1089&1030&1104&966&1168\\
 b_k'&1242&1253&1273&1285&1281&1286&1291&1301\\
 c_k'&713&756&795&825&836&848&859&862\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1189&1250&1261&1427&749&1589\\
 b_k'&1314&1314&1316&1314&1311&1312\\
 c_k'&867&873&874&867&861&861
\end{array}
\]
The multipliers preserve all $999$ positive differences. At $7000$ we obtain
\[
 10^{15}q_{7000}=481572212221943.
\]

The length $d(r)$ decreases weakly from $244$ to $203$. Thus $b(r)=r-d(r)$ is increasing. For each tested row $b'_1(r)=r$ and the supports $k\ge b'_n(r)$ are nested. Lemma~\ref{lem:earlier_pivot_short_and_exterior_pairings} gives the mixed cutoff of \DLT{terminal_heights_mixed_entries_with_full_first_lift}. Hence for a nonzero limiting entry we have $b'_n(r)\ge c$ if $n<m$ and $b'_n(r)\ge b(c+m-\delta_s)+1$ otherwise, as in \DLT{terminal_heights_recovery_with_longer_first_band}. These inequalities give constancy on each required support. Also $p_m$ increases weakly to $c$ since $d\le244$. The ordinary summation by parts of Lemma~\ref{lem:exterior_projection_ordinary_charge_at_all_positions} therefore holds at the new prices and lengths. The short norm ceilings of \DLT{short_roughness_norm_bounds_with_finer_cutoffs} depend only on the short vectors. Apply the square recovery of \DLT{terminal_heights_recovery_with_longer_first_band} with the unchanged seven charges per unit mass and minimize in each row.
\end{proof}

\begin{lemma}[Prime score at the revised pivot]\label{lem:earlier_pivot_prime_score}
For \DHLdef{def:earlier_pivot_projection_length_varying_with_degree} we have $10^{36}P\ge 997666298665801958323003153916261640$.
\end{lemma}
\begin{proof}
Use the rounding of Lemma~\ref{lem:radial_interpolation_prime_score} at the new prices with the charges of \DLT{terminal_heights_long_band_charge}. Round the ordinary terms up separately at all $244$ positions on $U$ and at the original $35$ positions elsewhere. The lower sums for $T_i$ are positive wherever used. The $4{,}815$ rewards and $4{,}376$ costs, grouped by degree, are respectively nonincreasing and nondecreasing in class order. The overlap cost remains zero since $2K\le E_U$. Use successive differences on the cumulative bounds of Lemma~\ref{lem:earlier_pivot_mass_bounds_with_counts}. Rounding each product down for rewards and up for costs gives the following sums in units of $10^{-36}$.
\[
\begin{array}{crcr}
 A&277263393805104159353894402681919461&U&6743932815961480302852416978310266\\
 B'&795649064666762362232413651174902&V&80425367005751463804057913117366\\
 Z&55881425594535976708864264052122&W&113641857950480583955096239221376\\
 &&W'&733973443106915909021667566973
\end{array}
\]
In Lemma~\ref{lem:earlier_pivot_recovery} add the three rewards to the early sum of Lemma~\ref{lem:radial_interpolation_mass_bounds} and subtract the four costs.
\end{proof}

\subsection{A second divisor in the moving sixth moment}\label{subsec:moving_moment}

\begin{definition}[Two local columns]\label{def:moving_moment_two_local_columns}
Use normalized Kloosterman sums as in Definition~\ref{def:kloosterman_sums}. For $z\ne0$ modulo $p$ define $t_p(z,m):=\mathrm{Kl}_{2,p}(z/m)-p^{-3/2}$ on units $m$, zero otherwise. Define $T_p(z,h):=\mathrm{Kl}_{3,p}(-hz)+p^{-2}$ on units $h$, and $T_p(z,0):=p^{-2}$.
\end{definition}

\begin{definition}[Complete correlations]\label{def:moving_moment_complete_correlations}
For $F=t,T$ use the product $F_q$ at squarefree $q$ with independent unit parameters $z\in G_q:=(\mathbb Z/q\mathbb Z)^\times$. Write $K_q^F(\mathbf m)$ for the sum over $z$ of the product of six columns at $m_1,\ldots,m_6$, conjugating the last three.
\end{definition}

\begin{definition}[Families of divisors]\label{def:moving_moment_families_of_divisors}
For a set $\mathcal D$ of squarefree $d\asymp D$, define $S_F(\mathcal D,M):=\sum_{0<|m_i|\le M}|\sum_{d\in\mathcal D}b_d K_d^F(\mathbf m)|^2$, where $|b_d|\le1$. All scales are at least one and polynomially bounded in $x$. Here $\ll_*$ permits $x^{o(1)}$.
\end{definition}

\begin{lemma}[Local columns]\label{lem:moving_moment_local_columns}
The unitary Fourier transform of $t_p$ is $T_p$. A singleton modulo sign gives $K_p^F=O(\sqrt p)$ for either column.
\end{lemma}
\begin{proof}
Use the negative sign in the transform. Opening the two-variable sum, the phase on units is $v+z/(mv)-hm$. For $h\ne0$ the two variables $v,-hm$ give the normalized three-variable sum. The scalar correction adds $p^{-2}$. For $h=0$ the unnormalized sum of the uncorrected columns is $p^{-1/2}$, leaving $p^{-3/2}$ after the correction and before the Fourier normalization. Thus the transform in the opposite direction returns $t_p$, with zero value at label zero.

A zero label gives the assertion directly. For unit labels use the complete correlation estimates for the rank two and rank three traces in \DLT{complete_trace_correlations}. A singleton even up to sign excludes an exceptional configuration in either estimate. Terms containing a scalar correction cost $O(1)$ by the boundedness of the traces. Also, for either column,
\[
 \sum_{z\in G_p}F_p(z,r)\overline{F_p(z,s)}=p\mathbf1_{r=s}+O(1)\qquad (rs\ne0).
\]
Indeed on the multiplicative group each nontrivial character sum of a normalized Kloosterman trace has modulus $\sqrt p$, by opening the product into Gauss sums. The trivial character sum is bounded, including the correction. Multiplicative orthogonality gives the formula. If either argument vanishes the entry is $O(1)$.
\end{proof}

\begin{lemma}[Common factor]\label{lem:moving_moment_common_factor}
For $D\ll M$, a common factor $j$ costs at most $j^6x^{o(1)}$ times the sum of the sixth powers on progressions modulo $j$.
\end{lemma}
\begin{proof}
Choose $\Phi\ge0$ smooth of compact support majorizing $1$ on $[-1,1]$. Majorize the label weights by $\prod_i\Phi(m_i/M)$, including zero. The inner product for $d,d'$ becomes a sum of absolute sixth powers over the two parameters, so discard $b_d,\overline{b_{d'}}$. Define $j:=(d,d')$, $l:=d/j$, $l':=d'/j$, $q:=ll'$, $N:=D/j$ and $L:=M/j$. For fixed parameters on the unique primes define
\[
 B_r:=\sum_{m\equiv r\bmod j}\Phi(m/M)F_l(z,m)\overline{F_{l'}(z',m)}.
\]
More precisely, the bound is
\[
 S_F(\mathcal D,M)\ll_*\sum_j j^6\sum_{l,l'}\sum_{r\bmod j}\sum_{z,z'} |B_r|^6,
\]
where $jl,jl'\in\mathcal D$, $(l,l')=1$ and $z,z'$ run over $G_l,G_{l'}$. Indeed the common-prime columns indexed by $r$ are $F_j(a,r)\overline{F_j(a',r)}$. Their Gram entries are absolute squares of local products. The maximum absolute row sum is $\ll_* j^2$ by Lemma~\ref{lem:moving_moment_local_columns} and multiplication over primes. Thus the second moment in $a,a'$ is $\ll_* j^2\sum_r|B_r|^2$. Bound the remaining four factors by $(\sum_r|B_r|)^4 x^{o(1)}$. H\"older on the $j$ residues gives the required $j^6\sum_r|B_r|^6$.
\end{proof}

\begin{lemma}[Fourier labels on a progression]\label{lem:moving_moment_fourier_labels_on_progression}
For the $B_r$ of Lemma~\ref{lem:moving_moment_common_factor} the zero frequency costs $\ll_*D^2 M^6$ in that lemma. Its remaining frequencies are given by the formula below.
\end{lemma}
\begin{proof}
Conjugation is absorbed by changing the sign of the parameter on the rank three side. Use the product transform of Lemma~\ref{lem:moving_moment_local_columns}, absorbing the local units into the parameters. Write $F^*$ for the other column. Poisson summation gives, up to permutations of parameters,
\[
 B_r=\frac L{\sqrt q}\sum_{h\in\mathbb Z}\widehat\Phi(hL/q)e_j(h r\overline q) F_q^*(z'',h),
\]
with a possible reversal of the frequency sign. Here $z''$ runs once over $G_q$. Indeed the Fourier index modulo $jq$ splits with multipliers $\overline q$ modulo $j$ and $\overline j$ modulo $q$. The latter is a unit and only dilates the parameters. The zero term has size $O(Lq^{-5/2})$ since the transformed column at zero has size at most $q^{-2}$. Its sixth power summed over the parameters costs $O(L^6q^{-14})$. The total is
\[
 \ll_*\sum_{j\ll D} j^7 N^2 L^6 N^{-28}\ll D^2 M^6.
\]
Separate this term by the sixth power triangle inequality. For arbitrary fixed $\epsilon>0$ one may restrict the remaining sum to $0<|h|\le B:=x^\epsilon N^2/L$ with arbitrarily small power tails by rapid decay. If $B<1$ there is no such term. Losses $x^{O(\epsilon)}$ below are allowed since $\epsilon$ is arbitrary.
\end{proof}

\begin{lemma}[Six labels on the transformed side]\label{lem:moving_moment_six_labels_on_transformed_side}
For $D\ll M$ we have $S_T(\mathcal D,M)\ll_* D^2 M^6+D^9$.
\end{lemma}
\begin{proof}
For the nonzero frequencies in Lemma~\ref{lem:moving_moment_fourier_labels_on_progression} the complete sixth moment before the factor $(L/\sqrt q)^6$ is
\[
 \ll_*q B^3+\sqrt q B^6.
\]
Indeed at a prime of $q$ with no singleton up to sign, assign a partition into at most three classes of labels and specify three distinct noninitial positions with signed congruences to earlier positions. For the product $a$ of such primes the three or more constrained positions have moduli $d_i\mid a$ with $\prod_i d_i=a^3$, taking $d_i=1$ elsewhere. Successive interval counts are bounded by $O(B^3(1+B/a)^3)$, by convexity of $s\mapsto\log(1+B e^{-s})$ on $[0,\log a]$. There are subpower many assignments. Lemma~\ref{lem:moving_moment_local_columns} gives cost $\ll_*\sqrt{qa}$ per tuple. Separate $a\le B$ and $a>B$ to obtain the bound.

After restoring the factor, the two terms are $\ll_* q L^3+q^{7/2}$. Lemma~\ref{lem:moving_moment_common_factor} gives
\[
 \sum_{j\ll D}j^7 N^2(N^2 L^3+N^7)\ll D^5 M^3+D^9.
\]
Use $D\ll M$ and include the zero term.
\end{proof}

\begin{lemma}[Divisor selection]\label{lem:moving_moment_divisor_selection}
If each $a\asymp X$ has a selected $d\mid a$, $d\asymp D$, then $S_F(\mathcal A,M)\ll_*X^4M^3+(X/D)^3\max_{\mathcal D,b} S_F(\mathcal D,M)$ over selected subfamilies.
\end{lemma}
\begin{proof}
Tuples without a singleton up to sign over the integers number $O(M^3)$ and cost $\ll_* X^4$ each. Otherwise take such a singleton $m_i$ and put $A:=\prod_{k\ne i}(m_i^2-m_k^2)\ne0$. By Lemma~\ref{lem:moving_moment_local_columns}, $|K_n^F|^2\ll_* n(n,A)$. The sum over $n\asymp X/D$ is $\ll_*(X/D)^2$ by divisor expansion. Write $a=nd$ and use multiplicativity. Cauchy--Schwarz in $n$ now leaves a sum of squared divisor sums with coefficients depending on $n,d$ only. Enlarge to all tuples and bound each by the maximum over the selected divisors with arbitrary coefficients of modulus at most one. Summing over $n$ supplies the third factor $X/D$.
\end{proof}

\begin{definition}[Nested divisors]\label{def:moving_moment_nested_divisors}
For $Y\ge1$ define $D_*:=M^{11/12}$, $E_*:=M^{5/12}$, $R_j:=\min(1,YD_*j/(E_*D)+(E_*jM/D^2)^6)$. Require $d\asymp D\le D_*$ with $e\mid d$, $E_*D/(YD_*)\ll e\le E_*$. Write $a\in\mathcal R_R$ if $ar$ is squarefree for some $r\le R$ with $e_0\mid d_0\mid ar$, $E_*/Y\le e_0\le E_*$ and $D_*/Y\le d_0\le D_*$.
\end{definition}

\begin{lemma}[Unique factors]\label{lem:moving_moment_unique_factors}
For $F=t$ in Lemma~\ref{lem:moving_moment_common_factor} with Definition~\ref{def:moving_moment_nested_divisors}, nonzero frequencies at $j$ cost $\ll_* D^4M^3+D^9R_j/j^2$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:moving_moment_fourier_labels_on_progression} with $B\ge1$. Replace $r\overline q$ by $r$ in the complete sum over $r$. Separate the smooth factor $\widehat\Phi(hL/q)$ in $q/N^2$ by a smooth compact cutoff and Fourier series. The coefficients are $O_A((1+|n|)^{-A})$ uniformly in $h$ by rapid decay of all derivatives, for every fixed $A$. The phase at index $n$ is common to the short sum, so Minkowski reduces the estimate to coefficients $c_h$ independent of $l,l'$ with $|c_h|\le1$. Bound $L/\sqrt q\ll L/N$.

Let $\mathcal L:=\{l:jl\in\mathcal D\}$. For fixed $r$, before this last normalization, we must sum
\[
 \sum_{z\in G_l,z'\in G_{l'}}
 |\sum_{0<|h|\le B} c_h e_j(hr)T_l(z,h)T_{l'}(z',h)|^6
\]
over coprime pairs in $\mathcal L$. These quantities are nonnegative. Include all pairs, retaining two independent parameters even at shared primes. Expanding in the six labels gives a bound by
\[
 \sum_{0<|h_i|\le B}|\sum_{l\in\mathcal L}K_l^T(\mathbf h)|^2.
\]
Indeed the two correlation sums are identical and one can take the absolute value of their product for each tuple. This use of the whole square precedes any absolute values on the individual correlations.

The divisor $e/(e,j)$ of $l$ has size between a constant times $E_*D/(YD_*j)$ and $E_*$. Split its sizes dyadically. For $E_*\le B$, Lemmas~\ref{lem:moving_moment_divisor_selection} and~\ref{lem:moving_moment_six_labels_on_transformed_side} bound the last display by
\[
 \ll_* N^4 B^3+N^3 B^6 (YD_*j/(E_*D)+(E_*/B)^6).
\]
Taking divisor $1$ always gives the same bound with the parenthesis replaced by $1$, including when $E_*>B$. Multiply by $j^7(L/N)^6$, using $N^2/L=D^2/(jM)$. This proves the assertion.
\end{proof}

\begin{lemma}[A stronger sixth moment]\label{lem:moving_sixth_moment_bound}
Under Definition~\ref{def:moving_moment_nested_divisors}, $S_t(\mathcal D,M)\ll_* D^2 M^6+D^3 M^6 Y M^{-11/12}$.
\end{lemma}
\begin{proof}
Sum Lemma~\ref{lem:moving_moment_unique_factors}. Since $\sum_{j\ge1}j^{-2}\min(1,(tj)^6)\ll t$ by splitting at $1/t$, the second term costs
\[
 \ll_* D^9(\frac{YD_*}{E_*D}+\frac{E_*M}{D^2})
 \le D^3 M^6\frac{D_*^6}{M^6}(Y/E_*+E_*M/D_*^2).
\]
Both $1/E_*$ and $E_*M/D_*^2$ equal $M^{-5/12}$ and $D_*^6/M^6=M^{-1/2}$. The first term sums to $O(D^5 M^3)$, at most $O(D^2 M^6)$. Include the zero frequency of Lemma~\ref{lem:moving_moment_fourier_labels_on_progression}.
\end{proof}

\begin{lemma}[Removal]\label{lem:moving_moment_removal}
For $\mathcal A\subset\mathcal R_R$ supported on $a\asymp X$, we have $S_t(\mathcal A,M)\ll_* X^4 M^3+X^3 M^6 RY M^{-11/12}$.
\end{lemma}
\begin{proof}
Choose one witness per member. Intersect both divisors with the surviving modulus, giving $e\mid d$. We have $d\ge D_*/(RY)$ and $e\ge e_0 d/d_0\ge E_*d/(YD_*)$. On dyadic ranges of $d$, Lemma~\ref{lem:moving_sixth_moment_bound} gives a factor $D^{-1}+YM^{-11/12}\ll RYM^{-11/12}$ relative to $D^3M^6$. Apply Lemma~\ref{lem:moving_moment_divisor_selection} and sum the dyadic ranges by Cauchy--Schwarz.
\end{proof}

\subsection{The signed estimate through degree 14666}\label{subsec:extended_degree}

\begin{definition}[Two ranges]\label{def:extended_degree_two_ranges}
Use the classes of \DHLdef{def:earlier_pivot_projection_length_varying_with_degree}. On $A,U$ take $(H,a,s_0):=(14666h,.419838,.26102165)$ and on $B',U$ take $(H,a,s_0):=(14484h,.419696,.265)$. Require $i+j\le H/h$. Use the mesh of \DHLdef{def:two_terminal_heights} with $\delta:=H-v+.0000405$ and $\epsilon:=10^{-8}$.
\end{definition}

\begin{lemma}[Two divisor choices in the bilinear estimate]\label{lem:extended_degree_bilinear_divisor_choices}
At both heights of \DHLdef{def:extended_degree_two_ranges} the bilinear estimate holds for $a-10^{-7}\le\gamma\le1/2$.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:earlier_pivot_stripping} and~\ref{lem:earlier_pivot_two_factors_in_second_short_class} supply the densities with width exponent $H-v+.0000402$, strictly below $\delta$. In the direct tests of \DLT{bilinear_estimate_at_terminal_heights}, use $v=.49999,.5$ and the upper endpoint $.5165$ on $A$ or $H$ on $B'$. With $\omega$ as in \DHLdef{def:distribution_ranges_subdivisions}, the maximum of $68\omega+14\delta$ and $56\omega+16\delta+4(.5000001-a)$ is at most $.99813365$. Keep the same classical range.

For $A$ above $.5165$ use $e',h_0,T,\xi,\rho$ of \DLT{bilinear_estimate_at_terminal_heights}. At $v=.5165,H$, $\theta=v\pm\epsilon$, $e'=\epsilon,\delta+\epsilon$ and the two endpoints of $\gamma$, we obtain
\[
 \min(T,\gamma-e'-.0818)>.300061,\quad
 \theta+e'-2\gamma<-.3097,\quad 2\theta-\gamma+e'<.64006.
\]
Thus the largest factors of total exponent at most $.3685$ fit in $r$ and the retained part after omitting the third when necessary fits in the divisor since $.2945<.300061$. Use the same targets as in \DLT{bilinear_estimate_at_terminal_heights}. With $\xi\le2(\delta+\epsilon)$ and $\rho\le\delta+\max(\epsilon,.0818+e'-2h_0)$ the two remaining upper exponents satisfy
\[
\begin{aligned}
 4h_0-2\gamma+.5+(3\xi+\rho)/2&<-.09998,\\
 10h_0-5\gamma+1.5+2.5(\xi+\rho)&\le-61/16000000.
\end{aligned}
\]
Substitute the same endpoints, since the upper tests are maxima of affine expressions. Together with $\xi,\rho\ge\epsilon$ up to dyadic errors these bounds permit \DLT{divisor_incidence_two_divisors}.
\end{proof}

\begin{lemma}[Nested divisors in the moving rows]\label{lem:extended_degree_nested_divisors_in_moving_rows}
On $A,U$ in \DHLdef{def:extended_degree_two_ranges} use $0\le w\le(3a-1)/2$. In \DHLdef{def:distribution_ranges_sixth_moment_powers} one can replace $6w/7$ by $11w/12$.
\end{lemma}
\begin{proof}
Take $M=x^w$, $Y=x^\delta$ and use \DLT{distribution_ranges_three_smooth_variables} with the first extraction of Lemma~\ref{lem:singly_dense_complement_second_extraction} and the stripping of Lemma~\ref{lem:earlier_pivot_stripping}. The largest two primes above $x^{.055}$ (or all if fewer occur) have total exponent at most $.2606<s_0$, and $s_0+.0818+.0657<.49999$. After filling to the upper target $s_0$ from the triply dense part, the unused portion $m$ of that part belongs to $D_2(Y)$ by \DHLdef{def:divisor_discrepancy_dense_divisors}. Even before inserting the remaining large primes,
\[
 \log_x(Ym)\ge\theta+\delta-s_0-.0818-.0657>11w/12+.00249.
\]
Indeed $\theta\ge v-10^{-8}$ and $w\le .129757$. Choose $e_0\mid m$ at upper target $E_*$ of Definition~\ref{def:moving_moment_nested_divisors}, leaving $m/e_0$ singly dense. Choose a divisor of that quotient at upper target $D_*/e_0$ and multiply by $e_0$. Indeed $1\le E_*\le D_*\le Ym$ gives $1\le D_*/e_0\le Ym/e_0$, precisely the two ranges in \DHLdef{def:divisor_discrepancy_dense_divisors}. This gives $d_0$ as in Lemma~\ref{lem:moving_moment_removal}.

These divisors of $m$ are also divisors of the whole complement, regardless of the remaining large primes. In the sixth moment of Lemma~\ref{lem:sixth_moment_bound}, fix the Fourier radical $b$, shared factor $g$ and frequency factors $f,f'$. The two reduced modulus families omit factors at most $bgf,bgf'$ respectively. Use one witness per reduced modulus before completing the two positive moments. The common label mask is independent of the two moduli and has absolute value at most one. Expanding the six labels, the sum of products of complete correlations is bounded by Cauchy--Schwarz in the labels. Lemma~\ref{lem:moving_moment_removal} on each family, enlarging the short interval to $|m|\ll M$, bounds this by
\[
 \ll_* (U')^4 M^3+(U')^3 M^6 bg\max(f,f')Y M^{-11/12},
\]
with $U'$ of \DLT{distribution_ranges_three_smooth_variables}. This replaces the selected divisor estimate in Lemma~\ref{lem:sixth_moment_bound}. In the nonzero determinant term the cube root gives the two powers $w$ and $2w-u/3+(\delta-11w/12)/3$. The other terms are unchanged. All powers of the removed factors and the frequency scale in the summations of \DLT{distribution_ranges_three_smooth_variables} are unchanged, so the same divisor sums apply.
\end{proof}

\begin{lemma}[Smooth estimates on the two ranges]\label{lem:extended_degree_smooth_estimates_on_two_ranges}
Lemma~\ref{lem:smooth_factors_at_terminal_heights} holds in \DHLdef{def:extended_degree_two_ranges} at the respective $a$, with $w_*:=(3a-1)/2$.
\end{lemma}
\begin{proof}
Use the single-factor proof there with Lemma~\ref{lem:extended_degree_bilinear_divisor_choices}, since $.25+7\omega+2\delta<.354822$ at $v=.49999,.5,H$. For three smooth factors use \DHLdef{def:distribution_ranges_extraction} at the new targets and the moving terms of Lemma~\ref{lem:extended_degree_nested_divisors_in_moving_rows} on $A$. On $B'$ keep \DHLdef{def:distribution_ranges_fourth_moment_powers} with the first extraction by Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class}.

For each of these three $v$ take both $\theta=v\pm10^{-8}$, $s=s_0-\delta,s_0$ and $w=0,w_*$. Then $k>.07929$. In the moving maximum of \DLT{distribution_ranges_power_savings} take $z=0,2w-s$ and each entry of the indicated list. The upper bounds are
\[
\begin{array}{c|rr}
 &\text{central}&\text{moving}\\ \hline
 A&-.00972&-15169/19200000000\\
 B'&-.01765&-.00539
\end{array}
\]
For example on $A$ the term $2w-k-2l$ gives the stated moving maximum. The term with $2w-u/3+(\delta-11w/12)/3+(s-2k)/3$ gives at most $-139949/172800000000$. Each test is affine at fixed endpoint choices. The strict margins absorb the Fourier and dyadic retreats in \DLT{distribution_ranges_three_smooth_variables}.
\end{proof}

\begin{lemma}[Signed and mixed entries]\label{lem:extended_degree_signed_and_mixed_entries}
The $p-b(a)$ entry vanishes at both heights. The $.314$ lift pairs to zero with $\phi_n$ for $n\ge2$ on $A$ and $n\ge1$ on $B'$.
\end{lemma}
\begin{proof}
Define $\lambda:=1-2a\ge.160324$. In \DLT{terminal_heights_residual_exponent} take roughness $.1602$ on the signed side. On the mixed side keep $R_{\beta_n}$ on unmarked remainders and labels through $.1799$, and $R_{.16}$ on larger marked labels. Both roughness thresholds are below $\lambda$ and they detect primes on the prescribed marked intervals. The total mark bound is still $.314$.

With neither a balanced subset nor a smooth factor of exponent at least $.355$, apply the small addition argument of \DLT{terminal_heights_residual_exponent}. Three large parts give $1+2w<3a$ and every pair sum exceeds $1-a$. A star would have center above $1-3a/2>.37$, and a triangle is impossible since $2(a-\lambda)<1-a$. With five large parts use $3\lambda>a$ and $2(.686)>3a$ as in that lemma. Lemmas~\ref{lem:extended_degree_bilinear_divisor_choices} and~\ref{lem:extended_degree_smooth_estimates_on_two_ranges} therefore suffice on every term.

The ordered logarithm in \DLT{terminal_heights_signed_comparison} still has coefficients $1,0,0,0,-24,-240$ through six factors. Seven are impossible and six split into triples since $3(.1602)>a$. Remove five-prime products with a pair reaching $a$ by Lemma~\ref{lem:extended_degree_bilinear_divisor_choices}. Each remaining exponent is at least $\lambda-o(1)>.1602$ by deleting two pairs. This yields the signed claim.

For the mixed claim, $a_2$ in the list $a_n=.41959+4nh$ exceeds $.419838$ and $a_1$ exceeds $.419696$. Thus the balanced deletion and all the split four-prime terms in \DLT{terminal_heights_mixed_entries_with_full_first_lift} admit Lemma~\ref{lem:extended_degree_bilinear_divisor_choices}. The unsplit expansion uses the same large-part alternatives just proved. Lemmas~\ref{lem:extended_positions_rough_factors} and~\ref{lem:marked_placements_deletion_terms} handle the same label boundaries and repetitions. Disjoint retained pieces give zero independent mean.
\end{proof}

\subsection{The comparison at the second added degree}\label{subsec:added_degree_costs}

\begin{definition}[First band]\label{def:added_degree_costs_first_band}
Use \DHLdef{def:earlier_pivot_projection_length_varying_with_degree} with $C_U:=14666$. On the first band set $a:=.419838$, $d:=a-.4$. Take $a_A(0):=a$ and for $v\ge1$ take the cutoff of \DHLdef{def:terminal_heights_first_band_and_rows} at $v-1$. Retain the other row cutoffs, offsets, prices and levels.
\end{definition}

\begin{lemma}[Charges of the enlarged band]\label{lem:added_degree_costs_charges_of_enlarged_band}
\DLT{five_prime_row_penalty_on_single_piece} holds with \DHLdef{def:added_degree_costs_first_band}.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:earlier_pivot_stripping} and~\ref{lem:earlier_pivot_short_and_exterior_pairings} for the earlier heights. On the first band $14624\le k+j\le14666$ only $U$ occurs. For $A$ use Lemma~\ref{lem:extended_degree_signed_and_mixed_entries} at $v=0$ and \DLT{terminal_heights_long_band_charge} at $v-1$ otherwise, since $i+j\le14665-(v-1)$. For $B'$ we have $i+j\le14483-v$. Start with the signed estimate at $.419696$ of Lemma~\ref{lem:extended_degree_signed_and_mixed_entries}. Group the largest pair against the remaining triple for the difference down to $a_{B'}(v)$ as in \DLT{five_prime_restriction_on_largest_pair}. Use Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class} at $H:=\max(.52131,(14483-v)h)$. For $v=0,\ldots,55$ and subdivision points $.49999,.5,H$ the two direct order two expressions of \DLT{five_prime_bilinear_range_for_selected_piece} are at most $.998835057$ by substitution with \DHLdef{def:distribution_ranges_subdivisions}. Both parameters decrease weakly or stay fixed beyond $55$ and the cutoff stays $.4$. For $Z$ use $14020h<.51844$ with Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class} and the prime range of Lemma~\ref{lem:ordinary_lifts_exterior_entries}. All second-band ranges are unchanged.

Apply the restriction and dilation proof of \DLT{terminal_heights_long_band_charge}. The largest pair on short rows is still in $[.4-o(1),.42]$ and the smallest exponent exceeds $.16$. On the polygon of \DHLdef{def:adjusted_profile_full_pair_polygon}, $1-3a/2\le\xi\le a$ gives $.039<.84995-2t_j-\xi/2<.139$ at $7279\le j\le8192$, so Lemma~\ref{lem:two_marked_product_pieces} still applies. In \DHLdef{def:adjusted_profile_polynomial_pair_integral} use $d=.019838$ and $c_{1j}=.84995-2t_j$. Summing all $21$ terms per triangle and taking the ceiling of \DHLdef{def:charges_for_adjusted_profile} gives
\[
 10^{10}(\Gamma_{10,7099U},\Gamma_{10,8192U},\sum_{j=7099}^{8192}\Gamma_{10,jU})
 =(1612418,3909453,2657360355).
\]
The second band uses Lemma~\ref{lem:radial_interpolation_marked_bound}. The square in \DLT{five_prime_row_penalty_on_single_piece} now proves the assertion.
\end{proof}

\begin{definition}[Short projections]\label{def:added_degree_costs_short_projections}
In \DHLdef{def:added_degree_costs_first_band} on $A$ start at $n=2$, use $b_n(r)+2$ for the supports and set $\alpha_i:=1-f_2$. Start $J_i^*$ at $2$ with these supports. Keep the projections of \DHLdef{def:earlier_pivot_projection_length_varying_with_degree} on $B'$.
\end{definition}

\begin{definition}[Exterior projections]\label{def:added_degree_costs_exterior_projections}
With \DHLdef{def:added_degree_costs_short_projections} on $U$ use $m=2,\ldots,244$ with $\eta_2:=.314$ and the later cutoffs unchanged. For $c:=14667-j\le K$ take $p_m:=\min(c,b(c+m-2)+2)$ when $c+m-2\le K$, and $p_m:=c$ otherwise. Start $Q_m$ with $Q_1:=0$.
\end{definition}

\begin{lemma}[Comparison on the new supports]\label{lem:added_degree_costs_comparison_on_supports}
\DLT{five_prime_seven_pieces} holds with \DHLdef{def:added_degree_costs_exterior_projections}.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:earlier_pivot_short_and_exterior_pairings} for the revised counts in all unchanged ranges. Consider a nonzero limiting mixed entry on $U$ against the ordinary difference at $m$. As in \DLT{terminal_heights_mixed_entries_with_full_first_lift}, the old mixed estimates use the offsets $0,182$ on $A,B'$ respectively. For $n<m$ on $A$ we have $r\ge c+n-2$ by Lemma~\ref{lem:exterior_projection_marked_factors_in_mixed_entry}. On $B'$ we have $r\ge c+n-1$ since the new offset is $183$. For $m=2,n=1$ on $B'$ the full lift gives this bound by Lemma~\ref{lem:extended_degree_signed_and_mixed_entries}. The base has these same bounds for every used $n$ by Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs}. In all these cases the row support begins at or above $c$.

For $n\ge m$ on $A$ we have $r\ge c+m-2$, by Lemma~\ref{lem:extended_degree_signed_and_mixed_entries} at $m=2$ and Lemma~\ref{lem:exterior_projection_marked_factors_in_mixed_entry} otherwise. On $B'$ this bound improves by one, using the height $14484h$ of Lemma~\ref{lem:extended_degree_signed_and_mixed_entries} when $m=2$. In particular $c+m-2\le K$. Since $b(t+1)\ge b(t)+1$, both supports begin at or above $p_m$. The coefficients are therefore constant on each projection support. On the other exterior classes the supports only shrink, so Lemma~\ref{lem:earlier_pivot_recovery} still gives constancy.

On $A$ the first support begins at $r$ and the subsequent supports are nested. Apply the projection calculation of Lemma~\ref{lem:variable_last_position_comparison} starting at $2$. The first reciprocal is now $f_2$, and $f_{244^+}=z_i$ as before. On $U$ the nested divisor sets have $p_{244}=c$ and $Q_m=X_c^2/X_{p_m}$ increases weakly to $X_c$ for $c\le K$. The ordinary intersections thus give the cost of Lemma~\ref{lem:exterior_projection_ordinary_charge_at_all_positions} starting at $2$, or zero if $c>K$. Use \DLT{added_degree_costs_charges_of_enlarged_band} for the seven pieces and minimize as in \DLT{five_prime_seven_pieces}.
\end{proof}

\begin{definition}[Notation for the change in row reward]\label{def:added_degree_costs_notation_for_change_in_row_reward}
On $A$ take $r=i$, $d=d(i)$, $z_i=\min(.414,.84985-2t_i)$ and $h_n:=1/X_{i-n+1}$ for $1\le n\le d$, extending $X$ constantly below $e+1$. Define $g_n:=h_{n-1}-h_n$ for $2\le n\le d$ and $f_{d+1}:=z_i$ locally.
\end{definition}

\begin{definition}[Price bounds]\label{def:added_degree_costs_price_bounds}
Take $V_i:=.586\max_{k\ge i}s_{1k}$, $M_i:=.586\max_{k\ge i}(s_{1k}+2s_{2k})$, $\xi_i:=(M_i/.21)^2$ and $\Delta_i:=h_1(.008\xi_i+.003253V_i(1+\xi_i))$.
\end{definition}

\begin{lemma}[Row loss]\label{lem:added_degree_costs_row_loss}
With old reward $R_i$ of \DHLdef{def:earlier_pivot_projection_length_varying_with_degree}, the loss is at most $R_i^2(\Delta_i+\sum_{n=2}^d(f_n-f_{n+1})g_n)$ on $A$ and nonpositive elsewhere.
\end{lemma}
\begin{proof}
On $A$ define $\alpha:=1-f_1>.105$. By \DLT{nested_cutoffs_comparison_with_variable_coefficients} we may evaluate the new penalty at the old minimizer $t(k):=1/(T_i D_{ik})$ for $k\ge i$. Since the six factors $(1-4hq/.01365)^3$ sum to less than two, we get $\alpha\le D_{ik}\le\alpha+M_i$. Give $k$ probability $\omega_k/X_i$. The variable $1/D_{ik}$ has mean at least $1/(\alpha+M_i)$ and variance at most one quarter of its squared range by comparison with the midpoint. Hence
\[
 0\le\sum_{k\ge i}\omega_k t(k)^2-h_1\le h_1 M_i^2/(4\alpha^2)\le h_1\xi_i.
\]
The increase $f_1-f_2$ in the constant part of $D_{ik}$ is below $.008$ by Lemmas~\ref{lem:short_roughness_norm_bounds_with_finer_cutoffs}, \ref{lem:all_short_positions_integer_norm_ceilings} and~\ref{lem:marked_placements_norm_ceilings}. The first term $(f_1-f_2)h_1$ disappears from $J_i^*$, so the net increase from the constant part is at most $.008 h_1\xi_i$.

The new first-band fourth power minus the old one is below $.003253$. At $v=0$ both equal one. For $1\le v\le138$ substitute \DHLdef{def:added_degree_costs_first_band} and subtract, taking the maximum at $v=33$. Both vanish thereafter. The other six powers are unchanged. This accounts for the rest of $\Delta_i$. Each remaining term of $J_i^*$ changes its reciprocal tail by $g_n$, combining all terms from $d$ onwards at the final support. The resulting upper bound $q$ on the total penalty increase is nonnegative. Since $R_i-(1/R_i+q)^{-1}\le R_i^2 q$, this proves the claim on $A$. On $B',Z$ the first-band numerator is unchanged and its denominator increases, with the other terms fixed.
\end{proof}

\begin{definition}[Integer caps on the short norms]\label{def:added_degree_costs_integer_caps_on_short_norms}
Define $c_n:=\min(10^9\nu_{M(n)},1804809351)$ and cap it also by $1669917568$ for $n\le210$. Let $l_n$ be the least integer $l\ge1117396498$ such that $\sum_{j\le n}\min(l,c_j)+\sum_{j>n} c_j\ge339174968864$, with $1\le j\le244$. Define $F_n:=\lceil10^{18}/l_n\rceil$.
\end{definition}

\begin{lemma}[Reciprocal bounds]\label{lem:added_degree_costs_reciprocal_bounds}
For the original list of $244$ positions, $1/\nu_{M(n)}\le f_n\le\min(f_1,10^{-9}F_n)$.
\end{lemma}
\begin{proof}
By \DLT{short_roughness_norm_bounds_with_finer_cutoffs} the integers $v'_n$ increase weakly, with the stated endpoints and value at $210$. They satisfy $v'_n\le v_n\le10^9\nu_{M(n)}$. For the second inequality from $46$ use the subtracted nonnegative fraction of Lemma~\ref{lem:all_short_positions_integer_norm_ceilings}. Through $45$ add the two unremoved columns there and compare the upward rounded result, after adding the unit atom, with the first seven ceilings of \DLT{marked_placements_norm_ceilings}. Thus $v'_n\le c_n$. Capping the first $n$ entries by $v'_n$ preserves their sum. Consequently $v'_n\ge l_n$ by the total in \DLT{short_roughness_norm_bounds_with_finer_cutoffs}. Take reciprocals. Substitution by increasing $n$ gives $\sum_n F_n=191346607811$ and $\sum_n nF_n=21787813744750$.
\end{proof}

\begin{definition}[Weights for the row sum]\label{def:added_degree_costs_weights_for_row_sum}
Define $S:=10^{24}$, $G_{in}:=\lceil Sg_n\rceil$, $G_{i1}:=0$. For $e<i\le K$ take the upper mass $u_i$ of Lemma~\ref{lem:earlier_pivot_mass_bounds_with_counts} and define $A_i:=S+\lfloor Sh_1\rfloor-\lceil Sz_i h_d\rceil-10^{-9}\sum_{n=2}^d F_n G_{in}$ and $W_i:=\lceil u_i S^2/A_i^2\rceil$.
\end{definition}

\begin{lemma}[Total row debit]\label{lem:added_degree_costs_total_row_debit}
In units of $10^{-36}$ the total loss on short rows is at most $46973449599632181438866694185369$.
\end{lemma}
\begin{proof}
Since $1/T_i\ge(1-f_1)h_1$, summation by parts in the old penalty gives
\[
 R_i^{-1}\ge 1+h_1-z_i h_d-\sum_{n=2}^d f_n g_n\ge A_i/S
\]
by \DLT{added_degree_costs_reciprocal_bounds}. Each $A_i$ is positive by substitution. The row mass in these units times $R_i^2$ is thus at most $W_i$. Use this upper bound in the nonnegative expression of \DLT{added_degree_costs_row_loss} before taking differences. With $C_n:=\sum_{i:d(i)\ge n}W_i(G_{in}-G_{i,n-1})$ for $2\le n\le244$, the resulting debit is at most
\[
 \sum_i\lceil W_i\Delta_i\rceil-\sum_i\lfloor W_i z_i G_{i,d(i)}/S\rfloor
 +\sum_{n=2}^{244}\lceil C_n f_n/S\rceil.
\]
Indeed the coefficient of each $f_n$ is obtained by collecting the two adjacent differences, with the terminal term on each row taken separately.

Use the prices of Lemma~\ref{lem:earlier_pivot_recovery}. Form the reciprocal tails and the two maxima from $K$ down to $e+1$. With the indicated rounding, $\sum_i W_i=273048854481960954769387994238300697$ and $C_2>0$, $\max_{3\le n\le244} C_n=C_{244}<0$. In the last sum replace $f_2$ by $f_1$ and each later $f_n$ by $1/\nu_{M(n)}$ from \DLT{added_degree_costs_reciprocal_bounds}. The three sums in order, before their signs, are
\[
\begin{aligned}
 &1007337021463253765023470159343,\\
 &10875079153392340350336025228911,\\
 &56841191731561268024179249254937.
\end{aligned}
\]
Subtracting the second from the sum of the other two gives the bound.
\end{proof}

\begin{definition}[Two exterior costs]\label{def:two_added_degree_exterior_costs}
For $7279\le j\le8192$ let $O_j,O'_j$ be the old and new ordinary $U$ costs with each term rounded up in units of $1/S$. Denote by $P_j,P'_j$ the unrounded first-band costs and by $N_j$ the second-band cost with each $\Gamma$ replaced by its last entry in Lemma~\ref{lem:radial_interpolation_marked_bound}.
\end{definition}

\begin{definition}[Exterior differences]\label{def:added_degree_costs_exterior_differences}
Taking $O_j,O'_j$ as integers and the other costs in ordinary units, define $H_j:=O_j+\lceil S(P_j+N_j)\rceil$, $D_j:=O_j-O'_j-\lceil S(P'_j-P_j)\rceil$ and $Z_j:=(276H_j-10000D_j)_+$.
\end{definition}

\begin{lemma}[Exterior saving]\label{lem:added_degree_costs_exterior_saving}
The exterior upper sum of Lemma~\ref{lem:earlier_pivot_prime_score} decreases by at least $63642897597070409927427057155538$ units of $10^{-36}$.
\end{lemma}
\begin{proof}
Let $C_j$ denote the old rounded $U$ cost in units of $1/S$. We have $C_j\le H_j$ by the decreasing auxiliary levels on $U$ and the positive vertex weights of \DHLdef{def:adjusted_profile_polynomial_pair_integral}. The new cost is at most $C_j-D_j$, since the second band is unchanged and $\lceil x+y\rceil\le\lceil x\rceil+\lceil y\rceil$. Thus it is at most
\[
 (1-276/10000)C_j+Z_j/10000.
\]
The first term preserves the cost ordering in Lemma~\ref{lem:earlier_pivot_prime_score}, since $U$ comes first. The second term can use the full upper mass $u_j$. All $U$ costs vanish for $j<7279$ since $14529-j>K$ there. Its old sum $C:=6743932815961480302852416978310266$ uses at most $914$ nonzero product ceilings. Hence the saving relative to that upper sum is at least
\[
 (276(C-914)-\sum_j\lceil u_j Z_j/S\rceil)/10000.
\]
Indeed apply the same cumulative lower bounds of Lemma~\ref{lem:earlier_pivot_mass_bounds_with_counts} to the ordered part before rounding the products. The previous unrounded contribution of $U$ was at least $C-914$ in these units.

For the ordinary sums use $c=14666-j,14667-j$ respectively, with the corresponding first index $1,2$. Use zero for $c>K$. Otherwise sum the ceilings of $S(Q_m-Q_{m-1})/\gamma_{\eta_m}(y)$ through $244$, with $y:=\min(.314,.84995-2t_j)$. For the first band sum $\omega_k\Gamma_{10,jU}/s_{1k}$ from $14624-j$ to $\min(K,c-1)$, using Lemmas~\ref{lem:terminal_heights_long_band_charge} and~\ref{lem:added_degree_costs_charges_of_enlarged_band} respectively. For the second use $14529\le k+j\le14623$ as in Lemma~\ref{lem:exterior_projection_saving_from_ordinary_differences}. The sums over $j$ are
\[
\begin{aligned}
 \sum_j O_j&=98991571941114287312652077669,\\
 \sum_j O'_j&=97246427862907644277759629520,\\
 \sum_j H_j&=118111067682624113899609333759,\\
 \sum_j D_j&=892914003101636050496879758,\\
 \sum_j\lceil u_j Z_j/S\rceil&=1224896481234664464312996514457996708.
\end{aligned}
\]
Taking the floor of the saving gives the assertion.
\end{proof}

\begin{lemma}[Prime score through degree $14666$]\label{lem:added_degree_prime_score}
For \DHLdef{def:added_degree_costs_exterior_projections} we have $10^{36}P\ge997682968113799396551491714279231809$.
\end{lemma}
\begin{proof}
Apply \DLT{added_degree_costs_comparison_on_supports}. The early mass, radial profile and all class allocations are unchanged. Bound the short contribution by its previous lower sum less \DLT{added_degree_costs_total_row_debit}, and use \DLT{added_degree_costs_exterior_saving} on the exterior. From Lemma~\ref{lem:earlier_pivot_prime_score} this gives
\[
\begin{aligned}
 10^{36}P&\ge997666298665801958323003153916261640\\
 &\quad+63642897597070409927427057155538\\
 &\quad-46973449599632181438866694185369,
\end{aligned}
\]
which is the stated integer.
\end{proof}

\subsection{Reciprocal weights for the five-prime term}\label{subsec:reciprocal_weights}

\begin{definition}[Pair coordinates]\label{def:reciprocal_weights_pair_coordinates}
On the first band of \DHLdef{def:added_degree_costs_first_band} take $a:=.419838$ and $d:=a-.4$. For ordered prime exponents $v_i$ define $x_i:=60(v_i-.2)/d$. Write $\mathcal P$ for the ordered region $\sum_{i=1}^5 x_i=0$, $x_4+x_5\le60$, in measure $\mathrm d x_1\cdots\mathrm d x_4$.
\end{definition}

\begin{definition}[Pairs of one sign]\label{def:reciprocal_weights_pairs_of_one_sign}
For $0\le x\le y$ let $W(x,y)$ sum the weights $w$ for $y\le b$ in the first list. For $x\le y<0$ sum those for $-x\le b$ in the second list. The respective lists of $(b,w)$ are
\[
 (33,40),(36,88),(42,96),(48,94),(54,10)\quad\text{and}\quad
 (15,140),(18,82),(21,75),(24,76),(27,55).
\]
\end{definition}

\begin{definition}[Pairs of opposite signs]\label{def:reciprocal_weights_pairs_of_opposite_signs}
For $x<0\le y$ sum $w$ if $-x\le b$, $y\le c$, using $(b,c,w)$.
\[
\begin{array}{rrrrrr}
 (18,9,27)&(18,15,21)&(18,18,21)&(18,24,31)&(18,30,18)&(24,9,42)\\
 (24,24,11)&(24,30,6)&(30,18,15)&(30,24,11)&(30,30,10)&(33,18,28)\\
 (33,21,17)&(33,24,15)&(33,30,6)&(36,15,14)&(36,21,10)&
\end{array}
\]
\end{definition}

\begin{definition}[Mean weight]\label{def:reciprocal_weights_mean_weight}
Define $W_5(x):=\sum_{i<j} W(x_i,x_j)$, $\chi(x):=W_5(x)/10$ and $M_*:=(5d)^4(24.797237)/720$. For the five-prime term use $\chi$ at the actual five exponents, with the same scale $d$ at every row cutoff.
\end{definition}

\begin{lemma}[Positivity and dilation]\label{lem:reciprocal_weights_positivity_and_dilation}
On $\mathcal P$ we have $\chi(x)>0$ and $\chi(t x)\ge\chi(x)$ for $0<t\le1$.
\end{lemma}
\begin{proof}
Since $3x_3\ge-x_4-x_5\ge-60$ and $2x_4\le60$, both middle entries $x_3,x_4$ lie in $[-20,30]$. A positive weight covers this pair in each sign pattern, with a strict margin at both ends. This also gives positivity for the $o(1)$ perturbations of the sum and cutoff before passage to the limit. Each dilation preserves signs and can only add rectangles to the sums in Definitions~\ref{def:reciprocal_weights_pairs_of_one_sign} and~\ref{def:reciprocal_weights_pairs_of_opposite_signs}.
\end{proof}

\begin{definition}[Cells in the ordered region]\label{def:reciprocal_weights_cells_in_ordered_region}
Use the following endpoints for each $x_i$, ignoring shared faces of measure zero.
\[
 -120,-36,-33,-30,-27,-24,-21,-18,-15,0,9,15,18,21,24,30,33,36,42,48,54,80.
\]
For a cell with intervals $[l_i,r_i]$ let $V$ be its volume in $\mathcal P$ and $B_2:=\min(18000,\sum_i\max(l_i^2,r_i^2))$.
\end{definition}

\begin{lemma}[Ordered volumes]\label{lem:reciprocal_weights_ordered_volumes}
Summing over cells of positive volume gives $31250\sum V(1+B_2/600000)/W_5<468750(24.797237)$.
\end{lemma}
\begin{proof}
By the gaps in Lemma~\ref{lem:mixed_distribution_short_matrix}, the vertices in $x$ coordinates are zero and the four lists
\[
 \begin{array}{cc}
 (-120,30,30,30,30),&(-45,-45,30,30,30),\\
 (-20,-20,-20,30,30),&(-20,-20,-20,-20,80).
 \end{array}
\]
Thus the endpoints cover the region, $\sum_i x_i^2\le18000$ by convexity and the gap volume is $60^4 5^4/(5\cdot24\cdot2\cdot4\cdot6\cdot3)=468750$.

Take every weakly increasing list of five interval indices. Hold $x_5=t$ fixed. For $i\le4$ the upper endpoint becomes $h_i(t):=\min(r_i,t,60-t)$. Discard empty intervals. The volume element before ordering the first four values is
\[
 \frac{\mathrm d t}{6}\sum_{J\subseteq\{1,2,3,4\}}(-1)^{|J|}
 (-t-\sum_{i\in J} h_i(t)-\sum_{i\notin J,\ i\le4}l_i)_+^3.
\]
Indeed imposing the upper bounds by translation in the simplex of sum $-t$ gives these sixteen terms. Replacing $x_4$ by $t$ has absolute Jacobian one. Divide by the product of the factorials of the multiplicities of the interval indices among the first four. This imposes ordering inside each repeated interval.

Split $[l_5,r_5]$ at $30$ and at all $l_i,r_i,60-l_i,60-r_i$ in its interior. On a resulting nonempty piece of length $b$, an affine expression with endpoints $p,q$ has integrated positive cube $b(q_+^4-p_+^4)/(4(q-p))$ if $p\ne q$, and $bp_+^3$ otherwise. Define $C:=\sum V/W_5$ and $E:=\sum VB_2/W_5$ on positive cells. Summing the resulting rational volumes with $W_5$ evaluated at interval midpoints gives $3635$ positive cells, minimum $W_5=350$ on their interiors and
\[
 \lceil10^{12} C\rceil=365226312763679,\qquad
 \lceil10^{12} E\rceil=4039345030505499019.
\]
Substitution gives the bound.
\end{proof}

\begin{lemma}[Reciprocal short norm]\label{lem:reciprocal_short_norm}
For $0\le t\le1$ the ordered five-prime mean at cutoff $.4+td$ with multiplier $1/\chi$ is at most $t^4M_*$.
\end{lemma}
\begin{proof}
The case $t=0$ has zero volume. Otherwise substitute $v_i=.2+tdx_i/60$ in the density $24/\prod_i v_i$ of Lemma~\ref{lem:mixed_distribution_short_matrix}. The volume contributes $t^4$, and Lemma~\ref{lem:reciprocal_weights_positivity_and_dilation} permits replacing $1/\chi(tx)$ by $10/W_5(x)$ from above. To bound the reciprocal product define $z_i:=5tdx_i/60$. We have $\sum z_i=0$, $|z_i|\le.2$ and $\sum z_i^2\le B_2/360000\le.05$. Hence
\[
 -\sum_i\log(1+z_i)\le(1/2+.2/3+.2^2/(4(1-.2)))\sum_i z_i^2
 =\frac{139}{240}\sum_i z_i^2.
\]
This follows by the power series starting at degree two, majorizing the tail from degree four geometrically. Since $\exp(u)\le1+u/(1-u)$ for $0\le u<1$, we obtain $1/\prod_i v_i\le5^5(1+B_2/600000)$. Now $24(d/60)^4\cdot468750=(5d)^4/720$. Apply Lemma~\ref{lem:reciprocal_weights_ordered_volumes} to the remaining average.
\end{proof}

\begin{definition}[Weighted polygons]\label{def:reciprocal_weights_weighted_polygons}
Use vertices in order, starting at $(0,0)$. For the first and second lists of \DHLdef{def:reciprocal_weights_pairs_of_one_sign} append $(0,b),(60-b,b),(30,30)$ and $(-b,0),(-b,-b)$ respectively. For \DHLdef{def:reciprocal_weights_pairs_of_opposite_signs} append $(0,c),(-b,c),(-b,0)$. Give each polygon its listed weight $w$.
\end{definition}

\begin{definition}[Vertex sums]\label{def:reciprocal_weights_vertex_sums}
Triangulate from the origin and divide each triangle into $36$ by parallels at sixths. At a vertex $(x,y)$ define $u:=.2+dx/60$, $v:=.2+dy/60$, $c_j:=.84995-2t_j$ and $f_j:=1/(uv(c_j-(u+v)/2))$. Write $f_j^+:=10^{-8}\lceil10^8 f_j\rceil$.
\end{definition}

\begin{definition}[Weighted exterior charge]\label{def:reciprocal_weights_weighted_exterior_charge}
For each small triangle $T$ use its listed weight $w_T$ and all three vertices, counting overlaps. Define
\[
 J_j:=\frac{\sum_T w_T|T|\sum_{p\in\mathrm{Vert}(T)}f_j^+(p)}{3\cdot60^2},\qquad
 \Gamma'_j:=10^{-10}\lceil10^{10}M_*(12/5)d^2J_j/.586\rceil.
\]
\end{definition}

\begin{lemma}[Exterior norm]\label{lem:reciprocal_weights_exterior_norm}
For the first band of \DLT{added_degree_costs_charges_of_enlarged_band} each selected sum $Y$ satisfies $\limsup M_*[Y,Y]_{b(a)\chi}\le.586\sum_Y \Gamma'_j m_{jU}$.
\end{lemma}
\begin{proof}
Expand the weight into the ten pairs, each with factor $1/10$. The ordered pair region of \DHLdef{def:adjusted_profile_full_pair_polygon} in the present coordinates is
\[
 x\le y,\qquad -90\le x+y\le60,\qquad 2y-x\le180.
\]
On the positive quadrant the cutoff $y\le b$ leaves exactly the first polygon, truncated at $x+y=60$. The negative and mixed pieces already satisfy all three restrictions after ordering. These are precisely the other two polygons. Any discrepancy on faces has limiting measure zero.

For each pair use the marked squares of Lemmas~\ref{lem:five_prime_two_levels_on_one_exterior_sum} and~\ref{lem:added_degree_costs_charges_of_enlarged_band}. The same degrees $j\ge7279$, cap $.1303$ and levels $c_j-(u+v)/2$ apply. All weights are nonnegative. The two marked primes are distinct and the auxiliary divisor cannot contain either of them. Thus the same diagonal calculation bounds the exterior norm using the integral on each polygon, with factor $24/10$ from the signal and $d^2/60^2$ from the change of variables. Convexity of $f_j$ follows from convexity of its logarithm. The affine interpolant at the vertices has average the arithmetic mean of the three vertex values. Rounding those values up gives $J_j$, proving the inequality.

For the numerical evaluation give a triangle from the origin to $p,q$ the determinant $D:=|\det(p,q)|$. Each point $(rp+sq)/6$ for nonnegative integers $r+s\le6$ occurs with multiplicity $1,3,6$ at a corner, on an open edge or in the interior. Sum $wD$ times these multiplicities, then divide by $6\cdot360^2$ after multiplying by $f_j^+$. The unnormalized integer weights on $763$ distinct points sum to $100730304$. For $7099\le j\le8192$ the integers $g_j:=10^{10}\Gamma'_j$ give
\[
 (g_{7099},g_{8192},\sum_j g_j,\sum_j jg_j)
 =(1265406,3068155,2086220382,16116606995391).
\]
As in Lemma~\ref{lem:radial_interpolation_marked_bound} the entries below $7279$ receive zero weight.
\end{proof}

\begin{lemma}[Reciprocal weighting of the two sides]\label{lem:two_sided_reciprocal_weighting}
\DLT{added_degree_costs_comparison_on_supports} holds with $\Gamma'_j$ on the first band and all short penalties unchanged.
\end{lemma}
\begin{proof}
In the proof of \DLT{five_prime_row_penalty_on_single_piece} use the same restriction $Z_i$ of $S_i$ to the five-prime support with cutoff $a_g(k-r)$. Work in the nonnegative form of weight $b(a)\chi$, and take $Z_i/\chi$ on its support, zero elsewhere. Lemma~\ref{lem:reciprocal_weights_positivity_and_dilation} makes the division bounded. The entry against $Y$ is exactly $[Z_i,Y]_{b(a)}$, which gives the prime entry in the limit by \DLT{added_degree_costs_charges_of_enlarged_band}.

The row entries now use the reciprocal weight $1/\chi$ on the smaller of the two restricted supports. This is constant on each cell of \DHLdef{def:reciprocal_weights_cells_in_ordered_region}. For each such intersection group the two largest primes against the remaining triple as in Lemma~\ref{lem:ordinary_lifts_short_entries}. Their pair exponent lies in $[.4-o(1),.419838+o(1)]$. The short pair bounds of Lemma~\ref{lem:earlier_pivot_short_and_exterior_pairings} apply with \DLT{separate_limits_short_ranges} and the $A,A$ application of \DLT{terminal_short_rows_omitting_third_prime} in Lemma~\ref{lem:singly_dense_complement_second_extraction} through $2K$, using Lemma~\ref{lem:earlier_pivot_stripping}. Rows with cutoff $.4$ give zero. The box argument of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} permits the additional fixed cuts, since their boundaries have measure zero and all five exponents exceed $.16$. On the remaining $A,B'$ rows the retained cap $.1303$ is smaller than every one of the five exponents. Thus distinct rows have zero limiting entry and the normalized diagonal is the ordered mean of Lemma~\ref{lem:reciprocal_short_norm}.

For $t=(a_g(k-r)-.4)/d$ we have $t^4=\Phi_{10,g}(k-r)$. Expand the square of
\[
 \sqrt{.586\sigma/M_*}\sum_i x_i' Z_i/\chi+\sqrt{M_*/(.586\sigma)}Y
\]
for arbitrary real coefficients $x_i'$ and $\sigma:=s_{1k}$. Lemmas~\ref{lem:reciprocal_short_norm} and~\ref{lem:reciprocal_weights_exterior_norm} give the claimed replacement in \DLT{five_prime_row_penalty_on_single_piece}. All ordinary projections and the six other pieces are unchanged.
\end{proof}

\begin{definition}[Weighted comparison]\label{def:reciprocal_weights_weighted_comparison}
In \DHLdef{def:added_degree_costs_exterior_projections} use Lemma~\ref{lem:two_sided_reciprocal_weighting}. Recompute $P'_j$ in \DHLdef{def:two_added_degree_exterior_costs} with $\Gamma'_j$ and use the resulting $D_j$ in \DHLdef{def:added_degree_costs_exterior_differences}. Define $Z'_j:=(331H_j-10000D_j)_+$.
\end{definition}

\begin{lemma}[Exterior difference at the same prices]\label{lem:reciprocal_weight_exterior_difference}
The saving over Lemma~\ref{lem:earlier_pivot_prime_score} is at least $69816458267019144072803651587716$ units of $10^{-36}$.
\end{lemma}
\begin{proof}
Use the comparison of \DLT{added_degree_costs_exterior_saving} directly against the old costs $C_j$ there. The new first-band cost before rounding is
\[
 P'_j:=\Gamma'_j \sum_{k=14624-j}^{\min(K,14666-j)}\omega_k/s_{1k}.
\]
In particular $O_j,O'_j,H_j$ are unchanged. The new cost in units of $1/S$ is at most $C_j-D_j\le (1-331/10000)C_j+Z'_j/10000$. The ordered part still uses the cumulative bounds of Lemma~\ref{lem:earlier_pivot_mass_bounds_with_counts}, and the remainder uses $u_j$. Summing for $7279\le j\le8192$ with the ceilings of Definitions~\ref{def:added_degree_costs_exterior_differences} and~\ref{def:reciprocal_weights_weighted_comparison} gives
\[
\begin{aligned}
 \sum_j D_j&=5148636210494193310209239241,\\
 \sum_j\lceil u_j Z'_j/S\rceil&=1534077179413058539516113503943233917.
\end{aligned}
\]
Subtract the second integer from $331(C-914)$ with $C$ of \DLT{added_degree_costs_exterior_saving}, divide by $10000$ and round down. This single comparison includes the whole change in the first band.
\end{proof}

\begin{lemma}[Weighted prime score]\label{lem:reciprocal_weights_weighted_prime_score}
For the weighted comparison of \DHLdef{def:reciprocal_weights_weighted_comparison} the prime score satisfies $10^{36}P\ge997689141674469345285637090873663987$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_sided_reciprocal_weighting}. The short penalty in \DLT{added_degree_costs_total_row_debit} is unchanged. Replace the exterior saving in \DLT{added_degree_prime_score} by Lemma~\ref{lem:reciprocal_weight_exterior_difference}. In units of $10^{-36}$ the increase is
\[
\begin{aligned}
 &69816458267019144072803651587716-63642897597070409927427057155538\\
 &\qquad=6173560669948734145376594432178.
\end{aligned}
\]
Adding this increase to the lower bound of \DLT{added_degree_prime_score} gives the assertion.
\end{proof}

\begin{definition}[Eight size tests]\label{def:total_tail_eight_size_tests}
Keep Definitions~\ref{def:earlier_pivot_short_tests} and~\ref{def:earlier_pivot_exterior_tests} with the following changes. On $A$ replace the size tests by $S_k\ge 1.5b_{k+1}$ for $0\le k<8$. Replace $.055$ by $.05$ in both grade counts on $A$. Keep the second count at $.0657$ and keep $B',Z$ unchanged.
\end{definition}

\begin{definition}[Total exterior tail]\label{def:total_exterior_tail}
On $U$ keep only the count $n(f_l)\le1$. Require the eight size tests of \DHLdef{def:total_tail_eight_size_tests} and $S_7\ge t_j-.2128$. On $V$ use $S_k\ge .5b_{k+1}$ for $0\le k<8$ and $S_8\ge\max(.043,t_j-.2255)$. Keep the remaining tests and the order of selection.
\end{definition}

\begin{definition}[Comparison with a total tail constraint]\label{def:comparison_with_total_tail_constraint}
Use \DHLdef{def:added_degree_costs_exterior_projections} with the classes above, the prices in \DLT{total_tail_recovery_with_eight_size_tests} and the weight in Lemma~\ref{lem:two_sided_reciprocal_weighting}. Retain the heights, offsets and supports.
\end{definition}

\begin{lemma}[Removal at $.05$]\label{lem:total_tail_removal}
In \DHLdef{def:comparison_with_total_tail_constraint} the $A,U$ pairs of \DLT{terminal_short_rows_four_large_primes} admit order two and, after removing the primes above $x^{.05}$, order three.
\end{lemma}
\begin{proof}
Every $A$ passes the $U$ tests on the overlap since $Kh-.2128<.075$ and its counts imply the required counts. This also permits two $A$ pieces. Write $Q$ for the squarefree modulus and $F:=\prod_{p\mid Q,\ p>x^{.05}}p$. As in \DLT{additional_short_pieces_removal_of_large_primes}, bound the inclusive tail at exponent $\lambda$ by both physical tails together, counting repetitions. Through $.05$ the first index with $b_{k+1}\ge\lambda$ supplies $3\lambda$ strictly below the pivot on the two sides together. All these smaller primes survive removal. Thus Lemma~\ref{lem:rescaled_factors_insertion_at_any} gives order three on $Q/F$ at the original width and covers the same pivots at order two on $Q$.

Above $.05$ and through $.075$ the two tests at $k=7$ supply $.15$ below the pivot. Above $.075$ each side contributes at most one factor except possibly grade zero on $U$, since its physical tail above $.05$ has exponent at most $t_j-S_7\le.2128<3(.075)$ and the second largest grade-one factor is at most $.074$. Thus the inclusive tail plus twice the pivot costs at most
\[
 \max\{4(.1303),.1303+.0985+3(.0818)\}=.5212.
\]
This proves the remaining insertion inequalities.

Assign each prime of $F$ to one of its supplying sides, counting it once. Write $F_A,F_U$ for the products so obtained. The bound $y\ge\lambda$ gives at most two primes in $F_A$, bounded in exponent by $(.0985,.0657)$ when two occur and $.1303$ otherwise. We have $\log_x F_U\le.2128$ and all but its largest prime have exponent at most $.0818$.
\end{proof}

\begin{lemma}[The other density tests]\label{lem:total_tail_other_density_tests}
The conclusions of Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class} hold for \DHLdef{def:comparison_with_total_tail_constraint}.
\end{lemma}
\begin{proof}
On $A,V$ the rates add to two through $.05$. Up to $.059$ the tests $S_7$ on $A$ and $S_8$ on $V$ supply $.075+.043=2(.059)$ below the pivot. For larger pivots apply the bounds of Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries}, since the cap $.2255$ and the two upper lists on $A$ still hold. For $A,W$ use $A$ alone through $.05$, then the same upper lists and the tail bound $.2578$ on $W$ as in Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class}.

On $B',U$ the rates suffice through $.05$. Up to $.07095$ the tests $S_8$ on $B'$ and $S_7$ on $U$ supply $.0669+.075=2(.07095)$. Above this point $U$ contributes at most two factors since $3(.07095)>.2128$. Their sorted exponents satisfy the old bounds $(.0985,.0818)$ or $(.1303,.074)$. Thus the two-factor and one-factor cases on $B'$ in Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class} apply, with zero padding on $U$. The $B',V$ and $B',W$ bounds there use only the unchanged $B'$ tests and exterior tail bounds. For $Z,U$ use $U$ alone through $.075$, then the same two upper lists on $U$ and $6587h+.2783<.51844$. This gives the claims by Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}

\begin{lemma}[Allocation in the bilinear estimate]\label{lem:total_tail_allocation_in_bilinear_estimate}
On $A,U$ in \DHLdef{def:comparison_with_total_tail_constraint} the bilinear estimates of Lemmas~\ref{lem:terminal_short_rows_omitting_third_prime}, \ref{lem:all_short_positions_intermediate_bilinear_estimates}, \ref{lem:bilinear_estimate_at_terminal_heights} and~\ref{lem:extended_degree_bilinear_divisor_choices} hold.
\end{lemma}
\begin{proof}
Keep the direct ranges through $v=.5165$ by \DLT{total_tail_removal}. Above this point use $H,\theta,\delta,\epsilon,\gamma$ of the respective estimates and $F=F_AF_U$ of \DLT{total_tail_removal}. Put $F_q:=1$ except when $F_A$ has two primes and $\gamma+\delta<.434$. In that case let $F_q$ be the smaller of the two primes. Set $\zeta:=\log_x F_q$ and $F_r:=F/F_q$.

Split $Q/F=r_0q_0$ with both factors singly dense at width $x^\delta$, taking $r_0$ at upper exponent $\gamma-\epsilon-\log_x F_r$. This target is positive since $\log_x F\le.377$ and $\gamma\ge.3999999$. It fits since $\theta>.51649$ and $\gamma+\zeta\le.5$. Put $r:=F_r r_0$, $q:=F_q q_0$ and
\[
 e':=\gamma-\log_x r,\qquad h_0:=2\theta-1+e',\qquad T:=\gamma-2h_0-\epsilon.
\]
We have $\epsilon\le e'\le\delta+\epsilon$. Choose both divisors of $q$ from $q_0$ at upper exponent $h_0/2+\delta+\epsilon$. For $\zeta>0$ the available excess is
\[
 \log_x q_0-h_0/2-\delta-\epsilon=.5-\gamma-\delta-\zeta+e'/2-\epsilon>.00029.
\]
For $\zeta=0$ take $q$ itself if smaller. Thus $\epsilon\le\xi\le2(\delta+\epsilon)$ as in \DLT{additional_short_piece_bilinear_bound}.

Retain all of $F_r$ for $d\mid r$ if $\log_x F_r\le T$. Otherwise omit one prime of exponent $z$ as follows. The endpoint bounds of the cited estimates give $\min(T,\gamma-e'-.0818)>.30006$.
\begin{itemize}
\item If at most one prime from $A$ remains in $F_r$, there must be at least two primes from $U$ since $2(.1303)<T$. Omit the smallest of these. Then $z\le.0818$ and the retained exponent is at most $.1303+.2128-.05=.2931$.
\item If two remain and $T\ge.3113$, omit the smaller prime from $A$. The remainder is at most $.0985+.2128=.3113$ and $\gamma-e'-.0657>.312$ since $\delta<.02221$.
\item If two remain and $T<.3113$, omit the larger prime from $A$. Here $\gamma+\delta\ge.434$. At all the indicated heights $\gamma-4H+2>.30014$ by substitution, and $\theta\le H-\delta+.000042$. Thus $T>.29996+2\delta$, giving $\delta<.00567$ and $\gamma>.42833$. The remainder is at most $.0657+.2128=.2785$, below both $T$ and $\gamma-e'-.0985$.
\end{itemize}
Put $z:=0$ without omission. Fill from $r_0$ to total upper exponent $\min(T,\gamma-e'-z)$. The residual target is nonnegative by the preceding bounds and at most $\log_x r_0$ by the second argument. Consequently
\[
 \epsilon\le\rho:=\gamma-2h_0-\log_x d\le\delta+\max(\epsilon,z+e'-2h_0).
\]
For $z\le.0818$ all scale tests are those of the cited estimates. For clarity the lower bounds for $\gamma-4H+2$ and $\min(T,\gamma-e'-.0818)$ follow by taking $(H,a)$ from \DHLdef{def:additional_short_pieces_heights} with $.41959$ in the mixed list, from Lemma~\ref{lem:all_short_positions_intermediate_bilinear_estimates} at $1\le p\le244$, and from Definitions~\ref{def:two_terminal_heights} and~\ref{def:extended_degree_two_ranges} on $A,U$. At $v=.5165,H$ use $\theta=v+\epsilon$, $e'=\delta+\epsilon$ and $\gamma=a-10^{-7}$. The respective minima are $.3001425875$ and $.3000615175$ by substitution. Affinity gives the bounds between the endpoints. For larger $z$ only the second branch of the maximum needs checking. There
\[
 2\gamma-.6-2h_0-3\delta-e'-2\epsilon>\gamma-.30004-2\delta>.1169,
\]
where the first step substitutes the bounds for $\theta,e'$ and $\gamma-4H+2$, and the second uses the last case above. This exceeds $z$, so $4h_0-2\gamma+.6+\xi+\rho<0$. The other required exponent is smaller by $.1+(\rho-\xi)/2>0$.

Fix one split per modulus. Freeze the targets in dyadic blocks as in \DLT{additional_short_piece_bilinear_bound}. One may always use the largest divisor of $r$ below the target $x^T$ and the largest divisor of $q$ below its prescribed upper bound. These choices realize at least the witnessed sizes, with the same lower bounds on $\rho,\xi$ and upper bound on $\xi$. Thus no side assignment is needed after grouping. The strict margins absorb the dyadic errors in \DLT{divisor_incidence_two_divisors}.
\end{proof}

\begin{lemma}[Two nested divisors after extraction]\label{lem:total_tail_two_nested_divisors_after_extraction}
The smooth estimates on $A,U$ in \DHLdef{def:comparison_with_total_tail_constraint} retain the divisor power $11/12$ of Lemma~\ref{lem:extended_degree_nested_divisors_in_moving_rows} and all earlier powers.
\end{lemma}
\begin{proof}
Split the primes of $F$ in \DLT{total_tail_removal} into products $D$ and $R$ satisfying
\[
 \log_x D\le.2606,\qquad \log_x R\le.1495,\qquad R\text{ has at most two prime factors}.
\]
If $F_A$ has at most one prime take $D:=F_U$. If $F_A$ has two primes and $F_U$ has at most one, take $D$ to be $F_U$ times the larger prime from $A$. In either case put $R:=F/D$.

Otherwise write $a\le b$ for the two exponents on $A$ and $u$ for the smallest on $U$. If $u\le.051$, leave the primes of exponents $b,u$ in $R$. Then $b+u\le.1495$ and $\log_x D\le.0657+.2128-.05=.2285$. If $u>.051$, leave instead $a,u$ in $R$. Then $a+u\le.0657+.0818=.1475$ and $\log_x D\le.0985+.2128-.051=.2603$.

Start the extraction with $D$ and fill from $Q/F$ to total upper exponent $s_0$, leaving $m\in D_2(x^\delta)$ by \DLT{total_tail_removal}. Indeed $s_0\ge.26102165$ and $s_0+.1495\le.271912+.1495<\theta$. Denote the extracted exponent by $s$. At the height $14666h$ of \DHLdef{def:extended_degree_two_ranges} we have
\[
 \log_x(x^\delta m)=\theta+\delta-s-\log_x R
 \ge14666h+.0000402-.26102165-.1495>.1194>11(.129757)/12,
\]
where the identity counts the complementary factors, the first inequality uses the width and the two upper bounds, and the remaining comparisons are numerical. Hence for $M=x^w$ both targets $M^{5/12},M^{11/12}$ fit. Select $e_0\mid m$ at the first target leaving a singly dense quotient. Select in that quotient at $M^{11/12}/e_0$ and multiply by $e_0$. These nested divisors of $mR$ give Lemma~\ref{lem:extended_degree_nested_divisors_in_moving_rows} with its original removal losses.

For the earlier extractions we have $\theta+\delta-s>.2622$. Indeed on the short pair use $.524-.26173$, on the intermediate pairs use $(14664+p)h-.26142-.000043p$ for $1\le p\le244$, and at the two other heights use $14664h-.261747$. Write $r_1\ge r_2$ for the exponents of $R$, padding with zeros. Both $2r_1\le.2606$ and $r_1+2r_2\le1.5(.1495)$ are below $\theta+\delta-s$. Inserting the smaller prime and then the larger by Lemma~\ref{lem:rescaled_factors_insertion_at_any} makes $mR$ singly dense. This supplies the divisor in Lemmas~\ref{lem:singly_dense_complement_second_extraction}, \ref{lem:intermediate_heights_three_factors} and~\ref{lem:smooth_factors_at_terminal_heights}. All subsequent powers depend only on the unchanged ranges for $s,\theta,w$. The one-factor arguments use \DLT{total_tail_allocation_in_bilinear_estimate} and order two.
\end{proof}

\begin{lemma}[Pairings for the eight tests]\label{lem:total_tail_pairings_for_eight_tests}
The pairings in \DLT{added_degree_costs_comparison_on_supports} remain valid for \DHLdef{def:comparison_with_total_tail_constraint}.
\end{lemma}
\begin{proof}
For the short pairs use Lemma~\ref{lem:earlier_pivot_short_and_exterior_pairings}. Two $A$ pieces now use Lemmas~\ref{lem:total_tail_removal}, \ref{lem:total_tail_allocation_in_bilinear_estimate} and~\ref{lem:total_tail_two_nested_divisors_after_extraction}. For any other short pair with $A$ the same test suffices through $.075$ and the inclusive tail on $A$ plus the pivot still costs at most $.2606$ above that point. On $B',Z$ use the unchanged short bounds. The order-one calculation there on intersections of $A,B'$ holds through $.0663$ by the size tests, and above it by the same factor counts. Against $V,W$ use \DLT{total_tail_other_density_tests}, with the order-one argument for $A,W$ also applying to $A,V$.

On $U$ with $j\ge7279$ the tests remove at least the pivot through $.075$. Above it at most two factors contribute, with a second possible only in grade zero. The tail plus pivot on a contributing side is at most $\max(.0985+2(.0818),2(.1303))=.2621<7279h$. If absent use $.296+.1705$ for the other tail plus pivot. This gives the single density of Lemmas~\ref{lem:radial_interpolation_mixed_term_density} and~\ref{lem:additional_short_row_pairings} in their respective ranges. On $U,U$ add the two removals through $.075$ and the two bounds $.2621$ above it when both contribute. If only one contributes use $.2128+2(.1303)<2(7279h)$. This proves the order-two test in Lemmas~\ref{lem:two_marked_product_pieces} and~\ref{lem:marked_products_ordinary_entries}. Against $A,B'$ use order two at total exponent at least $.52131$ by Lemmas~\ref{lem:total_tail_removal} and~\ref{lem:total_tail_other_density_tests}.

The signed and mixed expansions in Lemmas~\ref{lem:terminal_heights_signed_comparison}, \ref{lem:terminal_heights_mixed_entries_with_full_first_lift}, \ref{lem:exterior_projection_marked_factors_in_mixed_entry} and~\ref{lem:extended_degree_signed_and_mixed_entries} now use Lemmas~\ref{lem:total_tail_allocation_in_bilinear_estimate} and~\ref{lem:total_tail_two_nested_divisors_after_extraction} on $A,U$. The other pairs have the required densities by \DLT{total_tail_other_density_tests} and the same degree limits as before. The retained classes are fixed during the placements. The cuts have null boundary by Lemma~\ref{lem:mixed_comparison_splitting_lists}, so the partition and independent means are unchanged in form. The restriction and marked calculations of \DLT{added_degree_costs_charges_of_enlarged_band} and Lemma~\ref{lem:radial_interpolation_marked_bound} use these pairings and the unchanged levels, giving the same charges per unit mass.
\end{proof}

\begin{lemma}[Masses without an exterior triple charge]\label{lem:total_tail_masses_without_exterior_triple_charge}
\DLT{separate_limit_evaluation_partial_sums} holds for \DHLdef{def:comparison_with_total_tail_constraint}, with the same total endpoints and early sum as in Lemma~\ref{lem:radial_interpolation_mass_bounds}.
\end{lemma}
\begin{proof}
Use the floors and upper charges of Lemma~\ref{lem:earlier_pivot_mass_bounds_with_counts} with the new thresholds. In \DHLdef{def:mixed_evaluation_failure_sums} use eight tests on $A,U$, with threshold $1.5b_{k+1}$, increased to $\max(.075,t_j-.2128)$ at $k=7$ on $U$. On $V$ use the nine thresholds of \DHLdef{def:total_exterior_tail}. Keep the same tilted upper bounds wherever used, at the indices still present. In particular on grade one of $A$ the count at $.05$ implies the count at $.059$. Retain the count charges of $B',V$. On $U$ subtract only $N_{i0}(.0818,2)$ in grade zero and $\min(N_{i1}(.074,2),R_i(.074))$ in grade one. No count at $.05$ is imposed there.

In grade zero of $A$ subtract $N_{i0}(.0657,2)$ and also $N_{i0}(.05,3)$ if $(i+3)h>.225$. In grade one subtract $R_i(.05)$. When $(i+2)h\le.2235$, maximize this grade-one floor with the floor obtained by omitting $R_i(.05)$ and using unrestricted size charges at all eight tests. In each calculation take the positive part.

Indeed $0\le y-\lambda\le h$ by \DHLdef{def:rescaled_factors}, since $y-\lambda\le jh-st$ on cell $j$. Each $y>.05$ is therefore disjoint from $S_7$. Given $S_7\ge.075$, three such factors require $ih>.075+.15-3h$. In grade one two such factors require $ih>.075+.0985+.05-2h$. This proves both omissions. The grade-zero tilt uses only the retained count at $.0657$. Omitting the grade-one count uses no tilt, so failure of that count together with a failed size test is still covered. The other upper bounds follow from Lemmas~\ref{lem:mixed_evaluation_large_factor_counts}, \ref{lem:short_piece_cumulative_masses} and~\ref{lem:initial_threshold_restricted_charge}.

Include $.05$ in the recurrence of \DLT{degree_masses_mass_and_budget}. Use the three positive nodes of \DHLdef{def:mixed_evaluation_count_charges} in grade zero and the two nodes involving $.05$ in \DHLdef{def:distribution_profile_bivariate_charge}. The inputs are below $1.04$ since $(.0985^2-.05^2)/(2(.0985)(.05))<1$ and $s_{.0985}s_{.05}<1$ at cap $.1303$. Integer comparison at all $8193$ indices for each of the five nodes gives absolute central numerator below $2I_0'$. With the same absolute multipliers as in Lemma~\ref{lem:earlier_pivot_mass_bounds_with_counts}, Lemma~\ref{lem:mixed_widths_precision_of_central_sums} permits the rounding of \DHLdef{def:mixed_widths_directed_endpoints}.

The two grade floors of $A$ over $e<i\le K$ sum separately to
\[
 287478577824323908547293202392335295,\qquad
 3926113415018105026005761860498204.
\]
The cumulative lower sums by the grade-wise maxima of \DHLdef{def:mixed_evaluation_cumulative_floors}, over $e<i\le K$ and $J<j\le N$ before removal on the overlap, are
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&291404691239342013573298964252833499&291639638261111083407875594250743958\\
 U,V&18966958348128791332888342133872362&18976218695666247447455261559407662
\end{array}
\]
Each maximum bounds the union below. The $W'$ upper sum remains $500548863366627706519012$ by \DHLdef{def:profile_evaluation_size_charges}.
\end{proof}

\begin{lemma}[Recovery with eight size tests]\label{lem:total_tail_recovery_with_eight_size_tests}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:comparison_with_total_tail_constraint}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&958&1879&799&1040&1606&1493&1311&2076\\
 b_k'&822&580&674&703&644&870&1858&1772\\
 c_k'&1589&766&692&753&375&382&484&498\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1532&1612&1405&1112&1044&1013&1003&1007\\
 b_k'&1578&1521&1374&1193&1147&1134&1133&1135\\
 c_k'&442&491&503&474&499&557&616&668\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&1000&999&1019&1098&1038&1114&972&1175\\
 b_k'&1138&1148&1165&1177&1172&1178&1182&1191\\
 c_k'&715&758&798&828&839&849&862&865\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1200&1256&1274&1411&946&1574\\
 b_k'&1204&1204&1207&1205&1203&1203\\
 c_k'&869&876&878&872&864&863
\end{array}
\]
The multipliers preserve all $999$ positive differences. At $7000$ we obtain
\[
 3\cdot10^{15}q_{7000}=1455714023972744.
\]

\DLT{total_tail_pairings_for_eight_tests} supplies the same mixed cutoffs, so the support argument of \DLT{added_degree_costs_comparison_on_supports} gives constancy on every required support. The short vectors and their norm ceilings are unchanged. Recompute all interval sums at these prices and use the projection minimum of that lemma with the first charge replaced by $\Gamma'_j$ from \DHLdef{def:reciprocal_weights_weighted_exterior_charge}. Indeed the short squares in Lemma~\ref{lem:two_sided_reciprocal_weighting} use the short entries of \DLT{total_tail_pairings_for_eight_tests} on fixed cells of the five marked exponents. These extra cuts preserve the bilinear grouping there. The exterior norm uses the same $U,U$ density proved in \DLT{total_tail_pairings_for_eight_tests} and the same upper bound $.1303$ on retained exponents. Thus the reciprocal weighting holds at the new prices and leaves the six other charges unchanged.
\end{proof}

\begin{lemma}[Prime score with the total tail constraint]\label{lem:prime_score_with_total_tail_constraint}
For \DHLdef{def:comparison_with_total_tail_constraint} we have $10^{36}P\ge 997745034201519346723746837259325762$.
\end{lemma}
\begin{proof}
Apply \DLT{total_tail_recovery_with_eight_size_tests} with the rounding of Lemma~\ref{lem:radial_interpolation_prime_score}. For $A$ use $n=2,\ldots,244$ with first reciprocal $f_2$ and supports starting at $b_n(r)+2$. For $B'$ retain all $244$ terms starting at $b_n(r)+1$. In the first band the fourth power on $A$ has denominator $.019838^4$. Its numerator is the fourth power of $.019838$ at lag zero, $.019696$ at lag one and $(.01959-4h(v-2))_+$ at lag $v\ge2$. The second band is unchanged. The lower sums for $T_i$ are positive wherever used.

Round up the ordinary terms separately over $2\le m\le244$ on $U$ and the original $35$ positions elsewhere. Use the weighted charge of Lemma~\ref{lem:reciprocal_weights_exterior_norm} and the six charges of Lemma~\ref{lem:radial_interpolation_marked_bound}, rounding the combined correction up once. The $4{,}815$ rewards and $4{,}376$ costs at fixed degree are respectively nonincreasing and nondecreasing in class order. The overlap cost on $U$ is zero since $2K\le E_U$. Taking successive differences in \DLT{total_tail_masses_without_exterior_triple_charge}, completing with $l_i,u_j$ and rounding each product down for rewards and up for costs gives the following sums in units of $10^{-36}$.
\[
\begin{array}{crcr}
 A&277929754442382518926857618675566256&U&6741344109458396895757156784252750\\
 B'&181055871434542524787359698935364&V&53508392685329140223243788856310\\
 Z&55966343507609125640793819285370&W&116264712385126898909017273903002\\
 &&W'&733626073790815337583204780302
\end{array}
\]
Add the three rewards to the early sum of Lemma~\ref{lem:radial_interpolation_mass_bounds} and subtract the four costs.
\end{proof}

\subsection{The reciprocal weight at smaller cutoffs}\label{subsec:reciprocal_weight_smaller_cutoffs}

\begin{definition}[Dilation on the first band]\label{def:reciprocal_weight_first_band_dilation}
On the first band of $A$ in \DHLdef{def:comparison_with_total_tail_constraint} define $t_v:=(a_A(v)-.4)/.019838$ for $v\ge0$. Thus $t_0=1$, $t_1=19696/19838$ and $t_v=(626880-4625(v-2))_+/634816$ for $v\ge2$.
\end{definition}

\begin{definition}[Dilated cells]\label{def:reciprocal_weight_dilated_cells}
For $0\le v\le137$ cut $[-120,80]$ at $30$ and all interior values $b/t_v$, with $b$ from \DHLdef{def:reciprocal_weights_cells_in_ordered_region}. Form its ordered cells in $\mathcal P$ with the same rules for $V,B_2$. Write $x$ for the list of interval midpoints on a cell.
\end{definition}

\begin{definition}[Reciprocal sums]\label{def:reduced_cutoffs_reciprocal_sums}
For $0\le v\le137$ define
\[
 U_v:=\lceil 10^6\frac{31250}{468750}\sum_{V>0}\frac{V(1+t_v^2 B_2/600000)}{W_5(t_v x)}\rceil.
\]
Set $U_v:=0$ for $v\ge138$.
\end{definition}

\begin{lemma}[Dilated volumes]\label{lem:reciprocal_weight_dilated_volumes}
We have $U_0=24797237$, $0\le U_v\le U_0$ and $\sum_{v\ge0}U_v=1960290531$.
\end{lemma}
\begin{proof}
The intervals in \DHLdef{def:reciprocal_weight_dilated_cells} preserve the signs and every test in Definitions~\ref{def:reciprocal_weights_pairs_of_one_sign} and~\ref{def:reciprocal_weights_pairs_of_opposite_signs} after dilation. Hence the midpoint value is exact off the cell boundaries. On each positive cell the denominator is positive by Lemma~\ref{lem:reciprocal_weights_positivity_and_dilation}.

For each $v=0,\ldots,137$ enumerate weakly increasing lists of five interval indices. Write $t_v=p/q$ with positive integers $p,q$. Multiply the endpoints by $p$, so all cuts are integral. Use the sixteen terms and integration rule of Lemma~\ref{lem:reciprocal_weights_ordered_volumes}, with $60p$ in the pair constraint, then divide volumes by $p^4$. For the squared term take the smaller of $18000p^2$ and the sum of the five larger squared endpoints, and divide by $q^2$. This gives $t_v^2 B_2$. Sum before taking the ceiling. The volumes sum to $468750$ at each $v$. Writing $N_v$ for the count with $V>0$ at $0\le v\le137$ and zero otherwise, the resulting integers include
\[
\begin{array}{c|rrrrrr}
 v&0&1&20&40&80&137\\ \hline
 N_v&3635&4195&3242&1861&256&8\\
 U_v&24797237&24526770&20201415&16792517&11540543&9444267
\end{array}
\]
and summing the same expressions gives
\[
 \sum_v N_v=160383,\quad \sum_v U_v=1960290531,\quad
 \sum_v vU_v=109737501470,\quad \max_v U_v=24797237.
\]
\end{proof}

\begin{lemma}[Short diagonal at each cutoff]\label{lem:reduced_cutoffs_short_diagonal_at_each_cutoff}
The mean in Lemma~\ref{lem:reciprocal_short_norm} at $t=t_v$ is at most $t_v^4 M_* U_v/U_0$.
\end{lemma}
\begin{proof}
If $v\ge138$ the support has volume zero. Otherwise use $v_i=.2+t_v d x_i/60$ with $d=.019838$ as in Lemma~\ref{lem:reciprocal_short_norm}. Retain $1/\chi(t_v x)$ in that integral. The logarithm estimate there uses $\sum_i(5t_v d x_i/60)^2\le t_v^2 B_2/360000$. Thus the reciprocal product is bounded by $3125(1+t_v^2 B_2/600000)$ since $t_v^2 B_2\le18000$. The volume factor is $24(t_v d/60)^4$ and $1/\chi(t_v x)=10/W_5(t_v x)$ almost everywhere on the cell. Apply \DHLdef{def:reduced_cutoffs_reciprocal_sums} and $24(d/60)^4\cdot468750=(5d)^4/720$.
\end{proof}

\begin{definition}[First-band decrease]\label{def:reduced_cutoffs_first_band_decrease}
On $A$ take $e<i\le k\le K$, $v=k-i$, $\alpha:=1-f_2$ and $H_{ik}:=D_{ik}-\alpha$ in \DHLdef{def:five_prime_rewards} for the trial of \DHLdef{def:comparison_with_total_tail_constraint}. Define $g_{ik}:=.586s_{1k}t_v^4(1-U_v/U_0)$.
\end{definition}

\begin{lemma}[Reduced penalty]\label{lem:reciprocal_weight_reduced_penalty}
\DLT{total_tail_recovery_with_eight_size_tests} holds with $D_{ik}$ reduced by $g_{ik}$ on $A$ and all other charges unchanged.
\end{lemma}
\begin{proof}
Use the square of Lemma~\ref{lem:two_sided_reciprocal_weighting} with its original $M_*$ and $\sigma=s_{1k}$. The weight $\chi$ still uses the actual exponents at the fixed scale $.019838$. Thus the mixed entry and the exterior square do not change. The cuts of \DHLdef{def:reciprocal_weight_dilated_cells} are fixed for each lag. The short intersections still use the smaller support and have zero off-diagonal limit by \DLT{total_tail_pairings_for_eight_tests} as in \DLT{total_tail_recovery_with_eight_size_tests}. Lemma~\ref{lem:reduced_cutoffs_short_diagonal_at_each_cutoff} lowers the first diagonal coefficient from $.586s_{1k}t_v^4$ to $.586s_{1k}t_v^4 U_v/U_0$. All six other pieces and the ordinary projections are unchanged. By Lemma~\ref{lem:reciprocal_weight_dilated_volumes} the decrease lies between zero and $H_{ik}$, so the new diagonal is still positive.
\end{proof}

\begin{definition}[Tail factors]\label{def:reduced_cutoffs_tail_factors}
On $A$ take $d_i:=d(i)$ of \DHLdef{def:earlier_pivot_projection_length_varying_with_degree}. Define $h_{in}:=1/X_{i+2-n}$ for $2\le n\le d_i$, with constant extension below $e+1$. Write $\underline f_n:=1/\nu_{M(n)}$ as in \DLT{added_degree_costs_reciprocal_bounds}.
\end{definition}

\begin{definition}[Denominator bound]\label{def:reduced_cutoffs_denominator_bound}
Write $\lfloor y\rfloor_{24}:=10^{-24}\lfloor10^{24}y\rfloor$, $\lceil y\rceil_{24}:=10^{-24}\lceil10^{24}y\rceil$. Define
\[
 C_i:=X_i+1-\lfloor X_i z_i h_{i d_i}\rfloor_{24}
 -\sum_{n=3}^{d_i}\lfloor X_i\underline f_n(h_{i,n-1}-h_{in})\rfloor_{24}
 +\sum_{k=i}^K\lceil \omega_k H_{ik}/X_i\rceil_{24}.
\]
\end{definition}

\begin{definition}[Row increase]\label{def:reduced_cutoffs_row_increase}
For $e<i\le K$ define
\[
 c_i:=\lfloor 10^{18} C_i^{-2}\sum_{k=i}^K
 \lfloor \omega_k g_{ik}(.105/(.105+H_{ik}))^2\rfloor_{24}\rfloor.
\]
\end{definition}

\begin{lemma}[Increase at the original coefficients]\label{lem:reduced_cutoffs_increase_at_original_coefficients}
The reward on $A$ in \DLT{total_tail_recovery_with_eight_size_tests} can be increased by $10^{-18}c_i$.
\end{lemma}
\begin{proof}
Use the original $T_i,J_i^*$ and $R_i:=(1+1/T_i+J_i^*)^{-1}$ of \DHLdef{def:nested_cutoffs_variable_row_coefficients} with the supports of \DHLdef{def:added_degree_costs_short_projections}. These supports start at $i+2-n$ through $d_i$ and coincide thereafter. Hence $h_{i2}=1/X_i$ and summation by parts gives
\[
 X_i J_i^*=f_2-X_i z_i h_{i d_i}-X_i\sum_{n=3}^{d_i} f_n(h_{i,n-1}-h_{in}).
\]
Since $X_r$ decreases weakly in $r$, the differences are nonnegative. By \DLT{added_degree_costs_reciprocal_bounds}, $f_n\ge\underline f_n$ and $\alpha=1-f_2\ge1-f_1>.105$. Evaluating the quadratic minimum of \DLT{nested_cutoffs_comparison_with_variable_coefficients} at the constant $1/X_i$ on the tail gives
\[
 X_i/T_i\le\alpha+\sum_{k=i}^K\omega_k H_{ik}/X_i.
\]
Together these imply $X_i/R_i\le C_i$. Also $T_i\le X_i/\alpha$ since $H_{ik}\ge0$.

At the old minimizer $t_i(k)=1/(T_iD_{ik})$ we obtain
\[
 R_i t_i(k)\ge \frac{1}{C_i}\frac{\alpha}{\alpha+H_{ik}}
 \ge\frac{1}{C_i}\frac{.105}{.105+H_{ik}}.
\]
Keep $u_i=\sqrt{m_i}R_i$ as in \DLT{nested_cutoffs_comparison_with_variable_coefficients}. By Lemma~\ref{lem:reciprocal_weight_reduced_penalty} the decrease in penalty on this row is $m_i\sum_{k=i}^K\omega_k g_{ik}(R_i t_i(k))^2$. Rounding down as in \DHLdef{def:reduced_cutoffs_row_increase} gives the claim.
\end{proof}

\begin{lemma}[Sum over the first short class]\label{lem:reduced_cutoffs_sum_over_first_short_class}
The bound for $10^{36}P$ in \DLT{prime_score_with_total_tail_constraint} increases by at least $4011368916577068896793527335225$.
\end{lemma}
\begin{proof}
In the sums below use $e<i\le K$. Define $\lambda:=124971639543724$. Write $m_i$ for the mass on $A$ and $u_i$ for the integer upper endpoint of the total mass at $i$. By \DLT{total_tail_masses_without_exterior_triple_charge},
\[
 10^{36}\sum_i m_i\ge A_*:=291404691239342013573298964252833499,
 \qquad 10^{36}m_i\le u_i.
\]
Using $c_i\ge\lambda-(\lambda-c_i)_+$ in Lemma~\ref{lem:reduced_cutoffs_increase_at_original_coefficients}, the increase in units of $10^{-36}$ is at least
\[
 \lfloor10^{-18}\lambda A_*\rfloor-\sum_i\lceil10^{-18}u_i(\lambda-c_i)_+\rceil.
\]
This applies to the actual masses before rounding. The original part of the reward still admits the lower sum of \DLT{prime_score_with_total_tail_constraint}, so the new terms require no ordering across classes.

For the evaluation use the prices of \DLT{total_tail_recovery_with_eight_size_tests} and sum $X_i=\omega_i+X_{i+1}$ backwards from $X_{K+1}=0$. With $z_i$ of \DHLdef{def:added_degree_costs_notation_for_change_in_row_reward}, form $C_i$ using the ceilings of \DLT{marked_placements_norm_ceilings} for $\nu_{M(n)}$. For $v=k-i$ use $b_q:=.01365-4hq$ and Definitions~\ref{def:five_prime_six_intervals}, \ref{def:five_prime_fourth_powers} to evaluate
\[
 H_{ik}=.586(s_{1k}t_v^4+s_{2k}\sum_{q\in\mathcal Q}\frac{(b_q-4hv)_+^4}{.01365^3 b_q}).
\]
Both $H_{ik}$ and $g_{ik}$ vanish for $v\ge138$. Taking the indicated floors and ceilings at the $1605$ degrees gives
\[
\begin{aligned}
 \sum_i c_i&=48721194552643643,\qquad\max_i c_i=127061638211960,\\
 \lfloor10^{-18}\lambda A_*\rfloor&=36417322034913237057235415187807,\\
 \sum_i\lceil10^{-18}u_i(\lambda-c_i)_+\rceil&=32405953118336168160441887852582.
\end{aligned}
\]
Subtracting proves the bound.
\end{proof}

\begin{lemma}[Prime score with dilated cells]\label{lem:reduced_cutoffs_prime_score_with_dilated_cells}
At the prices of \DLT{total_tail_recovery_with_eight_size_tests}, the trial of \DHLdef{def:comparison_with_total_tail_constraint} satisfies $10^{36}P\ge997749045570435923792643630786660987$.
\end{lemma}
\begin{proof}
Keep the early reward and all exterior costs of \DLT{prime_score_with_total_tail_constraint}. Adding the gain from Lemma~\ref{lem:reduced_cutoffs_sum_over_first_short_class} gives
\[
\begin{aligned}
 10^{36}P&\ge997745034201519346723746837259325762\\
 &\quad+4011368916577068896793527335225\\
 &=997749045570435923792643630786660987.
\end{aligned}
\]
\end{proof}

\begin{definition}[Pair weights on both bands]\label{def:pair_weights_on_both_bands}
Use the seven pieces of \DHLdef{def:five_prime_six_intervals} with the cutoffs of \DHLdef{def:comparison_with_total_tail_constraint}. On each piece set $d:=a-.4$ using its own upper cutoff $a$. Use $x_i:=60(v_i-.2)/d$, $\chi$ and $M_*$ of \DHLdef{def:reciprocal_weights_mean_weight} at this scale. For a row put $t:=(a_g(v)-.4)/d$ with $v:=k-r$.
\end{definition}

\begin{definition}[Truncated volumes]\label{def:both_bands_truncated_volumes}
On each cell of \DHLdef{def:reciprocal_weights_cells_in_ordered_region} write $V(t)$ for its volume with $x_4+x_5\le60t$ and $W_5$ for the value at its interval midpoints. Put
\[
 H(t):=\lceil\frac{10^{12}}{15\cdot24.797237}\sum_{V(t)>0}\frac{V(t)(1+B_2/600000)}{W_5}\rceil,
 \qquad \Psi_{lq,g}(v):=10^{-12}H(t).
\]
\end{definition}

\begin{lemma}[Short norm on the truncated cells]\label{lem:both_bands_short_norm_on_truncated_cells}
The reciprocal mean of Lemma~\ref{lem:reciprocal_short_norm} is at most $M_*\Psi_{lq,g}(v)$ on each piece.
\end{lemma}
\begin{proof}
For $t=0$ the mean vanishes. Otherwise use the actual coordinates of \DHLdef{def:pair_weights_on_both_bands} on the smaller simplex $t\mathcal P$. This is the change of variables in Lemma~\ref{lem:reduced_cutoffs_short_diagonal_at_each_cutoff} with the dilation absorbed into the domain. The original cell boundaries suffice since the argument of $\chi$ is now $x$. They have measure zero. Since $d\le.019838$, the logarithm estimate of Lemma~\ref{lem:reciprocal_short_norm} bounds the reciprocal product by $3125(1+B_2/600000)$ on the entire cell in $\mathcal P$. The reciprocal weight is $10/W_5$ there by Lemma~\ref{lem:reciprocal_weights_positivity_and_dilation} and the cuts. The mean is therefore at most
\[
 24(d/60)^4\cdot31250\sum_{V(t)>0}\frac{V(t)(1+B_2/600000)}{W_5}
 \le M_*\Psi_{lq,g}(v),
\]
where the inequality follows from $468750=15\cdot31250$ and \DHLdef{def:both_bands_truncated_volumes}.

To evaluate $V(t)$ use Lemma~\ref{lem:reciprocal_weights_ordered_volumes} on the $3635$ positive cells at $t=1$. With $z:=x_5$ truncate each of the first four intervals at $\min(r_i,z,60t-z)$. Split the fifth interval at $30t$ and all interior $l_i,r_i,60t-l_i,60t-r_i$ for $i\le4$. Integrate the sixteen signed positive cubes and divide by the same multiplicity factorials. The volumes sum to $468750t^4$. Take $t$ on $A$ from \DHLdef{def:reciprocal_weight_first_band_dilation} on the first band and from \DHLdef{def:five_prime_class_cutoffs} on the second. On $B'$ use that latter definition on both bands. Summing over $q$ and $v\ge0$ gives
\[
\begin{array}{cc|rrr}
 l&g&\#\{t>0\}&\sum H(t)&\sum vH(t)\\ \hline
 1&A&138&22999012821542&443767655160823\\
 1&B'&55&2486051097861&33215924756406\\
 2&A&290&49498078149653&415255638083376\\
 2&B'&14&469781224897&2324412835690
\end{array}
\]
All $Z$ terms vanish.
\end{proof}

\begin{definition}[Weighted charges at the two levels]\label{def:both_bands_weighted_charges_at_two_levels}
Use $J_j$ of \DHLdef{def:reciprocal_weights_weighted_exterior_charge} at the scale of \DHLdef{def:pair_weights_on_both_bands}. In \DHLdef{def:reciprocal_weights_vertex_sums} take $c_j:=d_l-2t_j$ from \DHLdef{def:radial_interpolation_charge_levels} on $U$ and $c_j:=c_{2j}$ of \DHLdef{def:exterior_partition_two_degree_dependent_levels} elsewhere. Set
\[
 N_{lq,js}:=\lceil10^{18}M_*(12/5)d^2J_j/.586\rceil,\qquad
 \widehat\Gamma_{lq,js}:=10^{-18}N_{lq,js}.
\]
\end{definition}

\begin{lemma}[Exterior norm on each piece]\label{lem:both_bands_exterior_norm_on_each_piece}
For each $Y$ we have \[\limsup M_*[Y,Y]_{b(a)\chi}\le.586\sum_Y\widehat\Gamma_{lq,js}m_{js}.\]
\end{lemma}
\begin{proof}
On the first band use Lemma~\ref{lem:reciprocal_weights_exterior_norm} before rounding the charge, with \DLT{total_tail_pairings_for_eight_tests}. On the second band expand $\chi$ into ten nonnegative pair weights with factor $1/10$. Rescaling by the local $d$ gives exactly the polygons of \DHLdef{def:reciprocal_weights_weighted_polygons}. Their pair sums $\xi$ lie in $[1-3a/2,a]$. The marked primes exceed $.1726$ in exponent, so both exceed every retained cap and the auxiliary exponents of Lemma~\ref{lem:radial_interpolation_marked_bound}.

On a fixed box the weights depend only on the marked primes. Use Lemmas~\ref{lem:radial_interpolation_marked_bound} and~\ref{lem:total_tail_pairings_for_eight_tests}. The $U,U$ estimate uses $j\ge7279$ and the two other classes retain the second level of \DLT{five_prime_two_levels_on_one_exterior_sum}. For a mixed pair the bound $c_{2j}+2t_j<.819067$ and the level $.84757$ on $U$ are unchanged. Thus the same diagonal upper bound applies with the indicated $c_j$ for each class. Summing the boxes and passing to the limit gives the factor $24d^2/(10\cdot60^2)$ multiplying the weighted polygon integrals. The affine vertex bound of Lemma~\ref{lem:reciprocal_weights_exterior_norm} applies since $u,v,c_j-(u+v)/2$ are positive. This gives the asserted charge after rounding.

For the evaluation use the $763$ vertex weights of Lemma~\ref{lem:reciprocal_weights_exterior_norm} with $f_j^+$ recomputed for each $d,c_j$. Sum over $7099\le j\le8192$, including unused degrees for this check only. On $V,W$ use one common list for $q=0,27,46$ since no other piece meets either class. For $N:=N_{lq,js}$ the sums over $q,j$ are
\[
\begin{array}{cc|rr}
 l&s&\sum N&\sum jN\\ \hline
 1&U&208621984203977193&1611660286838904141069\\
 2&U&26204617379355361&202474244466014522823\\
 2&V,W&47339659240464442&369536060155770078055
\end{array}
\]
\end{proof}

\begin{definition}[Comparison on the seven truncated regions]\label{def:both_bands_comparison_on_seven_truncated_regions}
Use \DHLdef{def:comparison_with_total_tail_constraint} with the nodes of \DLT{both_bands_recovery_at_individual_cutoffs}. Retain $\sigma_{lq,k}$ of \DHLdef{def:five_prime_fourth_powers} at these prices. In Definitions~\ref{def:five_prime_rewards} and~\ref{def:five_prime_exterior_costs} use $\Psi_{lq,g}$ and $\widehat\Gamma_{lq,js}$ in place of the fourth powers and marked charges, respectively. Retain the ordinary projections.
\end{definition}

\begin{lemma}[Recovery at the individual cutoffs]\label{lem:both_bands_recovery_at_individual_cutoffs}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:both_bands_comparison_on_seven_truncated_regions}.
\end{lemma}
\begin{proof}
Use the following nodes in \DHLdef{def:radial_adjustment_interval_prices}.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6290&6320&6355&6390&6425&6460&6500\\ \hline
 a_k&959&1877&794&1039&1606&1500&1309&2074\\
 b_k'&820&578&672&701&642&868&1982&1893\\
 c_k'&1565&764&675&714&362&361&466&477\\ \hline
 k&6520&6560&6600&6650&6700&6750&6800&6850\\ \hline
 a_k&1532&1612&1404&1112&1043&1013&1003&1007\\
 b_k'&1686&1631&1468&1272&1230&1225&1229&1236\\
 c_k'&423&475&484&455&482&540&599&652\\ \hline
 k&6900&6950&7000&7050&7080&7110&7135&7150\\ \hline
 a_k&999&998&1019&1097&1039&1112&973&1176\\
 b_k'&1241&1255&1277&1290&1287&1293&1299&1309\\
 c_k'&698&741&780&811&821&832&844&847\\ \hline
 k&7180&7210&7230&7242&7249&7250\\ \hline
 a_k&1198&1260&1270&1395&947&1576\\
 b_k'&1323&1323&1325&1323&1318&1319\\
 c_k'&853&858&859&851&847&845
\end{array}
\]
The multipliers preserve all $999$ positive differences. At $7000$ we obtain
\[
 3\cdot10^{15}q_{7000}=1455280882209808.
\]

For each piece form the square of Lemma~\ref{lem:two_sided_reciprocal_weighting} with its own $M_*,\chi$ and $\sigma:=\sigma_{lq,k}$. The row $Z_i/\chi$ is bounded relative to the restricted row $Z_i$ by Lemma~\ref{lem:reciprocal_weights_positivity_and_dilation}. Its entry against $Y$ in the form $b(a)\chi$ is $[Z_i,Y]_{b(a)}$, giving the required prime entry by \DLT{total_tail_pairings_for_eight_tests}. On two rows the intersection is the smaller cutoff with multiplier $1/\chi$. The fixed cells have null boundaries and the five exponents exceed $.16$. Thus the same short pairings on each cell give orthogonality on distinct rows as in Lemma~\ref{lem:two_sided_reciprocal_weighting}.

Lemmas~\ref{lem:both_bands_short_norm_on_truncated_cells} and~\ref{lem:both_bands_exterior_norm_on_each_piece} now give, for arbitrary real $y_i$,
\[
 2\sum_i y_i[S_i,Y]_p\ge-.586\sigma\sum_i\Psi_{lq,g}(k-r)y_i^2
 -\sigma^{-1}\sum_Y\widehat\Gamma_{lq,js}m_{js}
\]
in the limit. Sum on the disjoint pieces as in \DLT{five_prime_seven_pieces}. The supports in \DLT{total_tail_recovery_with_eight_size_tests} depend only on the degree limits and offsets. With the new positive prices recompute the interval sums and the projection minimum there. This proves the assertion directly, with no additional decrease from Lemma~\ref{lem:reciprocal_weight_reduced_penalty}.
\end{proof}

\begin{lemma}[Score with both bands weighted]\label{lem:both_bands_prime_score}
For \DHLdef{def:both_bands_comparison_on_seven_truncated_regions} we have $10^{36}P\ge997753547572596096151343732789652920$.
\end{lemma}
\begin{proof}
Use \DLT{both_bands_recovery_at_individual_cutoffs} and the rounding of Lemma~\ref{lem:radial_interpolation_prime_score}. In $D_{ik}$ use $H(t)$ of \DHLdef{def:both_bands_truncated_volumes} on every piece, retaining $\alpha_i$ and the supports of \DLT{prime_score_with_total_tail_constraint}. All used lower sums for $T_i$ are positive. Round up the ordinary terms separately at $m=2,\ldots,244$ on $U$ and at the same $35$ positions elsewhere. Round up the sum of the marked terms once per column, including only the pieces containing that column at each $k$.

Checking all $4{,}815$ rewards and $4{,}376$ costs gives nonincreasing rewards and nondecreasing costs in class order at each degree. The $U$ cost vanishes on the overlap since $2K\le E_U$. Use the successive differences of \DLT{total_tail_masses_without_exterior_triple_charge}, completing with $l_i,u_j$. Rounding the reward products down and the cost products up in units of $10^{-36}$ gives
\[
\begin{array}{crcr}
 A&277935198464784824674989316419229975&U&6738270249131743901983993371575675\\
 B'&181060381804317252879752797023438&V&53514163705660302708392440339389\\
 Z&55967706002435946617563189254766&W&116269468466815747472620345487729\\
 &&W'&733483488581667665959575783602
\end{array}
\]
Add the three rewards to the early sum of Lemma~\ref{lem:radial_interpolation_mass_bounds} and subtract the four costs.
\end{proof}

\begin{definition}[Three endpoint tests]\label{def:both_bands_three_endpoint_tests}
At height $H$ and cutoff $a$ put $w:=(3a-1)/2$ and $T:=20H-8.5-5a$. For extraction exponent $s$ define
\[
 R:=(11H-7+2s+5w)/12,\quad S:=(38H-20-6s+11w)/36.
\]
\end{definition}

\begin{lemma}[Degree limit of the full residual test]\label{lem:both_bands_degree_limit_of_full_residual_test}
For $H\ge14667h$ one has $\max(T,R,S)\ge311/27238400$ for every $a,s$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:extended_degree_bilinear_divisor_choices} at $\theta=H$, $\gamma=a$ the bilinear power $10h_0-5a+1.5+2.5(\xi+\rho)$ is at least $T$ since $h_0\ge2H-1$ and $\xi,\rho\ge0$. At the full residual endpoint of Lemma~\ref{lem:extended_degree_smooth_estimates_on_two_ranges} take $k:=1-H-s-w$, $l:=H-2s$ and $z:=0$. The entries $2w-k-2l$ and $w+(s-2k)/3$ of \DHLdef{def:distribution_ranges_sixth_moment_powers} give $R,S$ in \DLT{distribution_ranges_power_savings}, independently of the divisor saving.
\[
 798\max(T,R,S)\ge78T+360R+360S=2270H-1203\ge933/102400,
\]
where the first step uses positive weights of sum $798$, the second substitutes $2w=3a-1$ and the third uses $H\ge14667\cdot37/1024000$. Divide by $798$. Thus joint negativity requires $H/h<123187200/8399$, hence integer degree at most $14666$. This restriction uses the full residual endpoint.
\end{proof}

\subsection{Weights on pairs of coordinate intervals}\label{subsec:coordinate_interval_pair_weights}

\begin{definition}[Pair array]\label{def:interval_pair_array}
Number the intervals of \DHLdef{def:reciprocal_weights_cells_in_ordered_region} from $0$ to $20$ in increasing order, assigning shared endpoints to the right. For positive integers $w_{ij}$ and $x\le y$ in intervals $i,j$ define $W^\circ(x,y):=2w_{ij}/201$. Use $2/201$ outside the grid and extend by symmetry.
\end{definition}

\begin{definition}[Weights at the seven scales]\label{def:pair_weights_at_seven_scales}
On each piece of \DHLdef{def:pair_weights_on_both_bands} retain $d,x_i,t,M_*$. Define $W_5^\circ:=\sum_{i<j}W^\circ(x_i,x_j)$ and $\chi^\circ:=W_5^\circ/10$. Define $\widetilde H(t),\widetilde\Psi_{lq,g}(v)$ by \DHLdef{def:both_bands_truncated_volumes} with $W_5^\circ$ in place of $W_5$.
\end{definition}

\begin{definition}[Triangles on the pair region]\label{def:pair_region_triangles}
Intersect each rectangle $i\le j$ with $x\le y$, $-90\le x+y\le60$, $2y-x\le180$. Triangulate each positive area polygon from its lexicographically least vertex. Join the three side midpoints of each triangle, giving each of the four parts weight $2w_{ij}/201$.
\end{definition}

\begin{definition}[Charges from the array]\label{def:pair_array_charges}
Use the triangles of \DHLdef{def:pair_region_triangles} in $J_j$ of \DHLdef{def:reciprocal_weights_weighted_exterior_charge}. Define $\widetilde N_{lq,js},\widetilde\Gamma_{lq,js}$ by \DHLdef{def:both_bands_weighted_charges_at_two_levels} with this $J_j$, retaining the levels and the rounding of the vertex values.
\end{definition}

\begin{lemma}[Comparison for a positive array]\label{lem:positive_pair_array_comparison}
\DLT{both_bands_recovery_at_individual_cutoffs} holds with $\widetilde\Psi,\widetilde\Gamma$ in place of $\Psi,\widehat\Gamma$.
\end{lemma}
\begin{proof}
On each piece use the form of weight $b(a)\chi^\circ$. Divide the restricted row $Z_i$ of Lemma~\ref{lem:two_sided_reciprocal_weighting} by $\chi^\circ$ on its support and extend by zero. The divisor is at least $2/201$. Thus the entry against $Y$ is $[Z_i,Y]_{b(a)}$, with the required prime limit by \DLT{total_tail_pairings_for_eight_tests}. Two rows have multiplier $1/\chi^\circ$ at the smaller cutoff. This is constant on each fixed cell. The grouping of the two largest primes against the other three in Lemma~\ref{lem:two_sided_reciprocal_weighting} therefore gives zero limiting entries between distinct rows. The added faces have measure zero and the five exponents still exceed $.16$.

Use the actual coordinates on $t\mathcal P$ as in \DLT{both_bands_short_norm_on_truncated_cells}. On each cell the reciprocal product is bounded by $3125(1+B_2/600000)$ by Lemma~\ref{lem:reciprocal_short_norm}. Multiplying by $10/W_5^\circ$ and integrating gives a diagonal at most
\[
 24(d/60)^4\cdot31250\sum_{V(t)>0}\frac{V(t)(1+B_2/600000)}{W_5^\circ}
 \le M_*\widetilde\Psi_{lq,g}(v).
\]
This evaluates the weight directly at each cutoff and requires no monotonicity under dilation.

On the exterior side expand $\chi^\circ$ over the ten pairs with factor $1/10$. By Lemma~\ref{lem:reciprocal_weights_exterior_norm} the ordered region is the one in \DHLdef{def:pair_region_triangles}. It lies in the grid since $-120\le x\le y\le80$. On a rectangle the factor is nonnegative and depends only on the marked primes. Hence the marked squares of Lemma~\ref{lem:radial_interpolation_marked_bound} and the two levels of \DLT{both_bands_exterior_norm_on_each_piece} apply with the same degree and cap restrictions, including on mixed pairs. The change of variables gives $24d^2/(10\cdot60^2)$ times the weighted integrals. On each triangle $f_j$ is convex by logarithmic convexity and its affine majorant has mean at most the average of the three $f_j^+$ values. Consequently
\[
 \limsup M_*[Y,Y]_{b(a)\chi^\circ}\le .586\sum_Y\widetilde\Gamma_{lq,js}m_{js}.
\]
Now take $\sigma:=\sigma_{lq,k}$ in the square of Lemma~\ref{lem:two_sided_reciprocal_weighting}. Summing over the disjoint pieces as in \DLT{both_bands_recovery_at_individual_cutoffs} leaves the ordinary projections unchanged.
\end{proof}

\begin{lemma}[An array decreasing the short penalties]\label{lem:pair_array_short_penalty_reduction}
There is a positive integer array for which $\widetilde\Psi\le\Psi$ on every piece, strictly wherever $\Psi>0$.
\end{lemma}
\begin{proof}
In each row give $i$, the first column $j_0$ and the successive entries $w_{i,j_0},w_{i,j_0+1},\ldots$. All unlisted entries are one. The $77$ listed entries sum to $1810880$.
\[
\begin{array}{rr|rrrrrrrr}
 i&j_0&\multicolumn{8}{c}{\text{Successive entries}}\\ \hline
 2&9&2386&3603&2605&159\\
 3&9&9694&9403&7735&4690&8\\
 4&8&5954&15722&13756&10936&6900&889\\
 5&8&13445&21327&17704&13584&8559&2007\\
 6&6&2674&7806&20640&26473&21210&15732&9758&2690\\
 7&7&15954&27905&31422&24503&17684&10838&3332\\
 8&8&45737&46923&35438&25279&16494&7639&4\\
 9&9&65322&55909&42019&30734&19639&8785&150\\
 10&10&68611&57952&44797&32724&21812&12410&5375\\
 11&11&64674&54396&43137&33808&23876&15214\\
 12&12&58425&52944&44909&33595&22784&4646\\
 13&13&61404&55237&40682&25863&13765\\
 14&14&50840&33199&24042
\end{array}
\]
For each of the $3635$ positive cells at $t=1$, with interval indices $a_1\le\cdots\le a_5$, sum $w_{a_r,a_s}$ over $r<s$. The minimum, maximum and sum of these integers are $8029,579624,530416225$. Multiply each by $2/201$ to obtain $W_5^\circ$.

At each positive cutoff take $V(t)$ from the sixteen signed cubes in \DLT{both_bands_short_norm_on_truncated_cells}, keeping the original intervals in $B_2$. In particular $\sum V(t)=468750t^4$. Multiply $V(t)(600000+B_2)$ by $201$ and divide by twice the integer for that cell. Sum before multiplying by $10^{12}/(600000\cdot15\cdot24.797237)$ and rounding up. With $H:=H(t)$ and $\widetilde H:=\widetilde H(t)$, summing over $q,v$ gives
\[
\begin{array}{cc|rrrr}
 l&g&\#&\sum\widetilde H&\sum v\widetilde H&\max\lceil10^6\widetilde H/H\rceil\\ \hline
 1&A&138&21404312092097&390188698427398&995784\\
 1&B'&55&2001077111201&25402244230695&860014\\
 2&A&290&46172559782435&364773265604288&995784\\
 2&B'&14&356582288962&1725910360933&787978
\end{array}
\]
At zero cutoff parameter the volume and both penalties vanish. This includes all rows of $Z$.
\end{proof}

\begin{definition}[Comparison with the specified array]\label{def:pair_array_comparison}
Use the array displayed in the proof of \DLT{pair_array_short_penalty_reduction}. In \DHLdef{def:both_bands_comparison_on_seven_truncated_regions} replace $\Psi,\widehat\Gamma$ by $\widetilde\Psi,\widetilde\Gamma$ respectively, keeping the same prices, ordinary projections and supports.
\end{definition}

\begin{lemma}[Exterior charges of the array]\label{lem:pair_array_exterior_charges}
In \DHLdef{def:pair_array_comparison} we have $\widetilde\Gamma<\widehat\Gamma$ on every piece meeting the indicated class.
\end{lemma}
\begin{proof}
Intersect the four rectangle sides and the four bounding lines in \DHLdef{def:pair_region_triangles} two at a time, retaining feasible intersections. Taking the convex hull gives $197$ positive area polygons. Their triangulations before subdivision have $376$ triangles of total area $9375$.

For a triangle with vertices $p,r,s$ define $D:=|\det(r-p,s-p)|$. In the sum for $J_j$ each corner receives coefficient $(2w_{ij'}/201)D/(24\cdot60^2)$ for its rectangle $(i,j')$. Each side midpoint receives three times that coefficient. Indeed each part has area $D/8$ and each midpoint occurs in three parts. Add coefficients at coincident points. This gives $807$ points with total coefficient $31169899/241200$.

For each scale and level multiply these coefficients by $f_j^+$ of \DHLdef{def:reciprocal_weights_vertex_sums}, using $c_j$ from \DHLdef{def:both_bands_weighted_charges_at_two_levels}. Sum and apply the ceiling in that definition. Use $7099\le j\le8192$ as in \DLT{both_bands_exterior_norm_on_each_piece}, including unused degrees for this calculation. Take all six $q$ on the second band for $U$ and one common list for $V,W$ at $q=0,27,46$. Writing $N,\widetilde N$ for the two integers gives
\[
\begin{array}{cc|rrr}
 l&s&\sum\widetilde N&\sum j\widetilde N&\max\lceil10^6\widetilde N/N\rceil\\ \hline
 1&U&207752848041649104&1604818070701061750328&998769\\
 2&U&26111588195769576&201744722217384191963&998444\\
 2&V,W&46821103441494769&365391964985452765345&997543
\end{array}
\]
The maxima are strictly below $10^6$.
\end{proof}

\begin{definition}[Penalty differences on $A$]\label{def:pair_array_short_penalty_differences}
At the prices of \DLT{both_bands_recovery_at_individual_cutoffs} use the local notation
\[
 (H_{ik},g_{ik}):=.586\sum_{l,q}\sigma_{lq,k}(\Psi_{lq,A},\Psi_{lq,A}-\widetilde\Psi_{lq,A})(k-i).
\]
Use these values for $C_i,c_i$ in Definitions~\ref{def:reduced_cutoffs_tail_factors}, \ref{def:reduced_cutoffs_denominator_bound} and~\ref{def:reduced_cutoffs_row_increase}.
\end{definition}

\begin{definition}[Cost differences on $U$]\label{def:pair_array_exterior_cost_differences}
For $J<j\le N$ let $I_j$ consist of $(l,q,k)$ with $e<k\le K$ for which $(j,U)$ belongs to piece $(l,q)$ at $k$. Define
\[
 e_j:=\sum_{(l,q,k)\in I_j}\lfloor\omega_k(N_{lq,jU}-\widetilde N_{lq,jU})/\sigma_{lq,k}\rfloor.
\]
\end{definition}

\begin{lemma}[Two gains at fixed coefficients]\label{lem:pair_array_fixed_coefficient_gains}
For \DHLdef{def:pair_array_comparison}, the bound for $P$ in \DLT{both_bands_prime_score} increases by at least $10^{-18}(\sum_{i=e+1}^K m_{iA}c_i+\sum_{j=J+1}^N m_{jU}e_j)$ with the actual masses before removing the overlap.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:positive_pair_array_comparison} at the coefficients for \DHLdef{def:both_bands_comparison_on_seven_truncated_regions}, before minimizing again. By Lemmas~\ref{lem:pair_array_short_penalty_reduction} and~\ref{lem:pair_array_exterior_charges}, all changes in the bound are nonnegative. On $A$ the original denominator at $k$ is $D_{ik}=\alpha_i+H_{ik}$, with $\alpha_i=1-f_2>.105$ by \DLT{added_degree_costs_reciprocal_bounds} and the bound on $f_1$ in Lemma~\ref{lem:reduced_cutoffs_increase_at_original_coefficients}. Write $T_i,R_i^*$ as in \DHLdef{def:nested_cutoffs_variable_row_coefficients} for this denominator.

The supports of \DHLdef{def:added_degree_costs_short_projections} are unchanged. The summation by parts in Lemma~\ref{lem:reduced_cutoffs_increase_at_original_coefficients} therefore bounds $X_iJ_i^*$ by $f_2$ minus the two subtractions in $C_i$. The constant choice $1/X_i$ in the quadratic minimum gives $X_i/T_i\le\alpha_i+\sum_{k\ge i}\omega_k H_{ik}/X_i$. Hence $X_i/R_i^*\le C_i$. Since $T_i\le X_i/\alpha_i$, the original coefficients satisfy
\[
 R_i^*t_i(k)=\frac{R_i^*}{T_iD_{ik}}\ge\frac{.105}{C_i(.105+H_{ik})}.
\]
Use $u_i:=\sqrt{m_{iA}}R_i^*$ in \DLT{five_prime_seven_pieces}. The resulting decrease in the row penalty is
\[
 m_{iA}\sum_{k\ge i}\omega_k g_{ik}(R_i^*t_i(k))^2\ge10^{-18}m_{iA}c_i
\]
by the downward roundings of \DHLdef{def:reduced_cutoffs_row_increase}.

Independently the marked costs on $U$ decrease by at least $10^{-18}m_{jU}e_j$ by \DHLdef{def:five_prime_exterior_costs}, rounding down each difference. For $j\le K$ the index set is empty since $2K<14529$. Hence the overlap contributes zero. Both differences apply before rounding the original sum, so its class order and the entire lower sum of \DLT{both_bands_prime_score} remain available.
\end{proof}

\begin{lemma}[Score with the pair array]\label{lem:pair_array_prime_score}
The comparison of \DHLdef{def:pair_array_comparison} gives
\[
 10^{36}P\ge997755540773590135492784689551378426.
\]
\end{lemma}
\begin{proof}
For the two lists $y=c,e$ of \DLT{pair_array_fixed_coefficient_gains} use the respective mass floors of \DLT{total_tail_masses_without_exterior_triple_charge} in units of $10^{-36}$,
\[
\begin{aligned}
 S_A&:=291404691239342013573298964252833499,\\
 S_U&:=18966958348128791332888342133872362.
\end{aligned}
\]
Write $u_r$ for the integer upper endpoint of the total mass at degree $r$ in the same units. For either list the gain in $10^{36}P$ is at least
\[
 F:=\lfloor10^{-18}\lambda S\rfloor-\sum_r\lceil10^{-18}u_r(\lambda-y_r)_+\rceil,
\]
by multiplying $y_r\ge\lambda-(\lambda-y_r)_+$ by the actual mass and using its upper endpoint only on the subtracted term.

Use the nodes of \DLT{both_bands_recovery_at_individual_cutoffs} and \DHLdef{def:five_prime_fourth_powers}. Sum $X_i=\omega_i+X_{i+1}$ backwards from $X_{7251}=0$. For $5646\le i\le7250$ take $z_i$ from \DHLdef{def:added_degree_costs_notation_for_change_in_row_reward} and the $35$ ceilings in \DLT{marked_placements_norm_ceilings}. In \DHLdef{def:pair_array_short_penalty_differences} only $0\le k-i<138$ contribute. For $7099\le j\le8192$ take $14624\le k+j\le14666$ on the first band and $q\le14623-k-j<q^+$ on the second, ending at $q^+=95$. With the indicated roundings this gives
\[
\begin{array}{c|rrr}
 &\lambda&\sum_r y_r&\lfloor10^{-18}\lambda S\rfloor\\ \hline
 A&59231109765447&22994768766928104&17260223252963658589320176704887\\
 U&178321604197667&128911019984831086110&3382218439388658224861520918610
\end{array}
\]
The sums of ceilings in the same order are
\[
 15350695655171095876684929230434,\qquad 3298545043141879496540006667557.
\]
Consequently
\[
 F_A=1909527597792562712635247474453,\qquad F_U=83673396246778728321514251053.
\]
Adding both integers to the bound in \DLT{both_bands_prime_score} gives the assertion.
\end{proof}

\begin{definition}[Radial coefficients on all rows]\label{def:radial_coefficients_on_all_rows}
For $0\le r<108$ put $l:=\lfloor r/36\rfloor$. Interpolate $C_l^*,D_r^*$ linearly at $0,6199,6781,7223,7500,7749,7998,8192$ with values in the proofs of Lemmas~\ref{lem:radial_pair_grade_zero_initial_bound}--\ref{lem:radial_pair_grade_two_terminal_bound}.
\end{definition}

\begin{definition}[New knot values]\label{def:radial_pair_knot_heights}
At each old knot $t$ take $v''$ from \DHLdef{def:radial_interpolation_knot_adjustment}. Use in \DHLdef{def:prime_profile_heights} the integer
\[
 v^*:=\lfloor(C_l^*(t)v''+10^9D_r^*(t))/10^4\rfloor.
\]
\end{definition}

\begin{lemma}[Grade zero through $7223$]\label{lem:radial_pair_grade_zero_initial_bound}
For $l=0$ and $t\le7223$ we have $|v^*|<2327\cdot10^9$.
\end{lemma}
\begin{proof}
Take the first four values as follows.
\[
\begin{array}{r|rrrr}
 &0&6199&6781&7223\\ \hline
 C_{0}^*&9708&9856&9806&10043\\
 D_{0}^*&146965&799380&845514&836527\\
 D_{1}^*&381&14251&15101&12938\\
 D_{2}^*&19&-52&114&12\\
 D_{3}^*&31815&2731&-20561&-21520\\
 D_{4}^*&-309&-263&-1161&-533\\
 D_{5}^*&-1288&-14433&10081&29496\\
 D_{6}^*&-656731&-2027745&-2162330&-2124769\\
 D_{7}^*&-378614&-3812849&-2669194&-1873511\\
 D_{8}^*&-1819839&1327078&-45491&-835693\\
 D_{9}^*&120352&314941&407430&429247\\
 D_{10}^*&593232&-831020&-618118&-280485\\
 D_{11}^*&93450&-10578&24707&47094\\
 D_{12}^*&60307&-19977&-4029&3495\\
 D_{13}^*&542565&153228&-100394&-188305\\
 D_{14}^*&-2348616&-255590&204444&222076\\
 D_{15}^*&395416&-198798&75327&176110\\
 D_{16}^*&6004929&5999528&6017865&5717966\\
 D_{17}^*&82279&-426946&-333132&-157754
\end{array}
\]
\[
\begin{array}{r|rrrr}
 &0&6199&6781&7223\\ \hline
 D_{18}^*&-1491315&609033&875905&417817\\
 D_{19}^*&-893109&4579692&4363021&2544293\\
 D_{20}^*&-93253&108596&47376&11429\\
 D_{21}^*&-1421217&-408015&375986&605778\\
 D_{22}^*&11315804&1156711&-860444&-918602\\
 D_{23}^*&-3413347&2520936&-84269&-1422008\\
 D_{24}^*&-671088&-734981&-773629&-782189\\
 D_{25}^*&-589964&-20141&-224855&-336296\\
 D_{26}^*&-553696&184294&-86550&-253329\\
 D_{27}^*&-293794&161817&45265&-42358\\
 D_{28}^*&-104475&79155&52150&19312\\
 D_{29}^*&-9526&-24168&-22126&-21112\\
 D_{30}^*&10268&-102916&-114027&-104522\\
 D_{31}^*&12272&-140090&-152269&-141232\\
 D_{32}^*&6137&-64085&-70888&-65248\\
 D_{33}^*&1732&-21112&-23890&-22680\\
 D_{34}^*&-74327&567456&623900&578877\\
 D_{35}^*&68850&-680391&-741332&-681908
\end{array}
\]
At an original knot $s\le t\le u$ between successive specified indices $s,u$, put $F(x):=C_l^*(x)v''+10^9D_r^*(x)$ with $v''$ fixed at $t$. Compute
\[
 v^*=\lfloor((u-t)F(s)+(t-s)F(u))/(10^4(u-s))\rfloor,
\]
where the identity follows from linear interpolation in \DHLdef{def:radial_coefficients_on_all_rows}. The minimum, maximum and sum over the $720$ entries are respectively
\[
 -1226588486150,\quad 2326015364077,\quad 66535440830256.
\]
\end{proof}

\begin{lemma}[Grade zero above $7223$]\label{lem:radial_pair_grade_zero_terminal_bound}
For $l=0$ and $t>7223$ we have $|v^*|<2314\cdot10^9$.
\end{lemma}
\begin{proof}
Retain the column at $7223$ of Lemma~\ref{lem:radial_pair_grade_zero_initial_bound} and take the remaining values as follows.
\[
\begin{array}{r|rrrr}
 &7500&7749&7998&8192\\ \hline
 C_{0}^*&10153&10126&9689&6825\\
 D_{0}^*&525186&191125&173620&-85552\\
 D_{1}^*&4671&3574&6872&-2677\\
 D_{2}^*&-98&-81&21&-9\\
 D_{3}^*&-18349&-35595&-50672&-31492\\
 D_{4}^*&522&183&-333&149\\
 D_{5}^*&29732&44727&95435&61700\\
 D_{6}^*&-1331625&-532694&-389073&199867\\
 D_{7}^*&703516&503227&-23915&620223\\
 D_{8}^*&-2550670&-1196257&-512270&-425945\\
 D_{9}^*&292680&239114&-184032&-114788\\
 D_{10}^*&50462&90690&-245870&140955\\
 D_{11}^*&22698&68916&111766&86317\\
 D_{12}^*&-8844&11826&14121&-1085\\
 D_{13}^*&13829&-71364&-325847&13902\\
 D_{14}^*&-20251&14023&541404&-9112\\
 D_{15}^*&-2832&188095&254888&-12485\\
 D_{16}^*&3491237&1364306&1009728&-370223\\
 D_{17}^*&-30800&-182227&-169906&65075
\end{array}
\]
\[
\begin{array}{r|rrrr}
 &7500&7749&7998&8192\\ \hline
 D_{18}^*&-305892&-517457&1892824&-80681\\
 D_{19}^*&1772132&728248&2536037&-278029\\
 D_{20}^*&77258&20514&-28752&5899\\
 D_{21}^*&36017&305531&1018889&-42529\\
 D_{22}^*&208714&229614&-2482057&33993\\
 D_{23}^*&524272&-1459079&-2140013&86187\\
 D_{24}^*&-520865&-200339&-153405&46814\\
 D_{25}^*&-537079&-250463&-113596&-66129\\
 D_{26}^*&-587752&-276239&-119652&-97251\\
 D_{27}^*&-247506&-117914&-30360&-66745\\
 D_{28}^*&-59901&-22598&1647&-28894\\
 D_{29}^*&-12889&-7786&-10879&3794\\
 D_{30}^*&-29858&-27230&-64063&20733\\
 D_{31}^*&-46170&-39032&-86511&28340\\
 D_{32}^*&-19171&-17597&-40596&12722\\
 D_{33}^*&-8595&-6952&-14241&4868\\
 D_{34}^*&175362&156568&357614&-115972\\
 D_{35}^*&-204398&-183037&-416101&137400
\end{array}
\]
Apply the integer formula of Lemma~\ref{lem:radial_pair_grade_zero_initial_bound} to rows $0$ through $35$. The minimum, maximum and sum over the $396$ entries are respectively
\[
 -737577602726,\quad 2313858633172,\quad 24403790903300.
\]
\end{proof}

\begin{lemma}[Grade one through $7223$]\label{lem:radial_pair_grade_one_initial_bound}
For $l=1$ and $t\le7223$ we have $|v^*|<1859\cdot10^9$.
\end{lemma}
\begin{proof}
Take the first four values as follows.
\[
\begin{array}{r|rrrr}
 &0&6199&6781&7223\\ \hline
 C_{1}^*&7347&3877&2763&3012\\
 D_{36}^*&-222342&-305642&-144345&-398151\\
 D_{37}^*&-11341&15393&20162&15711\\
 D_{38}^*&-178&139&251&517\\
 D_{39}^*&-149617&692245&700694&470225\\
 D_{40}^*&2082&-1682&-2417&-3171\\
 D_{41}^*&-277&-42&229&-53\\
 D_{42}^*&-2744262&939329&689282&1099519\\
 D_{43}^*&2775875&-1889232&-5207205&1383806\\
 D_{44}^*&1976825&272004&2019114&-2974708\\
 D_{45}^*&341262&1399417&2158176&665540\\
 D_{46}^*&-299619&-66579&-740598&-168246\\
 D_{47}^*&312004&-261798&-627423&-460936\\
 D_{48}^*&311112&-193105&-270126&-54314\\
 D_{49}^*&652590&-1312821&-1850823&-1174058\\
 D_{50}^*&-30170&-1503268&-1107334&-1122783\\
 D_{51}^*&-519027&-1636400&-1388733&-778781\\
 D_{52}^*&-466135&1716393&2690004&1356729\\
 D_{53}^*&341869&2163122&4118362&1738475
\end{array}
\]
\[
\begin{array}{r|rrrr}
 &0&6199&6781&7223\\ \hline
 D_{54}^*&201663&-3044276&-717089&502868\\
 D_{55}^*&-56022&485507&100557&4441288\\
 D_{56}^*&-2235323&-869251&42987&-293668\\
 D_{57}^*&212292&-143979&2295225&1914877\\
 D_{58}^*&-1429&-1093215&-269122&2131227\\
 D_{59}^*&-44878&-71806&1192424&2227523\\
 D_{60}^*&3989996&-213858&-370973&-244679\\
 D_{61}^*&-695981&140275&614157&-391390\\
 D_{62}^*&1841226&215427&834815&-508325\\
 D_{63}^*&130558&194605&670807&-156845\\
 D_{64}^*&268868&88543&294708&-29371\\
 D_{65}^*&0&-20151&-21934&-10719\\
 D_{66}^*&176297&-76551&-125152&-58390\\
 D_{67}^*&322571&-109622&-168725&-72853\\
 D_{68}^*&96880&-46541&-77569&-36792\\
 D_{69}^*&56538&-13575&-20242&-7089\\
 D_{70}^*&-1212900&422930&683149&289701\\
 D_{71}^*&1387208&-527259&-835014&-377840
\end{array}
\]
Apply the integer formula of Lemma~\ref{lem:radial_pair_grade_zero_initial_bound} to rows $36$ through $71$. The minimum, maximum and sum over the $720$ entries are respectively
\[
 -1858064536497,\quad 1776778818807,\quad 3621352938294.
\]
\end{proof}

\begin{lemma}[Grade one above $7223$]\label{lem:radial_pair_grade_one_terminal_bound}
For $l=1$ and $t>7223$ we have $|v^*|<3377\cdot10^9$.
\end{lemma}
\begin{proof}
Retain the column at $7223$ of Lemma~\ref{lem:radial_pair_grade_one_initial_bound} and take the remaining values as follows.
\[
\begin{array}{r|rrrr}
 &7500&7749&7998&8192\\ \hline
 C_{1}^*&4100&4502&12627&9847\\
 D_{36}^*&-357757&-360269&-229893&-484356\\
 D_{37}^*&5151&-1277&-17358&4493\\
 D_{38}^*&-12&-147&-250&52\\
 D_{39}^*&168163&152288&-70427&220275\\
 D_{40}^*&-582&1000&1266&-287\\
 D_{41}^*&314&-706&-4833&-25759\\
 D_{42}^*&1021210&1163731&277450&1314607\\
 D_{43}^*&-4070323&6958720&6058191&-1055817\\
 D_{44}^*&3135360&-9565151&-11660029&1774835\\
 D_{45}^*&761116&-318064&6811059&-1631030\\
 D_{46}^*&-1521676&761852&1038587&-492715\\
 D_{47}^*&-700081&-901850&-406305&-262536\\
 D_{48}^*&50076&-249106&210109&-33654\\
 D_{49}^*&-457068&809360&2457106&-2778377\\
 D_{50}^*&-306792&2178937&-6016501&3025248\\
 D_{51}^*&156741&-1172864&1486684&406888\\
 D_{52}^*&1292753&883199&2344114&92209\\
 D_{53}^*&1538795&3314424&3299449&-626605
\end{array}
\]
\[
\begin{array}{r|rrrr}
 &7500&7749&7998&8192\\ \hline
 D_{54}^*&-75332&5631974&-12259023&4255739\\
 D_{55}^*&9726367&1590773&-11359996&4584423\\
 D_{56}^*&430165&898237&505258&-164967\\
 D_{57}^*&2039063&-3026771&-5095284&7788275\\
 D_{58}^*&3654855&-10847315&35924727&-15976670\\
 D_{59}^*&4215036&7665657&-4550201&-4985642\\
 D_{60}^*&-139071&-295547&-541893&11492\\
 D_{61}^*&561072&-1328082&-1340523&173764\\
 D_{62}^*&790801&-1750962&-1682134&223388\\
 D_{63}^*&450920&-726614&-263406&19874\\
 D_{64}^*&188609&-200817&144262&-32835\\
 D_{65}^*&-2502&-3667&23188&-6943\\
 D_{66}^*&-20255&-102297&197170&-49367\\
 D_{67}^*&-28337&-125983&264221&-66636\\
 D_{68}^*&-14071&-71175&119757&-31073\\
 D_{69}^*&-2655&-16185&45774&-11843\\
 D_{70}^*&110859&569961&-1100782&277011\\
 D_{71}^*&-145134&-622529&1280611&-320590
\end{array}
\]
Apply the integer formula of Lemma~\ref{lem:radial_pair_grade_zero_initial_bound} to rows $36$ through $71$. The minimum, maximum and sum over the $396$ entries are respectively
\[
 -1585069536802,\quad 3376703909949,\quad 21708580684661.
\]
\end{proof}

\begin{lemma}[Grade two through $7223$]\label{lem:radial_pair_grade_two_initial_bound}
For $l=2$ and $t\le7223$ we have $|v^*|<1937\cdot10^9$.
\end{lemma}
\begin{proof}
Take the first four values as follows.
\[
\begin{array}{r|rrrr}
 &0&6199&6781&7223\\ \hline
 C_{2}^*&-50232&7005&6546&3441\\
 D_{72}^*&358713&9201&-85029&351623\\
 D_{73}^*&14145&5092&3780&5829\\
 D_{74}^*&378&58&80&78\\
 D_{75}^*&-97501&41444&-81317&251122\\
 D_{76}^*&-580&-840&-671&-599\\
 D_{77}^*&37&3&-16&59\\
 D_{78}^*&-1372136&-109682&197734&-699814\\
 D_{79}^*&-566022&-65590&449282&-584973\\
 D_{80}^*&-354310&7642&210654&-2251870\\
 D_{81}^*&-307519&-36725&-1166386&1499068\\
 D_{82}^*&-26355&238854&549013&-449223\\
 D_{83}^*&-885790&26329&233945&-226873\\
 D_{84}^*&2469793&-108973&267787&-188125\\
 D_{85}^*&1260954&2468&-103005&-498504\\
 D_{86}^*&-197401&-122499&147648&-454252\\
 D_{87}^*&-1015915&-174206&137960&-505571\\
 D_{88}^*&1537348&451457&-562787&2215692\\
 D_{89}^*&-189591&263733&1844147&2204563
\end{array}
\]
\[
\begin{array}{r|rrrr}
 &0&6199&6781&7223\\ \hline
 D_{90}^*&-111390&-369208&78113&1040458\\
 D_{91}^*&-34841&184955&458166&729137\\
 D_{92}^*&-138037&-803&-686965&306489\\
 D_{93}^*&436142&-15829&52397&-55307\\
 D_{94}^*&-37373&-54583&90388&-34440\\
 D_{95}^*&-90082&-30011&54801&49309\\
 D_{96}^*&639794&-33285&104378&-376221\\
 D_{97}^*&353743&-59680&-13503&-149815\\
 D_{98}^*&-1557938&6278&-35617&-169914\\
 D_{99}^*&1149295&-60089&-177161&166524\\
 D_{100}^*&-557943&-16624&-124436&128476\\
 D_{101}^*&-18442&-2743&-2989&-4959\\
 D_{102}^*&-106120&-38176&-27456&-55577\\
 D_{103}^*&228775&-51547&-34373&-71470\\
 D_{104}^*&-117798&-22074&-17143&-33718\\
 D_{105}^*&66335&-7038&-4021&-8737\\
 D_{106}^*&-29122&208617&144775&302446\\
 D_{107}^*&-3107&-253705&-173924&-361699
\end{array}
\]
Apply the integer formula of Lemma~\ref{lem:radial_pair_grade_zero_initial_bound} to rows $72$ through $107$. The minimum, maximum and sum over the $720$ entries are respectively
\[
 -1159195325502,\quad 1936959781662,\quad 6976114242770.
\]
\end{proof}

\begin{lemma}[Grade two above $7223$]\label{lem:radial_pair_grade_two_terminal_bound}
For $l=2$ and $t>7223$ we have $|v^*|<926\cdot10^9$.
\end{lemma}
\begin{proof}
Retain the column at $7223$ of Lemma~\ref{lem:radial_pair_grade_two_initial_bound} and take the remaining values as follows.
\[
\begin{array}{r|rrrr}
 &7500&7749&7998&8192\\ \hline
 C_{2}^*&7621&8806&4298&4914\\
 D_{72}^*&103907&-22948&-2352&-928\\
 D_{73}^*&3005&599&-78&22\\
 D_{74}^*&-143&-7&-1&0\\
 D_{75}^*&49559&-38385&-1032&-892\\
 D_{76}^*&481&-18&8&-2\\
 D_{77}^*&8&-17&208&-6\\
 D_{78}^*&-178378&43017&6315&2383\\
 D_{79}^*&585596&470637&-8373&-6834\\
 D_{80}^*&-2718087&-372937&6330&7056\\
 D_{81}^*&2065407&-150006&6874&-2381\\
 D_{82}^*&-612182&82114&-1517&-947\\
 D_{83}^*&-154694&-10049&856&3409\\
 D_{84}^*&-62517&21955&-1564&221\\
 D_{85}^*&-56558&240846&34269&-8256\\
 D_{86}^*&-31184&73659&-29383&7102\\
 D_{87}^*&-26735&56862&-22255&3365\\
 D_{88}^*&599934&-69079&-4791&3032\\
 D_{89}^*&889980&-2613&7487&-1414
\end{array}
\]
\[
\begin{array}{r|rrrr}
 &7500&7749&7998&8192\\ \hline
 D_{90}^*&310574&164733&-21747&8755\\
 D_{91}^*&490648&378528&-18815&5151\\
 D_{92}^*&272712&8631&4439&-960\\
 D_{93}^*&34778&-585418&-103255&23776\\
 D_{94}^*&155463&38657&133437&-34630\\
 D_{95}^*&213171&52664&202000&-33952\\
 D_{96}^*&-111958&5522&744&-354\\
 D_{97}^*&-174826&-75323&2032&855\\
 D_{98}^*&-198742&-98168&2478&1187\\
 D_{99}^*&177579&-66490&1569&523\\
 D_{100}^*&178993&-27567&649&119\\
 D_{101}^*&-7361&-1051&115&-32\\
 D_{102}^*&-34047&-2840&326&-110\\
 D_{103}^*&-50495&-4986&505&-164\\
 D_{104}^*&-21881&-1927&223&-74\\
 D_{105}^*&-7557&-910&100&-29\\
 D_{106}^*&204940&17965&-1899&636\\
 D_{107}^*&-238962&-21363&2294&-767
\end{array}
\]
Apply the integer formula of Lemma~\ref{lem:radial_pair_grade_zero_initial_bound} to rows $72$ through $107$. The minimum, maximum and sum over the $396$ entries are respectively
\[
 -547955242063,\quad 925551317251,\quad 4400796443417.
\]
\end{proof}

\begin{definition}[Radial profile with pair weights]\label{def:radial_profile_with_pair_weights}
In \DHLdef{def:pair_array_comparison} use the heights of \DHLdef{def:radial_pair_knot_heights}. Keep the class tests of Definitions~\ref{def:total_tail_eight_size_tests} and~\ref{def:total_exterior_tail}, the offsets $(0,183,646)$ and the row limits $(7250,7067,6587)$ in order $A,B',Z$.
\end{definition}

\begin{lemma}[Budget]\label{lem:radial_pair_budget}
\DHLdef{def:radial_profile_with_pair_weights} gives $b_*\le 10^{36}B\le b_*+24526$ for
\[
 b_*:=29122812047245390889235210077608749.
\]
\end{lemma}
\begin{proof}
The sum of the $3348$ values of $v^*$ from Lemmas~\ref{lem:radial_pair_grade_zero_initial_bound}--\ref{lem:radial_pair_grade_two_terminal_bound}, plus the $31$ original knot indices counted once, is $127646076231193$. The largest absolute entry is $3376703909949$. The knot and slope floors cost at most $(N+1)/Q$ on each interval, so all heights have absolute value below $3377$.

Insert these heights into \DHLdef{def:mixed_profile_central_values}. Form the erasures before multiplying the retained products as in Lemma~\ref{lem:radial_interpolation_mass_bounds}. Over $1622214$ erased entries the largest ceiling of the absolute central height is $730$. Contract over the same ordered pairs and the same five signed products for the norm. Integer division gives
\[
 \lfloor10^{30}I_0'\rfloor=608370141347603503054210231709.
\]
For every required numerator including the differences of \DLT{total_tail_masses_without_exterior_triple_charge}, comparison before normalization gives absolute value less than $2I_0'$. The coordinate bounds and the absolute difference multipliers in Lemma~\ref{lem:mixed_widths_precision_of_central_sums} are unchanged. The norm error is at most $2^{80}/Q$, so $I>.58$. The quotient error is at most $(2^{98}+2\cdot2^{80})/(.58Q)<10^{-36}$.

Apply \DHLdef{def:mixed_widths_directed_endpoints} at each degree. Summing gives
\[
 \sum_{i\le e}l_i=726748166976679462429472272924713344,\quad
 \sum_{i=0}^N(u_i-l_i)=24526,
\]
with $\sum_{i=0}^N l_i=10^{36}+b_*$. The claim follows from $B=G-1$.
\end{proof}

\begin{lemma}[Cumulative masses on the new profile]\label{lem:radial_pair_cumulative_masses}
\DLT{profile_evaluation_cumulative_bounds} holds for \DHLdef{def:radial_profile_with_pair_weights} before removal on the overlap.
\end{lemma}
\begin{proof}
Use the endpoints of Lemma~\ref{lem:radial_pair_budget} with the grade subtractions of \DLT{total_tail_masses_without_exterior_triple_charge}. The exclusions at $(i+3)h\le.225$ and $(i+2)h\le.2235$ depend only on the fragment tests. In the second exclusion take the larger of the floor with the mixed count and the one with unrestricted size charges and no count. Over $e<i\le K$ the two grade floors of $A$ sum separately to
\[
 287018300982288631045463039929956033,\quad
 3970049719305650504555507123492412.
\]
Taking positive parts and the maxima within each grade as in \DLT{total_tail_masses_without_exterior_triple_charge} gives the cumulative lower sums over $e<i\le K$ and $J<j\le N$,
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&290988350701594281550018547053448445&291241039990016195898526266438348376\\
 U,V&18851517726988512960139514033723152&18861740071807875406403697620788603
\end{array}
\]
Each maximum is a lower bound for the union in that grade. The $W'$ charges of \DHLdef{def:profile_evaluation_size_charges} sum to $289324674028065057454866$.
\end{proof}

\begin{definition}[Prices on a finer grid]\label{def:radial_pair_fine_grid_prices}
Use \DHLdef{def:radial_adjustment_interval_prices} with the $113$ nodes in Lemmas~\ref{lem:radial_pair_initial_price_intervals} and~\ref{lem:radial_pair_terminal_price_intervals}. Keep the divisor $1000$ for each of the three multipliers. Use these prices in \DHLdef{def:radial_profile_with_pair_weights}.
\end{definition}

\begin{lemma}[Initial price intervals]\label{lem:radial_pair_initial_price_intervals}
For $k\le6787$ the multipliers are positive and $536$ differences $\rho_k$ are positive.
\end{lemma}
\begin{proof}
Take the following nodes.
\[
\begin{array}{r|rrrrrrrr}
 k&6252&6261&6271&6280&6290&6297&6305&6312\\ \hline
 a_k&1537&1661&1801&1897&2002&1762&1509&1269\\
 b_k'&807&734&660&612&554&576&604&628\\
 c_k'&2236&1385&901&775&703&732&736&716\\ \hline
 k&6320&6328&6337&6346&6355&6363&6372&6381\\ \hline
 a_k&968&985&1012&1113&1239&1461&1701&1817\\
 b_k'&650&655&663&671&679&665&649&634\\
 c_k'&660&631&636&681&748&700&544&441\\ \hline
 k&6390&6398&6407&6416&6425&6433&6442&6451\\ \hline
 a_k&1915&1853&1808&1777&1709&1692&1700&1737\\
 b_k'&619&669&724&779&835&1063&1336&1717\\
 c_k'&397&371&361&361&372&386&411&436\\ \hline
 k&6460&6470&6480&6490&6500&6505&6510&6515\\ \hline
 a_k&1788&1804&1731&1925&2400&2299&2175&2030\\
 b_k'&1777&1781&1783&1797&1814&1788&1766&1748\\
 c_k'&458&473&486&502&507&499&491&484
\end{array}
\]
\[
\begin{array}{r|rrrrrrrr}
 k&6520&6530&6540&6550&6560&6570&6580&6590\\ \hline
 a_k&1926&1935&1943&1944&1912&1833&1734&1628\\
 b_k'&1740&1740&1752&1750&1727&1685&1634&1560\\
 c_k'&481&484&492&500&508&510&507&499\\ \hline
 k&6600&6612&6625&6637&6650&6662&6675&6687\\ \hline
 a_k&1517&1394&1307&1242&1194&1160&1133&1111\\
 b_k'&1512&1437&1379&1338&1305&1287&1267&1254\\
 c_k'&502&486&481&475&471&471&473&479\\ \hline
 k&6700&6712&6725&6737&6750&6762&6775&6787\\ \hline
 a_k&1073&1052&1038&1033&1031&1020&1021&1020\\
 b_k'&1240&1234&1230&1228&1227&1227&1229&1230\\
 c_k'&486&497&512&525&541&555&571&584
\end{array}
\]
The minima of the three rows of values are $968,554,361$. Linear interpolation and constant extension preserve positivity. In $Q_{36\mathrm w}$ the first positive difference occurs at $6252$ and all differences through $6787$ from that point are positive. Multiplication by $a_k/1000$ preserves their signs.
\end{proof}

\begin{lemma}[Terminal price intervals]\label{lem:radial_pair_terminal_price_intervals}
The new prices have $999$ positive differences and $156\cdot10^{14}q_{7000}=7708566998272417$.
\end{lemma}
\begin{proof}
Starting at the last node of Lemma~\ref{lem:radial_pair_initial_price_intervals}, continue with
\[
\begin{array}{r|rrrrrrrr}
 k&6800&6812&6825&6837&6850&6862&6875&6887\\ \hline
 a_k&1022&1020&1024&1025&1023&1029&1022&1031\\
 b_k'&1232&1234&1236&1239&1240&1240&1243&1246\\
 c_k'&600&614&628&641&655&667&679&691\\ \hline
 k&6900&6912&6925&6937&6950&6962&6975&6987\\ \hline
 a_k&1023&1046&983&1027&1014&1039&1016&1035\\
 b_k'&1248&1250&1252&1256&1261&1265&1269&1273\\
 c_k'&703&712&722&733&743&753&764&772\\ \hline
 k&7000&7012&7025&7037&7050&7057&7065&7072\\ \hline
 a_k&1029&1060&1031&1144&1174&946&1191&1025\\
 b_k'&1278&1284&1288&1292&1293&1291&1292&1291\\
 c_k'&782&790&799&806&813&815&820&822\\ \hline
 k&7080&7087&7095&7102&7110&7116&7122&7128\\ \hline
 a_k&1090&1145&1019&1129&1101&1094&1114&1210\\
 b_k'&1291&1291&1294&1295&1296&1297&1299&1300\\
 c_k'&825&827&828&833&835&837&841&843
\end{array}
\]
\[
\begin{array}{r|rrrrrrrr}
 k&7135&7138&7142&7146&7150&7157&7165&7172\\ \hline
 a_k&764&1040&1252&1163&1149&1215&1211&1216\\
 b_k'&1301&1303&1307&1308&1312&1315&1319&1323\\
 c_k'&845&847&848&848&849&850&852&854\\ \hline
 k&7180&7187&7195&7202&7210&7215&7220&7225\\ \hline
 a_k&1258&1201&1275&1221&1340&1296&1271&1250\\
 b_k'&1325&1324&1324&1324&1325&1324&1326&1326\\
 c_k'&854&854&857&858&860&861&859&861\\ \hline
 k&7230&7233&7236&7239&7242&7245&7247&7249\\ \hline
 a_k&1352&1389&1274&1351&1463&1248&1187&954\\
 b_k'&1326&1325&1324&1324&1322&1321&1321&1319\\
 c_k'&859&858&856&855&853&850&848&846\\ \hline
 k&7250\\ \hline
 a_k&1609\\
 b_k'&1319\\
 c_k'&846
\end{array}
\]
The minima on these nodes are $764,1232,600$. This adds $463$ positive differences through $7250$. Starting from $q_{7251}=0$ add the original differences multiplied by $a_k/1000$ in decreasing order through $7000$ to obtain the stated value.
\end{proof}

\begin{definition}[Integer masses]\label{def:radial_pair_integer_masses}
Write $\mu_i$ for the successive differences of the two short floors and $l_i$ in Lemma~\ref{lem:radial_pair_cumulative_masses}, indexing a row by its degree and class. Define $\lambda_{js}$ from the exterior floors and $u_j$ in the same way, with $\lambda_{jW'}:=w_j$ separately. Use units of $10^{-36}$.
\end{definition}

\begin{definition}[Initial row coefficients]\label{def:separate_factor_initial_row_coefficients}
Start with \DHLdef{def:radial_pair_fine_grid_prices} and the seven factors of \DHLdef{def:five_prime_fourth_powers}. Write $D^0_{ik}$ for the resulting denominator in \DHLdef{def:five_prime_rewards} with $\widetilde\Psi$. Denote by $T_i^0,R_i^0$ the lower values in Lemma~\ref{lem:radial_interpolation_prime_score}, rounding at $10^{-24}$.
\end{definition}

\begin{definition}[Piece indices]\label{def:separate_factor_piece_indices}
Index the seven pieces of \DHLdef{def:five_prime_six_intervals} by $p:=(l,q)$. Let $Y_p(k)$ be the columns in piece $p$ at $k$. Write $\widetilde H_{p,g}(v):=10^{12}\widetilde\Psi_{lq,g}(v)$ and use $p$ in place of $lq$ on the exterior charges.
\end{definition}

\begin{definition}[Integer coefficients for a piece]\label{def:separate_factor_integer_piece_coefficients}
For a used row of shifted degree $r\le k$ and $\omega_k>0$ put $y_{ik}:=\lfloor10^{20}R_i^0/(T_i^0D^0_{ik})\rfloor$. For $p:=(l,q)$ put
\[
 A_{pk}:=586\sum_{r\le k}\mu_i y_{ik}^2\widetilde H_{p,g}(k-r),\quad
 C_{pk}:=\sum_{(j,s)\in Y_p(k)}\lambda_{js}\widetilde N_{p,js}.
\]
\end{definition}

\begin{definition}[Separate factors]\label{def:separate_factor_comparison}
In \DHLdef{def:separate_factor_initial_row_coefficients} replace $\sigma_{p,k}$ by $10^{-12}n_{pk}$ with $n_{pk}:=\max(10^6,\min(10^{15},\lfloor\sqrt{10^{61}C_{pk}/A_{pk}}\rfloor))$. At $A_{pk}=0$ take $n_{pk}:=10^{15}$ if $C_{pk}>0$ and $10^{12}$ otherwise. Omit zero prices.
\end{definition}

\begin{lemma}[Independent choices in the seven squares]\label{lem:independent_choices_in_seven_squares}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:separate_factor_comparison}.
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{lem:positive_pair_array_comparison} the diagonal and exterior estimates on $Y_p(k)$ precede the choice of the positive factor in the square. In particular, for any real row coefficients $x_i$ and $s>0$, the limiting inequality is
\[
 2\sum_i x_i[S_i,Y_p(k)]_p\ge
 -.586s\sum_i\widetilde\Psi_{p,g}(k-r)x_i^2
 -s^{-1}\sum_{(j,a)\in Y_p(k)}\widetilde\Gamma_{p,ja}m_{ja}.
\]
Here the subscript on the bracket denotes the prime form. The profile changes only the bounded coefficients within the original support. Thus the cell pairings of \DLT{total_tail_pairings_for_eight_tests} still apply. No two pieces need share $s$.

To see the choice of scale, use the integer masses for the finite calculation and the initial coefficients $10^{-20}y_{ik}$. After removing the common factor $10^{-36}\omega_k$ the two penalties on a piece are
\[
 10^{-55}A_{pk}s+10^{-18}C_{pk}/s.
\]
Indeed $\widetilde\Psi=10^{-12}\widetilde H$ and $\widetilde\Gamma=10^{-18}\widetilde N$. For positive coefficients the minimum occurs when the summands agree, giving $10^{12}s=\sqrt{10^{61}C_{pk}/A_{pk}}$. The integer choice in \DHLdef{def:separate_factor_comparison} is always positive. The inequality holds at that choice for the actual masses without any identification of those masses with their endpoints.

Multiply by $\omega_k$ and sum. The ordinary coefficients use the same $X_r$ and supports as before. Recompute $D_{ik},T_i$ with the separate factors. Minimizing first in the row coefficients and then in the row amplitude as in \DLT{five_prime_seven_pieces} gives the asserted rewards and costs.
\end{proof}

\begin{lemma}[Size of the separate factors]\label{lem:separate_factor_size_bounds}
At the $999$ positive prices, $10^6\le n_{pk}\le55867409652$ on every piece.
\end{lemma}
\begin{proof}
For each used row, sum $\omega_k/D^0_{ik}$ for $k\ge r$ with each term rounded down at $10^{-24}$. Every resulting $T_i^0$ is positive. Round the terms of $J_i^*$ up at the same scale, using $n=2,\ldots,244$ on $A$ and $n=1,\ldots,244$ on $B'$ as in \DLT{prime_score_with_total_tail_constraint}. Denote the resulting penalty by $J_i^+$. Round $(1+1/T_i^0+J_i^+)^{-1}$ down at that scale to obtain $R_i^0$.

Use Lemmas~\ref{lem:pair_array_short_penalty_reduction} and~\ref{lem:pair_array_exterior_charges} in \DHLdef{def:separate_factor_integer_piece_coefficients}. Only lags below $138$ on $A$ and below $55$ on $B'$ enter $A_{pk}$. In $C_{pk}$ use $14624\le k+j\le14666$ on the first piece and $q\le D_s-k-j<q^+$ with $k+j>E_s$ on the others. The first piece uses only $U$.

For $A_{pk}>0$ find the largest integer $b$ with $b^2 A_{pk}\le10^{61}C_{pk}$ and apply the two cutoffs. In order $(1,0)$ followed by $(2,q)$ for increasing $q$, the sums and the entries at $7000$ are
\[
\begin{array}{r|rr}
 &\sum_k n_{pk}&n_{p,7000}\\ \hline
 (1,0)&9015389568458&7374834610\\
 (2,0)&6190322481749&2500199475\\
 (2,27)&2788292170701&932690360\\
 (2,46)&1120564043014&355519265\\
 (2,60)&393821200576&128816567\\
 (2,70)&154276931414&45493882\\
 (2,77)&125986146267&31260213
\end{array}
\]
Of the $6993$ integers, $530$ equal $10^6$ and the maximum is $55867409652$.
\end{proof}

\begin{lemma}[Score with separate factors]\label{lem:separate_factor_prime_score}
\DHLdef{def:separate_factor_comparison} gives
\[
 10^{36}P\ge997798782257694843758297603919130395.
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:independent_choices_in_seven_squares}. Repeat the lower rounding of \DLT{separate_factor_size_bounds} with $10^{-12}n_{pk}$ in each denominator. Use zero rewards past each row limit. For each exterior column round the ordinary terms up individually at $10^{-24}$, retaining $m=2,\ldots,244$ on $U$ and the $35$ positions elsewhere. At that scale round up once the sum
\[
 \sum_{p,k:(j,s)\in Y_p(k),\ \omega_k>0}
 10^{-6}\omega_k\widetilde N_{p,js}/n_{pk}.
\]
Across the three classes at each of $1605$ degrees the rounded rewards are nonincreasing. Across the four classes at each of $1094$ degrees the costs are nondecreasing. The $U$ cost is zero on the overlap by $2K\le E_U$. Thus the successive differences of Lemma~\ref{lem:radial_pair_cumulative_masses} give a lower bound by summation by parts, also after removal of $A$ on the overlap.

Round each reward times its integer mass down and each cost times its integer mass up. Summing by class gives
\[
\begin{array}{crcr}
 A&277663173401857151863699741304399505&U&6703184769233898553708147864883699\\
 B'&195297204572739019984908392915274&V&53333653280291868396988712560899\\
 Z&58119348545231875205735563534195&W&108864722516276319093732201563859\\
 &&W'&591528929274688866185487423466
\end{array}
\]
Add the three rewards to the early sum in Lemma~\ref{lem:radial_pair_budget} and subtract the four costs.
\end{proof}

\begin{definition}[Finite score at variable prices]\label{def:variable_price_finite_score}
Let $S$ be the early floor plus rewards less costs, with the integer masses of \DHLdef{def:radial_pair_integer_masses}, divided by $10^{36}$. Use the formulas of \DLT{separate_factor_prime_score} with arbitrary positive piece factors and nonnegative interval weights giving positive required sums. Keep the levels, supports and norm bounds fixed.
\end{definition}

\begin{definition}[Integer row coefficients]\label{def:variable_price_integer_row_coefficients}
Put $F:=10^{18}$ and $H:=10^{12}$. On each used $A,B'$ row take the list $1,f_1,\ldots,f_{244},z_i$ of \DHLdef{def:refined_roughness_comparison}. On $Z$ take $1,z_i$. Number consecutive drops from $n=0$, multiplying each by $F$ and rounding down.
\end{definition}

\begin{definition}[Grouping by support]\label{def:variable_price_support_groups}
With $d(r)$ from \DHLdef{def:earlier_pivot_projection_length_varying_with_degree}, sum the rounded drops of row $i$ at index $k$ to obtain $a_{ik}$, assigning drop $n$ to
\[
 k:=\max(e+1,r-(\min(n,d(r))-1-\mathbf1_{g=A})_+).
\]
\end{definition}

\begin{definition}[Ordinary cost coefficients]\label{def:variable_price_ordinary_cost_coefficients}
For $e<k\le K$ let $c_k$ be the sum of $\lfloor F\lambda_{js}/z_{js}\rfloor$ over columns with $\max(e+1,C_s+1-j)=k$. Use $(14666,14482,14386,13593)$ for $C_s$ in order $U,V,W,W'$.
\end{definition}

\begin{definition}[Quadratic majorant]\label{def:variable_price_quadratic_majorant}
For real $w_i,z'_k$ put $V_0:=FH^2$ and
\[
 D(w,z'):= \sum_{i\le e}l_i+\sum_i\mu_i(1-\sum_k a_{ik}w_i z'_k/V_0)^2.
\]
\end{definition}

\begin{lemma}[Upper bound for variable prices]\label{lem:variable_price_upper_bound}
If $\sum_i\mu_i a_{ik}w_i^2(z'_k)^2\le c_k H^4$ at every $k$, then $10^{36} S\le D(w,z')$.
\end{lemma}
\begin{proof}
The marked penalties are nonnegative. Dropping them gives $T_i\le X_r/\alpha_i$ for the original row sum. In $1/T_i+J_i^*$ this supplies $\alpha_i/X_r$. The first two drops on $A$ both go to $r$ and sum before rounding to $1-f_2$. The first drop on $B'$ is $1-f_1$. Subsequent drops use exactly the supports of \DLT{prime_score_with_total_tail_constraint}. Thus the row reward is at most $(1+\sum_k a_{ik}/(FX_k))^{-1}$. On $Z$ this follows from the single drop $1-z_i$.

In \DHLdef{def:ordinary_lifts_effective_level}, $2yr\ge y-\eta$ for $y>\eta$. Hence $\gamma_\eta(y)\le y$ by \DHLdef{def:marked_placements_harmonic_lower_bound}. The nonnegative increments of the ordinary projection in \DHLdef{def:marked_cancellation_costs_with_shortened_projections} sum to $X_{C_s+1-j}$ with the constant and zero extensions. Thus the ordinary cost charged by this comparison in integer units is at least $\sum_k c_kX_k/F$.

Put $b_{ik}:=w_i z'_k/H^2$. Then
\[
 \frac{1}{1+\sum_k a_{ik}/(FX_k)}
 \le (1-\sum_k a_{ik}b_{ik}/F)^2+\sum_k a_{ik}b_{ik}^2 X_k/F,
\]
where Cauchy--Schwarz applies to the decomposition of $1$ into $1-\sum_k a_{ik}b_{ik}/F$ and the summands $a_{ik}b_{ik}/F$. Multiply by $\mu_i$ and sum. The hypothesis bounds the last sum by the ordinary cost.
\end{proof}

\begin{lemma}[Limit of repricing]\label{lem:repricing_limit}
In Definition~\ref{def:variable_price_finite_score}, $S<.998078158279568578$.
\end{lemma}
\begin{proof}
Use $3969$ rows, keeping degrees $e+1$ through each limit in \DHLdef{def:radial_profile_with_pair_weights}. Use all $1605$ indices $k$. The integer sum of the $c_k$ is
\[
 17397725542352125490303829939385931980350851264547000.
\]
Start every $w_i$ at $H$. For each of fourteen passes form
\[
 U_k:=\sum_i\mu_i a_{ik}w_i^2,\qquad
 z'_k:=\lfloor\sqrt{c_k H^4/U_k}\rfloor
\]
with $z'_k:=0$ at $U_k=0$. After each pass except the last, replace each $w_i$ by $\lfloor V_0/(FH+\sum_k a_{ik}z'_k)\rfloor$. The square root floor guarantees the hypothesis of Lemma~\ref{lem:variable_price_upper_bound} on every pass.

At the last pass we obtain
\[
 \sum_i w_i=3289978163538591,\qquad \sum_k z'_k=2591540332261146.
\]
Integer division in Definition~\ref{def:variable_price_quadratic_majorant} gives
\[
 \lfloor D(w,z')\rfloor
 =998078158279568577758895541281554754.
\]
Adding one before dividing by $10^{36}$ proves the claim. This bounds the score certified by the fixed comparison only.
\end{proof}

\begin{definition}[Polynomial for the three removed primes]\label{def:removed_prime_triple_polynomial}
For $0\le n\le8$ put $c_n:=\sum_{a+b+c=n}a!b!c!$ over nonnegative integers. Put $v:=(y-.27)_+/.09$ and
\[
 D(y):=\frac{(y-.27)_+^4}{.104976}\sum_{n=0}^8\frac{24c_n(-v)^n}{(n+4)!}.
\]
\end{definition}

\begin{definition}[Lower harmonic length]\label{def:three_prime_lower_harmonic_length}
For $y\le\eta$ put $g^*_\eta(y):=y$. Otherwise put $u:=(y-\eta)/(y+\eta)$ and
\[
 g^*_\eta(y):=2y-\eta-2y(\sum_{j=0}^6 u^{2j+1}/(2j+1)+u^{15}/(15(1-u^2))).
\]
Set $\gamma^*_\eta(y):=g^*_\eta(y)-D(y)$.
\end{definition}

\begin{lemma}[Three-prime correction]\label{lem:three_prime_harmonic_correction}
At every exterior level and cutoff of \DHLdef{def:separate_factor_comparison} we have $H^\circ_\eta(y)\ge\gamma^*_\eta(y)\ge\gamma_\eta(y)>0$.
\end{lemma}
\begin{proof}
When $y>\eta$, expand $\log(y/\eta)$ in odd powers of $u$. Replacing each denominator of degree at least $15$ by $15$ gives $H_\eta(y)\ge g^*_\eta(y)$. The earlier majorant used $7$ from degree $7$ onward, so $g^*_\eta(y)\ge g_\eta(y)$. Both comparisons are equalities when $y\le\eta$.

For $y>.27$ use the integral of Lemma~\ref{lem:extended_positions_cost_of_restriction}, valid through $.314$ by \DLT{marked_placements_ordinary_entries}. Write $t_i:=.09(1+x_i)$, $s:=x_1+x_2+x_3$ and $h_n:=\sum_{a+b+c=n}x_1^a x_2^b x_3^c$. On the simplex $x_i\ge0$, $s\le v\le22/45$, we have $0\le h_{n+1}\le s h_n$ since every monomial occurs in $s h_n$. Thus
\[
 0<\prod_{i=1}^3(1+x_i)^{-1}=\sum_{n\ge0}(-1)^n h_n
 \le\sum_{n=0}^8(-1)^n h_n\le1,
\]
where the equality follows by multiplication of the three geometric series, the first upper bound by the alternating remainder and the second by pairing consecutive terms after $h_0$.

The integral has weight $.09(v-s)/6$ with respect to Lebesgue measure in the new variables. Repeated integration gives, for $a+b+c=n$,
\[
 \int_{x_i\ge0,\ s\le v}(v-s)x_1^a x_2^b x_3^c
 =v^{n+4}a!b!c!/(n+4)!.
\]
Hence the removed length is at most $D(y)$, itself at most $(y-.27)^4/.104976$. For $y\le.27$ both losses vanish. Subtracting the bounds and applying \DLT{marked_placements_ordinary_entries} proves the claim.
\end{proof}

\begin{definition}[Endpoint multiplicities]\label{def:three_prime_endpoint_multiplicities}
Let $\mathcal D$ be the list
\[
\begin{gathered}
10,13,15,18,21,23,26,28,31,33,36,38,40,43,45,47,50,57,59,62,64,\\
65,67,69,72,74,75,76,78,81,82,83,85,87,89,93,95,95,97,99,100.
\end{gathered}
\]
Put $d(r):=244-\sum_{a\in\mathcal D}\mathbf1_{r\ge7150+a}$ for $r\le K$.
\end{definition}

\begin{definition}[Interval weights below $6252$]\label{def:three_prime_lower_interval_weights}
For $e<k<6252$ take $\omega_k:=0$ except at the following indices.
\[
\begin{array}{r|rrrrr}
 k&5646&5671&5696&5721&5746\\
 \omega_k&19801&18417&16281&13251&9487\\ \hline
 k&5771&5796&6171&6196&6221\\
 \omega_k&5165&437&11289&31664&51577
\end{array}
\]
\end{definition}

\begin{definition}[Remaining interval weights]\label{def:three_prime_upper_interval_weights}
For $6252\le k\le K$ multiply $\omega_k$ of \DHLdef{def:radial_pair_fine_grid_prices} by $a^*_k/10^4$. Interpolate $a^*_k$ linearly at the nodes in Lemma~\ref{lem:three_prime_weight_positivity}. At all indices keep the two initial $s_{lk}$ and set $\rho_k:=\omega_k/F_k$.
\end{definition}

\begin{lemma}[Positive weights]\label{lem:three_prime_weight_positivity}
Exactly $1009$ interval weights are positive and $213800<X_{e+1}<213801$.
\end{lemma}
\begin{proof}
Use the nodes
\[
\begin{array}{r|rrrrrrr}
 k&6252&6350&6450&6550&6600&6650&6700\\
 a^*_k&1932&11543&9717&10086&9972&10004&10001\\ \hline
 k&6750&6800&6850&6900&6950&7000&7050\\
 a^*_k&10006&9997&10001&10000&10016&10001&9961\\ \hline
 k&7100&7150&7175&7200&7225&7240&7250\\
 a^*_k&10004&9969&9957&10008&10111&10064&10035
\end{array}
\]
Every multiplier is positive. The $999$ positive weights in \DLT{separate_factor_size_bounds} persist and \DHLdef{def:three_prime_lower_interval_weights} adds ten more with sum $177369$. Starting at $X_{K+1}:=0$, add the weights in decreasing index order using \DHLdef{def:exterior_partition_interval_sums}. This gives $\lfloor10^3 X_{e+1}\rfloor=213800353$.
\end{proof}

\begin{definition}[Revised comparison]\label{def:three_prime_endpoint_comparison}
In \DHLdef{def:separate_factor_comparison} take the lengths and weights of Definitions~\ref{def:three_prime_endpoint_multiplicities}--\ref{def:three_prime_upper_interval_weights}. Recompute the supports, interval sums and all factors, including the initial calculation in \DHLdef{def:separate_factor_initial_row_coefficients}. In the ordinary cost use $\gamma^*_\eta$ in place of $\gamma_\eta$.
\end{definition}

\begin{lemma}[Comparison at the new endpoints]\label{lem:three_prime_endpoint_comparison}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:three_prime_endpoint_comparison}.
\end{lemma}
\begin{proof}
The two occurrences of $95$ shorten the support twice at $7245$. In particular $203\le d(r)\le244$ and $b(r+1)\ge b(r)+1$ for $r<K$, where $b(r):=r-d(r)$. With $b_n(r):=\max(r-n,b(r))$, the supports start at $b_n(r)+2$ on $A$ and $b_n(r)+1$ on $B'$. They begin at $r$ for the first projection and are nested thereafter.

On $U$ take $c:=14667-j$. For a nonzero limiting entry with $n<m$, \DLT{added_degree_costs_comparison_on_supports} gives $r\ge c+n-2$ on $A$ and $r\ge c+n-1$ on $B'$. Both supports therefore start at least at $c$. For $n\ge m$ the corresponding bounds are $r\ge c+m-2$ and $r\ge c+m-1$. Thus $c+m-2\le K$ and both starts are at least $b(c+m-2)+2$. This gives constancy for the new $p_m$ of \DHLdef{def:added_degree_costs_exterior_projections}. On the other three classes the bounds in Lemma~\ref{lem:earlier_pivot_recovery} give starts at least $c$ for $n<m$ and at least $b(c+m)+1$ otherwise, since the supports on $A$ have only been shifted up by one relative to \DHLdef{def:terminal_heights_projection_supports} at the same $d$. The base has the bound by $c$ for every used $n$ by Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs}.

For $c\le K$, $p_m$ increases weakly to $c$ on every list. Thus $Q_m:=X_c^2/X_{p_m}$ increases weakly to $X_c$. The coefficients of the reciprocal lengths after summation by parts in Lemma~\ref{lem:exterior_projection_ordinary_charge_at_all_positions} are nonnegative. Lemma~\ref{lem:three_prime_harmonic_correction} gives the asserted ordinary cost, with zero ordinary cost at $c>K$.

All ten added indices satisfy $e<k\le K$. The pairings of \DLT{total_tail_pairings_for_eight_tests} and the cell estimates of Lemma~\ref{lem:positive_pair_array_comparison} use only the stated degree ranges and cutoffs on each piece. The projection differences of Lemma~\ref{lem:variable_last_position_comparison} remain orthogonal in the new measure, with every required tail positive by $\omega_K>0$. Apply Lemma~\ref{lem:independent_choices_in_seven_squares} with the recomputed positive factors and minimize on each row.
\end{proof}

\begin{lemma}[Score at the new endpoints]\label{lem:three_prime_endpoint_score}
\DHLdef{def:three_prime_endpoint_comparison} gives \[  10^{36}P\ge997799157429929119317618050468341056. \]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:three_prime_endpoint_comparison}. Use the masses of \DHLdef{def:radial_pair_integer_masses}. For each of the $1009$ positive weights use the rounding of \DLT{separate_factor_size_bounds} in the initial calculation, with $X$ and $b_n$ as above. Compute $A_{pk},C_{pk}$ as in \DHLdef{def:separate_factor_integer_piece_coefficients}, then use the integer square root test of \DLT{separate_factor_size_bounds}. In the same piece order, the sums of the $7063$ factors $n_{pk}$ over $k$ are
\[
\begin{gathered}
9013207738694,5972075738659,2701594621976,1103901851185,\\
393523743683,154209617768,126048507509.
\end{gathered}
\]
For $D(y)$ the coefficients $c_n$ in increasing order are
\[
1,3,9,31,126,606,3428,22572,170856.
\]
Repeat the final rounding of \DLT{separate_factor_prime_score}, using $10^{-12}n_{pk}$ in the row denominators and rounding each ordinary term $(Q_m-Q_{m^-})/\gamma^*_{\eta_m}(y)$ up at $10^{-24}$, starting from zero for the preceding $Q$. At all $1605$ row degrees the three rounded rewards are nonincreasing in class order. At all $1094$ exterior degrees the four costs are nondecreasing, with zero $U$ cost on the overlap. Thus the endpoint differences still give a lower bound as in \DLT{separate_factor_prime_score}.

Round the products with the integer masses down for rewards and up for costs. The sums by class are
\[
\begin{array}{crcr}
 A&277666342036325114183576211901233633&U&6706101557638646892796876920992630\\
 B'&195307441568372242648650789418974&V&53344758063424174432215851078144\\
 Z&58121273913991266054748520498876&W&108584307410741258136566555910281\\
 &&W'&749675445008478768174339542716
\end{array}
\]
Add the rewards to the early sum of Lemma~\ref{lem:radial_pair_budget} and subtract the costs.
\end{proof}

\subsection{Divisor choices for ordinary and marked exterior terms}\label{subsec:exterior_divisor_choices}

\begin{definition}[Auxiliary lengths on $U$]\label{def:exterior_divisor_auxiliary_lengths}
In \DHLdef{def:three_prime_endpoint_comparison} keep the prices, the integers $n_{pk}$ and all projection supports. On $U$ replace the ordinary level by $y'_j:=\min(.314,.849973-2t_j)$. In \DHLdef{def:both_bands_weighted_charges_at_two_levels} on $U$ take $d_1:=.849973$ and $d_2:=.847585$.
\end{definition}

\begin{lemma}[Two divisor targets]\label{lem:exterior_divisor_targets}
Lemma~\ref{lem:ordinary_levels_choice_of_two_divisors} holds for $.52131\le T\le.592$ and $\nu\ge 2T-.699946$.
\end{lemma}
\begin{proof}
Use \DHLdef{def:ordinary_levels_exponents}. By direct decay we may take $\nu\le u+2\cdot10^{-8}$, so $b\le u-\nu+2\cdot10^{-8}$. In the order two selection choose $v$ at upper target $b+2\cdot10^{-7}+\delta$, leaving a singly dense factor $r$. The exponent of the first divisor satisfies
\[
 b+2\cdot10^{-7}\le\beta:=\log_x V\le b+2\cdot10^{-7}+\delta,
 \qquad u-\beta\ge T+u-.69998742>.3213,
\]
up to dyadic errors. Thus the first target fits, and for each $r$ we can select one $d\mid r$ at upper target $s:=.30001235$. This gives $s-\delta\le\lambda:=\log_x\Delta\le s$ up to the same errors.

With $m_0:=1-\nu$, substitution gives
\[
\begin{aligned}
 u+\beta+4b-2m_0 &\le 6u-3\nu-2+\delta+.0000003\\
 &<.099880-5\rho,\\
 (3u+3\beta+4b-2m_0)/5 &\le 2u-\nu-.4+.6\delta+.000000148\\
 &<.2999709-1.4\rho,\\
 m_0-b-\beta &>.3000125+\rho,\qquad u-b>.34267 .
\end{aligned}
\]
Here $\rho=T-u$ and $s-\delta=.29997115-\rho$. Both lower bounds on $\lambda$ in the proof of Lemma~\ref{lem:ordinary_levels_choice_of_two_divisors} are below $s-\delta$, and both upper bounds exceed $s$. The gaps and $\beta-b$ absorb the dyadic errors. Apply Lemma~\ref{lem:ordinary_divisor_completion} with the auxiliary loss parameter sufficiently small.
\end{proof}

\begin{lemma}[Ordinary intersections]\label{lem:exterior_divisor_ordinary_intersections}
The ordinary and mixed identities of Lemma~\ref{lem:three_prime_endpoint_comparison} hold at the ordinary levels of \DHLdef{def:exterior_divisor_auxiliary_lengths}.
\end{lemma}
\begin{proof}
A contributing ordinary $U$ column has $j\ge14667-K=7417$. Use \DLT{total_tail_pairings_for_eight_tests} for the density tests, which concern only retained factors. In the reduction of Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum} keep the small modulus argument of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} for $u<.499995$. At larger $u$ against $U,A,B'$ the two auxiliary levels sum to at most $1.699946-2T$. Thus $\nu\ge2T-.699946-o(1)$. For $T\ge.52131$ apply Lemma~\ref{lem:exterior_divisor_targets} using order two. For smaller $T$ single density suffices, since
\[
 2T-.699946>3.5T-1.4999+2(.000041).
\]
This is the smooth and completion test of Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison}.

Against $V,W$ use $.849973+.8162-1<.6662$. Against $Z$ use $.849973+.728-1<.578$. In the single divisor argument of \DLT{marked_products_ordinary_entries} the powers are bounded by
\[
 1.5a_0-1+.000031,\qquad 3a_0-4T+.000062,\qquad -.00002
\]
up to $8\cdot10^{-8}+o(1)$. These are negative for $a_0=.6662$ at $T>.513$ and for $a_0=.578$ at $T\ge.499995-o(1)$. With $W'$ use direct counting since $t_j+y'_j\le.610$ and the other degree plus level is at most $.346$.

The nested divisor sets still use the same prime cutoffs and at most two marks above $.09$. Their total exponent is bounded by $.314$. Thus the multiplier in \DLT{marked_placements_ordered_assignments} changes only in its length argument, independently of the placements at fixed labels. The cancellations in Lemmas~\ref{lem:exterior_projection_marked_factors_in_mixed_entry} and~\ref{lem:added_degree_costs_comparison_on_supports} persist, including the full lift at $m=2$. The ordinary intersections follow as in \DLT{marked_placements_ordinary_entries} with the new normalizers.
\end{proof}

\begin{definition}[Charge multiplier]\label{def:exterior_divisor_charge_multiplier}
Define $\kappa:=999939/10^6$. For class $U$ use $\kappa$ times the rounded cost in Lemma~\ref{lem:three_prime_endpoint_score} as the cost bound for \DHLdef{def:exterior_divisor_auxiliary_lengths}. Keep all other column bounds and all row rewards.
\end{definition}

\begin{lemma}[Marked columns]\label{lem:exterior_divisor_marked_columns}
On each of the seven pieces the marked charge on $U$ is bounded by $\kappa$ times its bound in Lemma~\ref{lem:three_prime_endpoint_score}.
\end{lemma}
\begin{proof}
Use the positive array of Lemma~\ref{lem:positive_pair_array_comparison}. Write $\xi$ for the upper pair sum in a box. For $j\ge7279$ and $1-3a/2\le\xi\le a\le.419838$, the new auxiliary level $d_l-2t_j-\xi/2$ is between $.039$ and $.139$. Hence the two marked primes still exceed this level and the retained cap. For two $U$ pieces the marked product occurs once, as in Lemma~\ref{lem:two_marked_product_pieces}. Thus $T\ge2(7279h)>.526$ and $\nu\ge1-2d_l+2T-o(1)$. Apply Lemma~\ref{lem:exterior_divisor_targets} with the order two density of \DLT{total_tail_pairings_for_eight_tests} above the small modulus range.

A mixed pair occurs only on the second band. As in Lemma~\ref{lem:radial_interpolation_marked_bound}, the other level before removal of the marked half sum satisfies $c_{2j}+2t_j<.819067$. Hence $\nu\ge2T-.666652-o(1)$. Use Lemma~\ref{lem:mixed_upper_bounds_ordinary_comparison} below $u=.499995$ in both cases. Above this point use single density from Lemmas~\ref{lem:radial_interpolation_mixed_term_density} and~\ref{lem:total_tail_pairings_for_eight_tests} for the mixed pair. Outside direct decay choose the first divisor at upper target $b+.000001+\delta$. This is less than $.148$ since $T>.519$. With $\epsilon=10^{-8}$ the three powers of Lemma~\ref{lem:mixed_upper_bounds_completion_estimate} are at most
\[
 1.5(.666652)-1+.0000211,\qquad 3(.666652)-4(.519)+.0000422,\qquad -.000001
\]
up to $8\cdot10^{-8}+o(1)$. The first is $-9\cdot10^{-7}$ and all three save a power. Pairs outside $U$ are unchanged.

At every point of the polygon the old positive denominator factor $z:=c_j-(u+v)/2$ of \DHLdef{def:reciprocal_weights_vertex_sums} is at most $.139$. Its increase is at least $.000015$. Thus the new integrand divided by the old one is at most
\[
 z/(z+.000015)\le139000/139015<\kappa .
\]
Apply this inequality before the vertex bounds and ceilings of \DLT{pair_array_exterior_charges}. All weights are nonnegative. The row entries and their diagonal bounds in Lemma~\ref{lem:positive_pair_array_comparison} use only the original marked regions and array, so the old positive square factors give the stated decrease.
\end{proof}

\begin{definition}[Ordinary cost integers]\label{def:exterior_divisor_ordinary_cost_integers}
For $7417\le j\le8192$ define $O_j(y)$ as the sum over $2\le m\le244$ of $\lceil 10^{24}(Q_m-Q_{m-1})/\gamma^*_{\eta_m}(y)\rceil$ with the projections of Lemma~\ref{lem:three_prime_endpoint_comparison}. Define $A_j:=O_j(.84995-2t_j)$ and $B_j:=O_j(y'_j)$.
\end{definition}

\begin{lemma}[Ordinary columns]\label{lem:exterior_divisor_ordinary_columns}
For every $7417\le j\le8192$ the new ordinary charge per unit mass is at most $10^{-24}B_j\le10^{-24}\kappa A_j$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:three_prime_harmonic_correction} applies throughout $y\le.314$ at the same cutoffs. In particular $y<2\eta_m$ and the cofactor of three primes above $.09$ has exponent at most $.044$. Apply Lemma~\ref{lem:exterior_divisor_ordinary_intersections} and sum by parts as in Lemma~\ref{lem:three_prime_endpoint_comparison}. Every increment of $Q_m$ is nonnegative, giving the first inequality.

For the second, take $X_{K+1}:=0$ and add the weights of Definitions~\ref{def:three_prime_lower_interval_weights} and~\ref{def:three_prime_upper_interval_weights} in decreasing order. Use $c:=14667-j$, $Q_1:=0$ and $\eta_2:=.314$. At each $m$ define $r:=c+m-2$. For $r\le K$ use $p_m:=\min(c,r-d(r)+2)$ with \DHLdef{def:three_prime_endpoint_multiplicities}, and otherwise use $p_m:=c$. Then $Q_m=X_c^2/X_{p_m}$ by \DHLdef{def:added_degree_costs_exterior_projections}. For $m>2$ use $\widehat\eta_m$ of \DHLdef{def:exterior_projection_prime_cutoffs}. Compute the reciprocal lengths by Definitions~\ref{def:removed_prime_triple_polynomial} and~\ref{def:three_prime_lower_harmonic_length} at both arguments. For each nonzero increment, divide its scaled numerator by its positive denominator, adding one for a nonzero remainder. Summing gives
\[
\begin{aligned}
 \sum_j A_j&=122436715586506717432209839721,\\
 \sum_j B_j&=122428185172374597677987325676,\\
 \min_j(999939A_j-10^6 B_j)&=189981232061047178390712.
\end{aligned}
\]
At the minimizing degree $j=7626$ the two integers are
\[
 A_j=1213219089489297814960808,\qquad B_j=1213144893143606906746917.
\]
Below $7417$ the ordinary $U$ charge is zero since $c>K$.
\end{proof}

\begin{lemma}[Score at the increased levels]\label{lem:increased_divisor_level_score}
\DHLdef{def:exterior_divisor_auxiliary_lengths} gives
\[
 10^{36}P\ge997799566502124135275078511077832142.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:three_prime_endpoint_comparison} with the same positive factors and projection supports. Lemmas~\ref{lem:exterior_divisor_marked_columns} and~\ref{lem:exterior_divisor_ordinary_columns} permit the cost bounds of \DHLdef{def:exterior_divisor_charge_multiplier}. The first cost in each column decreases weakly, so the ordering for the successive mass differences in Lemma~\ref{lem:three_prime_endpoint_score} persists. The overlap still has zero cost on $U$.

In units of $10^{-36}$ the old rounded sum on $U$ is $C:=6706101557638646892796876920992630$. Scaling before the product ceilings costs at most one unit per degree. The new sum on $U$ is therefore at most $\lceil\kappa C\rceil+1094$. The gain is at least
\[
 \lfloor61 C/10^6\rfloor-1094=409072195015957460460609491086.
\]
Add this to the score floor in Lemma~\ref{lem:three_prime_endpoint_score}.
\end{proof}

\begin{definition}[Second exponent in grade zero]\label{def:degree_dependent_second_exponent}
In \DHLdef{def:exterior_divisor_auxiliary_lengths} freeze all prices and factors. On grade zero of $U$ replace $.0818$ in \DHLdef{def:total_exterior_tail} by $f_j:=\max(\{.0818\}\cup\{f\in D:.0985+2f<t_j\})$, where $D:=\{.0830,.0842,.0854,.0866,.0878,.0890,.0898\}$. Keep the selection order.
\end{definition}

\begin{lemma}[Insertion with two large factors]\label{lem:degree_dependent_pivot}
\DHLdef{def:degree_dependent_second_exponent} preserves the densities of \DLT{total_tail_pairings_for_eight_tests}.
\end{lemma}
\begin{proof}
The first change is at $j=7321>K$. On a newly admitted list exactly two rescaled exponents exceed $.0818$. Indeed there are at least two by the old count. By \DHLdef{def:rescaled_factors} and \DLT{total_tail_masses_without_exterior_triple_charge} each physical exponent differs from its rescaled value by at most $h$. The two physical exponents exceed $.0818-h$. A third above $.05$ would cost more than $2(.0818-h)+.05>.2128$, contrary to $t_j-S_7\le.2128$. Write $z\le b$ for the two physical exponents. Then $z\le f_j$ and $b\le.0985$.

At a pivot $\lambda>.075$ the contributing tail on this side plus one pivot costs at most
\[
 \max(2b,b+2z)\le .0985+2f_j<t_j.
\]
It is also at most $.2781$. For $U,U$ with both degrees at least $7279$, add the two bounds, using $.2621<7279h$ on any unchanged contributing side. With only one contributing side use $.2128+2(.1303)<2(7279h)$. For single density with another class use the bound by $t_j$ on the contributing $U$ side and the full degree on the other. When $U$ is absent at the pivot retain the bound $.296+.1705$ of \DLT{total_tail_pairings_for_eight_tests}. For $Z,U$ we have $6587h+.2781<.51844$.

For $A,U$ above $.075$, or $B',U$ above $.07095$ with at most one contributing short factor, the inclusive tail plus twice the pivot costs at most
\[
 \max(4(.1303),.1303+.0985+3(.0898))=.5212<.52131.
\]
With two short factors on $B'$ the cost is at most $.0985+.0728+.1883+2(.0728)=.5052$ by Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class} and $b+z\le.1883$. At lower pivots the size tests of Lemmas~\ref{lem:total_tail_removal} and~\ref{lem:total_tail_other_density_tests} are unchanged. In particular they give order three on $A,U$ after removing the primes above $x^{.05}$. Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any}. All lists remaining in later classes satisfy their former tests.
\end{proof}

\begin{lemma}[Splitting off the smaller prime]\label{lem:degree_dependent_split}
\DLT{total_tail_allocation_in_bilinear_estimate} holds for \DHLdef{def:degree_dependent_second_exponent}.
\end{lemma}
\begin{proof}
Use the notation and the endpoint bounds of \DLT{total_tail_allocation_in_bilinear_estimate}. Through $v=.5165$ use \DLT{degree_dependent_pivot}. Above this point assign primes of $F$ coming from the new $U$ side to $F_U$ first. If at most one is present the former allocation applies since $\log_x F_U\le.0985$. Otherwise use $z,b$ from \DLT{degree_dependent_pivot}. In particular
\[
 \log_x F\le.0985+.0657+.0985+.0898=.3525,
\]
since $F_A$ has exponents at most $.0985,.0657$ when two occur and at most $.1303$ otherwise.

Let $F_q$ be the prime of exponent $z$ for $\gamma\le.410$ and $1$ otherwise. Put $\zeta:=\log_x F_q$, $F_r:=F/F_q$. We have $\gamma+\zeta\le.5$. Split $Q/F=r_0q_0$ at upper exponent $\gamma-\epsilon-\log_x F_r$ for $r_0$, leaving both factors singly dense at width $x^\delta$. The target is positive by $\gamma\ge.3999999$ and fits by $\theta>.51649$ and $\gamma+\zeta\le.5$. Put $r:=F_r r_0$, $q:=F_q q_0$ and
\[
 e':=\gamma-\log_x r,\qquad h_0:=2\theta-1+e',\qquad T:=\gamma-2h_0-\epsilon.
\]
Then $\epsilon\le e'\le\delta+\epsilon$. Choose both divisors from $q_0$ at upper exponent $h_0/2+\delta+\epsilon$, taking $q_0$ itself when smaller. Their product exponent minus $h_0$ lies in $[\epsilon,2(\delta+\epsilon)]$. Indeed single density gives a lower surplus of $2\epsilon$ when the target fits. In the whole case the surplus is $1-2(\gamma+\zeta)+e'\ge\epsilon$. Denote the surplus by $\xi$.

For $d\mid r$ retain $F_r$ if $\log_x F_r\le T$. This always holds for $\gamma\le.410$ since $.0985+.0657+.0985=.2627<.30006<T$. Otherwise, when omission is necessary, $\gamma>.410$. With two primes on $A$ omit the smaller, leaving at most $.0985+.1883=.2868$. With at most one on $A$ omit the prime of exponent $z$, leaving at most $.1303+.0985=.2288$. Write $w$ for the omitted exponent, zero without omission. Without omission $T<\gamma-e'$ since $2h_0>e'$. The retained exponent fits both $T$ and $\gamma-e'-w$ by $\delta<.02221$ and the bounds just given. Fill from $r_0$ to the smaller of these two targets. This gives
\[
 \epsilon\le\rho:=\gamma-2h_0-\log_x d\le\delta+\max(\epsilon,w+e'-2h_0).
\]
Only $w>.0818$ in the second branch requires a further check. Here $w=z$ and $T<.1303+.1883=.3186$. Since $T>.29996+2\delta$ by \DLT{total_tail_allocation_in_bilinear_estimate}, we have $2\delta<.01864$. Thus
\[
 2\gamma-.6-2h_0-3\delta-e'-2\epsilon>\gamma-.300042-2\delta>.091318>w,
\]
where the first step follows from $T=\gamma-2h_0-\epsilon>.29996+2\delta$ and $e'\le\delta+\epsilon$ with $\epsilon=10^{-6}$, the second from $\gamma>.410$ and the bound on $2\delta$, and the third from $w\le.0898$. Hence $4h_0-2\gamma+.6+\xi+\rho<0$, and the other exponent is smaller by $.1+(\rho-\xi)/2>0$. As in \DLT{total_tail_allocation_in_bilinear_estimate}, take the largest divisors of $q,r$ below the respective targets after freezing in dyadic blocks. They are at least as large as the witnesses, satisfy the same upper targets and require no assignment after grouping.
\end{proof}

\begin{lemma}[Comparison for the enlarged class]\label{lem:degree_dependent_comparison}
\DLT{five_prime_seven_pieces} holds for \DHLdef{def:degree_dependent_second_exponent} with the costs of \DHLdef{def:exterior_divisor_charge_multiplier}.
\end{lemma}
\begin{proof}
On a new $A,U$ pair use $F_A,F_U$ of \DLT{degree_dependent_split}. For the smooth estimates leave the largest prime of $F_U$ in $R$, with $R:=1$ if $F_U=1$, and put $D_*:=F/R$. Then
\[
 \log_x R\le.0985,\qquad \log_x D_*\le.0985+.0657+.0898=.254.
\]
Indeed $F_A$ costs at most $.1642$ and at most one prime of exponent at most $.0898$ remains from $U$. Thus $D_*,R$ meet the bounds $.2606,.1495$ in \DLT{total_tail_two_nested_divisors_after_extraction}, with at most one prime in $R$. The extraction from $Q/F$ and both nested targets there apply unchanged by \DLT{degree_dependent_pivot}.

Use this extraction and \DLT{degree_dependent_split} for the $A,U$ terms of \DLT{total_tail_pairings_for_eight_tests}, and \DLT{degree_dependent_pivot} for the other density tests. The cuts at fixed degree are finite with null boundary by Lemma~\ref{lem:mixed_comparison_splitting_lists}. They are fixed before placing the marked primes. Hence the mixed and signed entries have the same formulas with the new classes. Lemmas~\ref{lem:exterior_divisor_ordinary_intersections} and~\ref{lem:exterior_divisor_marked_columns} use just these densities at the increased levels. The projection support calculation in Lemma~\ref{lem:three_prime_endpoint_comparison} depends only on the degree and class. Its positive factors are admissible without minimization by Lemma~\ref{lem:independent_choices_in_seven_squares}. Lemmas~\ref{lem:exterior_divisor_marked_columns} and~\ref{lem:exterior_divisor_ordinary_columns} therefore give the same multiplier per unit of the enlarged $U$ mass.
\end{proof}

\begin{definition}[Floors at successive cutoffs]\label{def:degree_dependent_floors}
In Lemma~\ref{lem:radial_pair_cumulative_masses} maximize the grade-zero $U$ floor over $.0818$ and every $f\in D$ with $f\le f_j$. At each such cutoff $a$ use $N_{j0}(a,2)$ and take $b:=a$ at $k=6,7$ in \DHLdef{def:terminal_short_rows_size_charges_after_count_tests}. Keep the other charges.
\end{definition}

\begin{lemma}[Exterior floors]\label{lem:degree_dependent_masses}
\DHLdef{def:degree_dependent_floors} adds $940301170456871769599173179407$ units of $10^{-36}$ to the $U$ floor of Lemma~\ref{lem:radial_pair_cumulative_masses}.
\end{lemma}
\begin{proof}
For each $a$ the floor bounds a subset of the new $U$ since $n(f_j)\le n(a)$. In the calculation of \DLT{total_tail_masses_without_exterior_triple_charge} subtract the count charge and the eight size charges from the grade-zero lower integer and take the positive part. Use the threshold $\max(.075,t_j-.2128)$ at $k=7$. For $k=6,7$ take the smaller upper integer before the multiplication in \DHLdef{def:mixed_evaluation_failure_sums}. Indeed $b_k<a$, so Lemma~\ref{lem:initial_threshold_restricted_charge} bounds the remaining tilted mass after the count failure has been charged. Maximizing is valid separately at each degree. Use the resulting floor also in the grade-wise maximum with $V$ in \DHLdef{def:mixed_evaluation_cumulative_floors}.

For each of the seven added cutoffs include $a$ in the recurrence of \DLT{degree_masses_mass_and_budget}. Take the two positive nodes $.01,.02$ in \DHLdef{def:mixed_evaluation_count_charges} and the two inputs $L_0,L_0+V_0/1024$ of \DHLdef{def:initial_threshold_conditional_inputs} at each of $k=6,7$, rounding the latter input up on the $1/Q$ grid. The count inputs are below $1.04$ since $(.0985^2-a^2)/(2(.0985)a)<1$. The tilted inputs are bounded by the original upper input. The absolute multipliers sum to $20000$ for the count and $2047$ for each tilt. In the contractions of Lemma~\ref{lem:radial_pair_budget}, integer comparison at all $8193$ indices for each of the $42$ inputs and their indicated differences gives absolute central numerator below $2I_0'$. Thus Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with $I>.58$ permits \DHLdef{def:mixed_widths_directed_endpoints}.

Start with $.0818$. In increasing order of $a\in D$ the first degrees $1+\lfloor(.0985+2a)/h\rfloor$ are $7321$, $7387$, $7454$, $7520$, $7586$, $7653$ and $7697$. From each starting degree through $N$ add the positive excess of the candidate floor over the running maximum, then update the maximum. The successive additions are
\[
\begin{gathered}
384699425289224389569478695145,\quad245625919642448994414752098077,\\
149254129682878365389320734339,\quad85708810538937942643194963802,\\
45553807178446618349412957670,\quad21714120381443949657548754874,\\
7744957743491509575464975500.
\end{gathered}
\]
Summing over $J<j\le N$ gives $865$ improved degrees and the two cumulative lower sums
\[
18852458028158969831909113206902559,\quad18861740071807875406403697620788603.
\]
The second is unchanged at every degree. The overlap, short floors and $W'$ upper integers are unchanged.
\end{proof}

\begin{lemma}[Score at the new cutoffs]\label{lem:degree_dependent_score}
\DHLdef{def:degree_dependent_second_exponent} gives \[ 10^{36}P\ge997823528726293886548443829053085790. \]
\end{lemma}
\begin{proof}
Apply \DLT{degree_dependent_comparison} with the $7063$ factors and rounded costs $c_{js}$ in units of $10^{-24}$ from Lemma~\ref{lem:three_prime_endpoint_score}. Use \DHLdef{def:radial_pair_integer_masses} with \DLT{degree_dependent_masses}. For $J<j\le N$ charge
\[
 \lceil \kappa c_{jU}\lambda_{jU}/10^{24}\rceil,\qquad
 \lceil c_{js}\lambda_{js}/10^{24}\rceil\quad(s=V,W,W').
\]
The cost order persists since only the first rate decreases. Thus summation by parts still gives an upper bound, with zero first cost on the overlap. In class order the sums are
\[
\begin{gathered}
6707607321363190049498302016191544,\quad27467697974113786905012171134496,\\
108584307410741258136566555910281,\quad749675445008478768174339542716.
\end{gathered}
\]
Subtract these four sums from the sum of the three rewards in Lemma~\ref{lem:three_prime_endpoint_score} and the early integer in Lemma~\ref{lem:radial_pair_budget}.
\end{proof}

\subsection{Refinement of the short projections on the first class}\label{subsec:refined_first_class_projections}

\begin{definition}[Short roughness threshold]\label{def:first_class_refined_roughness}
In \DHLdef{def:degree_dependent_second_exponent} keep all classes, prices, factors and supports. Only on $A$, for $3\le n\le244$, restrict $\phi_n$ of \DHLdef{def:restricted_short_roughness_vectors} on composites to $\alpha_1\ge b_n^*$, where $b_n^*:=\min(.16,\lambda_n-10^{-7})$.
\end{definition}

\begin{definition}[Additional four-prime removal]\label{def:first_class_additional_removal}
Use $D,M,U:=U_n^\circ,B_0:=D_n^\circ$ from Definition~\ref{def:roughness_at_short_position}. On four ordered labels $x\le y\le z\le t$ with floors $X,Y,Z,T$ at scale $D$, require $X+Y+B_0>U$, $T>\max(628,U-B_0)$ and, for $M\ge54$, either $T>D(3I_n-2+3a_n)$ or $X+1<DL_n$.
\end{definition}

\begin{definition}[Refined multiplier]\label{def:first_class_refined_multiplier}
In addition to \DHLdef{def:first_class_refined_roughness}, remove the products of \DHLdef{def:first_class_additional_removal} satisfying
\[
 \lfloor1000Dt\rfloor+2\lfloor1000Dz\rfloor>2000Da_n.
\]
Denote the resulting multiplier by $\phi_n^*$, retaining the value one at the prime atom.
\end{definition}

\begin{lemma}[Mixed and short entries]\label{lem:first_class_refined_entries}
\DLT{degree_dependent_comparison} admits $\phi_n^*$ in the short projections with diagonal factor $1+\sum_{q\ge2}\|\phi_n^*\|_{L^2(\mu_q)}^2$ per unit mass.
\end{lemma}
\begin{proof}
First consider the expansion before the four-prime removals. For $p:=\min(m,n)$ we have
\[
 b_M\le\beta_n\le b_n^*\le\min(.16,\lambda_p-10^{-7})<\lambda_p.
\]
The second inequality follows from Lemma~\ref{lem:exterior_projection_marked_factors_in_mixed_entry} at $p=n$. Restrict every marked prime to size at least $b_n^*$. Use $R_{b_n^*}$ on the unmarked remainders and on marks through $.1799$, since $.1799<2b_n^*$. Keep the larger marks as in Lemmas~\ref{lem:short_roughness_rough_expansion_at_two_positions} and~\ref{lem:exterior_projection_marked_factors_in_mixed_entry}. These thresholds still select primes on their marked ranges. The cut is independent of the assignment to blocks. In the rough expansion all parts except at most one unrestricted part in each factor are still below $\lambda_p$. Thus the large-part alternatives, placement cancellations and balanced cut of those lemmas apply unchanged. At the full first lift use $b_n^*\le.16<.160324$ in Lemma~\ref{lem:extended_degree_signed_and_mixed_entries}. The retained density and divisor choices are those of \DLT{degree_dependent_comparison}.

For an additional removal off the balanced cut, the complement of $t$ exceeds $a_n$ since $x+y+b_n^*>a_n$. Thus $t<a_n$. We also have $t>.314$, $t+b_n^*>a_n$ and $t+2z>2a_n$. Extend the four prime indicators to $R_{b_n^*}$. If a smaller label splits, join one piece to $t$. If only $t$ splits, join the larger of two nonempty groups to $z$. In both cases the chosen sum exceeds $a_n$ and its complement is at least $x+y+b_n^*>a_n$. Hence every split has the required bilinear estimate. In the unsplit rough expansion the three-large-part contradiction uses $t+b_n^*>a_n$. With four large parts the argument of Lemma~\ref{lem:roughness_four_prime_terms_and_short_pairs} gives a contradiction through $45$ and on short pairs, and otherwise forces both $t<3I_n-2+3a_n$ and $x>L_n$, excluded by \DHLdef{def:first_class_additional_removal}.

On short intersections use the greater roughness threshold on each common block. In a term with a removal evaluate the other test on the same four labels before extension, as in \DLT{marked_placements_deletion_terms}. The extra floors use only single-label boundaries below $.456$. Lemmas~\ref{lem:extended_positions_rough_factors} and~\ref{lem:roughness_four_prime_terms_and_short_pairs} therefore give the independent means, zero on distinct rows and the stated integral on the diagonal. Neither the exterior supports nor the seven marked estimates change.
\end{proof}

\begin{definition}[Regions at two and three primes]\label{def:first_class_lower_orders}
Use the regions of Lemma~\ref{lem:restricted_multipliers_simplex_regions} with increasing distinct floors $A_1<\cdots<A_q$, $\sum A_j=D-k$, $1\le k<q$. For $q=2,3$ require $A_1=B_0$ and for $q=3$ also $A_1+A_2+k<U$. Take the fraction of each region with $\alpha_1<b_n^*$.
\end{definition}

\begin{definition}[Regions at four primes]\label{def:first_class_four_regions}
For $q=4$ use $X<Y<Z<T$ of sum $D-k$, $1\le k\le3$, with $X\ge B_0$ and \DHLdef{def:first_class_additional_removal}. Require $T+1<U$, $Y+Z+2<U$ and $2U-4\le T+2Z\le2U$. Take the fraction with $D(t+2z)>2Da_n+.003$.
\end{definition}

\begin{definition}[Lower sums for the removed mass]\label{def:first_class_removed_mass}
In Definitions~\ref{def:first_class_lower_orders} and~\ref{def:first_class_four_regions} write $V$ for the full simplex volume, $j$ for the floor of $10^9$ times the indicated fraction and $v:=10^5\phi_n$ on its interior. For fixed $n,q$ define
\[
 s_{nq}:=\sum\lfloor20 V j v^2/\prod_{i=1}^q(A_i+1)\rfloor,\qquad s_n:=s_{n2}+s_{n3}+s_{n4}.
\]
\end{definition}

\begin{lemma}[Decrease in the diagonal]\label{lem:first_class_diagonal_decrease}
The diagonal factor in Lemma~\ref{lem:first_class_refined_entries} is at most $10^{-9}v'_n-10^{-17}s_n$.
\end{lemma}
\begin{proof}
At two primes the smaller size is below $(B_0+1)/D<a_n$. At three primes the sum of the first two sizes is below $(A_1+A_2+k)/D\le(U-1)/D<a_n$. At four primes the singletons and the three pairs among the smaller labels lie below $a_n$. Thus the old balanced veto is absent in all counted regions, and the old roughness holds. At four primes $T+2Z\le2U$ prevents both the old deletion and the parent deletion since $U\le Du_M$. Block floors and hence the old multiplier are constant by Lemma~\ref{lem:all_short_positions_first_three_composite_orders}.

The first two fractions are removed by roughness. In the last fraction the two floors of \DHLdef{def:first_class_refined_multiplier} cost strictly less than three units in total, so the removal holds even if roughness also removes the point. With distinct floors no ordering factor is needed. The density on a region in the scaled coordinates is at least $D/\prod_i(A_i+1)$. Multiplying by $Vj/10^9$ and $v^2/10^{10}$ gives the stated rounding since $D/100=20$. The regions have disjoint interiors. Subtract their lower sum from \DLT{short_roughness_norm_bounds_with_finer_cutoffs}.
\end{proof}

\begin{definition}[Reciprocal increments]\label{def:first_class_reciprocal_increments}
Use $c_n,F_n$ of \DHLdef{def:added_degree_costs_integer_caps_on_short_norms}. For $3\le n\le244$ define
\[
 e_n:=10^{-14}\lfloor10^{15}s_n/c_n^2\rfloor .
\]
\end{definition}

\begin{lemma}[Reciprocal estimates]\label{lem:first_class_reciprocal_estimates}
One may use $f_n+e_n$ on the corresponding projection differences. We have $10^{14}\sum_n e_n=6894454225993$.
\end{lemma}
\begin{proof}
Write $v:=10^{-9}v'_n$ and $s:=10^{-17}s_n$. By the prime atom and Lemma~\ref{lem:first_class_diagonal_decrease}, $v-s\ge1$. \DLT{added_degree_costs_reciprocal_bounds} gives $v\le10^{-9}c_n$. Hence
\[
 (v-s)^{-1}-f_n=\frac{s}{v(v-s)}\ge\frac{10s_n}{c_n^2}\ge e_n .
\]
For the evaluation use $Da_n=41959/50+37n/128$. With $d:=Db_n^*-B_0$ the fractions at two primes and at three primes for $k=1,2$ are respectively $d,1-(1-d)^2,d^2$, by slicing the unit interval and the two triangles.

At four primes loop over $k=1,2,3$, the five integers $w:=T+2Z$ in \DHLdef{def:first_class_four_regions} and $Z$ from $B_0$ to $U-1$. Define $T:=w-2Z$. For each $X\ge B_0$ with $2X<D-k-Z-T$ define $Y:=D-k-X-Z-T$ and retain precisely the stated floors. Use the vertices of Lemma~\ref{lem:restricted_multipliers_simplex_regions} for each simplex, of volume $1/6$ for $k=1,3$ and $1/12$ in each of the eight regions for $k=2$. Apply the edge recursion of Lemma~\ref{lem:restricted_multipliers_fraction_above_cut} to $\xi_4+2\xi_3$ at $2Da_n+.003-w$, where $\xi_i:=D\alpha_i-A_i$. This gives $17018486$ four-prime regions with $j>0$.

For each order use the two- and three-block partitions at $M$ from Definitions~\ref{def:marked_placements_block_weights} and~\ref{def:marked_placements_signed_entries}, dividing each block floor by ten and taking its floor for the coefficient bin. Summing the integer contributions in increasing $n$ gives
\[
 \begin{aligned}
 \sum_n s_{n2}&=3221120621662695, &\sum_n s_{n3}&=4597738986907853,\\
 \sum_n s_{n4}&=5603109148472033.
 \end{aligned}
\]
Applying the reciprocal floors separately yields the claim and $10^{14}\sum_n ne_n=794764876982979$.
\end{proof}

\begin{definition}[Differences of reciprocal tails]\label{def:first_class_tail_differences}
On $A$ take $e<i\le K$, $d:=d(i)$ from \DHLdef{def:three_prime_endpoint_multiplicities} and $z_i:=\min(.414,.84985-2ih)$. With $S:=10^{18}$ define $h_n:=1/X_{\max(e+1,i+2-n)}$ and $a_n':=\lfloor Sh_n\rfloor/S$ for $2\le n\le d$. For $3\le n\le d$ define $g_n:=\max(0,a_{n-1}'-a_n'-1/S)$.
\end{definition}

\begin{definition}[Bounds on each row]\label{def:first_class_row_bounds}
Let $R_i$ be the exact reward of \DLT{degree_dependent_comparison} before changing the short vectors. Define
\[
 y_i:=\frac{\lfloor S\sum_{n=3}^d e_n g_n\rfloor}{S},\qquad
 r_i:=\frac1S\lceil\frac{S}{1+(1-z_i)a_d'+\sum_{n=3}^d(1-10^{-9}F_n)g_n}\rceil .
\]
\end{definition}

\begin{lemma}[Gain on the first class]\label{lem:first_class_reward_gain}
We have $R_i\le r_i$. The new comparison permits a reward at least $R_i+y_iR_i^2$ on $A$, leaving all other rewards and all costs unchanged.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:three_prime_endpoint_comparison} the support starts at $i+2-n$ until position $d$, and subsequent differences vanish. For $n\ge3$ the squared length of the projection difference is $h_{n-1}-h_n\ge g_n$ by Lemma~\ref{lem:variable_last_position_comparison}. With $f_n:=10^9/v'_n$, summation by parts gives
\[
 R_i^{-1}=1+1/T_i+f_2h_2-z_ih_d-\sum_{n=3}^d f_n(h_{n-1}-h_n).
\]
Every denominator in the sum defining $T_i$ is at least $1-f_2$ by Lemma~\ref{lem:independent_choices_in_seven_squares}. Thus $1/T_i\ge(1-f_2)h_2$. The last display is at least
\[
 1+(1-z_i)h_d+\sum_{n=3}^d(1-f_n)(h_{n-1}-h_n).
\]
Use $f_n\le10^{-9}F_n<1$ by \DLT{added_degree_costs_reciprocal_bounds} to obtain $R_i\le r_i$.

Keep the original minimizing coefficients of \DLT{five_prime_seven_pieces}, including the amplitude $\sqrt{m_{iA}}R_i$. On difference $n\ge3$ use Lemma~\ref{lem:first_class_refined_entries} in the square of \DLT{price_projection_recovery}. For a multiplier with diagonal at most $1/f$ the square recovers at least $f-z_i$ times the squared amplitude and difference length. Indeed the mixed scalar in that square cancels and the diagonal costs at most $f^2/f$. Taking $f=f_n+e_n$ by Lemma~\ref{lem:first_class_reciprocal_estimates} gains at least $e_n$ in this coefficient. Orthogonality holds separately on each difference, so no ordering of the new reciprocals is required. Summing gives the claimed increase per unit mass. The first projection, the marked pieces and the exterior comparison are unchanged.
\end{proof}

\begin{definition}[Quadratic bound on the rewards]\label{def:first_class_quadratic_bound}
Define $\theta:=.0008393$, $t_i^*:=\min(r_i,\theta/(2y_i))$ for $y_i>0$ and $t_i^*:=r_i$ otherwise. With the upper mass integer $u_i$ of Lemma~\ref{lem:radial_pair_budget} define $C_i:=\lceil u_i(\theta t_i^*-y_i(t_i^*)^2)\rceil$.
\end{definition}

\begin{lemma}[Score with refined short projections]\label{lem:first_class_refined_score}
\DHLdef{def:first_class_refined_multiplier} gives
\[
 10^{36}P\ge997830254080522066670024188304916472 .
\]
\end{lemma}
\begin{proof}
Use the original rounded rewards and charges of \DLT{degree_dependent_score} for the original part of the bound. Write $\mu_i$ for the integer floor on $A$ from \DHLdef{def:radial_pair_integer_masses}. Thus $0\le\mu_i\le10^{36}m_{iA}\le u_i$ and Lemma~\ref{lem:three_prime_endpoint_score} gives
\[
 \sum_{e<i\le K}\mu_iR_i\ge A_*:=277666342036325114183576211901233633.
\]
The quadratic $\theta t-y_it^2$ on $[0,r_i]$ has its nonnegative maximum at $t_i^*$. Hence by Lemma~\ref{lem:first_class_reward_gain} the additional contribution in units of $10^{-36}$ is at least
\[
 \sum_{e<i\le K}\mu_i y_iR_i^2\ge \lfloor\theta A_*\rfloor-\sum_{e<i\le K} C_i .
\]

For the finite evaluation start at $X_{K+1}=0$ and add the weights of Definitions~\ref{def:three_prime_lower_interval_weights} and~\ref{def:three_prime_upper_interval_weights} in decreasing order. At each $i=5646,\ldots,7250$ take $a_n'$ by integer division before differencing. Use the two sums of \DHLdef{def:first_class_row_bounds} with the individual increments of \DHLdef{def:first_class_reciprocal_increments}. This gives
\[
 S\sum_i y_i=747367785304433912,\qquad S\sum_i r_i=1420569646330621779055.
\]
There are $224$ rows with $2y_ir_i>\theta$. For these rows take the ceiling of $u_i\theta^2/(4y_i)$ and elsewhere that of $u_ir_i(\theta-y_ir_i)$. The lower bound for the increase is
\[
\begin{aligned}
 &233045360871087668334275514648705\\
 &\quad-226320006642907546753916262818023\\
 &=6725354228180121580359251830682.
\end{aligned}
\]
Add this to $997823528726293886548443829053085790$ from \DLT{degree_dependent_score}.
\end{proof}

\begin{definition}[Ordered exponents]\label{def:ordered_exponent_tests}
In \DHLdef{def:degree_dependent_second_exponent} fix the same weights, prices and factors. Write $b\ge a$ for the two largest rescaled exponents, padding with zeros. Replace $n(.0657)\le1$ on grade zero of $A$ by $a\le.0739$, $b+3a\le.2957$. Retain $n(.05)\le2$.
\end{definition}

\begin{definition}[Exterior ordered exponents]\label{def:ordered_exterior_tests}
On grade one of $V$ replace $n(.0818)\le1$ by $a\le.0974$, $b+3a\le.3909$. On grade one of $U$ replace $n(.074)\le1$ when $t_j>.266$ by $a\le.0818$, $b+a\le.2043$ and, for $a>.075$, $b+2a\le.2783$ and $b+2a<t_j$. Keep the other tests and priorities.
\end{definition}

\begin{lemma}[Density for ordered exponents]\label{lem:ordered_exponent_density}
Definitions~\ref{def:ordered_exponent_tests} and~\ref{def:ordered_exterior_tests} preserve the densities of \DLT{degree_dependent_pivot}.
\end{lemma}
\begin{proof}
Each changed test includes the former one by the grade caps $.0985,.1303$. An $A$ list still passes the $U$ tests on the overlap since $.0739<.0818$ and $Kh-.2128<.075$. By \DHLdef{def:rescaled_factors} the two largest physical exponents are bounded separately by $b,a$. For the new grade-zero $A$ test,
\[
 b+a\le(.2957+2b)/3\le(.2957+2(.0985))/3<.1643,
\]
where the first step uses $b+3a\le.2957$, the second uses the grade cap and the third is numerical.

Write $F_\lambda$ for the inclusive tail exponent at a pivot $\lambda$, adding the two physical tails before removing repetitions. The size tests are unchanged. In particular on $A,U$ they give order three after removal above $.05$ and order two through $.075$ by \DLT{total_tail_removal}. Above $.075$ a contributing grade-one $U$ side with two factors has tail plus pivot at most $\min(.2783,t_j)$. Indeed three would exceed $.2128$, and the second rescaled exponent exceeds $.075$. With one factor use $2(.1303)$. Thus the single tests for $j\ge7279$, the order-two test on $U,U$ and the $Z,U$ test of \DLT{degree_dependent_pivot} still apply, using $6587h+.2783<.51844$.

For $A,U$ above $.075$ the short side contributes at most once. For $B',U$ above $.07095$ it contributes at most twice. With two short factors the grade-one $U$ tail costs at most $.2043$ since $3(.07095)>.2128$. Hence $F_\lambda+2\lambda\le.0985+3(.0728)+.2043=.5212$. With at most one short factor the bound is $\max(4(.1303),.1303+.2043+2(.0818))=.5212$. For grade-zero $U$ use \DLT{degree_dependent_pivot}.

On $A,V$ above $.059$ two short factors give $F_\lambda+2\lambda\le.2957+.2255=.5212$. With at most one use $.1303+.2255+2(.0818)$ through $.0818$. Above that point at most two come from $V$. Two in grade one give $.1303+.3909=.5212$. For grade zero or at most one from $V$ use Lemma~\ref{lem:enlarged_rows_prime_and_correction_entries}. The lower pivots use \DLT{total_tail_other_density_tests}.

For $A,W$ and the remaining short tests a contributing $A$ tail above $.05$ plus one pivot costs at most $\max(2(.1303),.1643+.0739)=.2606$. Above $.0663$ the two tails on ordinary intersections of $A,B'$ pieces plus one pivot cost at most $2(.0985+.0728)+.1303<.499995$. The $B',V$ test uses just the tail cap on $V$. The remaining cases now follow as in Lemma~\ref{lem:earlier_pivot_short_and_exterior_pairings}, with insertion by Lemma~\ref{lem:rescaled_factors_insertion_at_any}.
\end{proof}

\begin{lemma}[Divisors for the ordered tests]\label{lem:ordered_exponent_divisors}
The bilinear and smooth estimates on $A,U$ hold for Definitions~\ref{def:ordered_exponent_tests} and~\ref{def:ordered_exterior_tests}.
\end{lemma}
\begin{proof}
Use the notation of \DLT{total_tail_allocation_in_bilinear_estimate}. The direct range uses Lemma~\ref{lem:ordered_exponent_density}. Assign the primes of $F$ to their supplying sides, giving priority to $U$. Thus $\log_x F_U\le.2128$ and $\log_x F_A\le.1643$. All but the largest prime on $U$ have exponent at most $.0818$, except for the two-factor case of \DLT{degree_dependent_pivot} with total at most $.1883$. When $F_A$ has at most one prime the allocations of Lemmas~\ref{lem:total_tail_allocation_in_bilinear_estimate} and~\ref{lem:degree_dependent_split} therefore apply without change.

Otherwise denote the exponents in $F_A$ by $a'\le b'$, with $a'\le.0739$ and $b'\le.0985$. For $\gamma\le.425$ move the prime of exponent $a'$ to $F_q$. Otherwise take $F_q:=1$. The split of \DLT{degree_dependent_split} fits since $\log_x F\le.3771<\gamma$ and $\gamma+\log_x F_q\le.5$. In particular taking $q_0$ when smaller than the divisor target gives surplus $1-2(\gamma+\log_x F_q)+e'\ge\epsilon$. Thus $\epsilon\le\xi\le2(\delta+\epsilon)$.

Retain $F_r:=F/F_q$ when its exponent is at most $T$. Otherwise make one omission of exponent $w$ as follows.
\begin{itemize}
\item For $\gamma\le.425$, $F_U$ must contain at least two factors, since $.0985+.1303<T$. The exceptional total $.1883$ is also impossible since $.0985+.1883<T$. Omit the smallest prime of $F_U$. Then $w\le.0818$ and the remainder costs at most $.0985+.2128-.05=.2613$.
\item For $\gamma>.425$ and $T\ge.3113$ omit $a'$. The remainder costs at most $.0985+.2128=.3113$ and $\gamma-e'-a'>.3288$ by $\delta<.02221$.
\item For $\gamma>.425$ and $T<.3113$ omit $b'$. Here $T>.29996+2\delta$ gives $2\delta<.01134$. The remainder costs at most $.0739+.2128=.2867$ and $\gamma-e'-b'>.3208$.
\end{itemize}
With $w:=0$ for no omission, fill from $r_0$ to $\min(T,\gamma-e'-w)$. The lower bounds $T>.30006$ and $\gamma-e'-.0818>.30006$ of \DLT{total_tail_allocation_in_bilinear_estimate} justify the first case. This gives the same bounds on $\rho$ as in \DLT{degree_dependent_split}. Only the last case can have $w>.0818$, and then
\[
 2\gamma-.6-2h_0-3\delta-e'-2\epsilon>\gamma-.300042-2\delta>.113618>w,
\]
where the first step is the estimate in \DLT{degree_dependent_split}, the second uses $\gamma>.425$ and $2\delta<.01134$, and the third uses $w\le.0985$. This proves the same two strict exponent tests. Take the largest divisors at the frozen targets as there.

For the smooth estimates use the split $F=DR$ of \DLT{total_tail_two_nested_divisors_after_extraction} when either product $F_A,F_U$ has at most one factor. Otherwise let $u$ be the smallest exponent on $F_U$. For $u\le.051$ put $b',u$ in $R$, leaving at most $.0739+.2128-.05=.2367$ in $D$. For $.051<u\le.0756$ put $a',u$ in $R$, leaving at most $.0985+.2128-.051=.2603$. For $u>.0756$ there are only two primes in $F_U$. Put the larger in $R$, leaving at most $.1643+.0898=.2541$. Thus $\log_x D\le.2606$, $\log_x R\le.1495$ and $R$ has at most two factors. The two nested targets and earlier extractions of that lemma follow by Lemma~\ref{lem:ordered_exponent_density}.
\end{proof}

\begin{definition}[Charge on an interval]\label{def:ordered_exponent_strip}
Write $M^*_{il}(g,f,d)$ for $M_{il}(g,f,d)$ of \DHLdef{def:initial_threshold_mixed_difference} with the first argument of the minimum defining $R$ in \DHLdef{def:initial_threshold_factor_intervals} replaced by
\[
 ((jh-g-f)_+^2-(jh-g-d)_+^2)/(2gf).
\]
\end{definition}

\begin{lemma}[Two ordered factors]\label{lem:ordered_exponent_strip}
For $0<f<d\le g<c_l$, the mass with $f<a\le d$ and $b>g$ is at most $10^{-36}M^*_{il}(g,f,d)$ at degree $i$ in grade $l$.
\end{lemma}
\begin{proof}
When the two factors come from different coordinates, the second coordinate has maximum in $(f,d]$ and the first has maximum in $(g,c_l]$. Hence the two linear terms in \DHLdef{def:initial_threshold_mixed_difference} suffice. In a single coordinate use the ordered factorial integral of \DLT{profile_evaluation_grade_one_count}, valid under either cap by Lemma~\ref{lem:rescaled_factors_conditional_law}. Its region satisfies $x>g$, $f<y\le d$ and $x+y\le jh$. Ignoring $x\le c_l$ gives the difference of the two triangle areas in \DHLdef{def:ordered_exponent_strip} before division by $gf$. The integrand is at most $1/(gf)$. Dropping the sum constraint instead gives the unchanged logarithmic bound. The mixed coefficient therefore dominates the event. The nonnegative higher coefficients, directed nodes and error accounting of Lemma~\ref{lem:initial_threshold_joint_failures} apply.
\end{proof}

\begin{definition}[Intervals for the second factor]\label{def:ordered_exponent_endpoints}
In grades $0,1,1$ respectively take consecutive $f<d$ from
\[
\begin{aligned}
 A&:\quad .0657,.0670,.0684,.0698,.0712,.0726,.0739,\\
 U&:\quad .0740,.0750,.0767,.0784,.0801,.0818,\\
 V&:\quad .0868,.0895,.0920,.0945,.0974.
\end{aligned}
\]
\end{definition}

\begin{definition}[First factor bounds]\label{def:ordered_exponent_first}
Take $g:=.2957-3d$ on $A$ and $g:=.3909-3d$ on $V$. On $U$ use each $\tau\in\{.266,.273,.2783\}$ with $\tau<t_i$, taking $g:=.1293$ for $d=.075$ and $g:=\tau-2d$ otherwise. Here $i$ indexes the total degree.
\end{definition}

\begin{definition}[Ordered count charges]\label{def:ordered_exponent_charge}
Let $m$ be the last endpoint. Charge $N_{i0}(m,2)$ on $A$ and the bivariate charge of \DHLdef{def:distribution_profile_bivariate_charge} at $f=m$ on $U,V$. Add $M^*_{il}(g,f,d)$ on each interval, omitting it on $A,U$ when $(i+2)h\le.075+g+f$.
\end{definition}

\begin{lemma}[Floors after the ordered tests]\label{lem:ordered_exponent_floor_rule}
The charges of \DHLdef{def:ordered_exponent_charge} may replace the former second-factor charges with tilt cutoff $m$ in \DHLdef{def:terminal_short_rows_size_charges_after_count_tests}.
\end{lemma}
\begin{proof}
The first charge covers $a>m$ by Lemmas~\ref{lem:mixed_evaluation_large_factor_counts} and~\ref{lem:profile_evaluation_grade_one_count}. For the latter take the first threshold $.0985$ in \DHLdef{def:distribution_profile_bivariate_charge} since $m<.0985$ and the grade is one. For $a$ at most the first endpoint, the respective grade caps give all the ordered tests. Otherwise $f<a\le d$ for one interval. If $b\le g$, the required inequalities on $A,V$ follow by $a\le d$. On $U$ the first interval gives $b+a\le.2043$. For all later intervals $b+2a\le\tau$ and $b+a\le.2783-.0767<.2043$. Thus Lemma~\ref{lem:ordered_exponent_strip} covers each remaining failure.

On $A,U$ a list passing the size tests has $S_7\ge.075$. The two factors in the interval event have physical exponents strictly above $g-h,f-h$ by \DLT{total_tail_masses_without_exterior_triple_charge}, and neither contributes to $S_7$. They force $(i+2)h>.075+g+f$, proving the omission. Size failures on $a\le m$ are covered independently of the interval events by Lemma~\ref{lem:initial_threshold_restricted_charge} since $n(m)\le1$. Keep the separate triple charge on $A$ with its former degree exclusion. Subtract all charges from the grade floor and take the positive part as in \DLT{total_tail_masses_without_exterior_triple_charge}. At each degree take the maximum with the former floor and over the allowed choices of $\tau$ before taking the grade-wise maxima of \DHLdef{def:mixed_evaluation_cumulative_floors}. Each candidate bounds a subset of the required class or cumulative union.
\end{proof}

\begin{lemma}[Cumulative masses with ordered exponents]\label{lem:ordered_exponent_masses}
The first short floor and the two exterior floors improve at $1270$, $823$ and $1089$ degrees, respectively.
\end{lemma}
\begin{proof}
Start with Lemmas~\ref{lem:radial_pair_cumulative_masses} and~\ref{lem:degree_dependent_masses}. Apply Lemma~\ref{lem:ordered_exponent_floor_rule} at $e<i\le K$ on the short side and $J<i\le N$ on the exterior, before removing the overlap. The $U$ trials begin at $1+\lfloor\tau/h\rfloor$. For the tilt use $k=6,7$ on $A,U$ and $k=6,7,8$ on $V$ with the two inputs of \DHLdef{def:initial_threshold_conditional_inputs}, rounding the positive step upwards. Grade one on $U$ uses the existing $.0818$ inputs. Keep the same thresholds in \DHLdef{def:mixed_evaluation_failure_sums}.

Include every new cutoff in the recurrence of \DLT{degree_masses_mass_and_budget}. For each triple $(g,f,d)$ use the three positive-step nodes of \DHLdef{def:ordered_exponent_strip} with steps $.01$, reusing equal single-step inputs within each grade. This gives $61$ lists. Add two count nodes at $.0739$, three bivariate nodes at $.0974$ and ten tilt inputs for $A,V$. Comparing the integers at each of the $8193$ cell indices gives inputs between zero and $1.04$ on all $76$ lists. The absolute multipliers sum to $40000$ for a mixed difference, $20000$ for the second difference and at most $2048$ for a tilt. For each list and each indicated combination, the contractions in Lemma~\ref{lem:radial_pair_budget} give absolute numerator less than $2I_0'$ at each degree by integer comparison. Thus Lemma~\ref{lem:mixed_widths_precision_of_central_sums} with $I>.58$ permits the rounding of \DHLdef{def:mixed_widths_directed_endpoints}.

For each candidate add the positive excess over the previous maximum and update it. In units of $10^{-36}$ the increments for $A$, the three increasing $\tau$ on $U$, and $V$ before forming the unions are respectively
\[
\begin{gathered}
60299507097698215327533169983284,\quad323384422764460474215816943521,\\
31945605734642239402359735517,\quad2778356469283672664877900279,\\
235936106257207490111021731849.
\end{gathered}
\]
Taking the maxima within each grade and summing gives
\[
\begin{array}{c|rr}
 &1&2\\ \hline
 A,B'&291048650208691979765346080223431729&291241039990016195898526266438348376\\
 U,V&18852816136543938218295396261481876&18861976007914132613893808642520452
\end{array}
\]
Counting positive differences from the original cumulative floors at each degree gives the asserted counts. The second short floor and the $W'$ charges do not change.
\end{proof}

\begin{lemma}[Score with ordered exponents]\label{lem:ordered_exponent_score}
Definitions~\ref{def:ordered_exponent_tests} and~\ref{def:ordered_exterior_tests} give
\[
 10^{36}P\ge997849380809050684643321397524087223.
\]
\end{lemma}
\begin{proof}
Apply \DLT{degree_dependent_comparison} with Lemmas~\ref{lem:ordered_exponent_density} and~\ref{lem:ordered_exponent_divisors} supplying the required densities and extractions. The new tests have null boundary by Lemma~\ref{lem:mixed_comparison_splitting_lists}, since ordering the two largest exponents reduces each new cut to finitely many linear cuts on the recorded factors. They are fixed before the marked placements. The degree supports, all $7063$ factors of Lemma~\ref{lem:three_prime_endpoint_score} and the increased levels of \DHLdef{def:exterior_divisor_auxiliary_lengths} are unchanged. In particular the multiplier of \DHLdef{def:exterior_divisor_charge_multiplier} still applies per unit of $U$.

Use the successive differences in \DHLdef{def:radial_pair_integer_masses} with the floors of Lemma~\ref{lem:ordered_exponent_masses}. The rates retain their order since none depends on these new masses. Thus the same summation by parts is valid, including the zero cost of removing $A$ from $U$ on the overlap. Multiply by the rounded row rates in Lemma~\ref{lem:three_prime_endpoint_score} and round down, using the four product ceilings of \DLT{degree_dependent_score} on the exterior. The three reward sums followed by the four cost sums are
\[
\begin{gathered}
277710627487783567684940992562348681,\quad164819472630184806770800115092609,\\
58121273913991266054748520498876,\\
6708150976320499548382315640018307,\quad23693209671205670234379621231644,\\
99760540519807846532546997773620,\quad749675445008478768174339542716.
\end{gathered}
\]
Add the rewards to the early sum in Lemma~\ref{lem:radial_pair_budget} and subtract the costs.
\end{proof}

\begin{definition}[Weights for the short differences]\label{def:ordered_difference_weights}
Use $S:=10^{18}$ and $g_{in}:=g_n$ of \DHLdef{def:first_class_tail_differences} on row $i$, zero for $n>d(i)$. Write $\mu_i$ for the new integer floor on $A$ and $G_i$ for its rounded reward product from Lemma~\ref{lem:ordered_exponent_score}. Put $q_i:=\lfloor SG_i/\mu_i\rfloor$, zero at zero mass.
\end{definition}

\begin{definition}[Two sums at each position]\label{def:ordered_difference_sums}
For $3\le n\le244$ set $H_n:=\sum_i Sg_{in}$ and $W_n:=\sum_i\mu_i q_i^2 Sg_{in}$ over $e<i\le K$. Put $M:=10^{36}$, $c_0':=1050507505$, $c_1':=4161458$ and $c_2':=46050755$.
\end{definition}

\begin{lemma}[An affine lower bound]\label{lem:ordered_difference_affine}
For every position of \DHLdef{def:ordered_difference_sums},
\[
 10^{13} W_n/(MS^2)\ge (c_0'-nc_1')S+c_2'H_n.
\]
\end{lemma}
\begin{proof}
Compute $X_j$ by summing the weights of Definitions~\ref{def:three_prime_lower_interval_weights} and~\ref{def:three_prime_upper_interval_weights} from $K$ down to $e+1$. Put $v_j:=\lfloor S/X_{\max(j,e+1)}\rfloor$. Start both sums at zero. For $i=5646,\ldots,7250$ form $q_i$ by integer division, then for $3\le n\le d(i)$ add
\[
 t:=(v_{i+3-n}-v_{i+2-n}-1)_+\quad\text{and}\quad\mu_i q_i^2 t
\]
to $H_n,W_n$ respectively. These are the required terms by \DHLdef{def:first_class_tail_differences}. Accumulation gives
\[
 \sum_i q_i=1404491975253533927532,\qquad \sum_n H_n=2343656791067179254150.
\]
Divide $10^{13}W_n$ by $MS^2$ rounding down, then subtract $(c_0'-nc_1')S+c_2'H_n$. The minimum of the $242$ resulting integers is $38110650947336382861$ at $n=3$. There $H_3=36698321592276890352$ and the quotient is $2728008585667803917098198621$.
\end{proof}

\begin{lemma}[Gain from two moments and the row sums]\label{lem:ordered_projection_moments}
With $y_i,R_i$ of \DHLdef{def:first_class_row_bounds},
\[
 \sum_i\mu_i y_i R_i^2\ge 7376980329439196354953147308020=:D_*.
\]
\end{lemma}
\begin{proof}
Use the rates before modifying the short multipliers. Lemma~\ref{lem:ordered_exponent_score} gives $q_i/S\le R_i$. We have $R_i\le1$ by Lemma~\ref{lem:first_class_reward_gain} since the denominator defining the upper bound in \DHLdef{def:first_class_row_bounds} is at least one. The reciprocal increments $e_n$ are nonnegative. Put $E_k:=\sum_{n=3}^{244} n^k e_n$ and $Y:=\sum_i y_i$. Then
\[
\begin{aligned}
 \sum_i\mu_i y_i R_i^2
 &\ge\sum_i\mu_i y_i(q_i/S)^2\\
 &\ge\sum_n e_n W_n/S^3-\sum_i\mu_i/S\\
 &\ge M( c_0'E_0-c_1'E_1+c_2'\sum_n e_n H_n/S)/10^{13}-\sum_i\mu_i/S\\
 &\ge M(c_0'E_0-c_1'E_1+c_2'Y)/10^{13}-\sum_i\mu_i/S,
\end{aligned}
\]
where the first step uses the lower rates, the second expands the floor in $y_i$ with loss at most $1/S$ per row since $q_i/S\le1$ and interchanges the sums, the third uses Lemma~\ref{lem:ordered_difference_affine}, and the fourth uses $\sum_n e_n H_n/S\ge Y$ by the same floor. Lemmas~\ref{lem:first_class_reciprocal_estimates} and~\ref{lem:first_class_refined_score} give
\[
 10^{14}(E_0,E_1)=(6894454225993,794764876982979),\quad SY=747367785304433912.
\]
These numbers depend only on the fixed supports, prices and multipliers. Insert $\sum_i\mu_i$ from Lemma~\ref{lem:ordered_exponent_masses}, rounding the positive term down and the error up to obtain $D_*$.
\end{proof}

\begin{definition}[Ordered tests with refined projections]\label{def:ordered_refined_projection}
Use Definitions~\ref{def:ordered_exponent_tests} and~\ref{def:ordered_exterior_tests} with the refined differences of Lemma~\ref{lem:first_class_reward_gain}. On $A$ multiply the original minimizing row amplitude by $1+v$ with $v:=253/10^7$.
\end{definition}

\begin{lemma}[Combined score]\label{lem:ordered_refined_score}
\DHLdef{def:ordered_refined_projection} gives
\[
 10^{36}P\ge997856757976110694431976533771182500.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:first_class_refined_entries} with Lemmas~\ref{lem:ordered_exponent_density} and~\ref{lem:ordered_exponent_divisors} in place of the earlier retained-factor tests. The refinement acts only on the prime labels in the short projections. The cuts on retained factors are fixed independently of their placements, and the degree ranges and projection supports are unchanged. Hence the calculation of Lemma~\ref{lem:first_class_reward_gain} applies on all the enlarged $A$ rows, leaving the other rows and exterior charges unchanged.

With the minimizing interval coefficients of \DLT{five_prime_seven_pieces}, the original row at amplitude $u$ gives $2\sqrt{m_{iA}}u-u^2/R_i$. The squares on orthogonal differences in \DLT{price_projection_recovery} add at least $u^2y_i$. Thus for $u:=(1+v)\sqrt{m_{iA}}R_i$ the gain over $m_{iA}R_i$ is at least
\[
 m_{iA}((1+v)^2 y_i R_i^2-v^2 R_i).
\]
Use $\mu_i\le M m_{iA}\le u_i$ with $u_i$ from Lemma~\ref{lem:radial_pair_budget} and $R_i\le1$. By Lemma~\ref{lem:ordered_projection_moments} the total gain in integer units is at least
\[
 \lfloor(1+v)^2D_*-v^2\sum_{e<i\le K}u_i\rfloor=7377167060009788655136247095277,
\]
where summing the upper endpoints gives $291442384678189353365990467855687295$. Add this gain to Lemma~\ref{lem:ordered_exponent_score}.
\end{proof}

\subsection{Three prime factors beyond the smallest block cutoff}\label{subsec:three_primes_beyond_block_cutoff}

\begin{definition}[Three-prime regions]\label{def:triple_beyond_block_cutoff}
For $3\le n\le110$ write $m:=M(n)$, $D:=10^5$ and let $X<Y<Z$ be the floors of $Dx,Dy,Dz$ for the ordered prime sizes $x,y,z$ of sum one. With $\ell_m$ of \DHLdef{def:marked_placements_positions} and $\widehat\eta_n$ of \DHLdef{def:exterior_projection_prime_cutoffs}, require
\[
 D\ell_m\le X,\qquad X+1\le D\widehat\eta_n,\qquad Z+1\le Da_n .
\]
\end{definition}

\begin{definition}[Restriction on the first class]\label{def:triple_split_restriction}
In \DHLdef{def:ordered_refined_projection}, on $A$ replace $\phi_n^*$ by $\widetilde\phi_n$, obtained by setting it to zero also on the triples of \DHLdef{def:triple_beyond_block_cutoff} with
\[
 Y>D(a_n-b_n^*),\qquad 2X+Y>2Da_n .
\]
Keep all prices, factors and projection supports. Allow the common amplitude change specified below.
\end{definition}

\begin{lemma}[Splitting a label]\label{lem:triple_beyond_cutoff_split}
On a triple removed in \DHLdef{def:triple_split_restriction}, any splitting of one or more labels into factors of sizes at least $b_n^*$ gives a subset of size in $(a_n,1-a_n)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:exterior_projection_marked_factors_in_mixed_entry} at $p=n$, $x<\widehat\eta_n<2b_n^*$. Thus $x$ cannot split. Divide a split label into two nonempty groups and keep the other label whole, recombining its pieces if necessary. Join the larger group to $x$ and the smaller to the other label. The two sums are at least $x+y/2$ and $y+b_n^*$, respectively. Both exceed $a_n$ by the two strict inequalities.
\end{proof}

\begin{lemma}[Three smooth factors on the other classes]\label{lem:triple_beyond_cutoff_powers}
For $3\le n\le110$ the three-factor estimate of \DLT{distribution_ranges_three_smooth_variables} holds on $A,V$ and $A,W$ through heights $(14482+n)h$ and $(14386+n)h$, respectively, with $a=a_n$ and $w_*=\widehat\eta_n-\lambda_n$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:ordered_exponent_density} and~\ref{lem:total_tail_other_density_tests}. The first divisor in Definition~\ref{def:fourier_divisor_extraction} requires only single density. For the moving sum use the fourth moment, which requires no second divisor by \DLT{distribution_ranges_three_smooth_variables}.

At either height $H$, take $s_0:=.265$ in \DHLdef{def:distribution_ranges_extraction}. For each $n$ and $v=.49999,.5,H$ define $\delta:=H-v+.000041$ and take both endpoints of $|\theta-v|\le10^{-6}$, $s_0-\delta\le s\le s_0$, $0\le w\le w_*$. In the second maximum of \DLT{distribution_ranges_power_savings} use $z=0,2w-s$ and each entry of \DHLdef{def:distribution_ranges_fourth_moment_powers}. Substitution gives the following strict bounds for the two maxima and $k:=1-\theta-s-w$.
\[
\begin{array}{c|rrr}
 &\text{central}&\text{moving}&k\\ \hline
 V&<-.01707&<-.00553&>.08226\\
 W&<-.02227&<-.00871&>.08573
\end{array}
\]
Each power at fixed indices is affine, so the endpoints suffice. The pair sums give individual exponents between $\lambda_n-o(1)$ and $a_n+o(1)$, and $a_n<.436$. Thus the Fourier lengths and the divisor summations in \DLT{distribution_ranges_three_smooth_variables} retain strict savings. Below the classical cutoff its direct argument applies.
\end{proof}

\begin{lemma}[Pairings with the three-prime restriction]\label{lem:triple_beyond_cutoff_entries}
Lemma~\ref{lem:first_class_refined_entries} holds for \DHLdef{def:triple_split_restriction} with the squared norm of the restricted multiplier on the diagonal.
\end{lemma}
\begin{proof}
In any changed product evaluate the other multiplier on the same three prime labels. For a lift sum over subsets of the labels before extension, with the coefficients of \DLT{marked_placements_deletion_terms}. This includes a divisor meeting just one of the labels. Extend the three prime indicators to $R_{b_n^*}$, keeping those coefficients as functions of the original sizes. For the terms to subtract with at least one split label, use Lemma~\ref{lem:triple_beyond_cutoff_split} and the first witnessing subset as in \DLT{marked_placements_deletion_terms}. The bilinear estimates of Lemma~\ref{lem:all_short_positions_intermediate_bilinear_estimates} apply at $n$ since the heights required in \DLT{added_degree_costs_comparison_on_supports} are at most $(14664+n)h$ on $U$ and the respective heights of Lemma~\ref{lem:triple_beyond_cutoff_powers} on $V,W$. The changed $W'$ pairs are classical since $13593+110<13837$. Use Lemmas~\ref{lem:ordered_exponent_density} and~\ref{lem:ordered_exponent_divisors} for the retained moduli throughout.

Treat two $A$ pieces by the $A,U$ estimates throughout, since an $A$ list passes the $U$ tests by Lemma~\ref{lem:ordered_exponent_density} and $2K=14500<14664+n$. For all other short pairs use the bilinear range of Lemma~\ref{lem:earlier_pivot_short_and_exterior_pairings} since $a_n>.4$. In the extended product take $a:=a_n$ on mixed pairs and two $A$ pieces, and $a:=.4$ otherwise. By Lemma~\ref{lem:extended_positions_rough_factors} there is at most one part exceeding $1-2a$ in each label and it is smooth. If no subset is balanced, each such part is below $a$, since its label is below $.436<1-a$. Adding any unused small part to a low sum preserves the strict upper bound $a$. With at most two large parts one could therefore split the full product into two sums below $a$, which is impossible.

Thus there is one large part per label. Write their sizes as $u_1,u_2,u_3$ in label order and the remaining total as $w$. Each $u_j+w<a$, so every pair sum exceeds $1-a$. When $a=a_n$,
\[
 u_1=1-w-u_2-u_3>1-2a+w,\qquad w<x-\lambda_n<\widehat\eta_n-\lambda_n .
\]
Apply \DLT{intermediate_heights_three_factors} at $p=n$ on $U$ and Lemma~\ref{lem:triple_beyond_cutoff_powers} on $V,W$. When $a=.4$, $1+2w<3a$ gives $w<.1$. Use the short bilinear and three-factor estimates of Lemmas~\ref{lem:distribution_ranges_bilinear_range} and~\ref{lem:distribution_ranges_three_smooth_variables} with the short densities of Lemma~\ref{lem:ordered_exponent_density}.

The added cuts compare integer floors of single labels below $.436$. Lemma~\ref{lem:extended_positions_rough_factors} therefore handles boxes, endpoints and repetitions, including the vanishing changes in the total size. The independent means vanish off the diagonal by the retained partition. On the diagonal removing the triples subtracts precisely their squared mass.
\end{proof}

\begin{definition}[Lower sum on triples]\label{def:triple_beyond_cutoff_mass}
For each $n$ of \DHLdef{def:triple_beyond_block_cutoff}, sum over the floor triples removed in \DHLdef{def:triple_split_restriction} with $X+Y+Z=D-k$, $k=1,2$. With $v:=10^5\phi_n^*$ on the interior before the new removal define
\[
 b_n':=\sum\lfloor\frac{10^7Dv^2}{2(X+1)(Y+1)(Z+1)}\rfloor .
\]
Use $b_n':=0$ for $n>110$.
\end{definition}

\begin{lemma}[Mass of the additional triples]\label{lem:triple_beyond_cutoff_mass}
At each position the additional decrease of the diagonal factor is at least $10^{-17}b_n'$. The sum of the $b_n'$ is $26685059749417239$.
\end{lemma}
\begin{proof}
Throughout these positions $\ell_m\ge.247>.16\ge b_n^*$. Also $z<a_n<u_m$. Every singleton is low and every pair is high, so the earlier balanced and roughness cuts leave the whole triangle. The three-block weight vanishes since $x\ge\ell_m$, using $t_m<\ell_m$ through $45$ in Lemma~\ref{lem:extended_factor_weights_thirty_squared_norms}. Thus by Definitions~\ref{def:marked_placements_coefficients} and~\ref{def:marked_placements_block_weights},
\[
 v=10^5(1-\sum_{J\in\{X,Y,Z\}} f_m(\lfloor J/500\rfloor)),
\]
where $f_m$ here denotes the two-block coefficient. The volume is $1/2$ in the scaled coordinates in both cases of $k$ by Lemma~\ref{lem:restricted_multipliers_simplex_regions}. The distinct floors fix the order. The denominator bound of Lemma~\ref{lem:first_class_diagonal_decrease} gives the indicated lower sum, disjoint from all its earlier removals.

For $n=3,\ldots,110$ and each $k$, sum over $D\ell_m\le X\le\lfloor D\widehat\eta_n\rfloor-1$. Take the integers $Y$ from
\[
 \max(X+1,D-k-X+1-\lfloor Da_n\rfloor,\lfloor D(a_n-b_n^*)\rfloor+1,\lfloor2Da_n\rfloor+1-2X)
\]
through $\lfloor(D-k-X-1)/2\rfloor$. With $Z:=D-k-X-Y$ these bounds impose exactly the prescribed order, upper cut and two split inequalities. This gives $173832830$ triangles. Taking the floors before summation gives $b'_3=544362112078040$, $b'_{110}=847680501212$, the stated total and $\sum_n nb_n'=988283731829747520$.
\end{proof}

\begin{definition}[Joint increments]\label{def:triple_beyond_cutoff_joint}
For $3\le n\le244$ define $e_n':=10^{-14}\lfloor10^{15}(s_n+b_n')/c_n^2\rfloor$. Use $y_i':=\sum_n e_n'g_{in}$ with \DHLdef{def:ordered_difference_weights}. In \DHLdef{def:triple_split_restriction} take the amplitude multiplier $1+15043/10^8$ relative to Lemma~\ref{lem:ordered_exponent_score}.
\end{definition}

\begin{lemma}[Weighted gain on the three-prime regions]\label{lem:triple_beyond_cutoff_weighted}
With $\mu_i,q_i,H_n,W_n$ as in Definitions~\ref{def:ordered_difference_weights} and~\ref{def:ordered_difference_sums},
\[
 \sum_i\mu_i y_i'R_i^2\ge43834957437535846757065359148418=:D'.
\]
\end{lemma}
\begin{proof}
Use $S:=10^{18}$ and $M:=10^{36}$. Since $q_i/S\le R_i$, Lemma~\ref{lem:ordered_difference_affine} gives
\[
\begin{aligned}
 \sum_i\mu_i y_i'R_i^2&\ge\sum_n e_n' W_n/S^3\\
 &\ge\frac{M}{10^{13}}\sum_n e_n'(c_0'-nc_1'+c_2'H_n/S).
\end{aligned}
\]
For each $n$ form the new reciprocal floor once, using Lemmas~\ref{lem:first_class_reciprocal_estimates} and~\ref{lem:triple_beyond_cutoff_mass}. Compute $H_n$ as in Lemma~\ref{lem:ordered_difference_affine} by summing $Sg_{in}$ through the last $i$ with $d(i)\ge n$. The resulting integer sums are
\[
\begin{aligned}
 10^{14}\sum_n e_n'&=26124986348612,\\
 10^{14}\sum_n ne_n'&=1480588826153216,\\
 10^{14}\sum_n H_ne_n'&=489717734825461697054334052686405.
\end{aligned}
\]
Substitute these sums into the lower bound and round down to obtain $D'$.
\end{proof}

\begin{lemma}[Score after the three-prime removal]\label{lem:triple_beyond_cutoff_score}
\DHLdef{def:triple_beyond_cutoff_joint} gives
\[
 10^{36}P\ge997893222360561853924377072560127623 .
\]
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:triple_beyond_cutoff_entries} and~\ref{lem:triple_beyond_cutoff_mass} allow the subtraction of $10^{-17}(s_n+b_n')$ from the original norm ceiling. Hence the reciprocal calculation of Lemma~\ref{lem:first_class_reciprocal_estimates} permits $f_n+e_n'$ on each difference. Retaining the full sum before the last rounding in \DHLdef{def:first_class_row_bounds} gives the penalty reduction $y_i'$ per squared amplitude, by the proof of Lemma~\ref{lem:first_class_reward_gain}.

Use the amplitude calculation in the proof of Lemma~\ref{lem:ordered_refined_score} with $v:=15043/10^8$. The two removals enter together in $y_i'$, so we start from the score of Lemma~\ref{lem:ordered_exponent_score}. By Lemma~\ref{lem:triple_beyond_cutoff_weighted} the increase in units of $10^{-36}$ is at least
\[
\begin{aligned}
 &\lfloor(1+v)^2D'-291442384678189353365990467855687295v^2\rfloor\\
 &=43841551511169281055675036040400 .
\end{aligned}
\]
Adding this to $997849380809050684643321397524087223$ gives the assertion.
\end{proof}

\subsection{An expansion at the middle prime}\label{subsec:middle_prime_expansion}

\begin{definition}[Extended three-prime regions]\label{def:middle_prime_regions}
Use \DHLdef{def:triple_beyond_block_cutoff} for $3\le n\le171$. On $A$ start with $\phi_n^*$ of \DHLdef{def:first_class_refined_multiplier}. Set it to zero on these regions when
\[
 2X+Z>2Da_n .
\]
\end{definition}

\begin{lemma}[Size of a split middle label]\label{lem:middle_prime_size}
On the removed set write $a:=a_n$, $b:=b_n^*$ and $\lambda:=1-2a$. Then $x<2b$, $y+b>a$, $x+z/2>a$, $y<3b$ and $y/2<L_n$.
\end{lemma}
\begin{proof}
The last floor test gives $x+z/2>a$. In the indicated range $b=\lambda-10^{-7}$ and $\widehat\eta_n\le2\lambda-.00001$, so $x<2b$. Since $z<a$,
\[
 y+b-a>\lambda+b-x>0,\qquad y=1-x-z<\lambda+x<3b .
\]
By Definitions~\ref{def:roughness_at_short_position} and~\ref{def:exterior_projection_prime_cutoffs}, $1-2I_n-\widehat\eta_n>.0006737$. Indeed the first affine upper bound for $\widehat\eta_n$ suffices at $n=3$ and decreases faster than $1-2I_n$. Thus $y<\lambda+1-2I_n=2L_n$.
\end{proof}

\begin{lemma}[Ranges through position $171$]\label{lem:middle_prime_ranges}
Lemma~\ref{lem:triple_beyond_cutoff_powers} extends through $n=171$ with the same exponents $a_n$ and $w_*=\widehat\eta_n-\lambda_n$.
\end{lemma}
\begin{proof}
For each $n=3,\ldots,171$ take the same three values of $v$ and both endpoints in $\theta,s,w,z$ as in that proof. With $s_0=.265$ and the fourth moment, the two maxima of \DLT{distribution_ranges_power_savings} and the minimum of $k$ satisfy
\[
\begin{array}{c|rrr}
 &\text{central}&\text{moving}& k\\ \hline
 V&<-.01685&<-.00483&>.08226\\
 W&<-.02205&<-.00830&>.08573
\end{array}
\]
These inequalities result by inserting the entries of \DHLdef{def:distribution_ranges_fourth_moment_powers} separately. Both maxima in each row occur at $n=162$. Affinity between endpoints and $a_n<.445$ give the result as in \DLT{intermediate_heights_three_factors}.
\end{proof}

\begin{lemma}[Four rough labels]\label{lem:middle_prime_four}
On the regions of \DHLdef{def:middle_prime_regions} with $2X+Z>2Da_n$, replace $y$ by two sizes $s\le t$ with $s+t=y$ and $s,t\ge b_n^*$. The four rough labels of sizes $x,s,t,z$ admit the mixed and short estimates of Lemma~\ref{lem:triple_beyond_cutoff_entries}.
\end{lemma}
\begin{proof}
Expand at $b_n^*$ by Lemma~\ref{lem:extended_positions_rough_factors}. As in Lemma~\ref{lem:triple_beyond_cutoff_entries}, take $(a,I):=(a_n,I_n)$ on mixed pairs and on two $A$ pieces, and $(a,I):=(.4,.35)$ on the remaining short pairs. Use the same bilinear estimates for a balanced subset. A smooth part at least $I$ suffices by Lemmas~\ref{lem:short_roughness_rough_expansion_at_two_positions} and~\ref{lem:distribution_ranges_one_smooth_variable}, since every label is below $.445$.

Suppose neither alternative holds. As in \DLT{marked_placements_four_rough_factors}, every part exceeding $1-2a$ is smooth and each label has at most one such part. All parts are below $a$, and a sum below $a$ remains below $a$ on adding any unused small parts. There must be at least three large parts. With exactly three, their respective sums with the total $w$ of the small parts are below $a$, whence $w<(3a-1)/2<1/3$. Thus $z\ge1/3$ contains a large part. One other label consists of small parts only. Adding all small parts to the large part in $z$ gives at least $z+b_n^*\ge y+b_n^*>a$ by Lemma~\ref{lem:middle_prime_size}, a contradiction.

With four large parts let $C$ be the one in $z$ and $E$ the one in $s$. If $C+E<a$, adding the small parts of these labels gives $z+s<a$, again impossible. Hence $C+E>1-a$. On mixed pairs and two $A$ pieces, $E\le s\le y/2<L_n$, giving $C>1-a_n-L_n=I_n$. On the remaining short pairs $s\le(1-x)/4<.2$ since $x\ge\ell_{M(n)}\ge.2195$, precluding four large parts. This proves the claim.
\end{proof}

\begin{lemma}[Entries for the extended regions]\label{lem:middle_prime_entries}
Lemma~\ref{lem:first_class_refined_entries} holds on the ordered classes with the restriction of \DHLdef{def:middle_prime_regions} and its own diagonal factor.
\end{lemma}
\begin{proof}
In a changed term evaluate the remaining coefficients, including those of a lift, on the original three prime labels before extending them as in Lemma~\ref{lem:triple_beyond_cutoff_entries}. Write $P_j,R_j$ for the prime and $b_n^*$-rough indicators on label $j$. By Lemma~\ref{lem:middle_prime_size}, $P_x=R_x$ and
\[
 P_xP_yP_z=R_xR_yR_z-R_x(R_y-P_y)R_z-R_xP_y(R_z-P_z).
\]
The first product uses the three-label proof of Lemma~\ref{lem:triple_beyond_cutoff_entries} with Lemma~\ref{lem:middle_prime_ranges}. Indeed $w<x-\lambda_n$ on the mixed range and $w<.1$ on the other short range. Also $13593+171<13837$ on $W'$.

In the second product a composite middle label has exactly two prime factors since $y<3b_n^*$. Both have size below $2b_n^*$, so both prime indicators equal their rough indicators. Order them by size and apply Lemma~\ref{lem:middle_prime_four}. In the last product divide the factors of $z$ into two nonempty groups as in \DLT{marked_placements_deletion_terms}. Join the larger group to $x$ and the smaller to $y$. The two sums exceed $a_n$ by Lemma~\ref{lem:middle_prime_size}. This gives the bilinear estimate in each required range.

The new cuts on $s,t$ and $s+t=y$ use only boundaries below $.445$. All other cuts, repetitions and the independent mean are treated as in Lemma~\ref{lem:triple_beyond_cutoff_entries}. The three terms together recover the original prime indicators on the removed set, giving the claimed diagonal and zero on distinct rows.
\end{proof}

\begin{definition}[Mass of the extended regions]\label{def:middle_prime_mass}
Define $b_n''$ by the lower sum in \DHLdef{def:triple_beyond_cutoff_mass} on the entire removal in \DHLdef{def:middle_prime_regions}, and set it to zero for $n>171$. Use $v:=10^5\phi_n^*$ before this removal.
\end{definition}

\begin{lemma}[Diagonal decrease from the middle prime]\label{lem:middle_prime_mass}
The decrease from $\phi_n^*$ is at least $10^{-17}b_n''$ at each position, and $\sum_n b_n''=37852196240246520$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:triple_beyond_cutoff_mass}. The same two-block formula holds throughout since $x\ge\ell_{M(n)}\ge.2195>b_n^*$ and $z<a_n<u_{M(n)}$. For $M(n)=175$ the cut is $\ell_{175}=439/2000$ by Definitions~\ref{def:six_further_shifts} and~\ref{def:marked_placements_positions}. The new test includes the former three-prime removal since $Z>Y$. We count its full mass only once.

For $k=1,2$ use $D\ell_{M(n)}\le X\le\lfloor D\widehat\eta_n\rfloor-1$. With $Z:=D-k-X-Y$ the admissible integers $Y$ are given by
\[
\begin{aligned}
 Y&\ge\max(X+1,D-k-X+1-\lfloor Da_n\rfloor),\\
 Y&\le\min(\lfloor(D-k-X-1)/2\rfloor,D-k+X-1-\lfloor2Da_n\rfloor).
\end{aligned}
\]
The second upper bound is $2X+Z>2Da_n$. Summing first over $Y$, then $X,k,n$ gives $315488146$ triangles. The floors in \DHLdef{def:triple_beyond_cutoff_mass} give $b_{110}''=119870760518745$, $b_{171}''=118768056978$, the stated total and $\sum_n nb_n''=2063296166213141476$.
\end{proof}

\begin{definition}[Reciprocals after both removals]\label{def:middle_prime_increments}
For $3\le n\le244$ use $s_n,c_n$ of \DHLdef{def:first_class_reciprocal_increments} and define
\[
 t_n':=s_n+b_n'',\qquad e_n'':=10^{-14}\lfloor\frac{10^{23}t_n'}{c_n(10^8c_n-t_n')}\rfloor,\qquad y_i'':=\sum_n e_n''g_{in}.
\]
\end{definition}

\begin{lemma}[Reciprocal and weighted bounds]\label{lem:middle_prime_weighted}
The projection differences admit $f_n+e_n''$, and $\sum_i\mu_i y_i''R_i^2\ge51418103411575075593374297085597=:D''$.
\end{lemma}
\begin{proof}
Write $V:=10^{-9}v'_n$, $C:=10^{-9}c_n$ and $t:=10^{-17}t_n'$. By Lemmas~\ref{lem:first_class_diagonal_decrease} and~\ref{lem:middle_prime_mass} the two removals are disjoint in the lower sums. The prime atom remains. Thus $1\le V-t\le C-t$ by \DLT{added_degree_costs_reciprocal_bounds}. Keeping the reduced denominator gives
\[
 (V-t)^{-1}-f_n=\frac{t}{V(V-t)}\ge\frac{t}{C(C-t)}\ge e_n'' .
\]
Using Lemma~\ref{lem:first_class_reciprocal_estimates} for $s_n$ and summing the new integer floors with $H_n$ of \DHLdef{def:ordered_difference_sums} gives
\[
\begin{aligned}
 10^{14}\sum_n e_n''&=32893365377477,\\
 10^{14}\sum_n ne_n''&=2107764002791707,\\
 10^{14}\sum_n H_ne_n''&=556662916587532616073184838893466.
\end{aligned}
\]
Insert these three sums in the affine bound of Lemma~\ref{lem:ordered_difference_affine}, as in Lemma~\ref{lem:triple_beyond_cutoff_weighted}, and round down to obtain $D''$.
\end{proof}

\begin{definition}[Comparison with the middle prime expanded]\label{def:middle_prime_comparison}
In \DHLdef{def:ordered_refined_projection} use the multiplier of \DHLdef{def:middle_prime_regions}, the reciprocals of Lemma~\ref{lem:middle_prime_weighted} and the amplitude multiplier $1+v$ with $v:=17646/10^8$ relative to Lemma~\ref{lem:ordered_exponent_score}.
\end{definition}

\begin{lemma}[Score with the extended regions]\label{lem:middle_prime_score}
\DHLdef{def:middle_prime_comparison} gives
\[
 10^{36}P\ge997900807985569051475358749072822031 .
\]
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:middle_prime_entries} and~\ref{lem:middle_prime_weighted} the projection recovery in Lemma~\ref{lem:first_class_reward_gain} saves at least $y_i''$ per squared amplitude on $A$. All other rewards and the exterior charges remain unchanged. Apply the amplitude calculation of Lemma~\ref{lem:ordered_refined_score}. The gain over Lemma~\ref{lem:ordered_exponent_score} in units of $10^{-36}$ is at least
\[
\begin{aligned}
 &\lfloor(1+v)^2D''-291442384678189353365990467855687295v^2\rfloor\\
 &=51427176518366832037351548734808 .
\end{aligned}
\]
Adding this to $997849380809050684643321397524087223$ proves the bound.
\end{proof}

\begin{definition}[A grade-two exterior class]\label{def:grade_two_exterior_class}
In \DHLdef{def:middle_prime_comparison} take $V_2$ from $W$ at $j>J$ in grade two with $n(.055)\le1$ and $S_k\ge1.5b_{k+1}$ for $0\le k<8$. Use the ordinary levels and positions of $V$ with $C_{V_2}:=D_{V_2}:=E_{V_2}:=14482$. Keep all row parameters and prices.
\end{definition}

\begin{lemma}[Large primes on the new class]\label{lem:grade_two_exterior_factors}
On $A,V_2$ at $H\ge\max(t_i+t_j,.51844)$ we have $D(1,H)$ and order three at the same width after removing all primes above $x^{.05}$.
\end{lemma}
\begin{proof}
Let $Q$ be the retained modulus and $F:=\prod_{p\mid Q,\ p>x^{.05}}p$. At the pivots through $.05$ required in \DHLdef{def:mixed_comparison_density_condition}, take the first $k$ with $b_{k+1}\ge\lambda$, where $\lambda$ is the pivot exponent. The two size tests supply at least $3\lambda$ strictly below the pivot in the two lists. The inclusive tail of $Q$ is bounded by the sum of their inclusive tails, even with repetitions. The smaller primes of $Q$ survive removal. This gives the order-three assertion by Lemma~\ref{lem:rescaled_factors_insertion_at_any} as in \DLT{total_tail_removal}.

On the new side $t_j-S_7\le.296-.075=.221$. In particular these grade-two lists already pass the $W$ test. Above $.05$ a contributing $A$ tail plus the pivot costs at most $.2606$ by Lemma~\ref{lem:ordered_exponent_density}. Thus the inclusive tail plus the pivot is at most $\max(.2606+.221,.296+.1705)<.51844$, using the second bound when $A$ is absent. This proves single density.

Assign each prime in $F$ to one supplying side, writing $F=F_AF_2$. The first product has at most two primes, of exponents at most $.0985,.0739$ when both occur, and at most $.1303$ otherwise. Grade two supplies a rescaled exponent above $.1303$, hence a physical exponent above $.1303-h$ by \DLT{total_tail_masses_without_exterior_triple_charge}. Three physical exponents above $.05$ would cost more than $.1303-h+2(.05)>.221$. Thus $F_2$ has at most two primes with respective bounds $.1705,.055$ by the grade cap and the count test. In particular $\log_x F\le.1643+.221$ by Lemma~\ref{lem:ordered_exponent_density}.
\end{proof}

\begin{definition}[Heights for the new class]\label{def:grade_two_exterior_heights}
For $0\le p\le244$ put $H:=.52328+ph$ and $g_p:=.4$ at $p=0$, $g_p:=.41959+4ph$ otherwise. Use \DHLdef{def:distribution_ranges_subdivisions} with $\epsilon:=10^{-6}$. Let $\gamma$ denote the shorter exponent and $\theta:=\log_x Q$.
\end{definition}

\begin{lemma}[Divisor allocation on grade two]\label{lem:grade_two_exterior_allocation}
For $A,V_2$ with $i+j\le14482+p$, the bilinear estimate holds for $g_p-10^{-7}\le\gamma\le1/2$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:grade_two_exterior_heights}. Below $.49999$ use the classical range of \DLT{divisor_discrepancy_bilinear_estimate}. Up to $v=.501$ use its order-one case with Lemma~\ref{lem:grade_two_exterior_factors}. For $\sigma:=.5-g_p+10^{-7}$ both $68\omega+14\delta$ and $54\omega+15\delta+5\sigma$ are below $.862$ by substitution at $v=.49999,.5,.501$ for $0\le p\le244$.

Above $.501$ use the products of Lemma~\ref{lem:grade_two_exterior_factors}. Put the smaller prime of $F_A$ in $F_q$ if there are two and $\gamma\le.425$, and put $F_q:=1$ otherwise. Set $F_r:=F/F_q$, $\zeta:=\log_x F_q$. Split $Q/F=r_0q_0$ with both factors singly dense at width $x^\delta$, at upper exponent $\gamma-\epsilon-\log_x F_r$ for $r_0$. This is positive since $\log_x F\le.3853$, and fits since $\gamma+\zeta\le.5<\theta$. Define
\[
 r:=F_r r_0,\quad q:=F_q q_0,\quad e':=\gamma-\log_x r,\quad
 h_0:=2\theta-1+e',\quad T:=\gamma-2h_0-\epsilon .
\]
Thus $\epsilon\le e'\le\delta+\epsilon$. Take both divisors from $q_0$ at upper exponent $h_0/2+\delta+\epsilon$, taking $q_0$ itself when smaller. The product exponent minus $h_0$ satisfies $\epsilon\le\xi\le2(\delta+\epsilon)$ as in \DLT{degree_dependent_split}, since the whole choice gives $1-2(\gamma+\zeta)+e'$.

For $d\mid r$ keep $F_r$ if its exponent is at most $T$. Otherwise omit one prime of exponent $w$ as follows.
\begin{itemize}
\item If two primes of $F_A$ remain in $F_r$, then $\gamma>.425$. Omit the smaller. Here $w\le.0739$ and the retained exponent is at most $.0985+.221=.3195$.
\item Otherwise $F_2$ has two primes since $.1303+.1705=.3008<T$. Omit the smaller. Here $w\le.055$ and the retained exponent is at most $.3008$.
\end{itemize}
Put $w:=0$ without omission. Fill from $r_0$ to $\min(T,\gamma-e'-w)$ as in \DLT{degree_dependent_split}. The retained exponent fits both targets by the bounds below and $2h_0>e'$. Hence
\[
 \epsilon\le\rho:=\gamma-2h_0-\log_x d\le\delta+\max(\epsilon,w+e'-2h_0).
\]
For $w\le.055$ we have $T>.30679$, $\gamma-e'-w>.32267$. For $\gamma>.425$ and $w\le.0739$ the bounds are $.32638,.32744$ respectively. In both ranges
\[
\begin{aligned}
 4h_0-2\gamma+.5+(3\xi+\rho)/2&<-.1102,\\
 10h_0-5\gamma+1.5+2.5(\xi+\rho)&<-.0176.
\end{aligned}
\]
To verify, for each integer $p$ substitute $v=.501,H$, $\theta=v\pm\epsilon$, $e'=\epsilon,\delta+\epsilon$ and the upper bounds on $\xi,\rho,w$. Take $\gamma=g_p-10^{-7}$ in the first range and $\max(.425,g_p-10^{-7})$ in the second. Each upper test is a maximum of affine expressions decreasing in $\gamma$. The same endpoints give $\theta+e'<2\gamma$, $2\theta-\gamma+e'<.647$ and $2h_0+\delta+\epsilon<\gamma$.

Freeze the targets in dyadic blocks and take the largest divisors below them in $r$ and $q$ respectively. The witnesses above give the lower bounds up to constant factors, with one choice per argument. The first two savings of \DHLdef{def:divisor_incidence_scale_conditions} are $\xi,\rho$ and the last two powers are bounded as displayed by the calculation of \DLT{distribution_ranges_bilinear_range}. Apply \DLT{divisor_incidence_two_divisors}.
\end{proof}

\begin{lemma}[Prime entries through degree $14482$]\label{lem:grade_two_exterior_prime}
For $V_2$ the limiting prime entry vanishes whenever $i+o_g+j\le14482$.
\end{lemma}
\begin{proof}
On $A$ use $14482h=.523275390625<.52328$. Work on the common family of retained moduli of this pairing. Apply the signed part of the proof of Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates} at $H=.52328$ with $a:=.41365$, $c:=.41366$, $I_0:=.35$. Its decomposition parameters and smooth inequalities are unchanged. Both smooth inputs use only single density by Lemmas~\ref{lem:single_smooth_factor_estimate} and~\ref{lem:factor_support_three_smooth_factors}, available by Lemma~\ref{lem:grade_two_exterior_factors}. For a smooth exponent between $.5$ and $.54$ take the complementary group, and above $.54$ use direct counting as in \DLT{distribution_ranges_one_smooth_variable}. For every bilinear input, including the removal of ordered products with a pair reaching $a$, use Lemma~\ref{lem:grade_two_exterior_allocation} at $p=0$. These are precisely the inputs to Lemma~\ref{lem:harman_decomposition} and the subsequent ordered error calculation. This gives the discrepancy estimate for $\mathbf1_{\mathbb P}-b_2$.

On $b_2$ group the two largest primes. Their exponent is at least two fifths of the total and below $.41365$. Each prime exceeds $x^{.1727}$ up to endpoint conventions by excluding two disjoint pairs. Use Lemma~\ref{lem:grade_two_exterior_allocation} again down to $.4-10^{-7}$. The box coefficients satisfy the auxiliary estimate by fixing the other primes in each group as in Lemma~\ref{lem:ordinary_lifts_signed_estimate}. Apply Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} for boundary boxes and repetitions and \DLT{divisor_weight_discrepancy} for the retained weights. Adding back $b_2$ gives the prime estimate throughout the same range.

On $B'$ the unshifted sum is at most $14482-183<14348$, so the order-one prime estimate applies by the $B',W$ tail calculation of Lemma~\ref{lem:earlier_pivot_two_factors_in_second_short_class}. On $Z$ use $14482-646<13837$. The extra cuts have null boundary by Lemma~\ref{lem:mixed_comparison_splitting_lists}. The primitive means vanish by disjointness as in Lemma~\ref{lem:ordinary_lifts_exterior_entries}.
\end{proof}

\begin{lemma}[Ordinary cost alone]\label{lem:grade_two_exterior_comparison}
In \DLT{five_prime_seven_pieces} the new column $V_2$ requires only the ordinary part of the $V$ cost. The row gains of Lemma~\ref{lem:middle_prime_score} remain valid.
\end{lemma}
\begin{proof}
For a selected row $i+o_g\le k$ the $V_2$ entry is zero at $k+j\le14482$ by Lemma~\ref{lem:grade_two_exterior_prime}. At $k+j>14482$ put the column in $Y_0$ with the $V$ lift. Thus no marked square contains it. Keep the same seven positive prices and the same quadratic penalties on the rows, even for a piece from which a column was removed.

For the ordinary intersections $V_2$ has the $W$ tail bound, retained cap $.1705$ and the same levels as $V,W$. The calculations against $A,B'$ of \DLT{terminal_short_rows_intersections_and_mixed_tests} use single density with this tail bound. Against $U$ use Lemma~\ref{lem:exterior_divisor_ordinary_intersections}. The other ordinary intersections have the same level bounds as for $W$ at each degree. The retained cut is fixed before the assignments and the new class has no larger degree support than the old $W$ lift.

For the mixed pairs on $A$ at $p:=\min(m,n)$ use Lemma~\ref{lem:grade_two_exterior_allocation} up to $14482+p$. At the original height $(14482+p)h$ the smooth estimates on $V$ need only single density. Indeed \DLT{distribution_ranges_one_smooth_variable} uses one divisor and the complementary bilinear range. For three factors the $V$ calculation of \DLT{distribution_ranges_three_smooth_variables} uses its first extraction and the fourth moment, with no condition on the complement. Thus Lemma~\ref{lem:grade_two_exterior_factors} suffices at the same heights, including the fourth moment bounds of Lemmas~\ref{lem:triple_beyond_cutoff_powers} and~\ref{lem:middle_prime_ranges}. On $B'$ the unshifted bound $14482+p-183<14386+p$ permits the old $W$ calculation.

The assignment sums and the balanced deletions of Lemmas~\ref{lem:marked_placements_mixed_entries} and~\ref{lem:all_short_positions_mixed_entries_at_each_integer} therefore apply with the new cuts. In Lemmas~\ref{lem:first_class_refined_entries}, \ref{lem:triple_beyond_cutoff_entries} and~\ref{lem:middle_prime_entries} use the same substitution at each required position. For the three labels and the split middle label of Lemma~\ref{lem:middle_prime_four} take $p=n$ on $A,V_2$. The short diagonals and the projection supports of \DLT{added_degree_costs_comparison_on_supports} are unchanged in form. The ordinary square thus gives the $V$ rate before marked charges. Neither the short masses nor the row denominators used in the two projection removals change.
\end{proof}

\begin{definition}[Grade-two count and tilt]\label{def:grade_two_exterior_charges}
Put $a:=.1303$, $c:=.1705$, $f:=.055$, $D_*:=D_{j,2}$. Define $R_j$ by \DHLdef{def:distribution_profile_bivariate_charge} with $D_*$ and cap $c$ in place of $D_{i,1},c_1$, using $a,f$ also in \DHLdef{def:distribution_profile_distinct_factors}.
\end{definition}

\begin{definition}[Eight failure charges]\label{def:grade_two_exterior_tilts}
For $0\le k<8$ take $T$ of \DHLdef{def:initial_threshold_restricted_size_tests} at test $k$ with \DHLdef{def:profile_evaluation_rounding}. Set $U_0:=T(c)$, $L_0:=\min(U_0,T(f))$, $V_0:=\min(U_0,p_c^+-p_a^-)$. In \DHLdef{def:mixed_evaluation_failure_sums} use threshold $1.5b_{k+1}$ and the smaller upper integer for $D_*(U_0)$ and $1024(D_*(L_0+V_0/1024)-D_*(L_0))$. Denote the charge by $Z_{jk}$.
\end{definition}

\begin{lemma}[Grade-two mass]\label{lem:grade_two_exterior_mass}
Let $z_j$ be the grade-two floor of \DHLdef{def:exterior_partition_central_endpoints}. Then $M_0m_{jV_2}\ge d_j^*:=(z_j-R_j-\sum_{k=0}^7 Z_{jk})_+$ and $\sum_{j>J}d_j^*=49813033490697723461704327064313$.
\end{lemma}
\begin{proof}
On grade two some rescaled factor exceeds $a$. If $n(f)\ge2$, another exceeds $f$. For two different coordinates use the linear terms of Definition~\ref{def:grade_two_exterior_charges}. In one coordinate of cell index $u$, the ordered pair integral is at most
\[
 \min\{(uh-a-f)_+^2/(2af),\ (c^2-a^2)(c^2-f^2)/(4ac^2f)\}
\]
by the triangle and rectangle estimates of \DLT{profile_evaluation_grade_one_count}. Consequently the positive mixed difference covers the count failure.

On the remaining lists there is exactly one coordinate containing a factor above $a$. Its tilted probability is at most $V_0$ since the tilt is at most one and the unrestricted tilted input is at most $U_0$. Every other coordinate is bounded by $L_0$, by the renewal estimate in Lemma~\ref{lem:mixed_evaluation_size_charges} at the two caps. The proof uses only $1<\lfloor b_k/\epsilon_k\rfloor<\lceil f/\epsilon_k\rceil$ and $b_k<f<c$ for these inputs. After freezing the grade-two squared marginal, the coefficient of $t$ in $D_*(L_0+tV_0)$ therefore suffices. All higher coefficients are nonnegative. The positive difference bounds the linear coefficient as in Lemma~\ref{lem:initial_threshold_restricted_charge}. The unrestricted charge also suffices. Subtract all eight charges after the count charge. No further tail test is needed by Lemma~\ref{lem:grade_two_exterior_factors}.

For reproducibility use the recurrence of \DLT{degree_masses_mass_and_budget} at $a,c,f$. At each of the $8193$ cell indices round the three positive count nodes and each $L_0+V_0/1024$ upwards in units of $1/Q$, keeping $L_0$ exact. The three count lists and the eight triples of tilt lists have entries in $[0,1.04]$ by integer comparison. Contract with the grade-two erased heights of Lemma~\ref{lem:radial_pair_budget}. Each absolute numerator, including the mixed and first differences after multiplication by $10^4$ and $1024$ respectively, is below $2I_0'$ at every degree. The sums of absolute multipliers are $40000$ and $2048$, so use Lemma~\ref{lem:mixed_widths_precision_of_central_sums} and \DHLdef{def:mixed_widths_directed_endpoints} before multiplying by the failure factors. The sums from $7099$ through $7300,7500,7700,7900,8192$ are respectively
\[
\begin{gathered}
28560662921189714518920638069260,\quad45557125464511533465678709672257,\\
49713011534641651470870593171722,\quad49812972849160830083802615215932,\\
49813033490697723461704327064313.
\end{gathered}
\]
There are $1083$ positive entries.
\end{proof}

\begin{lemma}[Score with a grade-two prime range]\label{lem:grade_two_exterior_score}
Definition~\ref{def:grade_two_exterior_class} gives
\[
 10^{36}P\ge997956489078063388250021941958737254.
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:grade_two_exterior_comparison} with the $7063$ factors of Lemma~\ref{lem:three_prime_endpoint_score}. Write $c_{j2}$ for the rounded $V$ cost omitting the entire marked sum in \DLT{separate_factor_prime_score}. Retain each ordinary term with its original upward rounding at $10^{-24}$. Thus $0\le c_{j2}\le c_{jV}\le c_{jW}$. Begin with the old cumulative floors of Lemma~\ref{lem:ordered_exponent_masses} and let $\lambda_{js}$ be the original differences of \DHLdef{def:radial_pair_integer_masses}.

First charge $V_2$ as $W$ in the summation by parts. The new mass is disjoint from $U,V$ by grade and from $W'$ by the size test. Thus we can deduct $(c_{jW}-c_{j2})d_j^*/10^{24}$ in integer mass units by Lemma~\ref{lem:grade_two_exterior_mass}, without comparing $c_{j2}$ with the $U$ rate. Equivalently replace the old $W$ product ceiling by
\[
 \lceil c_{j2}d_j^*/10^{24}\rceil+
 \lceil c_{jW}(\lambda_{jW}-d_j^*)/10^{24}\rceil
\]
when rounding the two products separately. At every degree $d_j^*\le\lambda_{jW}$. Summing the two new ceilings from $J+1$ to $N$ gives respectively
\[
34729713783215288066371746235676,\qquad
9349734242255783802982365622721.
\]
The $U,V,W'$ costs and all three row rewards are unchanged. In integer units the old $W$ charge of Lemma~\ref{lem:ordered_exponent_score} and the saving after subtracting the two new charges are respectively
\[
99760540519807846532546997773620,\qquad
55681092494336774663192885915223.
\]
Add the saving to the score of Lemma~\ref{lem:middle_prime_score}, which already includes the expanded middle label.
\end{proof}

\begin{definition}[A later prime cutoff]\label{def:later_grade_two_cutoff}
In Definition~\ref{def:grade_two_exterior_class} use $C_{V_2}:=D_{V_2}:=E_{V_2}:=14523$. On $Z$ at $i>6419$ support the interval coefficients on $k\ge i+686$, using zero amplitude when this set is empty. Keep the same masses, prices and short projections.
\end{definition}

\begin{lemma}[Bilinear estimates at the later cutoff]\label{lem:later_grade_two_bilinear}
Lemma~\ref{lem:grade_two_exterior_allocation} holds through $i+j\le14523+p$ at $H:=(14523+p)h$.
\end{lemma}
\begin{proof}
Use the subdivisions of Definition~\ref{def:grade_two_exterior_heights} with the new $H$, including $.513$. The direct tests through $.501$ are below $.885$. Above $.501$ make one change to Lemma~\ref{lem:grade_two_exterior_allocation}. When $\gamma\le.425$, if $F_A$ has two primes put its smaller prime in $F_q$ as before. If $F_A$ has at most one and $F_2$ has two, put the smaller prime of $F_2$ in $F_q$. Otherwise put $F_q:=1$. For $\gamma>.425$ keep $F_q:=1$ throughout. Thus $\gamma+\zeta\le.5$ and the split and the two divisors of $q$ satisfy the same bounds.

For $\gamma\le.425$ the exponent of $F_r$ is at most $\max(.0985+.221,.1303+.1705)=.3195$. At $p=0$ and $v\le.513$ there is no omission in forming $d$, since
\[
 T\ge .3999999-2(14523h+.513-1+44\epsilon)-\epsilon>.32439.
\]
Here $h_0\le H+v-1+44\epsilon$ by the bounds on $\theta,e'$. Elsewhere in this range of $\gamma$, if $F_r$ exceeds the target then two primes of $F_2$ remain. Omit the smaller, of exponent at most $.055$, leaving at most $.3008$. For $\gamma>.425$ use both omission rules of Lemma~\ref{lem:grade_two_exterior_allocation}, leaving at most $.3195$. In all cases fill to the smaller target there.

For clarity, write $P_1,P_2$ for the two incidence powers in that proof. The following bounds include both targets.
\[
\begin{array}{c|rrrr}
 &T>&\gamma-e'-w>&P_1<&P_2<\\ \hline
 \gamma\le.425&.30088&.33320&-.10162&-.00410\\
 \gamma>.425&.32047&.32596&-.13100&-.05307
\end{array}
\]
For each $0\le p\le244$ take $v=.501,.513,H$, $\theta=v\pm\epsilon$, $e'=\epsilon,\delta+\epsilon$ and $\gamma=g_p-10^{-7}$ or $\max(.425,g_p-10^{-7})$ in the two rows. In the first row use $w=0$ on the no-omission interval and $.055$ elsewhere, including $.513$ in both calculations at $p=0$. In the second use $.0739$. Substitute $\xi=2(\delta+\epsilon)$ and $\rho=\delta+\max(\epsilon,w+e'-2h_0)$ for upper bounds. The endpoint tests also give $\theta+e'<2\gamma$, $2\theta-\gamma+e'<.650$ and $2h_0+\delta+\epsilon<\gamma$. Affinity on each branch gives the estimates throughout, so \DLT{divisor_incidence_two_divisors} applies with the same dyadic choices.
\end{proof}

\begin{lemma}[Prime pairs at the later cutoff]\label{lem:later_grade_two_primes}
For each selected row with nonzero coefficient at $k$, the limiting prime entry against $V_2$ vanishes for $k+j\le14523$.
\end{lemma}
\begin{proof}
On $A$ use Lemma~\ref{lem:grade_two_exterior_factors} at $H:=14523h=.5247568359375$. Repeat Lemma~\ref{lem:grade_two_exterior_prime} with Lemma~\ref{lem:later_grade_two_bilinear} at $p=0$. For the decomposition set $\bar\omega:=\max(\omega,.01)$ as in Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates}. The four parameter checks depending on height are
\[
\begin{aligned}
 .25+7\omega+2\delta&<.33674,& .41365+.5+2\omega&<.939,\\
 1/30+56\bar\omega/15+4\delta/15&<.07957,&108\bar\omega+2\delta&>1.08 .
\end{aligned}
\]
The first three follow at $v=.49999,.5,.52,H$ by affinity or convexity, and the fourth follows from $\delta>0$. Thus the smooth inputs still hold at $I_0=.35$, $c=.41366$, and the largest pair still lies in the bilinear band on adding back $b_2$. On $B'$ use $14523-183=14340<14348$ as in Lemma~\ref{lem:grade_two_exterior_prime}.

On $Z$ with $i>6419$ the new support gives $i+j\le14523-686=13837$, in the classical range. Otherwise we have $i+j\le14523-646=13877$. We prove single density at $.51844$ for these pairs. The size tests on $V_2$ alone suffice through $.075$ by Lemma~\ref{lem:grade_two_exterior_factors}. At a higher pivot at most one factor contributes from $V_2$. If at most one also contributes from $Z$, the inclusive tail plus pivot costs at most $3(.1705)=.5115$. With two or more on $Z$, the pivot costs at most $t_i/2$. The inclusive tail plus pivot then costs at most
\[
 .1705+3(6419h)/2=.51840478515625<.51844.
\]
Apply Lemma~\ref{lem:rescaled_factors_insertion_at_any} and the order-one prime estimate of Lemma~\ref{lem:mixed_distribution_prime_and_signed_estimates}, since $13877h<.51844$. The independent mean is zero as before.
\end{proof}

\begin{lemma}[Mixed estimates at the later cutoff]\label{lem:later_grade_two_mixed}
The mixed vanishing ranges on $V_2$ in Lemma~\ref{lem:grade_two_exterior_comparison} extend through $r+j\le14523+\min(m,n)$.
\end{lemma}
\begin{proof}
Write $p:=\min(m,n)$, taking $m=244$ for the base. On $B'$ the unshifted bound $14340+p$ lies within $14386+p$ for $W$. On $A$ take $H:=(14523+p)h$. Use Lemma~\ref{lem:later_grade_two_bilinear} and the first extraction by Lemma~\ref{lem:grade_two_exterior_factors}. For one smooth variable the height is smaller than $(14664+p)h$, so the estimate with $I_p$ of \DLT{short_roughness_rough_expansion_at_two_positions} applies.

For three smooth variables use $a_p$ with $w_*:=\widehat\eta_p-\lambda_p$. In the three-part alternative of \DLT{short_roughness_rough_expansion_at_two_positions} the residual exponent is below $\eta_q-\lambda_p$ for $q:=\min(m,M(n))$. Since $q\ge M(p)$ and $\eta_{M(p)}\le\widehat\eta_p$ by Lemma~\ref{lem:exterior_projection_marked_factors_in_mixed_entry}, this lies in the stated range. The three-label terms of Lemma~\ref{lem:middle_prime_entries} use the same range at $p=n$.

Take $s_0:=.265$. The central and moving maxima in \DLT{distribution_ranges_power_savings} are below $-.01463$ and $-.00335$ respectively, and $1-\theta-s-w>.08078$. To check these inequalities substitute $1\le p\le244$, $v=.49999,.5,H$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$, $w=0,w_*$ and $z=0,2w-s$. For the moving maximum take each of the seven entries of $\mathcal D_4$ in \DHLdef{def:distribution_ranges_fourth_moment_powers}. Both upper maxima occur at $p=162$. The endpoint calculation applies throughout by affinity at fixed indices. Thus the fourth moment with the first divisor suffices by \DLT{distribution_ranges_three_smooth_variables}. All label cuts and cancellations in Lemma~\ref{lem:grade_two_exterior_comparison} are unchanged. This proves the claim.
\end{proof}

\begin{lemma}[Score at degree $14523$]\label{lem:later_grade_two_score}
\DHLdef{def:later_grade_two_cutoff} gives
\[
 10^{36}P\ge997967003055402401134854676700988043.
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:later_grade_two_primes} on the omitted columns. On a remaining $V_2$ column set $c:=14524-j$ and use its original $35$ positions. For $c\le K$ put
\[
 p_m:=\begin{cases}\min(c,b(c+m)+1)&c+m\le K,\\ c&c+m>K,\end{cases}
 \qquad Q_m:=X_c^2/X_{p_m}.
\]
By Lemma~\ref{lem:later_grade_two_mixed} a nonzero limiting entry requires $r\ge c+\min(m,n)$. Hence on $A,B'$ the short support starts at least at $c$ for $n<m$ and at least at $b(c+m)+1$ otherwise, by Lemma~\ref{lem:three_prime_endpoint_comparison}. The base has the first bound. Thus each coefficient is constant on the required projection support. The indices increase weakly to $c$ since $d(r)\le244$. The ordinary intersections remain valid since the degree support only shrinks. Use the original rounding at $10^{-24}$ on each $(Q_m-Q_{m^-})/\gamma^*_{\eta_m}(y)$, starting at zero, and zero cost at $c>K$.

On the delayed $Z$ rows restrict the minimization in Lemma~\ref{lem:independent_choices_in_seven_squares} to the indicated intervals. There is no short projection and the marked penalty is zero by the cutoff $.4$ in \DHLdef{def:five_prime_class_cutoffs}. Thus for $6419<i\le6587$ use
\[
 T_i:=10^{-24}\sum_{i+686\le k\le K}\lfloor10^{24}\omega_k/(1-z_i)\rfloor,
 \qquad R_i:=T_i/(1+T_i).
\]
The former row calculation still applies to $i\le6419$. This restriction only decreases the third row reward, preserving the order needed for the short mass differences. Round $R_i$ down at $10^{-24}$ before the product floor. Keep the $7063$ factors fixed. Neither the short recovery on $A$ nor the $U$ multiplier changes.

Use $d_j^*$ from Lemma~\ref{lem:grade_two_exterior_mass} in the two product ceilings of Lemma~\ref{lem:grade_two_exterior_score}. At all $1094$ degrees the new ordinary rate is at most the $W$ rate. Summing the $V_2$ product ceilings and the $Z$ reward floors respectively gives
\[
23205221759874334098367177246766,\qquad
57110759229663196919478693760755.
\]
All other products are unchanged. Relative to Lemma~\ref{lem:grade_two_exterior_score}, the increase in the score floor in integer units is
\[
\begin{aligned}
 &(34729713783215288066371746235676-23205221759874334098367177246766)\\
 &\quad -(58121273913991266054748520498876-57110759229663196919478693760755)\\
 &=10513977339012884832734742250789,
\end{aligned}
\]
where the first difference is the reduction in the exterior charge and the second is the cost of delaying the last rows. Adding the increase gives the result.
\end{proof}

\subsection{Nested divisors for the three-prime terms}

\begin{definition}[Upper cut on the smallest prime]\label{def:nested_prime_smallest}
In \DHLdef{def:middle_prime_regions} replace $\widehat\eta_n$ only in the test on $X+1$ for $3\le n\le162$ by
\[
 \eta_n^+:=\min(.290750-.000380n,.290820-.00038775n,2\lambda_n-.00001).
\]
Keep every cutoff on the exterior projections unchanged.
\end{definition}

\begin{lemma}[Extraction at the intermediate heights]\label{lem:nested_prime_divisors}
On $A,U$ at $H:=(14664+n)h$, $3\le n\le162$, the sixth moment powers admit $11w/12$ in place of $6w/7$ for $0\le w\le\eta_n^+-\lambda_n$.
\end{lemma}
\begin{proof}
Use \DHLdef{def:distribution_ranges_subdivisions} and put
\[
 s_0:=\max(.260962+.0000294n,.260789+.00004795n),\qquad Y:=x^\delta.
\]
By Lemmas~\ref{lem:ordered_exponent_density} and~\ref{lem:ordered_exponent_divisors} the product $F$ of primes of $Q$ above $x^{.05}$ splits as $DR$ with $\log_x D\le.2606$, $\log_x R\le.1495$ and $Q/F\in D_3(Y)$. Since $.2606<s_0\le.268557$ and $s_0+.1495<\theta$, fill $D$ from $Q/F$ to the upper target $x^{s_0}$ as in \DLT{total_tail_two_nested_divisors_after_extraction}. This gives exponent $s\in[s_0-\delta,s_0]$ and leaves $m\in D_2(Y)$ in $Q/F$. We have
\[
 \log_x(Ym)\ge H+.000040-s_0-.1495>11w/12+.0005973.
\]
Indeed $\theta+\delta\ge H+.000040$ and the minimum difference from $11(\eta_n^+-\lambda_n)/12$ in the second comparison occurs at $n=3$.

For $M:=x^w$ choose $e_0\mid m$ at upper target $M^{5/12}$ leaving a singly dense quotient. In that quotient choose $d_0/e_0$ at upper target $M^{11/12}/e_0$, which lies between $1$ and $Ym/e_0$. Thus $e_0\mid d_0\mid mR$ satisfy Definition~\ref{def:moving_moment_nested_divisors} before removing the factors $bgf,bgf'$ on the two sides. Choose a witness for each reduced modulus. By Cauchy--Schwarz in the six labels and Lemma~\ref{lem:moving_moment_removal} on each side, the complete correlations of Lemma~\ref{lem:extended_degree_nested_divisors_in_moving_rows} have the same bound here,
\[
 \ll_* (U')^4M^3+(U')^3M^6bg\max(f,f')Y M^{-11/12}.
\]
Taking the cube root in the nonzero determinant term gives $w$ and $2w-u/3+(\delta-11w/12)/3$. The factors removed in \DLT{distribution_ranges_three_smooth_variables} have unchanged powers. This proves the substitution.
\end{proof}

\begin{lemma}[Mixed and short estimates at the enlarged cut]\label{lem:nested_prime_entries}
Lemma~\ref{lem:middle_prime_entries} holds with \DHLdef{def:nested_prime_smallest}, including the class $V_2$ of \DHLdef{def:later_grade_two_cutoff}.
\end{lemma}
\begin{proof}
For $3\le n\le162$, substitution gives
\[
 \eta_n^+-\widehat\eta_n\ge.00001625,\qquad 1-2I_n-\eta_n^+>.0002702,\qquad \eta_n^+<2b_n^*.
\]
Thus the proof of Lemma~\ref{lem:middle_prime_size} applies since $2X+Z>2Da_n$ is unchanged. Use the expansion of Lemma~\ref{lem:middle_prime_entries} with Lemma~\ref{lem:middle_prime_four} on the middle split. On $V_2$ use Lemmas~\ref{lem:later_grade_two_bilinear} and~\ref{lem:later_grade_two_mixed} for the balanced and one smooth variable alternatives. Only the three smooth variables require a larger range. There $w<x-\lambda_n<\eta_n^+-\lambda_n$ on mixed pairs and on two $A$ pieces. The other short pairs still have $w<.1$ and $W'$ is classical.

Take $H:=(c+n)h$. Use \DLT{nested_prime_divisors} on $U$, also for two $A$ pieces by Lemma~\ref{lem:ordered_exponent_density} and $2K<14664+n$. In the other rows use the first extraction at $s_0:=.265$. The bounds for \DLT{distribution_ranges_power_savings} are
\[
\begin{array}{c|r|rrr}
 &c&\text{central}&\text{moving}&k\\ \hline
 U&14664&<-.00517&<-.00000257&>.07933\\
 V_2&14523&<-.01458&<-.00333&>.08047\\
 V&14482&<-.01680&<-.00481&>.08195\\
 W&14386&<-.02200&<-.00828&>.08542
\end{array}
\]
For each integer $n$ take $v=.49999,.5,H$, $\delta:=H-v+.000041$, $\theta=v\pm10^{-6}$, $s=s_0-\delta,s_0$, $w=0,\eta_n^+-\lambda_n$ and $z=0,2w-s$. With $u:=\theta-s$, $l:=u-s$, $k:=1-\theta-s-w$, insert each entry of \DHLdef{def:distribution_ranges_sixth_moment_powers} with the substitution on $U$ and of \DHLdef{def:distribution_ranges_fourth_moment_powers} elsewhere. The moving maximum on $U$ is $-2969/1152000000$ at $n=10$. Affinity gives the bounds throughout. \DLT{distribution_ranges_three_smooth_variables} now applies. The label order, cancellations and independent means are as in Lemma~\ref{lem:middle_prime_entries}.
\end{proof}

\begin{definition}[Mass and reciprocal floors]\label{def:nested_prime_floors}
Write $b_n^+$ for the lower sum of \DHLdef{def:triple_beyond_cutoff_mass} over the full removal of \DHLdef{def:nested_prime_smallest}, zero above $171$. Write $e_n^+,y_i^+$ for $e_n'',y_i''$ of \DHLdef{def:middle_prime_increments} with $b_n^+$ replacing $b_n''$.
\end{definition}

\begin{lemma}[Weighted decrease at the enlarged cut]\label{lem:nested_prime_weight}
The projection differences admit $f_n+e_n^+$ and
\[
 \sum_i\mu_i y_i^+R_i^2\ge56146479432044450116011020812635=:D^+.
\]
\end{lemma}
\begin{proof}
Use both bounds on $Y$ of Lemma~\ref{lem:middle_prime_mass}, changing the upper bound on $X$ to $\lfloor D\eta_n^+\rfloor-1$ through $162$. The same two-block formula applies since $x\ge\ell_{M(n)}$ and $z<a_n<u_{M(n)}$. As in Lemma~\ref{lem:triple_beyond_cutoff_mass} the triangles all avoid the preceding roughness and balanced removals. Summing over $k=1,2$ and $3\le n\le171$ gives $339656951$ triangles. Taking the floor on each gives
\[
\begin{aligned}
 b_3^+&=646367036324093,& b_{110}^+&=124190448794796,\\
 \sum_n b_n^+&=41169363201197105,&\sum_n nb_n^+&=2186822582275555023.
\end{aligned}
\]
The prime atom remains, so the reciprocal calculation of Lemma~\ref{lem:middle_prime_weighted} applies with $t_n':=s_n+b_n^+$. Form the floors using Lemma~\ref{lem:first_class_reciprocal_estimates} and the sums $H_n$ of \DHLdef{def:ordered_difference_sums}. This gives
\[
\begin{aligned}
 10^{14}\sum_n e_n^+&=35304824428103,\\
 10^{14}\sum_n ne_n^+&=2191230732838043,\\
 10^{14}\sum_n H_ne_n^+&=611872944767781819205570480063471.
\end{aligned}
\]
By Lemma~\ref{lem:ordered_difference_affine} use the lower bound $10^{23}\sum_n e_n^+(c_0'-nc_1'+c_2'H_n/10^{18})$ as in Lemma~\ref{lem:triple_beyond_cutoff_weighted}. Its integer part gives $D^+$.
\end{proof}

\begin{definition}[Comparison with nested divisors]\label{def:nested_prime_comparison}
In \DHLdef{def:later_grade_two_cutoff} use \DHLdef{def:nested_prime_smallest} on $A$ with the reciprocals of \DLT{nested_prime_weight}. Take the amplitude multiplier $1+v$ relative to Lemma~\ref{lem:ordered_exponent_score} with $v:=19269/10^8$.
\end{definition}

\begin{lemma}[Score with nested divisors]\label{lem:nested_prime_score}
\DHLdef{def:nested_prime_comparison} gives
\[
 10^{36}P\ge997971733177039610654084921081472150.
\]
\end{lemma}
\begin{proof}
The $A$ rows in Lemma~\ref{lem:later_grade_two_score} use the recovery of Lemma~\ref{lem:middle_prime_score}. By Lemmas~\ref{lem:nested_prime_entries} and~\ref{lem:nested_prime_weight} the calculation of Lemma~\ref{lem:ordered_refined_score} applies with $D^+$, since neither the exterior supports nor the other row amplitudes change. The gain over the original $A$ rows in integer units is at least
\[
\begin{aligned}
 &\lfloor(1+v)^2D^+-291442384678189353365990467855687295v^2\rfloor\\
 &=56157298155576351267595929218915.
\end{aligned}
\]
Subtract $51427176518366832037351548734808$ from the lower bound in Lemma~\ref{lem:later_grade_two_score} to remove the former recovery. Adding the new gain proves the claim.
\end{proof}

\begin{definition}[Two parts of a reciprocal increase]\label{def:split_reciprocal_floors}
For $3\le n\le244$ take $b:=b_n^+$ and $e_n^+$ from \DHLdef{def:nested_prime_floors}. With $c_n,v'_n$ as in \DLT{added_degree_costs_reciprocal_bounds} put
\[
 N_n(q):=\lfloor 10^{23}b/(q(10^8q-b))\rfloor,\qquad \xi_n:=(c_n/v'_n)^2.
\]
\end{definition}

\begin{definition}[Increments]\label{def:split_reciprocal_increments}
Set $a_n^\circ:=10^{-14}(N_n(v'_n)-2)_+$ and $r_n^\circ:=e_n^+-10^{-14}N_n(c_n)$. Retain $H_n$ of \DHLdef{def:ordered_difference_sums} with its original interval weights.
\end{definition}

\begin{lemma}[Reciprocal increase on each difference]\label{lem:split_reciprocal_increase}
On $A$ the differences of \DLT{nested_prime_entries} admit $f_n+a_n^\circ+\xi_n r_n^\circ$ with both increments nonnegative.
\end{lemma}
\begin{proof}
Write $V:=10^{-9}v'_n$, $C:=10^{-9}c_n$, $u:=10^{-17}b_n^+$ and $t:=u+10^{-17}s_n$. Lemmas~\ref{lem:first_class_diagonal_decrease} and~\ref{lem:nested_prime_weight} give the upper bound $V-t$ for the diagonal, with $1\le V-t\le C-t$. For $q\ge V$ put $F_q(w):=1/(q-w)-1/q$ for $0\le w\le t$. Then
\[
 F_V(t)-F_V(u)\ge \xi_n(F_C(t)-F_C(u)),
\]
since $(C-w)/(V-w)\ge C/V$ on this interval and $F_q(t)-F_q(u)=(t-u)/((q-t)(q-u))$.

By \DHLdef{def:middle_prime_increments} with $b_n^+$, the number $r_n^\circ$ is the difference of the downward roundings of $F_C(t),F_C(u)$ at $10^{-14}$. It is nonnegative. If $u=0$ it is at most $F_C(t)$. Otherwise its excess over $F_C(t)-F_C(u)$ is bounded above by $10^{-14}$. Computing $c_n$ by \DHLdef{def:added_degree_costs_integer_caps_on_short_norms} and taking the successive prefix maxima of $w_n$ in \DLT{short_roughness_norm_bounds_with_finer_cutoffs} for $v'_n$ gives $100c_n^2\le106(v'_n)^2$ at all $242$ positions. For $b_n^+>0$ the sums of \DLT{nested_prime_weight} give $N_n(v'_n)\ge2$, so $F_V(u)-a_n^\circ\ge2\cdot10^{-14}$. Hence $F_V(t)\ge a_n^\circ+\xi_n r_n^\circ$ in both cases. Since $f_n=1/V$, the square of Lemma~\ref{lem:first_class_reward_gain} admits the stated coefficient.
\end{proof}

\begin{definition}[Interpolation on the upper intervals]\label{def:split_reciprocal_weights}
Retain \DHLdef{def:three_prime_lower_interval_weights}. Multiply the weights of \DHLdef{def:three_prime_upper_interval_weights} by $p_k/10^4$, with $p_k$ linearly interpolated at the nodes of Lemma~\ref{lem:split_reciprocal_prices}. Reset $\rho_k:=\omega_k/F_k$ and $X_j:=\sum_{k\ge j}\omega_k$.
\end{definition}

\begin{lemma}[Positive interval weights]\label{lem:split_reciprocal_prices}
The following nodes preserve the $1009$ positive intervals of Lemma~\ref{lem:three_prime_endpoint_score}.
\end{lemma}
\begin{proof}
Use the pairs $(k,p_k)$ in increasing order,
\[
\begin{array}{r|rrrrr}
 k&6252&6350&6450&6500&6550\\
 p_k&12770&12605&10901&20486&12854\\ \hline
 k&6600&6650&6700&6750&6800\\
 p_k&11218&10336&10227&10157&10150\\ \hline
 k&6850&6900&6950&7000&7050\\
 p_k&10118&10108&10086&10059&10083\\ \hline
 k&7100&7150&7200&7250&\\
 p_k&9998&10031&10009&9878&
\end{array}
\]
Each interpolated value is at least $9878$ by convexity. The assertion follows from Lemma~\ref{lem:three_prime_weight_positivity}.
\end{proof}

\begin{definition}[First part of the comparison]\label{def:split_reciprocal_base}
Use \DHLdef{def:later_grade_two_cutoff} with the removal of \DHLdef{def:nested_prime_smallest} and the weights of Definition~\ref{def:split_reciprocal_weights}. Keep the $7063$ integers $n_{pk}$ of Lemma~\ref{lem:three_prime_endpoint_score}. On $U$ take the levels of \DHLdef{def:exterior_divisor_auxiliary_lengths}.
\end{definition}

\begin{definition}[Row denominator]\label{def:split_reciprocal_row}
On $A$ form $g_{in}^*$ by \DHLdef{def:first_class_tail_differences} with the new $X$ and extend by zero beyond $d(i)$. Set $J_i^\circ:=J_i^*-\sum_{n=3}^{244}a_n^\circ g_{in}^*$ and $R_i^\circ:=(1+1/T_i+J_i^\circ)^{-1}$. Use amplitude $\sqrt{m_{iA}}R_i^\circ$ in the first comparison.
\end{definition}

\begin{lemma}[Score with the first increment]\label{lem:split_reciprocal_base_score}
Definitions~\ref{def:split_reciprocal_base} and~\ref{def:split_reciprocal_row} give $10^{36}P\ge997970214685981842469405391402328334$.
\end{lemma}
\begin{proof}
The support and all degree ranges are unchanged by Lemma~\ref{lem:split_reciprocal_prices}. Use Lemmas~\ref{lem:degree_dependent_comparison}, \ref{lem:ordered_exponent_score} and~\ref{lem:later_grade_two_mixed} with the new positive weights. In each square the factor $10^{-12}n_{pk}$ is admissible by Lemma~\ref{lem:independent_choices_in_seven_squares}. On $A$ use \DLT{nested_prime_entries}. On difference $n$ the gain per squared amplitude is at least $a_n^\circ g_{in}^*$ by Lemmas~\ref{lem:first_class_reward_gain} and~\ref{lem:split_reciprocal_increase}. This gives the denominator in Definition~\ref{def:split_reciprocal_row}. It is at least one by the summation by parts in Lemma~\ref{lem:first_class_reward_gain}, since $f_n+a_n^\circ\le1$ and $g_{in}^*\le h_{n-1}-h_n$.

Compute $X_j$ by backward addition. We obtain $223689<X_{e+1}<223690$. Use the termwise rounding of \DLT{separate_factor_size_bounds} at $10^{-24}$ with the fixed factors. From the upward rounded penalty on $A$ subtract $\sum_n a_n^\circ g_{in}^*$ exactly before taking the reciprocal. Round the rewards down at $10^{-24}$, with the delayed $Z$ support of Lemma~\ref{lem:later_grade_two_score}. At every $e<i\le K$ the rates decrease weakly in the order $A,B',Z$.

On $U$ compute the ordinary sum directly at $y'_j$ by \DHLdef{def:exterior_divisor_ordinary_cost_integers} with the new $X$, zero below $7417$. The first inequality of Lemma~\ref{lem:exterior_divisor_ordinary_columns} applies since each new increment of $Q_m$ is nonnegative. Multiply only the rounded marked sum of \DLT{separate_factor_prime_score} on $U$ by $139000/139015$, valid pointwise before the ceilings by Lemma~\ref{lem:exterior_divisor_marked_columns}. Use the ordinary and marked costs of Lemma~\ref{lem:three_prime_endpoint_score} elsewhere with the separate $V_2$ rule of Lemma~\ref{lem:later_grade_two_score}.

For $J<j\le N$ direct comparison gives $0\le c_{jU}\le c_{jV}\le c_{jW}\le c_{jW'}$ and $0\le c_{j2}\le c_{jV}$, with zero $U$ cost on the overlap. Apply the mass differences of Lemma~\ref{lem:ordered_exponent_score} and the disjoint deduction of Lemma~\ref{lem:grade_two_exterior_score}. Rounding each product down on the rows and up on the columns gives
\[
\begin{array}{crcr}
 A&277812917835735170653825496777722673&U&6750738404240794211674500852640190\\
 B'&164853782242359063729688138422426&V_2&23258705364938916862617657738313\\
 Z&57160509708907285889380618647005&V&26568587965754324422777597709459\\
 &&W&11515184136880691569132007984154\\
 &&W'&803536675688818982418941104998
\end{array}
\]
Add the three rewards to $726748166976679462429472272924713344$ from Lemma~\ref{lem:radial_pair_budget} and subtract the five charges.
\end{proof}

\begin{definition}[Residual weights]\label{def:split_reciprocal_residual}
Take $S:=10^{18}$ and $M:=10^{36}$. For $e<i\le K$ let $G_i^\circ$ be the rounded $A$ product of Lemma~\ref{lem:split_reciprocal_base_score}. With $\mu_i$ of \DHLdef{def:ordered_difference_weights} put $q_i^\circ:=\lfloor SG_i^\circ/\mu_i\rfloor$, zero for $\mu_i=0$, and $W_n^\circ:=\sum_i\mu_i(q_i^\circ)^2 Sg_{in}^*$.
\end{definition}

\begin{lemma}[Residual lower bound]\label{lem:split_reciprocal_residual}
With $y_i^\circ:=\sum_{n=3}^{244}\xi_n r_n^\circ g_{in}^*$ we have
\[
 \sum_i\mu_i y_i^\circ(R_i^\circ)^2\ge7471228545970775388688707793298=:D^\circ.
\]
\end{lemma}
\begin{proof}
Set $a:=1053816964$, $b:=4207231$, $c:=46927021$. For each $n=3,\ldots,244$ form
\[
 T_n:=\lfloor 10^{13}c_n^2 W_n^\circ/((v'_n)^2MS^2)\rfloor-(a-bn)S-cH_n.
\]
Use the original $H_n$ of Lemma~\ref{lem:ordered_difference_affine}. For $W_n^\circ$ repeat the integer loop there with the new $q_i^\circ$ and the tails of Definition~\ref{def:split_reciprocal_weights}. Thus at $3\le n\le d(i)$ add $\mu_i(q_i^\circ)^2(v_{i+3-n}-v_{i+2-n}-1)_+$ with $v_j:=\lfloor S/X_{\max(j,e+1)}\rfloor$. This gives
\[
 \sum_i q_i^\circ=1405567617200737068014,\qquad \min_n T_n=T_3=402774712450811590.
\]
At $n=3$ the floor in $T_n$ is $2763338179428305783813812982$. For the residual moments put $(E_0,E_1,E_2):=10^{14}\sum_n r_n^\circ(1,n,H_n)$. Subtract $N_n(c_n)(1,n,H_n)$ at each position from the three totals of \DLT{nested_prime_weight}. Using its triangle sums gives
\[
\begin{aligned}
 \sum_n N_n(c_n)&=28384778382987,\\
 10^{14}\sum_n a_n^\circ&=28567761231772,\\
 E_0&=6920046045116,\\
 E_1&=796276177398685,\\
 E_2&=75199413363138310699494600206963.
\end{aligned}
\]
In particular
\[
\begin{aligned}
 \sum_i\mu_i y_i^\circ(R_i^\circ)^2
 &\ge\sum_n \xi_n r_n^\circ W_n^\circ/S^3\\
 &\ge M((aE_0-bE_1)S+cE_2)/(10^{27}S)\\
 &\ge D^\circ,
\end{aligned}
\]
where the first step uses $q_i^\circ/S\le R_i^\circ$ and exchanges the finite sums, the second uses $T_n\ge0$ with $r_n^\circ\ge0$, and the third rounds down.
\end{proof}

\begin{definition}[Comparison with both increments]\label{def:split_reciprocal_comparison}
In Definition~\ref{def:split_reciprocal_base} use both increments of Lemma~\ref{lem:split_reciprocal_increase}. Multiply the amplitude of Definition~\ref{def:split_reciprocal_row} on $A$ by $1+v$ with $v:=25636/10^9$. Keep every other amplitude fixed.
\end{definition}

\begin{lemma}[Score with both increments]\label{lem:split_reciprocal_score}
Definition~\ref{def:split_reciprocal_comparison} gives
\[
 10^{36}P\ge997977686106060307843331175203777441.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:split_reciprocal_increase} the additional recovery is at least $y_i^\circ$ per squared amplitude. Indeed the two increments use the same orthogonal differences and their sum is admissible in a single square. The base denominator already includes the first increment. As in Lemma~\ref{lem:ordered_refined_score}, the gain over $m_{iA}R_i^\circ$ is at least
\[
 m_{iA}((1+v)^2y_i^\circ(R_i^\circ)^2-v^2R_i^\circ).
\]
Use the lower masses for the positive term and $R_i^\circ\le1$ with the upper masses for the negative term. By Lemmas~\ref{lem:split_reciprocal_residual} and~\ref{lem:ordered_refined_score} the gain in integer units is at least
\[
\begin{aligned}
 &\lfloor(1+v)^2D^\circ-291442384678189353365990467855687295v^2\rfloor\\
 &=7471420078465373925783801449107.
\end{aligned}
\]
Add this once to Lemma~\ref{lem:split_reciprocal_base_score}.
\end{proof}

\subsection{Changes of the profile at small degrees}\label{subsec:small_degree_changes}

\begin{definition}[Two forms]\label{def:small_degree_forms}
For profiles $F,D$ write $V_i(F),V_i(D)$ for their marginals in \DHLdef{def:full_weight_marginals}. Define $I(F,D):=\int FD\mathrm d\nu^{36}$ and $J(F,D):=s\sum_i\int V_i(F)V_i(D)\mathrm d\nu^{35}$. For either form $C$ write $\Delta C:=2C(F,D)+C(D,D)$.
\end{definition}

\begin{lemma}[Change in the score]\label{lem:small_degree_change}
Let $F$ and $F':=F+D$ satisfy \DHLdef{def:full_weight_outer_profile}, with $D$ supported on the cells of \DHLdef{def:prime_profile_cells_and_grades} of index sum at most $5646$. With primes denoting the quantities for $F'$, we have $I'P'=IP+\Delta J$, $I'L'=IL$ and $I'B'=IB+\Delta J-\Delta I$.
\end{lemma}
\begin{proof}
Here $I=I(F,F)$, $I'=I+\Delta I$. Removing one positive cell index leaves a sum of at most $5645$, so the retained degree is at most $5645$ by \DHLdef{def:full_weight_degree_and_mass}. This applies also to the discrete marginal, since the coprimality restriction of \DHLdef{def:full_weight_marginals} can only reduce its support.

Use the matrices of \DHLdef{def:full_weight_prime_matrix} for the two profiles. In
\[
 b^{36}(D'_x H'_x[\mathbf 1]-D_x H_x[\mathbf 1])
\]
every entry with both degrees above $5645$ cancels identically. Every remaining pair has degree sum at most $5645+8192=13837$. Lemmas~\ref{lem:prime_pairing} and~\ref{lem:full_weight_restriction_to_prime} give the limit
\[
 \sum_{l\le5645}(I' d'_l-I d_l)=I'G'-IG=\Delta J.
\]
Indeed all higher marginals agree and the degree restrictions are disjoint. The two quadratic forms are bounded by Lemma~\ref{lem:full_weight_ordinary_majorant}. Since $b^{36}D_x\to I$ and $b^{36}D'_x\to I'$, taking lower limits after this convergent difference gives the first identity. Subtract it from the geometric identity and use \DHLdef{def:full_weight_prime_score_and_loss} for the other two.
\end{proof}

\begin{definition}[Ten symmetric terms]\label{def:small_degree_profile}
Take $F$ from \DHLdef{def:radial_profile_with_pair_weights}. On grade zero let $D:=\sum_{b,p}d_{bp}(m)W_{(1,b,p)}$ with \DHLdef{def:prime_profile_symmetric_factor}. Interpolate $10^4d_{bp}$ linearly at the nine knots in the proof of Lemma~\ref{lem:small_degree_forms}. Use zero outside their closed span and on all other grades. Define $F':=F+D$.
\end{definition}

\begin{lemma}[Values of the two forms]\label{lem:small_degree_forms}
For Definition~\ref{def:small_degree_profile}, $84568262527200<10^{18}\Delta I<84568262527220$ and $210393406950<10^{18}(\Delta J-\Delta I)<210393406974$.
\end{lemma}
\begin{proof}
The columns after $b,p$ give the nine knot values in increasing order of $m$.
\[
\begin{array}{rr|rrrr}
 b&p&2550&3100&3550&4000\\ \hline
 9&2&-545&-611&-1805&-2752\\
 11&2&-155662&-52394&-39170&-22000\\
 11&3&2907&-184412&-1600040&-4088585\\
 12&3&467981&-159073&151028&378363\\
 14&2&2071&2402&5939&1766\\
 14&3&-6915&-4548&-88114&-36342\\
 14&4&-326558&-154454&473834&155044\\
 15&2&712&1820&10398&15664\\
 15&3&-8166&-36866&-161086&-196804\\
 15&4&52783&190091&663902&706107
\end{array}
\]
\[
\begin{array}{rr|rrrrr}
 b&p&4450&4800&5150&5410&5646\\ \hline
 9&2&-3863&-2384&-1717&-602&-2074\\
 11&2&-20790&-15608&-10211&-8500&-5452\\
 11&3&-1093045&-1521034&-778388&-487027&-138992\\
 12&3&187519&206889&118762&87375&44055\\
 14&2&3235&1516&3157&1894&2058\\
 14&3&-59063&-50372&-67202&-53134&-46651\\
 14&4&252527&239908&282343&230331&192847\\
 15&2&19738&16281&11989&9146&10331\\
 15&3&-236209&-190014&-134569&-98990&-105530\\
 15&4&821900&650877&440415&310826&313835
\end{array}
\]
For the mixed forms take each new triple first and each of the $36$ old triples second. For the two forms on $D$ take each new triple with itself and all earlier new triples, doubling the unequal pairs. Apply \DLT{degree_masses_contractions} at grade zero with $M=36$ for $I$ and $M=35$ for $J$, including the factor $36s$ for $J$. The subset count there holds also for three and four marks. For $I$ use $2550\le m\le5646$. For $J$ use $35\le m\le5645$ and \DHLdef{def:prime_profile_erased_heights}. In the mixed term retain all three erased grades of $F$ even though the retained grade must be zero.

Use units $1/R$ with $R:=2^{160}$ and round down. Obtain $p_l(j)$ to these units from \DLT{degree_masses_mass_and_budget}. Round each coefficient of \DHLdef{def:degree_masses_coordinate_polynomials} and of each product, truncating above $5646$. In the four classes in the order of \DLT{degree_masses_contractions} split off the last factor recursively, halving instead for identical factors of power of two length. For $D$ round the knot values after division by $10^4$, then round the slope between the rounded values and add it at each step from the left knot. Use the exact old heights of \DHLdef{def:prime_profile_heights} with Lemma~\ref{lem:radial_pair_budget} in the erasures. Round each erased height after summing, and the old unerased heights before contraction. With no further rounding, the floors of $10^{18}$ times the resulting sums are
\[
\begin{array}{c|rr}
 & (F,D)&(D,D)\\ \hline
 I&42070583875620&427094775967\\
 J&42280698145016&217259644138
\end{array}
\]
By \DHLdef{def:prime_profile_coordinate_factors}, summing the squared entries gives $\sum_j Y_a(j)^2<1.01N$ for each $a$, with $0\le Y_a<32$. Thus each coordinate polynomial has coefficient sum at most $1.01$ by Cauchy--Schwarz. Products have sum below $1.01^{36}<2$. In units of $1/R$, the sum of absolute errors at a leaf is at most $5646(1+32^2/N)$, and each multiplication introduces at most $5647$. Each local error is multiplied by sibling polynomials on its path with combined coefficient sum below two. Hence the product error is below $2^{22}$ units over at most $71$ nodes.

The heights are below $4096$ in absolute value and cost fewer than $2^{14}$ units each. Each erased height has absolute value at most $32\cdot4096$ since the grade probabilities sum to at most one. Allowing two units per grade difference gives error at most $1+32(2^{14}+6\cdot4096)<2^{23}$ units. Expanding the product and two height errors gives less than $2^{58}$ units per contraction. The normalized multiplicities including the erased flags sum to one for each pair. Even with $36s$ and both cross terms the total error is below $2^{84}/R$. The four floors therefore give the stated intervals.
\end{proof}

\begin{lemma}[Loss for the changed profile]\label{lem:small_degree_loss}
For every fixed admissible $36$-tuple the profile in Definition~\ref{def:small_degree_profile} satisfies
\[
 10^{18}B'>29119110091829126,\quad 10^{18}L'<31140797124026738,\quad P'>.997978312967802391.
\]
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:radial_pair_budget} gives $608370141347603500<10^{18}I<608370141347603510$. By Lemma~\ref{lem:small_degree_forms}, $I'>I>0$. The changed profile is bounded on the same cells and grades, with the same support restriction and null boundaries by \DLT{prime_profile_cell_measure}.

Let $b_*$ be as in Lemma~\ref{lem:radial_pair_budget} and define
\[
 p_*:=997977686106060307843331175203777441,\qquad
 u:=10^{36}+b_*+24526-p_*.
\]
For $F$, Lemmas~\ref{lem:radial_pair_budget} and~\ref{lem:split_reciprocal_score} give $10^{36}B\ge b_*$, $10^{36}P\ge p_*$ and $10^{36}L\le u$. With $v:=\Delta I$ and $w:=\Delta J-\Delta I$, Lemma~\ref{lem:small_degree_change} yields
\[
 B'\ge\frac{Ib_*+10^{36}w}{10^{36}(I+v)},\qquad
 L'\le\frac{Iu}{10^{36}(I+v)},\qquad
 1-P'\le\frac{I(10^{36}-p_*)-10^{36}w}{10^{36}(I+v)}.
\]
Insert the endpoints above and in Lemma~\ref{lem:small_degree_forms}, using the upper denominator for the first fraction and the lower denominator for the other two.
\end{proof}

\subsection{A limit on the comparison with variable prices}\label{subsec:variable_price_limit_for_two_profiles}

\begin{definition}[Variable comparison]\label{def:variable_price_latest}
Let $S$ be the early floor plus row rewards less exterior charges for $F$ in Lemma~\ref{lem:split_reciprocal_score}. Keep its supports, levels and diagonal bounds. Allow arbitrary nonnegative interval weights with positive tails $X_k$, positive factors in the seven squares and arbitrary row amplitudes. Use the direct ordinary costs at the specified levels.
\end{definition}

\begin{definition}[Row and column masses]\label{def:variable_price_latest_masses}
Use $M:=10^{36}$, $T:=10^{18}$, $H:=10^{12}$, $\mathcal I:=\{5646,\ldots,7250\}$ and $\mathcal K:=\{6475,\ldots,7250\}$. Write $l_{i,2}$ for the lower endpoint on grade two alone as in \DHLdef{def:mixed_widths_directed_endpoints}. Define $m_i:=(u_i-\mathbf1_{i>6587}l_{i,2})/M$ and $c_k^*:=l_j/(My'_j)$ for $j:=14667-k$ as in \DHLdef{def:exterior_divisor_auxiliary_lengths}.
\end{definition}

\begin{definition}[Reciprocals on the short differences]\label{def:variable_price_latest_reciprocals}
For $3\le n\le244$ take $V_n:=10^{-9}v'_n$ and $C_n:=10^{-9}c_n$ as in \DHLdef{def:added_degree_costs_integer_caps_on_short_norms}. With the data in Lemma~\ref{lem:split_reciprocal_increase} define
\[
 \tau_n:=10^{-17}\max_{n\le r\le244}(s_r+b_r^+),\qquad \phi_n:=1/(V_n-\tau_n).
\]
\end{definition}

\begin{definition}[Matrix of drops]\label{def:variable_price_latest_drops}
Use $d(i)$ of \DHLdef{def:three_prime_endpoint_multiplicities} and $z_i:=\min(.414,.84985-2ih)$. For a list $f$ define $A(f)$ by its action on vectors $y$ on $\mathcal K$, extended by zero elsewhere. Thus
\[
 (A(f)y)_i:=y_i-z_i y_{i+2-d(i)}-\sum_{n=3}^{d(i)} f_n(y_{i+3-n}-y_{i+2-n}).
\]
\end{definition}

\begin{lemma}[Relaxation of the comparison]\label{lem:variable_price_latest_relaxation}
With $A:=A(\phi)$, $E:=M^{-1}\sum_{i\le5645}l_i$ and $x_k:=1/X_k$ on $\mathcal K$, we have $A\ge0$ entrywise and
\[
 S\le E+\sum_{i\in\mathcal I}\frac{m_i}{1+(Ax)_i}-\sum_{k\in\mathcal K}c_k^* X_k.
\]
\end{lemma}
\begin{proof}
The list $\phi$ decreases weakly since $V_n$ increases weakly and $\tau_n$ decreases weakly. Direct comparison gives $V_n-\tau_n>1$ using even $V_n\ge1.117396498$ and $\max_n\tau_n=.00839764852822052$. Also $\phi_n\ge1/1.805>.414$. Thus the row action sums nonnegative drops from $1$ to $z_i$.

Discard the nonnegative marked penalties on both sides in Lemma~\ref{lem:independent_choices_in_seven_squares}. On $A$ use the summation by parts of Lemma~\ref{lem:first_class_reward_gain} with the supports of \DHLdef{def:added_degree_costs_short_projections}. Before deleting columns below $6475$, write $h_n:=1/X_{\max(5646,i+2-n)}$. By the minimization in \DLT{nested_cutoffs_comparison_with_variable_coefficients} the initial term is at least $(1-f_2)h_2$. The projections contribute $f_2 h_2-z_i h_{d(i)}$ less the sum of the recovered coefficients times $h_{n-1}-h_n$. By Lemma~\ref{lem:split_reciprocal_increase} these coefficients are at most
\[
 (V_n-10^{-17}(s_n+b_n^+))^{-1}\le\phi_n.
\]
This also allows the full reciprocal instead of its rounded increments. The differences are nonnegative. Hence the penalty per squared amplitude is at least $(Ax)_i$, since deleting the earlier columns only removes nonnegative drops. Maximizing $2u-(1+(Ax)_i)u^2$ gives the stated rate per unit mass.

For $B'$ the drop of index $n$ in Definition~\ref{def:variable_price_support_groups} is placed no earlier than for $A$, since $r=i+183$ and $d(r)\le d(i)$. Move it back to the $A$ support, combining the first drops at $i$. This can only lower the penalty since $1/X_k$ increases weakly. The old reciprocals are at most $\phi_n$. On $Z$ the single drop is at least $1-z_i$ and starts no earlier than $i$, by Definitions~\ref{def:ordinary_degree_levels} and~\ref{def:later_grade_two_cutoff}. By Definitions~\ref{def:distribution_ranges_short_classes}, \ref{def:earlier_pivot_short_tests} and~\ref{def:radial_profile_with_pair_weights}, grade two can receive no reward above $6587$. Thus $m_i$ bounds the rewarded mass from above. For the cumulative floors use \DHLdef{def:mixed_evaluation_cumulative_floors}, in which the first two classes together use only grades zero and one.

Keep only exterior degrees $7417\le j\le8192$. All their mass is exterior. In each class the ordinary projection increments are nonnegative and sum to the tail at $C_s+1-j$, extended constantly below $5646$. This follows by telescoping as in Lemmas~\ref{lem:variable_price_upper_bound}, \ref{lem:exterior_divisor_ordinary_columns} and~\ref{lem:later_grade_two_score}. All $C_s\le14666$, and all effective harmonic lengths are at most $y'_j$ by Definitions~\ref{def:ordinary_degree_levels} and~\ref{def:exterior_divisor_auxiliary_lengths} and Lemma~\ref{lem:three_prime_harmonic_correction}. The cost per unit mass is therefore at least $X_{14667-j}/y'_j$. The disjoint transfer to $V_2$ in Lemma~\ref{lem:grade_two_exterior_score} preserves this bound. Using $l_j$ below proves the claim.
\end{proof}

\begin{definition}[Lower list and linear bound]\label{def:variable_price_latest_list}
Here $l_n$ denotes the integer lower bound in \DHLdef{def:added_degree_costs_integer_caps_on_short_norms}. Take $L_n:=10^{-9}l_n$, raised to at least $1.669917568$ from $210$ and to $1.804809351$ at $244$. Define $f_n^0:=\lfloor T/(C_n-\tau_n)\rfloor/T$ and $\rho_n:=\lceil T/((C_n-\tau_n)(L_n-\tau_n))\rceil/T$. Write $A^0:=A(f^0)$.
\end{definition}

\begin{lemma}[An upper bound for linear forms]\label{lem:variable_price_latest_list}
For every real list $q$, the sum $\sum_{n=3}^{244}q_n(\phi_n-f_n^0)$ is at most $\mathcal U(q)$ defined in the proof.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:short_roughness_norm_bounds_with_finer_cutoffs} and~\ref{lem:added_degree_costs_reciprocal_bounds}, $L_n\le V_n\le C_n$. Subtracting reciprocals gives
\[
 0\le\phi_n-f_n^0\le 1/T+\rho_n(C_n-V_n).
\]
Use $C_n,V_n$ also for $n=1,2$. From the two sums of $v'_n$ in \DLT{short_roughness_norm_bounds_with_finer_cutoffs} we get
\[
 \sum_{n=1}^{244}(245-n)(C_n-V_n)=186.636446363.
\]
Define $\mathcal U(q)$ as $\sum_n(q_n)_+/T$ plus the maximum of $\sum_n(q_n)_+\rho_n t_n$ over $0\le t_n\le C_n-L_n$ with $\sum_n(245-n)t_n\le186.64$, using indices $3$ through $244$. The actual deficits satisfy these restrictions. To evaluate the maximum take the indices in decreasing order of $(q_n)_+\rho_n/(245-n)$ and at each index take the largest permitted amount. Moving available weight from a lower ratio to a higher one proves optimality.
\end{proof}

\begin{definition}[Column sums]\label{def:variable_price_latest_columns}
For $0\le w_i\le1$ define $v_i:=m_iw_i^2$, $D_k:=\sum_i v_i A_{ik}$, $D_k^0:=\sum_i v_i A^0_{ik}$. With $v_{in}:=v_i\mathbf1_{n\le d(i)}$, zero for $i\notin\mathcal I$, define $g_{kn}:=v_{k+n-3,n}-v_{k+n-2,n}$. Write $g_k:=(g_{kn})_{n=3}^{244}$.
\end{definition}

\begin{lemma}[A bound independent of the prices]\label{lem:variable_price_latest_dual}
If $D_k>0$ on $\mathcal K$ and $y_k:=\sqrt{c_k^*/D_k}$, then
\[
 S\le E+\sum_i m_i(2w_i-w_i^2)-2\sum_k\sqrt{c_k^*D_k}+\sum_i m_i(1-w_i(1+(Ay)_i))^2.
\]
\end{lemma}
\begin{proof}
By Cauchy--Schwarz, splitting one into $1-w_i(Ay)_i$ and the terms $w_iA_{ik}y_k$ gives
\[
 \frac{1}{1+(Ax)_i}\le(1-w_i(Ay)_i)^2+w_i^2\sum_k A_{ik}y_k^2 X_k.
\]
Terms with $A_{ik}=0$ are omitted. After multiplication by $m_i$ and summation the second term is precisely $\sum_k c_k^*X_k$. In Lemma~\ref{lem:variable_price_latest_relaxation} these terms cancel. Expand the remaining squares about $w_i$ and use $\sum_i v_i(Ay)_i=\sum_k\sqrt{c_k^*D_k}$.
\end{proof}

\begin{definition}[Endpoints for the square roots]\label{def:variable_price_latest_roots}
Define $D_k^-:=D_k^0-\mathcal U(g_k)$ and $D_k^+:=D_k^0+\mathcal U(-g_k)$. For positive $D_k^-$ let $y_k^-,y_k^+$ be $\sqrt{c_k^*/D_k^+},\sqrt{c_k^*/D_k^-}$ rounded down and up respectively in units $1/H$. Write $y_k^0,\widehat y_k^0$ for the two roundings of $\sqrt{c_k^*/D_k^0}$.
\end{definition}

\begin{lemma}[Evaluation by the lower list]\label{lem:variable_price_latest_evaluation}
If $D_k^->0$ on $\mathcal K$, then $S\le S_0+S_1+S_2$ with the three terms in the proof.
\end{lemma}
\begin{proof}
Write $\delta_n:=\phi_n-f_n^0$. By Definition~\ref{def:variable_price_latest_drops},
\[
 D_k=D_k^0-\sum_n g_{kn}\delta_n.
\]
Consequently $D_k^-\le D_k\le D_k^+$ by Lemma~\ref{lem:variable_price_latest_list}. Define $p_k$ as the harmonic mean of $y_k^+$ and $\widehat y_k^0$ rounded up in units $1/H$, using zero when $c_k^*=0$. Rationalizing the difference of roots gives
\[
 2\sqrt{c_k^*}(\sqrt{D_k^0}-\sqrt{D_k})
 \le p_k(D_k^0-D_k)_+\le p_k\sum_n(g_{kn})_+\delta_n.
\]
Indeed for a positive difference the multiplier is at most $2\sqrt{c_k^*}/(\sqrt{D_k^0}+\sqrt{D_k^-})$. Thus the first three terms of Lemma~\ref{lem:variable_price_latest_dual} are bounded together by $S_0+S_1$ for
\[
\begin{aligned}
 S_0&:=E+\sum_i m_i(2w_i-w_i^2)-2\sum_k D_k^0 y_k^0,\\
 S_1&:=\mathcal U((\sum_k p_k(g_{kn})_+)_{n=3}^{244}).
\end{aligned}
\]
For the last term define $Y_k:=\max_{j\in\mathcal K,\ j\le k}y_j^+$ on $\mathcal K$. Define $q_{in}:=y^-_{i+3-n}-y^-_{i+2-n}$ for $3\le n\le d(i)$ and zero otherwise. We have
\[
 (A^0 y^-)_i-\mathcal U(q_i)\le(Ay)_i\le(A^0 Y)_i.
\]
For the first bound replace $y$ by $y^-$ and apply Lemma~\ref{lem:variable_price_latest_list}. For the second replace $y$ by $Y$. Its successive differences are nonnegative, so replacing $\phi_n$ by $f_n^0$ only increases the row action. Therefore we may take
\[
\begin{aligned}
 r_i&:=\max(0,1-w_i(1+(A^0 y^-)_i-\mathcal U(q_i)),w_i(1+(A^0 Y)_i)-1),\\
 S_2&:=\sum_i m_i r_i^2.
\end{aligned}
\]
This bounds the square for either sign of its argument.
\end{proof}

\begin{lemma}[Limit of the variable comparison]\label{lem:variable_price_latest_limit}
The score $S$ in Definition~\ref{def:variable_price_latest} satisfies $S<.998528289$. The ratio certified by this comparison exceeds $1.05052$ for $F$ and also for $F'$ after Lemma~\ref{lem:small_degree_change}.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:radial_pair_budget} for $l_i,u_i$. For $l_{i,2}$ keep the grade two contribution of \DHLdef{def:degree_masses_retained_totals} before the sum over grades and apply the same degree conversion and lower rounding. The error bound there applies to each grade separately since the absolute errors were summed. The sums for the rows in units $1/M$ are
\[
\begin{aligned}
 \sum_{i\in\mathcal I} u_i&=291442384678189353365990467855687295,\\
 \sum_{i=6588}^{7250}l_{i,2}&=91549516343414773082486703179743.
\end{aligned}
\]
Compute $\tau_n$ by taking running maxima from $244$ down to $3$ in \DLT{nested_prime_weight}, with $s_n$ from \DHLdef{def:first_class_removed_mass}. Substitution in Definition~\ref{def:variable_price_latest_list} gives
\[
\begin{aligned}
 10^{17}\sum_n\tau_n&=102747451517837412,&10^9\sum_n L_n&=316605638333,\\
 T\sum_n f_n^0&=176758252683474718952,&T\sum_n\rho_n&=140936413212070273669.
\end{aligned}
\]
Start with all $w_i=1$. On each of sixteen passes form $D_k^0$ and $y_k^0$ by Definitions~\ref{def:variable_price_latest_columns} and~\ref{def:variable_price_latest_roots}. After each pass except the last replace $w_i$ by $\lfloor H/(1+(A^0 y^0)_i)\rfloor/H$. All $D_k^0$ are positive. For the root floors divide $H^2c_k^*$ by the required column sum and take the integer square root of the quotient. For ceilings add one unless the squared floor gives equality before division.

On the last pass, for each $k$ sum the two shifted lists in $g_k$ with their signs and use the allocation of Lemma~\ref{lem:variable_price_latest_list} on $g_k,-g_k$. This gives
\[
\begin{aligned}
 H\sum_i w_i&=1407956416303588,&H\sum_k y_k^0&=2607926675880616,\\
 \min_k\lfloor TD_k^-/D_k^0\rfloor&=768148731795528605,&H\sum_k y_k^-&=2607799621129139.
\end{aligned}
\]
Use the same allocation on the list defining $S_1$ and each of the $1605$ lists $q_i$. Summing the three rational expressions in Lemma~\ref{lem:variable_price_latest_evaluation} and rounding upwards only at the end gives
\[
 (\lceil10^{12}S_j\rceil)_{j=0}^2=(998345365899,157386421,25535887).
\]
Their sum is $998528288207$, which proves the first assertion.

With $w:=\Delta J-\Delta I$, the comparison for $F'$ gives score $(IS+\Delta J)/I'$. Hence $I'L'=I(1+B-S)$ for this comparison. Since $0<w/I<v:=210393406974/608370141347603500$, we obtain
\[
 \frac{L'}{B'}=1+\frac{1-S-w/I}{B+w/I}>
 1+\frac{1-.998528289-v}{.029122812047245391+v}>1.05052
\]
by Lemmas~\ref{lem:small_degree_forms}, \ref{lem:small_degree_loss} and~\ref{lem:radial_pair_budget}. For $F$ omit $w/I$. This bounds the comparison only, leaving the actual prime score unrestricted by this upper estimate.
\end{proof}

\begin{lemma}[Cost of the ordinary columns]\label{lem:ordinary_column_floor}
Keep the prices and row totals of Lemma~\ref{lem:split_reciprocal_score}. For $F'$ even the relaxed ratio in the proof exceeds $1.05916$ at cutoff $14666$ and $1.05011$ at cutoff $14670$.
\end{lemma}
\begin{proof}
Let $M:=10^{36}$ and $p_*:=997977686106060307843331175203777441$. The five charges of Lemma~\ref{lem:split_reciprocal_base_score} sum in integer units to
\[
 c:=6812884418384056963511447057177114.
\]
For a displacement $r\ge0$ discard all but the common ordinary cost of Lemma~\ref{lem:variable_price_latest_relaxation}, shifting its tail by $r$. Define
\[
 C_r:=\sum_{j=7417+r}^{8192}\lfloor l_j X_{14667+r-j}/y'_j\rfloor,\qquad S_r:=(p_*+c-C_r)/M.
\]
Sum the weights of Definition~\ref{def:split_reciprocal_weights} backwards from $7250$. Multiply each tail by the lower mass integer of Lemma~\ref{lem:radial_pair_budget} and divide by $y'_j$ before rounding. This gives
\[
\begin{aligned}
 C_0&=6514113837158607291876188638096251,\\
 C_4&=6250363021135513862143024763020809.
\end{aligned}
\]
As in Lemma~\ref{lem:variable_price_latest_limit}, write $d:=(\Delta J-\Delta I)/I$. The relaxed ratio is $1+(1-S_r-d)/(B+d)$. Use the same upper bounds on $B$ and $d$. This comparison grants the displacement without charging any row loss or asserting the corresponding mixed estimate.
\end{proof}

\begin{lemma}[Cutoff conflict]\label{lem:cutoff_incompatibility}
The $A,U$ exponent tests of Lemmas~\ref{lem:extended_degree_bilinear_divisor_choices} and~\ref{lem:extended_degree_smooth_estimates_on_two_ranges} cannot both hold at height $\theta\ge14667h$ with the same cutoff $a$.
\end{lemma}
\begin{proof}
Taking $\gamma=a$, the last bilinear test requires $10h_0-5a+1.5<0$ even after dropping the nonnegative divisor losses. Since $h_0\ge2\theta-1$, we need $a>4\theta-1.7$. The tests at both ends of the extraction interval imply the same affine tests at any common $s$ in it. At $w=(3a-1)/2$ take $z=0$ in \DLT{distribution_ranges_power_savings}. The two moving terms displayed in the proof of Lemma~\ref{lem:extended_degree_smooth_estimates_on_two_ranges} give powers
\[
 E_1=\frac{11\theta+2s+5w-7}{12},\qquad
 E_2=\frac{37\theta-5s+157w/12+\delta-20}{36}
\]
by \DHLdef{def:distribution_ranges_extraction}. But
\[
 72(5E_1+6E_2)=774\theta+307w+12\delta-450
 >2616\theta-1386.35\ge3233/128000.
\]
Thus varying $s$ cannot make both powers negative.
\end{proof}

\begin{definition}[Refitted heights]\label{def:joint_knots}
For $0\le r<108$ let $D_r$ interpolate row $r$ of the next six proofs linearly at the eight indicated knots. At each of the original $31$ knots $t$ replace $v^*$ of Definition~\ref{def:radial_pair_knot_heights} by
\[
 v_r(t):=\lfloor(1213240v^*+10^9D_r(t))/10^6\rfloor.
\]
Let $F_0$ be the profile of Definition~\ref{def:radial_profile_with_pair_weights} with these heights.
\end{definition}

\begin{lemma}\label{lem:joint_knots_0_0}
For $0\le r\le35$ and $t\le7223$, $|v_r(t)|\le2877928355158$.
\end{lemma}
\begin{proof}
\[
\begin{array}{r|rrrr}
r&0&6199&6781&7223\\ \hline
0&337844&4656717&7068776&5835246\\
1&205505&522707&584900&701504\\
2&5273&16476&41262&31778\\
3&-1176907&-1724099&-2552199&-1706475\\
4&-156752&-119081&-240936&-166883\\
5&-3605&-40942&27872&72889\\
6&-17822524&-25096257&-28826422&-23450087\\
7&-11554624&-31471762&-73190188&-58295449\\
8&21699876&30855092&72567729&61311736\\
9&-15345604&11984083&3934253&3498809\\
10&23427220&19126408&15201344&8993214\\
11&-9388218&-7474461&-654860&-3879492\\
12&-1219779&1270935&2976410&2200907\\
13&28053839&40950620&29731789&26091087\\
14&5089239&-22182863&-12367161&-10204829\\
15&-3052646&-4966801&-1788945&612677\\
16&36098198&40857255&50796848&34983853\\
17&-11197484&22048708&20340963&15864228\\
18&-16004202&-74990676&-40521384&-39072494\\
19&-109413717&1351658&-20845070&7717334\\
20&11135862&6081172&-6900009&-1691105\\
21&-73979526&-105838412&-75943460&-64165854\\
22&-44213255&138301702&93292040&84300422\\
23&-37394289&64082245&35442340&24817352\\
24&-755800&-3890613&-5174107&-2914365\\
25&-1495976&1367359&7717279&6766118\\
26&-74904&3374050&11550191&10085532\\
27&-2975911&-252127&3879682&3318051\\
28&-2185668&-909903&238250&251703\\
29&-471184&-663477&-207555&-663554\\
30&-118609&-1523950&-1502611&-2827067\\
31&-15868&-2093384&-1743662&-3714834\\
32&17523&-1000070&-934072&-1778955\\
33&51947&-406666&-333162&-669026\\
34&-1253513&7351561&6343615&14306523\\
35&-213840&-9330454&-8370446&-17597872
\end{array}
\]
Apply the defining floor.
\end{proof}

\begin{lemma}\label{lem:joint_knots_0_1}
For $0\le r\le35$ and $t>7223$, $|v_r(t)|\le2852545799442$.
\end{lemma}
\begin{proof}
\[
\begin{array}{r|rrrr}
r&7500&7749&7998&8192\\ \hline
0&6861620&13445115&-12418522&4698896\\
1&1102804&740007&592094&-77021\\
2&46120&80499&21615&-885\\
3&-1499230&-1637506&4102797&2099608\\
4&-220507&-266811&-101674&8887\\
5&69852&107359&181715&92795\\
6&-25160791&-39619047&29424213&-11603625\\
7&-35194794&72920552&-383133135&-3765198\\
8&37669916&-95064622&445469207&4404858\\
9&-6293229&-24062950&63434372&2329766\\
10&5288038&28957143&-51091925&4343646\\
11&-3681761&-2616249&-2164042&-3189874\\
12&1936702&2571137&-1012481&-539266\\
13&15934127&13912836&20461203&864991\\
14&3441365&6758092&-53285245&-8037813\\
15&8182985&3433041&-23223704&-3020320\\
16&37545780&76279832&-94885803&-451862\\
17&-5684295&11352255&6362355&-329285\\
18&32222116&26587743&-201554735&-18836805\\
19&57426824&20986206&-173102126&-42868357\\
20&-2462031&-5066268&-4700728&-572549\\
21&-35349736&-29812640&-75492405&-7428435\\
22&12071519&181919&235904219&28160176\\
23&-55104564&9305927&144375144&3050910\\
24&-3392578&-11828728&22204673&-6361\\
25&2377036&-21379066&79299679&692602\\
26&4695985&-25811633&101142949&813837\\
27&1244991&-15503401&52606859&312820\\
28&144983&-6141816&17645831&55089\\
29&-1232476&-720166&-357161&64558\\
30&-4128469&582440&-5610379&504175\\
31&-5615195&464138&-6655497&635535\\
32&-2684165&298691&-3457997&317307\\
33&-984931&-179803&-900594&68335\\
34&21240494&-5133121&29426094&-2677353\\
35&-26248978&4796318&-35037198&3261462
\end{array}
\]
Apply the defining floor.
\end{proof}

\begin{lemma}\label{lem:joint_knots_1_0}
For $36\le r\le71$ and $t\le7223$, $|v_r(t)|\le2256768418537$.
\end{lemma}
\begin{proof}
\[
\begin{array}{r|rrrr}
r&0&6199&6781&7223\\ \hline
36&8192242&35321138&36558641&32137132\\
37&-285896&-619427&-947924&-448304\\
38&-17633&18107&45102&15289\\
39&-5720874&-537448&-12032953&-2748037\\
40&33464&-89031&-165498&-42808\\
41&1&-119&334&-1668\\
42&-24630574&-105411785&-118054321&-95149078\\
43&-51306626&-5883681&31932864&33355369\\
44&-35186490&9642553&61464993&35634610\\
45&-18032109&-31123518&-131284092&-84382657\\
46&21597363&24926729&81112201&50158665\\
47&20101372&3637356&25207878&-3613134\\
48&-5108568&-3123497&13372074&927220\\
49&-3733353&7692322&18976518&14482379\\
50&1805754&-10386123&6529923&5085773\\
51&475052&1151861&19895869&10030618\\
52&78052957&64904098&87929895&27349459\\
53&-12010197&-12538502&-49770061&-20477637\\
54&-3489443&-18140504&-57114036&-50616060\\
55&2261405&341823&-3822258&7276477\\
56&18581549&-1188086&-47159634&3265127\\
57&-1133276&3212991&8461076&-10016509\\
58&429358&-3286171&4926266&8382954\\
59&59489&698383&6541928&2158068\\
60&-72492076&-13669492&-13946995&-5485218\\
61&1972463&-5309568&-14725816&-8693712\\
62&-33023055&-10084182&-19632106&-12336701\\
63&-10475964&-8236011&-28956380&-18587734\\
64&-6316621&-6002320&-18437123&-12122965\\
65&493942&1769902&2327424&842357\\
66&1601566&1320231&4325854&1948064\\
67&-1257022&3458576&7543896&3122410\\
68&1518594&907888&2769296&1062160\\
69&-702794&566227&1046843&299360\\
70&198576&-10061251&-27520339&-11766115\\
71&2417547&13416147&34508514&15240496
\end{array}
\]
Apply the defining floor.
\end{proof}

\begin{lemma}\label{lem:joint_knots_1_1}
For $36\le r\le71$ and $t>7223$, $|v_r(t)|\le3914074261706$.
\end{lemma}
\begin{proof}
\[
\begin{array}{r|rrrr}
r&7500&7749&7998&8192\\ \hline
36&41499855&19239339&-24045204&36541719\\
37&704241&-518704&1043955&-98314\\
38&42704&73127&-9526&-564\\
39&8701321&-18931951&28831548&-12408183\\
40&-173101&-276493&13789&7586\\
41&-406&-2956&20065&-7288\\
42&-111934818&-82154254&68651382&-92964374\\
43&-14080115&49639255&32347695&-95772822\\
44&-35694138&328209906&627443729&25882720\\
45&46748456&-404402411&-728699407&128688636\\
46&5721466&143386386&116817528&-38022179\\
47&-2096308&7920012&-12463752&7350250\\
48&-4208450&21130343&-11941320&5872424\\
49&-3332409&48072385&-44243512&107214174\\
50&-24104033&36057950&-62470620&-11504435\\
51&-26863858&66545467&-48082397&-1766172\\
52&78148299&-9447505&-379022623&7428449\\
53&-988614&-185287424&-224115392&215109\\
54&-92747988&-866271&503970078&-43584601\\
55&5552295&69675191&216175102&22227117\\
56&-12559695&-41701687&-22753487&-9014176\\
57&-39786054&-4721665&-1155448&-313226809\\
58&4145027&18862064&-182677990&134608405\\
59&-6214542&16197912&78031347&-14930223\\
60&-12999855&7806576&67218981&95212\\
61&-6109685&-7499724&37285585&16425997\\
62&-7019091&-8881844&37158959&22749776\\
63&404430&-59451087&-61340920&25402902\\
64&1657072&-43340761&-54657519&15150508\\
65&-756598&1346081&-1343780&47874\\
66&-4929090&22265582&-12319152&-1749126\\
67&-6569559&28898098&-16192796&-2031259\\
68&-3087254&13181711&-6997833&-1245851\\
69&-1132812&3928847&-2397054&-503121\\
70&26517775&-126895373&69001984&9502776\\
71&-31062778&145563974&-82056640&-9701886
\end{array}
\]
Apply the defining floor.
\end{proof}

\begin{lemma}\label{lem:joint_knots_2_0}
For $72\le r\le107$ and $t\le7223$, $|v_r(t)|\le2350141008503$.
\end{lemma}
\begin{proof}
\[
\begin{array}{r|rrrr}
r&0&6199&6781&7223\\ \hline
72&3125937&-2613795&-3315921&-7197981\\
73&-1131777&179624&128733&75248\\
74&-4540&12855&13424&3475\\
75&5145438&-719851&2998666&5268119\\
76&-6227&-82376&-66060&-23355\\
77&-45&22&-36&175\\
78&447855&7945575&3500190&23133623\\
79&4140186&-6638441&-913431&1083128\\
80&1882225&-3516800&597810&-2702665\\
81&-580231&446917&-1023637&11291316\\
82&-722352&8152669&10512430&-8211339\\
83&-1214907&1488630&-13755285&-9053537\\
84&-2559290&1807975&5857232&-5183487\\
85&-2802244&-1760095&-1065582&-461871\\
86&2500405&-2423606&4412794&-8509161\\
87&1613350&1323042&1309631&22771\\
88&-17862232&31201915&21405900&-28993540\\
89&380955&721648&3065638&12536322\\
90&-242564&-505783&3977193&-6401278\\
91&-133851&1709752&1798771&2125064\\
92&-2000568&2753136&-4184603&-1104304\\
93&-1128275&-586816&-65050&-252738\\
94&419097&-564690&1279112&-2581120\\
95&124102&143923&379806&7971\\
96&2671820&-7414929&-1241991&745609\\
97&-12039118&-142807&-2434947&4593494\\
98&12558893&-5264503&-1299707&160380\\
99&8272899&-1758133&-1448149&3323090\\
100&4184857&-1536691&-632702&627603\\
101&2092297&16821&-16041&60189\\
102&1953451&-385977&-88601&-242179\\
103&-1931875&-286215&332139&-346531\\
104&-40771&-161489&-103186&-165685\\
105&-701491&-40818&33539&-40392\\
106&1384401&1007143&-934673&1334598\\
107&1432191&-1604661&957112&-1929318
\end{array}
\]
Apply the defining floor.
\end{proof}

\begin{lemma}\label{lem:joint_knots_2_1}
For $72\le r\le107$ and $t>7223$, $|v_r(t)|\le1121790479141$.
\end{lemma}
\begin{proof}
\[
\begin{array}{r|rrrr}
r&7500&7749&7998&8192\\ \hline
72&3965070&30384133&-1562499&289518\\
73&-219583&-413368&17963&-12357\\
74&41689&342&417&-149\\
75&7082860&1426056&-3836096&-3518639\\
76&-176672&12516&-2760&1217\\
77&-152&2167&-5174&2061\\
78&-2356120&-74230548&3318495&-677849\\
79&-21331354&-81074291&17228082&166108\\
80&-15883478&-29131658&-8890413&-1771257\\
81&-1636651&20028242&-10165569&2539501\\
82&10220751&31694610&2640653&58854\\
83&-9140048&-16864308&7716740&10365496\\
84&-20597773&-13503615&1598034&-272685\\
85&8689436&20822679&3244363&-327152\\
86&-7140403&-17815781&1353210&-856611\\
87&-8108829&13366362&3747298&-454829\\
88&50999841&214514180&-7844087&661688\\
89&36104566&64968484&-1300882&634080\\
90&31894486&-39482177&19180321&-7170516\\
91&10253960&24338527&24654658&-5056952\\
92&3343341&49137867&-202658&-80128\\
93&1079722&5262649&-4412213&385481\\
94&1660215&-6696633&687811&4389748\\
95&-1131930&3308203&-24431&-1057284\\
96&-18724392&-43656836&1252508&-229778\\
97&2760590&-6336136&-2150644&-72001\\
98&-10610105&-16961686&-2839249&-203593\\
99&2498362&-4059687&-2548330&150919\\
100&-3212328&-3503616&-1030686&67585\\
101&1555596&754341&-26725&19745\\
102&-1079018&-410387&-125475&47468\\
103&1901265&1191637&-178064&80034\\
104&-1274585&-672069&-76232&26754\\
105&478180&573103&-31130&14616\\
106&-1141009&-398351&705819&-287383\\
107&2360141&2023549&-807405&350260
\end{array}
\]
Apply the defining floor.
\end{proof}

\begin{lemma}[Norm and budget of $F_0$]\label{lem:joint_norm}
Set \[a:=1000000193306169255,\quad b:=28952505576749022740244479186293482.\] Then
\[
 a<10^{18}I<a+1,\qquad b\le10^{36}B\le b+24527.
\]
\end{lemma}
\begin{proof}
The $3348$ knot integers sum to $154020545845326$. Use the slope floors and erasures of Lemma~\ref{lem:radial_pair_budget}. The original and $1622214$ erased heights have absolute values below $3915$ and $904$, respectively. The norm contraction gives
\[
 \lfloor10^{30}I'_0\rfloor=1000000193306169255087727976307.
\]
The error $2^{80}/Q$ in Lemma~\ref{lem:mixed_widths_precision_of_central_sums} gives the norm bounds. Include the additional lists of Lemmas~\ref{lem:degree_dependent_masses}, \ref{lem:ordered_exponent_masses} and~\ref{lem:grade_two_exterior_mass}. Each required absolute numerator is below $2I'_0$ by integer comparison. The absolute multipliers are unchanged and $I>.99$, so the quotient error is below $10^{-36}$. With Definition~\ref{def:mixed_widths_directed_endpoints} this gives
\[
 \begin{gathered}
 \sum_i l_i=10^{36}+b,\quad \sum_i(u_i-l_i)=24527,\\
 \sum_{i\le e}l_i=727323427799937888252792920531166330.
 \end{gathered}
\]
Use $B=G-1$.
\end{proof}

\begin{lemma}[First increment]\label{lem:joint_base}
For $F_0$ the comparison of Lemma~\ref{lem:split_reciprocal_base_score} gives
\[
 10^{36}P\ge 998050687525507597548621589588916950.
\]
\end{lemma}
\begin{proof}
The arithmetic tests depend only on the cells and fragments. With \DLT{joint_norm} repeat the grade subtractions and positive parts of Lemma~\ref{lem:radial_pair_cumulative_masses}. Take maxima within each grade as in Lemmas~\ref{lem:degree_dependent_masses} and~\ref{lem:ordered_exponent_masses}. Summing the two short floors, the two exterior floors, the grade-two floor and the extra charge, respectively, gives
\[
\begin{gathered}
290360236711984133266747075192723944,\quad 290564371265726909891710845667305631,\\
18692621952394870243236035690441260,\quad 18702863563075075495258690006474060,\\
90360388698066863803925596509581,\quad 630107243889714111807713
\end{gathered}
\]
Use the successive differences of Lemma~\ref{lem:grade_two_exterior_score}. Retain the cutoffs of Lemma~\ref{lem:later_grade_two_score}, all $7063$ factors and all interval weights of Definition~\ref{def:split_reciprocal_base}. Repeating the row and column roundings of Lemma~\ref{lem:split_reciprocal_base_score} gives
\[
\begin{array}{crcr}
A&277162646231094492496649967485286753&U&6505027114704815106983849310809637\\
B'&174821844293155010635470099289692&V_2&104614743296373699437815397772139\\
Z&59457301810240741563421517577284&V&36936575265318499986415211084403\\
&&W&21256557029322419443901527679840\\
&&W'&1830661332349227168208597057090
\end{array}
\]
Add the three rewards to the early sum in \DLT{joint_norm} and subtract the five charges.
\end{proof}

\begin{lemma}[Both increments]\label{lem:joint_score}
Use Definition~\ref{def:split_reciprocal_comparison} on $F_0$ with $v:=25634/10^9$. Then $10^{36}P\ge 998058141564668275963491734348109858$.
\end{lemma}
\begin{proof}
Recompute $q_i^\circ,W_n^\circ$ of Definition~\ref{def:split_reciprocal_residual} with the new $A$ masses and products. The $H_n$ and the three residual moments are unchanged. In Lemma~\ref{lem:split_reciprocal_residual} take
\[
 (a,b,c):=(1051900393,4199528,46790698).
\]
Summation over $e<i\le K$ and $3\le n\le d(i)$ gives
\[
 \sum_i q_i^\circ=1405567617200737068014,\quad \min_n T_n=T_{3}=585266670099219899.
\]
The moment bound gives $D^\circ:=7453848092168640338078220590914$. Use Lemma~\ref{lem:split_reciprocal_score} with the new upper sum
\[
 s_0:=\sum_{e<i\le K}u_i=290792426362722434501230171717153333.
\] The gain in integer units is at least
\[
 \lfloor(1+v)^2D^\circ-v^2 s_0\rfloor=7454039160678414870144759192908.
\]
Add this once to \DLT{joint_base}.
\end{proof}

\begin{definition}[Combined profile]\label{def:joint_corrected}
Take $F_1:=F_0+1.301D$ with $D$ of Definition~\ref{def:small_degree_profile}.
\end{definition}

\begin{lemma}[Change at small degrees]\label{lem:joint_change}
For the change from $F_0$ to $F_1$,
\[
 \begin{gathered}
 140403701199880<10^{18}\Delta I<140403701199920,\\
 10^{18}(\Delta J-\Delta I)>355184858650.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Repeat Lemma~\ref{lem:small_degree_forms} with the heights in Definition~\ref{def:joint_knots}, at precision $2^{-232}$. Use the knot and slope floors of \DLT{joint_norm} and round the exact linear interpolants for $D$ down at each index. Multiply the coordinate factors in lexicographic order of their sorted pairs, splitting off the last factor unless all are equal and their number is a power of two. The error proof there applies with $R:=2^{232}$ since both heights are below $4096$ in absolute value. Before scaling $D$, the floors of $10^{18}$ times the central sums are
\[
\begin{array}{c|rr}
 & (F_0,D)&(D,D)\\ \hline
 I&53682090759031&427094775967\\
 J&53955093069808&217259644138
\end{array}
\]
Allow one unit of error beyond each floor interval. Multiply the first column by $2(1.301)$ and the second by $(1.301)^2$ and add.
\end{proof}

\begin{definition}[Size input after removing one prime]\label{def:residual_size}
For grade $g\in\{1,2\}$ put $a:=c_{g-1}$, $c:=c_g$. Fix $k\in\{6,7,8\}$, $b_k<f<a-h$ and $\rho:=1-1/d$ for an integer $d\ge2$. Use $\epsilon:=h/16$ and the integers $u_l$ of \DHLdef{def:mixed_evaluation_testing_probabilities} at cap $f$ with this $\rho$. Let $T$ be the resulting capped input of \DHLdef{def:mixed_evaluation_failure_sums}, also capped at one. Set $s:=\lfloor a/\epsilon\rfloor-16$ and $t:=\lceil c/\epsilon\rceil$.
\end{definition}
\begin{definition}[Exceptional coordinate]\label{def:residual_coordinate}
For cell $j$ put $p_v^-(j):=\lfloor QD(jh/v)\rfloor/Q$. Its capped upper endpoint is $p_v^+(j):=\min(1,p_v^-(j)+1/Q)$. Set $T_0:=V_0:=0$. For $j\ge1$ put
\[
 V_j:=\min\{p_c^+(j)-p_a^-(j),Q^{-1}\lceil s^{-1}
 \sum_{l=\max(0,16(j-1)-t)}^{16j-s-1}u_l\rceil\}.
\]
\end{definition}
\begin{lemma}[Tilt on the residual factors]\label{lem:residual_size}
On $n(f)\le1$ the tilted mass in grade $g$ at degree $i$ is at most
\[
 1024(D_{i,g}(T+V/1024)-D_{i,g}(T)).
\]
\end{lemma}
\begin{proof}
Exactly one retained prime has rescaled size above $a$. Every other prime has rescaled size at most $f$. By \DLT{total_tail_masses_without_exterior_triple_charge} the distinguished physical size exceeds $a-h$ and is at most $c$. Its tilt is one. All residual physical sizes are at most $f$.

Measure physical lengths in units of $\epsilon$. At coordinate length $v\in[16(j-1),16j]$ the tilted density on this event is bounded by
\[
 \int_{s<y\le\min(v,t)} M(v-y)\frac{\d y}{y},
\]
where $M$ is the residual density with the physical cap enlarged to $\lceil f/\epsilon\rceil$. Indeed mark the unique prime before relaxing the residual restrictions. Its measure is $\d y/y$ by \DLT{dense_divisibility_law_of_large_factors}. Removing it gives the residual measure as in \DLT{retained_roots_renewal_identity}, without the size factor used in that identity. The lower endpoint $s>0$ keeps the marked prime away from zero.

On $l\le v-y<l+1$ the integrand density $M$ is at most $u_l/Q$ by the induction in \DLT{retained_roots_uniform_cell_bound}. Each interval contributes length at most one, $1/y\le1/s$, and the possible indices lie in the sum of \DHLdef{def:residual_coordinate} up to null endpoints. The untilted cap difference gives the other upper bound. The other coordinates have input at most $T$ by \DLT{mixed_evaluation_size_charges}. At fixed grade the squared marginal is nonnegative. Summing over the distinguished coordinate therefore costs at most the linear coefficient of $D_{i,g}(T+zV)$ in $z$. The higher coefficients are nonnegative, giving the stated bound.
\end{proof}

\begin{definition}[Choices for the residual tilt]\label{def:residual_choices}
In the grade-one floors of \DLT{joint_base} use $f=.05,.0663$ on $A,B'$ respectively and the count cutoff $f=.074,.0818$ on $U$ or $.0818,.0974$ on $V$ for the corresponding floor. On $A$ also allow $.059$. In grade two use $.055$ on $V_2$. Apply only after charging the corresponding count failure. Keep every unrestricted alternative.
\end{definition}
\begin{definition}[Exponential parameters]\label{def:residual_parameters}
In these choices use $k=6,7$ with $d:=2200,2530$ respectively. At $k=7$ also allow $2180,2850$ for $f\in\{.05,.074,.0818\}$ and $2200,2900$ for $f=.055$. At $k=8$ use $3300$ on $B',V$. Match each threshold multiplier to its own $d$ and take the minimum with the former charge.
\end{definition}

\begin{lemma}[Revised size charges]\label{lem:residual_base}
For $F_0$ the comparison of \DLT{joint_base} gives
\[
 10^{36}P_0\ge998067396314968285316501240938381643.
\]
\end{lemma}
\begin{proof}
Apply \DLT{residual_size} separately to each indicated count restriction before maximizing the floors. On $A$ the count at $.05$ implies the one at $.059$. For the ordered tests use the upper endpoint for the second factor and retain every interval charge of \DHLdef{def:ordered_exponent_charge}. Thus the classes themselves are unchanged.

For the $21$ choices of $(g,f,k,d)$ round $T+V/1024$ upwards in units of $1/Q$ and keep $T$ exact. Both lists have entries in $[0,1.04]$. Form the central difference including the factor $1024$ before taking the upper integer of \DHLdef{def:mixed_widths_directed_endpoints}. The absolute numerators are below $2I'_0$ by integer comparison, so the precision calculation of \DLT{joint_norm} applies. Multiply as in \DHLdef{def:mixed_evaluation_failure_sums}. In the order of \DLT{joint_base} the six sums are
\[
\begin{gathered}
290430620037218589388691651230465268,\quad 290575110128305361351759154355378694,\\
18695034011777404561076535307279915,\quad18702881412202817280569220660672572,\\
92094376902861013884350722443167,\quad630107243889714111807713.
\end{gathered}
\]
With the same row rewards and column prices, the rounded products sum to
\[
\begin{array}{crcr}
A&277230404749330058486173002396963949&U&6505616164201904337643611159068111\\
B'&120315651697616148135364244949625&V_2&105413693167629885619328122216382\\
Z&52951177103522001506863792347990&V&30920178178367106366751490176107\\
&&W&15922366220549015309010658528561\\
&&W'&1830661332349227168208597057090
\end{array}
\]
Add the rewards to the early sum of \DLT{joint_norm} and subtract the charges.
\end{proof}

\begin{definition}[An earlier ordinary row]\label{def:early_ordinary}
For $e<i\le6701$ split off from $Z$ the class $X$ passing $S_k\ge b_{k+1}/2$ for $0\le k<7$ and $S_7\ge.048$. Use the ordinary row alone at level $.314$ and shifted degree $r:=i+549$. Keep the other supports, projections, cutoffs and prices of \DHLdef{def:split_reciprocal_base}.
\end{definition}
\begin{lemma}[Prime entries of the earlier row]\label{lem:early_ordinary_prime}
The short prime matrix still has its diagonal limit. Against each exterior class $s$ the limiting prime entry of $X$ vanishes for $r+j\le C_s$.
\end{lemma}
\begin{proof}
The new cuts have null boundary by \DLT{mixed_comparison_splitting_lists}. Pairs with other short pieces through $J$ have sum at most $6701+7098<13837$. Against $W,W'$ we have $i+j\le14386-549=13837$. These ranges are classical. Against $A,U,V_2,V$ the sums required are at most $13951,14117,13974,13933$ respectively. Each is below $14348$.

We check single density at $.51844$. Write $\lambda$ for the pivot exponent and bound the inclusive tail by the two tails with repetitions. Through $.05$ the rates add to at least one by \DHLdef{def:total_exterior_tail} and the tests on $A,V_2$. Indeed at the first $k$ with $b_{k+1}\ge\lambda$ the size tests count factors strictly below the pivot. The first required pivot exceeds $b_0$. Above $.05$ the new side contributes at most $6701h-.048<.19413$. On $A,U,V_2$ the test at $k=7$ alone supplies $.075$ below a pivot in $(.05,.075]$.

Above $.075$ a contributing $A,U$ side costs at most $.2783$ including the pivot by Lemmas~\ref{lem:ordered_exponent_density} and~\ref{lem:degree_dependent_pivot}. On $V_2$ at most one factor contributes. If $X$ contributes at most once, use $3(.1705)=.5115$. Otherwise $\lambda<.19413/2$ and the total including the pivot is less than $.19413+.1705+.19413/2$.

On $V$ above $.05$ the tail is at most $.2255$. With two or more factors from $V$ we have $\lambda\le.0985$ by the grade-zero cap or \DHLdef{def:ordered_exterior_tests}. Hence the cost is below $.19413+.2255+.0985=.51813$. With one factor on $V$ use $.19413+2(.1303)$. Whenever the other side is absent use $.19413+.1705$. Apply Lemmas~\ref{lem:rescaled_factors_insertion_at_any} and~\ref{lem:mixed_distribution_prime_and_signed_estimates}. The limiting means follow by disjointness as in \DLT{additional_short_row_pairings}.
\end{proof}

\begin{lemma}[Ordinary entries of the earlier row]\label{lem:early_ordinary_lift}
\DHLdef{def:early_ordinary} preserves the ordinary and mixed identities used in \DLT{split_reciprocal_base_score}.
\end{lemma}
\begin{proof}
Let $T$ be the degree sum times $h$ and $u$ the actual modulus exponent. For $u<.499995$ retain the small modulus estimate in \DLT{mixed_upper_bounds_ordinary_comparison}. This includes the short pairs outside $A$. Against $W'$ direct counting applies since $.314+6701h+.346<1$. Against $V_2,V,W$ use \DLT{dense_pair_ordinary_limit}, since
\[
 .314<\min(.74995-1.75t_i,.95730-2.5t_i).
\]
For $A,U$ at $u\ge.499995$ the single density check in \DLT{early_ordinary_prime} works at height $T$. Indeed through $.075$ the supply is unchanged and above it the tail plus pivot is below $.19413+.2783<.499995$. The size argument here uses no restriction on $r+j$.

Against $A$ use width addition $.000041$ in \DLT{mixed_upper_bounds_ordinary_comparison}. We have
\[
 .314+3.5(6701h)+.84985+1.5Kh+2(.000041)<2.4999.
\]
Against $U$ use the single divisor of \DLT{exterior_divisor_ordinary_intersections} with $a_0:=.649$, since $.314+2(6701h)+.849973-1<.649$. The upper target is at most $a_0-T+.000062+o(1)<.15$. The three powers are bounded by
\[
 1.5a_0-1+.000031,\qquad 3a_0-4T+.000062,\qquad -.00002
\]
up to $8\cdot10^{-8}+o(1)$, all negative. The ordinary diagonal follows with level $.314$.

Against a short rough test use \DLT{marked_placements_short_entries}. The new lift splits into the same divisor terms with at most four nonunit factors since $5(.09)>.314$. For $A$ use the short alternatives at order one from \DLT{early_ordinary_prime} and for $B'$ use the classical range. The independent mean is zero across the split rows. As in \DLT{additional_short_row_pairings} there is no short projection on this row. The exterior lifts and their intersections are unchanged, and the marked pieces have zero prime entry by \DLT{early_ordinary_prime}.
\end{proof}

\begin{definition}[Cumulative mass for the extra row]\label{def:early_ordinary_mass}
Let $H_i$ be the cumulative $A,B'$ integer in \DLT{residual_base}. In each grade subtract the eight unrestricted charges for the thresholds of \DHLdef{def:early_ordinary} from its lower integer and take the positive part. Write $M_i$ for their sum and $w_i:=(M_i-H_i)_+$.
\end{definition}
\begin{lemma}[Joint recovery]\label{lem:early_ordinary_score}
For $F_0$ the combined comparison gives \[10^{36}P_0\ge998086468757982392785255294099487378.\]
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:early_ordinary_prime} and~\ref{lem:early_ordinary_lift} in \DLT{independent_choices_in_seven_squares}. At each selected interval $k\ge r$ the prime entry through $k+j\le C_s$ is zero. The ordinary selection beyond this cutoff is unchanged. With $D:=10^{24}$ take
\[
 q_i:=\sum_{k=i+549}^{K}\lfloor D\omega_k/.686\rfloor,
 \qquad x_i:=\lfloor Dq_i/(D+q_i)\rfloor.
\]
This is the ordinary minimization in \DLT{later_grade_two_score} with the new support. Let $z_i^*$ be the former $Z$ reward rounded down in units $1/D$, zero past $6564$. At each of the $1056$ degrees the rounded $B'$ reward is at least $x_i$, and $x_i\ge z_i^*$ in these units.

Use the three grade floors of \DHLdef{def:exterior_partition_central_endpoints} with the grade-zero reduction. Apply \DHLdef{def:mixed_evaluation_failure_sums} at the original grade caps and the parameters of \DHLdef{def:profile_evaluation_rounding}. The union bound in \DLT{mixed_evaluation_size_charges} works also in grade two by using $D_{i,2}$ at cap $.1705$. The union of $A,B',X$ covers every passing list, so its cumulative lower integer is $\max(H_i,M_i)$. This is at most $l_i$ by integer comparison. By summation by parts the additional reward in integer units is at least
\[
 \sum_{e<i\le6701}\lfloor (x_i-z_i^*)w_i/D\rfloor=11616878140260208456641605494820.
\]
Indeed the coefficient of the third cumulative mass is the difference of the two rewards. No separate lower bound on the mass of $X$ is required. The sums of $M_i,w_i$ are respectively
\[
 243050373745476532472388160628488207,\quad97340985525134942433338426733278.
\]
For the $A$ rows repeat \DLT{joint_score} with the floors of \DLT{residual_base}. In \DLT{split_reciprocal_residual} take $(a,b,c):=(1052119444,4200409,46800157)$. The residual calculation gives \[\sum_i q_i^\circ=1405567617200737068014,\qquad \min_n T_n=T_3=5096575324345124.\] The same moments give $D^\circ:=7455373727113582726790127110338$. With $v:=25639/10^9$ and the unchanged $s_0$ of \DLT{joint_score} the gain is at least
\[
 \lfloor (1+v)^2D^\circ-v^2s_0\rfloor=7455564873847260297411555610915.
\]
Add both gains to \DLT{residual_base}.
\end{proof}

\begin{lemma}[Ratio for $36$-tuples]\label{lem:single_profile_ratio_36}
For every fixed admissible $36$-tuple, the profile $F_1$ of Definition~\ref{def:joint_corrected} satisfies $B>0$ and $L/B<1.066078998997194$.
\end{lemma}
\begin{proof}
Use subscripts $0,1$ for the two profiles. Set $I:=I_0$ and take $a,b$ from Lemma~\ref{lem:joint_norm}. Set
\[
\begin{aligned}
 u&:=30866036818766629954989185086830631,\\
 p&:=998086468757982392785255294099487378.
\end{aligned}
\]
Then
\[
\begin{aligned}
 10^{36}L_0&=10^{36}(1+B_0-P_0)\\
 &\le 10^{36}+b+24527-p\\
 &=u,
\end{aligned}
\]
where the first step defines the loss, the second applies the bounds on $B_0$ and $P_0$ in Lemmas~\ref{lem:joint_norm} and~\ref{lem:early_ordinary_score}, respectively, and the third is subtraction.

Definition~\ref{def:small_degree_profile} gives $D=0$ above index sum $5646$. Thus
\[
\begin{aligned}
 10^{18} B_1&=10^{18}\frac{IB_0+\Delta J-\Delta I}{I+\Delta I}\\
 &>\frac{ab/10^{18}+355184858650\cdot10^{18}}{a+1+140403701199920}\\
 &>28948796244186743,\\
 10^{18} L_1&=10^{18}\frac{I L_0}{I+\Delta I}\\
 &<\frac{(a+1)u}{10^{18}(a+140403701199880)}\\
 &<30861703722176317,
\end{aligned}
\]
where in each calculation the first step follows from Lemma~\ref{lem:small_degree_change}, the second substitutes the endpoints of Lemmas~\ref{lem:joint_norm} and~\ref{lem:joint_change}, with $10^{36}L_0\le u$ for the loss, and the third follows by cross multiplication. Dividing by $10^{18}$ and using $P_1=1+B_1-L_1$ gives
\[
 B_1>.028948796244186743,\quad L_1<.030861703722176317,\quad P_1>.998087092522010426.
\]
Since $B_1>0$, the bound $L_1/B_1<1.066078998997194$ follows by cross multiplication from
\[
\begin{aligned}
 &1066078998997194\cdot28948796244186743\\
 &\quad-10^{15}\cdot30861703722176317=15224249068999142>0.
\end{aligned}
\]
\end{proof}

\begin{lemma}[Unconditional ratio]\label{lem:unconditional_loss_to_budget_ratio}
For every fixed admissible $35$-tuple, Definition~\ref{def:paired_loss_budget} gives
\[
 B_{35}>.00068577,\qquad L_{35}<.000609,\qquad L_{35}/B_{35}<.888053<1.
\]
\end{lemma}
\begin{proof}
For the profiles $F,U$ of Definition~\ref{def:paired_mesh_profiles}, Lemma~\ref{lem:paired_prime_lower} gives $\mathcal J(F,U)>.99847577$. Lemmas~\ref{lem:paired_ordinary_trace} and~\ref{lem:paired_trace_upper} give $\mathcal D_0\le\operatorname{tr}(QM)<.997790$. Subtracting the cost before restriction from the prime score gives the budget
\[
 B_{35}=\mathcal J(F,U)-\mathcal D_0>.99847577-.997790=.00068577.
\]
For the restricted profiles $G,Z$ of Definition~\ref{def:two_root_profiles}, Definition~\ref{def:two_root_residuals} gives $\mathcal J(G,Z)=\mathcal J(F,U)-\Delta$. Subtracting the loss from the budget gives the margin after restriction,
\[
 \begin{aligned}
 B_{35}-L_{35}&=\mathcal J(F,U)-\mathcal D-\Delta\\
 &=\mathcal J(G,Z)-\mathcal D.
 \end{aligned}
\]
The first equality follows by cancelling $\mathcal D_0$ in Definition~\ref{def:paired_loss_budget}, and the second uses the formula for $\mathcal J(G,Z)$. Lemma~\ref{lem:paired_excluded_charge} gives $L_{35}=\mathcal D-\mathcal D_0+\Delta<.000609$. Since $B_{35}>0$,
\[
 \frac{L_{35}}{B_{35}}
 <\frac{.000609}{B_{35}}
 <\frac{.000609}{.00068577}
 =\frac{60900}{68577}
 <.888053<1.
\]
The first two inequalities use the upper bound on the loss and the lower bound on the budget, respectively. Clearing decimals gives the fraction, and $888053\cdot68577-10^6\cdot60900=10581>0$ proves the upper bound.
\end{proof}

\section{The loss and the choice of the profile}\label{sec:profile_and_loss}

\subsection{Primes in shifted intervals}\label{subsec:large_modulus_loss}

\begin{definition}[Tuple and scale]\label{def:profile_loss_notation}
Until Section~\ref{subsec:two_root_lift} fix the tuple and scale of Definition~\ref{def:harmonic_measure_scale}.
\end{definition}

\begin{definition}[Prime interval]\label{def:shifted_prime_interval}
For $1\le i\le36$ put $\beta_i(m):=\mathbf 1_{\mathbb P}(m)\mathbf 1_{[x+h_i,2x+h_i)}(m)$. Use $\Delta$ from Definition~\ref{def:progression_discrepancy}.
\end{definition}

\begin{lemma}[Prime discrepancy]\label{lem:shifted_prime_discrepancy}
For $Q\le x$, $(a,Q)=1$ and $\chi$ nonprincipal modulo $Q$, both $|\Delta(\beta_i;Q,a)|$ and $|\sum_m\beta_i(m)\chi(m)|$ are $O(\sqrt{x}(\log x)^4)$.
\end{lemma}
\begin{proof}
For each nonprincipal character $\chi$ modulo $Q$ use Theorem~2.2.1 of S.~Slijep\v{c}evi\'c, \emph{Alp\"oge's proof of the Riemann hypothesis for Dirichlet $L$-functions} (2026). It gives $L(w,\chi)\ne0$ for $\Re w>1/2$. We apply it to the logarithmic derivative.

Put $\delta:=1/\log x$. For $w=\sigma+it$ with $\sigma>0$, partial summation over periods gives $|L(w,\chi)|\le Q|w|/\sigma$. On the disk about $2+it$ of radius $3/2-\delta/4$ choose the logarithm given at the center by the Euler product. Its real part is at most $O(\log(2Q(2+|t|)))$ and its value at the center is bounded absolutely. The Borel--Carath\'eodory inequality on the disk of radius $3/2-\delta/2$ and Cauchy's derivative estimate with radius $\delta/4$ give
\[
 |L'(w,\chi)/L(w,\chi)|\ll\delta^{-2}\log(2Q(2+|t|))
 \qquad(1/2+\delta\le\sigma\le2).
\]
For a half-integer $y\in[x/2,3x]$ put $c:=1+1/\log x$ and $H:=x^2$. Truncated Perron inversion gives
\[
 \sum_{m\le y}\Lambda(m)\chi(m)
 =-\frac{1}{2\pi\mathrm i}\int_{c-\mathrm i H}^{c+\mathrm i H}
 \frac{L'(w,\chi)}{L(w,\chi)}\frac{y^w}{w}\,\mathrm dw
 +O(x(\log x)^2/H).
\]
Indeed the truncation error is bounded by a constant times
\[
 H^{-1}\sum_{m\ge2}\frac{(y/m)^c\log m}{|\log(y/m)|}.
\]
On $y/2<m<2y$ use $|\log(y/m)|\gg |y-m|/x$ and sum the reciprocal distances. Off this range use $\sum_{m\ge2}m^{-c}\log m\ll(c-1)^{-2}$.

Shift to $\sigma=1/2+\delta$. The horizontal integrals are $O(x(\log x)^3/H)$. Since $x^\delta=\exp(1)$ and $\int_{-H}^H(1+|t|)^{-1}\,\mathrm dt\ll\log x$, the vertical integral is $O(\sqrt{x}(\log x)^4)$. The prime powers of exponent at least two contribute $O(\sqrt{x}(\log x)^2)$. Subtraction at half-integer endpoints and partial summation therefore give $\sum_m\beta_i(m)\chi(m)\ll\sqrt{x}(\log x)^4$ for Definition~\ref{def:shifted_prime_interval}. Orthogonality cancels the principal character in $\Delta$ and proves the bound.
\end{proof}

\subsection{Distribution with a prescribed divisor}\label{subsec:prescribed_divisor_distribution}

\begin{definition}[Scale convention]\label{def:prescribed_scale_convention}
In Sections~\ref{subsec:prescribed_divisor_distribution}--\ref{subsec:prescribed_prime_application} write $e(t):=\exp(2\pi\mathrm i t)$, $n\sim N$ for $N\le n<2N$, and $\ll_\circ$ for a bound allowing $x^\epsilon$ for every fixed $\epsilon>0$. Scales and moduli are polynomially bounded in $x$. Use the Dirichlet zero-free input of Lemma~\ref{lem:shifted_prime_discrepancy}, including conductor one.
\end{definition}

\begin{definition}[A divisor of the modulus]\label{def:prescribed_modulus_split}
Fix $0<\eta<10^{-3}$. For squarefree $b$ put $\theta:=\log_x b$ and $\lambda:=2\theta-1$. Take $.52\le\theta\le .592$ and require a divisor $r\mid b$ with $\lambda+2\eta\le\log_x r\le\lambda+3\eta$. Write $b=rq$.
\end{definition}

\begin{definition}[Smooth convolution]\label{def:prescribed_smooth_convolution}
Use $\alpha,\psi$ at scales $M,N$ as in Definition~\ref{def:coefficient_sequences}, with $MN\asymp x$ and $\psi$ smooth. Let $\mathcal B(N)$ consist of the moduli in Definition~\ref{def:prescribed_modulus_split} satisfying $\log_x N\ge2\theta-3/4+5\eta$.
\end{definition}

\begin{theorem}[One smooth factor]\label{thm:prescribed_smooth_distribution}
For each fixed $K>0$ the convolutions of Definition~\ref{def:prescribed_smooth_convolution} satisfy $\sum_{b\in\mathcal B(N)}\tau(b)^K\max_{a\in A(b)}|\Delta(\alpha*\psi;b,a)|\ll x^{1-\eta/2}$.
\end{theorem}
\begin{proof}
Use $\Delta$ of Definition~\ref{def:progression_discrepancy} and the residue lists of Definition~\ref{def:distribution_residue_classes} for positive order. Choose one unit independently and uniformly from each nonempty prime list. At any $b$ with nonempty list the maximizing class is selected with probability at least $C^{-\omega(b)}$, where $\omega(b)$ counts distinct prime divisors. Thus a uniform bound for one coherent choice costs at most $x^{o(1)}$ including $\tau(b)^K$. Apply Lemma~\ref{lem:prescribed_poisson_saving} below with this choice, using Definition~\ref{def:prescribed_scale_convention} to absorb the loss.
\end{proof}

\begin{definition}[Smooth weights]\label{def:prescribed_weight_convention}
Allow smooth weights on fixed compact subsets of $(0,\infty)$ with every fixed derivative $\ll_\circ1$. Use the same convention for Schwartz functions, with each fixed Schwartz seminorm $\ll_\circ1$. Write $\widehat w(y):=\int w(u)e(-uy)\,\mathrm du$ on the real line.
\end{definition}

\begin{lemma}[Smooth character sums]\label{lem:prescribed_smooth_character}
For $Y\ge1$, compact weights as in Definition~\ref{def:prescribed_weight_convention} and $|t|\le x^{O(1)}$, $|\sum_{n\ge1} w(n/Y)\chi(n)n^{\mathrm i t}|\ll_\circ \sqrt Y+\mathbf1_{\chi\ {\rm principal}}Y(1+|t|)^{-2}$.
\end{lemma}
\begin{proof}
Use the Dirichlet zero-free theorem cited in the proof of Lemma~\ref{lem:shifted_prime_discrepancy}. For a primitive nonprincipal character of conductor $f$ put $G(w):=L(w,\chi)$. For the primitive principal character put $G(w):=(w-1)\zeta(w)/(w+1)$. In both cases take the logarithm from the line $\Re w=2$. It is bounded there and for $0<\epsilon<1/4$ satisfies
\[
 |\log G(\sigma+\mathrm i v)|\ll_\epsilon \log(2f(2+|v|))
 \qquad(1/2+\epsilon/2\le\sigma\le2).
\]
Indeed apply the disk estimate of that proof with fixed radii. For the principal character the required polynomial bound follows by subtracting the integral of $u^{-w}$ from the zeta series, with error $O(1+|w|/\sigma)$ for $\sigma>0$.

Apply the three-lines theorem to $\exp((w-\mathrm i v)^2)\log G(w)$ on this strip. At $\sigma=1/2+\epsilon$ the bound is $O_\epsilon((\log(2f(2+|v|)))^{1-c_\epsilon})$ for some $c_\epsilon>0$. Hence $L(1/2+\epsilon+\mathrm i v,\chi)\ll_\circ1$ for polynomially bounded $v$. Missing Euler factors cost at most the divisor count of the modulus.

In Mellin inversion shift the variable $z$ in $Y^z L(z-\mathrm i t,\chi)\int_0^\infty w(u)u^{z-1}\,\mathrm du$ from real part $2$ to $1/2+\epsilon$. Repeated integration by parts permits truncation at a sufficiently large power of $x$ by the preceding polynomial bounds. The integral is $\ll_\circ Y^{1/2+\epsilon}$ and the possible pole at $1+\mathrm i t$ gives the second term by two integrations by parts. Take $\epsilon$ arbitrarily small.
\end{proof}

\subsection{A mean square with two divisibility conditions}\label{subsec:prescribed_mixed_mean}

\begin{definition}[Twisted sums]\label{def:prescribed_twisted_sum}
For the mean square in Section~\ref{subsec:prescribed_mixed_mean} use $H,M\ge1$, $Z:=HM$, a compact smooth weight $w$ of Definition~\ref{def:prescribed_weight_convention} and $|\alpha_m|\ll_\circ1$ on $m\asymp M$. For positive integers $i,j$ put
\[
 F_{\chi,i,j}(u):=\sum_{i\mid h,\ j\mid m} w(h/H)\overline{\alpha_m}\chi(m)e(uhm).
\]
\end{definition}

\begin{lemma}[Spaced points]\label{lem:prescribed_spaced_points}
For points $u$ separated modulo one by $0<\delta\le1$ and coefficients on an interval of length $L\ge1$, $\sum_u|\sum_n a_n e(nu)|^2\ll(\delta^{-1}+L)\sum_n|a_n|^2$.
\end{lemma}
\begin{proof}
Shift the frequencies to $[0,L]$ and denote the resulting polynomial by $G$. Integrate $|G(u)|^2\le |G(v)|^2+2\int_{I_u}|G G'|$ in $v$ on the interval $I_u$ of length $\delta$ about $u$. Sum over the disjoint intervals, divide by $\delta$ and use Cauchy--Schwarz and Parseval with $\|G'\|_2\le2\pi L\|G\|_2$.
\end{proof}

\begin{lemma}[Fixed conductor factor]\label{lem:prescribed_hybrid_sieve}
Fix an integer $f\ge1$, scales $F,V\ge1$ and coefficients $a_n$ on $n\asymp L$. Then $\sum_{k\sim F}\sum_{\chi\bmod fk}^{\mathrm{prim}}\int_{-V}^V|\sum_n a_n\chi(n)n^{\mathrm i t}|^2\,\mathrm dt\ll (fF^2V+L)\sum_n |a_n|^2$.
\end{lemma}
\begin{proof}
For a primitive character $\rho$ modulo $l$ its Gauss sum satisfies
\[
 \sum_{a\bmod l}\overline{\rho(a)}e(an/l)=\rho(n)\tau(\overline\rho),\qquad |\tau(\overline\rho)|^2=l.
\]
The first identity follows by a change of variable on units. For a nonunit $n$ use a unit congruent to one modulo $l/(n,l)$ on which $\rho$ is nontrivial, which exists by primitivity. Parseval gives the second identity. At fixed $t$, apply these identities and enlarge the orthogonality sum to all characters. This bounds the square sum on any subinterval of length $D\ge1$ by the additive square sum at reduced fractions of denominators $fk$. Distinct fractions are separated by at least $1/(4fF^2)$ since their cross differences are divisible by $f$. Apply Lemma~\ref{lem:prescribed_spaced_points}.

Majorize the integral by a nonnegative Schwartz weight $W(t/V)$ with compactly supported Fourier transform, obtained by squaring the modulus of a rescaled Fourier transform of a smooth bump. Only pairs $|\log(n/n')|\ll1/V$ survive. Split the support into intervals of length $1+L/V$. Each meets only a bounded number of other intervals in these pairs. Cauchy--Schwarz for the integrated cross terms reduces to the separate intervals. The preceding bound with $D=1+L/V$ and $\int W(t/V)\,\mathrm dt\ll V$ proves the claim.
\end{proof}

\begin{definition}[Mean over fractions]\label{def:prescribed_fraction_mean}
For $B,V\ge1$ let $\mathcal M_f(B,V;i,j)$ be the sum over $l\sim B$, $(l,f)=1$, reduced residues $u\bmod l$ and primitive $\chi\bmod f$ of
$\int_{-V}^V|F_{\chi,i,j}(u/l+y/Z)|^2\,\mathrm dy$.
\end{definition}

\begin{lemma}[Mixed mean square]\label{lem:prescribed_fraction_mean}
In Definitions~\ref{def:prescribed_twisted_sum} and~\ref{def:prescribed_fraction_mean}, $\mathcal M_f(B,V;i,j)\ll_\circ Z(fB^2V+Z+fBH)/(ij)$.
\end{lemma}
\begin{proof}
Put $a:=(m,l)$, $b:=(h,l/a)$ and $l=abk$. First separate these divisor choices in the square at cost $\tau(l)^2$. Write $m=am'$, $h=bh'$. Then $(m',bk)=(h',k)=1$ and the additive character is $e(uh'm'/k)$. Expand on the units modulo $k$ in multiplicative characters $\rho$. Orthogonality over $u$ gives a multiplier at most
\[
 ab|\tau(\overline\rho)|^2/\varphi(k)\ll_\circ ab/c
\]
when $\rho$ is induced from conductor $k_0$ and $k=ck_0$. Indeed each residue has at most $ab$ lifts. Inclusion and exclusion on $(n,c)=1$ in the Gauss sum leaves only the divisor $c$ by summing over lifts modulo $k_0$. The magnitude is at most $\sqrt{k_0}$ by the proof of Lemma~\ref{lem:prescribed_hybrid_sieve}.

For fixed $a,b,c$ put $H_b:=H/[i,b]$, $M_a:=M/[j,a]$, where brackets denote least common multiples. Separate $e(yhm/Z)$ by Mellin inversion on the product. More precisely, for any coefficients $z_n$ supported on $n\asymp Z$ and of polynomial size,
\[
 \int_{-V}^V |\sum_n z_n e(yn/Z)|^2\,\mathrm dy
 \ll\int_{|t|\le x^\epsilon V}|\sum_n z_n (n/Z)^{\mathrm i t}|^2\,\mathrm dt+O_A(x^{-A}).
\]
Insert a fixed smooth cutoff in $n/Z$ and truncate its Mellin inversion with the exponential by integration by parts. After interchanging the finite sum and integral, Fourier Plancherel in $y$, then Mellin Plancherel on the fixed support, give the inequality. This applies to $n=hm$.

By Lemma~\ref{lem:prescribed_smooth_character} the squared $h'$ sum costs $\ll_\circ H_b+\mathbf1_{k_0=1}H_b^2(1+|t|)^{-4}$. Here $h'$ runs over multiples of $i/(i,b)$, and nonempty scales below one are bounded below by a positive constant. For the first term the $m'$ sum has the primitive twist modulo $fk_0$ induced by $\chi$ and the primitive part of $\rho$. The remaining mask is $(m',bc)=1$. Its coefficients are common to all $k_0$ and have squared norm $\ll_\circ M_a$ on an interval of length $O(M/a)$. Each product twist determines both factors since $(f,k)=1$. Thus Lemma~\ref{lem:prescribed_hybrid_sieve} bounds this part by
\[
 \ll_\circ\sum_{a,b,c}\frac{ab}{c} H_b M_a
 (f(B/(abc))^2 V+M/a)\ll_\circ \frac{Z}{ij}(f B^2V+Z).
\]
For the last step use $[j,a]=ja/(j,a)$, $[i,b]=ib/(i,b)$, $b\ll H$, and $\sum_{n\le X}(n,i)/n\le\tau(i)(1+\log X)$ by divisor expansion. Apply the same bound with $j$.

For $k_0=1$ use orthogonality modulo $f$ at fixed $t$ on the $m'$ sum. Its square sum is $\ll_\circ(f+M/a)M_a$ by counting terms in each class. Since $c=l/(ab)$, the remaining contribution is
\[
 \ll_\circ\sum_{l\sim B}\sum_{ab\mid l}\frac{(ab)^2}{l}H_b^2(f+M/a)M_a
 \ll_\circ \frac{Z^2}{ij}(1+f B/M).
\]
Indeed $\sum_{l\sim B,\,ab\mid l}1/l\ll1/(ab)$ and $(b,i)^2\le i(b,i)$. This proves the estimate since $Z/M=H$.
\end{proof}

\subsection{A square over the complementary modulus}\label{subsec:prescribed_projective_square}

\begin{definition}[Reciprocal sums]\label{def:prescribed_reciprocal_sum}
In Section~\ref{subsec:prescribed_projective_square} take $r\sim R$, $q\sim Q$, $rq$ squarefree and $a_{rq}$ a unit fixed modulo $r$ at $a_r$. Use Definitions~\ref{def:prescribed_twisted_sum} and~\ref{def:divisor_incidence_conventions} and put
\[
 T_{r,q}:=\sum_{(h,m)=1,\ (m,rq)=1} w(h/H)\alpha_m e_{rq}(a_{rq}h/m).
\]
\end{definition}

\begin{definition}[Sizes of the two moduli]\label{def:prescribed_reciprocal_scales}
Assume $Z\ge R$, $Z\sqrt R\le Q^2$ and $H\sqrt R\le Q$. Put $Y:=\sqrt{Z/R}$ and fix a nonnegative smooth weight $W$ with compact support in $(0,\infty)$ majorizing $\mathbf1_{[1,2]}$.
\end{definition}

\begin{lemma}[Mean square of reciprocal sums]\label{lem:prescribed_reciprocal_square}
Under Definitions~\ref{def:prescribed_reciprocal_sum} and~\ref{def:prescribed_reciprocal_scales}, $\sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2 Z$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:prescribed_projective_majorant} below. Lemma~\ref{lem:prescribed_small_denominators} bounds the principal terms and the cost of dropping the frequency weight on the other terms. Lemma~\ref{lem:prescribed_conductor_average} bounds the resulting nonprincipal sum. The divisibility conditions there cost at most $\sum_{i,j\ll H}1/(ij)\ll_\circ1$.
\end{proof}

\begin{definition}[Frequency weight]\label{def:prescribed_frequency_weight}
For $q\ge1$ and $s\bmod rq$ put $n:=(q,s)$, $t:=q/n$ and
\[
 \omega_q(s):=\prod_{p\mid n,\ p\nmid t}\frac p{p+1}
 \sum_{l\mid n,\ (l,t)=1,\ lt\ge Y}\frac{\mu^2(l)}l.
\]
\end{definition}

\begin{definition}[Product of twisted sums]\label{def:prescribed_twisted_product}
With $F$ from Definition~\ref{def:prescribed_twisted_sum} write $G_{\chi,i,j}(u):=F_{\chi,i,j}(u)\overline{F_{\bar\chi,j,i}(u)}$. Put $G_\chi:=\sum_{i,j\ll H}\mu(i)\mu(j)G_{\chi,i,j}$, including all divisors of the occurring $h$.
\end{definition}

\begin{definition}[Average over frequencies]\label{def:prescribed_frequency_average}
For $\chi\bmod r$ and weights $v_q(s)$ write
\[
 \mathcal A_r(\chi,v,G):=\sum_{q\ge1} W(q/Q)\sum_{s\bmod rq}v_q(s)\chi(s)G(s/(rq)).
\]
\end{definition}

\begin{lemma}[Positive majorant]\label{lem:prescribed_projective_majorant}
With the weights and sums of Definitions~\ref{def:prescribed_frequency_weight}--\ref{def:prescribed_frequency_average}, each squarefree $r\sim R$ satisfies $\sum_q |T_{r,q}|^2\le\varphi(r)^{-1}\sum_{\chi\bmod r}\overline{\chi(a_r)}\mathcal A_r(\chi,\omega,G_\chi)$.
\end{lemma}
\begin{proof}
Write $z=(h,m)$, $z'=(h',m')$, $D:=hm'-h'm$. Initially $(h,m)=(h',m')=1$ and $(mm',r)=1$. Associate to $z$ its projective class $[h:m]$ at each $p\mid q$. The factor of the phase modulo $p$ is a nonconstant additive character of $h/m$ on the $p$ finite classes, extended by zero at infinity. It has sum zero and squared norm $p$. Project off constants in every factor and apply Cauchy--Schwarz. For squarefree $rq$ this bounds $|T_{r,q}|^2$ by the quadratic form in $w(h/H)\alpha_m$ with kernel
\[
 e_r(a_r D/(qmm'))\prod_{p\mid q} p(\mathbf1_{p\mid D}-1/(p+1)).
\]
Here $p\mid D$ is equality of the two classes. We extend the bound to a sum over all $q$ by adding nonnegative forms.

For $p^j\Vert q$, $p\nmid r$, put $c_l(D):=\sum_{u\bmod l}^{*}e_l(uD)$, summing over units. Use the following kernels indexed by $0\le k\le j$,
\[
 K_{p,0}:=p/(p+1),\qquad K_{p,1}:=c_p(D)+1/(p+1),\qquad K_{p,k}:=c_{p^k}(D)\quad(k\ge2).
\]
The first two are positive semidefinite by constancy and the preceding projection. For $k\ge2$ the kernel is $p^k\mathbf1_{p^k\mid D}-p^{k-1}\mathbf1_{p^{k-1}\mid D}$. Each projective class modulo $p^{k-1}$ has $p$ lifts, by normalizing either unit coordinate. Cauchy--Schwarz on these lifts proves positivity.

For $p\mid r$ put $j:=\operatorname{ord}_p q$, $b_p:=rq/p^{j+1}$. Use only index $k=j$, with kernel
\[
 \sum_{s\bmod p^{j+1},\ smm'\equiv a_r\bmod p} e_{p^{j+1}}(sD/b_p)
 =p^j\mathbf1_{p^j\mid D}\,e_{p^{j+1}}(a_r(h/m-h'/m')/b_p).
\]
This is the geometric sum over the lifts of $a_r/(mm')$ modulo $p$. The right side is positive semidefinite by diagonal conjugation of an equality kernel.

Multiply the kernels over primes and sum over index choices with $\prod p^k\ge Y$. Products preserve positivity by tensoring Gram vectors. For squarefree $rq$ with $q\sim Q$ the original term occurs since $Q\ge Y$. Thus we may sum the enlarged forms with weight $W(q/Q)$.

At a prime outside $r$ a nonzero local frequency occurs only at the index of its conductor, with coefficient one. A zero frequency has coefficients $p/(p+1)$ and $1/(p+1)$ at indices zero and one. Consequently the coefficient of $e_{rq}(sD)$ is $\mathbf1_{smm'\equiv a_r\bmod r}\omega_q(s)$ by Definition~\ref{def:prescribed_frequency_weight}. Indeed the obligatory indices give $t=q/(q,s)$, and choosing index one at additional primes gives the divisor $l$ with relative weight $1/l$.

Expand the congruence by character orthogonality. Expand the two coprimality conditions by $i\mid(h,m)$ and $j\mid(h',m')$ with weights $\mu(i)\mu(j)$. Pair $h$ with $m'$ and $h'$ with $m$ in $D$. This gives exactly Definitions~\ref{def:prescribed_twisted_product} and~\ref{def:prescribed_frequency_average}.
\end{proof}

\begin{lemma}[Small denominators]\label{lem:prescribed_small_denominators}
For $r\sim R$ the principal term and the sum over nonprincipal $\chi$ with weight $\omega-1$ in Lemma~\ref{lem:prescribed_projective_majorant} are each $\ll_\circ Q^2Z$ in absolute value.
\end{lemma}
\begin{proof}
For fixed $i,j$ and $t\sim T$, the reduced fractions $u/(rt)$ are spaced by at least $1/(4rT^2)$. The Fourier coefficients of $F_{\chi,i,j}$ have squared sum $\ll_\circ Z/(ij)$ by counting factorizations of $hm$. Thus by Lemma~\ref{lem:prescribed_spaced_points} and Cauchy--Schwarz,
\[
 \sum_{t\sim T}\sum_{u\bmod rt}^{*}|G_{\chi,i,j}(u/(rt))|\ll_\circ (Z+rT^2)Z/(ij).
\]
Put $q=nt$, $s=nu$ with $n=(s,q)$. Nonzero terms have $(n,r)=1$ and $(u,rt)=1$. The weight in Definition~\ref{def:prescribed_frequency_weight} is at most one, equals one for $t\ge Y$ and is $\ll_\circ t/Y$ otherwise, by summing over $l\ge Y/t$. The principal term after division by $\varphi(r)$ is therefore bounded, on each scale, by
\[
 \ll_\circ \frac{Q}{rT}\min(1,T/Y)(Z+rT^2)Z\ll_\circ Q^2Z,
\]
using $Z=RY^2$, $T\ll Q$, $Y\le Q$ and the harmonic sums in $i,j$.

For nonprincipal $\chi$ only $t<Y$ occurs in the difference. At fixed $t,u$, the weight $\omega_{nt}(nu)-1$ equals
\[
 -\prod_{p\mid n,\ p\nmid t}(1-1/(p+1))
 \sum_{l\mid n,\ (l,t)=1,\ lt<Y}\mu^2(l)/l
\]
when $\chi(n)\ne0$. Expand the product by squarefree divisors $v$ of $n$. The coefficients are bounded by $1/v$. For each $l,v$ the sum of $\chi(n)W(nt/Q)$ over multiples of $[l,v]$ is $\ll_\circ\sqrt r$. To see this, remove the extra coprimality masks of the inducing primitive character by inclusion and exclusion. On each progression of multiples, factor out the multiplier. For a primitive nonprincipal character of conductor $f$ and a scale $U$ the Fourier expansion from Lemma~\ref{lem:prescribed_hybrid_sieve} and Poisson summation give the bound
\[
 \frac U{\sqrt f}\sum_{k\ne0}|\widehat W(kU/f)|\ll\sqrt f.
\]
Summing $1/(lv)$ costs $x^{o(1)}$. The spaced point bound with $T\le Y$ now gives $\ll_\circ\sqrt R Z^2$ after averaging over characters and summing $i,j$. This is $\ll_\circ Q^2 Z$ by Definition~\ref{def:prescribed_reciprocal_scales}.
\end{proof}

\subsection{Averaging the remaining characters}\label{subsec:prescribed_remaining_characters}

\begin{definition}[Smoothing a frequency]\label{def:prescribed_frequency_smoothing}
Retain the scales of Section~\ref{subsec:prescribed_projective_square}. Choose an even Schwartz function $K$ with $\widehat K$ smooth, compactly supported and equal to one on $[-C,C]$, where the frequencies of every $G_{\chi,i,j}$ have modulus at most $CZ$.
\end{definition}

\begin{definition}[Induced characters]\label{def:prescribed_induced_characters}
For a nonprincipal character modulo squarefree $r$ let $\chi^*$ have conductor $f>1$ and induce $\chi$. Write $r=fc$. For $l\mid c$ put $a:=c/l$ and
\[
 \Phi(u):=\sum_{q\ge1} W(q/Q)\sum_{n\in\mathbb Z}\chi^*(n)K(Z(n/(faq)-u)).
\]
\end{definition}

\begin{lemma}[Two Poisson summations]\label{lem:prescribed_double_poisson}
For $G=G_{\chi,i,j}$ the contribution of $l$ to $\mathcal A_r(\chi,1,G)$ is $\mu(l)\chi^*(l) Z\int_0^1 G(u)\Phi(u)\,\mathrm du$.
\end{lemma}
\begin{proof}
Convolution on the circle with the periodization of $ZK(Zu)$ fixes $G$ by Definition~\ref{def:prescribed_frequency_smoothing}. Sum over all lifts of $s\bmod rq$ and use
$\chi(s)=\chi^*(s)\sum_{l\mid(c,s)}\mu(l)$. Putting $s=ln$ gives Definition~\ref{def:prescribed_induced_characters} and the asserted formula.

For use in Lemma~\ref{lem:prescribed_rational_arcs} put $T:=Z/(aQ)$. On residue classes modulo $f$ apply Poisson summation in $n$. The Gauss sum identity in the proof of Lemma~\ref{lem:prescribed_hybrid_sieve} gives
\[
 \Phi(u)=\frac{a\tau(\chi^*)}{Z}\sum_{k\ne0}\overline{\chi^*(k)}
 \sum_{q\ge1} q W(q/Q)\widehat K(aqk/Z)e(-akqu).
\]
There is no constant term because $f>1$. Poisson summation in $q$ gives
\[
\begin{aligned}
 \Phi(u)&=\frac{aQ^2\tau(\chi^*)}{Z}\sum_{k\ne0}\sum_{b\in\mathbb Z}\overline{\chi^*(k)}\,W_1(k/T,Q(aku-b)),\\
 W_1(y,z)&:=\int vW(v)\widehat K(yv)e(-zv)\,\mathrm dv.
\end{aligned}
\]
The first argument has bounded support. Integration by parts in $v$ gives rapid decay in the second argument with every fixed derivative.
\end{proof}

\begin{definition}[Reduced centers]\label{def:prescribed_reduced_centers}
In the proof of Lemma~\ref{lem:prescribed_double_poisson} write $(k,b)=n(t,b_1)$ with $t>0$, $(t,b_1)=1$ and $n\ne0$. Put $g:=(a,b_1)$, $d:=a/g$, $v:=b_1/g$. The center is $v/(dt)$, with $(v,dt)=1$ and $(dt,f)=1$ on nonzero terms.
\end{definition}

\begin{definition}[Scales of the centers]\label{def:prescribed_arc_scales}
Use $l\sim L$, $g\sim G$, $d\sim D$, $t\sim B$ and $1+Z|u-v/(dt)|\sim V$ with dyadic scales. Put $P:=Z/(GDQBV)$. Thus $fLGD\asymp R$.
\end{definition}

\begin{lemma}[Cancellation at a reduced center]\label{lem:prescribed_rational_arcs}
Up to negligible errors one may take $x^{-\epsilon}\le P\ll x^\epsilon fD$. In the last sum for $\Phi$, the sum in $n$ at each center is $\ll_\circ\sqrt P$ before the prefactor.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:prescribed_reduced_centers} and~\ref{def:prescribed_arc_scales}. The maximum absolute argument of $W_1$ is comparable to
\[
 |n|\max(t/T,Qat|u-v/(dt)|)\asymp |n|/P.
\]
Split the two signs and take a smooth dyadic partition $|n|\asymp U$. After rescaling, every fixed derivative of the weight is $O_{A}((1+U/P)^{-A})$ for each $A>0$, increasing the decay exponent before differentiation. Lemma~\ref{lem:prescribed_smooth_character} gives $\ll_\circ\sqrt U(1+U/P)^{-A}$, since $\chi^*$ is nonprincipal. Summing proves the bound. For $P<x^{-\epsilon}$ the contribution saves every power of $x$. These truncations cost only polynomially many terms since $|k|\ll T$ and rapid decay permits truncating $|b|$ at a sufficiently large power of $x$.

For the upper cutoff return first to the original $\Phi$. Outside the union of the intervals
\[
 |u-m/(faq)|\le x^\epsilon/Z,\qquad (m,f)=1,\quad q\asymp Q,
\]
the entire function is $O_A(x^{-A})$ for all $A$. Restrict the integral to this union before using Poisson summation. On it $mdt-vfaq$ cannot vanish, since it is a unit modulo every prime of $f$. Thus
\[
 \frac1{faqdt}\le |m/(faq)-v/(dt)|\ll x^\epsilon V/Z.
\]
Substitution gives $P\ll x^\epsilon fD$.
\end{proof}

\begin{lemma}[Removing a varying mask]\label{lem:prescribed_mask_average}
In Lemma~\ref{lem:prescribed_fraction_mean} one may restrict $m$ to $(m,c)=1$ with $c$ varying with the fraction and character, provided $c\le x^{C}$ for a fixed $C$.
\end{lemma}
\begin{proof}
Expand the mask by $j'\mid(c,m)$. Apply Cauchy--Schwarz at cost $\tau(c)$, then sum over all $j'\le x^C$ after dropping $j'\mid c$ in the nonnegative sums. Lemma~\ref{lem:prescribed_fraction_mean} now has $[j,j']$ in place of $j$. The extra factor is at most $\sum_{j'\le x^C}(j,j')/j'\le\tau(j)(1+C\log x)$.
\end{proof}

\begin{lemma}[Average at fixed conductor]\label{lem:prescribed_conductor_average}
For fixed $f>1$, the sum of $|\mathcal A_r(\chi,1,G_{\chi,i,j})|/\varphi(r)$ over squarefree $r\sim R$ and characters of conductor $f$ is $\ll_\circ RQ^2 Z/(fij)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:prescribed_double_poisson} and the bounds in Lemma~\ref{lem:prescribed_rational_arcs}. On each block, after the normalization $Z/\varphi(r)$ the factor outside the integral is bounded by
\[
 \ll_\circ \frac{aQ^2\sqrt f}{r}\sqrt P\ll_\circ\frac{Q^2\sqrt P}{L\sqrt f}.
\]
Fix $l,g$ in their blocks. Keep $d$ variable. The reduced denominators $dt\asymp DB$ have at most $\tau(dt)$ decompositions, each determining $a=gd$ and $r=flgd$. Each residue $v\bmod dt$ has $O(x^\epsilon)$ relevant lifts since $V/Z\ll x^\epsilon/(GDQB)$ and $0\le u\le1$. For each lift set $y=Z(u-v/(dt))$, so $|y|\le2V$.

Apply Cauchy--Schwarz to the two factors of $G_{\chi,i,j}$ over $d,t,v,\chi^*,y$. The extra condition $(m,c)=1$ in the inducing character is precisely the mask in Lemma~\ref{lem:prescribed_mask_average}. Hence Lemma~\ref{lem:prescribed_fraction_mean}, with denominator scale comparable to $DB$ and integration length $4V$, bounds the sum of the absolute integrals for these $l,g$ by
\[
 \ll_\circ\frac{fD^2B^2V+Z+fDBH}{ij}.
\]
Here $\mathrm du=\mathrm dy/Z$ cancels the factor $Z$ in the mixed mean. The interchange of $i,j$ and conjugation of the primitive characters preserve the bound.

Sum over $O(LG)$ choices and divide by $RQ^2 Z/(fij)$. Since $R\asymp fLGD$, the three resulting terms are
\[
 \frac{\sqrt{fP}\,DB^2V}{LZ},\qquad
 \frac{\sqrt P}{L\sqrt f D},\qquad
 \frac{\sqrt{fP}\,BH}{LZ}.
\]
Use $P\ge x^{-\epsilon}$ and $BV=Z/(GDQP)$ in the first and third terms. They are at most a constant times
\[
 x^{3\epsilon/2}\frac{\sqrt f Z}{LG^2 DQ^2},\qquad
 x^{\epsilon/2}\frac{\sqrt f H}{LGDQ},
\]
respectively. Both are $\ll_\circ1$ by Definition~\ref{def:prescribed_reciprocal_scales}. For the middle term use $P\ll x^\epsilon fD$. Take $\epsilon$ arbitrarily small and sum the logarithmically many blocks. Finally $\sum_{1<f\le2R}1/f\ll\log(2R)$, giving the nonprincipal estimate used in Lemma~\ref{lem:prescribed_reciprocal_square}.
\end{proof}

\begin{lemma}[Saving for a coherent class]\label{lem:prescribed_poisson_saving}
For Definition~\ref{def:prescribed_smooth_convolution} and one coherent unit class $a_b$, $\sum_{b\in\mathcal B(N)}|\Delta(\alpha*\psi;b,a_b)|\ll x^{1-3\eta/4}$.
\end{lemma}
\begin{proof}
Choose one split per modulus as in Definition~\ref{def:prescribed_modulus_split}. Poisson summation on the progression in the smooth variable gives
\[
 \Delta(\alpha*\psi;b,a_b)=\frac{N}{b}\sum_{(m,b)=1}\alpha_m
 \sum_{h\ne0}\widehat\psi(hN/b)
 (e_b(a_b h/m)-c_b(h)/\varphi(b)).
\]
Here $c_b$ is the sum over units in the proof of Lemma~\ref{lem:prescribed_projective_majorant}. The constant terms cancel. For squarefree $b$, $|c_b(h)|\le(b,h)$ by the prime factors. Expanding the gcd by divisors gives
\[
 \sum_{h\ne0}|\widehat\psi(hN/b)|(b,h)
 \le\sum_{d\mid b}d\sum_{k\ne0}|\widehat\psi(kdN/b)|\ll_\circ b/N.
\]
Thus the terms with $c_b$ cost $\ll_\circ M$ in total by summing $1/\varphi(b)\le\tau(b)/b$.

Fix $\epsilon=\eta/10$. Split $r\sim R$, $q\sim Q$, separate the two signs and take a smooth partition of $|h|$ at scales $1\le H\ll x^\epsilon RQ/N$. The rest costs $O_A(x^{-A})$ for every $A$ by rapid decay. After extracting $N/(RQ)$ the weight at $z=|h|/H$, $y=b/(RQ)$ is
\[
 w_y(z):=\phi(z)y^{-1}\widehat\psi(\pm HNz/(RQy)),\qquad 1\le y\le4,
\]
with a fixed smooth cutoff $\phi$ away from zero. Both $w_y$ and $\partial_y w_y$ satisfy Definition~\ref{def:prescribed_weight_convention} uniformly by rapid decay. Use $w_y=w_1+\int_1^4\mathbf1_{v\le y}\partial_v w_v\,\mathrm dv$. Thus the remaining dependence on $b$ only restricts the set of moduli. The sign may be absorbed into the coherent class.

Write $\rho:=\log_x R$, $\gamma:=\log_x N$. Up to $O(1/\ell)$ in exponents, $\log_x(RQ)=\theta$ and $\lambda+2\eta\le\rho\le\lambda+3\eta$. Hence
\[
\begin{aligned}
 \log_x(HM\sqrt R/Q^2)&\le1-\theta-2\gamma+5\rho/2+\epsilon+o(1)
 \le-5\eta/2+\epsilon+o(1),\\
 \log_x(H\sqrt R/Q)&\le3\rho/2-\gamma+\epsilon+o(1)
 \le\theta-3/4+\epsilon+o(1).
\end{aligned}
\]
Extract $g=(|h|,m)$ and cancel it in the phase, since $(g,b)=1$. This gives Definition~\ref{def:prescribed_reciprocal_sum} at scales $H/g,M/g$ with coefficients $\alpha_{gm}$, imposing $(g,b)=1$ outside. A nonempty scale below one may be replaced by one with a bounded rescaling. Since $g\ll H$ and $M/H\gg x^{1-\theta-\epsilon}\gg R$, all three hypotheses of Definition~\ref{def:prescribed_reciprocal_scales} hold with room for constant factors.

Apply Lemma~\ref{lem:prescribed_reciprocal_square}, with the character average of Section~\ref{subsec:prescribed_remaining_characters}, and Cauchy--Schwarz over the $O(RQ)$ pairs. Summing over $g$ costs a harmonic sum. The resulting bound on each block is
\[
 \ll_\circ\frac{N}{RQ}\sum_{g\ll H}\sqrt{RQ\cdot RQ^2 HM/g^2}
 \ll_\circ x^{(1+\epsilon)/2}RQ/\sqrt R\ll_\circ x^{1-\eta+\epsilon/2}.
\]
Summing the logarithmically many scales proves the assertion.
\end{proof}

\subsection{Prime sums on moduli with specified divisors}\label{subsec:prescribed_prime_application}

\begin{definition}[Divisor requirements]\label{def:prescribed_prime_divisors}
Fix $\eta:=10^{-6}$. For squarefree $b$ retain $\theta,\lambda$ of Definition~\ref{def:prescribed_modulus_split}. A split at $\gamma$ is $b=rq$, $u\mid r$, $v\mid q$ with
\[
 \gamma-\log_x r\in[2,3]\eta,\quad \log_x u-2\lambda\in[6,7]\eta,\quad \log_x v-\lambda/2\in[1.6,1.9]\eta.
\]
\end{definition}

\begin{definition}[Moduli for prime sums]\label{def:prescribed_prime_moduli}
Put $a(\theta):=.30+2\lambda+30\eta$. For $.52\le\Theta\le.52565$ let $\mathcal B_*(\Theta)$ consist of squarefree $b$ with $.52\le\theta\le\Theta$ admitting a split of Definition~\ref{def:prescribed_prime_divisors} for every $a(\theta)\le\gamma\le1/2$.
\end{definition}

\begin{definition}[Discrepancy on a family]\label{def:prescribed_family_estimate}
For a set $\mathcal B$ of squarefree moduli write $f\in\mathcal E(\mathcal B)$ for the bound of Definition~\ref{def:divisor_discrepancy_distribution} with $\mathcal D_j$ replaced by $\mathcal B$ and the residue lists for $j>0$.
\end{definition}

\begin{lemma}[Smooth range]\label{lem:prescribed_smooth_range}
For $\alpha,\psi,M,N$ of Definition~\ref{def:prescribed_smooth_convolution}, $\alpha*\psi\in\mathcal E(\mathcal B_*(\Theta))$ if $\log_x N\ge 2\Theta-3/4+5\eta$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:prescribed_prime_moduli}, $a(\theta)\le .40263<1-\theta\le1/2$. At $\gamma=1-\theta$ the complementary divisor $q$ has exponent in $\lambda+[2,3]\eta$. Use this $q$ as the prescribed divisor in Theorem~\ref{thm:prescribed_smooth_distribution}. Its power saving gives Definition~\ref{def:prescribed_family_estimate}.

At $\Theta=.52565$ the lower endpoint is $.301305$. At this modulus exponent Lemma~\ref{lem:single_smooth_factor_estimate} requires $2\omega>.02565$ by Definition~\ref{def:divisor_discrepancy_moduli}, hence $\log_x N>.25+7\omega+2\delta>.339775$. The present smooth estimate only uses the single divisor $q$ above.
\end{proof}

\begin{lemma}[Bilinear range]\label{lem:prescribed_bilinear_range}
For Definition~\ref{def:divisor_incidence_coefficients}, $\alpha*\beta\in\mathcal E(\mathcal B_*(\Theta))$ if $a(\Theta)\le\gamma:=\log_x N\le1/2$.
\end{lemma}
\begin{proof}
Use one split at $\gamma$ per modulus. In Definitions~\ref{def:divisor_incidence_moduli} and~\ref{def:divisor_incidence_divisors} take $d=r/u$ and $v_*=w_*=v$. Subdivide $r,q,d,v$ dyadically. Within each block we can fix one $d$ per $r$ and one $v$ per $q$ among the choices in the block, since only their sizes and divisibility enter. This changes exponents by $O(1/\ell)$, suppressed below. Write
\[
\begin{aligned}
 e'&:=\gamma-\log_x r, & h_0&:=\lambda+e',\\
 \rho&:=\log_x u-2\lambda-e'\in[3,5]\eta, &
 \xi&:=2\log_x v-h_0\in[.2,1.8]\eta.
\end{aligned}
\]
The exponents of $R,Q$ are $\gamma-e',\theta-\gamma+e'$. Thus $R\ll Nx^{-2\eta}$, $Q\le N$, $RQ^2\le x^{.69}$ and $RQ\gg x^{.52}$ since $\gamma\ge.38003$. The exponents of $H_0,S_*,\Delta$ are $h_0,h_0+\xi,\gamma-2h_0-\rho$. In particular $J=1+O(x^{\xi-\rho})=O(1)$ and $K$ has exponent $1-2\gamma+4h_0+\xi+\rho$.

In Definition~\ref{def:divisor_incidence_scale_conditions} the first two exponents are $-\xi,-\rho$. Since $\gamma\ge .30+2\lambda+30\eta$, the other two satisfy
\[
\begin{aligned}
 4h_0-2\gamma+.5+(\xi+\rho)/2
 &\le-.1+(-60+12+3.4)\eta,\\
 10h_0-5\gamma+1.5+(3\xi+5\rho)/2
 &\le(-150+30+15.2)\eta.
\end{aligned}
\]
Thus $c=\eta/10$ works for large $x$. Lemma~\ref{lem:divisor_incidence_two_divisors} gives arbitrary logarithmic savings for a coherent class, including the sum over blocks.

To insert weights and maxima, first take $\tau(b)\le\ell^D$. The random choice in the proof of Theorem~\ref{thm:prescribed_smooth_distribution} costs at most $\tau(b)^{\log_2 C}$ since $b$ is squarefree. Absorb all fixed logarithmic powers. On the complement, Lemmas~\ref{lem:divisor_discrepancy_convolution} and~\ref{lem:divisor_moment_bounds} bound each discrepancy by $O((x/b)\tau(b)^{C'}\ell^{C'})$, using a constant multiple of $x$ for the support. Insert $\tau(b)\ell^{-D}$ and use $\sum_{b\le x}\tau(b)^E/b\ll_E\ell^{O_E(1)}$ by partial summation of the divisor moments. Take $D$ sufficiently large.
\end{proof}

\begin{definition}[Factor exponents]\label{def:prescribed_local_exponents}
For the convolution $F$ of Definition~\ref{def:divisor_discrepancy_localized_factors} write $N_j\ge1$ for its scales, $X:=\prod_j N_j$ and $t_j:=\log_X N_j$. Thus $\sum_j t_j=1$.
\end{definition}

\begin{lemma}[Two tests for a product]\label{lem:prescribed_local_tests}
We have $F\in\mathcal E(\mathcal B_*(\Theta))$ if some $t_j\ge2\Theta-3/4+6\eta$ or some subsum belongs to $[a(\Theta)+\eta,1/2]$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:prescribed_local_exponents}, the conversion to base $x$ costs $O(1/\ell)$. In the first case a factor with the indicated exponent cannot have a truncated M\"obius multiplier unless the product vanishes. Apply Lemma~\ref{lem:prescribed_smooth_range} with the convolution of the other factors, using the convolution unit for an empty list.

In the second case use the subsum as the scale exponent of $\beta$. Its group contains a factor of scale at least $x^\kappa$ for some fixed $\kappa>0$ since the number of factors is bounded. This factor has property $S$ by Lemma~\ref{lem:divisor_discrepancy_smooth_cutoffs}. Both groups satisfy the coefficient bounds and $\beta$ inherits $S$ by Lemma~\ref{lem:divisor_discrepancy_convolution}. A scale between $\sqrt x$ and $2\sqrt x$ may be taken at $\sqrt x$ by changing the support constants. Apply Lemma~\ref{lem:prescribed_bilinear_range}.
\end{proof}

\begin{lemma}[All products]\label{lem:prescribed_local_products}
Every $F$ of Definition~\ref{def:prescribed_local_exponents} belongs to $\mathcal E(\mathcal B_*(.52499))$.
\end{lemma}
\begin{proof}
Here $2\Theta-3/4+6\eta=.299986$ and $a(\Theta)+\eta=.399991$. By Lemma~\ref{lem:prescribed_local_tests} and complementation we may suppose each $t_j<.3$ and no subsum lies in $[.4,.6]$. Take a largest subsum $t<.4$. The complement has sum $1-t>.6$, hence at least three terms. Each exceeds $.6-t>.2$ by maximality and the excluded interval. Any two then have sum in $(.4,.6)$, a contradiction.
\end{proof}

\begin{lemma}[Passage to primes]\label{lem:prescribed_prime_transfer}
If every localized product of Definition~\ref{def:prescribed_local_exponents} lies uniformly in $\mathcal E(\mathcal B_*(\Theta))$, then so does each $\beta_i$ of Definition~\ref{def:shifted_prime_interval}.
\end{lemma}
\begin{proof}
Take an arbitrary interval in $[x,2x)$ and put $h=\ell^{-D}$. Apply the identity and smooth partition in the proof of Lemma~\ref{lem:divisor_discrepancy_products_with_sharp_cuts} to $\Lambda$ on this interval. In detail, with $\mu_0=\mu\mathbf1_{m\le (2x)^{1/20}}$ use
\[
 \Lambda=\sum_{j=1}^{20}(-1)^{j-1}\binom{20}j
 \mu_0^{*j}*\mathbf1^{*(j-1)}*\log.
\]
Each argument lies within $h$ in logarithm of its scale. On the $\ell^{O_D(1)}$ boxes inside the interval we have the asserted bound by hypothesis with a larger saving exponent. The logarithm belongs to the smooth weight. All boxes meeting an endpoint have product within $O(hx)$ of it. By the nonnegative partition of unity their aggregate absolute contribution at $m$ is at most $O(\tau(m)^{40}\ell)$, independently of $D$.

Each residue class modulo $b$ contains $O(1+hx/b)=O(hx/b)$ integers in these two strips. Cauchy--Schwarz and Lemma~\ref{lem:divisor_moment_bounds} on the full interval up to $3x$ give the bound
\[
 \ll (hx/b)^{1/2}((x/b)\tau(b)^C\ell^C)^{1/2}
\]
for the strips in one class and hence also for their coprime mean. After weighting and summing as in Lemma~\ref{lem:prescribed_bilinear_range}, choose $D$ sufficiently large. This proves the estimate for $\Lambda$ uniformly in the endpoints.

For prime squares in a unit class there are at most $2^{\omega(b)}$ roots modulo squarefree $b$, each contributing $O((1+\sqrt x/b)\ell)$. Higher powers contribute $O(x^{1/3}\ell^2)$ even without a congruence. These bounds also hold for the means. Summed with the weights they cost $\ll_\circ x^{.52565+1/3}$. Partial summation with $1/\log m$ gives the prime indicator. Shifting the endpoints by $h_i$ changes $O(1)$ integers per modulus, which is admissible.
\end{proof}

\begin{theorem}[Prime distribution with specified divisors]\label{thm:prescribed_prime_distribution}
Each $\beta_i$ lies in $\mathcal E(\mathcal B_*(.52499))$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:prescribed_prime_transfer} to Lemma~\ref{lem:prescribed_local_products} with $\Theta=.52499$.
\end{proof}

\subsection{A triangular range from two ordered lists}\label{subsec:two_ordered_lists}

\begin{definition}[Lengths of a list]\label{def:two_list_lengths}
In Section~\ref{subsec:two_ordered_lists} and below use the scale of Definition~\ref{def:harmonic_measure_scale}. For a list of prime factors of total length $v\le .2852$ set $A(y):=\sum_{p\ge x^y}\log_x p$ on the list with multiplicity. Put $\epsilon:=10^{-9}$.
\end{definition}

\begin{definition}[Ordered lists]\label{def:two_list_condition}
A list of Definition~\ref{def:two_list_lengths} is allowed if its largest length is at most $.15$, $A(.057)\le .1997$ and $A(y)+1.5y\le\max\{v,.23977,.21479+y\}$ for $\epsilon\le y<.057$. The empty list is allowed.
\end{definition}

\begin{definition}[Moduli from two lists]\label{def:two_list_moduli}
For allowed lists of products $d_1,d_2$ with $v_1+v_2\le .52497$ collect all squarefree $b_0\mid W_0d_1d_2$ in $\mathcal Q$. For $b_0\in\mathcal Q$ an enlargement is $b_*=b_0c$ squarefree with every prime of $c$ at most $x^\epsilon$ and $.52497999\le\theta:=\log_x b_*\le .52498$.
\end{definition}

\begin{definition}[Four prescribed lengths]\label{def:two_list_capacities}
For an enlargement of Definition~\ref{def:two_list_moduli} take $\eta=10^{-6}$, $\lambda=2\theta-1$ and $.30+2\lambda+30\eta\le\gamma\le .5$. Set
\[
 (a_1,a_2,a_3,a_4):=(\gamma-2\lambda-9\eta,2\lambda+6.5\eta,.5-\gamma+.75\eta,\lambda/2+1.75\eta).
\]
\end{definition}

\begin{lemma}[Factors of length at least $.057$]\label{lem:two_list_large}
All factors of $b_*$ of length at least $.057$ fit into the first three lengths of Definition~\ref{def:two_list_capacities}.
\end{lemma}
\begin{proof}
By Definition~\ref{def:two_list_moduli}, for large $x$ each such prime comes from the two lists. Assign it to one occurrence. By Definition~\ref{def:two_list_condition} the total is at most $.3994$. In decreasing order $y_1,\ldots,y_m$ we have $y_1\le .15$ when $m>0$. If $m\ge3$ two of the first three come from one list, giving $y_3\le .09985$.

Substitution in Definition~\ref{def:two_list_capacities} gives $a_1\ge .300021$, $.09992646\le a_2\le .0999265$ and $a_1+a_3\ge .40007175$. Thus for $m\le3$ put the first two available factors in the first part and the third, when present, in the second.

Suppose $m\ge4$. If $y_m\le a_3$, put $y_m$ in the third part and $y_{m-1}$ in the second. The remaining total is at most $.3994-2(.057)=.2854$, within the first length. If $y_m>a_3$, put $y_m$ in the second part. The remaining total is less than $.3994-a_3<a_1$ by the lower bound on $a_1+a_3$.
\end{proof}

\begin{lemma}[The smaller factors]\label{lem:two_list_small}
Each enlargement has a factorization $b_*=b_1b_2b_3b_4$ with $|\sum_{j\in J}(\log_x b_j-a_j)|\le4\epsilon$ for every $J\subseteq\{1,2,3,4\}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_list_large}, then insert the remaining primes in decreasing order into any part with enough space. Suppose a prime of length $y$ with $\epsilon<y<.057$ fails to fit. Let $A_1,A_2$ be the two sums of Definition~\ref{def:two_list_lengths}. The assigned length is at most $A_1(y)+A_2(y)-y$, since neither the primes of $W_0$ nor the added primes exceed $x^\epsilon$. All four spaces are less than $y$, and the fourth is at most $a_4$. As the four lengths sum to $\theta$, we obtain
\[
 \theta<A_1(y)+A_2(y)+3y,\qquad
 .49999825<A_1(y)+A_2(y)+2y.
\]
The second inequality uses $\theta-a_4=.49999825$ from Definition~\ref{def:two_list_capacities}.

For $y\le .02498$ the sum of the two maxima in Definition~\ref{def:two_list_condition} is at most $.52497$. Indeed if both totals are used this follows from Definition~\ref{def:two_list_moduli}, and otherwise it follows from $.23977+.2852=.52497$. This contradicts the first inequality. For $y>.02498$ the same contradiction holds if both totals are used. Otherwise $A_1(y)+A_2(y)+2y\le .21479+.2852=.49999$, contradicting the second inequality.

At the first failure with $y\le\epsilon$ all the remaining spaces together are less than $4\epsilon$. Put all remaining primes into the first part. Their total equals the unused space. On any subset of parts both the added length and the previous unused space belong to $[0,4\epsilon]$, proving the asserted error. Without a failure all four lengths are attained exactly.
\end{proof}

\begin{lemma}[Simultaneous divisor conditions]\label{lem:two_list_split}
Every enlargement belongs to $\mathcal B_*(.52499)$ of Definition~\ref{def:prescribed_prime_moduli} for sufficiently large $x$.
\end{lemma}
\begin{proof}
For each $\gamma$ of Definition~\ref{def:two_list_capacities} use Lemma~\ref{lem:two_list_small}. In Definition~\ref{def:prescribed_prime_divisors} take $r=b_1b_2$, $q=b_3b_4$, $u=b_2$ and $v=b_4$. The three differences there are within $4\epsilon$ of $2.5\eta,6.5\eta,1.75\eta$, respectively, by adding the corresponding prescribed lengths. Since $4\epsilon=.004\eta$, each lies strictly in its required interval. The range of $\theta$ in Definition~\ref{def:two_list_moduli} lies inside $[.52,.52499]$.
\end{proof}

\begin{lemma}[Number of enlargements]\label{lem:two_list_enlargements}
Each $b_0\in\mathcal Q$ has $\gg Y/(\log x)^{524980000}$ enlargements, where $Y:=x^{.52498}/b_0$.
\end{lemma}
\begin{proof}
Definition~\ref{def:two_list_moduli} and $\log_x W_0=o(1)$ give $x^{.000009}\le Y\le x^{.52498}$ for large $x$. Put $k:=\lceil (\log_x Y)/\epsilon\rceil$ and $Z:=Y^{1/k}$. Thus $k\le524980000$ and $x^{.9\epsilon}\le Z\le x^\epsilon$. Choose $k$ distinct primes not dividing $b_0$ in $[(1-1/(2k))Z,Z]$. The prime number theorem supplies $\gg Z/\log x$ choices at each step since $k$ is bounded and $b_0$ excludes $O(\log x)$ primes. Their product $c$ lies in $[Y/2,Y]$ by Bernoulli's inequality. Hence $b_0c$ is an enlargement for large $x$. Dividing the count of ordered choices by $k!$ proves the bound.
\end{proof}

\begin{theorem}[Distribution for two lists]\label{thm:two_list_distribution}
For each $i$ we have $\beta_i\in\mathcal E(\mathcal Q)$ in Definition~\ref{def:prescribed_family_estimate}.
\end{theorem}
\begin{proof}
Fix the lists in Definition~\ref{def:distribution_residue_classes}. At each prime up to $x^\epsilon$ adjoin one independent uniform unit to its list. Denote the original and augmented maxima of the absolute discrepancy by $M$ and $M^+$, respectively. For each enlargement $b_0c$ and each original class $a$ modulo $b_0$, Definitions~\ref{def:shifted_prime_interval} and~\ref{def:progression_discrepancy} give
\[
 \Delta(\beta_i;b_0,a)=\sum_{t\bmod c}^{*}\Delta(\beta_i;b_0c,[a,t]).
\]
Here $[a,t]$ combines the classes by the Chinese remainder theorem. Every prime in the interval is coprime to $c$, so both the sum and its mean split over these units.

Take a maximizing $a$. The adjoined units on $c$ give uniform $t$, whence $M(b_0)\le\varphi(c)\mathbb E M^+(b_0c)$. This also holds for an empty original list. Average over the enlargements of Lemma~\ref{lem:two_list_enlargements} and use $\varphi(c)\le Y$. By Lemma~\ref{lem:two_list_split}, counting at most $\tau(b_*)$ choices for $b_0\mid b_*$ gives
\[
 \sum_{b_0\in\mathcal Q}\tau(b_0)^K M(b_0)
 \ll (\log x)^{524980000}\mathbb E\sum_{b_*\in\mathcal B_*(.52499)}\tau(b_*)^{K+1}M^+(b_*).
\]
Apply Theorem~\ref{thm:prescribed_prime_distribution} with $C+1$ choices and exponent $A+524980001$ in Definition~\ref{def:divisor_discrepancy_distribution}. This bounds the left side by $O(x(\log x)^{-A})$ for each fixed $A,K>0$.
\end{proof}

\subsection{Single-prime comparisons on the triangular range}\label{subsec:two_list_comparison}

\begin{definition}[Recorded factors]\label{def:two_list_measure}
In Section~\ref{subsec:two_list_comparison} record with $t$ in Definition~\ref{def:harmonic_measure} the list of $y=\log_x p\ge\epsilon$ for $p\mid r$. Use $\nu$ with marginal $\mathrm dt$ and the law of Lemma~\ref{lem:dense_divisibility_law_of_large_factors} at $v=st$, $c=\epsilon$ for this list.
\end{definition}

\begin{definition}[Permitted profiles]\label{def:two_list_profile}
Use $U,I,A,D_x$ of Definition~\ref{def:full_weight_outer_profile} on the data of Definition~\ref{def:two_list_measure}, with $s\sum_j t_j\le .2852$. At every nonzero value, for each $i$ with $v_i:=s\sum_{j\ne i}t_j>.21476$ require Definition~\ref{def:two_list_condition} on the retained factors at total $v_i$.
\end{definition}

\begin{definition}[Retained intervals]\label{def:two_list_partition}
Choose $0=\xi_0<\cdots<\xi_n=.2852$. Restrict $V_i,V_{i,x}$ of Definition~\ref{def:full_weight_marginals} to $\xi_{l-1}<v_i\le\xi_l$, including zero for $l=1$, to obtain $V_{i,l},V_{i,l,x}$. Put $d_l:=(s/I)\sum_i\int V_{i,l}^2\,\mathrm d\nu^{35}$ and $z_l:=.5-\xi_l$.
\end{definition}

\begin{definition}[Score on the intervals]\label{def:two_list_score}
For Definition~\ref{def:two_list_profile} use $H_x$ of Definition~\ref{def:full_weight_prime_matrix} on the intervals of Definition~\ref{def:two_list_partition}. Take $P,G,L,B$ as in Definition~\ref{def:full_weight_prime_score_and_loss}, with $G=\sum_{l=1}^n d_l$.
\end{definition}

\begin{lemma}[Ordinary bounds on the intervals]\label{lem:two_list_ordinary}
We have $b^{36}D_x\to I$, $P=\liminf H_x[\mathbf1]$ and $\limsup H_x[c]\le\sum_l c_l^2d_l/z_l$ for each fixed $c$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:two_list_measure} the change of scale in Lemma~\ref{lem:dense_divisibility_law_of_large_factors} preserves $\mathrm dy/y$ and the residual length divided by the cutoff. There are at most $.2852/\epsilon$ recorded factors on the support. Thus the convergence on each list size gives convergence on their union. The interval boundaries have zero measure by the marginal $\mathrm dt$. Products of $U$ on two tuples sharing their retained coordinates are continuous almost everywhere since each projection to a full tuple has absolutely continuous marginal relative to $\nu^{36}$ on the bounded region. Lemma~\ref{lem:harmonic_measure_products_of_coordinates} still removes common primes at cost $o(1)$ by boundedness.

Apply Lemma~\ref{lem:admissible_tuple_ordinary_pairing} with both exponents $.2852$. As in Lemma~\ref{lem:full_weight_restriction_to_prime}, on $\pi_i=1$ each factor $1-p\mathbf1_{p\mid n+h_i}$ on the erased root equals one, so $A=\sum_l\mathcal A_{J_i}(V_{i,l,x})$. This gives the two assertions on $D_x$ and $P$ in Definition~\ref{def:two_list_score}. Introducing two independent erased roots gives
\[
 \frac{s}{I}\sum_i\langle V_{i,l,x},V_{i,j,x}\rangle_x\longrightarrow \mathbf1_{l=j}d_l
\]
by the same convergence and disjointness of the intervals.

In the proof of Lemma~\ref{lem:full_weight_ordinary_majorant} take auxiliary lengths $z_l-\delta$ for $0<\delta<.2$. The combined exponent is $\xi_l+z_l-\delta=.5-\delta$, so the counting error tends to zero after normalization. The overlap bound there uses only boundedness and the harmonic denominators, unchanged here. The diagonal above therefore bounds the upper limit by $\sum_l c_l^2d_l/(z_l-\delta)$. Let $\delta$ decrease to zero.
\end{proof}

\begin{lemma}[Exact entries on the triangle]\label{lem:two_list_entries}
If $\xi_l+\xi_j\le .52497$, then $(H_x)_{lj}=\mathbf1_{l=j}d_l+o(1)$.
\end{lemma}
\begin{proof}
Expand Definition~\ref{def:admissible_tuple_divisor_sum} for $V_{i,l,x}$ and $V_{i,j,x}$ at a fixed $i$. A nonzero marginal has a completion with $U\ne0$. The modulus $q$ of a compatible pair divides $W_0$ times the products of the two retained tuples. Each prime outside $W_0$ in $q$ prescribes one of the $35$ units $h_i-h_a$ for $a\ne i$ on $n+h_i$, since the fixed differences are nonzero modulo these primes for large $x$. On $W_0$ the class of Definition~\ref{def:admissible_tuple_averages} gives one unit per prime. By the expansion in Lemma~\ref{lem:admissible_tuple_ordinary_pairing} the total absolute coefficient per modulus is $O(\tau(q)^C)$ for some fixed $C$, since each prime has boundedly many assignments.

If both retained totals exceed $.21476$, the two lists in Definition~\ref{def:two_list_profile} put $q$ in $\mathcal Q$ by Definition~\ref{def:two_list_moduli}. For these moduli Theorem~\ref{thm:two_list_distribution} absorbs the normalization $W_0 b^{36}/x$ with error $o(1)$. All other moduli satisfy $q\le W_0x^{.21476+.2852}=W_0x^{.49996}$. Lemma~\ref{lem:shifted_prime_discrepancy} gives normalized error at most $x^{-.00004+o(1)}$ for their sum.

For the means, all primes counted by $\beta_i$ exceed $q$. The prime number theorem gives the factor $(1+o(1))s/b$. As in Lemma~\ref{lem:prime_pairing}, on excluding the zero residue the local means for a singleton, a match and distinct shifts are $-1/(p-1)$, $p-1/(p-1)$ and $1-2p/(p-1)$, respectively. With the harmonic denominators each change from ordinary pairing is $O((p-1)^{-2})$. The sum over nonempty sets of changed primes is $o(1)$ after normalization by the product estimate in Lemma~\ref{lem:admissible_tuple_ordinary_pairing}. The remaining diagonal gives the assertion by Lemma~\ref{lem:two_list_ordinary}.
\end{proof}

\begin{theorem}[Single-prime matrix]\label{thm:two_list_matrix}
There exists a matrix $0\le H\le\operatorname{diag}(d_l/z_l)$ with $P=H[\mathbf1]$ and $H_{lj}=\mathbf1_{l=j}d_l$ for $\xi_l+\xi_j\le .52497$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:two_list_ordinary} take a sequence along which $H_x[\mathbf1]\to P$. Positivity and the diagonal bounds give bounded entries. Pass to a convergent subsequence as in Lemma~\ref{lem:prime_pairings_limit_matrix}. Lemmas~\ref{lem:two_list_ordinary} and~\ref{lem:two_list_entries} give the two matrix inequalities and the specified entries.
\end{proof}

\subsection{Reflected intervals and principal forms}\label{subsec:joint_interval_coefficients}

\begin{definition}[Reflected intervals]\label{def:reflected_intervals}
In Section~\ref{subsec:joint_interval_coefficients} take $[0,.23977]$ of mass $d_0$ in Definition~\ref{def:two_list_partition}. Divide $(.23977,.262485]$ into $S_1,\ldots,S_m$ from right to left. Reflect their endpoints about $.262485$ for $E_1,\ldots,E_m$ and index $d_l,z_l$ by interval.
\end{definition}

\begin{definition}[Principal forms]\label{def:reflected_forms}
For the matrix of Theorem~\ref{thm:two_list_matrix} use $H_k$ on $S_i,E_i$ for $i\le k$. Take $0\le\rho_{kl}<1<C_{kl}$ with
$\operatorname{diag}(\rho_{kl}d_l)\le H_k\le\operatorname{diag}(C_{kl}d_l)$ on these indices $l$.
\end{definition}

\subsection{A comparison on the central intervals}\label{subsec:central_interval_forms}

\begin{definition}[Central lists]\label{def:central_lists}
In Section~\ref{subsec:central_interval_forms} localize products to $[x/2,3x]$. A central list satisfies Definition~\ref{def:two_list_condition} and $A(.057)\le .191$. Use the family $\mathcal Q_c$ of Definition~\ref{def:two_list_moduli} with central lists and $v_1+v_2\le .52938$ in place of $.52497$.
\end{definition}

\begin{definition}[Central moduli]\label{def:central_moduli}
For $b_0\in\mathcal Q_c$ take $b_*=b_0c$ as in Definition~\ref{def:two_list_moduli} with the new range $.529399\le\theta\le .5294$. Denote the family of these enlargements by $\mathcal B_c$. Keep $\eta=10^{-6}$ and $\lambda=2\theta-1$.
\end{definition}

\begin{lemma}[Divisors on the central intervals]\label{lem:central_divisors}
Each $b_*\in\mathcal B_c$ admits Definition~\ref{def:prescribed_prime_divisors} for $.30+2\lambda+30\eta\le\gamma\le.5$ and a divisor of exponent $.265\pm10^{-6}$.
\end{lemma}
\begin{proof}
Use the four lengths of Definition~\ref{def:two_list_capacities} at the new $\theta$. We have $a_1\ge.300021$, $a_2>.1176$, $a_1+a_3\ge.38239175$ and $\theta-a_4=.49999825$. The large primes in Lemma~\ref{lem:two_list_large} now have total at most $.382$ by Definition~\ref{def:central_lists}. The third largest, when present, has length at most $.0955$. Hence the same placement works. In particular if the smallest of four or more exceeds $a_3$, the rest have total below $.382-a_3<a_1$.

In the failure test of Lemma~\ref{lem:two_list_small}, when both maxima use the two totals their sum is at most $.52938<\theta$. Otherwise the sum is at most $.52497$ for $y\le.02498$ and at most $.49999+y$ for $y>.02498$. These bounds contradict the same two strict inequalities. Using the final error $4\epsilon$ as in Lemma~\ref{lem:two_list_split} gives all the asserted splits.

For the extra divisor use parts of lengths $.265$ and $\theta-.265$. Put the first two available large primes in distinct parts. At a subsequent failure of length $y\ge.057$ the unused space would be less than $2y$, implying $\theta<.382+y\le.4775$. A failure at $\epsilon<y<.057$ would imply $\theta<A_1(y)+A_2(y)+y$, excluded by the preceding bounds on the maxima after subtracting $3y$. At any later failure place the remaining primes in the first part, with error at most $2\epsilon$.
\end{proof}

\begin{lemma}[Transfer for bounded divisor weights]\label{lem:central_transfer}
If $f\in\mathcal E(\mathcal B_c)$ is supported in $[x/2,3x]$ and $|f|\le x^{o(1)}$, then $f\in\mathcal E(\mathcal Q_c)$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:two_list_enlargements} take $Y=x^{.5294}/b_0$. By Definitions~\ref{def:central_lists} and~\ref{def:central_moduli}, $Y\ge x^{.000019}$ for large $x$. The construction gives $\gg Y/(\log x)^{529400000}$ choices with all added primes above $x^{.9\epsilon}$.

The sum over unit lifts in Theorem~\ref{thm:two_list_distribution} now gives the discrepancy of $f\mathbf1_{(\cdot,c)=1}$. For a prime $p\mid c$, each class modulo $b_0$ contains $O(x/(pb_0)+1)$ multiples of $p$ in the support, and the same bound holds for the mean. Since $pb_0<x$ and the number of added primes is bounded, the error on replacing the lifted discrepancy by that of $f$ is $O(x^{1-.9\epsilon+o(1)}/b_0)$. The sum with weights $\tau(b_0)^K$ is $O(x^{1-.9\epsilon+o(1)})$. Average the remaining term exactly as in that theorem with exponent $A+529400001$ in Definition~\ref{def:prescribed_family_estimate}.
\end{proof}

\begin{definition}[Central cutoffs]\label{def:central_cutoffs}
Put $a:=.41765$, $r_*:=.16468$, $b_*':=.21$ and $\sigma:=1-2a=.1647$. For a product $m$ use sizes $\log_m d$ on its divisors $d$. Call sizes below $a$ low and sizes above $1-a$ high.
\end{definition}

\begin{lemma}[One or two groups]\label{lem:central_one_two}
Lemmas~\ref{lem:prescribed_smooth_range} and~\ref{lem:prescribed_bilinear_range} hold on $\mathcal Q_c$ with lower endpoints $.30881$ and $.41764$, respectively.
\end{lemma}
\begin{proof}
First use $\mathcal B_c$. Lemma~\ref{lem:central_divisors} at $\gamma=1-\theta$ gives a complementary divisor of exponent $\lambda+[2,3]\eta$. Since $2\theta-3/4+5\eta\le.308805$, apply Theorem~\ref{thm:prescribed_smooth_distribution}.

For the bilinear estimate the lower endpoint $.30+2\lambda+30\eta$ is at most $.41763$. Use Lemma~\ref{lem:central_divisors} at the smaller scale exponent. In the proof of Lemma~\ref{lem:prescribed_bilinear_range}, $RQ^2$ now has exponent at most $2(.5294)-.41764+3\eta+o(1)<.642$. The exponent of $Q$ is at most $.5294-.41764+3\eta+o(1)<.112$. The four savings there depend only on the split errors and the lower bound $.30+2\lambda+30\eta$. Thus Lemma~\ref{lem:divisor_incidence_two_divisors} applies under the same coefficient hypotheses, with the same passage to the weighted maxima. Apply Lemma~\ref{lem:central_transfer} on the indicated support in both cases.
\end{proof}

\begin{lemma}[Three central smooth factors]\label{lem:central_three}
For three smooth factors with pair sums at least $1-a-o(1)$ and residual coefficient of exponent $0\le w\le .12648$, the estimate of Lemma~\ref{lem:distribution_ranges_three_smooth_variables} holds on $\mathcal Q_c$.
\end{lemma}
\begin{proof}
Take $a$ from Definition~\ref{def:central_cutoffs}. Each smooth exponent lies between $1-2a-o(1)$ and $a+o(1)$, so the complementary Fourier lengths are positive powers. On $\mathcal B_c$ use the divisor of Lemma~\ref{lem:central_divisors} for Definition~\ref{def:fourier_divisor_extraction} with $s_0=.265001$, $\delta=.000002$. In the fourth moment argument of Lemma~\ref{lem:distribution_ranges_three_smooth_variables} this is the only extraction. Choose one such divisor per modulus before summing. After removal of $b$ its size lies between $x^{.264999}/b$ and $x^{.265001}$. The upper target is below $x^{.000002}Q/2$ for large $x$. For each choice of the local primitive residues the classes are coherent on common prime factors. Averaging independent uniform primitive residues prime by prime gives the mean term.

For Lemma~\ref{lem:complete_trace_correlations} use \cite[Lemma~3.31]{sy26_176} on the primes with a singleton up to sign. The central terms of Lemma~\ref{lem:central_fourier_terms} follow from \cite[Lemma~8.29, Eq.~(128)]{sy26_176}. For Lemmas~\ref{lem:fourth_moment_bound} and~\ref{lem:frequency_divisor_bound} use the fourth moment calculation in \cite[Lemma~8.30, after Eq.~(130)]{sy26_176}. In particular, before the square root the density factor and $1+eM^2/W_1$ each grow at most linearly in $e$. The sixth root therefore costs at most $e^{1/3}$ against $e^{-1/2}e_s^{-5/6}$. The ratio $U'/W_1$ may be less than one. Only the original product of the three Fourier lengths needs to exceed one, which holds since $3\theta+w-1>0$.

For the exponents of Definition~\ref{def:distribution_ranges_extraction} take $\theta=.529399,.5294$, $s=.264999,.265001$ and $w=0,.12648$. Substitution in the two maxima of Lemma~\ref{lem:distribution_ranges_power_savings} gives
\[
 \max\{(w+3\theta+s_0)/2-1,w+3\theta/2-1\}<-.01015,
\]
\[
 \max_{z\in\{0,2w-s\},\ d\in\mathcal D_4}
 (\theta-.5-s/4+(2w+z+d)/12)<-.00078.
\]
Indeed $k=1-\theta-s-w\ge.079119$ and $z\le0$. At $w=.12648$ the largest term in Definition~\ref{def:distribution_ranges_fourth_moment_powers} is $w+s/2-k$, giving the second maximum at $\theta=.5294$, $s=.264999$. At $w=0$ the maximum gives a bound below $-.028$. All expressions before maximization are affine, so the endpoint checks suffice. The fourth moment and divisor summations in Lemma~\ref{lem:distribution_ranges_three_smooth_variables} therefore give a power saving on the enlarged family. This absorbs fixed divisor weights and the $x^{o(1)}$ cost of the residue choices as in Theorem~\ref{thm:prescribed_smooth_distribution}. Apply Lemma~\ref{lem:central_transfer}.
\end{proof}

\begin{definition}[Three counts on rough integers]\label{def:central_counts}
On squarefree $m$ in $[x+h_i,2x+h_i)$ with primes above $x^{r_*}$ and no divisor of size in $[a,1-a]$, set $U_0:=\sum_{d\mid m,\,\log_m d<a}\mu(d)$. Let $J_0$ count unordered partitions of its primes into three nonempty low blocks. Use Definition~\ref{def:central_cutoffs}.
\end{definition}

\begin{definition}[Marked triples]\label{def:central_triples}
On the support of Definition~\ref{def:central_counts} let $K_0$ count high triples of primes with every pair low. Extend all three counts by zero and put $\Psi_-:=U_0+2J_0-6K_0$ and $\Psi_+:=U_0+2J_0-(18/5)K_0$.
\end{definition}

\begin{lemma}[The two signs]\label{lem:central_signs}
We have $\Psi_-\le\beta_i\le\Psi_+$. The only nonzero composite values are $-24$ on five low primes for $\Psi_-$ and $12/5$ on four for $\Psi_+$.
\end{lemma}
\begin{proof}
Each prime size exceeds $.16467$ for large $x$. Thus three primes cannot form a low subset. With a high singleton all other primes together are low. The low subsets consist of all subsets of those other primes. Hence $U_0$ is one for a prime and zero for such a composite. Both $J_0,K_0$ vanish.

Otherwise every singleton is low. Two cannot exhaust the total since $2a<1$. There are at most five, since with six or more a triple and its complement would both be high. For three primes every pair is high. For four, exactly one pair from each complementary pair of edges is high. The three high edges intersect pairwise. A triangle of them would have sum of vertex sizes above $3(1-a)/2$, leaving less than $(3a-1)/2=.126475$ for the fourth. Thus all three edges share a vertex.

For five primes every pair is low since its complement is a triple. Consequently the counts of Definitions~\ref{def:central_counts} and~\ref{def:central_triples} are
\[
 \begin{array}{c|rrr|rr}
 \text{number of primes}&U_0&J_0&K_0&\Psi_-&\Psi_+\\ \hline
 3&-2&1&0&0&0\\
 4&0&3&1&0&12/5\\
 5&6&15&10&-24&0
 \end{array}
\]
Indeed with four primes each low pair supplies one partition and the three leaves give the unique marked triple. With five, choose one singleton and pair the others in three ways. Every triple is marked. This proves the inequalities on the support and both weights vanish off it.
\end{proof}

\begin{definition}[Two remaining masses]\label{def:central_masses}
For $j=4,5$ let $m_j$ be the measure of the corresponding row of Lemma~\ref{lem:central_signs} under Definition~\ref{def:factorization_weights_ordered_density}, with lower cutoff $r_*$. Put $\nu_-:=1-24m_5$ and $\nu_+:=1+(12/5)m_4$.
\end{definition}

\begin{lemma}[Mass of the two weights]\label{lem:central_means}
We have $\sum_m\Psi_\pm(m)=(\nu_\pm+o(1))x/\log x$ with $\nu_->.99973$ and $\nu_+<1.01373$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:central_signs} we need only the prime term and the rows with $j=4,5$. Fixed shifts of the endpoints cost $O(1)$. For either row use the argument in the proof of Lemma~\ref{lem:mixed_distribution_short_matrix}. Fix the $j-1$ smaller primes with product $d$, put $\alpha_i=\log_x p_i$ for $i<j$ and put $\alpha_j=1-\sum_{i<j}\alpha_i$. Away from the boundary of the ordered region, the last prime ranges over $[x/d,2x/d)$ inside the region and contributes nothing outside it. The prime number theorem gives $(1+o(1))x/(d\alpha_j\log x)$ choices inside. Partial summation over the smaller primes gives the measure of Definition~\ref{def:factorization_weights_ordered_density} after division by $x/\log x$.

The exponents relative to $m$ differ from these coordinates by $O(1/\log x)$ and the lower cutoff tends uniformly to $r_*$. In a fixed narrow strip about the boundary, the same count without the row restrictions is $O(x/(d\log x))$ since $\alpha_j$ is bounded away from zero. Partial summation thus bounds the normalized contribution by a constant times the volume of the strip, up to $o(1)$. Shrink the strip after taking the limit, since the boundary has measure zero. The prime term has normalized limit one, so the two limits are those of Definition~\ref{def:central_masses}.

Set $t:=5a-2=.08825$. Work with labelled sizes, dividing by the factorial of their number. With four primes choose the common vertex of the high edges in four ways. Its size is below $a$, so each leaf exceeds $1-2a=\sigma$. Write the leaves as $\sigma+t y_j$. The three low pairs give $y_j+y_k<1$, and the upper bound on the common vertex gives $\sum y_j>1$. This tetrahedron has vertices the three unit vectors and $(1/2,1/2,1/2)$, hence volume $1/12$. The common vertex exceeds $1-3a/2$ by adding the low pair bounds. Therefore
\[
 \frac{12}{5}m_4\le\frac{12}{5}\frac{4t^3}{4!\,12\sigma^3(1-3a/2)}<.01373.
\]

With five primes let $y\ge z$ be the largest two sizes and denote the other three by $z-u_j$. Put $v=a-y-z$ and $w=y-z$. Then $5v+3w+2\sum u_j=t$ with all variables nonnegative. For each of the $20$ choices of the largest two labels the absolute Jacobian in $v,w,u_1,u_2$ is $1/2$. Thus the labelled volume is at most
\[
 \frac{20t^4}{2\cdot4!\cdot5\cdot3\cdot2^2}=\frac{t^4}{144}.
\]
The logarithm of the product of the five sizes is concave. At the vertices the products are $5^{-5}$, $(4a-1)(1-a)^4/3^5$ and $\sigma(a/2)^4$. The last is smallest, giving
\[
 24m_5\le\frac{24t^4}{144\cdot5!\,\sigma(a/2)^4}<.000270.
\]
\end{proof}

\begin{lemma}[Separation on the central moduli]\label{lem:central_separation}
Modulo $\mathcal E(\mathcal Q_c)$ we may drop the exclusion of sizes in $[a,1-a]$ from the three counts and separate the cuts into boxes.
\end{lemma}
\begin{proof}
For the exclusion use at most six ordered primes, since $7r_*>1$. Take boxes of relative width $O(\xi)$, $\xi=(\log x)^{-D}$ with $D$ arbitrarily large. On a box in the excluded region fix a witnessing subset. Both groups have size at least $a-o(1)>.41764$ and each has property $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. Thus Lemma~\ref{lem:central_one_two} applies. On these original prime tuples use all counts with their bounded multiplicities. Boxes wholly inside one region have constant combinatorial data.

For the remaining counts allow repeated primes as in Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes}, since $r_*>.10$ and $q\le W_0x^{.52938}<x^{.538}$. Use ordered slots with the corresponding factorial divisors. Expand the rough factors by Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion}. Each has a free factor and parts of size at most $r_*+o(1)$, with boundedly many parts, at most one final piece below $.02$ per expansion and at most a fixed power of $\log x$ choices of block lengths. Use smooth partitions for free factors. In any group of size at least $.41764$ there is a prime mark, separated label, closed block or free factor of exponent at least $.019$, since there are at most three expansions. Thus the same property $S$ holds for the groups used below by the proof of that lemma.

For the boundary estimate at a proper subproduct $d$ use its complement if necessary. Each cut is then $d=m^u(1+O(\xi))$ for $0<u\le a$ fixed, or a fixed threshold on a prime. The latter can be imposed on its own variable. For fixed $d\asymp x^u$ the former restricts $m$ to length $O(x\xi)$. For a unit class modulo $q$ there are no such multiples of $d$ if $(d,q)>1$. Otherwise they lie in one class modulo $dq$, giving $O(1+x\xi/(dq))$ choices. Summing over $d\asymp x^u$ and $q\le x^{.538}$ gives $O(x\xi\log x+x^{.538+u})$ before divisor weights. Averaging over the unit classes gives the same bound for the means. The total interval endpoints cost $O(x\xi\log x+x^{.538})$. The absolute divisor majorants and Cauchy--Schwarz of Lemma~\ref{lem:auxiliary_factorizations_boxes_and_repeated_primes} give arbitrary logarithmic savings by increasing $D$. These estimates precede the sum over boxes. On the remaining boxes each desired grouping may be chosen at one point, losing $o(1)$ in scale exponents. Take the savings on each box to absorb the fixed logarithmic power of the number of boxes.
\end{proof}

\begin{lemma}[Distribution of the three counts]\label{lem:central_counts}
Each of $U_0,J_0,K_0$ belongs to $\mathcal E(\mathcal Q_c)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:central_separation}. In $U_0$ mark the primes of the low divisor, giving sign $(-1)^j$ for $j$ marks. In $K_0$ take a triple with all pairs low and total high. One of its primes has size below $b_*'$, since $2b_*'>a$. In ordered slots designate the first such prime as the extra mark, keeping the other two as basic marks. For $U_0$ all marks are basic. In either count the product of the basic marks is low. The unmarked cofactor is a single rough factor.

Multiply the basic product successively by the small parts of its expansion. At the first crossing of $a$ the size lies between $a$ and $a+r_*+o(1)<1-a$. Use Lemma~\ref{lem:central_one_two} on this group and its complement. Without a crossing the free factor has size at least $1-a-b_*'-o(1)=.37235-o(1)$, so the smooth estimate of that lemma applies.

For $J_0$ expand each of the three low rough factors separately. The product of any two original blocks is high. If any pair of free factors has size in $[a,1-a]$, apply the bilinear estimate. If a free pair is low, add its two blocks' small parts successively until the first crossing, which occurs since the original pair is high. This again gives the bilinear estimate. In the remaining case all free pairs are high. Summing their three size inequalities shows that the residual size is below
\[
 1-3(1-a)/2=.126475.
\]
Apply Lemma~\ref{lem:central_three}, since the box enlargement and conversion to base $x$ cost $o(1)$. This treats each of the three counts.
\end{proof}

\begin{lemma}[Signed matrix entries]\label{lem:central_entries}
For central retained lists with endpoint sum at most $.52938$, replacing $\pi_i$ by $\Psi_\pm(n+h_i)$ in $H_x$ gives entries $\nu_\pm d_l\mathbf1_{l=j}+o(1)$.
\end{lemma}
\begin{proof}
Use the expansion of Lemma~\ref{lem:two_list_entries} for the indicated intervals. The moduli are in $\mathcal Q_c$ by Definition~\ref{def:central_lists}. Lemma~\ref{lem:central_counts} applies by linearity and the triangle inequality to both weights of Definition~\ref{def:central_triples}.

For the means only primes $p\mid q$ above $x^{r_*}$ can divide an integer of the support. Each costs $O(x/(p\varphi(q)))$ since the counts are bounded. Their number per modulus is bounded, so the weighted sum of these errors is at most $x^{1-r_*+o(1)}$ before normalization. The common mass is given by Lemma~\ref{lem:central_means}. Thus the local calculation of Lemma~\ref{lem:prime_pairing} applies with the multiplier $\nu_\pm$, and the diagonal limit in Lemma~\ref{lem:two_list_ordinary} proves the assertion.
\end{proof}

\begin{definition}[Central indices]\label{def:central_indices}
For the intervals of Definition~\ref{def:reflected_intervals} call $k$ central if the right endpoint of $E_k$ is at most $.26469$ and every retained list from a nonzero value of $U$ on $S_j,E_j$ for $j\le k$ is central.
\end{definition}

\begin{theorem}[Two bounds on a central form]\label{thm:central_forms}
For a central $k$ we have $.99973\operatorname{diag}(d_l)\le H_k\le 1.01373\operatorname{diag}(d_l)$ on the indices of Definition~\ref{def:reflected_forms}.
\end{theorem}
\begin{proof}
By Definition~\ref{def:central_indices}, every pair of these indices has endpoint sum at most $2(.26469)=.52938$. On each shift multiply the inequalities of Lemma~\ref{lem:central_signs} by the square of any real linear combination of the retained divisor sums. Sum, divide by $D_x$ and take the subsequence of Theorem~\ref{thm:two_list_matrix}. Lemma~\ref{lem:central_entries} bounds the limiting form between $\nu_-\operatorname{diag}(d_l)$ and $\nu_+\operatorname{diag}(d_l)$. Apply Lemma~\ref{lem:central_means}.
\end{proof}

\subsection{A mean square after three Poisson summations}\label{subsec:cubic_reciprocal}

\begin{definition}[Cubic sum]\label{def:cubic_sum}
In Section~\ref{subsec:cubic_reciprocal} use Definitions~\ref{def:prescribed_scale_convention} and~\ref{def:divisor_incidence_conventions}. For squarefree $b$ set $\mathcal K_b(y):=(b\varphi(b))^{-1}\sum_{\chi\bmod b}^{\rm prim}\tau_b(\chi)^3\overline{\chi(y)}$, where $\tau_b(\chi):=\sum_{v\bmod b}\chi(v)e_b(v)$. Require both entries of a fraction to be units, with value zero otherwise.
\end{definition}

\begin{lemma}[Local bounds]\label{lem:cubic_local}
For $b=rq$ squarefree, $\mathcal K_b(y)=\mathcal K_r(y/q^3)\mathcal K_q(y/r^3)$. We have $|\mathcal K_b|\ll_\circ1$ and $\sum_{y\bmod b}|\mathcal K_b(y)|^2\le b$.
\end{lemma}
\begin{proof}
The Gauss sum for $\chi_r\chi_q$ is $\chi_r(q)\chi_q(r)\tau_r(\chi_r)\tau_q(\chi_q)$ by the Chinese remainder theorem. Use Definition~\ref{def:cubic_sum}. For a prime $p$ and a unit $y$, adding the principal character gives
\[
 \mathcal K_p(y)=\frac1p\sum_{uvw=y\bmod p} e_p(u+v+w)+\frac1{p(p-1)}.
\]
The first term has absolute value at most three by Deligne's bound for hyper-Kloosterman sums, Proposition~3.1 of Blomer et al., \emph{The second moment theory of families of $L$-functions}, with rank three. Character orthogonality and $|\tau_p(\chi)|=\sqrt p$ for nonprincipal $\chi$ give $\sum_y|\mathcal K_p(y)|^2=p(p-2)/(p-1)$. Multiply over primes, using $4^{\omega(b)}\ll_\circ1$.
\end{proof}

\begin{definition}[Three frequency factors]\label{def:cubic_coefficients}
Take $H=H_1H_2H_3$, $H_i\ge1$, $M\ge1$ and $Z=HM$. Let $w$ be the Dirichlet convolution of $w_i(n/H_i)\mathbf1_{(n,d_i)=1}$ with fixed integers $d_i$ and compact smooth weights of Definition~\ref{def:prescribed_weight_convention}. Use $|\alpha_m|\ll_\circ1$ on $m\asymp M$.
\end{definition}

\begin{definition}[Reciprocal sum for three factors]\label{def:cubic_reciprocal}
Take $r\sim R$, $q\sim Q$, $rq$ squarefree and $r>1$. With $a_{rq}\equiv a_r\pmod r$ units and the data of Definition~\ref{def:cubic_coefficients} independent of $r,q$, put $T_{r,q}:=\sum_{h,m}w(h)\alpha_m\mathcal K_{rq}(a_{rq}h/m)$. Assume $RZ\le Q^2$ and $R^4M\le Q$.
\end{definition}

\begin{lemma}[Restriction to coprime pairs]\label{lem:cubic_reduction}
To bound $\sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2Z$ it suffices to prove the estimate with $(h,m)=1$ in the inner sum.
\end{lemma}
\begin{proof}
Fix $d=(h,m)$ in Definition~\ref{def:cubic_reciprocal}. Terms with $(d,rq)>1$ vanish. Divide both arguments by $d$, retaining this condition on the moduli. To express $w(dh')$ allocate $d$ successively to the three factors. Starting with $b_1=d$, put $a_i=(n_i,b_i)$, $n_i=a_i n_i'$, $b_{i+1}=b_i/a_i$ for a factorization $n_1n_2n_3=dh'$. Then $b_4=1$ and $(n_i',b_{i+1}d_i)=1$ with $(a_i,d_i)=1$. Conversely these conditions recover the allocation. Thus each of $\ll_\circ1$ choices gives the same type of weights with scales $H_i/a_i$, $M/d$. Scales below one in nonempty sums are bounded below by positive constants and can be taken at one by adjusting the fixed supports. The scale conditions hold up to constant factors throughout, which the bounds below allow. The square root of the new bound is $\ll_\circ\sqrt R Q\sqrt Z/d$. Sum in $d$ by the triangle inequality in the Euclidean norm.
\end{proof}

\begin{definition}[Determinant sum]\label{def:cubic_determinant}
Fix $r$. Set $b(h,m;q):=w(h)\alpha_m\mathcal K_r(a_r h/(q^3m))$ on $(h,m)=1$. Put $D:=hm'-h'm$. For a nonnegative smooth $W\ge1$ on $[1,2]$ supported in $[1/2,3]$, sum over such pairs and all $(q,r)=1$ to define
\[
 \mathcal D_r:=\sum_{q\ge1,\ (q,r)=1}q W(q/Q)\sum_{q\mid D} b(h,m;q)\overline{b(h',m';q)}.
\]
\end{definition}

\begin{lemma}[Passage to the determinant]\label{lem:cubic_positive}
For the coprime restriction of Lemma~\ref{lem:cubic_reduction}, the sum of squares at $r$ is at most $\mathcal D_r$. The part of $\mathcal D_r$ with $D=0$ is $\ll_\circ Q^2Z$.
\end{lemma}
\begin{proof}
At squarefree $q$ separate the factors by Lemma~\ref{lem:cubic_local}. Group the pairs by $[h:m]$ modulo $q$ as in Lemma~\ref{lem:prescribed_projective_majorant}. On classes where both coordinates are units, the squared norm of the $q$ factor is at most $q$, and on the others it is zero. Cauchy--Schwarz gives the summand in Definition~\ref{def:cubic_determinant} before the weight $W$. For every $q$ equality of the two classes is equivalent to $q\mid D$ by primitivity at each prime power. Thus the inner sum is nonnegative and may be extended to all indicated $q$. For $D=0$ the primitive pairs coincide. Use Lemma~\ref{lem:cubic_local}, $|w(h)|\ll_\circ1$ by the divisor bound, and $O(Z)$ pairs.
\end{proof}

\begin{definition}[Complementary variable]\label{def:cubic_complement}
For $D\ne0$ put $t=D/q$, $g=(h,|t|)$, $l=(m,|t|)$, $j=t/(gl)$. Set $(h,m)=(gu,lv)$, $(h',m')=(gu',lv')$, $H'=H/g$, $M'=M/l$, $Z'=H'M'$ and $D'=uv'-u'v$.
\end{definition}

\begin{lemma}[Change of variables]\label{lem:cubic_complement}
For nonzero terms $q=D'/j$, $0<|j|\ll Z'/Q$, $(gl,r)=1$ and $(g,l)=1$. Both reduced pairs satisfy $(u,v)=(u,ljr)=(v,gjr)=1$.
\end{lemma}
\begin{proof}
For each prime power dividing $t$ the two primitive pairs agree up to a unit by $t\mid D$. Hence $(h',|t|)=g$ and $(m',|t|)=l$ in Definition~\ref{def:cubic_complement}. The remaining conditions follow by division and the support of $W$. Conversely take the stated conditions, $j\mid D'$, $D'/j>0$ and $(D'/j,r)=1$. They imply primitivity and the prescribed gcds, since $(u,lj)=(v,gj)=1$. Thus the substitution counts each term once.
\end{proof}

\begin{definition}[Local variables]\label{def:cubic_local_variables}
For $p\mid r$ set $c_p:=a_rg/(l(r/p)^3)\bmod p$, $z:=uv'/(u'v)$ and $y:=v'v^3(u')^2$. Use $\chi$ for a character modulo $p$ and $\eta$ for a character modulo $p^{1+\operatorname{ord}_p j}$, both extended by zero on nonunits.
\end{definition}

\begin{lemma}[Expansion at an unshared prime]\label{lem:cubic_unshared}
If $p\mid r$ and $p\nmid j$, the local factor with $p\nmid q$ is a sum of $\eta(z)\chi(y)$ with coefficient square sum $O(1)$. For $\eta=1$ the absolute coefficient sum is $O(\sqrt p)$.
\end{lemma}
\begin{proof}
Since $D'=u'v(z-1)$, put $w_0=y(z-1)^3/(c_p j^3)$ in Definition~\ref{def:cubic_local_variables}. By Lemma~\ref{lem:cubic_local}, the product at $p$ is
\[
 \mathbf1_{z\ne1}\mathcal K_p(z/w_0)\overline{\mathcal K_p(1/w_0)},
\]
taken as zero at $z=1$. Expand on the two unit groups in $z,y$ using normalized counting measure. Parseval and the local bound give the square sum. Cauchy--Schwarz over the $p-1$ choices of $\chi$ gives the last assertion.
\end{proof}

\begin{lemma}[Expansion at a shared prime]\label{lem:cubic_shared}
For $p\mid r$, $p^e\Vert j$, $e\ge1$, the local factor with $p^e\Vert D'$ expands in $\eta(z)\chi(y)$ with absolute coefficient sum $O(p)$. For $\eta=1$ this sum is $O(p^{-e})$.
\end{lemma}
\begin{proof}
Write $z=1+p^e w_1\bmod p^{e+1}$ with $w_1$ a unit modulo $p$. Since $z=1\bmod p$, the factor on this set is
\[
 |\mathcal K_p(c_p(j/p^e)^3/(y w_1^3))|^2.
\]
Expand $|\mathcal K_p(1/y)|^2=\sum_\chi a_\chi\chi(y)$. The coefficients have square sum $O(1)$ by Lemma~\ref{lem:cubic_local}. For each $\chi$ the coefficient of $\eta(z)\chi(y)$ equals
\[
 \frac{a_\chi\overline{\chi(c_p(j/p^e)^3)}}{\varphi(p^{e+1})}
 \sum_{w_1\bmod p}^* \chi^3(w_1)\overline{\eta(1+p^e w_1)}.
\]
The restrictions of $\eta$ give each additive character $\varphi(p^e)$ times. Summing absolute values in $\eta$ costs at most $2\sqrt p\,|a_\chi|$ by the Gauss sum bound. Since $\sum|a_\chi|\ll\sqrt p$ the first assertion follows. For $\eta=1$ only $\chi^3=1$ contributes, giving the second. For fixed restriction and $\chi$, the extensions carry equal coefficients.
\end{proof}

\begin{definition}[Principal factors]\label{def:cubic_principal}
In the expansions of Lemmas~\ref{lem:cubic_unshared} and~\ref{lem:cubic_shared} the characters on $u,u',v,v'$ are $\eta,\overline\eta\chi^2,\overline\eta\chi^3,\eta\chi$. At $p^e\Vert j$ with $p\nmid r$ use $\varphi(p^e)^{-1}\sum_{\eta\bmod p^e}\eta(z)$ for $p^e\mid D'$. Test principality on $u,u'$ after multiplying over primes.
\end{definition}

\begin{lemma}[Coefficient with two principal factors]\label{lem:cubic_principal}
The part principal on $u,u'$ in Definition~\ref{def:cubic_principal}, times $|j|$, has partial sums $\ll_\circ1$ in $j$ with all other arguments fixed.
\end{lemma}
\begin{proof}
Fix the sign of $j$. Assume the four arguments are units at $r$ and put $A_p=p(p-2)/(p-1)^2$. At $p\mid r$ the only possibilities are $\eta=1$, $\chi^2=1$. For $p\mid j$ Lemma~\ref{lem:cubic_shared} forces $\chi=1$, giving $A_p/p^e$ by the local mean square of Lemma~\ref{lem:cubic_local}. For $p\nmid j$ the coefficient of $\eta=\chi=1$ is $-A_p/(p-1)$, since summation over all $z$ at fixed $w_0$ gives zero before deleting $z=1$ in Lemma~\ref{lem:cubic_unshared}.

For a nontrivial quadratic $\chi$, change $y$ to $w_0$ there. The dependence on $j$ is through $\chi(j)$. The remaining coefficient is $O(p^{-1/2})$. Indeed, expand both cubic sums by Definition~\ref{def:cubic_sum}. Averaging in $w_0$ matches each character in the first with at most one in the second. Their coefficient products have absolute sum at most $A_p$ by Cauchy--Schwarz. For each match the remaining normalized sum has the form
\[
 (p-1)^{-1}\sum_{z\ne0,1}\psi(z)\chi(z-1).
\]
Its absolute value is at most $\sqrt p/(p-1)$ by the Jacobi sum identity, with the principal and inverse cases having numerator of absolute value one.

Let $r_1$ be the product of primes carrying a quadratic character, $r_0=r/r_1$, and $\chi_1$ their product. Up to a fixed factor $\ll_\circ1$, each term after multiplying by $|j|$ is
\[
 \mathbf1_{(j,uv u'v')=1}\prod_{p\mid j,\ p\nmid r}(1-1/p)^{-1}
 \frac{c_{r_0}(j)}{\varphi(r_0)}\frac{\chi_1(j)}{\sqrt{r_1}},
 \qquad c_b(j):=\sum_{d\mid(b,j)}d\mu(b/d).
\]
The coprimality indicator does not change the factors at $r$. Expand it by M\"obius inversion and the product by $\sum_{n\mid j,(n,r)=1}\mu^2(n)/\varphi(n)$. This costs $\ll_\circ1$ in absolute coefficients and restricts $j$ to multiples of an integer coprime to $r$. For each $d\mid r_0$ impose also $d\mid j$. If $r_1>1$ the primitive quadratic sum on the resulting multiples is $O(\sqrt{r_1}\log(2r_1))$ by completion. Otherwise $r_0=r>1$ and the interval length terms cancel by $\sum_{d\mid r}\mu(r/d)=0$. The errors cost $\ll_\circ1$ since $\sum_{d\mid r_0}d/\varphi(r_0)\ll_\circ1$. Summing over $r_1\mid r$ completes the proof.
\end{proof}

\begin{lemma}[Sum with two principal factors]\label{lem:cubic_double}
The part with $D\ne0$ principal on both arguments contributes $\ll_\circ Q^2 Z$ to $\mathcal D_r$.
\end{lemma}
\begin{proof}
Fix $g,l$ as in Lemma~\ref{lem:cubic_complement}. On each signed range $|j|\sim J$ use Lemma~\ref{lem:cubic_principal} by partial summation with weight
\[
 \frac{Q}{|j|}W_2(D'/(jQ)),\qquad W_2(t):=tW(t).
\]
The supremum and total variation are $O(Q/J)$ and only $|D'|\ll JQ$ contributes. The conditions independent of $j$ may be kept. At fixed $u,v,v'$ there are $O(1+JQ/M')=O(JQ/M')$ possible $u'$ by Definition~\ref{def:cubic_reciprocal}. Thus the contribution is $\ll_\circ (Q/J)H'(M')^2 JQ/M'=Q^2 Z'$. Sum over dyadic ranges and use $Z'=Z/(gl)$ from Definition~\ref{def:cubic_complement}.
\end{proof}

\begin{definition}[Separated weight]\label{def:cubic_weight}
For $j$ in Lemma~\ref{lem:cubic_complement} set $\delta:=|j|Q/Z'$, $s:=\log(uv'/(u'v))$ and $t:=\log(u'v/Z')$. Let $\Phi_j(s,t):=W_2(\operatorname{sgn}(j)e^t(e^s-1)/\delta)$ times fixed smooth compact cutoffs equal to one on the occurring ranges.
\end{definition}

\begin{lemma}[Separation by Mellin inversion]\label{lem:cubic_weight}
With frequencies $\xi,\zeta$ for $s,t$, the transform of $\Phi_j$ is $O_A(\delta(1+\delta|\xi|)^{-A}(1+|\zeta|)^{-A})$ for every fixed $A>0$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:cubic_weight}, $\delta\ll1$ and $|s|\ll\delta$ on the support. All fixed derivatives in $\delta\partial_s,\partial_t$ are bounded. Integrate by parts in each variable. Thus the transform has bounded integral in absolute value. Since $1/\delta$ is polynomially bounded we may truncate to polynomial frequencies with error smaller than any prescribed negative power of $x$. With the phase $\exp(\mathrm i(\xi s+\zeta t))$ the twists on $u,v'$ have frequency $\xi$, and those on $u',v$ have frequency $\zeta-\xi$.
\end{proof}

\begin{lemma}[Sums over a frequency argument]\label{lem:cubic_twist}
In $\sum_{(u,d)=1} w(gu)\chi(u)u^{\mathrm i\xi}$ a nonprincipal character gives $\ll_\circ\sqrt{H'}$. For conductor $f>1$ the sum is also $\ll_\circ f^3(1+|\xi|)^3$.
\end{lemma}
\begin{proof}
Here $d$ is polynomially bounded and frequencies are in the truncation of Lemma~\ref{lem:cubic_weight}. Allocate $g$ as in Lemma~\ref{lem:cubic_reduction}. The extra coprimality condition restricts each remaining argument. Apply Lemma~\ref{lem:prescribed_smooth_character} to all three factors at their reduced scales. The sum is zero if a fixed multiplier is a nonunit at the character modulus. For the second bound impose missing coprimalities by M\"obius inversion. On each progression of multiples, a nonzero sum reduces to the primitive character with partial sums bounded by $f$ by periodicity. Partial summation costs $O_\circ(1+|\xi|)$ per factor. For a principal character the same Mellin proof as in Lemma~\ref{lem:prescribed_smooth_character}, integrating by parts arbitrarily often in the pole term, gives $\ll_\circ\sqrt{H'}$ when $|\xi|>x^\epsilon$ for any fixed $\epsilon>0$.
\end{proof}

\begin{lemma}[One principal factor]\label{lem:cubic_single}
The terms principal on exactly one frequency argument contribute $\ll_\circ Q^2Z$ to $\mathcal D_r$.
\end{lemma}
\begin{proof}
Interchanging the pairs and taking $-j$ conjugates the local product, so we may assume principality on $u$. At primes outside $r$ the character enforcing $j\mid D'$ is then trivial. At $p\mid r$ we have $\eta=1$. Thus the character on $u'$ has conductor dividing $r$ by Definition~\ref{def:cubic_principal}. Lemmas~\ref{lem:cubic_unshared} and~\ref{lem:cubic_shared} give a total absolute coefficient bound $\ll_\circ \sqrt R/|j|$.

Use Lemma~\ref{lem:cubic_weight}, retaining the coprimality conditions on $u,u'$ at fixed $v,v'$. For $|\xi|>x^\epsilon$ both sums are $\ll_\circ\sqrt{H'}$ by Lemma~\ref{lem:cubic_twist}. Otherwise restrict also to $|\zeta|\le x^\epsilon$ by rapid decay. Use $O_\circ(H')$ for $u$ and $O_\circ(R^3 x^{3\epsilon})$ for $u'$. Summing the two estimates over $j$ and allowing arbitrarily small $\epsilon$ bounds the contribution by
\[
 O_\circ(Q\sqrt R H'(M')^2(1+R^3))=O_\circ(Q^2 Z')
\]
by $R^4 M\le Q$. Sum over $g,l$ as in Lemma~\ref{lem:cubic_double}.
\end{proof}

\begin{lemma}[Two nonprincipal factors]\label{lem:cubic_nonprincipal}
The terms nonprincipal on both frequency arguments contribute $\ll_\circ Q^2 Z$ to $\mathcal D_r$.
\end{lemma}
\begin{proof}
Fix $g,l,j$ in Definition~\ref{def:cubic_complement} and frequencies as in Lemma~\ref{lem:cubic_weight}. Impose $(u,v)=(u',v')=1$ by M\"obius inversion over common divisors $d,d'$ in the two pairs. These divisors are coprime to $gljr$. After division, the two sums over frequency arguments are $\ll_\circ\sqrt{H'/d}$ and $\ll_\circ\sqrt{H'/d'}$ by Lemma~\ref{lem:cubic_twist} with multipliers $gd,gd'$. The two remaining lengths are $M_1=M'/d$, $M_2=M'/d'$.

Put $r_1=(r,j)$ and $r_2=r/r_1$. At $p\mid r_1$ fix $\chi$ and the restriction of $\eta$ to the kernel of reduction modulo $p^e$ in Lemma~\ref{lem:cubic_shared}. Average over its extensions. Together with the characters at primes of $j$ outside $r$ these give one uniform character $\psi\bmod |j|$, entering the two remaining sums with opposite signs of the character exponent. Summation over the fixed choices costs $\ll_\circ r_1$ outside this average.

The coefficients at $r_2$ have square sum $\ll_\circ1$ by Lemma~\ref{lem:cubic_unshared}. The map from the two characters at $r_2$ to the characters on $v,v'$ is
\[
 (\eta,\chi)\longmapsto(\overline\eta\chi^3,\eta\chi).
\]
Their product determines $\chi^4$, so each fiber has size at most $4^{\omega(r_2)}$. By Cauchy--Schwarz in the two characters, the remaining sum at fixed $\psi$, after the frequency bounds, is at most $O_\circ(r_2)$ times the product of the two root mean squares over characters modulo $r_2$. Indeed the sum of the squared products is bounded by the fiber bound times the product of the two separate square sums. All fixed divisibility multipliers give only unit phases. We may drop the nonprincipality restrictions after the frequency bounds.

Apply Cauchy--Schwarz in $\psi$. Since $(r_2,j)=1$, orthogonality bounds each joint mean square by
\[
 \ll_\circ M_i(1+M_i/(r_2|j|)),
\]
by counting pairs congruent modulo $r_2|j|$. Hence after integration the bound for $d,d'$ is
\[
 \ll_\circ Q\frac{Z'}{dd'}\,r(1+M'/|j|).
\]
Sum over $d,d'$ and $0<|j|\ll Z'/Q$. The result is $\ll_\circ Q Z' R(Z'/Q+M')\ll Q^2Z'$ by Definition~\ref{def:cubic_reciprocal}. Summation over $g,l$ proves the claim.
\end{proof}

\begin{theorem}[Cubic mean square]\label{thm:cubic_reciprocal}
Under Definition~\ref{def:cubic_reciprocal} we have $\sum_{r,q}|T_{r,q}|^2\ll_\circ RQ^2 Z$.
\end{theorem}
\begin{proof}
For the coprime sum use Lemma~\ref{lem:cubic_positive} at each $r$. Lemmas~\ref{lem:cubic_double}, \ref{lem:cubic_single} and~\ref{lem:cubic_nonprincipal} exhaust the nonzero determinants. Sum over $r$ and apply Lemma~\ref{lem:cubic_reduction}.
\end{proof}

\subsection{Three smooth factors on a longer range}\label{subsec:longer_central_forms}

\begin{definition}[Extended central lists]\label{def:longer_central_lists}
In Section~\ref{subsec:longer_central_forms} use Definitions~\ref{def:central_lists} and~\ref{def:central_moduli} with $A(.057)\le.1869$, $v_1+v_2\le.5315$ and $.531519\le\theta\le.53152$. Denote the two families by $\mathcal Q_e,\mathcal B_e$. Retain the scale conventions of Definition~\ref{def:prescribed_scale_convention}.
\end{definition}

\begin{definition}[New cutoffs]\label{def:longer_central_cutoffs}
Use Definition~\ref{def:central_cutoffs} with $a=.42613$, $r_*=.14772$, $b_*'=.215$ and $\sigma=.14774$. Put $w_*=.13920$. Use the counts and weights of Definitions~\ref{def:central_counts} and~\ref{def:central_triples} at these cutoffs.
\end{definition}

\begin{lemma}[Splits for the conductor]\label{lem:longer_central_divisors}
Each $b_*\in\mathcal B_e$ admits the splits of Lemma~\ref{lem:central_divisors} at every indicated $\gamma$ and a divisor of exponent within $2\epsilon$ of any $y_0\in[.041,.064]$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:longer_central_lists} the large primes now have total at most $.3738$. In the four parts of Definition~\ref{def:two_list_capacities} we have $a_1\ge.300021$, $a_2>.12608$ and $a_1+a_3\ge.37391175$. The third largest length is at most $.09345$. These bounds suffice for the placement in Lemma~\ref{lem:central_divisors}. At a failure below $.057$ but above $\epsilon$, the sum of the two maxima of Definition~\ref{def:two_list_condition} is at most $.5315$ if both use the totals, and at most $\max(.52497,.49999+y)$ otherwise. As $\theta-a_4=.49999825$ the contradictions in Lemma~\ref{lem:two_list_small} still hold.

For the additional divisor take two parts of lengths $\theta-y_0,y_0$. Put all the large primes in the first part, of length at least $.467519$. A smaller prime of length $y>\epsilon$ cannot fail to fit since $A_1(y)+A_2(y)+y\le\max(.5315,.52497,.49999+y)-2y<\theta$. At a later failure the total remaining space is at most $2\epsilon$.
\end{proof}

\begin{lemma}[Transfer and two groups]\label{lem:longer_central_transfer}
Lemma~\ref{lem:central_transfer} holds for $\mathcal B_e,\mathcal Q_e$. Lemma~\ref{lem:central_one_two} holds on $\mathcal Q_e$ with endpoints $.31305$ and $.42612$.
\end{lemma}
\begin{proof}
Use $Y=x^{.53152}/b_0\ge x^{.000019}$ in Lemma~\ref{lem:central_transfer} and use $531520000$ in place of $529400000$. For the smooth estimate apply Lemma~\ref{lem:longer_central_divisors} at $\gamma=1-\theta$ since $2\theta-.75+5\eta\le.313045$. For the bilinear estimate $.30+2\lambda+30\eta\le.42611$. The upper bounds for the exponents of $RQ^2,Q$ in Lemma~\ref{lem:central_one_two} become $2(.53152)-.42612+3\eta+o(1)<.637$ and $.53152-.42612+3\eta+o(1)<.106$. The other four savings there are unchanged.
\end{proof}

\begin{definition}[Three smooth variables]\label{def:longer_central_smooth}
Use $F=\alpha*\psi_1*\psi_2*\psi_3$ with a coefficient at $M=x^w$, $0\le w\le w_*$, and smooth factors at $N_i$ in Definition~\ref{def:coefficient_sequences}. Require $MN_1N_2N_3\asymp x$ and $N_iN_j\ge x^{1-a-o(1)}$ for $i\ne j$, with Definition~\ref{def:longer_central_cutoffs}.
\end{definition}

\begin{definition}[Primitive part]\label{def:longer_central_conductor}
For $b_*\in\mathcal B_e$ take $b_*=df$ with $f>1$ the conductor of a character on $b_*$. Put $\nu:=\log_x f$, $U:=\theta-\nu$. In a dyadic range $f\sim F_0$ use the same exponents up to $o(1)$.
\end{definition}

\begin{lemma}[Small conductors]\label{lem:longer_central_small}
For Definition~\ref{def:longer_central_smooth} the part with $f\le x^{.4998}$ in the discrepancy sum over $\mathcal B_e$ is $\ll_\circ x^{.9998}$ for one coherent choice of units.
\end{lemma}
\begin{proof}
The principal character cancels by orthogonality. Fix $d,F_0$ in Definition~\ref{def:longer_central_conductor}. For each primitive character modulo $f$ use Lemma~\ref{lem:prescribed_smooth_character} on the three smooth factors with the coprimality restriction at $d$. Their product of sums is $O_\circ((x/M)^{1/2})$. Put $\alpha_d(m):=\alpha(m)\mathbf1_{(m,d)=1}$. The large sieve gives
\[
 \sum_{f\sim F_0}\frac1{\varphi(f)}\sum_{\chi\bmod f}^{\rm prim}
 |\sum_m\alpha_d(m)\chi(m)|^2\ll_\circ (F_0^2+M)M/F_0.
\]
Indeed the Gauss sum reduction and separated fractions in Lemmas~\ref{lem:prescribed_spaced_points} and~\ref{lem:prescribed_hybrid_sieve} give the bound at zero frequency with spacing $\gg F_0^{-2}$. The sum of the weights $1/\varphi(f)$ over these characters is $O(F_0)$. Cauchy--Schwarz gives $O_\circ(\sqrt{x(F_0^2+M)}/\varphi(d))$ for this block. Sum using $M\le x^{.13920}$ and $\sum_{d\le x}1/\varphi(d)\ll_\circ1$.
\end{proof}

\begin{definition}[A conductor factor]\label{def:longer_central_split}
For $f>x^{.4998}$ take a divisor $b'$ of $b_*$ of exponent within $2\epsilon$ of $\lambda-2U/3+.00005$. Put $r=(b',f)$, $q=f/r$, $r\sim R$, $q\sim Q$, and $s'=\log_x r$.
\end{definition}

\begin{lemma}[Conductor margins]\label{lem:longer_central_margins}
Definition~\ref{def:longer_central_split} is possible, $s'>2\nu-1+.000049$ and $5s'+w<\nu$. For $0\le t'\le3U$ we have $3s'+\nu+t'+2w<.9992$.
\end{lemma}
\begin{proof}
Since $0\le U\le.03172$ and $.063038\le\lambda\le.06304$, the requested center lies in $[.041,.064]$. Apply Lemma~\ref{lem:longer_central_divisors}. Only a divisor of $d$ is lost, so
\[
 \lambda-5U/3+.00005-2\epsilon\le s'\le\lambda-2U/3+.00005+2\epsilon.
\]
In particular $r>1$, since the lower bound exceeds $.010$. Use $2\nu-1=\lambda-2U$ and $5(.063091)+.13920<.4998$. Finally
\[
 3s'+\nu+t'+2w\le3(.06304)+.00015+6\epsilon+.53152+2(.13920)<.9992.
\]
\end{proof}

\begin{lemma}[Large conductors]\label{lem:longer_central_large}
Under Definition~\ref{def:longer_central_smooth} the sum over $\mathcal B_e$ of the absolute large-conductor contributions is $\ll_\circ x^{1-.00002}$ for each coherent class.
\end{lemma}
\begin{proof}
Fix $d$ and dyadic ranges as in Definitions~\ref{def:longer_central_conductor} and~\ref{def:longer_central_split}. In each smooth sum use M\"obius inversion on $(n_i,d)=1$, taking $l_i\mid d$. Put $t=l_1l_2l_3$. For $\psi_i(n)=w_i(n/N_i)$ and primitive $\chi$ modulo $f$, Poisson summation gives the term without its M\"obius sign as
\[
 \chi(l_i)\frac{N_i\tau_f(\chi)}{l_i f}\sum_{h_i\ne0}\overline{\chi(h_i)}\widehat w_i(h_iN_i/(l_i f)).
\]
Fix the three signs, with product $\sigma_0$. Each $N_i\le x^{a+o(1)}$ by the complementary pair bound. At $\epsilon_0=10^{-6}$ truncate and partition smoothly into $|h_i|\asymp H_i$ with $1\le H_i\ll x^{\epsilon_0}l_i F_0/N_i$. Rapid decay gives arbitrary power savings in the omitted part. Thus
\[
 Z=M H_1H_2H_3\ll x^{3\epsilon_0}F_0^3t M^2/x.
\]
Separate $f/F_0$ from the three weights by the fundamental theorem of calculus as in Lemma~\ref{lem:prescribed_poisson_saving}. On $1\le y\le2$ each factor $\widehat w_i(\pm H_i zN_i/(l_iF_0 y))$ with its dyadic cutoff in $z$ satisfies Definition~\ref{def:prescribed_weight_convention}, also after one derivative in $y$. Differentiating the product leaves three separated factors in each term. Only a restriction on $f$ remains.

For $h=|h_1h_2h_3|$ the character multiplier besides the Gauss sums is $\chi(tm)\overline{\chi(\sigma_0 a_f h)}$, where $a_f$ is the reduction of the coherent class. Thus the character sum divided by $\varphi(f)$ is $f\mathcal K_f(\sigma_0 a_f h/(tm))$ by Definition~\ref{def:cubic_sum}. The unit $\sigma_0 a_f/t$ is fixed modulo $r$ once $r$ is fixed, since $t$ is fixed and $(d,f)=1$. Take $\alpha_d$ of Lemma~\ref{lem:longer_central_small} in Definition~\ref{def:cubic_reciprocal}. Including the three Poisson factors and the remaining $1/\varphi(d)$ bounds this block by
\[
 \ll_\circ\frac{x}{\varphi(d)M t F_0^2}\sum_{r,q}|T_{r,q}|.
\]
By Lemma~\ref{lem:longer_central_margins}, $R^4 M\le Q$ and, since $\log_x t\le3U$,
\[
 \log_x(R Z/Q^2)\le 3s'+\nu+\log_x t+2w-1+3\epsilon_0+o(1)<0.
\]
Use Cauchy--Schwarz over $O(F_0)$ moduli and Theorem~\ref{thm:cubic_reciprocal}. The square of the block bound divided by $(x/\varphi(d))^2$ is
\[
 \ll_\circ\frac{F_0 RQ^2 Z}{M^2t^2 F_0^4}
 \ll \frac{x^{3\epsilon_0}F_0^2}{xRt}\le x^{-.000046+o(1)}.
\]
There are $\ll_\circ1$ choices of the divisors and scales for fixed $d$. Summing $1/\varphi(d)$ gives the claimed bound.
\end{proof}

\begin{theorem}[Three factors at the extended level]\label{thm:longer_central_smooth}
For $F$ of Definition~\ref{def:longer_central_smooth} we have $F\in\mathcal E(\mathcal Q_e)$.
\end{theorem}
\begin{proof}
Lemmas~\ref{lem:longer_central_small} and~\ref{lem:longer_central_large} give a power saving for each coherent choice on $\mathcal B_e$. Use the random choice in Theorem~\ref{thm:prescribed_smooth_distribution} to absorb the divisor weights and maxima. Transfer by Lemma~\ref{lem:longer_central_transfer}, using the localization of Definition~\ref{def:central_lists}.
\end{proof}

\begin{lemma}[Extended counts and means]\label{lem:longer_central_counts}
At the cutoffs of Definition~\ref{def:longer_central_cutoffs}, $\Psi_\pm\in\mathcal E(\mathcal Q_e)$ and $\Psi_-\le\beta_i\le\Psi_+$. Their means as in Lemma~\ref{lem:central_means} satisfy $\nu_->.99867$ and $\nu_+<1.06390$.
\end{lemma}
\begin{proof}
The table of Lemma~\ref{lem:central_signs} applies since $3(.14771)>a$, $7(.14771)>1$ and $(3a-1)/2=.139195<.14771$, a strict lower bound on each prime size for large $x$. With $t=5a-2=.13065$ the smallest vertex product for five factors is again $\sigma(a/2)^4$, since
\[
 .00030447<\sigma(a/2)^4<.000305<(4a-1)(1-a)^4/3^5<5^{-5}.
\]
Substitute in the two simplex bounds of Lemma~\ref{lem:central_means} to obtain
\[
 24m_5\le \frac{t^4}{720\sigma(a/2)^4}<.00133,
 \qquad (12/5)m_4\le\frac{t^3}{30\sigma^3(1-3a/2)}<.06390.
\]
For Lemma~\ref{lem:central_separation} the proper boundaries have $.538+a<1$ and $r_*>.10$. Both bilinear groups at a crossing have size at least $a-o(1)>.42612$ since $a+r_*=.57385<1-a$. For a marked triple $2b_*'>a$. The remaining smooth size in the absence of a crossing is at least $1-a-b_*'-o(1)>.31305$. Thus the one- and two-group steps of Lemma~\ref{lem:central_counts} follow from Lemma~\ref{lem:longer_central_transfer}. For the three free factors in the last step the pair sums exceed $1-a-o(1)$ and the residual size is at most $.139195+o(1)<w_*$. Apply Theorem~\ref{thm:longer_central_smooth} and combine the counts.
\end{proof}

\begin{definition}[Extended indices]\label{def:longer_central_indices}
Call $k$ extended if the right endpoint of $E_k$ is at most $.26575$ and all retained lists of nonzero values on $S_j,E_j$ for $j\le k$ satisfy Definition~\ref{def:longer_central_lists}.
\end{definition}

\begin{theorem}[Extended comparison]\label{thm:longer_central_comparison}
For an extended $k$ of Definition~\ref{def:longer_central_indices}, the principal form of Definition~\ref{def:reflected_forms} satisfies
\[
 .99867\operatorname{diag}(d_l)\le H_k\le 1.06390\operatorname{diag}(d_l).
\]
\end{theorem}
\begin{proof}
The sum of any two endpoints is at most $2(.26575)=.5315$. Use Lemma~\ref{lem:longer_central_counts} in the proof of Lemma~\ref{lem:central_entries}. The coprime mean error remains $x^{1-r_*+o(1)}$ with the new $r_*$. As in Theorem~\ref{thm:central_forms}, multiply the two pointwise bounds for the prime indicator by the square of an arbitrary real linear combination of the columns. Summing and passing to the limit bounds $H_k$ below and above by $\nu_-\operatorname{diag}(d_l)$ and $\nu_+\operatorname{diag}(d_l)$, respectively. The two estimates for the means in Lemma~\ref{lem:longer_central_counts} give the claim.
\end{proof}

\subsection{Products on the short and exterior intervals}\label{subsec:interval_products}

\begin{definition}[Pairs of intervals]\label{def:interval_product_moduli}
In Section~\ref{subsec:interval_products} use Definition~\ref{def:reflected_intervals} and let $T_l$ be the right endpoint of $l$. For $.52497\le t\le.5704$ let $\mathcal Q(t)$ be the family of Definition~\ref{def:two_list_moduli} with $v_1+v_2\le t$ in place of $.52497$.
\end{definition}

\begin{definition}[Exterior levels]\label{def:interval_product_levels}
Put $b_1:=b/s$ and $y_l:=.87498-2T_l$ for exterior $l$. On short intervals put $y_l:=z_l$. For $J_i$ of Definition~\ref{def:full_weight_marginals} put $X_{il}:=\mathcal A_{J_i}(V_{i,l,x})$ and $m_i:=n+h_i$.
\end{definition}

\begin{lemma}[Smooth completion for pairs]\label{lem:interval_product_smooth}
On $[x/2,3x]$ the convolution of Definition~\ref{def:prescribed_smooth_convolution} lies in $\mathcal E(\mathcal Q(t))$ if $\log_x N\ge2t-.74997$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_list_enlargements} with $Y=x^{t+.00001}/b_0$ and at most $570410000$ added primes. By Definition~\ref{def:interval_product_moduli} we have $Y\ge x^{.000009}$ for large $x$. The resulting $b_*$ have exponents $t+.000009\le\theta\le t+.00001$. With $\lambda=2\theta-1$ and $\eta=10^{-6}$ prescribe lengths $\lambda+2.5\eta$ and $1-\theta-2.5\eta$. The second exceeds $.42958$, so it takes all factors of length at least $.057$ by Definition~\ref{def:two_list_condition}.

At a failure for $\epsilon<y<.057$ in Lemma~\ref{lem:two_list_small}, the two unused spaces give
\[
 \theta<A_1(y)+A_2(y)+y\le\max\{t,.52497,.49999+y\}-2y<\theta.
\]
Thus the first length is attained within $2\epsilon$ by the final placement in that lemma. This gives Definition~\ref{def:prescribed_modulus_split}. We have $2\theta-.75+5\eta\le 2t-.749975$. Apply Theorem~\ref{thm:prescribed_smooth_distribution} and transfer as in Lemma~\ref{lem:central_transfer}, with $570410000$ in the bound on the number of added factors. The convolution is bounded by $x^{o(1)}$ by the coefficient bounds.
\end{proof}

\begin{definition}[Factors above a cutoff]\label{def:interval_product_sizes}
Fix $0<c<.14$. For squarefree $m$ with all primes at least $x^c$ use the ordered sizes $\mathbf u(m)=(\log_m p)_{p\mid m}$ in increasing order. On these lists take $\mu$ equal to the measure of Definition~\ref{def:factorization_weights_ordered_density} on $u_1\ge c$, with mass one at $(1)$.
\end{definition}

\begin{definition}[Weights on the factors]\label{def:interval_product_functions}
Let $F$ be bounded and continuous $\mu$-almost everywhere on the ordered simplices of Definition~\ref{def:interval_product_sizes}, defined also down to $u_1=c/2$. Put $F_x(m)=F(\mathbf u(m))$ there with the cutoff $p\ge x^c$, and zero for other integers.
\end{definition}

\begin{lemma}[Localized products on the short intervals]\label{lem:interval_product_boxes}
On $[x+h_i,2x+h_i)$ any fixed convolution of prime indicators weighted by $f_j(\log_x p)$, $f_j\in C_c^\infty((c/2,2))$, lies in $\mathcal E(\mathcal Q(.52497))$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:prescribed_family_estimate}. First replace each prime indicator by $\Lambda(m)/\log m$. A product with a proper prime power in one position is divisible by a prime square. For a square power in a position of dyadic scale $N$, the other factors have product $d\ll x/N$. In a unit class modulo $b_0$, the base of the square lies in $\le 2^{\omega(b_0)}$ classes at each $d$. This gives $\ll_\circ x/(\sqrt N b_0)+x/N$ terms per modulus. For the small scales we instead sum over the base first, with $O(1+x/(Nb_0))$ choices of $d$ per base and $\ll_\circ1$ factorizations. This gives $\ll_\circ x/(\sqrt N b_0)+\sqrt N$. Use the latter estimate for $N\le x^{.8}$ and the former otherwise. For powers of order $j\ge3$ the corresponding bound by summing over the base is $\ll_\circ x N^{1/j-1}/b_0+N^{1/j}$. All these estimates include the means and save a power after summing over $b_0\le W_0 x^{.52497}$.

Use the identity of Lemma~\ref{lem:prescribed_prime_transfer} in each position with the same cutoff $(2x)^{1/20}$, enlarged to $(3x)^{1/20}$ for the interval here. On boxes of logarithmic width $h=(\log x)^{-D}$ replace each reciprocal logarithm by its value at a representative point. The error has the majorant $O(h\tau(m)^C(\log x)^C)$ at the full product $m$, with $C$ independent of $D$. Lemma~\ref{lem:divisor_moment_bounds} summed as in Lemma~\ref{lem:prescribed_prime_transfer} absorbs this error. Endpoints of the total interval are treated there by strips of length $O(hx)$.

The smooth weights on the prime positions have bounded derivatives in $\log_x p$. Freezing them as well costs the same error. On each remaining box use Lemma~\ref{lem:prescribed_local_products} on the enlargements of Lemma~\ref{lem:two_list_split}. Indeed the subsum proof only uses positivity of the scales, their normalized sum one in logarithms and the smoothness of any factor of exponent at least $.3$. For a group of exponent at least $.4$ the number of factors is bounded, so a factor has scale $\ge x^\kappa$ for a fixed $\kappa>0$, as required in Lemma~\ref{lem:prescribed_local_tests}. Transfer by the proof of Lemma~\ref{lem:central_transfer} with $Y=x^{.52498}/b_0$ and Lemma~\ref{lem:two_list_enlargements}. The estimate permits any fixed logarithmic power for the number of boxes. Choose $D$ for the preceding errors first.
\end{proof}

\begin{lemma}[Products of two short sums]\label{lem:interval_product_short}
For short $l,j$ we have $D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}F_x(m_i))\to\mathbf1_{l=j}d_l\int F\,\mathrm d\mu$.
\end{lemma}
\begin{proof}
First take a fixed number $p$ of labelled prime factors and a product of smooth functions of their lengths $\log_x p_j$, supported away from zero in $(c/2,2)$. Give each labelling weight $1/p!$. By Definition~\ref{def:interval_product_levels} the endpoint sum is at most $.52497$. Apply Lemma~\ref{lem:interval_product_boxes} to the retained expansion of Lemma~\ref{lem:two_list_entries}. Repeated primes can be removed with the square-divisibility bound in Lemma~\ref{lem:interval_product_boxes}, using a dyadic partition of the repeated prime. The coprime mean and the retained diagonal are as in Lemma~\ref{lem:central_entries}, with $c/2$ in place of $r_*$. Prime partial summation as in Lemma~\ref{lem:central_means} gives the integral over the simplex divided by $p!$ before ordering. For $p=1$ use the prime number theorem.

For fixed real coefficients on the short sums, their square gives a positive measure on these labelled sizes. Its mass on the region of minimum length at least $3c/4$ is bounded by using smooth majorants in each variable. Products of smooth functions approximate continuous functions uniformly on the compact region, using also a smooth cutoff equal to one there and supported above $c/2$. Thus we have weak convergence after insertion of that cutoff. Ordering is continuous. Replacing $\log_x p_j$ by $\log_{m_i} p_j$ in the recorded data changes each coordinate by $o(1)$ uniformly. Keep also the original coordinates for the lower cutoff $p_j\ge x^c$. The limiting measure gives zero mass to the boundary $u_1=c$ and to the discontinuities allowed in Definition~\ref{def:interval_product_functions}. Hence convergence holds for this test by upper and lower continuous approximation. Sum over the finitely many sizes and polarize to obtain the entry.
\end{proof}

\begin{definition}[Lists of auxiliary factors]\label{def:interval_auxiliary_lists}
For a finite list $A$ of lengths at least $c$ put $|A|_1:=\sum_{u\in A}u$. Use $\mathrm d\omega(A):=\prod_{u\in A}(\mathrm du/u)/j!$ on $j$ labelled lengths, including mass one on the empty list. All functions of such lists are symmetric.
\end{definition}

\begin{definition}[Smooth length]\label{def:interval_smooth_length}
With $D$ of Lemma~\ref{lem:dense_divisibility_law_of_large_factors} put $w(v):=\int_0^{\max(v,0)}D(t/c)\,\mathrm dt$. For a squarefree integer $r$ let $A_r$ consist of $\log_x p$ for $p\mid r$, $p\ge x^c$.
\end{definition}

\begin{definition}[Auxiliary sum]\label{def:interval_auxiliary_sum}
For bounded $h$ continuous $\omega$-almost everywhere put
\[
 Y(y,h;m):=b_1^{-1}\sum_{r\le x^y,\,(r,W_0)=1}\frac{\mu^2(r)h(A_r)}{\varphi(r)}\prod_{p\mid r}(1-p\mathbf1_{p\mid m}).
\]
\end{definition}

\begin{lemma}[Auxiliary measure]\label{lem:interval_auxiliary_measure}
Restricting the sum in Definition~\ref{def:interval_auxiliary_sum} to $(r,m)=1$ for a prime $m> x^{.4}$ gives limit $\int h(A)w(y-|A|_1)\,\mathrm d\omega(A)$ for $0\le y\le.4$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:harmonic_measure_scale} and~\ref{def:interval_product_levels} the marginal in physical length $\log_x r$ is Lebesgue measure when the harmonic weight is divided by $b_1$. Apply Lemma~\ref{lem:dense_divisibility_law_of_large_factors} as in Lemma~\ref{lem:two_list_ordinary}, using Definitions~\ref{def:interval_auxiliary_lists} and~\ref{def:interval_smooth_length}. Integrating the residual length gives $w$. The total mass with $h=1$ is $y$. For any fixed $h$ the convergence is uniform in $y$ by subdivision into intervals of arbitrarily small mass and boundedness. In particular the harmonic sum on $A_r=\varnothing$ divided by $b_1$ converges uniformly to $w(y)$, positive for $y>0$.
\end{proof}

\begin{definition}[Exterior coefficients]\label{def:interval_exterior_coefficients}
Fix $k$ in Definition~\ref{def:reflected_forms}. Put $y=y_{E_k}$. Take $h$ as in Definition~\ref{def:interval_auxiliary_sum}, zero for $|A|_1\ge y$, with $\int h(A)w(y-|A|_1)\,\mathrm d\omega(A)=1$. For $l=E_j$, $j\le k$, put $h_l(A)=h(A)w(y-|A|_1)/w(y_l-|A|_1)$, with $0/0=0$.
\end{definition}

\begin{definition}[Finite smooth length]\label{def:interval_finite_length}
Let $w_x(v):=b_1^{-1}\sum_{r\le x^v,\,(r,W_0)=1,\,A_r=\varnothing}\mu^2(r)/\varphi(r)$. Use $h_{l,x}$ for the coefficient of Definition~\ref{def:interval_exterior_coefficients} with $w_x$ in both positions of the quotient.
\end{definition}

\begin{definition}[First coordinate]\label{def:interval_first_coordinate}
Let $Y_l(m)$ be $Y(y_l,h_{l,x};m)$ divided by its value at any prime exceeding $x^{.4}$. For short $l$ use $h_l=h_{l,x}=1$ instead. Denote the denominator by $e_l$.
\end{definition}

\begin{definition}[Additional coordinates]\label{def:interval_extra_coordinates}
Take a bounded nonnegative $f$ continuous $\omega$-almost everywhere and supported on $0<|A|_1\le.51$. For exterior $l$ and squarefree $d>1$ with all primes at least $x^c$ put $z_{ld}:=y_l-(\log_x d)/2$ when $f(A_d)>0$.
\end{definition}

\begin{definition}[Vectors on integers]\label{def:interval_lift_vectors}
Start $\mathbf Y_l$ with $Y_l$. On the indices of Definition~\ref{def:interval_extra_coordinates} adjoin $\sqrt{f(A_d)}\mathbf1_{d\mid m}Y(z_{ld},\mathbf1_{A=\varnothing};m)$ divided by the value of the auxiliary sum at a prime above $x^{.4}$. Use zero in the remaining coordinates.
\end{definition}

\begin{definition}[Exterior costs]\label{def:interval_exterior_costs}
For exterior $l$ put
\[
 C_l^*:=\int h_l(A)^2 w(y_l-|A|_1)\,\mathrm d\omega(A)+\int_{0<|A|_1\le .51}\frac{f(A)}{w(y_l-|A|_1/2)}\,\mathrm d\omega(A).
\]
\end{definition}

\begin{lemma}[Normalization of the vectors]\label{lem:interval_vector_normalization}
For exterior $l$, $e_l\to1$. All denominators are bounded away from zero and every $\mathbf Y_l(m_i)$ is the first unit vector on $\pi_i=1$.
\end{lemma}
\begin{proof}
For short $l$, Lemma~\ref{lem:interval_auxiliary_measure} gives $e_l\to y_l>0$. For exterior $l$, $.30458\le y\le y_l<.351$ and $|h_l|,|h_{l,x}|\le |h|$. By Definition~\ref{def:interval_finite_length} and Lemma~\ref{lem:interval_auxiliary_measure}, $h_{l,x}-h_l\to0$ uniformly on $|A|_1\le y-\delta$ for any fixed $\delta>0$. The remaining strip up to $y$ has limiting harmonic mass tending to zero with $\delta$, since $y>0$ and the nonempty lists have a density. Thus Definitions~\ref{def:interval_exterior_coefficients} and~\ref{def:interval_first_coordinate} give $e_l\to1$. In Definition~\ref{def:interval_lift_vectors}, $z_{ld}\ge.04958$, so the other denominators have uniform positive lower bounds by the same lemma. None of the marked $d\le x^{.51}$ divides a detected prime. This proves the assertion.
\end{proof}

\begin{lemma}[Completion for two vectors]\label{lem:interval_vector_completion}
In $\sum_i\mathcal E(X_{il}X_{ij}\langle\mathbf Y_l(m_i),\mathbf Y_j(m_i)\rangle)$ the ordinary local means give the value up to $o(D_x)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:interval_vector_normalization} and expand the retained sums as in Lemma~\ref{lem:two_list_entries}. Fix two intervals and put $t:=\max(.52497,T_l+T_j)$. By Definition~\ref{def:two_list_profile} each modulus belongs to $\mathcal Q(t)$, since every retained total on these intervals exceeds $.23977$. Expand the two first coordinates as divisor sums on $m_i$. For each auxiliary divisor $a$ the absolute coefficient is $O(a/\varphi(a))$ by removing $a$ from its root in Definition~\ref{def:interval_auxiliary_sum} and using Lemma~\ref{lem:interval_auxiliary_measure}. Thus the coefficient of a least common multiple $M_0$ is divisor bounded and independent of the retained assignments. The same holds for the additional coordinates. Both marks must be the same $d$, and the two remaining divisors have only primes below $x^c$. Hence $M_0$ determines $d$ in these terms and
\[
 M_0\le d x^{z_{ld}+z_{jd}}=x^{y_l+y_j}.
\]
This bound also holds for the first coordinates. For two exterior intervals $y_l+y_j=1.74996-2t$. With a short interval the same upper bound holds since $y_l+2T_l=.5+T_l$ on that side, and if $T_l+T_j<.52497$ the sum of the two levels is at most $.261+.351<1.74996-2(.52497)$.

Use fixed smooth upper and lower bounds on $m_i/x$ supported in $[1/2,3]$ as in Lemma~\ref{lem:mixed_upper_bounds_reduction_to_smooth_sum}. Separate the smooth function of $M_0 b'/x$ on dyadic blocks with $m_i=M_0 b'$ by Fourier inversion in the logarithm. Truncation at a sufficiently large logarithmic power gives arbitrary logarithmic saving by rapid decay, using the divisor bound per integer and Lemma~\ref{lem:divisor_moment_bounds}. The smooth factor on $b'$ has exponent at least $2t-.74996-o(1)$. Lemma~\ref{lem:interval_product_smooth} applies, absorbing the logarithmic powers in the separated weights. The dyadic cutoffs may be taken smooth and sufficiently narrow so that the products lie in $[x/2,3x]$, using initial smooth bounds supported in $(.6,2.7)$.

At a unit class modulo $q$ the mean vanishes for $(M_0,q)>1$. Otherwise summing over $b'$ coprime to $q$ gives the ordinary density $1/(qM_0)$ with integrated smooth weight, up to $O(\tau(q)/\varphi(q))$ by inclusion and exclusion. The sum of these errors before normalization is $\ll_\circ x^{y_l+y_j}$, with $y_l+y_j<.701$. These estimates apply simultaneously to all entries of the vector square. As the local means after normalization are bounded by the diagonal calculation of Lemma~\ref{lem:interval_vector_diagonal} below, squeeze each square by taking the integrals to one and polarize.
\end{proof}

\begin{lemma}[Ordinary diagonal for the vectors]\label{lem:interval_vector_diagonal}
After division by $D_x$ the local means in Lemma~\ref{lem:interval_vector_completion} tend to $\mathbf1_{l=j}d_l C_l^*$, with $C_l^*=1/z_l$ on short intervals.
\end{lemma}
\begin{proof}
Consider just the independent local averages, before passing from smooth bounds to the interval. For the first coordinates the overlap calculation of Lemma~\ref{lem:full_weight_ordinary_majorant} applies since the auxiliary coefficients in the harmonic sums are bounded. The retained diagonal is zero between distinct intervals. In a square the auxiliary mean is
\[
 \frac1{b_1^2 e_l^2}\sum_{r\le x^{y_l},\,(r,W_0)=1}\frac{\mu^2(r)h_{l,x}(A_r)^2}{\varphi(r)}.
\]
Multiply by $b_1$ and use Lemmas~\ref{lem:interval_auxiliary_measure} and~\ref{lem:interval_vector_normalization}. This gives $1/z_l$ on short intervals and the first integral of Definition~\ref{def:interval_exterior_costs} on exterior intervals. The factor $1/b_1=s/b$ is the same as for the prime mean in Lemma~\ref{lem:two_list_entries}.

For a common mark $d$ the density is $1/d$. At primes of $d$ both remaining auxiliary sums omit the prime. Each retained local factor is one on the prescribed residue, since the shifts are distinct there. Thus any occurrence of such a prime in a retained root costs $O(1/(p-1))$ in addition to the density. There are boundedly many marked primes, all at least $x^c$. The total error from deleting these occurrences, or restoring them in the independent retained diagonal, is $o(D_x)$ since $\sum_d 1/d=O_c(1)$ over the marks by Mertens' theorem. At other primes the first-coordinate overlap estimate applies uniformly in $d$.

For $j=l$ the remaining auxiliary diagonal equals the reciprocal harmonic sum on roots $r\le x^{z_{ld}}$ with $A_r=\varnothing$ and $(r,W_0)=1$. After multiplication by $b_1$ it is $1/w(z_{ld})+o(1)$ uniformly by Lemma~\ref{lem:interval_auxiliary_measure}. Sum with weight $f(A_d)/d$ and use Mertens' theorem on the marked primes. Repetitions have vanishing mass. This gives the second integral of Definition~\ref{def:interval_exterior_costs}. The retained limit in Lemma~\ref{lem:two_list_ordinary} completes the calculation.
\end{proof}

\begin{lemma}[Products with ordinary vectors]\label{lem:interval_vector_products}
We have $D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}\langle\mathbf Y_l(m_i),\mathbf Y_j(m_i)\rangle)\to\mathbf1_{l=j}d_l C_l^*$.
\end{lemma}
\begin{proof}
Combine the independent calculation of Lemma~\ref{lem:interval_vector_diagonal} with the smooth upper and lower bounds of Lemma~\ref{lem:interval_vector_completion}.
\end{proof}

\begin{lemma}[A common value on rough integers]\label{lem:interval_common_vector}
On $m$ of Definition~\ref{def:interval_product_sizes} in $[x/2,3x]$ all exterior vectors $\mathbf Y_l(m)$ for $l=E_j$, $j\le k$, coincide.
\end{lemma}
\begin{proof}
For the additional coordinates every prime of the auxiliary root is below $x^c$, so its factors are one. This gives $\sqrt{f(A_d)}\mathbf1_{d\mid m}$ independently of $l$. For the first coordinate group the roots by their part $d$ composed of primes at least $x^c$. The remaining factors are again one. Summing over this remaining part in Definition~\ref{def:interval_first_coordinate} gives
\[
 h_{l,x}(A_d)w_x(y_l-|A_d|_1)=h(A_d)w_x(y-|A_d|_1)
\]
by Definition~\ref{def:interval_finite_length}. The other factors are $\mu^2(d)\varphi(d)^{-1}\prod_{p\mid d}(1-p\mathbf1_{p\mid m})$. They do not depend on $l$. The denominators $e_l$ therefore coincide as well, by taking $m$ prime.
\end{proof}

\begin{definition}[Values on a list]\label{def:interval_list_values}
For a sublist $B$ set $g(B):=(-1)^{\#B}\int h(B\cup A)w(y-|B|_1-|A|_1)\,\mathrm d\omega(A)$. For an ordered list $U'$ of Definition~\ref{def:interval_product_sizes} put $Z(U'):=\sum_{B\subseteq U'}g(B)$ and $J(U'):=Z(U')^2+\sum_{B\subseteq U'}f(B)$. Use subsets of positions.
\end{definition}

\begin{lemma}[Limit of the common value]\label{lem:interval_list_limits}
At $\mu$-almost every $U'$ the first coordinate and squared norm in Lemma~\ref{lem:interval_common_vector} tend to $Z(U')$ and $J(U')$ whenever $\mathbf u(m)\to U'$.
\end{lemma}
\begin{proof}
Expand the product in the proof of Lemma~\ref{lem:interval_common_vector}. Fix the sublist $B$ of primes of $m$ selected from the factors $-p\mathbf1_{p\mid m}$. Its product $d_0$ contributes $(-1)^{\# B} d_0/\varphi(d_0)$, tending to $(-1)^{\#B}$. The remaining marked primes in $d$ have harmonic weights $1/(p-1)$. Their joint measures converge to $\mathrm d\omega(A)$ by Mertens' theorem. Excluding primes of $d_0$ and repetitions costs $O_c(x^{-c})$ in this bounded sum, since $\sum_{p\ge x^c}(p-1)^{-2}=O(x^{-c})$. The smooth length converges uniformly by Lemma~\ref{lem:interval_auxiliary_measure}.

Each nonempty proper sublist of $U'$ has an absolutely continuous marginal on its coordinates by Definition~\ref{def:factorization_weights_ordered_density}. Thus for almost every such list $h$ is continuous at $B\cup A$ for $\omega$-almost every $A$ by Fubini, including the atom at the empty list. For $B=\varnothing$ use the hypothesis on $h$ directly. For the full list the size tends to one and the summand vanishes. Since $\log_x m=1+o(1)$, weak convergence on adjoining the convergent coordinates of $B$ now gives $g(B)$ of Definition~\ref{def:interval_list_values}. The denominator tends to one by Lemma~\ref{lem:interval_vector_normalization}. Applying the same continuity argument to $f$ on the additional coordinates gives the assertion for the squared norm. All these sums are uniformly bounded on the indicated integers by the same harmonic estimates.
\end{proof}

\begin{definition}[Restricted pairs]\label{def:interval_restricted_pairs}
For the chosen tests require $A(.057)\le.1869$ for every retained list on $S_j,E_j$, $j\le k$, at a nonzero value of $U$. Denote by $\mathcal Q^*(t)$ the family of Definition~\ref{def:interval_product_moduli} with this extra bound on both lists.
\end{definition}

\begin{definition}[Shifted classes]\label{def:interval_shifted_classes}
For each $i$ use $\mathcal E_i(\mathcal B)$ for Definition~\ref{def:prescribed_family_estimate} with the fixed lists of Lemma~\ref{lem:two_list_entries}, using the shifted residue of Definition~\ref{def:admissible_tuple_averages} on $W_0$.
\end{definition}

\begin{definition}[Short test functions]\label{def:interval_short_tests}
For any chosen short $l$ in $H_k$ take $F_l$ as in Definition~\ref{def:interval_product_functions} with $F_l((1))=1$. Require $F_{l,x}\mathbf1_{[x+h_i,2x+h_i)}\in\mathcal E_i(\mathcal Q^*(T_l+T_{E_k}))$ for each $i$.
\end{definition}

\begin{definition}[Short costs]\label{def:interval_short_costs}
For a chosen short $l$ put $C_l^*:=1+\int_{\#U'\ge2}F_l(U')^2/J(U')\,\mathrm d\mu(U')$. Use $0/0=0$ and require finiteness. For unchosen short intervals retain $C_l^*=1/z_l$.
\end{definition}

\begin{lemma}[Entry against an exterior interval]\label{lem:interval_short_exterior}
For chosen $l$ and exterior $j$ in $H_k$ we have $D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}F_{l,x}(m_i))\to0$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_list_entries} with the family of Definitions~\ref{def:interval_restricted_pairs} and~\ref{def:interval_short_tests}. The sum of endpoints is at most $T_l+T_{E_k}$, and $T_l+T_{E_k}>.52497$ by reflection. The discrepancy estimate of Definition~\ref{def:interval_shifted_classes} gives $o(1)$ after normalization. The bounded weight has mean given by prime partial summation as in Lemma~\ref{lem:central_entries}, using Definition~\ref{def:interval_product_functions} and the cutoff $c$. Excluding prime divisors of the modulus from its support costs $\ll_\circ x^{1-c}$ before normalization as in that lemma. The ordinary retained diagonal is zero since the intervals are disjoint.
\end{proof}

\begin{definition}[Regularized mark]\label{def:interval_regularized_mark}
Add $0<\delta<1$ to $f$ on all singleton lists of length at most $.51$. Use $\mathbf Y^\delta$ for the common exterior vector of Lemma~\ref{lem:interval_common_vector} after this replacement, and $J_\delta$ for the new $J$.
\end{definition}

\begin{definition}[Short vectors]\label{def:interval_short_vectors}
For chosen $l$ set $\mathbf V_l:=F_{l,x}\mathbf Y^\delta/\|\mathbf Y^\delta\|^2$ on the domain of Lemma~\ref{lem:interval_common_vector} and zero elsewhere. On all other intervals use $\mathbf V_l:=\mathbf Y_l$ with Definition~\ref{def:interval_regularized_mark}.
\end{definition}

\begin{definition}[Vector entries]\label{def:interval_vector_entries}
For Definition~\ref{def:interval_short_vectors} put
\[
 H^\delta_{lj}:=D_x^{-1}\sum_i\mathcal E(X_{il}X_{ij}\langle\mathbf V_l(m_i),\mathbf V_j(m_i)\rangle).
\]
\end{definition}

\begin{lemma}[Short entries]\label{lem:interval_short_products}
For chosen $l$ we have $H^\delta_{lj}\to\mathbf1_{l=j}d_l\int F_l^2/J_\delta\,\mathrm d\mu$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:interval_vector_entries}, by Lemma~\ref{lem:interval_vector_normalization} the common vector is the first unit vector on primes. On each composite of its domain the smallest prime is at most $\sqrt{3x}\le x^{.51}$, so the squared norm is at least $\delta$ by Definition~\ref{def:interval_regularized_mark}. Against an exterior interval the inner product in Definition~\ref{def:interval_short_vectors} is exactly $F_{l,x}(m_i)$, including outside the common domain. Use Lemma~\ref{lem:interval_short_exterior}.

Against a chosen short interval the multiplier on the common domain is $F_{l,x}F_{j,x}/\|\mathbf Y^\delta\|^2$. Against an unchosen short interval it is $F_{l,x}$ times the first coordinate of $\mathbf Y^\delta$ times $Y_j$, divided by the same squared norm. These multipliers are uniformly bounded for fixed $\delta$. For $Y_j$ this follows by expansion on subsets of the bounded list of prime factors of $m_i$. At a divisor of length $t$ the coefficient tends to $(-1)^{\#B}(y_j-t)_+/y_j$ for the corresponding subset $B$, by Lemma~\ref{lem:harmonic_measure_limit} and removal of its primes as in Lemma~\ref{lem:interval_list_limits}. The convergence holds along every sequence of lists tending to a fixed limit.

By Lemma~\ref{lem:interval_list_limits} the multipliers converge along lists approaching almost every limiting list. The positive measures used in Lemma~\ref{lem:interval_product_short} still give the corresponding integrals. Indeed for each tolerance cover a compact set of continuity and convergence of arbitrarily large limiting measure by finitely many open balls of limiting null boundary on which the oscillations about the center values are below that tolerance for large $x$. Such balls exist by the sequential convergence just proved. Take successive differences of the balls and use the uniform bound on the complement. Polarization then gives zero between distinct short intervals and the stated integral on the diagonal.
\end{proof}

\begin{theorem}[Bound from the exterior vector]\label{thm:interval_vector_bound}
With Definitions~\ref{def:interval_exterior_costs} and~\ref{def:interval_short_costs} one has $H_k\le\operatorname{diag}(C_l^*d_l)$.
\end{theorem}
\begin{proof}
Each $\mathbf V_l$ equals the first unit vector on the detected primes by Lemma~\ref{lem:interval_vector_normalization} and Definition~\ref{def:interval_short_tests}. For real $a_l$ on the indices of $H_k$, positivity gives
\[
 H_x[a]\le D_x^{-1}\sum_i\mathcal E(\|\sum_l a_l X_{il}\mathbf V_l(m_i)\|^2),
\]
where $a$ is extended by zero. In the subsequence of Theorem~\ref{thm:two_list_matrix} use Lemma~\ref{lem:interval_short_products} on entries involving a chosen interval and Lemma~\ref{lem:interval_vector_products} elsewhere. The additional exterior cost is $O(\delta)$ by $y_l-.51/2\ge.04958$. On chosen short intervals $J_\delta((1))=1$ and on composites $J_\delta\downarrow J$ as $\delta\downarrow0$. Monotone convergence gives Definition~\ref{def:interval_short_costs}.
\end{proof}

\subsection{An exterior weight with a prescribed value on five factors}\label{subsec:exterior_five_factors}

\begin{definition}[Single factor values]\label{def:interval_single_values}
In Section~\ref{subsec:exterior_five_factors} use $c=.0799$, $y$ of Definition~\ref{def:interval_exterior_coefficients} and $b_2:=13/4$. For $c\le u<y$ set $g_1(u)$ equal to $-3.15(y-u),2u-.92,0,2.5(y-u)$ on the successive intervals cut at $.14,.24,.26$. Set $g_1(u)=0$ for $u\ge y$.
\end{definition}

\begin{definition}[Coefficients on auxiliary factors]\label{def:interval_prescribed_coefficients}
For $|A|_1<y$ take $h(A)=b_2$ when $\#A\ge2$ and $h(\{u\})=-(g_1(u)+b_2(y-u-w(y-u)))/w(y-u)$. Choose $h(\varnothing)$ by Definition~\ref{def:interval_exterior_coefficients}. Take $h(A)=0$ for $|A|_1\ge y$.
\end{definition}

\begin{definition}[Weights of the marks]\label{def:interval_mark_weights}
For a single length $u$ put $f(\{u\})=.03$ on $[c,.12)$ and $.45(.41-u)/.23$ on $[.26,.41]$. For three lengths all at least $.12$ with sum at most $.46004$ put $f(A)=1/2$. Take $f=0$ elsewhere.
\end{definition}

\begin{lemma}[Values of the first coordinate]\label{lem:interval_prescribed_values}
In Definition~\ref{def:interval_list_values}, $g(\varnothing)=1$, $g(\{u\})=g_1(u)$ and $g(B)=(-1)^{\#B}b_2(y-|B|_1)_+$ for $\#B\ge2$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:interval_single_values}, $g_1(u)=O(y-u)$ for $u<y$ near $y$. Since $w(v)=v$ for $0\le v\le c$, the singleton coefficient in Definition~\ref{def:interval_prescribed_coefficients} is bounded. The coefficient of $h(\varnothing)$ in the normalizing condition is $w(y)>0$. All nonempty terms are bounded and integrable, so there is a unique choice. By Lemma~\ref{lem:interval_auxiliary_measure} with constant coefficient one,
\[
 \int w(v-|A|_1)\,\mathrm d\omega(A)=v\qquad(0\le v\le y).
\]
For $B=\{u\}$ with $u<y$ the integral over nonempty $A$ without the sign is therefore $b_2(y-u-w(y-u))$. The empty term gives the required value after negation. For larger $B$ with $|B|_1<y$ use the whole integral at $v=y-|B|_1$. For $|B|_1\ge y$ every term vanishes. Normalization gives the empty value.
\end{proof}

\begin{lemma}[Five low primes]\label{lem:interval_five_value}
On the five-prime row of Lemma~\ref{lem:central_signs} at either cutoff of Definitions~\ref{def:central_cutoffs} and~\ref{def:longer_central_cutoffs}, $Z=-1.6$ and $J=2.56$.
\end{lemma}
\begin{proof}
Every pair has sum below $a\le.42613$. The sum of four sizes is below $2a$, so each size exceeds $1-2a\ge.14774$. For any one size $u$ the four pairs containing it give $1+3u<4a$, whence $u<.235$. Any triple has sum below $3a/2$ by adding its three pair inequalities. Thus each pair exceeds $1-3a/2\ge.360805>y$. A triple has sum above $1-a>.46004$ by the complementary pair. Hence Definition~\ref{def:interval_mark_weights} gives no additional coordinates, and by Lemma~\ref{lem:interval_prescribed_values}
\[
 Z=1+\sum_{i=1}^5(2u_i-.92)=1+2-4.6=-1.6.
\]
Apply Definition~\ref{def:interval_list_values}.
\end{proof}

\begin{lemma}[Short costs on two ranges]\label{lem:interval_five_costs}
Under Definition~\ref{def:interval_restricted_pairs} one may use $C_l^*\le1.002522$ for $T_l+T_{E_k}\le.52938$ and $C_l^*\le1.012461$ for $T_l+T_{E_k}\le.5315$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:interval_short_costs} at the corresponding $a$ take $F_l=1$ on primes, $-24$ on the five-prime row with every pair low and zero elsewhere. This keeps precisely the two nonzero rows for $\Psi_-$ in Lemma~\ref{lem:central_signs}. Indeed each of the five sizes exceeds $1-2a>r_*$ by Lemma~\ref{lem:interval_five_value}. Thus on $[x+h_i,2x+h_i)$ $F_{l,x}$ with cutoff $x^c$ reproduces $\Psi_-$ exactly for sufficiently large $x$. Its boundaries are null, so it satisfies Definition~\ref{def:interval_short_tests} by Lemmas~\ref{lem:central_counts} and~\ref{lem:longer_central_counts} and inclusion of the modulus families.

Only the five-prime row contributes to the excess over one. By Lemmas~\ref{lem:interval_five_value}, \ref{lem:central_means} and~\ref{lem:longer_central_counts} this excess is at most
\[
 \frac{24^2 m_5}{2.56}\le \frac{(5a-2)^4}{30(1-2a)(a/2)^4\cdot2.56}.
\]
At the two cutoffs the right side equals
\[
 \begin{cases}
 60653917503906250/24053860032301059021 & (a=.41765),\\
 303505400503652343750/24357714698440066985707 & (a=.42613).
 \end{cases}
\]
The fractions are less than $.002522$ and $.012461$, respectively.
\end{proof}

\subsection{Dependence on the sum of the endpoints}\label{subsec:interval_variable_range}

\begin{definition}[Variable endpoint]\label{def:interval_variable_range}
In Section~\ref{subsec:interval_variable_range} take $.525\le t_0\le.54$ and $\mathcal Q^*(t_0-.000002)$ from Definition~\ref{def:interval_restricted_pairs}. For each $b_0$ in this family take enlargements of Definition~\ref{def:two_list_moduli} with $t_0-10^{-7}\le\theta\le t_0$. Denote their family by $\mathcal B(t_0)$.
\end{definition}

\begin{lemma}[Placement for variable endpoints]\label{lem:interval_variable_placement}
Each $b_*\in\mathcal B(t_0)$ admits the splits of Definition~\ref{def:prescribed_prime_divisors} whenever $.30+2\lambda+30\eta\le\gamma\le.5$.
\end{lemma}
\begin{proof}
Use the four lengths of Definition~\ref{def:two_list_capacities}. Put $D'=a_2$. Then $a_1\ge.300021$, $D'>.1$ and $a_1+a_3=.49999825-D'$. By Definition~\ref{def:interval_variable_range} the primes of length at least $.057$ have total at most $.3738$. Up to three such primes fit by the first placement of Lemma~\ref{lem:two_list_large}, since the third has length at most $.09345$. With four or more and $D'\le.12615$, the same lemma applies since $a_1+a_3\ge.37384825$. In detail, put the smallest into the third part if it fits and the next smallest into the second. Otherwise put the smallest into the second and all others into the first.

Suppose $D'>.12615$ and there are at least four such primes. Assign one occurrence per prime to the two lists. If one list has three such primes, its two smallest have total at most $2(.1869)/3=.1246$. Put them into the second part. The remaining total is at most $.3738-2(.057)=.2598$. Otherwise each list has two. If the larger prime of either list fits in the second part, place it there. The remaining total is at most $.1869+.09345$. If neither fits, the two smaller primes together have length below $.3738-2(.12615)=.1215$ and the two larger together have length at most $.30$. Thus the first two parts suffice.

For $\epsilon<y'<.057$ the sum of the two maxima in Definition~\ref{def:two_list_condition} is at most
\[
 \max(t_0-.000002,.52497,.49999+y').
\]
The first two alternatives are below $\theta$ and the third gives $A_1(y')+A_2(y')+2y'\le.49999$. The two failure inequalities in Lemma~\ref{lem:two_list_small} exclude all alternatives. Use the final placement there and Lemma~\ref{lem:two_list_split} for the three required differences.
\end{proof}

\begin{lemma}[One and two groups at a variable endpoint]\label{lem:interval_variable_groups}
On the family of Definition~\ref{def:interval_variable_range}, Lemma~\ref{lem:central_one_two} holds with endpoints $2t_0-.749993$ and $.30+4(t_0-.5)+.000030$.
\end{lemma}
\begin{proof}
For $b_*\in\mathcal B(t_0)$ we have $2\theta-.75+5\eta\le2t_0-.749995$. To obtain Definition~\ref{def:prescribed_modulus_split} use the two-part proof of Lemma~\ref{lem:interval_product_smooth} at the present $\theta$, with $t_0-.000002$ in place of $t$ in its failure estimate. The larger part has length above $.45999$. Apply Theorem~\ref{thm:prescribed_smooth_distribution}.

For two groups, the lower endpoint dominates $.30+2\lambda+30\eta$. Use Lemma~\ref{lem:interval_variable_placement} in Lemma~\ref{lem:prescribed_bilinear_range}. The exponents of $RQ^2$ and $Q$ in that proof are at most $2t_0-.30-4(t_0-.5)-.000027+o(1)<.651$ and $t_0-.30-4(t_0-.5)-.000027+o(1)<.126$. The four scale inequalities there only use the split differences and the lower endpoint. Hence the same conclusion holds on the enlarged family.

For transfer use $Y=x^{t_0}/b_0\ge x^{.0000019}$ and at most $540000000$ added primes in the proof of Lemma~\ref{lem:central_transfer}. The interval $[Y/2,Y]$ in Lemma~\ref{lem:two_list_enlargements} gives the required lower endpoint of $\theta$ for large $x$.
\end{proof}

\begin{definition}[Moving five-prime cutoff]\label{def:interval_variable_five}
For $.52497<t\le.5315$ put $t_0:=\max(t,.525)+.000002$, $a:=.30+4\max(t-.5,.025)+.00004$ and $r_*:=1-2a-.00002$. Use $b_*'=.215$ and the counts of Definitions~\ref{def:central_counts} and~\ref{def:central_triples}.
\end{definition}

\begin{lemma}[Moving three-factor estimate]\label{lem:interval_variable_cubic}
Theorem~\ref{thm:longer_central_smooth} holds on $\mathcal Q^*(t)$ at the cutoff of Definition~\ref{def:interval_variable_five}, with $w_*=.13920$.
\end{lemma}
\begin{proof}
Use $\mathcal B(t_0)$ with $.5250019\le\theta\le.531502$. For the conductor $f$ and $U=\theta-\nu$ of Definition~\ref{def:longer_central_conductor}, the small conductor bound of Lemma~\ref{lem:longer_central_small} is unchanged. For $\nu>.4998$ the target $\lambda-2U/3+.00005$ lies between $.033$ and $.064$, since it is $4\theta/3+2\nu/3-1+.00005$. In two parts with this target and its complement, the complement exceeds $.461$ and takes all large factors. The small-factor argument of Lemma~\ref{lem:longer_central_divisors} now uses the maxima in Lemma~\ref{lem:interval_variable_placement}. Thus the target is attained within $2\epsilon$.

In Definition~\ref{def:longer_central_split} the exponent $s'$ still lies between $\lambda-5U/3+.00005-2\epsilon$ and $\lambda-2U/3+.00005+2\epsilon$. The lower bound exceeds $.008$ since $\lambda-5U/3=\theta/3+5\nu/3-1$. In particular $s'>2\nu-1+.000049$. The upper bounds on $\lambda,\theta$ are smaller than in Lemma~\ref{lem:longer_central_margins}, so $5s'+w<\nu$ and $3s'+\nu+3U+2w<.9992$ as there. As $a\le.42604$, the frequency truncation in Lemma~\ref{lem:longer_central_large} still has $N_i\le x^{.42604+o(1)}$. The proof of that lemma applies, and transfer as in Lemma~\ref{lem:interval_variable_groups} gives the result since $t\le t_0-.000002$.
\end{proof}

\begin{lemma}[A variable cost for the short intervals]\label{lem:interval_variable_cost}
Under Definition~\ref{def:interval_restricted_pairs} one may use $C_l^*\le1+(5a-2)^4/(76.8(1-2a)(a/2)^4)$ for $t=T_l+T_{E_k}\le.5315$ in Definition~\ref{def:interval_variable_five}.
\end{lemma}
\begin{proof}
Take the prime and five-prime values in Lemma~\ref{lem:interval_five_costs}. Since $.40004\le a\le.42604$ and $r_*\ge.14790$, we have $3r_*>a$, $7r_*>1$ and $r_*>(3a-1)/2$. Lemma~\ref{lem:central_signs} applies. For the separation in Lemma~\ref{lem:central_separation}, $a+.538<1$ and $r_*>.10$. The bilinear endpoint in Lemma~\ref{lem:interval_variable_groups} is $a-.000002$. At a crossing we have $a+r_*<1-a$ with fixed slack. In the marked triple $2b_*'>a$ and the remaining free factor without a crossing has exponent at least $1-a-.215-o(1)>.358$, exceeding $2t_0-.749993$. The last case in Lemma~\ref{lem:central_counts} has residual exponent at most $(3a-1)/2+o(1)\le.13906+o(1)$. Apply Lemma~\ref{lem:interval_variable_cubic}. These estimates give Definition~\ref{def:interval_short_tests}.

For the five-prime mass, the ratio of the second to the third vertex product in Lemma~\ref{lem:central_means} is one at $a=.4$. Its logarithmic derivative is
\[
 \frac{2(5a-2)(3a-1)}{a(4a-1)(1-a)(1-2a)}\ge0.
\]
The third product $(1-2a)(a/2)^4$ is at most $5^{-5}$ by the arithmetic-geometric mean inequality. Hence the same volume bound gives $24m_5\le(5a-2)^4/(720(1-2a)(a/2)^4)$. The estimates of Lemma~\ref{lem:interval_five_value} use only $a\le.42613$ and every pair low. They give $J=2.56$ on this row. Multiplication by $24/2.56$ gives the excess in Definition~\ref{def:interval_short_costs}.
\end{proof}

\begin{theorem}[Comparison at each endpoint]\label{thm:interval_variable_comparison}
Under Definition~\ref{def:interval_restricted_pairs}, the upper bound for $H_k$ in Theorem~\ref{thm:interval_vector_bound} holds with the short cost of Lemma~\ref{lem:interval_variable_cost} at each eligible endpoint sum.
\end{theorem}
\begin{proof}
Use the coefficients and weights of Definitions~\ref{def:interval_prescribed_coefficients} and~\ref{def:interval_mark_weights}. For fixed $k$ the common exterior vector in Lemma~\ref{lem:interval_common_vector} is independent of the chosen short functions. For each chosen $l$ use the cutoff of Definition~\ref{def:interval_variable_five} with $t=T_l+T_{E_k}$. Lemma~\ref{lem:interval_variable_cost} applies separately to every such $l$. In Theorem~\ref{thm:interval_vector_bound} enlarge the corresponding diagonal entries to these upper bounds, retaining the costs of Definitions~\ref{def:interval_exterior_costs} and~\ref{def:interval_short_costs} on the exterior and unchosen short intervals.
\end{proof}

\subsection{A quadratic bound for the exterior costs}\label{subsec:interval_quadratic_bound}

\begin{definition}[Two levels]\label{def:interval_quadratic_variables}
In Section~\ref{subsec:interval_quadratic_bound} put $z=y_l$ for exterior $l$ and take $.304\le y\le z\le.35$. Use $c,b_2,g_1,h,f$ of Definitions~\ref{def:interval_single_values}--\ref{def:interval_mark_weights}. Put $r=(.35-y)/.046$, $s'=(.35-z)/.046$.
\end{definition}

\begin{definition}[Quadratic polynomial]\label{def:interval_quadratic_cost}
For Definition~\ref{def:interval_quadratic_variables} put $C(y,z):=4.025-.285r+.329s'+.198r^2-.184rs'+.260(s')^2$. View the cost in Definition~\ref{def:interval_exterior_costs} as a function $C^*(y,z)$.
\end{definition}

\begin{definition}[Mass of nonempty lists]\label{def:interval_nonempty_mass}
For $d>0$ let $M_{d,j}(t)$ be the $\omega$-mass of lists of $j$ lengths at least $d$ and sum at most $t$, using $d$ in place of $c$ in Definition~\ref{def:interval_auxiliary_lists}. Put $M_d=\sum_{j\ge1}M_{d,j}$ and $M=M_c$.
\end{definition}

\begin{lemma}[List densities]\label{lem:interval_list_densities}
For $t>d$ one has $tM_{d,j}'(t)=M_{d,j-1}(t-d)$ for $j\ge1$ and $tM_d'(t)=1+M_d(t-d)$.
\end{lemma}
\begin{proof}
Use the simplex of sum $t$ in Definition~\ref{def:interval_nonempty_mass}. Multiplying by the sum of the lengths cancels one denominator at a time. Symmetry gives $j$ equal integrals, so $1/j!$ becomes $1/(j-1)!$. The cancelled length is at least $d$ precisely when the remaining sum is at most $t-d$. This proves both identities, including the unit mass at the empty list. In particular $M_{d,1}(t)=\log(t/d)$ for $t\ge d$.
\end{proof}

\begin{definition}[Empty and single terms]\label{def:interval_quadratic_numerators}
For $q=y-u$ put $p_1(u):=g_1(u)+b_2(q_+-w(q))$ and
\[
 p_0:=1+\int_c^y g_1(u)\frac{\mathrm du}u+b_2(y\log(y/c)-2y+c+w(y)).
\]
\end{definition}

\begin{lemma}[Five integrals]\label{lem:interval_quadratic_terms}
With $d=.12$, $C^*(y,z)$ is the sum of the five terms below.
\end{lemma}
\begin{proof}
The five terms, with $q$ as in Definition~\ref{def:interval_quadratic_numerators}, are
\[
\begin{aligned}
 C_0&=p_0^2/w(z),& C_1&=\int_c^y\frac{p_1(u)^2}{w(z-u)}\frac{\mathrm du}u,\\
 C_2&=b_2^2\int_{2c}^y\frac{M(u-c)w(q)^2}{w(z-u)}\frac{\mathrm du}u,&
 C_3&=\int_c^{.41}\frac{f(\{u\})}{w(z-u/2)}\frac{\mathrm du}u,\\
 C_4&=\frac12\int_{3d}^{.46004}\frac{M_{d,2}(u-d)}{w(z-u/2)}\frac{\mathrm du}u.
\end{aligned}
\]
Here and below an endpoint quotient $0/0$ is zero. Split the first integral in Definition~\ref{def:interval_exterior_costs} by list sizes zero, one and at least two. Lemma~\ref{lem:interval_list_densities} gives the density $M(u-c)/u$ for the last part, so the transfer of Definition~\ref{def:interval_exterior_coefficients} gives $C_2$. The singleton coefficient of Definition~\ref{def:interval_prescribed_coefficients} gives $C_1$.

For $C_0$ use the identity $\int w(y-|A|_1)\,\mathrm d\omega(A)=y$ from Lemma~\ref{lem:interval_prescribed_values}. In the normalization of $h$, the part of size at least two is
\[
 b_2(y-w(y)-\int_c^y w(y-u)\,\mathrm du/u).
\]
The last integral cancels the corresponding singleton term. Since $\int_c^y(y-u)\,\mathrm du/u=y\log(y/c)-y+c$, this gives $h(\varnothing)w(y)=p_0$. Finally the additional coordinates of Definition~\ref{def:interval_mark_weights} give $C_3,C_4$ by Lemma~\ref{lem:interval_list_densities} for lists of sizes one and three.
\end{proof}

\begin{definition}[Integration mesh]\label{def:interval_integral_mesh}
Put $e=10^{-5}$, $m=c/e$, $n=.12/e$. Use indices $i$ at $ie$. In bounding $w',M,M_{.12,1},M_{.12,2}$ round lower values down and upper values up to multiples of $10^{-10}$ after each recurrence.
\end{definition}

\begin{lemma}[Rational bounds for the densities]\label{lem:interval_mesh_densities}
The recurrences below bound all five terms of Lemma~\ref{lem:interval_quadratic_terms} through their density factors.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:interval_integral_mesh}. By Definition~\ref{def:interval_smooth_length} the function $w'$ is one up to $c$, nonincreasing and satisfies $tw''(t)=-w'(t-c)$ above $c$ by the Dickman equation. Start $v_i^-=v_i^+=1$ for $0\le i\le m$. For $i>m$ use
\[
 v_i^-=\max(0,v_{i-1}^- -v_{i-1-m}^+/(i-1)),\qquad
 v_i^+=v_{i-1}^+ -v_{i-m}^-/i.
\]
The integrand $w'(t-c)/t$ is decreasing. Thus $v_i^-\le w'(ie)\le v_i^+$ by induction. Bound $w(ie)$ below by $W_i^-=e\sum_{j=1}^i v_j^-$ and above by $W_i^+=e\sum_{j=0}^{i-1}v_j^+$.

Start $M_i^+,A_i^+,B_i^+$ at zero through $m,n,2n$ respectively. Beyond these indices put
\[
 M_i^+=M_{i-1}^++\frac{1+M_{i-m}^+}{i-1},\qquad
 A_i^+=A_{i-1}^++\frac1{i-1},\qquad
 B_i^+=B_{i-1}^++\frac{A_{i-n}^+}{i-1}.
\]
The numerators in Lemma~\ref{lem:interval_list_densities} are increasing. Using their right endpoints and the left endpoint in the denominator gives upper bounds on $M,M_{.12,1},M_{.12,2}$ respectively.
\end{proof}

\begin{lemma}[Bound at the mesh points]\label{lem:interval_quadratic_nodes}
For $y,z\in.304+.002\{0,\ldots,23\}$ with $y\le z$ we have $C^*(y,z)\le C(y,z)-.00225$.
\end{lemma}
\begin{proof}
Use the bounds of Lemma~\ref{lem:interval_mesh_densities}. For $C_0$ in Lemma~\ref{lem:interval_quadratic_terms} integrate the three nonzero pieces of $g_1(u)/u$. Their sum is
\[
 -3.15(y\log(.14/c)-.14+c)+.2-.92\log(.24/.14)
 +2.5(y\log(y/.26)-y+.26).
\]
For $a'\ge1$, $v=(a'-1)/(a'+1)$, bound $\log a'$ by $2\sum_{j=0}^{44}v^{2j+1}/(2j+1)$ below and add $2v^{91}/(91(1-v^2))$ above by the geometric series. Use upper bounds for positive log terms and lower bounds for negative ones. This bounds $p_0$ from above with $W_{y/e}^+$ in place of $w(y)$. For positivity note that
\[
 y\log(y/c)-2y+c+w(y)=\int_c^y\frac{y-u}{u}\,\mathrm du-(y-w(y))\ge0,
\]
by counting each nonempty list of total mass $y-w(y)$ at least once, marking a single length and integrating the remaining list as in Lemma~\ref{lem:interval_prescribed_values}. The negative terms from $g_1$ have absolute sum at most $.852\log(.14/c)+.64\log(.24/.14)<.83$. Divide the squared upper bound by $W_{z/e}^-$.

For the other four terms sum on cells $[u,u+e]$ in their respective ranges. Use $1/u$ at the left endpoint. In $C_1$ bound $g_1$ by its two one-sided endpoint values and $q-w(q)$ by
\[
 [\max(0,q-e-W^+_{q/e-1}),q-W^-_{q/e}].
\]
Square the larger absolute endpoint for $p_1$. Divide by $W^-_{(z-u)/e-1}$. For $u\ge.26$ and $q\le c$ use $6.25q^2/W^-_{(z-u)/e}$ instead. Indeed for $a'\ge0$, $w(q)^2/w(q+a')$ increases with $q>0$ by positivity and concavity of $w$ there. Thus in $C_2$ use $(W^+_{q/e})^2/W^-_{(z-u)/e}$ and $M^+_{(u-c)/e+1}$. For $C_3,C_4$ use $W^-_{\lfloor(z-(u+e)/2)/e\rfloor}$, the right limit of $f$ at $u$ for $C_3$ and $B^+_{(u-.12)/e+1}$ for $C_4$.

Multiply each cell bound by $e$ and round up to a multiple of $10^{-14}$. Round the bound for $C_0$ up to the same unit. Subtract their sum from the polynomial of Definition~\ref{def:interval_quadratic_cost} rounded down to the same unit. Taking the minimum over $z\ge y$ and rounding down in units of $10^{-6}$ gives, in increasing order of $y$,
\[
\begin{array}{rrrrrrrr}
3182&3714&3258&2947&2909&3003&3306&3805\\
4394&5118&5936&6791&6484&5799&5126&4486\\
3899&3382&2952&2619&2390&2266&2251&2344.
\end{array}
\]
This proves the bound at all $300$ points.
\end{proof}

\begin{lemma}[Interpolation on the mesh]\label{lem:interval_quadratic_interpolation}
On each mesh triangle $C^*(y,z)$ exceeds its affine interpolant by at most $.00071$.
\end{lemma}
\begin{proof}
Divide the squares of side $a'=.002$ along the diagonals parallel to $y=z$. Regard a point as the mean of the three vertices with its barycentric weights. Each level has variance at most $(a')^2/4$. By Lemma~\ref{lem:interval_mesh_densities}, $-1/c\le w''\le0$ on the positive axis away from $c$, and $w'$ is continuous there. Thus the value of $w$ at a nonnegative mean is at most the mean of the values plus $(a')^2/(8c)$ by convexity after adding $t^2/(2c)$.

In Lemma~\ref{lem:interval_quadratic_terms} extend the integrands of $C_1,C_2$ by zero for $u\ge y$. Use $p^2/b'=\sup_{t\in\mathbb R}(2tp-t^2b')$ for $b'>0$. When $p\ge0$ one may restrict to $t\ge0$. For $C_0$ the numerator before squaring is positive by Lemma~\ref{lem:interval_quadratic_nodes}, whose positivity argument holds on the entire interval. It is convex since the integral of $g_1$ with measure $\mathrm du/u$ has second derivative $2.5/y$ and $1/y+w''(y)\ge0$. The denominator is positive and concave. Thus $C_0$ is convex. The two marked integrals $C_3,C_4$ are convex by the same formula with constant numerator.

For $C_1$ with $u<.26$ the denominator is positive and concave. The numerator before squaring is convex in $y$. Only a negative maximizing $t$ requires an error term. Its absolute value is at most $10$ since on $[.14,.24)$ the negative part is at most $.64$ and $w(z-u)\ge.064$. For $u<.14$ use $.852/w(.164)<10$, from Lemma~\ref{lem:interval_mesh_densities}. Thus $2tp_1$ at the mean exceeds the corresponding mean by at most $10b_2(a')^2/(4c)$. For $u\ge.26$ the numerator before squaring is convex and nonnegative. For $C_2$ the maximizing parameter for $w(q)^2/w(z-u)$ is between zero and one, so the error is at most $(a')^2/(4c)$ where $q\ge0$ throughout the triangle.

If $y-u$ changes sign, or $z-u$ changes sign with $y-u$ positive somewhere, every positive $q$ is below $c$. In this case $u>.26$. When $z-u$ stays positive, $w(q)=q_+$ is convex on the triangle. If $z-u$ also crosses zero, the common quotient of the positive parts is
\[
 \frac{(y-u)_+^2}{(z-u)_+}=\sup_{0\le t\le1}(2t(y-u)-t^2(z-u)).
\]
Indeed $y\le z$, and a nonpositive denominator on the left gives zero on both sides. This proves convexity at these boundaries, with the factor $6.25$ for $C_1$.

Finally $M(t)\le t/c-1$ for $t\ge c$ by integrating Lemma~\ref{lem:interval_list_densities} successively on intervals of length $c$. Hence $\int_{2c}^{.35}M(u-c)\,\mathrm du/u\le.35/c-1-\log(.35/c)$ using $M(u-c)\le u/c-1$. The total error is at most
\[
 \frac{(a')^2}{4c}\{10b_2\log(.24/c)+b_2^2(.35/c-1-\log(.35/c))\}<.00071.
\]
\end{proof}

\begin{theorem}[Quadratic exterior bound]\label{thm:interval_quadratic_cost}
In Theorem~\ref{thm:interval_variable_comparison} one may take $C_{kl}=C(y,y_l)$ for the exterior entries with $.304\le y\le y_l\le.35$.
\end{theorem}
\begin{proof}
In Definition~\ref{def:interval_quadratic_variables} both $r,s'$ lie in $[0,1]$ and change by at most $1/23$ on each mesh triangle. Thus both variances and the absolute covariance are bounded by $1/(4\cdot23^2)$. The affine interpolant of $C$ differs from $C$ by at most $(.198+.184+.260)/(4\cdot23^2)<.000304$. Combine Lemmas~\ref{lem:interval_quadratic_nodes} and~\ref{lem:interval_quadratic_interpolation} to obtain $C^*\le C-.00225+.00071+.000304<C$. Since $C>1$, Theorem~\ref{thm:interval_vector_bound} permits this enlargement.
\end{proof}

\subsection{Short tests from minimal high subsets}\label{subsec:interval_high_subsets}

\begin{definition}[Cutoffs for the short tests]\label{def:interval_high_cutoffs}
In Section~\ref{subsec:interval_high_subsets} take $0\le j\le34$ integral, $t_0=.5315+.00025j$, $a=.42603+.001j$, $\sigma=1-2a$ and $\beta=.2609-.0015j$. Use Definition~\ref{def:interval_variable_range} with these endpoints.
\end{definition}

\begin{definition}[Unbalanced lists]\label{def:interval_high_lists}
Use sizes $u_i$ of Definition~\ref{def:interval_product_sizes} with $c=.0799$. For a subset $S$ put $u(S)=\sum_{i\in S}u_i$ and $v_S=1-u(S)$. Require $u_i\ge\sigma$ and every subset low or high as in Definition~\ref{def:central_cutoffs} at the new $a$.
\end{definition}

\begin{definition}[Minimal high subsets]\label{def:interval_minimal_subsets}
Denote by $\mathcal K$ the high subsets $S$ of Definition~\ref{def:interval_high_lists} with $\#S\ge2$, all proper subsets low and $\min_{i\in S}u_i<\beta$. Let $r$ be a bounded step function with finitely many intervals and $r(u)=0$ for $u<\beta$.
\end{definition}

\begin{definition}[Pair contribution]\label{def:interval_pair_term}
For $S\in\mathcal K$ of size two with lengths $u\le v$ put $k(S):=\mathbf1_{u<v_S<v}(2-r(v)-r(v_S))$. For larger $S$ put $I(S):=\{i\in S:u_i<\beta,\ u_i<u(S)-u_i<v_S\}$.
\end{definition}

\begin{definition}[Larger subsets]\label{def:interval_larger_term}
For $S\in\mathcal K$ of cardinality $b'\ge3$ put
\[
 k(S):=1+(-1)^{b'}-r(v_S)-(-1)^{b'}\sum_{i\in S}r(u_i)-\sum_{i\in I(S)}(2-r(v_S)-r(u(S)-u_i)).
\]
\end{definition}

\begin{definition}[Short test]\label{def:interval_high_test}
On the lists of Definition~\ref{def:interval_high_lists} put $F:=\sum_{u(S)<a}(-1)^{\#S}(1-\sum_{i\in S}r(u_i))+\sum_{S\in\mathcal K}k(S)$, with Definitions~\ref{def:interval_minimal_subsets}--\ref{def:interval_larger_term}. Use zero elsewhere.
\end{definition}

\begin{lemma}[Slack in the bilinear range]\label{lem:interval_high_slack}
At the cutoffs of Definition~\ref{def:interval_high_cutoffs}, Lemma~\ref{lem:interval_variable_groups} holds with the second endpoint reduced to $a-.000001$.
\end{lemma}
\begin{proof}
Use the four lengths of Definition~\ref{def:two_list_capacities} for $\gamma\ge a-.000001$. Since $a=.30+4(t_0-.5)+30\eta$, the first length remains at least $.300020$. The proof of Lemma~\ref{lem:interval_variable_placement} only needs it to exceed $.30$. The two bounds on $RQ^2,Q$ in Lemma~\ref{lem:interval_variable_groups} still hold with $.000026$ in place of $.000027$. In the last two exponent tests of Lemma~\ref{lem:prescribed_bilinear_range} the new upper bounds are
\[
 -.1+(-58+12+3.4)\eta,\qquad (-145+30+15.2)\eta.
\]
Both are below $-\eta/10$. The first two tests and the transfer are unchanged.
\end{proof}

\begin{lemma}[Boundary terms]\label{lem:interval_high_boundaries}
In Definition~\ref{def:interval_high_test} repeated large primes and sufficiently thin boundary strips have arbitrary logarithmic saving for Definition~\ref{def:interval_shifted_classes}.
\end{lemma}
\begin{proof}
Set $\xi=(\log x)^{-D}$ and restrict to $m\in[x/2,3x]$. Here a large prime is at least $x^{.079}$ and the strips are of width $O(\xi)$ in the natural logarithms of the products in a defining equality. For $m$ in one of the shifted classes modulo $b_0$ one has
\[
 b_0\mid W_0\prod_{a'\ne i}(m-h_i+h_{a'}).
\]
Indeed each prime outside $W_0$ selects one of the differences of Lemma~\ref{lem:two_list_entries}. Thus the sum of any fixed divisor weights over all such $b_0$ at $m$ is bounded by $\tau(W_0)^C\prod_{a'\ne i}\tau(m-h_i+h_{a'})^C$. We have $\tau(W_0)\ll\log x$. For the means use $\sum_{b_0\le x}\tau(b_0)^C/\varphi(b_0)\ll(\log x)^{O_C(1)}$. By H\"older and the ordinary divisor moments in Lemma~\ref{lem:divisor_moment_bounds}, even with a further factor $\tau(m)^C(\log x)^C$ the total on a set of size $E$ is at most $O((xE)^{1/2}(\log x)^{O_C(1)})$. The exponent here is independent of $D$.

An integer with a repeated large prime belongs to a set of size $O(x^{1-.079})$ by summing multiples of squares. A nonconstant boundary involves a bounded number of disjoint integer factors of product $m$. It restricts a fixed linear combination of their logarithms to an interval of length $O(\xi)$. For ordered prime factors, fix all but one with nonzero coefficient. After subdivision into dyadic intervals its length is at least a constant times $x^{.079}$, so the count is at most $O(\xi)$ times the product of the scales per box. The same argument applies with a nontrivial rough cofactor, of size at least $x^{.079}$, and with that cofactor equal to one by omitting it. Identically constant tests are imposed directly. Total endpoints cost $O(1+\xi x)$. Summation of the dyadic ranges costs a fixed logarithmic power. These bounds precede subdivision into the finer boxes. Increasing $D$ gives the required saving.
\end{proof}

\begin{lemma}[Removal of the balanced products]\label{lem:interval_high_remove}
Modulo $\mathcal E_i(\mathcal Q^*(t_0-.000002))$ the test of Definition~\ref{def:interval_high_test} may omit the condition that every subset is low or high.
\end{lemma}
\begin{proof}
Retain the individual tests on $S$ and on its proper subsets in Definition~\ref{def:interval_minimal_subsets}. Work on $[x+h_i,2x+h_i)$. Any difference has at most twelve prime factors, since $13\sigma>1$. Subdivide the ordered prime variables into boxes of relative width $O(\xi)$ as in Lemma~\ref{lem:interval_high_boundaries}. Away from its strips all decisions are constant. In a box with a balanced subset fix one witness. Both groups have scale exponent at least $a-o(1)$, and both have property $S$ by Lemmas~\ref{lem:divisor_discrepancy_prime_intervals} and~\ref{lem:divisor_discrepancy_convolution}. The smaller group satisfies Lemma~\ref{lem:interval_high_slack}. As in Lemma~\ref{lem:central_separation}, scales comparable to $\sqrt x$ can use that scale with adjusted support constants. Take the logarithmic saving on each box large enough to sum over the boxes. The boundary errors have arbitrary saving by the preceding lemma.
\end{proof}

\begin{lemma}[Expansion at the varying roughness threshold]\label{lem:interval_high_expansion}
Each summand after Lemma~\ref{lem:interval_high_remove} reduces to prime marks, parts of exponent at most $\sigma+o(1)$ and one smooth factor.
\end{lemma}
\begin{proof}
Use ordered slots for the primes of $S$ and divide by $(\#S)!$, with $0!=1$. In the low sum of Definition~\ref{def:interval_high_test} all tests now depend only on the marks and the total product. For the second sum this follows from Definitions~\ref{def:interval_pair_term} and~\ref{def:interval_larger_term}, since $v_S$ is the size of the entire remaining factor. Hence the unmarked integer is subject only to the roughness bound and the resulting cuts on its total size. We may allow repeated primes by Lemma~\ref{lem:interval_high_boundaries}.

Partition $m$ into intervals $[M_0,(1+\xi)M_0)$ and use $M_0^\sigma$ for the prime threshold in each. For the original rough integers any change requires a prime with $|\log p-\sigma\log m|=O(\xi)$. This is one strip for the union of the intervals and has the required bound by Lemma~\ref{lem:interval_high_boundaries}. To avoid errors at the new internal interval endpoints, localize the individual convolution variables to relative width $O(\xi^2)$ after fixing $M_0$. The union of the resulting endpoint strips contains $O(\xi x+1/\xi)$ integers.

Apply the expansion of Lemma~\ref{lem:auxiliary_factorizations_rough_factor_expansion} to the single unmarked integer with the fixed threshold on its interval. The proof applies since $.079<\sigma\le.14794$. In detail, the exponential of the prime-power labels has absolute convolution coefficients bounded by one. A discarded power gives an integer divisor $p^j$ with $j\ge2$ and $p^j\ge x^{.079}$. The number of such integers is $O(x^{1-.079/2}\log x)$ by summing $3x/p^j$ on dyadic scales and counting $O(\sqrt Y\log x)$ powers at $Y$. Apply the divisor-moment argument of Lemma~\ref{lem:interval_high_boundaries}. The closed blocks in the expansion still have exponents at most $.04<\sigma$, and only one final part can have exponent below $.02$. All separated labels, closed blocks and smooth factors of exponent at least $.019$ have property $S$ by the same proof. The absolute divisor bounds there hold before separating boxes, including the factorial multipliers.

In these products the unmarked integer cannot equal one. Otherwise the low sum would require the entire list low. In the second sum two nonempty complementary proper subsets of $S$ would both be low, impossible since $2a<1$. Thus before expansion require the unmarked integer to be at least $M_0^\sigma$. Keep this product cut through the expansion. Its boundary lies in $|\log d-\sigma\log m|=O(\xi)$ for the unmarked product $d$, also when the fine boxes cross the cutoff. Lemma~\ref{lem:interval_high_boundaries} applies to these original marks and the unmarked product by the absolute divisor majorant. This proves the reduction.
\end{proof}

\begin{theorem}[Distribution of the short tests]\label{thm:interval_high_distribution}
The test of Definition~\ref{def:interval_high_test} satisfies Definition~\ref{def:interval_short_tests} if $T_l+T_{E_k}\le t_0-.000002$.
\end{theorem}
\begin{proof}
For a prime the empty subset gives one and $\mathcal K$ is empty. There are boundedly many factors. The cuts on each simplex have null boundaries, with any constant tests fixed. The cutoff $p\ge x^c$ is automatic for $u_i\ge\sigma\ge.07994>c$. It remains to verify the discrepancy estimate.

Use Lemmas~\ref{lem:interval_high_remove} and~\ref{lem:interval_high_expansion}. For the low sum begin with all marked primes. For $S\in\mathcal K$ first set aside the smallest marked prime, of exponent less than $\beta+o(1)$, and begin with the remaining ones. In each case the initial size is below $a$. Multiply successively by the small parts of the expansion. At a first crossing of $a$ the size is between $a-o(1)$ and $a+\sigma+o(1)=1-a+o(1)$. Both groups have exponent at least $a-o(1)$, so each contains a factor of exponent at least $.019$ with property $S$, since at most one final small part occurs. Lemma~\ref{lem:interval_high_slack} applies by convolution.

Without a crossing the remaining smooth factor has exponent at least
\[
 1-a-\beta-o(1)=2t_0-.74993-o(1)>2t_0-.749993.
\]
Use Lemma~\ref{lem:interval_variable_groups}. In both cases the savings absorb the logarithmic number of terms. This proves the estimate on the full family of Definition~\ref{def:interval_variable_range}, hence on the required subfamily.
\end{proof}

\subsection{A lower bound on the intermediate principal forms}\label{subsec:interval_signed_lower}

\begin{definition}[High pairs]\label{def:interval_high_pairs}
For Definition~\ref{def:interval_high_lists} with $n$ lengths, join two positions when their pair is high. Call $y$ a center if its position is joined to every other position. Put $R_S:=\sum_{i\in S}r(u_i)$ and $U_1:=\sum_{u(S)<a}(-1)^{\#S}(1-R_S)$.
\end{definition}

\begin{lemma}[High singleton]\label{lem:interval_small_lists}
With a high singleton, $F$ is one on primes, $r(u)$ on two factors of smaller length $u$, and zero on three or more factors.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:interval_high_test}. A high singleton leaves total below $a$. The low subsets are all subsets of the remaining positions and $\mathcal K$ is empty. Alternating summation of the constant term gives one just for the empty remainder. Each linear term survives just for a remainder of one position.
\end{proof}

\begin{lemma}[Three low singletons]\label{lem:interval_three_low}
On three low singletons, $F=\mathbf1_{\min u_i\ge\beta}(-2+\sum_i r(u_i))$.
\end{lemma}
\begin{proof}
With three low singletons every pair is high. For the ordered lengths $u<v<y$ only the pair $\{u,y\}$ can contribute under Definition~\ref{def:interval_pair_term}. When $u<\beta$ it adds $2-r(y)-r(v)$, cancelling $U_1=-2+r(u)+r(v)+r(y)$. Equalities between distinct disjoint nonempty products do not occur for squarefree integers and are null for the density. All list identities below are understood off these equalities.
\end{proof}

\begin{lemma}[Cancellation at a center]\label{lem:interval_center}
With all singletons low and $n\ge4$, any nonzero pair contribution requires a center. At a center $y$ with remaining set $S$ we have $F=0$ if $\min_{i\in S}u_i<\beta$.
\end{lemma}
\begin{proof}
In a contributing pair $u<y$ we have $u<\beta$ and $1-u-y<y$. Thus $y>(1-\beta)/2>a-\sigma$ throughout Definition~\ref{def:interval_high_cutoffs}, by checking $j=0,34$. Every other length is at least $\sigma$, so its sum with $y$ exceeds $a$ and is high by the list condition.

At a center each proper subset of $S$ is low by complementation, and $S$ itself is high. Each member of $S$ is smaller than $y$ by comparing its sum with a second member to the corresponding high pair. The only minimal high subsets are the pairs with $y$ and $S$. With $b'=\#S$, Definition~\ref{def:interval_high_pairs} gives
\[
 U_1=-1+r(y)-(-1)^{b'}(1-R_S).
\]
If $S\in\mathcal K$, the first terms of Definition~\ref{def:interval_larger_term} cancel this expression. For each $i\in S$ the pair $\{u_i,y\}$ has complementary size $u(S)-u_i$, so the remaining terms cancel the pair contributions exactly.
\end{proof}

\begin{lemma}[Four low singletons]\label{lem:interval_four_low}
For four low singletons $F$ vanishes except possibly at a center $y$ with all three other lengths at least $\beta$. There it equals $r(y)-R_S$.
\end{lemma}
\begin{proof}
In each of the three complementary pairs of edges exactly one is high. The three high edges intersect pairwise, hence form a star or a triangle. In a star use Lemma~\ref{lem:interval_center}, noting that when the remaining $S$ is omitted from $\mathcal K$ no pair contributes either. For a triangle the fourth length $u$ is less than $(3a-1)/2$ by adding its three opposite high edges. This is at most $.190045<\beta$, and $U_1=-2r(u)=0$ from the three low pairs containing $u$. No triple has every pair low and there is no center.
\end{proof}

\begin{definition}[Signed test]\label{def:interval_signed_parameters}
In the rest of Section~\ref{subsec:interval_signed_lower} take $j=18$ and $r=0$ in Definition~\ref{def:interval_high_test}. Thus $a=.44403$, $\sigma=.11194$, $\beta=.2339$. Set $d:=7a-3=.10821$ and $D':=5a-2=.22015$.
\end{definition}

\begin{lemma}[Five low singletons in the signed test]\label{lem:interval_signed_five}
For five low singletons $F\in[-24,0]$ with no high pair and $F\in[-14,0]$ with one high pair. In all other cases $F=0$.
\end{lemma}
\begin{proof}
Two high pairs must meet since $2(1-a)>1$. When two share the length $y$, adding their inequalities gives $y>1-2a+2\sigma=3\sigma$ since the remaining two lengths have sum at least $2\sigma$. Thus $y$ is a center as $4\sigma>a$. Among the four remaining lengths any three are low, so at least one is less than $a/3<\beta$. Use Lemma~\ref{lem:interval_center}.

Without a high pair all triples are high, $U_1=6$, and only triples can be minimal high. For a distinguished length $u<\beta$ split the other four into two pairs. The smaller pair and $u$ contribute $-2$ in Definition~\ref{def:interval_larger_term} precisely when both pair sums exceed $u$. For the smallest length all three splittings contribute, since this length is at most $.2<\beta$. At most $5\cdot3$ contribute in all. This proves the first interval.

With one high pair we have $U_1=4$ since there are nine low pairs and one low triple. The minimal high triples consist of one endpoint and two others. The high pair contributes zero by Lemma~\ref{lem:interval_center}. Each length outside it gives at most two splittings, since the two endpoints must be separated. Each endpoint exceeds $2\sigma$, as the other is below $a-\sigma$ and their sum exceeds $1-a$. The three remaining lengths sum to less than $a$, so the smallest is below $a/3<\beta$ and both its separated splittings contribute. At most one endpoint is below $\beta$, since $2\beta<1-a$. Even counting three splittings for it, there are at most $3\cdot2+3=9$. This gives the second interval.
\end{proof}

\begin{lemma}[Larger signed lists]\label{lem:interval_signed_large}
With all singletons low in Definition~\ref{def:interval_signed_parameters} one has $F=-30$ for six factors and $F=-90$ for seven. There are at most seven factors.
\end{lemma}
\begin{proof}
Any four lengths have sum at least $4\sigma>a$, hence are high. Two disjoint sets of four are impossible. With seven lengths every triple is low by complementation and each length is below $a-2\sigma<\beta$. Thus $U_1=1-7+21-35=-20$. All $35$ quadruples are minimal high. For each distinguished length there are ten splittings of the other six into two triples. Both exceed the distinguished length since $3\sigma>\beta$. Exactly the smaller triple gives a subtraction in Definition~\ref{def:interval_larger_term}, so $F=-20+70-2\cdot70=-90$.

With six lengths every pair is low. Let $y$ be the largest length. If a low triple contained $y$, then $y<a-2\sigma<2\sigma$. Exchanging one member of a triple would change its sum by less than $\sigma$, so could not change its status. This contradicts opposite statuses for complementary triples. Thus the ten triples containing $y$ are high and the other ten are low. In particular $U_1=1-6+15-10=0$. Summing the ten low inequalities gives $y>1-5a/3>\beta$. Each other length is below $a-2\sigma<\beta$.

The minimal high sets are the ten triples containing $y$ and the five quadruples avoiding it. Choose a distinguished length other than $y$ and a second one to pair with $y$. Compare this pair with the three remaining lengths. Both sums exceed the distinguished length. Exactly the smaller side gives one subtraction, and these are all subtractions. Thus $F=2\cdot5-2\cdot5\cdot4=-30$.
\end{proof}

\begin{definition}[Signed losses]\label{def:interval_signed_losses}
For $n\ge2$ put $E_n:=\int_{\#U'=n}(-F)\,\mathrm d\mu$ for Definition~\ref{def:interval_signed_parameters}, with $\mu$ as in Definition~\ref{def:interval_product_sizes}. Split $E_5$ into $E_{50},E_{51}$ according to zero or one high pair, using Lemma~\ref{lem:interval_signed_five}.
\end{definition}

\begin{lemma}[Third and fifth losses]\label{lem:interval_signed_first_losses}
We have $E_3<.316600$, $E_{50}<.011996$ and $E_{51}<.005326$.
\end{lemma}
\begin{proof}
Use labelled sizes and divide by $n!$ in Definition~\ref{def:interval_signed_losses}. By Lemma~\ref{lem:interval_three_low}, on three low singletons the loss is two when all three lengths exceed $\beta$ and zero otherwise, up to null sets. In two coordinates the hexagon $\beta\le u_i\le a$ has area
\[
 ((1-3\beta)^2-3(1-a-2\beta)^2)/2
\]
by cutting off three disjoint corners. Its vertices are permutations of $(\beta,1-a-\beta,a)$. Join them to $(1/3,1/3,1/3)$. The reciprocal of the product is convex by logarithmic convexity, so its mean on each triangle is at most the mean at its three vertices by barycentric integration. Hence
\[
 E_3\le\frac{((1-3\beta)^2-3(1-a-2\beta)^2)(2+27a\beta(1-a-\beta))}{18a\beta(1-a-\beta)}<.316600.
\]

With no high pair the volume and vertex argument of Lemma~\ref{lem:central_means} still gives volume at most $(D')^4/144$. The logarithmic derivative in Lemma~\ref{lem:interval_variable_cost} remains nonnegative through $.44403$. Thus the least vertex product is $\sigma(a/2)^4$. By Lemma~\ref{lem:interval_signed_five},
\[
 E_{50}\le\frac{(D')^4}{720\sigma(a/2)^4}<.011996.
\]

For one high pair write its lengths as $2\sigma+Y,2\sigma+Z$ and the others as $\sigma+t_i$. Set $T=\sum t_i$. The three latter lengths form a low triple, so $T<d$. Also $Y+Z=2d-T$ and $Y,Z\le d-\max t_i$ by the low pairs. At fixed $t_i$ the interval of $Y$ has length at most $(T-2\max t_i)_+$. Substituting $v_i=T/2-t_i$ gives an upper bound for the volume at a fixed pair of labels of
\[
 4\int_{v_i\ge0,\,\sum v_i\le d/2}\min v_i\,\mathrm d\mathbf v
 =4\int_0^{d/6}\frac{(d/2-3z)^3}{6}\,\mathrm dz=\frac{d^4}{288}.
\]
Both $Y,Z$ are positive by the endpoint bound in Lemma~\ref{lem:interval_signed_five} and their sum exceeds $d$. There are ten choices of labels. Thus
\[
 E_{51}\le\frac{14d^4}{12\cdot288\sigma^3\cdot2\sigma(2\sigma+d)}<.005326.
\]
\end{proof}

\begin{lemma}[Last two losses]\label{lem:interval_signed_last_losses}
We have $E_6<.015034$ and $E_7<.000274$.
\end{lemma}
\begin{proof}
For six lengths take the five other than the largest in Lemma~\ref{lem:interval_signed_large}. For seven take any fixed six. After subtracting $\sigma$ from each of these $m=5,6$ lengths, the largest three have sum below $a-3\sigma=d$. Order these excesses decreasingly and use successive differences, with the last measured from zero. The resulting variables are nonnegative with coefficients $1,2,3,\ldots,3$ in the sum of the largest three. The transformation has determinant one in absolute value. Including the $m!$ orders gives volume at most $d^m/(6\cdot3^{m-3})$.

In the first case the largest length is above $1-5a/3$. In the second the sum of all seven excesses is $1-7\sigma=2d$, so the product of the lengths is at least $\sigma^6(\sigma+2d)$ by expansion. There are six choices for the largest in the first case. Applying Lemma~\ref{lem:interval_signed_large} gives
\[
 E_6\le\frac{30d^5}{120\cdot54\sigma^5(1-5a/3)}<.015034,\qquad
 E_7\le\frac{90d^6}{5040\cdot162\sigma^6(\sigma+2d)}<.000274.
\]
\end{proof}

\begin{theorem}[Lower bound on an intermediate form]\label{thm:interval_signed_lower}
Under Definition~\ref{def:interval_restricted_pairs}, $2T_{E_k}\le.535998$ implies $H_k\ge .65\operatorname{diag}(d_l)$.
\end{theorem}
\begin{proof}
Use Definition~\ref{def:interval_signed_parameters}. On primes $F=1$. On composites $F\le0$ by Lemmas~\ref{lem:interval_small_lists}, \ref{lem:interval_three_low}, \ref{lem:interval_four_low}, \ref{lem:interval_signed_five} and~\ref{lem:interval_signed_large}, including zero outside the specified support. For two low singletons the total would be below $2a<1$, so $E_2=0$. Also $E_4=0$. By Lemmas~\ref{lem:interval_signed_first_losses} and~\ref{lem:interval_signed_last_losses},
\[
 \int F\,\mathrm d\mu>1-(316600+11996+5326+15034+274)10^{-6}=.650770.
\]
Every endpoint sum in the form is at most $.535998$. The proof of Theorem~\ref{thm:interval_high_distribution} therefore gives the required discrepancy estimate for every pair, regardless of which side its intervals occupy. Apply the retained expansion and mean calculation of Lemma~\ref{lem:central_entries} with cutoff $c$ and multiplier $\int F\,\mathrm d\mu$. Bounding the prime indicator below by this test in each square and passing to the subsequence of Theorem~\ref{thm:two_list_matrix} proves the result.
\end{proof}

\subsection{Costs for the minimal high subsets}\label{subsec:interval_subset_costs}

\begin{definition}[Four values of the test]\label{def:interval_four_values}
In Section~\ref{subsec:interval_subset_costs} use Definitions~\ref{def:interval_high_cutoffs}--\ref{def:interval_high_test}. Above $\beta$ take $r$ constant with successive values $r_1,r_2,r_3,r_4\in[0,1]$ on the intervals cut by $.24,.26,.30$, intersected with $[\beta,1]$. Use right limits at the cuts.
\end{definition}

\begin{definition}[Contributions to a short cost]\label{def:interval_cost_parts}
Use $J$ of Definition~\ref{def:interval_list_values} with Definitions~\ref{def:interval_single_values}--\ref{def:interval_mark_weights}, $.30455\le y\le.35$. Put $Q_n:=\int_{\#U'=n}F^2/J\,\mathrm d\mu$ for $n\ge2$. Use $Q_{50}$ for the part of $Q_5$ with all pairs low and $Q_*$ for all other contributions with $n\ge5$.
\end{definition}

\begin{definition}[Single intervals]\label{def:interval_single_cells}
Cut $[\beta,a]$ at multiples of $.001$ and at $.30455$. On $I=[l,h)$ put $b_I=r(l)$, $m_I=\mathbf1_{l\ge.26}(.45/.23)(.41-h)_+$ and $g_I=2l-.92,0,2.5(.30455-h)_+$ according as $l<.24$, $.24\le l<.26$ or $l\ge.26$.
\end{definition}

\begin{definition}[Cell denominator]\label{def:interval_cell_lower}
For a tuple $\mathcal I=(I_i)$ of Definition~\ref{def:interval_single_cells} set $W(\mathcal I)=(1+\sum_i g_{I_i})^2+\sum_i m_{I_i}$. Put $e(\mathcal I)=\prod_I(\#\{i:I_i=I\})!$.
\end{definition}

\begin{lemma}[Two and three lengths]\label{lem:interval_two_three_cells}
The sums in the proof bound $Q_2,Q_3$ of Definition~\ref{def:interval_cost_parts} from above.
\end{lemma}
\begin{proof}
With two lengths the shorter $u$ is low. By Lemma~\ref{lem:interval_small_lists} only $u\ge\beta$ contributes. The other length exceeds $1-a>.53$, so only the shorter one affects $Z$ in Definition~\ref{def:interval_list_values}. With three lengths a high singleton gives zero. Otherwise by Lemma~\ref{lem:interval_three_low} all three must be in $[\beta,a]$ for a nonzero contribution. Every pair is high. At most one length is below $.24$ since $.48+a<1$. Thus $1+\sum_i g_{I_i}>0$ on all contributing cells. Lemma~\ref{lem:interval_prescribed_values} and the singleton marks give $J\ge W(\mathcal I)$ in both cases. Since $u(1-u)$ increases up to $.5$, we get
\[
 Q_2\le\sum_{I=[l,h)}\frac{(h-l)b_I^2}{l(1-l)W((I))}.
\]

For $\mathcal I=(I_1,I_2,I_3)$ in nondecreasing order, $I_i=[l_i,h_i)$, put
\[
 A(\mathcal I)=\sum_{S\subseteq\{1,2,3\}}(-1)^{\#S}
 (1-\sum_i l_i-\sum_{i\in S}(h_i-l_i))_+^2.
\]
Translate the lower endpoints to zero and use inclusion and exclusion at the upper endpoints. The resulting slice in the first two coordinates has area $A(\mathcal I)/2$. Ordering within repeated intervals divides the area by $e(\mathcal I)$ of Definition~\ref{def:interval_cell_lower}. Hence
\[
 Q_3\le\sum_{\mathcal I:\,A(\mathcal I)>0}\frac{A(\mathcal I)(2-\sum_i b_{I_i})^2}{2e(\mathcal I)W(\mathcal I)\prod_i l_i}.
\]
\end{proof}

\begin{lemma}[Four lengths]\label{lem:interval_four_cells}
If $2\beta\ge a$ then $Q_4=0$. Otherwise the bound below holds with $m=1-3a/2$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:interval_small_lists} and~\ref{lem:interval_four_low}, only a center and three other lengths at least $\beta$ can contribute. Their three pair sums are below $a$, proving vanishing for $2\beta\ge a$. The center lies in $[m,1-3\beta]\subset[.309955,.3703]$. Each other length is below $a-\beta\le.25013$, and at most one is above $.24$. Put $V=|r_4-3r_1|$ if $a-\beta\le.24$ and $V=\max(|r_4-3r_1|,|r_4-2r_1-r_2|)$ otherwise. By Definition~\ref{def:interval_four_values}, $|F|\le V$.

Subtract $\beta$ from each of the three smaller lengths and put $w_0=a-2\beta$. Their labelled volume is $3\int_0^{w_0}\min(t,w_0-t)^2\,\mathrm dt=w_0^3/4$ by choosing the largest excess $t$. Divide by $3!$ and keep just the singleton mark at the center in $J$. This gives
\[
 Q_4\le\frac{w_0^3 V^2}{24\beta^3 m\cdot(.45/.23)(.41-1+3\beta)}.
\]
\end{proof}

\begin{definition}[Five ordered lengths]\label{def:interval_five_ordered}
For $Q_{50}$ put $p=u_1\le\cdots\le u_5=z$ and $k=\#\{i:u_i\ge\beta\}$. Require $r_4\le.67$ and $r_1\le r(u)\le.35$ on $[\beta,(4a-1)/3]$ when this interval is nonempty.
\end{definition}

\begin{lemma}[The five residuals]\label{lem:interval_five_residuals}
For $k=0,1,2,3,4$ in Definition~\ref{def:interval_five_ordered} one has $|F|\le B_k$, where $(B_k)=(24-20r_4,18-14r_4-3r_1,12-8r_4-6r_1,6-3r_4-6r_1,0)$.
\end{lemma}
\begin{proof}
Every singleton is at most $(4a-1)/3\le.28004$ by summing its four pair inequalities. Any pair exceeds $1-3a/2>.30$ by summing the three inequalities on its complement. Thus all pairs receive $r_4$. Set $s_1=\sum_i r(u_i)$. By Definition~\ref{def:interval_high_pairs}, $U_1=6-3s_1$. All ten triples are minimal high before the cutoff at $\beta$. Their initial terms in Definition~\ref{def:interval_larger_term} sum to $-10r_4+6s_1$. The omitted triples have initial terms summing to $-\binom{k}{3}r_4+\binom{k-1}{2}s_1$, with the last coefficient taken as zero for $k=0$.

For each length below $\beta$ there are three splittings of the other four into pairs. Both pairs exceed this length. Exactly the smaller pair contributes a subtraction of $2-2r_4$ with the distinguished length. Hence
\[
 F=-24+20r_4+6k(1-r_4)+\binom{k}{3}r_4+(3-\binom{k-1}{2})s_1.
\]
Since $5\beta>1$, $k\le4$. For $k=4$ the expression vanishes. For $k\le3$ it is nonpositive even with $s_1=.35k$, $r_4=.67$. Substitute $s_1\ge kr_1$ to obtain the bounds.
\end{proof}

\begin{definition}[Cells for five lengths]\label{def:interval_five_partition}
In Definition~\ref{def:interval_five_ordered} cut the ordered simplex with $u_4+u_5<a$ by $k$, by $p<.14$ and by the intervals of $z$ cut at $.24,.26$. Evaluate each formula on the closure of its own cell. Put $L(\mathbf u)=\max_{y=.30455,.35} Z(\mathbf u)$.
\end{definition}

\begin{lemma}[Convexity on the five-length cells]\label{lem:interval_five_convex}
On each cell in Definition~\ref{def:interval_five_partition} we have $Z\le L<0$ and $1/(L^2\prod_i u_i)$ is convex.
\end{lemma}
\begin{proof}
Two lengths below $.14$ would leave a triple of sum above $.72>3a/2$, impossible since its pairs are low. Two lengths above $.24$ would give a pair of sum above $a$. Every triple is high and $z\le.28004$ by Lemma~\ref{lem:interval_five_residuals}. Thus Lemma~\ref{lem:interval_prescribed_values} gives
\[
\begin{aligned}
 Z={}&-1.6+\mathbf1_{p<.14}(.92+1.15p-3.15y)\\
 &+\mathbf1_{z\ge.24}(.92-2z+2.5\mathbf1_{z\ge.26}(y-z))
 +3.25\sum_{i<j}(y-u_i-u_j)_+.
\end{aligned}
\]
This is jointly convex in the lengths and $y$ on each cell. In particular $Z\le L$. Two disjoint pairs contributing to the last sum would leave a length above $1-2y\ge.30$. A pairwise intersecting collection of pairs either has a common position or consists of the three pairs in a triangle. Indeed for two intersecting pairs the only pair meeting both away from the intersection joins their other two positions. Thus at most four pairs contribute. Each pair exceeds $.309955$ on the interior. It follows that
\[
 L\le-1.6+.92+1.15(.14)-3.15(.30455)+.625+13(.35-.309955)<-.33.
\]
Since $-L$ is positive and concave, $-2\log(-L)-\sum_i\log u_i$ is convex. Exponentiation proves the claim.
\end{proof}

\begin{lemma}[Simplex sum for five lengths]\label{lem:interval_five_sum}
The simplex sum below bounds $Q_{50}$ from above.
\end{lemma}
\begin{proof}
In each cell of Definition~\ref{def:interval_five_partition}, $u_1\ge1-2a$ follows by bounding the other four in pairs. Use the four ordering inequalities, the bound on $u_4+u_5$, the cuts on $p,z$, and $u_{5-k}\le\beta\le u_{6-k}$ with a nonexistent index omitted. Discard $k=4$ by Lemma~\ref{lem:interval_five_residuals}. Intersect each four independent boundary equations with $\sum_i u_i=1$, retaining feasible vertices once. For each full dimensional cell recursively join its lexicographically first vertex to every distinct facet not containing that vertex, stopping at simplices. The facets are the intersections with the bounding hyperplanes of dimension one less than the current face. A ray from the chosen vertex terminates on one such facet except on common boundaries, so the interiors partition the volume up to null sets.

Take the five vertices as rows of $\mathcal T$. Adding the first four columns to the fifth gives a column of ones. Thus $|\det\mathcal T|/24$ is the volume in the first four coordinates. No factorial for orderings remains. Use $J\ge L^2$ by Lemma~\ref{lem:interval_five_convex}, the bound $B_k$ of Lemma~\ref{lem:interval_five_residuals}, and the mean of the five vertex values as an upper bound for the integral average of the convex function. Thus
\[
 Q_{50}\le\frac1{120}\sum_{\mathcal T}|\det\mathcal T|B_k^2\sum_{v\in\mathcal T}\frac1{L(v)^2\prod_i v_i}.
\]
\end{proof}

\begin{definition}[Bins for the remaining lists]\label{def:interval_bin_ranges}
For $Q_*$ in Definition~\ref{def:interval_cost_parts} put $N=300$, $b_i=\lfloor Nu_i\rfloor$, $d=N-\sum_i b_i$. For a subset $S$ of size $k$ put $b_S=\sum_{i\in S}b_i$, $L_S=b_S+(d-n+k)_+$ and $U_S=b_S+\min(k,d)$.
\end{definition}

\begin{lemma}[Tests on a bin]\label{lem:interval_bin_ranges}
Up to null sets, $Q_*$ uses only $5\le n\le11$ and the bins retained below. Each subset has a fixed classification on the contributing part of each bin.
\end{lemma}
\begin{proof}
A high singleton contributes zero by Lemma~\ref{lem:interval_small_lists}. Two disjoint groups of six would both be high since $6\sigma>a$, which is impossible. Enumerate nondecreasing integers $b_i$ from $\lfloor N\sigma\rfloor$ to $\lceil Na\rceil-1$ with $1\le d\le n-1$. For each proper nonempty $S$, the fractional parts in $S$ sum to a number between $(d-n+k)_+$ and $\min(k,d)$. Hence $Nu(S)\in(L_S,U_S)$ off the boundaries, in the notation of Definition~\ref{def:interval_bin_ranges}. Discard the bin if $L_S\ge Na$ and $U_S\le N(1-a)$ for any $S$. Since $U_S-L_S<N\sigma$, each remaining subset is low if $L_S<Na$ and high otherwise on the required support.

For $n=5$ omit the bins with the largest pair low. Also discard bins where $\{1,n\}$ is high. Indeed in this case position $n$ is a center and the remaining $n-1$ lengths sum to less than $a+u_1$. Thus $u_1<a/(n-2)<\beta$ and Lemma~\ref{lem:interval_center} gives zero. On every remaining bin the same lemma eliminates the pair terms of Definition~\ref{def:interval_pair_term}.
\end{proof}

\begin{definition}[Clipped volume]\label{def:interval_clipped_volume}
For $1\le k<n$ put $D_k(h,z)=\sum_{l=k}^{n-1}\binom{n-1}{l}z^l(h-z)^{n-1-l}/(n-1)!$ for $0\le z\le h$. Use $0^0=1$. Put $m_b=\#\{i:b_i=b\}$.
\end{definition}

\begin{lemma}[Volume in an ordered bin]\label{lem:interval_clipped_volume}
The volume in the first $n-1$ coordinates is at most $V/(N^{n-1}\prod_b m_b!)$, with $V$ given below.
\end{lemma}
\begin{proof}
First remove ordering within repeated bins, multiplying the required volume by $\prod_b m_b!$ since the restrictions are symmetric. The classification in Lemma~\ref{lem:interval_bin_ranges} depends only on the bin sums and cardinalities. In fractional parts the full slice has volume
\[
 V_0=\sum_{i<d}(-1)^i\binom ni(d-i)^{n-1}/(n-1)!,
\]
where $i$ starts at zero. This follows by inclusion and exclusion of the upper faces of the unit cube. Impose just the low inequality for a single nonempty low $S$ of size $k$, and take $v=Na-b_S$. With $i$ selected upper faces in $S$ and $j$ outside it, translate these positions by one. The new total is $h=d-i-j$ and the available sum in $S$ is at most $v-i$. For $h>0$ the volume after translation is
\[
 \int_0^{\min(h,(v-i)_+)}\frac{t^{k-1}(h-t)^{n-k-1}}{(k-1)!(n-k-1)!}\,\mathrm dt
 =D_k(h,\min(h,(v-i)_+))
\]
by differentiation in Definition~\ref{def:interval_clipped_volume}. Hence take the minimum $V$ of $V_0$ and, for each such $S$,
\[
 \sum_{i=0}^k\sum_{\substack{0\le j\le n-k\\i+j<d}}(-1)^{i+j}\binom ki\binom{n-k}j D_k(d-i-j,\min(d-i-j,(v-i)_+)).
\]
Rescaling the first $n-1$ coordinates gives the bound.
\end{proof}

\begin{definition}[Intervals for the step values]\label{def:interval_bin_steps}
On a bin of Lemma~\ref{lem:interval_bin_ranges} use a variable $r_S$ for $r(u(S))$, enclosed by the least and greatest values on $(L_S/N,U_S/N)$. Call $i$ certain if $b_i+1\le N\beta$, possible if $b_i<N\beta$.
\end{definition}

\begin{lemma}[Numerator on a bin]\label{lem:interval_bin_steps}
The interval procedure below gives an upper bound $A$ for $|F|$ on the bin.
\end{lemma}
\begin{proof}
Start with $U_1$ of Definition~\ref{def:interval_high_pairs} using the variables of Definition~\ref{def:interval_bin_steps}. For each high $S$ of size $k\ge3$, require deletion of its smallest position to leave a low set. This suffices for minimality by ordering. Skip $S$ if its smallest position is not possible. With $T=S^c$ add
\[
 1+(-1)^k-r_T-(-1)^k\sum_{i\in S}r_{\{i\}}
\]
subject to the subtractions below. For each possible $i\in S$ put $D=S\setminus\{i\}$. Whenever $u_i<\beta$ we have $u(D)>1-a-\beta>\beta$. Thus the remaining comparison in Definition~\ref{def:interval_pair_term} is $u(D)<u(T)$.

If $i$ is certain and $T\cup\{i\}$ is also minimal high of size at least three, take the two occurrences together. Subtract $2-r_T-r_D$ just once, since exactly one of the strict comparisons holds off a null set. Otherwise subtract this expression if $i$ is certain and $b_D+\#D\le b_T$. In the other cases add the interval $[-2+\inf r_T+\inf r_D,0]$ if $b_D<b_T+\#T$, and zero otherwise. These intervals include the signed subtractions by Definition~\ref{def:interval_four_values}.

When the smallest position in $S$ is possible but not certain, enclose its entire term separately and take the interval hull with zero. This includes the case where $S$ fails the last test in Definition~\ref{def:interval_minimal_subsets}. In the definite terms collect equal variables before interval evaluation. The resulting interval encloses Definition~\ref{def:interval_high_test} by Lemma~\ref{lem:interval_bin_ranges} and Definition~\ref{def:interval_larger_term}. Take $A$ to be the larger absolute endpoint.
\end{proof}

\begin{definition}[Spans for the denominator]\label{def:interval_bin_spans}
Divide $[.30455,.35]$ at $.308,.312,\ldots,.348$. On a span $[l,h]$ use $p_S=10^{-5}\lfloor10^5 b_S/N\rfloor$, $q_S=10^{-5}\lceil10^5(b_S+\#S)/N\rceil$ and $D_S=[(l-q_S)_+,(h-p_S)_+]$.
\end{definition}

\begin{lemma}[Integral on a bin]\label{lem:interval_bin_integral}
For the positive lower bound $J_0$ below, a bin contributes at most $NV A^2/(J_0\prod_i b_i\prod_b m_b!)$.
\end{lemma}
\begin{proof}
Start an interval at $[1,1]$ on each span of Definition~\ref{def:interval_bin_spans}. Add $3.25(-1)^{\#S}D_S$ for each subset of size at least two. For a singleton add respectively $-3.15D_S$, $2[p_S,q_S]-.92$, zero or $2.5D_S$ on the bands cut by $.14,.24,.26$. These are bin boundaries. Round each summand out to multiples of $10^{-6}$. By Lemma~\ref{lem:interval_prescribed_values} the sum encloses $Z$. Take the least squared distance of these intervals from zero, capped above at $1000$.

To this minimum add $.03$ for each $b_i+1\le.12N$, and $.45(.41-(b_i+1)/N)/.23$ for each bin wholly in $[.26,.41]$, rounding each mark down to a multiple of $10^{-12}$. Add $.5$ for each low triple with all $b_i\ge.12N$. Since $\sigma>.0799$ and $a<.46004$, Definition~\ref{def:interval_mark_weights} gives $J\ge J_0$ for this sum $J_0$. Use $1/u_i\le N/b_i$ in the density, Lemma~\ref{lem:interval_clipped_volume} for the volume and Lemma~\ref{lem:interval_bin_steps} for the numerator. In fact $J_0\ge.03$. If no small mark occurs then all lengths are at least $.12$. Four positions always form a high set, so $n<8$. For $n=7$ take the complement of four positions, for $n=6$ the low side of a split into triples, and for $n=5$ the complement of a high pair. In each case a low triple supplies a mark.
\end{proof}

\begin{lemma}[Joint cost bounds]\label{lem:interval_bin_totals}
For $0\le j\le34$ the short tests can be chosen with $10^6(C_l^*-1)$ below the corresponding entry of the second array in the proof.
\end{lemma}
\begin{proof}
For $j=0,\ldots,34$ in row order, use the four consecutive pairs of digits in each entry as $100r_1,\ldots,100r_4$ of Definition~\ref{def:interval_four_values}.
\[
 \begin{array}{rrrrr}
 34343429&30303530&30303531&30303531&29293532\\
 29293533&29293533&29293534&29293535&29293535\\
 29293536&29293537&29293538&29293439&28283439\\
 23283441&22283343&22273344&21273346&21263247\\
 21263248&21253250&20253151&21263351&20263353\\
 20263354&20263355&20263456&19263458&19263459\\
 18263461&18273462&17273464&17283466&16283567
 \end{array}
\]
Each row satisfies Definition~\ref{def:interval_five_ordered} by comparing $\beta,(4a-1)/3$ with the three cuts. For each $j$ sum the bounds of Lemmas~\ref{lem:interval_two_three_cells}, \ref{lem:interval_four_cells}, \ref{lem:interval_five_sum} and~\ref{lem:interval_bin_integral}. Round up in units of $10^{-16}$ once per single interval, triple of intervals, four-length bound, simplex or ordered bin. For the bins one may stop extending a prefix as soon as a subset has $b_S\ge Na$ and $b_S+\#S\le N(1-a)$ by Lemma~\ref{lem:interval_bin_ranges}. For all remaining bins with $A>0$ one obtains $J_0>0$.

The numbers of positive-area triples, four-dimensional simplices and bins with positive charge over all $j$ are respectively $394658,1453,977786$. Summing the rounded bounds over $j$ in the same units gives
\[
 \begin{array}{c|r@{\qquad}c|r}
 Q_2&55571559333279828&Q_3&26297956399880065\\
 Q_4&7244834037323&Q_{50}&10122866661793289\\
 Q_*&5534309474865409&&
 \end{array}
\]
Adding the five bounds separately for each $j$ and dividing by $10^{10}$ gives upper bounds strictly below
\[
 \begin{array}{rrrrrrr}
 135457&140028&145366&150809&156381&162098&167947\\
 173943&180157&186581&193196&200053&207147&214457\\
 222223&234314&246519&258621&270799&282921&295049\\
 307192&319328&331521&343626&356001&368346&382083\\
 395550&411412&426581&444859&460963&481301&500617
 \end{array}
\]
By Definitions~\ref{def:interval_cost_parts} and~\ref{def:interval_short_costs} these are the required comparisons.
\end{proof}

\begin{definition}[Short multipliers]\label{def:interval_short_multipliers}
For $0\le j\le34$ let $D_j$ be $10^{-5}$ times the corresponding entry in the array in the proof of Theorem~\ref{thm:interval_bin_costs}, read along successive rows.
\end{definition}

\begin{theorem}[Upper bounds beyond the central range]\label{thm:interval_bin_costs}
Under Definition~\ref{def:interval_restricted_pairs} one may use $C_{kl}=1/(1-D_j)$ on short $l$ if $T_l+T_{E_k}\le .531498+.00025j$ and $.30455\le y\le.35$.
\end{theorem}
\begin{proof}
For Definition~\ref{def:interval_short_multipliers} take
\[
 \begin{array}{rrrrrrr}
 11931&12284&12693&13106&13525&13950&14381\\
 14818&15267&15726&16193&16672&17161&17660\\
 18183&18985&19778&20549&21311&22054&22784\\
 23502&24205&24899&25576&26255&26920&27647\\
 28345&29150&29904&30791&31553&32493&33362
 \end{array}
\]
If $q_j$ denotes the corresponding entry of the second array of Lemma~\ref{lem:interval_bin_totals}, multiplication gives $10^6 D_j-(q_j+13)(1-D_j)>0$ at each index. Thus $1+10^{-6}q_j<1/(1-D_j)$. Theorem~\ref{thm:interval_high_distribution} gives the required distribution at the stipulated endpoint sum. Apply Theorem~\ref{thm:interval_vector_bound} with the choices of Lemma~\ref{lem:interval_bin_totals} on these short indices. Keep the other entries and the lower bound of Theorem~\ref{thm:interval_signed_lower} on the rows to which it applies.
\end{proof}

\subsection{A fixed choice of interval coefficients}\label{subsec:fixed_interval_coefficients}

\begin{definition}[Reflected mesh]\label{def:fixed_reflected_mesh}
In Section~\ref{subsec:fixed_interval_coefficients} take $m=909$ and $e_k=\min(.2852,.262485+.000025k)$ for $0\le k\le m$. In Definition~\ref{def:reflected_intervals} use $E_k=(e_{k-1},e_k]$. Require Definition~\ref{def:interval_restricted_pairs} on all rows.
\end{definition}

\begin{definition}[Four groups of rows]\label{def:fixed_row_groups}
In Definition~\ref{def:fixed_reflected_mesh} use groups ending at $88$, $130$, $220$ and $909$. Take $\rho_{kl}$ respectively equal to $.99973$, $.99867$, $.65$ and $0$. Set $C_{kl}$ to $1.01373$ and $1.06390$ in the first and second groups.
\end{definition}

\begin{definition}[Remaining exterior entries]\label{def:fixed_exterior_entries}
In the last two groups of Definition~\ref{def:fixed_row_groups} use $C_{kE_i}=C(y_{E_k},y_{E_i})$ of Definitions~\ref{def:interval_product_levels} and~\ref{def:interval_quadratic_cost}. For $S_i$ put $t=e_k+.52497-e_{i-1}+.000002$.
\end{definition}

\begin{definition}[Remaining short entries]\label{def:fixed_short_entries}
For $t$ of Definition~\ref{def:fixed_exterior_entries} up to $.5315$ use the upper bound in Lemma~\ref{lem:interval_variable_cost} at $t$. For $.5315<t\le.54$ use $C_{kS_i}=1/(1-D_j)$ with $j=\lceil(t-.5315)/.00025\rceil$. Above $.54$ take $1/z_{S_i}$.
\end{definition}

\begin{lemma}[Comparison on the mesh]\label{lem:fixed_mesh_forms}
Definitions~\ref{def:fixed_row_groups}--\ref{def:fixed_short_entries} satisfy Definition~\ref{def:reflected_forms}.
\end{lemma}
\begin{proof}
The first three groups end at twice the exterior endpoint equal to $.52937,.53147,.53597$, respectively. By Definitions~\ref{def:central_indices} and~\ref{def:longer_central_indices} the first group is central and the second is extended. Apply Theorems~\ref{thm:central_forms} and~\ref{thm:longer_central_comparison}, respectively. Theorem~\ref{thm:interval_signed_lower} gives the third lower bound, and positivity gives the fourth. In the last two groups $y_{E_k}\ge.30458$ and $y_{E_i}\le.34996$ by Definition~\ref{def:interval_product_levels}. Apply Theorem~\ref{thm:interval_quadratic_cost}. On short intervals $T_{S_i}=.52497-e_{i-1}$ in Definition~\ref{def:interval_product_moduli}. Thus $t$ exceeds the endpoint sum by $.000002$. The bound of Lemma~\ref{lem:interval_variable_cost} increases with $t$, since $(1-2a)(a/2)^4$ decreases for $a>.4$. Theorem~\ref{thm:interval_bin_costs} applies in the next range. The remaining short entries are allowed by Definition~\ref{def:interval_short_costs} and Theorem~\ref{thm:interval_vector_bound}.
\end{proof}

\begin{definition}[Block parameters]\label{def:fixed_block_parameters}
Take $x_k>0$ constant on successive blocks, with end indices and $10^5x_k$ given in the proof of Lemma~\ref{lem:fixed_block_parameters}. Put $Y_k:=1+\sum_{j=k}^m x_j$.
\end{definition}

\begin{lemma}[Sums of the parameters]\label{lem:fixed_block_parameters}
We have $Y_1=259.04292$ and $\sum_{k=1}^m kx_k=43444.49702$.
\end{lemma}
\begin{proof}
Take the following pairs for Definition~\ref{def:fixed_block_parameters}, read along each row.
\[
 \begin{array}{rr|rr|rr|rr|rr}
 87&55332&88&2925282&129&1&130&1455180&219&69559\\
 220&8936566&260&1&300&1&340&9629&380&8306\\
 420&5189&460&3541&500&2532&540&1898&580&1376\\
 620&1161&660&783&700&661&740&536&780&433\\
 820&362&860&309&900&284&908&1&909&2500
 \end{array}
\]
For consecutive ends $a,b$, starting at $a=0$, sum $(b-a)x_b$ and $(a+b+1)(b-a)x_b/2$, respectively. The first sum is $258.04292$ and the second is $43444.49702$.
\end{proof}

\subsection{Lengths of the roots}\label{subsec:fifteen_products}

\begin{definition}[Lengths of the roots]\label{def:product_root_lengths}
In Section~\ref{subsec:fifteen_products} and below put $w_i=st_i$, $w=\sum_i w_i$, $v_i=w-w_i$ and $R_0=.2852$. Use $\mathrm d\tau=s\,\mathrm d\nu$ of Definition~\ref{def:two_list_measure} restricted to $0\le w_i\le R_0$ and all prime lengths at most $.15$.
\end{definition}

\begin{lemma}[Marginal of one length]\label{lem:product_root_density}
The marginal of $\tau$ in Definition~\ref{def:product_root_lengths} is $m(t)\,\mathrm dt$ with $m(t)=1-\log\max(1,t/.15)$.
\end{lemma}
\begin{proof}
Before the prime restriction the marginal is $\mathrm dt$ in the physical length $t$. Since $R_0<2(.15)$ there is at most one excluded prime. By Lemma~\ref{lem:dense_divisibility_law_of_large_factors} its density for $.15<u<t$ is $\mathrm du/u$, as $t-u<.15$. Subtract its integral.
\end{proof}

\subsection{Two profiles on an admissible tuple}\label{subsec:two_root_lift}

\begin{definition}[Prime translates]\label{def:admissible_prime_count}
In Section~\ref{subsec:two_root_lift} and below fix $\mathcal A=\{\alpha_1<\cdots<\alpha_{35}\}\subset\mathbb Z$ omitting a residue modulo every prime. Put $\beta_i(n):=\mathbf1_{n+\alpha_i\ {\rm prime}}$ and $r_{\mathcal A}:=\sum_i\beta_i$.
\end{definition}

\begin{definition}[Small primes]\label{def:admissible_small_primes}
For large $x$ put $w:=\lfloor\log\log\log x\rfloor$, $W:=\prod_{p\le w}p$ and $B_0:=\varphi(W)(\log x)/W$. For an integer $r\ge1$ put $t(r):=\log r/\log x$.
\end{definition}

\begin{lemma}[Harmonic measure]\label{lem:translate_harmonic}
Uniformly for $0\le u\le1$, $B_0^{-1}\sum_{r\le x^u,(r,W)=1}\mu(r)^2/\varphi(r)=u+o(1)$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:admissible_small_primes}. We have $W\le w^w$ and $\varphi(W)/W\ge\prod_{j=2}^w(1-1/j)=1/w$. Inclusion-exclusion and the integral estimate for the harmonic sum give, for $y\ge1$,
\[
 \sum_{n\le y,(n,W)=1}\frac1n=\frac{\varphi(W)}W\log y+O((1+\log W)^2).
\]
Indeed for each $d\mid W$ the sum over multiples differs from $(\log y)/d$ by $O((1+\log d)/d)$, also when $d>y$.

Let $c$ be multiplicative with $c(p)=-c(p^2)=1/(p(p-1))$ and $c(p^j)=0$ for $j>2$. At each prime power direct substitution gives $\mu^2/\varphi=c*(n\mapsto 1/n)$. The product for $\sum_d |c(d)|d^{1/4}$ converges by comparison with $\sum_{n\ge2}n^{-3/2}$, and $\sum_{(d,W)=1}c(d)=1$. Convolve the preceding estimate with $c$ on integers coprime to $W$. The logarithms of $d$ cost $O(1)$ and the omitted tail costs $O(y^{-1/4}\log y)$. Take $y=x^u$ and divide by $B_0\ge(\log x)/w$.
\end{proof}

\begin{definition}[Two supports]\label{def:two_root_supports}
Use $35$ copies of $\tau$ in Definition~\ref{def:product_root_lengths}, with $w_i=t(r_i)$ of Definition~\ref{def:admissible_small_primes}. Put $Y_*=.2852$ and $X_*=.262485$. Take real smooth $F,U$ of the lengths with compact supports in $\sum_i w_i<Y_*,X_*$, respectively.
\end{definition}

\begin{definition}[Retained lists]\label{def:two_root_lists}
Test the full list and each list omitting one position. At retained total $v$ require Definition~\ref{def:two_list_condition} if $v+d>.21476$, and $A(.057)\le.1869$ if $v+d>.23977$. Let $\mathcal C_d$ be the event that all tests pass, for $0\le d<\epsilon$ of Definition~\ref{def:two_list_lengths}.
\end{definition}

\begin{definition}[Restricted profiles]\label{def:two_root_profiles}
In Definitions~\ref{def:two_root_supports} and~\ref{def:two_root_lists} put $G_d=F\mathbf1_{\mathcal C_d}$, $Z_d=U\mathbf1_{\mathcal C_d}$, $B_d=F-G_d$, $C_d=U-Z_d$ and $R=F-U$. Omit the subscript at $d=0$. Extend all profiles by zero when any prime length exceeds $.15$.
\end{definition}

\begin{definition}[Additional position]\label{def:two_root_position}
To Definition~\ref{def:admissible_prime_count} adjoin $\alpha_{36}=\alpha_1+q\prod_{p\le36}p$ with $q$ a positive integer large enough that $\alpha_{36}>\alpha_{35}$. Use $h_i=\alpha_i$, $\beta_{36}=\mathbf1_{n+\alpha_{36}\ {\rm prime}}$ and $\langle H\rangle_x=B_0^{36}\mathcal E(H)$ with Definition~\ref{def:admissible_tuple_averages}.
\end{definition}

\begin{definition}[Extension of a profile]\label{def:two_root_extension}
Take $0<d<\epsilon$ smaller than both support margins in Definition~\ref{def:two_root_supports}. For real $e_d\in C_c^\infty(0,d)$ with $\int e_d^2=1$ put $f^+=f e_d(w_{36})$. Write $L_f=s^{36}\mathcal A_{\{1,\ldots,36\}}(f^+;n)$ in Definition~\ref{def:admissible_tuple_divisor_sum}.
\end{definition}

\begin{lemma}[Ordinary normalization]\label{lem:two_root_normalization}
For fixed $d$ one has $\langle L_f L_g\rangle_x\to\langle f,g\rangle_{L^2(\tau^{35})}$.
\end{lemma}
\begin{proof}
Take $f,g$ from Definition~\ref{def:two_root_profiles} for the comparison in Section~\ref{subsec:two_root_cost}. The new residue in Definition~\ref{def:two_root_position} coincides with the first for $p\le36$. For $p>36$ the enlarged tuple misses a residue by cardinality. Thus Definition~\ref{def:harmonic_measure_scale} applies with $W_0=W$ and $b=sB_0$ by Definition~\ref{def:admissible_small_primes}. In particular each root in Definition~\ref{def:two_root_extension} carries the normalization $B_0^{-1}$ in each coordinate.

On each list size the conditions in Definition~\ref{def:two_root_lists} have null boundary. Indeed, between jumps of $A(y)$ the difference of the left and right sides in Definition~\ref{def:two_list_condition} increases. Test the jumps and the left limit at $.057$. The only possible changes lie on finitely many proper hyperplanes in the lengths and recorded prime lengths. These have measure zero by the density in Lemma~\ref{lem:dense_divisibility_law_of_large_factors} and Definition~\ref{def:two_list_measure}. There are at most $Y_*/\epsilon$ recorded lengths. In particular $\mathbf1_{\mathcal C_d}\to\mathbf1_{\mathcal C_0}$ almost everywhere as $d\downarrow0$.

Apply Lemma~\ref{lem:admissible_tuple_ordinary_pairing} at exponents $Y_*,Y_*$. The product restriction of Definition~\ref{def:admissible_tuple_roots} costs $o(1)$ in the harmonic pairing by Lemma~\ref{lem:harmonic_measure_products_of_coordinates}. As in Lemma~\ref{lem:two_list_ordinary}, the result is $s^{36}\int f^+g^+\,\mathrm d\nu^{36}+o(1)$. The last coordinate has no recorded factor and $s\,\mathrm d\nu=\mathrm dw_{36}$ there, giving the assertion.
\end{proof}

\begin{definition}[Erasing a position]\label{def:two_root_erasure}
Let $\mathcal T_i$ integrate position $i$ against $\tau$ and $\mathcal T$ collect these integrals in the orthogonal direct sum over positions. Restricting each output to retained total in interval $l$ of Definitions~\ref{def:reflected_intervals} and~\ref{def:fixed_reflected_mesh} gives $\mathcal T_l^{\rm int}$. Write $0$ for $[0,.23977]$.
\end{definition}

\begin{definition}[Prime columns]\label{def:two_root_columns}
Use $V_{i,l,x}$ of Definitions~\ref{def:full_weight_marginals} and~\ref{def:two_list_partition} for $f^+$. Put $L_{il}(f)=s^{36}\mathcal A_{J_i}(V_{i,l,x};n)$ and $K_x(f,l;g,j)=\sum_{i=1}^{36}\langle\beta_i L_{il}(f)L_{ij}(g)\rangle_x$.
\end{definition}

\begin{lemma}[Contribution of the additional position]\label{lem:two_root_extra}
On $\beta_i=1$ one has $L_f=\sum_l L_{il}(f)$. Also $\limsup_{x\to\infty}\langle\beta_{36}L_f^2\rangle_x\le5d\|f\|^2$.
\end{lemma}
\begin{proof}
On this event $n+\alpha_i>x^{Y_*}$ for large $x$. The factors $1-p\mathbf1_{p\mid n+\alpha_i}$ on the erased root equal one. Its harmonic sum with the coprimality restriction gives exactly Definition~\ref{def:two_root_columns} by Lemma~\ref{lem:full_weight_restriction_to_prime}.

For a single $i$ use the auxiliary sum $S_l$ in the proof of Lemma~\ref{lem:full_weight_ordinary_majorant} with the same length $.2$ on every interval. This sum is one at a prime. Multiply the sum of columns by it and drop the prime indicator from the square. The ordinary expansion there applies since $2(Y_*+.2)<1$. The auxiliary diagonal contributes $1/(.2+o(1))$ in physical length by Lemma~\ref{lem:translate_harmonic}. Two independent erased roots yield the squared marginal, with common primes costing $o(1)$ as in Lemma~\ref{lem:two_list_ordinary}. Thus
\[
 \limsup_{x\to\infty}\langle\beta_i L_f^2\rangle_x\le5\|\mathcal T_i f^+\|^2.
\]
The same argument bounds individual columns with the corresponding interval restriction. For $i=36$, Definition~\ref{def:two_root_erasure} gives $\mathcal T_{36} f^+=f\int e_d$, and Cauchy's inequality gives $(\int e_d)^2\le d$.
\end{proof}

\subsection{Mixed prime products}\label{subsec:two_root_products}

\begin{definition}[Limiting prime form]\label{def:two_root_limit}
In Section~\ref{subsec:two_root_products}, for $f,g\in\{G_d,Z_d\}$ let $K$ be any joint subsequential limit of Definition~\ref{def:two_root_columns} at fixed $d$. Write $N_l(f)=\|\mathcal T_l^{\rm int} f^+\|$ and let $T_l$ be the right endpoint of $l$.
\end{definition}

\begin{lemma}[Entries below the distribution level]\label{lem:two_root_entries}
For $T_l+T_j\le.52497$ the entries satisfy $K(f,l;g,j)=\mathbf1_{l=j}\langle\mathcal T_l^{\rm int} f^+,\mathcal T_j^{\rm int} g^+\rangle$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:two_root_limit} the column estimate in Lemma~\ref{lem:two_root_extra} and Cauchy's inequality give bounded entries, hence convergent subsequences. The lifts in Section~\ref{subsec:two_root_lift} satisfy the support conditions of Definition~\ref{def:two_list_profile}. Indeed the extra coordinate adds less than $d$ to the retained total and no recorded factor. Increasing the total only increases the right side in Definition~\ref{def:two_list_condition}. Erasing the extra position leaves the full list already tested. The stronger condition of Definition~\ref{def:interval_restricted_pairs} holds on every $S_i,E_i$ by the second cutoff in Definition~\ref{def:two_root_lists}.

Expand the $f$ column on the left and the $g$ column on the right as in Lemma~\ref{lem:two_list_entries}. Each nonzero marginal has its own permitted completion. Hence the same coefficient bound holds with the product of the two profile bounds. For both retained totals above $.21476$ use Theorem~\ref{thm:two_list_distribution}. Otherwise the modulus is at most $Wx^{.21476+Y_*}$ and Lemma~\ref{lem:shifted_prime_discrepancy} applies. The local mean calculation of Lemma~\ref{lem:two_list_entries} leaves the harmonic pairing of the two retained arrays times the prime density $1/B_0$. After the normalization of Lemma~\ref{lem:two_root_normalization} its factor against $\nu^{35}$ is $s^{37}$, with $s^{35}$ for the retained coordinates and $s$ for each erasure. The two erased roots vary independently. The retained intervals are disjoint unless $l=j$, proving the formula.
\end{proof}

\begin{definition}[A mixed principal matrix]\label{def:two_root_matrix}
Use the columns $(Z_d,S_i),(G_d,E_i)$ for $i\le k$ in $K$, dividing each by its $N_l(f)$ when positive. Write $H_k$ for this Gram matrix, filling a zero column by a new orthogonal unit vector. Write $\rho_k,C_{kl}$ for the entries in Lemma~\ref{lem:fixed_mesh_forms}.
\end{definition}

\begin{lemma}[Simultaneous comparison]\label{lem:two_root_comparison}
For every $k$, $\rho_k I\le H_k\le\operatorname{diag}(C_{kl})$. The short block is $I$ and the mixed block is upper triangular.
\end{lemma}
\begin{proof}
We first justify using Lemma~\ref{lem:fixed_mesh_forms} along the sequence in Definition~\ref{def:two_root_limit}. For a single fixed combination $f$ of the profiles the columns before division by $N_l(f)$ have prime form $\langle L_f^2\rangle_x H_x$ in Definition~\ref{def:full_weight_prime_matrix}. The limiting diagonal masses after multiplication by $\|f\|^2$ are $N_l(f)^2$ by Definition~\ref{def:two_list_partition}. If $\|f\|=0$, all columns tend to zero in prime norm by the proof of Lemma~\ref{lem:two_root_extra}.

For nonzero norm, only the identity with the lower limit of the score in Theorem~\ref{thm:two_list_matrix} uses the minimizing sequence. The entry estimates of Theorem~\ref{thm:central_forms} and the proof of Theorem~\ref{thm:longer_central_comparison} hold before restriction to a sequence. The lower bound of Theorem~\ref{thm:interval_signed_lower} compares each fixed linear combination on primes. For the upper bound of Theorem~\ref{thm:interval_vector_bound}, apply Lemmas~\ref{lem:interval_short_products} and~\ref{lem:interval_vector_products} along the chosen sequence, then let the auxiliary error tend to zero. These are the form bounds used in Lemma~\ref{lem:fixed_mesh_forms}, with the last lower bound given by positivity. They therefore apply to every such limit.

Now use $f=Z_d+tG_d$ for fixed $t>0$. On $E_i$ the $Z_d$ column vanishes by the support margin in Definition~\ref{def:two_root_extension}. Give the $S_i$ columns arbitrary coefficients $u_i$ and the $E_i$ columns coefficients $v_i/t$. The latter columns with their coefficients are exactly $v_i$ times the $G_d$ columns. Let $t\downarrow0$ in both form inequalities. The short columns converge to the $Z_d$ columns, and their harmonic norms converge as well. Division by the positive lengths gives Definition~\ref{def:two_root_matrix}. Null columns may be filled as stated since $\rho_k<1<C_{kl}$. Finally apply Lemma~\ref{lem:two_root_entries}, using $T_{S_i}+T_{E_j}=.52497-e_{i-1}+e_j\le.52497$ for $i>j$.
\end{proof}

\begin{definition}[Weights for the two blocks]\label{def:two_root_weights}
Choose $x_k>0$. For $i,j\le k$ set $a_{ki}=(1-\rho_k)(C_{kS_i}-1)/(C_{kS_i}-\rho_k)$ and $c_{kj}=C_{kE_j}-\rho_k$. Put $\alpha=\sum_{k\ge i}x_k a_{ki}$ on $S_i$, $\gamma=(\sum_{k\ge j}x_k/c_{kj})^{-1}$ on $E_j$, each zero elsewhere.
\end{definition}

\begin{lemma}[Mixed term]\label{lem:two_root_mixed}
For the short by exterior block $D$ of $H_{909}$ and real vectors $u,v$ one has $2u^\top Dv\ge-\sum_i\alpha(S_i)u_i^2-\sum_j\gamma(E_j)v_j^2$.
\end{lemma}
\begin{proof}
Write $D_k$ for the leading $k$ by $k$ block and $J_k$ for the exterior block of $H_k$. Completing squares in the two inequalities of Lemma~\ref{lem:two_root_comparison} gives
\[
 \rho_k I+\frac{D_k^\top D_k}{1-\rho_k}\le J_k
 \le\operatorname{diag}(C_{kE_j})-D_k^\top\operatorname{diag}((C_{kS_i}-1)^{-1})D_k.
\]
Consequently $\operatorname{diag}(a_{ki}^{-1/2})D_k\operatorname{diag}(c_{kj}^{-1/2})$ has norm at most one by Definition~\ref{def:two_root_weights}. Apply its transpose to $(\sqrt{a_{ki}}u_i)_{i\le k}$. Triangularity gives
\[
 \sum_{j\le k}\frac{(D^\top u)_j^2}{c_{kj}}\le\sum_{i\le k}a_{ki}u_i^2.
\]
Multiply by $x_k$ and sum. Adding $\sum_j\gamma(E_j)v_j^2$ to the resulting left side and completing squares proves the claim.
\end{proof}

\begin{definition}[Prime functional]\label{def:two_root_prime}
With weights of Definition~\ref{def:two_root_weights} acting on the retained total put $\mathcal J(f,g)=2\langle\mathcal T f,\mathcal T g\rangle-\|\sqrt{1+\alpha}\,\mathcal T g\|^2-\|\sqrt\gamma\,\mathcal T f\|^2$. Set $H_d=2L_{G_d}L_{Z_d}-L_{Z_d}^2$.
\end{definition}

\subsection{Ordinary products with divisor sums}\label{subsec:two_root_ordinary}

\begin{definition}[Auxiliary divisor sums]\label{def:two_root_probes}
For $i\le35$ put $P_i(h)=\sum_{a\mid n+\alpha_i,(a,W)=1}\mu(a)h(t(a))$. Take smooth real $h$ supported on $[0,b_h]$ on the half-line, with $b_h<.15$. All smooth functions of lengths admit smooth compactly supported extensions across the coordinate planes.
\end{definition}

\begin{definition}[Ordinary matrix]\label{def:two_root_ordinary}
Let $P$ be a finite column starting with $1$. Other entries are sums of products of at most two factors from Definition~\ref{def:two_root_probes} at distinct positions with $\sum b_h<.2148$ per product. Put $X=\binom{L_F P}{L_R P}$ in two column blocks and $M=\lim_{d\downarrow0}\lim_{x\to\infty}\langle XX^\top\rangle_x$.
\end{definition}

\begin{definition}[Transform of a weight]\label{def:two_root_transform}
For a smooth weight $f$ on $m$ lengths use $z_j=1+\mathrm i\xi_j$ and $\widehat f(\xi)=(2\pi)^{-m}\int_{\mathbb R^m}f(u)e^{z\cdot u}\,\mathrm du$. In a product use independent variables for each weight and bilinear pairings without conjugation.
\end{definition}

\begin{lemma}[Exponential expansion]\label{lem:two_root_inversion}
For Definition~\ref{def:two_root_transform}, $f(u)=\int\widehat f(\xi)e^{-z\cdot u}\,\mathrm d\xi$ and $\widehat f$ decreases faster than any power.
\end{lemma}
\begin{proof}
Repeated integration by parts in a coordinate maximizing $|\xi_j|$ gives the decay. Insert $e^{-a|\xi|^2}$ with $a>0$ in the proposed integral. Integrating first in $\xi$ gives the convolution of $f(v)e^{\sum v_j}$ with $(4\pi a)^{-m/2}e^{-|v|^2/(4a)}$ at $u$, multiplied by $e^{-\sum u_j}$. Indeed the one-dimensional Gaussian transform has value $\sqrt{\pi/a}$ at zero by squaring and using polar coordinates, and derivative $-t/(2a)$ times itself by integration by parts at frequency $t$. Rescaling the convolution gives the claim as $a\downarrow0$ by dominated convergence on both sides.
\end{proof}

\begin{definition}[Local factors]\label{def:two_root_factors}
Write $s_1,s_2$ for the two root variables at one position, $S=s_1+s_2$ and $r(u)=u(S+u)/((s_1+u)(s_2+u))$. For zero, one or two auxiliary variables $u,v$ set the local factors to $1/S$, $r(u)/S$, $r(u)r(v)/(S r(u+v))$, respectively.
\end{definition}

\begin{definition}[Unrestricted integral]\label{def:two_root_integral}
For two length weights $f,g$ and an auxiliary product $\eta$ from expanding $PP^\top$, let $I_{\eta}(f,g)$ integrate the product of the transforms in Definition~\ref{def:two_root_transform} times the factors of Definition~\ref{def:two_root_factors} over all real frequencies. Use one factor per position.
\end{definition}

\begin{lemma}[Residue calculation]\label{lem:two_root_residues}
For $f,g\in\{F,R\}$, $\langle L_f L_g\eta\rangle_x$ equals $B_0^{36}$ times the mean over independent uniform residues above $w$, up to $o(1)$.
\end{lemma}
\begin{proof}
Use $w$ of Definition~\ref{def:admissible_small_primes}. Expand the root factors $\chi_{p,i}=(1-p\mathbf1_{p\mid n+\alpha_i})/(p-1)$ and the divisibilities of Definition~\ref{def:two_root_probes}. Every compatible term occupies one progression by the Chinese remainder theorem. Its normalized counting error before multiplication by $B_0^{36}$ is at most $W/x$. Incompatible terms vanish for either average. Each root tuple has product at most $x^{Y_*}$ and the number of assignments of its distinct prime factors is at most $36^{\omega(r)}=x^{o(1)}$ for product $r$, since $\omega(r)!\le r$. The absolute expansion costs at most $3^{\omega(r)}$ per tuple apart from bounded weights at fixed $d$. The two auxiliary products have strictly less than $.4296$ total length. Since $2Y_*+.4296=1$, multiplying the count by $WB_0^{36}/x=x^{-1+o(1)}$ gives $o(1)$. The argument also applies without the restriction on individual prime lengths.
\end{proof}

\begin{definition}[Harmonic product]\label{def:two_root_euler}
For $\ell=\log x$, $\Re z>0$ put $X_z(p)=p^{-z/\ell}$ and $Z_x(z)=\prod_{p>w}(1-X_z(p)/p)^{-1}$.
\end{definition}

\begin{lemma}[Harmonic limits]\label{lem:two_root_harmonic}
For fixed $\Re z>0$, $Z_x(z)/B_0\to1/z$. On compact subintervals of $(0,\infty)$ the measures $\sum_{p>w}p^{-1}\delta_{t(p)}$ converge against continuous functions to $\mathrm dt/t$.
\end{lemma}
\begin{proof}
The full product in Definition~\ref{def:two_root_euler} is $\sum_{n\ge1}n^{-1-z/\ell}$ by absolute convergence and unique factorization. Comparison with the integral on $[1,\infty)$ gives $\ell/z+O_z(1)$ since the derivative is absolutely integrable with bounded integral. Removing the primes through $w$ multiplies this by $\varphi(W)/W$ times $1+o(1)$, since $\sum_{p\le w}(\log p)/(\ell(p-1))=o(1)$.

Push the measures multiplied by $e^{-t}-e^{-2t}$ to $[0,1]$ by $t\mapsto e^{-t}$. For each integer $j\ge0$ their $j$th moments are
\[
 \log\frac{Z_x(j+1)}{Z_x(j+2)}+O(\sum_{p>w}p^{-2})\longrightarrow\log\frac{j+2}{j+1}.
\]
These are the corresponding moments for $\mathrm dt/t$ by integrating $e^{-ut}$ over $j+1\le u\le j+2$ first. Total masses are bounded. Continuous functions are uniformly approximated by their Bernstein polynomials, since the binomial proportion at parameter $v$ has mean $v$ and variance at most $1/(4n)$ for $n$ trials. Hence the weighted measures converge weakly. Approximate the interval endpoints from both sides by linear ramps and divide by the positive continuous weight there.
\end{proof}

\begin{lemma}[Unrestricted calculation]\label{lem:two_root_unrestricted}
Without the individual prime restriction, the limit in Lemma~\ref{lem:two_root_residues} is $I_{\eta}(f,g)$ on $35$ positions for every fixed $d$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:two_root_inversion} to the two extended length weights and all auxiliary factors. For fixed $x$ the resulting sums converge absolutely after taking the mean of the absolute terms. Indeed a nonempty choice at a prime $p>w$ has mean absolute coefficient $O(1/p)$ since $|\chi_{p,i}|\le1$ and its mean absolute value is $2/p$. Each such choice supplies at least $p^{-1/\ell}$. This justifies inversion before summing over all squarefree products.

At $p$ the root factors are $1+\sum_i X_{s_{1i}}\chi_{p,i}$ and $1+\sum_i X_{s_{2i}}\chi_{p,i}$ by product squarefreeness. Without auxiliary factors the local mean is $1+\sum_i X_{S_i}/p+O(p^{-2})$, since a match has mean $1/(p-1)$, distinct positions have product mean $-1/(p-1)^2$, and single factors have mean zero. In this calculation $S_i=s_{1i}+s_{2i}$. On the exceptional residue at $i$ the root product is $(1-X_{s_{1i}})(1-X_{s_{2i}})+O(1/p)$. Thus the correction to the local mean is
\[
 \frac1p\sum_i(1-X_{s_{1i}})(1-X_{s_{2i}})
 (\prod_{u\text{ at }i}(1-X_u)-1)+O(p^{-2}).
\]
All errors are uniform in the frequencies. Replace each first order monomial $cX_z/p$ by the factor $(1-X_z/p)^{-c}$. This changes the product by a relative $1+O(\sum_{p>w}p^{-2})$. The base term gives $Z_x(S_i)/B_0$ per position after normalization. A single correction $-X_u(1-X_{s_1})(1-X_{s_2})$ gives
\[
 \frac{Z_x(s_1+u)Z_x(s_2+u)}{Z_x(u)Z_x(S+u)}\longrightarrow r(u)
\]
by Lemma~\ref{lem:two_root_harmonic}. Two insertions multiply the two corrections in the product and divide by the factor for $u+v$ by expansion. This gives Definition~\ref{def:two_root_factors}.

For domination put $T=1+\sum|\xi_j|$ over all frequencies. The normalized base product is bounded by $(Z_x(2)/B_0)^{36}$. In the logarithm the corrections are bounded in absolute value by a constant times
\[
 1+\sum_p p^{-1-1/\ell}\min(1,T\log p/\ell)
 \ll 1+\log\frac{\sum_{n\ge1} n^{-1-1/\ell}}{\sum_{n\ge1}n^{-1-(1+T)/\ell}}
 \ll 1+\log(1+T).
\]
Use $\min(1,u)\ll1-e^{-u}$ in the Euler products and integral comparison for the two sums. The resulting polynomial bound is integrable against the rapidly decreasing transforms. At position $36$ the factor $1/S$ integrates to $\int e_d^2=1$ by $1/S=\int_0^\infty e^{-St}\,\mathrm dt$. Dominated convergence gives Definition~\ref{def:two_root_integral} on the other positions.
\end{proof}

\begin{lemma}[Removing large primes]\label{lem:two_root_cap}
The entry of $M$ in Definition~\ref{def:two_root_ordinary} for $f,g,\eta$ equals $I_{\eta}(f,g)-\sum_{i=1}^{35}\int_{.15}^{Y_*} I_{\eta}(f(\cdot+t e_i),g(\cdot+t e_i))\,\mathrm dt/t$, with $e_i$ a coordinate vector.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:two_root_residues} a root product has at most one prime $q>x^{.15}$, since $Y_*<.30$. This prime cannot occur in an auxiliary divisor or in the last position. If present on just one side it has zero mean. If present on both sides, all remaining roots have total length below $.15$ on each side. Removing $q$ thus leaves an unrestricted average with the two arguments translated by $t(q)$ in the chosen coordinates. Distinct positions contribute $O(\sum_{q>x^{.15}}q^{-2})$ by the distinct-position mean in Lemma~\ref{lem:two_root_unrestricted}. Equal positions contribute $1/(q-1)$, which may be replaced by $1/q$ with the same total error.

The transform of each translated extension acquires the factor $e^{-s_{ji}t(q)}$ in root $j$. Its modulus is at most one. The integrable bound in Lemma~\ref{lem:two_root_unrestricted} therefore gives uniform convergence in both translations, with continuous limiting integrals. Apply Lemma~\ref{lem:two_root_harmonic} to the sum of equal-position terms and subtract them. The resulting limit is independent of $d$ and of the shifts. In particular $M$ exists and is positive semidefinite as a limit of Gram matrices.
\end{proof}

\begin{definition}[One-position operator]\label{def:two_root_operator}
On the half-line set $f_y(t)=f(y+t)$ and $T_h f(t)=-\frac12\int_0^\infty(h'(|t-z|)+h'(t+z))f(z)\,\mathrm dz$. Use $\langle\cdot,\cdot\rangle_+$ for integration of the product on the half-line.
\end{definition}

\begin{lemma}[One auxiliary divisor]\label{lem:two_root_single}
In $I_{\eta}$ a position with no auxiliary factor pairs by $\langle f,g\rangle_+$, and one with weight $h$ pairs by $\langle T_h f,g\rangle_+$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:two_root_inversion} in this coordinate. For $f(t)=e^{-s_1t}$, $g(t)=e^{-s_2t}$ the first integral is $1/S$. For $h(t)=e^{-ut}$, split the first kernel in Definition~\ref{def:two_root_operator} at $t=z$. Integrating over the two triangles and then the second kernel gives
\[
 \frac u2(\frac1{S(s_1+u)}+\frac1{S(s_2+u)}+\frac1{(s_1+u)(s_2+u)})=\frac{r(u)}S.
\]
These agree with Definition~\ref{def:two_root_factors}. The exponentials have real decay rate one, and the extra frequency factor from differentiation is integrable against the transforms. Thus the identity can be integrated with all other positions held fixed.
\end{proof}

\begin{lemma}[Two auxiliary divisors]\label{lem:two_root_double}
The local pairing for weights $h,k$ equals
\[
 \langle T_h f,T_k g\rangle_++\int_0^\infty y\langle(T_{h_y}f_y)',(T_{k_y}g_y)'\rangle_+\,\mathrm dy.
\]
\end{lemma}
\begin{proof}
Use the exponentials in Lemma~\ref{lem:two_root_single} with $k(t)=e^{-vt}$. Put $A=\langle T_h f,T_k g\rangle_+$ and $C=\langle(T_h f)',(T_k g)'\rangle_+$. Differentiating the two integrals split at $t=z$ gives $(T_h f)'(0)=0$ and $(T_h f)''=u^2(T_h f-f)$, with the analogous identities for $T_k g$. Integration by parts and symmetry of each kernel yield
\[
 A+C/v^2=r(u)/S,\qquad A+C/u^2=r(v)/S.
\]
Translation multiplies the derivative pairing by $e^{-(S+u+v)y}$. With $D=S+u+v$, eliminate $A,C$ to obtain
\[
 A+C/D^2=\frac{u^2(D^2-v^2)r(v)-v^2(D^2-u^2)r(u)}{S D^2(u^2-v^2)}
 =\frac{r(u)r(v)}{S r(u+v)}.
\]
The last equality follows by substituting $r$ and clearing denominators, with equality at $u=v$ by continuity. The differentiated kernels have polynomial frequency bounds times the integrable exponential factors as in Lemma~\ref{lem:two_root_single}. Inverting in all variables proves the formula.
\end{proof}

\begin{definition}[Triangular weights]\label{def:two_root_triangle}
For $0<b<.15$ use $h(t)=(1-t/b)_+$ in the limiting forms of Section~\ref{subsec:two_root_ordinary}, with $b_h=b$. Allow $F,U$ in $L^2$ of ordinary length measure supported on the closed simplices of Definition~\ref{def:two_root_supports}.
\end{definition}

\begin{lemma}[Approximation of the forms]\label{lem:two_root_approximation}
For Definition~\ref{def:two_root_triangle}, the entries of $M$, the restricted inner products and $\mathcal J(G,Z)$ are limits of their smooth counterparts.
\end{lemma}
\begin{proof}
For triangular $h$, Definition~\ref{def:two_root_operator} gives
\[
 T_h f(t)=\frac1{2b}\int_{t-b}^{t+b} f(|z|)\,\mathrm dz,\qquad
 (T_{h_y}f_y)'(t)=\frac{\mathbf1_{y<b}}{2b}(f(t+b)-f(y+|t-b+y|)).
\]
The first map has norm at most one by averaging translations of the even extension. The second has norm at most $1/b$ by subtracting two translations of the even extension of $f_y$ and restricting the odd difference to the positive half-line. Thus the double pairing in Lemma~\ref{lem:two_root_double} has norm at most $1+\min(b,b_k)^2/(2b b_k)\le3/2$. The estimates hold for functions taking values in any real Hilbert space by the same integrations. Applying them one coordinate at a time bounds the whole product pairing. The translations in Lemma~\ref{lem:two_root_cap} are contractions and $\int_{.15}^{Y_*}\mathrm dt/t$ is finite.

Average the triangles against smooth probability densities on $(b-\eta,b)$ with $0<\eta<b/2$, supported away from the endpoints. The resulting weights are smooth on the half-line and linear near zero. Translation continuity in $L^2$ gives convergence in the two displayed formulas for almost every $y$. The norm bounds give dominated convergence in all pairings, first on finite sums of products, then by density. Approximate the two length functions by truncation inside the open simplices followed by smooth convolution. The marginal density of Lemma~\ref{lem:product_root_density} is at most one. Restriction is a contraction, and erasure and the finitely many interval weights are bounded. This proves the remaining convergences. Each smooth choice is fixed before taking the arithmetic limits.
\end{proof}

\subsection{A comparison for every admissible tuple}\label{subsec:two_root_cost}

\begin{definition}[Two quadratic forms]\label{def:two_root_forms}
Let $J=\operatorname{diag}(1,-1)$, $\Lambda X=(L_F,L_R)^\top$ selecting the constant entries of Definition~\ref{def:two_root_ordinary}, and $q_d=(L_{B_d},L_{B_d-C_d})^\top$. Put $N=\int (B,B-C)^\top(B,B-C)\,\mathrm d\tau^{35}$.
\end{definition}

\begin{definition}[Majorant parameters]\label{def:two_root_parameters}
Take a real $2$ by $2$ matrix $A$ and symmetric $D$ with $D,D-J$ positive definite. For a skew-symmetric $V$ of order $\dim P$, put $V_*$ with block rows $(0,V)$ and $(-V,0)$ and $S_0=\Lambda^\top A D^{-1} A^\top\Lambda$.
\end{definition}

\begin{definition}[Ordinary cost]\label{def:two_root_cost}
Put $S_1=\Lambda^\top(J+(A+J)(D-J)^{-1}(A+J)^\top)\Lambda+V_*$. For symmetric $T$ write $T_+$ for its positive part. Set $\mathcal D=\operatorname{tr}(S_0M)+\operatorname{tr}((M^{1/2}(S_1-S_0)M^{1/2})_+)+\operatorname{tr}((D+A+A^\top)N)$.
\end{definition}

\begin{lemma}[Pointwise majorant]\label{lem:two_root_majorant}
For $Q\ge S_0,S_1$ in the order of quadratic forms, $D_d=X^\top QX+2(\Lambda X)^\top A q_d+q_d^\top D q_d$ satisfies $D_d\ge\max(0,H_d)$.
\end{lemma}
\begin{proof}
Write $z=\Lambda X$ in Definition~\ref{def:two_root_forms}. By linearity $H_d=(z-q_d)^\top J(z-q_d)$ since the two coordinates are $L_{G_d}$ and $L_{G_d}-L_{Z_d}$. Also $X^\top V_*X=2L_FL_R P^\top V P=0$ by Definition~\ref{def:two_root_parameters}. Thus
\[
 \begin{aligned}
 D_d&=X^\top(Q-S_0)X+\|D^{1/2}q_d+D^{-1/2}A^\top z\|^2,\\
 D_d-H_d&=X^\top(Q-S_1)X\\
 &\quad+\|(D-J)^{1/2}q_d+(D-J)^{-1/2}(A+J)^\top z\|^2.
 \end{aligned}
\]
Both expressions are nonnegative by the two inequalities on $Q$.
\end{proof}

\begin{lemma}[Minimum ordinary charge]\label{lem:two_root_charge}
The infimum over $Q\ge S_0,S_1$ of $\lim_{d\downarrow0}\lim_{x\to\infty}\langle D_d\rangle_x$ is $\mathcal D$ of Definition~\ref{def:two_root_cost}.
\end{lemma}
\begin{proof}
The integrals of $q_d q_d^\top$ and $q_d(\Lambda X)^\top$ both tend to $N$ by Lemma~\ref{lem:two_root_normalization}, since $B_d$ and $B_d-C_d$ are $F$ and $R$ restricted to the same event. By Lemma~\ref{lem:two_root_cap} the remaining term tends to $\operatorname{tr}(QM)$.

Write $T=M^{1/2}(S_1-S_0)M^{1/2}$. Then $M^{1/2}(Q-S_0)M^{1/2}$ dominates both zero and $T$. Taking its diagonal in an eigenbasis of $T$ gives trace at least $\operatorname{tr}(T_+)$. For positive definite $M$, $Q=S_0+M^{-1/2}T_+M^{-1/2}$ attains the bound. For singular $M$ take this choice for $M+\eta I$, $\eta>0$. It is feasible for the same inequalities, and $Q\ge S_0\ge0$ gives $\operatorname{tr}(QM)\le\operatorname{tr}(Q(M+\eta I))$. The latter optimum converges to the claimed expression by continuity of the square root and positive part on their respective domains. This proves the infimum formula.
\end{proof}

\begin{definition}[Linear restriction terms]\label{def:two_root_residuals}
For a direct sum $h$ set $\mathcal T^* h=\sum_i h_i$ with the $i$th argument omitted from $h_i$. Put $h_F=\mathcal TU-\gamma\mathcal TF$, $h_U=\mathcal TF-(1+\alpha)\mathcal TU$. Put $\Delta=\mathcal J(F,U)-\mathcal J(G,Z)$, $m=\|B\|^2$, $n=\|C\|^2$, $j=\|B-C\|^2$.
\end{definition}

\begin{lemma}[Exact restriction loss]\label{lem:two_root_restriction}
One has $\Delta=2\langle B,\mathcal T^*h_F\rangle+2\langle C,\mathcal T^*h_U\rangle-\mathcal J(B,C)$.
\end{lemma}
\begin{proof}
By integration in position $i$, Definition~\ref{def:two_root_residuals} gives $\langle\mathcal T f,h\rangle=\langle f,\mathcal T^*h\rangle$. Insert $G=F-B$ and $Z=U-C$ in Definition~\ref{def:two_root_prime}. The two linear terms from the mixed product are $2\langle\mathcal T B,\mathcal T U\rangle$ and $2\langle\mathcal T C,\mathcal T F\rangle$. Those from the squares are $-2\langle\mathcal TB,\gamma\mathcal TF\rangle$ and $-2\langle\mathcal TC,(1+\alpha)\mathcal TU\rangle$. The remaining quadratic terms give $-\mathcal J(B,C)$.
\end{proof}

\begin{definition}[Excluded mass]\label{def:two_root_charges}
For $a>0$ and $r\in\{X_*,Y_*\}$ put $c(r)=35r-34(.21476)$ and $b(r,p)=35\sup_{0\le v\le r}(r-v)p(v)$. Set
\[
 R_{a,r}(h)=\int_{\mathcal C_0^c\cap\{\sum_i w_i\le r\}}(\sum_i w_i+35a)\sum_i \frac{|h_i|^2}{w_i+a}\,\mathrm d\tau^{35}.
\]
\end{definition}

\begin{definition}[Quadratic charges]\label{def:two_root_quadratic}
For $t>0$ put $k_F=b(Y_*,\gamma)+t c(Y_*)$ and $k_U=b(X_*,\alpha)+(1+t^{-1})c(X_*)$ in Definition~\ref{def:two_root_charges}.
\end{definition}

\begin{lemma}[Upper bound on the restriction loss]\label{lem:two_root_charges}
For $a,b,t>0$, $\Delta\le 2\sqrt{m R_{a,Y_*}(h_F)}+2\sqrt{n R_{b,X_*}(h_U)}+k_F m+k_U n$.
\end{lemma}
\begin{proof}
Use Cauchy's inequality with weights $w_i+a$ in $\mathcal T^*h_F$, then with $B$ on $\mathcal C_0^c\cap\{\sum_i w_i\le Y_*\}$. Indeed $B$ vanishes off this set by Definitions~\ref{def:two_root_supports} and~\ref{def:two_root_profiles}. The first linear term in Lemma~\ref{lem:two_root_restriction} is at most $2\sqrt{mR_{a,Y_*}(h_F)}$ by Definition~\ref{def:two_root_charges}. For the second term use $b,C$ and $\sum_i w_i\le X_*$ instead.

For $f=B,C$ and corresponding support $r=Y_*,X_*$, Cauchy's inequality on the erased coordinate bounds $|\mathcal T_i f|^2$ by $(r-v_i)_+\mathcal T_i(f^2)$ by Lemma~\ref{lem:product_root_density}, where $v_i=\sum_{j\ne i} w_j$. Multiplying by $p(v_i)\ge0$ and integrating gives $\|\sqrt p\,\mathcal T f\|^2\le b(r,p)\|f\|^2$. Without the weight, on the support of $f$ one has $\sum_i w_i>.21476$ by Definition~\ref{def:two_root_lists}. Hence $\sum_i(r-v_i)=35r-34\sum_i w_i\le c(r)$. Finally
\[
 -2\langle\mathcal TB,\mathcal TC\rangle\le t\|\mathcal TB\|^2+t^{-1}\|\mathcal TC\|^2.
\]
Substitute into $-\mathcal J(B,C)$ to get the coefficients of Definition~\ref{def:two_root_quadratic}.
\end{proof}

\begin{definition}[Small factors in a list]\label{def:two_root_tail}
For a set of positions $I$ write $v_I=\sum_{i\in I} w_i$, $A_I(y)$ for $A(y)$ on these positions and $T_I(y)=v_I-A_I(y)$. Omit $I$ on the full set. Put $u(y)=\max(.23977-1.5y,.21479-.5y)$.
\end{definition}

\begin{definition}[Subdivision of prime lengths]\label{def:two_root_bands}
Partition $[\epsilon,.057]$ into consecutive intervals $[a,b]$ with a common endpoint $h$ of two successive intervals. Above $h$ let $E_{ab}$ denote $A(a)>u(b)$ and $T(a)<2b$, excluding $A(a)>u(a)$ and $T(a)<2a$ jointly when $a>h$.
\end{definition}

\begin{definition}[Omitted position]\label{def:two_root_exception}
For $I$ omitting position $i$ and $a\ge h$ let $E_{ab,i}$ require $v_I>.21476$, $A_I(a)>u(b)$, $T_I(a)<1.5b$, $w_i>.5a$ and $v_I+w_i>u(a)+2a$. For $b\le h$ let $E_{ab,i}$ require only $T_I(a)<1.5b$.
\end{definition}

\begin{lemma}[Cover of excluded lists]\label{lem:two_root_cover}
For $\sum_i w_i\le Y_*$, $\mathcal C_0^c$ is contained in the union of $A(.057)>.1869$ and all $E_{ab},E_{ab,i}$ of Definitions~\ref{def:two_root_bands} and~\ref{def:two_root_exception}.
\end{lemma}
\begin{proof}
This cover bounds the nonnegative integrals in Lemma~\ref{lem:two_root_charges} and the three squared norms of Definition~\ref{def:two_root_residuals}. A failure at $.057$ implies the first event since the omitted lengths are nonnegative. Otherwise Definition~\ref{def:two_root_lists} and Definition~\ref{def:two_root_tail} give a full or retained list $I$ and $y\in[\epsilon,.057)$ such that
\[
 v_I>.21476,\qquad A_I(y)>u(y),\qquad T_I(y)<1.5y.
\]
For $y\le h$ use a band containing $y$ below $h$. Omitting any one position from the full list can only decrease $T$, so the small band event suffices.

For $y>h$ one has $A(y)>u(y)$. If $T(y)<2y$, the band containing $y$ satisfies $A(a)>u(b)$ and $T(a)<2b$ by monotonicity. Use the first band above $h$ satisfying these two inequalities. If its left endpoint exceeds $h$, the two excluded inequalities there would imply the same band test for the preceding interval, a contradiction. In the case $T(y)\ge2y$, the violating list must omit a position $i$. Then $w_i\ge T(y)-T_I(y)>.5y$ and $v_I+w_i>u(y)+2y\ge u(a)+2a$ since $u(y)+2y$ increases. This gives the stated exceptional event.
\end{proof}

\begin{lemma}[Density of the residual length]\label{lem:two_root_density}
Under $p(w_i)\,\mathrm d\tau$ for bounded nonnegative $p$, the density of $T_{\{i\}}(a)$ is bounded by $\|p\|_\infty+\|p\|_1/a$ for $\epsilon\le a\le.057$, with Lebesgue norms on $[0,Y_*]$.
\end{lemma}
\begin{proof}
Drop the prime cap for an upper bound. In Lemma~\ref{lem:dense_divisibility_law_of_large_factors} use cutoff $a$. The residual factor $D(t/a)$ is at most one since it is the probability of an empty list at length $t$. With no recorded prime above $a$ the density contribution is at most $p(t)$. For a nonempty list let $g_a(z)$ be the sum of the convolution powers of $\mathbf1_{[a,\infty)}(z)/z$ divided by the factorial of the order, starting at order one. The sum is locally finite. Multiplication by $z$ splits into the sum of the individual lengths. Symmetry of the factors cancels the order against the factorial, giving for $z\ge a$
\[
 zg_a(z)=1+\int_0^{z-a}g_a(v)\,\mathrm dv.
\]
Since $g_a$ vanishes below $a$, induction on consecutive intervals of length $a$ gives $g_a(z)\le1/a$. Integrating $p(t+z)g_a(z)$ for $0\le z\le Y_*-t$ contributes at most $\|p\|_1/a$ as required.
\end{proof}

\subsection{Numerical bounds for the restriction loss}\label{subsec:two_root_prices}

\begin{definition}[Scaled interval weights]\label{def:two_root_scaled}
In Section~\ref{subsec:two_root_prices} take $x_k:=17u_k/10$ in Definition~\ref{def:two_root_weights}, where $u_k$ is the value of $x_k$ in Definition~\ref{def:fixed_block_parameters}. Use $t=1/4$ in Definition~\ref{def:two_root_quadratic}.
\end{definition}

\begin{lemma}[Two uniform bounds]\label{lem:two_root_uniform}
For Definition~\ref{def:two_root_scaled}, $b(X_*,\alpha)\le.328384$ and $b(Y_*,\gamma)\le.776554$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:two_root_charges} take the values approached from above at the left endpoints, since the weights are constant there. The two suprema are the maxima over $1\le i\le909$ of
\[
 35(e_i-X_*)\alpha(S_i),\qquad 35(Y_*-e_{i-1})\gamma(E_i),
\]
respectively, using $2X_*=.52497$ and Definition~\ref{def:fixed_reflected_mesh}. For integer upper bounds put $H=10^{10}$. Start $P_i=Q_i=0$ separately at each $i$. For $k=i,\ldots,909$ add to $P_i,Q_i$, respectively,
\[
 \lceil H x_k\frac{(1-\rho_k)(C_{kS_i}-1)}{C_{kS_i}-\rho_k}\rceil,
 \qquad \lfloor\frac{H x_k}{C_{kE_i}-\rho_k}\rfloor.
\]
Here $Q_i>0$ from $k=909$ alone. For example $x_{909}=.0425$ and at $i=k=909$ the short argument is $.524987$, giving $a=.40004$ in Lemma~\ref{lem:interval_variable_cost}. The first increment is $1$. The second is the floor of $425000000/(4.025+.044r+.274r^2)$ with $r=2271/2300$ by Definition~\ref{def:interval_quadratic_cost}.

Put $d_i=10^6 e_i=\min(285200,262485+25i)$. For positive integers $p,q$ use $R_*(p,q)=\lfloor(p+q-1)/q\rfloor$. For each indicated range the two columns give the maxima of $R_*(35(d_i-262485)P_i,H)$ and $R_*(35(285200-d_{i-1})H,Q_i)$, respectively.
\[
 \begin{array}{c|rr}
 i & S_i & E_i\\ \hline
 1\text{--}88 &317891&180\\
 89\text{--}130 &328384&1554\\
 131\text{--}220 &324706&11843\\
 221\text{--}909 &271789&776554
 \end{array}
\]
To compute the entries use $10^6 x_k=17(10^5 u_k)$ from Lemma~\ref{lem:fixed_block_parameters}. In the first two groups insert the constants in Definition~\ref{def:fixed_row_groups}. In the other two groups substitute $(2d_k-524980)/46000$ and $(2d_i-524980)/46000$ in the exterior polynomial of Definition~\ref{def:fixed_exterior_entries}. For the short cost use Definition~\ref{def:fixed_short_entries} with argument $(d_k+524972-d_{i-1})/10^6$. In the middle range its index is $R_*(d_k-d_{i-1}-6528,250)$, starting the array of Definition~\ref{def:interval_short_multipliers} at zero. Take the larger of the current value and the new integer at each $i$ in the range, starting both columns at zero. Since $\alpha(S_i)\le P_i/H$ and $\gamma(E_i)\le H/Q_i$, dividing the column maxima by $10^6$ gives the bounds.
\end{proof}

\begin{definition}[Fixed majorant]\label{def:two_root_fixed}
In Definition~\ref{def:two_root_parameters} take
\[
 A=10^{-5}\begin{pmatrix}-99255&-4154\\7767&8883\end{pmatrix},\qquad
 D=10^{-3}\begin{pmatrix}44526&-32487\\-32487&46486\end{pmatrix}.
\]
\end{definition}

\begin{definition}[Cost before restriction]\label{def:two_root_base}
Let $\mathcal D_0$ be the sum of the first two traces in Definition~\ref{def:two_root_cost} with Definition~\ref{def:two_root_fixed}. Put $K_0=11.536624m+42.204929n+14.21279j$.
\end{definition}

\begin{lemma}[Combined charge]\label{lem:two_root_combined}
With $a=.0015$ and $b=.02$, one has $\mathcal D-\mathcal D_0+\Delta\le K_0+2\sqrt{mR_{a,Y_*}(h_F)}+2\sqrt{nR_{b,X_*}(h_U)}$.
\end{lemma}
\begin{proof}
For the choice in Definition~\ref{def:two_root_fixed} the upper left entries of $D$ and $D-J$ are positive. The determinants are $1014.430467$ and $1011.470467$, respectively, by Definition~\ref{def:two_root_fixed}. Thus both are positive definite. For the difference from Definition~\ref{def:two_root_base} use the matrix
\[
 D+A+A^\top=10^{-5}\begin{pmatrix}4254090&-3245087\\-3245087&4666366\end{pmatrix}.
\]
The off-diagonal entry of $N$ is $(m+j-n)/2$ by Definition~\ref{def:two_root_forms}. Taking the trace of the product gives
\[
 \mathcal D-\mathcal D_0=10.09003m+32.45087n+14.21279j.
\]
In Definition~\ref{def:two_root_charges} one has $c(Y_*)=2.68016$ and $c(X_*)=1.885135$. By Lemma~\ref{lem:two_root_uniform} we have $k_F\le.776554+2.68016/4=1.446594$ and $k_U\le.328384+5(1.885135)=9.754059$. Add Lemma~\ref{lem:two_root_charges} to the trace identity to obtain the bound.
\end{proof}

\subsection{Two profiles on a common mesh}\label{subsec:paired_mesh_profiles}

\begin{definition}[Factors on one coordinate]\label{def:paired_mesh_factors}
Put $h=10^{-4}$ and $[z]=10^{-10}\lfloor10^{10}z+1/2\rfloor$. On $[rh,(r+1)h)$ for $0\le r<2852$ set $g_l=[\sqrt{a_l}(1+a_l(r+1/2)h)^{-p_l}+b_l]$ with the entries of Lemma~\ref{lem:paired_mesh_factors}.
\end{definition}

\begin{lemma}[Size of the factors]\label{lem:paired_mesh_factors}
The factors of Definition~\ref{def:paired_mesh_factors} are nonincreasing and satisfy $.003<g_l<32$.
\end{lemma}
\begin{proof}
Use the columns in order from $l=1$ to $10$.
\[
 \begin{array}{c|rrrrrrrrrr}
 a_l&340&490&720&690&800&900&600&900&365&560\\
 b_l&.1&.5&.7&0&-.12&1.5&.3&.5&.65&.6\\
 p_l&1&1&1&1&1&1&.9&.85&.95&1.1
 \end{array}
\]
All exponents are positive, and rounding preserves order. The left endpoint values before rounding are at most $30+1.5$. For the lower bound use $\sqrt{340}/(1+900Y_*)^{1.1}>.03$ when $b_l\ge0$ and $\sqrt{800}/(1+800Y_*)-.12>.0034$ otherwise. Both estimates survive rounding. For $p_l=c/e$ the integer $10^{10}(g_l-b_l)$ can be found by comparing the $2e$th powers of its two half-integer endpoints with $10^{20e}a_l^e/(1+a_l(r+1/2)h)^{2c}$.
\end{proof}

\begin{definition}[Radial knots]\label{def:paired_mesh_knots}
For $f=F,U$ take $r_F=Y_*$ and $r_U=X_*$ from Definition~\ref{def:two_root_supports}. Round $.072+(r_f-.072)(1-(1-i/39)^{27/20})$ to the nearest multiple of $h$ for $0\le i<39$, and use $r_f$ itself at $i=39$.
\end{definition}

\begin{definition}[Radial values]\label{def:paired_mesh_heights}
On the knots of Definition~\ref{def:paired_mesh_knots} take $10^{10}H_{f,l}$ from Tables~\ref{tab:outer_initial_heights}, \ref{tab:outer_final_heights}, \ref{tab:inner_initial_heights} and~\ref{tab:inner_final_heights}. Read across rows, then down, with $40$ entries per $l$ in increasing $l$. Interpolate linearly and extend by zero off the knot interval.
\end{definition}

\begin{definition}[Pair of trial profiles]\label{def:paired_mesh_profiles}
In Definition~\ref{def:two_root_triangle} take $f=\sum_{l=1}^{10} H_{f,l}(w)\prod_{i=1}^{35}g_l(w_i)$ for $f=F,U$ from Definitions~\ref{def:paired_mesh_factors} and~\ref{def:paired_mesh_heights}. Use the prices of Definition~\ref{def:two_root_scaled}.
\end{definition}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{F,l}$ for $1\le l\le5$ in increasing knot order.}\label{tab:outer_initial_heights}
\begin{tabular}{rrrrr}
\hline
$-35963927696$&$-11855822513$&$-15002968223$&$-13842737649$&$-14768975357$\\
$-15960116497$&$-16475191192$&$-16774102099$&$-17326579542$&$-17651316631$\\
$-17550206285$&$-17238590617$&$-16823014013$&$-16279524806$&$-15573735924$\\
$-14730248866$&$-13887745853$&$-13003527506$&$-12075013456$&$-11127476765$\\
$-10019153082$&$-9036345104$&$-7849969954$&$-6772729474$&$-5720879847$\\
$-4961596478$&$-4093024079$&$-3986993787$&$-3179113816$&$-3171619528$\\
$-3124957810$&$-3513500002$&$-4223515246$&$-5042900607$&$-5064377524$\\
$-4310590607$&$-2762542861$&$-790596904$&$-877740663$&$1751517703$\\
$1387081596$&$1510326856$&$2729310500$&$2699651861$&$3263828862$\\
$3636054823$&$3763057026$&$3836813860$&$3944365596$&$4026670526$\\
$4077207952$&$4114485272$&$4136704335$&$4144590101$&$4130052382$\\
$4092003218$&$4047063135$&$3984708217$&$3909712953$&$3830488446$\\
$3720742432$&$3630037784$&$3481296534$&$3306976745$&$3103765126$\\
$2920953437$&$2647940728$&$2475906139$&$2148518614$&$1963044920$\\
$1756254371$&$1642531523$&$1724582339$&$1881467441$&$2097973362$\\
$2041392817$&$1825981967$&$1374971052$&$1341952975$&$160229542$\\
$174183063$&$334478349$&$403696553$&$348952921$&$388227731$\\
$394501186$&$383629564$&$353623936$&$327624471$&$305425518$\\
$290720515$&$281812029$&$274572491$&$270880184$&$270382321$\\
$273299082$&$279488913$&$289924096$&$302141285$&$314982940$\\
$327950673$&$339462035$&$348715858$&$348017239$&$348655325$\\
$358701915$&$364800343$&$353930152$&$337062752$&$330878500$\\
$333823507$&$311966693$&$296273727$&$221106980$&$141051884$\\
$70775551$&$2626734$&$-27421562$&$-4282691$&$7058199$\\
$-8125509647$&$-7709583417$&$-6416103297$&$-7781173010$&$-8038997354$\\
$-7443967669$&$-7093751440$&$-7154388286$&$-6954006555$&$-6787220263$\\
$-6552353959$&$-6405126405$&$-6078038930$&$-5702014397$&$-5272582991$\\
$-4720732451$&$-4158015087$&$-3469867404$&$-2769234118$&$-2125372649$\\
$-1478701445$&$-855767309$&$-96820604$&$619096465$&$1461314608$\\
$2562939325$&$3559812454$&$4130953945$&$3863024122$&$3845598841$\\
$3774970414$&$3105333004$&$2656348589$&$964432145$&$-1385018554$\\
$-2524402613$&$-4366508729$&$-5191389585$&$-4684531465$&$923810136$\\
$2388745848$&$2540211306$&$2190617941$&$3058895567$&$3368946644$\\
$3158262540$&$3041303089$&$3266523526$&$3385357003$&$3504779298$\\
$3556993878$&$3631030764$&$3567274201$&$3416981292$&$3160925544$\\
$2734501715$&$2192946698$&$1399705480$&$469970504$&$-554162180$\\
$-1689795235$&$-2932168453$&$-4472986345$&$-5958747406$&$-7648739264$\\
$-10066817345$&$-12466769580$&$-14038932939$&$-14287463326$&$-15246982326$\\
$-16892478859$&$-17011525094$&$-18764766214$&$-15714991828$&$-11198260653$\\
$-7298670937$&$-807261430$&$3657710234$&$734802178$&$-3207196436$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{F,l}$ for $6\le l\le10$ in increasing knot order.}\label{tab:outer_final_heights}
\begin{tabular}{rrrrr}
\hline
$-8947619$&$-9450515$&$-9240340$&$-9209441$&$-9332945$\\
$-8542573$&$-7630359$&$-6997424$&$-6396620$&$-5823029$\\
$-5296516$&$-4885230$&$-4489372$&$-4152734$&$-3864610$\\
$-3610909$&$-3417718$&$-3239432$&$-3100481$&$-3018233$\\
$-2969707$&$-2967144$&$-2914063$&$-2807357$&$-2678422$\\
$-2531053$&$-2257229$&$-1990942$&$-1750432$&$-1587190$\\
$-1424744$&$-1256849$&$-1209317$&$-1093372$&$-1224163$\\
$-1211452$&$-1283226$&$-1260654$&$-1366365$&$-420672$\\
$-101561228$&$-41519825$&$-138404005$&$-135967511$&$-182844112$\\
$-216820892$&$-227270417$&$-234854715$&$-245290310$&$-253290051$\\
$-258112603$&$-262839493$&$-266634717$&$-269863852$&$-271688641$\\
$-271664343$&$-271831383$&$-270413711$&$-268430133$&$-267169376$\\
$-263419898$&$-262705162$&$-255902381$&$-247146001$&$-234266337$\\
$-222122608$&$-198883782$&$-188886946$&$-161944221$&$-148966910$\\
$-131665270$&$-126333995$&$-144661216$&$-176062616$&$-222168094$\\
$-233039299$&$-226995350$&$-184070000$&$-188168624$&$-27483587$\\
$8498020$&$6399213$&$5967472$&$6746933$&$6964483$\\
$6848465$&$6613493$&$6660219$&$6658543$&$6607030$\\
$6470405$&$6346500$&$6181534$&$6007075$&$5813740$\\
$5586836$&$5374267$&$5114381$&$4853665$&$4637454$\\
$4422308$&$4292341$&$4077293$&$3871759$&$3607410$\\
$3260842$&$2681886$&$2332237$&$1900586$&$1601068$\\
$1175191$&$1010247$&$1147020$&$1716286$&$2796875$\\
$3315052$&$3815222$&$3617925$&$3610930$&$825739$\\
$2051950075$&$563564549$&$546777144$&$453089923$&$420546194$\\
$420389691$&$403945113$&$383450678$&$370140108$&$350908782$\\
$322152027$&$291718566$&$262277552$&$233514641$&$204941347$\\
$177084759$&$152486291$&$129795059$&$108985836$&$90383417$\\
$71712365$&$56789567$&$40958436$&$28507817$&$17435828$\\
$10243049$&$2648516$&$4312256$&$-412247$&$2246277$\\
$3580783$&$8733107$&$15677231$&$24065888$&$27468346$\\
$24951197$&$17417730$&$5508084$&$8862009$&$-12244996$\\
$4924328671$&$44208879$&$-3785813996$&$-2635341855$&$-4229106405$\\
$-5632172378$&$-6296993978$&$-6359432649$&$-6649274855$&$-6879823516$\\
$-7182735288$&$-7440780220$&$-7741900113$&$-8035406024$&$-8310850599$\\
$-8611346603$&$-8891316986$&$-9203934662$&$-9470950707$&$-9665222651$\\
$-9794875527$&$-9879373981$&$-9879105234$&$-9706940723$&$-9610004223$\\
$-9716341058$&$-9628773816$&$-9325893308$&$-8596466022$&$-8229567761$\\
$-7778215226$&$-6846278944$&$-5907386432$&$-4038842960$&$-2046964177$\\
$-556325993$&$940738081$&$1685803594$&$1321401732$&$104200614$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{U,l}$ for $1\le l\le5$ in increasing knot order.}\label{tab:inner_initial_heights}
\begin{tabular}{rrrrr}
\hline
$5228571880$&$-145727350694$&$-106767718337$&$-62762694410$&$-23581638673$\\
$-17499894728$&$-24208123147$&$-28643595000$&$-29035193056$&$-28356835246$\\
$-27944631377$&$-27431986693$&$-26254892864$&$-24680242812$&$-23089233474$\\
$-21663917180$&$-19995106307$&$-18642766014$&$-17163431331$&$-15439441926$\\
$-14008409122$&$-12243434870$&$-10780814985$&$-9424272626$&$-7601736740$\\
$-6776096044$&$-4899532922$&$-3796110567$&$-2012006515$&$-963969521$\\
$106890670$&$561173389$&$1703474146$&$3260088260$&$3464397359$\\
$4341853868$&$519319617$&$3711963127$&$-1561478768$&$1383419707$\\
$-1577108476$&$1658977151$&$113798102$&$6212467241$&$4580601586$\\
$3803128182$&$4506728287$&$4708007508$&$4825093552$&$4865740178$\\
$4928341099$&$4990411618$&$4961668461$&$4916270808$&$4862659943$\\
$4812156617$&$4736485141$&$4694370152$&$4624422596$&$4516065908$\\
$4430128850$&$4288918967$&$4169385651$&$4086112711$&$3880569541$\\
$3846789798$&$3599018992$&$3474941568$&$3207140709$&$3062583233$\\
$2820415775$&$2671716312$&$2225573421$&$2063013155$&$1849620066$\\
$1349667470$&$1599936570$&$22236610$&$1420877623$&$-394558500$\\
$393034565$&$-481385583$&$-118735317$&$1179688979$&$1043939922$\\
$813549179$&$629649519$&$423126604$&$375549932$&$319560030$\\
$281933706$&$241072063$&$211857589$&$200091021$&$198238611$\\
$197954756$&$213063585$&$227310244$&$247645662$&$274880146$\\
$297471094$&$330092152$&$362946947$&$397308697$&$443671260$\\
$476022520$&$509589062$&$535111743$&$563700478$&$588776994$\\
$579658622$&$566178811$&$510981950$&$537708792$&$533637660$\\
$547891527$&$502257560$&$274670116$&$370277789$&$181163796$\\
$-8916593937$&$-6085955388$&$-15975832226$&$-14177593757$&$-21754195655$\\
$-22351533227$&$-17524765139$&$-14207320740$&$-13217106518$&$-13361108079$\\
$-12305672912$&$-11859100956$&$-10486037498$&$-9626211071$&$-8833458080$\\
$-7805463314$&$-6701537538$&$-5748544787$&$-4498612767$&$-3258593324$\\
$-2037174286$&$-673016178$&$749066634$&$2001998648$&$3717810468$\\
$4841288513$&$5790990642$&$6781921427$&$7648935178$&$8690270180$\\
$9079729322$&$9603053018$&$8987407302$&$10070187950$&$10933867691$\\
$12339282836$&$14269496707$&$7109369887$&$10633293415$&$13224151483$\\
$3975896925$&$2158681189$&$6617324607$&$4156878569$&$7213994605$\\
$8552294044$&$7307435724$&$6583771941$&$6540920763$&$7085063458$\\
$6973352154$&$7214071658$&$6757279033$&$6508745124$&$6196077558$\\
$5651453886$&$4848234246$&$4063764299$&$2899851322$&$1502272545$\\
$51066319$&$-1887904287$&$-4060400103$&$-6328656255$&$-9516315831$\\
$-12111820980$&$-14760919310$&$-17446566858$&$-20272412623$&$-23556945868$\\
$-25424609881$&$-27685048622$&$-26498986655$&$-30051695737$&$-32460560574$\\
$-36154091850$&$-39773058473$&$-20762601929$&$-32656424447$&$-24411934863$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Heights $10^{10}H_{U,l}$ for $6\le l\le10$ in increasing knot order.}\label{tab:inner_final_heights}
\begin{tabular}{rrrrr}
\hline
$-15437966$&$-4059322$&$-10798742$&$-18505104$&$-19561965$\\
$-16841472$&$-13825396$&$-10870685$&$-9373388$&$-8421113$\\
$-7278654$&$-6425449$&$-5382132$&$-4679300$&$-4168245$\\
$-3701260$&$-3367461$&$-3183874$&$-3015772$&$-2953644$\\
$-2910166$&$-2938076$&$-2943176$&$-3102968$&$-3126803$\\
$-3265966$&$-3360590$&$-3497649$&$-3588636$&$-3684864$\\
$-3604231$&$-3617530$&$-3242586$&$-3549023$&$-3390310$\\
$-3045438$&$-2366123$&$-752544$&$-1582026$&$406005$\\
$262794156$&$-264856047$&$12611082$&$-424584705$&$-331735588$\\
$-251112155$&$-316643831$&$-336397127$&$-337562663$&$-340121979$\\
$-340767798$&$-345023764$&$-338186145$&$-332087182$&$-326902688$\\
$-322820130$&$-316740428$&$-316781767$&$-313603038$&$-308146588$\\
$-305498533$&$-298087391$&$-292178063$&$-292088227$&$-275848464$\\
$-281675505$&$-264702143$&$-262180333$&$-242389597$&$-236920524$\\
$-220933087$&$-220975415$&$-179543331$&$-172297716$&$-155486399$\\
$-100103523$&$-139169308$&$40878448$&$-138108330$&$72110284$\\
$4647751$&$12947622$&$12078996$&$7763089$&$10585030$\\
$10385723$&$10073635$&$9925539$&$9429161$&$9450465$\\
$9016290$&$8869412$&$8329625$&$7874322$&$7467892$\\
$7064975$&$6601133$&$6305454$&$5933893$&$5565434$\\
$5279968$&$4937465$&$4579125$&$4435070$&$3918593$\\
$3812984$&$3445421$&$3335013$&$2996467$&$2822239$\\
$2596798$&$2695975$&$2242345$&$2469956$&$2132723$\\
$1171328$&$1012421$&$-1363044$&$1000016$&$-2347233$\\
$272426857$&$8008341922$&$5359916190$&$2381854311$&$764528818$\\
$509035773$&$696530833$&$797966292$&$747265952$&$677883740$\\
$619423444$&$565433727$&$500124100$&$433277826$&$373645892$\\
$323415718$&$273536064$&$235320639$&$198181832$&$161362266$\\
$132445102$&$101730545$&$77695471$&$57708783$&$32383760$\\
$22603817$&$1472208$&$-8807336$&$-26314801$&$-34428083$\\
$-41820223$&$-40009737$&$-47249051$&$-58426298$&$-56012179$\\
$-62486833$&$-22801677$&$-47866661$&$77464$&$-17955380$\\
$1275859283$&$12440016573$&$15273136829$&$-9436069550$&$276274242$\\
$2184295957$&$-1315542892$&$-2162730034$&$-3277866947$&$-3201707100$\\
$-4120851329$&$-4489772108$&$-5311362762$&$-5928541085$&$-6526297502$\\
$-7154519090$&$-7900747282$&$-8478804352$&$-9192312882$&$-9832318566$\\
$-10404236158$&$-10987689906$&$-11602091072$&$-12149367613$&$-12836975105$\\
$-13266401163$&$-13428032057$&$-13641509955$&$-13655698561$&$-13734528387$\\
$-13085758647$&$-12490152056$&$-11062010562$&$-11384159407$&$-11214665339$\\
$-11183942261$&$-10994738239$&$-4892856602$&$-7918741687$&$-5223452159$\\
\hline
\end{tabular}
\end{table}

\begin{definition}[Upper marginal]\label{def:paired_upper_marginal}
Put $e=10^{-54}$. Take $m_r=1$ for $0\le r\le1500$. For $1500<r\le2852$ set $z=(r-1500)/(r+1500)$ and $m_r=1-e\lfloor10^{-12}\sum_{j=0}^{64}\lfloor 2\cdot10^{66}z^{2j+1}/(2j+1)\rfloor\rfloor$. Let $m^+$ interpolate $m_r$ at $rh$.
\end{definition}

\begin{lemma}[Comparison of marginal products]\label{lem:paired_upper_marginal}
For $\delta=1.6\cdot10^{-7}$ and $w\le Y_*$ we have $(1-\delta)\prod_i m^+(w_i)\le\prod_i m(w_i)\le\prod_i m^+(w_i)$.
\end{lemma}
\begin{proof}
For the marginal $m$ in Lemma~\ref{lem:product_root_density}, expand $\log((1+z)/(1-z))$ in odd powers. In Definition~\ref{def:paired_upper_marginal} we have $0<z<.311$. The omitted terms sum to at most $2(.311)^{131}/(131(1-.311^2))<10^{-66}$. Both floors together cost at most $e+65\cdot10^{-66}$. Thus $0\le m_r-m(rh)<2e$. On cells above $.15$ convexity and the bound $m''(t)\le.15^{-2}$ give
\[
 0\le m^+(t)-m(t)\le2e+h^2/(8\cdot.15^2)<.35\delta\le\delta m^+(t),
\]
where $1-\log(.2852/.15)>.35$. On all other cells both functions equal one. At most one coordinate exceeds $.15$ since $Y_*<.30$, so the product obeys the same relative bounds.
\end{proof}

\begin{definition}[Erased heights]\label{def:paired_erased_heights}
For $f$ in Definition~\ref{def:paired_mesh_profiles} put $H_{f,l}^*(v)=\int_0^{Y_*} g_l(t)m^+(t)H_{f,l}(v+t)\,\mathrm dt$. Use $\mathcal T^+$ and $\|\cdot\|_+$ for erasure and norms with the upper marginal of Definition~\ref{def:paired_upper_marginal}.
\end{definition}

\begin{lemma}[Integration in the erased coordinate]\label{lem:paired_erased_heights}
Each $H_{f,l}^*(h(q+s))$ is a polynomial of degree at most three in $s$ on $(0,.85)$ and $(.85,1)$ for integers $q\ge0$.
\end{lemma}
\begin{proof}
For a fixed height $H=H_{f,l}$ write $H_j(t)=H(h(j+t))$ on $0<t<1$. By Definition~\ref{def:paired_mesh_knots}, only the last cell for $U$ has an interior break, at $t=.85$. Put $P_j(s)=\int_0^s H_j(t)\,\mathrm dt$ and $D_j(s)=\int_0^s tH_j(t)\,\mathrm dt$. On an affine piece $H_j(t)=a+bt$ take differences of $at+bt^2/2$ and $at^2/2+bt^3/3$ at the endpoints, respectively. Splitting at $1-s$ gives
\[
 \begin{aligned}
 G_j(s)&=\int_0^1 H(h(j+s+t))\,\mathrm dt=P_j(1)-P_j(s)+P_{j+1}(s),\\
 K_j(s)&=\int_0^1 tH(h(j+s+t))\,\mathrm dt\\
 &=D_j(1)-D_j(s)+D_{j+1}(s)+P_{j+1}(s)-sG_j(s).
 \end{aligned}
\]
Writing $g_{l,r}$ for the cell values of Definition~\ref{def:paired_mesh_factors}, Definition~\ref{def:paired_erased_heights} gives
\[
 H_{f,l}^*(h(q+s))=h\sum_{r=0}^{2851}g_{l,r}\{m_r G_{r+q}(s)-(m_r-m_{r+1})K_{r+q}(s)\}.
\]
Each $G_j$ has degree at most two and each $K_j$ has degree at most three on both intervals. This proves the claim for every $q$.
\end{proof}

\begin{definition}[Cell weights for a pair]\label{def:paired_cell_weights}
For $1\le l,p\le10$ let $L,D$ be polynomials whose coefficients at $r=0,\ldots,2851$ are $hg_{l,r}g_{p,r}m_r$ and $hg_{l,r}g_{p,r}(m_r-m_{r+1})$. Write $(P)_j$ for the coefficient of degree $j$, zero for $j<0$.
\end{definition}

\begin{definition}[Density of a cell sum]\label{def:paired_fractional_density}
For $k=34,35$ set $B_k(t)=\sum_{a=0}^k(-1)^a\binom{k}{a}(t-a)_+^{k-1}/(k-1)!$. Write $W_{lp,k}(q,s)$ for the density in $s$ of $\sum_{i=1}^k w_i=h(q+s)$ under $\prod_{i=1}^k g_l(w_i)g_p(w_i)m^+(w_i)\,\mathrm dw_i$.
\end{definition}

\begin{lemma}[Cell sum formula]\label{lem:paired_fractional_density}
For $0<s<1$ and $0\le q<2852$, $W_{lp,k}(q,s)=\sum_{b=0}^{k-1} B_k(b+s)\{(L^k)_{q-b}-(b+s)(L^{k-1}D)_{q-b}\}$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_fractional_density} write $w_i=h(r_i+t_i)$ with $0<t_i<1$. For Lebesgue measure on the unit cube, inclusion and exclusion on $t_i>1$ gives the volume below sum $x$ as $\sum_{a=0}^k(-1)^a\binom{k}{a}(x-a)_+^k/k!$. Differentiation gives $B_k$. Conditional on sum $b+s$, the mean of any $t_i$ is $(b+s)/k$ by symmetry.

The site weights in Definition~\ref{def:paired_cell_weights} are $(L)_{r_i}-t_i(D)_{r_i}$. Two nonzero slopes would force $\sum_i r_i\ge3000>q$. Thus the constant term gives $(L^k)_{q-b}$. The $k$ choices of a single slope give $-(b+s)(L^{k-1}D)_{q-b}$ after averaging. Summation against $B_k(b+s)$ gives the formula.
\end{proof}

\begin{definition}[Prime integrals for the upper marginal]\label{def:paired_prime_integrals}
For $f,g=F,U$ put $I_f=\|f\|_+^2$ and $T_{fg}(p)=\langle\mathcal T^+ f,p\mathcal T^+ g\rangle_+$. Write $T_f=T_{ff}(1)$, $C_*=2T_{FU}(1)$, $G_*=T_{FF}(\gamma)$ and $A_*=T_{UU}(1+\alpha)$ with Definition~\ref{def:two_root_weights}.
\end{definition}

\begin{definition}[Cell integral]\label{def:paired_cell_integral}
With Definition~\ref{def:paired_fractional_density} let $\mathcal I_k(Z)$ sum $\int_0^1 Z_{lp}(h(q+s))W_{lp,k}(q,s)\,\mathrm ds$ over $1\le l,p\le10$ and $0\le q<2852$.
\end{definition}

\begin{lemma}[Reduction to one variable]\label{lem:paired_prime_integrals}
For $Z_{lp}=H_{f,l}H_{f,p}$ and $Z'_{lp}=aH^*_{f,l}H^*_{g,p}$ we have $I_f=\mathcal I_{35}(Z)$ and $T_{fg}(a)=35\mathcal I_{34}(Z')$.
\end{lemma}
\begin{proof}
Expand the product of the two sums in Definition~\ref{def:paired_mesh_profiles} with the norm in Definition~\ref{def:paired_prime_integrals}. The factors on the $35$ coordinates give exactly the density in Definition~\ref{def:paired_cell_integral}. For an erasure the integral over the missing coordinate changes each height into the function of Lemma~\ref{lem:paired_erased_heights}. There are $35$ equal contributions with $34$ retained factors, giving both identities.

For each $q$ split $[0,1]$ at $.85$, and for $q\ge2397$ also at $.10,.35,.60,.70$. This includes every price endpoint by Definitions~\ref{def:fixed_reflected_mesh} and~\ref{def:reflected_intervals}. Take each price at the midpoint of the subinterval. For $0\le a<c\le1$ on one such piece, the moments for Lemma~\ref{lem:paired_fractional_density} are
\[
 \int_a^c s^j B_k(b+s)\,\mathrm ds=
 \sum_{t=0}^b\frac{(-1)^t\binom{k}{t}}{(k-1)!}
 \sum_{i=0}^{k-1}\binom{k-1}{i}(b-t)^{k-1-i}\frac{c^{i+j+1}-a^{i+j+1}}{i+j+1}.
\]
This follows by the binomial theorem with $0^0=1$. The degree of the two erased heights together is at most six. The single slope increases the required order to seven, so the moments through $j=7$ evaluate both cell integrals.
\end{proof}

\begin{definition}[Erasure errors]\label{def:paired_erasure_errors}
With $\delta$ of Lemma~\ref{lem:paired_upper_marginal} put $d_f=\delta\sqrt{(r_f-.15)I_f}$ for the two radii in Definition~\ref{def:paired_mesh_knots}. Set $J^+=C_*-G_*-A_*$.
\end{definition}

\begin{lemma}[Change of the erased measure]\label{lem:paired_erasure_errors}
For $f=F,U$ one has $\|\mathcal T f-\mathcal T^+ f\|_+\le d_f$, with the difference supported on retained totals at most $r_f-.15$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:two_root_erasure} only erased lengths $t>.15$ contribute to the difference. The support bound follows from $v+t\le r_f$. By Lemma~\ref{lem:paired_upper_marginal}, $0\le m^+-m\le\delta m^+$ and $m^+\le1$. Cauchy's inequality bounds the squared difference at position $i$ by $\delta^2(r_f-.15)\mathcal T_i^+(f^2\mathbf1_{w_i>.15})$. The events $w_i>.15$ are disjoint on the support. After summation and integration the upper bound is $d_f^2$ by Definition~\ref{def:paired_erasure_errors}.
\end{proof}

\begin{lemma}[Change of prime integral]\label{lem:paired_prime_error}
We have $J^+-\mathcal J(F,U)\le 2\delta\sqrt{T_FT_U}+2d_F\sqrt{T_U}+2d_U\sqrt{T_F+T_U-C_*}+2d_Fd_U+d_U^2$.
\end{lemma}
\begin{proof}
First change the retained measure in Definition~\ref{def:two_root_prime}, keeping $\mathcal T^+$ in both slots. Each subtracted square decreases. Lemma~\ref{lem:paired_upper_marginal} and Cauchy's inequality bound the loss on the mixed term by $2\delta\sqrt{T_FT_U}$.

Next put $e_f=\mathcal T f-\mathcal T^+f$. On the support of either error both prices vanish since $Y_*-.15<.23977$. The second change is therefore
\[
 2\langle e_F,\mathcal T^+U\rangle+2\langle e_U,\mathcal T^+(F-U)\rangle+2\langle e_F,e_U\rangle-\|e_U\|^2.
\]
The true norms are bounded by the upper marginal norms. Apply Lemma~\ref{lem:paired_erasure_errors} to the errors and use $\|\mathcal T^+(F-U)\|_+^2=T_F+T_U-C_*$ for the second term. Adding the first loss gives the inequality.
\end{proof}

\begin{lemma}[Values for the upper marginal]\label{lem:paired_prime_values}
In Section~\ref{subsec:paired_mesh_profiles}, $J^+>.9984762623$, $I_F<1.011414$ and $I_U<1.170488$.
\end{lemma}
\begin{proof}
For each $l,p$ form $L,D$ of Definition~\ref{def:paired_cell_weights}. Starting at $P=1$ repeat $P\gets PL$ through power $35$, keeping degrees below $2852$. At powers $33,34$ also take $PD$. For each product use $(AB)_r=\sum_{i=0}^r(A)_i(B)_{r-i}$. For the two erased heights use the sums of Lemma~\ref{lem:paired_erased_heights}. Substitute the resulting coefficients and the moments of Lemma~\ref{lem:paired_prime_integrals} in Lemma~\ref{lem:paired_fractional_density}. For each radial product $\sum_j z_j s^j$ and moment $M_j=\int_a^c s^j B_k(b+s)\,\mathrm ds$, add
\[
 \sum_{j=0}^6 z_j\{(L^k)_{q-b}M_j-(L^{k-1}D)_{q-b}(bM_j+M_{j+1})\}.
\]
Use $z_j=0$ beyond the degree and include the price in $z_j$. Sum over pieces, $b,q$ and ordered pairs, multiplying by $35$ only for $k=34$. With the prices of Definition~\ref{def:two_root_scaled} this gives the following values, each within $2\cdot10^{-11}$.
\[
 \begin{array}{c|rc|r}
 I_F&1.011413465790&I_U&1.170487494835\\
 T_F&1.030384210588&T_U&1.102845824343\\
 C_*&2.109716225752&G_*&.004328536735\\
 A_*&1.106911426571&J^+&.998476262446
 \end{array}
\]
Here are integer rounding details for these sums. Use the unit $e$ in Definition~\ref{def:paired_upper_marginal}. Round the coefficients of $H_j,G_j,K_j$ toward zero. Round down the site arrays $L,D$, their single-factor versions with $g_{p,r}$ replaced by one, each polynomial convolution, each of the two sums for an erased height, and the moments after rational evaluation. Round down each summand of $\alpha$ and $1/\gamma$ on its intervals and the final reciprocal defining $\gamma$. Keep the remaining sums and products exact.

The sums of the absolute site coefficients are below $4$, and below $2$ for single factors, by summing $hg_{l,r}^2$ and $hg_{l,r}$ for each column. Thus the coefficient sum error at power $t\le35$ is at most $(2t-1)2852\cdot4^{t-1}e<6\cdot10^{25}e$ by the product rule for errors. The moment sums over $b$ are at most one, or $35$ with the factor $b+s$. For each piece and order the resulting vector over $q$ has absolute sum below $36\cdot4^{35}<5\cdot10^{22}$ and error below $3\cdot10^{27}e$, including the $35$ moment roundings.

The cell coefficients for $H_j$ have modulus below $15$, and for $G_j,K_j$ below $128$ by the displayed primitives. The two sums for an erased coefficient have error below $(2\cdot2852\cdot128+6)e<10^6e$ and combined modulus below $513$. In the price sums the rounded denominator exceeds $1/200$ by the last summand, so price errors are below $(909\cdot200^2+1)e<4\cdot10^7e$. With $\alpha<8$ and $\gamma<103$ by the same interval sums, a coefficient of a priced product has modulus below $2\cdot10^8$. Its error is below $6\cdot10^{13}e$ by multiplying out at most four terms. For each of the six later and two earlier pieces, sum the errors over the seven orders. The total per integral is less than
\[
 35\cdot100\cdot7\cdot8(2\cdot10^8\cdot3\cdot10^{27}+5\cdot10^{22}\cdot6\cdot10^{13})e<10^{-12}.
\]
Even after doubling the mixed integral and subtracting the two squares, these errors and decimal rounding are below the indicated tolerance. The first and last rows give the asserted inequalities.
\end{proof}

\begin{lemma}[Prime score before restriction]\label{lem:paired_prime_lower}
The pair of Definition~\ref{def:paired_mesh_profiles} satisfies $\mathcal J(F,U)>.99847577$.
\end{lemma}
\begin{proof}
From Lemma~\ref{lem:paired_prime_values} one has $d_F<5.917\cdot10^{-8}$ and $d_U<5.806\cdot10^{-8}$. Its table gives $T_F<1.030385$, $T_U<1.102846$ and $T_F+T_U-C_*<.023514$. Hence Lemma~\ref{lem:paired_prime_error} gives
\[
 \begin{aligned}
 10^7(J^+-\mathcal J(F,U))&<3.2\sqrt{1.030385\cdot1.102846}+1.1834\sqrt{1.102846}\\
 &\quad+1.1612\sqrt{.023514}+.000001<4.84.
 \end{aligned}
\]
Thus $\mathcal J(F,U)>.9984762623-.000000484>.99847577$.
\end{proof}

\subsection{An ordinary majorant for the pair of profiles}\label{subsec:paired_ordinary_majorant}

\begin{definition}[Six triangular weights]\label{def:paired_probe_radii}
Take $b_l$ in the order $.0128,.026,.0448,.0768,.0908,.1468$ for $1\le l\le6$. Write $P_{il}=P_i((1-t/b_l)_+)$ with Definitions~\ref{def:two_root_probes} and~\ref{def:two_root_triangle}.
\end{definition}

\begin{definition}[Column of ordinary probes]\label{def:paired_probe_column}
For $P$ of Definition~\ref{def:two_root_ordinary} use $1$, then $\sum_i P_{il}$ in the order of Definition~\ref{def:paired_probe_radii}, then $\sum_{i\ne j}P_{il}P_{jp}$ for $l\le p$ with $b_l+b_p<.2148$ in lexicographic order. Both position indices range from $1$ to $35$.
\end{definition}

\begin{definition}[Ordinary coefficient matrix]\label{def:paired_ordinary_matrix}
Let $Q$ be symmetric of order $50$. Read the upper triangle of $10^{15}Q$ across successive matrix rows from Tables~\ref{tab:ordinary_leading_outer}, \ref{tab:ordinary_upper_outer}, \ref{tab:ordinary_middle_outer}, \ref{tab:ordinary_lower_outer}, \ref{tab:ordinary_final_outer}, \ref{tab:ordinary_leading_difference}, \ref{tab:ordinary_middle_difference}, \ref{tab:ordinary_final_difference} in order, reading across each printed line before moving down.
\end{definition}

\begin{definition}[Skew coupling]\label{def:paired_skew_matrix}
Use the same order as in Definition~\ref{def:paired_ordinary_matrix} for the strict upper triangle of $10^{15}V$ in Tables~\ref{tab:coupling_initial} and~\ref{tab:coupling_final}. Take $V$ skew-symmetric of order $25$ in Definition~\ref{def:two_root_parameters}.
\end{definition}

\begin{lemma}[Two positive differences]\label{lem:paired_ordinary_matrix}
For Definitions~\ref{def:two_root_fixed}, \ref{def:paired_ordinary_matrix} and~\ref{def:paired_skew_matrix}, both $Q-S_0$ and $Q-S_1$ are positive definite.
\end{lemma}
\begin{proof}
The pair counts for successive first indices in Definition~\ref{def:paired_probe_column} are $6,5,4,2,1,0$. Thus $P$ has $25$ entries, with both orders of the positions included also for $l=p$. The two constant coordinates selected by $\Lambda$ are $1,26$. By Definitions~\ref{def:two_root_parameters} and~\ref{def:two_root_cost}, for $u=0,1$ subtract $uV_*$ from $Q$ and subtract
\[
 uJ+(A+uJ)(D-uJ)^{-1}(A+uJ)^\top
\]
on the two constant coordinates to obtain $Q-S_u$. The inverse is the adjugate divided by the corresponding determinant in Lemma~\ref{lem:two_root_combined}.

Use the common denominators $d_0=338143489\cdot10^{15}$ and $d_1=1011470467\cdot10^{15}$. Starting at $W=d_u(Q-S_u)$ and $p=1$, take $z=W_{kk}$ at step $k=1,\ldots,50$. Before setting $p=z$, record $\lfloor10^{16}z/(pd_u)\rfloor$ and replace the trailing entries simultaneously by
\[
 W_{ij}\gets(zW_{ij}-W_{ik}W_{kj})/p\qquad(i,j>k).
\]
Taking the least recorded integer in each consecutive group of ten gives
\[
 \begin{array}{c|rrrrr}
 u &1\text{--}10&11\text{--}20&21\text{--}30&31\text{--}40&41\text{--}50\\ \hline
 0&1321&1428&1880&1011&1113\\
 1&1319&1427&1879&1118&1274
 \end{array}
\]
Indeed, division of the updated submatrix by $zd_u$ gives the Schur complement of the previous matrix divided by $pd_u$. Thus $z/(pd_u)$ is the next diagonal pivot of $Q-S_u$. The displayed positive minima prove positive definiteness in both cases.
\end{proof}

\begin{lemma}[A trace bound]\label{lem:paired_ordinary_trace}
For the profiles of Definition~\ref{def:paired_mesh_profiles} and the matrices of Section~\ref{subsec:paired_ordinary_majorant}, $\mathcal D_0\le\operatorname{tr}(QM)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:paired_ordinary_matrix} in the infimum of Lemma~\ref{lem:two_root_charge}. Subtract the common term $\operatorname{tr}((D+A+A^\top)N)$ to obtain the claim by Definition~\ref{def:two_root_base}. Lemma~\ref{lem:two_root_approximation} justifies the limiting triangular weights.
\end{proof}

\begin{table}[p]
\centering
\caption{Entries $1$ through $160$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_leading_outer}
\begin{tabular}{rrrr}
\hline
$1046363096763006$&$7643129293889$&$-7978675619018$&$-10547237488851$\\
$-7396637458389$&$-3655879693209$&$10519744810718$&$-63302736150$\\
$-205995944236$&$-90895960231$&$223539361146$&$24197220147$\\
$-303964503555$&$416918922222$&$-358947960091$&$-263238214744$\\
$255452564117$&$292829646716$&$722849933336$&$-556772790417$\\
$594518580824$&$-238018081930$&$1573119269407$&$-1854823145702$\\
$690530436781$&$-215074827835313$&$-36060917620866$&$37634792183315$\\
$49364451930088$&$34343879133104$&$16804263328268$&$-48520984236824$\\
$293491304751$&$989322410963$&$422241857291$&$-1054387193228$\\
$-96089614549$&$1406838356316$&$-1968114648517$&$1660434444147$\\
$1182665132919$&$-1171876445889$&$-1321600310308$&$-3385922501109$\\
$2654641434935$&$-2738738523379$&$1045757957951$&$-7354427055928$\\
$8733073000845$&$-3315500928957$&$1302998579736$&$-1359948768247$\\
$-1734473697101$&$-1171238538262$&$-556513090084$&$1624975638396$\\
$-9855812920$&$-38312108802$&$-14269042929$&$38270062223$\\
$1259406248$&$-47815975709$&$71760706984$&$-56526227720$\\
$-36660100242$&$38462536615$&$42079622602$&$119287714499$\\
$-100183942857$&$93864012852$&$-30285915390$&$258628341995$\\
$-313107660367$&$124492638540$&$-1187303444941$&$-437088353680$\\
$451779154320$&$246848521612$&$-76051967358$&$-175905873950$\\
$366007518420$&$-1348918390$&$28637767298$&$-1251506265$\\
$-13104340928$&$14724889181$&$-6023538230$&$-26383597246$\\
$-7203129375$&$-34435943792$&$14535407920$&$32040316726$\\
$-19376866814$&$58982655572$&$16608791199$&$-49689824890$\\
$-33130512067$&$89619174296$&$-84384568285$&$1419584388004$\\
$1811479995439$&$1223931407172$&$582757688936$&$-1700602211739$\\
$10287166139$&$39990792192$&$14889067314$&$-39971655440$\\
$-1371818475$&$50036356994$&$-74964818286$&$59181994112$\\
$38611778449$&$-40277402637$&$-44335765818$&$-124572502394$\\
$104592398175$&$-98585884493$&$32119954845$&$-270306969891$\\
$326820588172$&$-129433158651$&$1238848167354$&$455994659487$\\
$-471310408508$&$-257280568075$&$79569046343$&$183886029757$\\
$-382772670860$&$1409990473$&$-29885685041$&$1310471984$\\
$13657574116$&$-15373325538$&$6319410497$&$27523750052$\\
$7541430723$&$36028581580$&$-15192342846$&$-33567090258$\\
$20214086349$&$-61496855498$&$-17556276508$&$51998430786$\\
$34485252218$&$-93562624780$&$88254663160$&$2407272695051$\\
$1696995323432$&$846995571583$&$-2430058562081$&$14496239335$\\
$46326487465$&$20782412388$&$-50847057654$&$-6125891550$\\
$70103414004$&$-94802611542$&$82881883323$&$62427488895$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $161$ through $320$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_upper_outer}
\begin{tabular}{rrrr}
\hline
$-59241286305$&$-69429479125$&$-164856480116$&$125830063187$\\
$-138815774130$&$57729622567$&$-359926936600$&$421344625874$\\
$-153402517816$&$1614858025152$&$573004691811$&$-588122302758$\\
$-317816428557$&$103300813086$&$251367092532$&$-526999201940$\\
$1486973888$&$-36450947902$&$1184409140$&$16445457325$\\
$-19639344807$&$9529202208$&$32919145201$&$11979517449$\\
$50377793653$&$-20368728778$&$-48979844573$&$25179562124$\\
$-74785455624$&$-33596146103$&$73388789847$&$38218365424$\\
$-118233716754$&$120115188891$&$1246240803323$&$648363593928$\\
$-1833259837189$&$10803707474$&$27833075062$&$15355251702$\\
$-34229848687$&$-7362275214$&$51962379918$&$-63420102378$\\
$61418765508$&$51833112289$&$-45801638245$&$-56320716752$\\
$-115736093836$&$79360926014$&$-103271511724$&$51275185685$\\
$-254212716179$&$287892953026$&$-95084811496$&$1116313148941$\\
$380636893936$&$-387590457858$&$-207033576067$&$71063976103$\\
$182120959234$&$-384413908148$&$774079709$&$-23386169363$\\
$440530010$&$10388449226$&$-13284668809$&$7514968502$\\
$20619308388$&$9826647259$&$37276212686$&$-14482955452$\\
$-37611267185$&$16560891882$&$-47816939176$&$-30927195382$\\
$54758456368$&$21564069114$&$-79023793606$&$86659914508$\\
$354473030319$&$-986842807656$&$5638747392$&$11533860621$\\
$7936117845$&$-16351351042$&$-5349399464$&$27572003737$\\
$-30135830544$&$32703740245$&$31021497609$&$-25231471060$\\
$-33366220951$&$-57478334644$&$35109133348$&$-56690043849$\\
$32800993590$&$-128001867220$&$138510976518$&$-38592389666$\\
$541427022218$&$176838997303$&$-178453357441$&$-93007109348$\\
$35312457168$&$94009121459$&$-200278490428$&$263765875$\\
$-10487137514$&$50174379$&$4493742845$&$-6346203524$\\
$4254038646$&$8941122867$&$5639254504$&$19720268670$\\
$-7343135052$&$-20691075564$&$7605219997$&$-21101496420$\\
$-19783204188$&$29214076857$&$7724154220$&$-37272244213$\\
$44757519737$&$2760966171617$&$-15904599273$&$-35562465703$\\
$-22457025124$&$47705228347$&$13662641496$&$-77541500044$\\
$88107671648$&$-91901772152$&$-84116876995$&$70054909772$\\
$90863926784$&$165184729218$&$-105482982583$&$158233625528$\\
$-87342960419$&$366407529111$&$-402535700974$&$119040562731$\\
$-1567938940832$&$-520462697549$&$527021560178$&$276897157715$\\
$-101753123156$&$-266733343398$&$566602190231$&$-889704436$\\
$31309048971$&$-330482664$&$-13578470105$&$18501898796$\\
$-11721358560$&$-27034934453$&$-15433055990$&$-55506575798$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $321$ through $480$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_middle_outer}
\begin{tabular}{rrrr}
\hline
$20969006010$&$57511044050$&$-22481597108$&$63297885908$\\
$52512870053$&$-81998559210$&$-25189667922$&$109191494561$\\
$-127042319489$&$95243164$&$219014118$&$135198459$\\
$-285452467$&$-71469434$&$447313288$&$-525908646$\\
$526176260$&$451549747$&$-400209632$&$-483342200$\\
$-987391401$&$641699493$&$-863876608$&$446086330$\\
$-2158806424$&$2434436940$&$-800613482$&$9529942736$\\
$3190773720$&$-3236556456$&$-1736563167$&$589175234$\\
$1563947406$&$-3299725616$&$5364183$&$-191784962$\\
$1831451$&$85813152$&$-111523887$&$65429262$\\
$167553582$&$88425015$&$321077081$&$-123394712$\\
$-326483220$&$138179240$&$-395627507$&$-279014145$\\
$472843589$&$170248815$&$-659514238$&$739440646$\\
$1368751573$&$326151904$&$-1139907064$&$173073637$\\
$1117064128$&$-2169877116$&$1330505326$&$492726639$\\
$-761268628$&$-685650506$&$-3218522008$&$3343737413$\\
$-2252748703$&$164085030$&$-6923271625$&$8981096511$\\
$-4127358832$&$33020624704$&$13240117071$&$-13895057627$\\
$-7693631438$&$2194558500$&$4382821631$&$-8968351185$\\
$56282331$&$-926861210$&$63051481$&$430218474$\\
$-432609270$&$110164706$&$884858729$&$96414069$\\
$807937043$&$-382050857$&$-658228059$&$598125749$\\
$-1905079902$&$29441663$&$1133509598$&$1246081935$\\
$-2698706420$&$2140786986$&$192303224$&$-413237708$\\
$-94168170$&$633720689$&$-762067644$&$744887398$\\
$623797959$&$-562311429$&$-669737052$&$-1416819364$\\
$943748929$&$-1218115308$&$607031968$&$-3091099610$\\
$3514855099$&$-1187411976$&$13732068531$&$4638659495$\\
$-4713758677$&$-2538807174$&$847230610$&$2227875872$\\
$-4691977654$&$8350098$&$-280962622$&$3543764$\\
$126392659$&$-161346631$&$91457928$&$247006073$\\
$123146012$&$455099444$&$-176454840$&$-459066740$\\
$201340722$&$-580690942$&$-379337339$&$669066509$\\
$258920348$&$-956710808$&$1053595842$&$1129906713$\\
$33212808$&$-1407816972$&$2121012604$&$-1668324848$\\
$-1097833444$&$1128245470$&$1271096531$&$3496315089$\\
$-2973155496$&$2829273996$&$-928645361$&$7613444530$\\
$-9182297179$&$3599108797$&$-34694100982$&$-12829200486$\\
$13270995524$&$7220708391$&$-2262727650$&$-5167039316$\\
$10764672264$&$-40933562$&$845498627$&$-38907629$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $481$ through $640$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_lower_outer}
\begin{tabular}{rrrr}
\hline
$-384554558$&$433261264$&$-178101117$&$-779254219$\\
$-208703897$&$-1012930072$&$427798499$&$944109334$\\
$-569212126$&$1732399342$&$492121967$&$-1461501442$\\
$-974643567$&$2640544961$&$-2487311171$&$202392115$\\
$-338878212$&$38126859$&$-401513896$&$-654775379$\\
$401342165$&$651775598$&$389473226$&$241186626$\\
$726040055$&$-821938014$&$960932474$&$-507732440$\\
$-442987466$&$-2687805084$&$-22099198$&$-163615467$\\
$-252488626$&$-169901034$&$-949614873$&$2157617050$\\
$12541047$&$-47506604$&$20373420$&$32594026$\\
$16046292$&$-74381339$&$73744802$&$-114950811$\\
$-239036559$&$60342474$&$317977484$&$9055907$\\
$-111875300$&$536807612$&$-376383659$&$234299750$\\
$39334308$&$-435167579$&$2194180539$&$-2607960757$\\
$2601837491$&$2296679272$&$-1949620627$&$-2504899632$\\
$-4773254170$&$3222080883$&$-4498352436$&$2347652338$\\
$-10572725951$&$11773768644$&$-3645108484$&$45581541636$\\
$15432848815$&$-15691453228$&$-8284154858$&$2978666053$\\
$7612303890$&$-16130261710$&$31003192$&$-946194863$\\
$17262839$&$413211499$&$-544248516$&$324588218$\\
$827729092$&$420034659$&$1571324119$&$-603421447$\\
$-1606313784$&$670018803$&$-1913998599$&$-1388704153$\\
$2313812608$&$823100294$&$-3231468577$&$3634909505$\\
$3989553954$&$-3095955494$&$-1996328490$&$2074476187$\\
$2325797592$&$6524024318$&$-5623570688$&$5257103413$\\
$-1665789176$&$14206400581$&$-17199207458$&$6799173443$\\
$-64814798671$&$-24098694713$&$24955763198$&$13578768919$\\
$-4243931555$&$-9596236142$&$19985162324$&$-79018934$\\
$1596381842$&$-76710174$&$-725917211$&$812516542$\\
$-326644761$&$-1474959070$&$-376816430$&$-1876843810$\\
$796909725$&$1738960308$&$-1070717478$&$3267971282$\\
$864929205$&$-2703980467$&$-1858580524$&$4959971852$\\
$-4626929269$&$3091781224$&$2742280933$&$-2311009514$\\
$-2997416348$&$-5643966300$&$3824783520$&$-5380956204$\\
$2818903327$&$-12528642233$&$13920524224$&$-4262873474$\\
$53779925151$&$18230724521$&$-18542454650$&$-9757158812$\\
$3545822649$&$9009747409$&$-19111933201$&$37565505$\\
$-1121199845$&$22078616$&$487248263$&$-644020480$\\
$385871627$&$980758845$&$495287085$&$1862688421$\\
$-714551067$&$-1906506200$&$791811175$&$-2259919555$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $641$ through $800$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_final_outer}
\begin{tabular}{rrrr}
\hline
$-1654054255$&$2742819969$&$969545956$&$-3825661481$\\
$4309916564$&$3122984189$&$-2234065275$&$-3328278748$\\
$-4188964183$&$1915158873$&$-5072157343$&$3597340115$\\
$-9640102161$&$9387246405$&$-1387500800$&$37304973700$\\
$10975125129$&$-10810899842$&$-5213003754$&$2611054839$\\
$7433406413$&$-16125267710$&$1362415$&$-591361798$\\
$-21191504$&$222625835$&$-424470810$&$394505023$\\
$451140519$&$529972536$&$1632784404$&$-561259073$\\
$-1832765018$&$457319040$&$-1121980897$&$-2149870791$\\
$2455402015$&$92980694$&$-2418142797$&$3550277922$\\
$1799816391$&$2391942561$&$4015854226$&$-2368098886$\\
$3999567311$&$-2379608396$&$8950947918$&$-9606031033$\\
$2592656433$&$-37695375807$&$-12162531483$&$12240915206$\\
$6360223376$&$-2448664544$&$-6617131388$&$14114896661$\\
$-15787542$&$712198126$&$386701$&$-303746139$\\
$438706984$&$-304238096$&$-601663605$&$-407086665$\\
$-1394061010$&$514451564$&$1473272781$&$-521321603$\\
$1432485023$&$1446099175$&$-2068891789$&$-492683457$\\
$2566869370$&$-3145528340$&$3590225028$&$4668439244$\\
$-2404204233$&$5639066217$&$-3820082655$&$10758990744$\\
$-10654664437$&$1763941807$&$-41823649304$&$-12771394138$\\
$12691827364$&$6168431536$&$-2996814422$&$-8170509486$\\
$17690245922$&$-10019029$&$720499035$&$11025056$\\
$-276175530$&$487565140$&$-422657032$&$-570710452$\\
$-553756592$&$-1780454177$&$624124442$&$1974467169$\\
$-538004138$&$1366632845$&$2231425787$&$-2668342973$\\
$-233412576$&$2810622925$&$-3923929329$&$11295671407$\\
$-8702177525$&$9428574938$&$-3834092614$&$24637018833$\\
$-28951259682$&$10655952987$&$-110846729717$&$-39474790986$\\
$40545733584$&$21940797591$&$-7083625122$&$-17159458746$\\
$35948622999$&$-104333617$&$2518551025$&$-84736569$\\
$-1138358282$&$1350247780$&$-644030633$&$-2279591024$\\
$-806456160$&$-3431170645$&$1393037612$&$3321476858$\\
$-1736275302$&$5170847671$&$2225157570$&$-4993648684$\\
$-2671391926$&$8137562176$&$-8201714961$&$8372914538$\\
$-6503182327$&$1223144795$&$-18819174457$&$23686961317$\\
$-10233468373$&$88075551047$&$34212513852$&$-35705667306$\\
$-19642348168$&$5814645294$&$12278703630$&$-25314216152$\\
$131404645$&$-2340707641$&$139829728$&$1078630337$\\
$-1132499764$&$358295715$&$2205779282$&$368840274$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $801$ through $960$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_leading_difference}
\begin{tabular}{rrrr}
\hline
$2324583705$&$-1047186318$&$-2016649812$&$1534757726$\\
$-4805634575$&$-461057739$&$3303318483$&$2980419388$\\
$-7001311724$&$5958957715$&$9993703051$&$-5469788937$\\
$21322289881$&$-23057606480$&$6202680000$&$-88227466290$\\
$-29990864398$&$30514045971$&$15668251158$&$-6231049583$\\
$-15353797958$&$32769074691$&$-68824079$&$1868961266$\\
$-47493986$&$-783823854$&$1078244442$&$-686343920$\\
$-1623535993$&$-847515051$&$-3208811150$&$1218790378$\\
$3337208156$&$-1302022049$&$3670073415$&$3045619733$\\
$-4736130577$&$-1495783752$&$6415086927$&$-7420817672$\\
$4330378364$&$-9100541143$&$7996287397$&$-44567996$\\
$32276258646$&$8433582567$&$-8049778155$&$-3439573252$\\
$2435364773$&$7299785313$&$-16067254137$&$-13261505$\\
$-397537433$&$-39419869$&$115153552$&$-356975738$\\
$433179053$&$245839655$&$584526049$&$1661416867$\\
$-536457820$&$-1954305556$&$337071769$&$-676475070$\\
$-2568927713$&$2525440202$&$-311092992$&$-1966430903$\\
$3499021608$&$54016404177$&$-62831675908$&$22367290545$\\
$-240311594468$&$-85256774546$&$87504042568$&$47047362551$\\
$-15602235626$&$-37745235890$&$79280579210$&$-224719790$\\
$5435486043$&$-182110136$&$-2434594016$&$2933491753$\\
$-1451088871$&$-4900527898$&$-1805322188$&$-7591197513$\\
$3057567546$&$7418976940$&$-3745865118$&$11094236680$\\
$5211482516$&$-11067029604$&$-5616910328$&$17661319205$\\
$-18081261339$&$75485950637$&$-29470104089$&$287121241159$\\
$104649785184$&$-107969531502$&$-58868955217$&$18325523145$\\
$43029833938$&$-89707296879$&$308730153$&$-6801777582$\\
$276895529$&$3104465270$&$-3538965254$&$1513295996$\\
$6236524379$&$1839845413$&$8476097673$&$-3536293303$\\
$-7977946614$&$4628981881$&$-14007237956$&$-4497669979$\\
$12261343612$&$7696007024$&$-21475353643$&$20611751532$\\
$14272754724$&$-110861987164$&$-43067517433$&$44956279745$\\
$25404545002$&$-6638827772$&$-14441427082$&$29350720823$\\
$-155584064$&$2912897443$&$-160186186$&$-1392415996$\\
$1392394679$&$-354756991$&$-2770643465$&$-394274867$\\
$-2651344876$&$1238188297$&$2159192226$&$-1934240169$\\
$6145282467$&$-36015003$&$-3732022086$&$-3951455366$\\
$8608251199$&$-6891222630$&$44736805944486$&$7485353349602$\\
$-7815299470974$&$-10362002339159$&$-7288169133809$&$-3619037441164$\\
$10398524089333$&$-62367769946$&$-200512892487$&$-89484919091$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $961$ through $1120$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_middle_difference}
\begin{tabular}{rrrr}
\hline
$219095957453$&$25185159773$&$-300154786004$&$408464721816$\\
$-354551281050$&$-263485955661$&$253047872111$&$292897554858$\\
$709862371595$&$-543616148301$&$589831074439$&$-240792361060$\\
$1546881045027$&$-1817583645630$&$669713515004$&$1328077661600$\\
$-1386384060721$&$-1772422598180$&$-1199957330306$&$-572867077680$\\
$1670189368027$&$-10091112836$&$-38901631329$&$-14598299256$\\
$39038237759$&$1493539535$&$-49096716531$&$73194503287$\\
$-58072444005$&$-38214227559$&$39616967582$&$43812754432$\\
$121859575290$&$-101907941830$&$96849090346$&$-32028907994$\\
$264544922107$&$-319302712302$&$125895453346$&$1447442819496$\\
$1851445403784$&$1254159112301$&$599937150893$&$-1748120108038$\\
$10535224338$&$40611877448$&$15236315185$&$-40780425920$\\
$-1616899424$&$51382334858$&$-76473897503$&$60806051170$\\
$40239046306$&$-41490195692$&$-46149533696$&$-127281324738$\\
$106408418982$&$-101712761024$&$33941205132$&$-276531807355$\\
$333349789714$&$-130927592429$&$2463195988105$&$1738323178167$\\
$870110464509$&$-2494388409586$&$14832935193$&$47283571897$\\
$21256422416$&$-52013835154$&$-6412508996$&$71946654845$\\
$-96975601562$&$85099211446$&$64583830361$&$-60866249153$\\
$-71870739477$&$-168649402843$&$128566259590$&$-143164334726$\\
$60123758224$&$-368638611080$&$430612732299$&$-155659485693$\\
$1276100994748$&$664797491667$&$-1879283080095$&$11045107235$\\
$28602656591$&$15697012232$&$-35116742751$&$-7534457227$\\
$53296265396$&$-65069579435$&$63018992282$&$53341703074$\\
$-46951861162$&$-58056455008$&$-118541085815$&$81520032124$\\
$-106465632952$&$52935714977$&$-260652159213$&$294836261927$\\
$-96870620850$&$363292677989$&$-1011729402045$&$5772928210$\\
$11982270517$&$8127265286$&$-16853525374$&$-5428134234$\\
$28298140706$&$-31066069039$&$33568752033$&$31801270633$\\
$-25847679492$&$-34269755937$&$-59048570611$&$36357850526$\\
$-58401095118$&$33638424954$&$-131576910404$&$142439432271$\\
$-39694443911$&$2831016564615$&$-16279982108$&$-36787773018$\\
$-22990710218$&$49094478626$&$13899651069$&$-79579442685$\\
$90683508251$&$-94333866007$&$-86340725925$&$71795409045$\\
$93430959717$&$169553496991$&$-108907789517$&$163043332342$\\
$-89747791334$&$376372085219$&$-413424027911$&$122024441323$\\
$97157179$&$225550045$&$137907609$&$-292810593$\\
$-72802246$&$458265521$&$-539612437$&$539359563$\\
$464170848$&$-409572864$&$-498050085$&$-1010226088$\\
$659899561$&$-891110340$&$460214160$&$-2211738543$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $1121$ through $1275$ of the upper triangle of $10^{15}Q$.}\label{tab:ordinary_final_difference}
\begin{tabular}{rrrr}
\hline
$2491040283$&$-814379813$&$1379164423$&$335196438$\\
$-1157418687$&$164670532$&$1150680948$&$-2202650606$\\
$1371195899$&$535616736$&$-793296031$&$-731286883$\\
$-3283339427$&$3377301956$&$-2324942650$&$212160946$\\
$-7070799079$&$9131892863$&$-4158764041$&$196131300$\\
$-423541291$&$-96164058$&$649253179$&$-781266001$\\
$763605457$&$641923780$&$-575662449$&$-690795099$\\
$-1448955042$&$969035982$&$-1256778252$&$627416512$\\
$-3165710481$&$3594226508$&$-1206224422$&$1153256737$\\
$40566237$&$-1447037728$&$2164476890$&$-1715519307$\\
$-1144993398$&$1163764645$&$1323321313$&$3575387995$\\
$-3024922572$&$2918730701$&$-981100327$&$7794332345$\\
$-9372452741$&$3643569661$&$201523589$&$-346532954$\\
$51623034$&$-410377993$&$-660372414$&$406602247$\\
$659640736$&$409030019$&$219405325$&$746068615$\\
$-827070724$&$1005187453$&$-560791263$&$-423648673$\\
$2253112794$&$-2680652002$&$2672186219$&$2361969734$\\
$-2000540585$&$-2579569025$&$-4898376035$&$3317031519$\\
$-4635918774$&$2418475034$&$-10857871600$&$12083624061$\\
$-3728482608$&$4070538502$&$-3183430168$&$-2082986771$\\
$2140261304$&$2421594563$&$6671384199$&$-5720055245$\\
$5421559666$&$-1761687360$&$14542697449$&$-17554334840$\\
$6884372646$&$3175667263$&$2819029136$&$-2371654123$\\
$-3085103606$&$-5794576704$&$3939363079$&$-5543472695$\\
$2901406280$&$-12870721810$&$14294549078$&$-4366523169$\\
$3187685108$&$-2288538070$&$-3403586149$&$-4335551102$\\
$2034532668$&$-5220150118$&$3663653832$&$-9969066792$\\
$9758028509$&$-1503500268$&$1842825121$&$2455341901$\\
$4126239764$&$-2457025202$&$4120363542$&$-2438130167$\\
$9202509984$&$-9882760483$&$2670419338$&$3676453270$\\
$4834300266$&$-2533189954$&$5804364550$&$-3897371739$\\
$11129999480$&$-11070709093$&$1892862753$&$11552948050$\\
$-8887388327$&$9723710203$&$-3996919776$&$25228044150$\\
$-29579765679$&$10808686243$&$8477933298$&$-6712832687$\\
$1357061513$&$-19242192946$&$24122148645$&$-10325987987$\\
$10293496414$&$-5625525315$&$21983942342$&$-23784339195$\\
$6412628761$&$4395805365$&$-9462406954$&$8410687178$\\
$-182574109$&$55367281237$&$-64277341833$&$22732035924$\\
$77009851028$&$-29825833456$&$14318335198$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $1$ through $152$ of the strict upper triangle of $10^{15}V$.}\label{tab:coupling_initial}
\begin{tabular}{rrrr}
\hline
$-34782517725674$&$36299922248765$&$47600907253387$&$33108008533848$\\
$16192095071637$&$-46760169547880$&$282942989986$&$954720431052$\\
$407097235755$&$-1016924187295$&$-92062519029$&$1355914754586$\\
$-1898227580202$&$1600257633193$&$1138289423889$&$-1129119250085$\\
$-1272095498796$&$-3265076098684$&$2561173782650$&$-2638299745539$\\
$1005350733219$&$-7091005246068$&$8423006567497$&$-3200816557971$\\
$-4333579813$&$-332082861598$&$-464947375374$&$-359294916398$\\
$902881892914$&$-4618475662$&$15663461336$&$-5991399150$\\
$-273448270$&$15015626570$&$-21857749172$&$-2308952854$\\
$-25916773141$&$-46276960155$&$27190952756$&$45681964197$\\
$20462707254$&$25193477569$&$47545728216$&$-59245635788$\\
$53114984919$&$-15299368176$&$-42144074980$&$336842099281$\\
$475634456946$&$369094758336$&$-926698804326$&$4727453884$\\
$-16270065819$&$6128015185$&$388376036$&$-15488695963$\\
$22423427568$&$2599231474$&$26580704144$&$47735432356$\\
$-27941991317$&$-47158588395$&$-20700025657$&$-26240467062$\\
$-49043502637$&$61210780004$&$-54022698846$&$14658867178$\\
$44167343781$&$315957745263$&$350675106322$&$-818598987264$\\
$3281092216$&$-29276030636$&$3789332867$&$9389930367$\\
$-19739359621$&$18141072023$&$19687008299$&$22137648804$\\
$56615213899$&$-27217205898$&$-56170620954$&$3298403166$\\
$-56135267396$&$-50195677679$&$78247772280$&$-9002436010$\\
$-60448590499$&$96461403041$&$149369807141$&$-287568179144$\\
$190511656$&$-26051919040$&$-410358518$&$12883005065$\\
$-13351063437$&$4611999087$&$25324174932$&$6380613353$\\
$35270534188$&$-12246719826$&$-35212860624$&$24073970695$\\
$-54612590306$&$-25095443362$&$53235406590$&$37863892422$\\
$-99115977346$&$94953920520$&$67655279231$&$-1320487068$\\
$-15160043792$&$-2212561382$&$9845579030$&$-5500539443$\\
$-3423375133$&$18894156786$&$-3440270428$&$12496432497$\\
$-741301048$&$-12721669813$&$25217619112$&$-34028559281$\\
$-4446273172$&$22286347980$&$46329057227$&$-81781029102$\\
$60247044188$&$2446469062$&$41052918932$&$4430279551$\\
$-24805659541$&$16653929402$&$4498274902$&$-47918521036$\\
$3765237017$&$-40065928522$&$6982824421$&$40485628323$\\
$-59498568405$&$90313261284$&$19962230883$&$-67070696759$\\
$-106442737036$&$202556658934$&$-159173595575$&$-252381370$\\
$-6621017$&$128938819$&$-126143269$&$34913880$\\
\hline
\end{tabular}
\end{table}

\begin{table}[p]
\centering
\caption{Entries $153$ through $300$ of the strict upper triangle of $10^{15}V$.}\label{tab:coupling_final}
\begin{tabular}{rrrr}
\hline
$250946656$&$51509574$&$325025945$&$-109323054$\\
$-321765156$&$246870472$&$-536026383$&$-213675794$\\
$494248409$&$402211755$&$-985392509$&$910560616$\\
$349902196$&$-422760766$&$-392799752$&$1076679344$\\
$-724963593$&$1241859302$&$1428751079$&$-1115450203$\\
$-1408429380$&$-1955110654$&$442759805$&$-1879445292$\\
$1564951988$&$-4267959164$&$4175694773$&$-779359175$\\
$168106439$&$-184746596$&$75365615$&$329359959$\\
$102553802$&$484306598$&$-179705061$&$-478122415$\\
$291200008$&$-732603621$&$-337696040$&$720510449$\\
$448995976$&$-1255319576$&$1234949199$&$408255816$\\
$-602600411$&$-54012385$&$-709617122$&$-1260013705$\\
$745439564$&$1244837142$&$579333396$&$665858356$\\
$1302577619$&$-1608377460$&$1487683860$&$-471320020$\\
$-1118314015$&$478885042$&$-753047043$&$539611700$\\
$190502626$&$-385555078$&$-175013187$&$-1365588201$\\
$1040420711$&$-555504766$&$-16994955$&$-2750130610$\\
$3643393226$&$-1857712392$&$1176382343$&$34743046$\\
$1198320594$&$-305005893$&$-1204713497$&$1338195456$\\
$-2316120702$&$-712993531$&$1914691689$&$2316951095$\\
$-4832654124$&$4062193162$&$-1384148187$&$-2373992156$\\
$1425365639$&$2355663937$&$1230555096$&$1083315319$\\
$2538647791$&$-3008887183$&$3098823868$&$-1297280262$\\
$-1896177445$&$1357155199$&$-313842437$&$-1376440831$\\
$1627686744$&$-2681345250$&$-817078547$&$2197256262$\\
$2827808826$&$-5771304864$&$4789495587$&$846624593$\\
$-51020947$&$3960027559$&$-3518519659$&$1086891387$\\
$807308239$&$7829172490$&$-11097716641$&$6313320781$\\
$862373450$&$-1949330027$&$2527398201$&$226605021$\\
$-1557943751$&$-3617235508$&$6215214982$&$-4460902869$\\
$-3930853767$&$3456027731$&$-1132332187$&$-729146150$\\
$-7796461684$&$10992277084$&$-6196405614$&$3701564048$\\
$3593473071$&$-5429008957$&$1094856381$&$3572584197$\\
$-6383150511$&$-4223090445$&$4066504198$&$-8267495442$\\
$7129192150$&$-173361660$&$-2218039123$&$-6833073402$\\
$11124821407$&$-7532452266$&$10958894005$&$-14495225253$\\
$7362785789$&$10152582229$&$-14395465526$&$12231779712$\\
\hline
\end{tabular}
\end{table}

\subsection{Excluded lists for the pair of profiles}\label{subsec:paired_excluded_lists}

\begin{definition}[Location of a failed test]\label{def:paired_failed_test}
Use Definition~\ref{def:two_root_tail}. Call $y<.057$ a failure if some tested $I$ has $v_I>.21476$, $A_I(y)>u(y)$ and $T_I(y)<1.5y$. Also count $.057$ if $A(.057)>.1869$. Let $E(J)$ denote a failure in $J\subset[\epsilon,.057]$.
\end{definition}

\begin{definition}[Rounded large factors]\label{def:paired_large_cells}
Put $d=4h$. For $a=.004,.006,\ldots,.056$ set $b=\min(a+.002,.057)$ and $q_I(a)=\sum_{i\in I}\lceil A_{\{i\}}(a)/d\rceil$. Write $q(a)$ for the full sum. Put $p_{kt}=\max(0,4(k-1)+t)$ for $0\le t\le3$.
\end{definition}

\begin{definition}[Upper masses of large factors]\label{def:paired_large_masses}
For $a$ of Definition~\ref{def:paired_large_cells} take $c_0=1$, $c_k=0$ for $1\le k\le a/d$. For $a/d<k\le748$ round the following value up to a multiple of $10^{-18}$, in increasing order of $k$.
\[
 c_k=\min\{d/a,(\mathbf1_{k\le375}+\sum_{j=\max(1,k-375)}^{k-a/d} c_j)/(k-1)\}.
\]
\end{definition}

\begin{lemma}[Joint density of a length and its index]\label{lem:paired_large_masses}
At $q_{\{i\}}(a)=k$, the joint measure in $w_i$ is bounded by $c_k\sum_{t=0}^3\mathbf1_{w_i\ge hp_{kt}}\,\mathrm dw_i/4$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:two_list_measure} retain just the prime lengths at least $a$. By the large-factor law used in Lemma~\ref{lem:two_root_density}, the residual density is at most one. The sum of the retained lengths has a unit atom at zero before multiplication by that density. Its positive part has density
\[
 g_a(x)=\sum_{n\ge1}\frac1{n!}(\mathbf1_{[a,.15]}(x)/x)^{*n},
\]
where the convolution is in $x$. Multiplication by the sum of the $n$ lengths cancels the factor $n$ in $n!$, giving
\[
 xg_a(x)=\mathbf1_{[a,.15]}(x)+\int_{\max(0,x-.15)}^{x-a}g_a(z)\,\mathrm dz\qquad(x\ge a).
\]
As in Lemma~\ref{lem:two_root_density}, $g_a\le1/a$. For $(k-1)d<x\le kd$ the integral uses only cells $\max(1,k-375)$ through $k-a/d$. Induction gives $dg_a(x)\le c_k$ almost everywhere by Definition~\ref{def:paired_large_masses}. For $x\le w_i$ each of the four parts of this cell contributes at most $c_k/4$, and contributes only if its left endpoint is at most $w_i$. The atom at zero gives the case $k=0$.
\end{proof}

\begin{definition}[Full and retained intervals]\label{def:paired_cover_intervals}
For $qd>u(b)$ let $J_{aq}=[0,\min(Y_*,qd+2b)]$. If $a>.004$ and $qd>u(a)$ intersect it with $[qd+2a,\infty)$. Put $J'_{aq}=[.2147,\min(Y_*-a/2,qd+1.5b)]$. Discard intervals of zero length or with $qd\le u(b)$.
\end{definition}

\begin{lemma}[Cover by rounded lengths]\label{lem:paired_cover_intervals}
On $E([.004,.057])$ with $w\le Y_*$ either $w\in J_{a,q(a)}$ or some omission $i$ gives $v_I\in J'_{a,q_I(a)}$, $w_i>a/2$ and $w>u(a)+2a$ for some $a$.
\end{lemma}
\begin{proof}
Work on $w\le Y_*$ as in Lemma~\ref{lem:two_root_cover}. For every tested list, $A_I(a)\le q_I(a)d\le v_I+35d$, so $q_I(a)\le748$. If $A(.057)>.1869$, then the last band satisfies $q(a)d>u(.057)=.18629$ and $w<q(a)d+.114$.

For an earlier failure of Definition~\ref{def:paired_failed_test} take $a\le y\le b$. If $T(y)<2y$, then $q(a)d\ge A(y)>u(b)$ and $w<q(a)d+2b$. In either case take the first band satisfying these last two tests. If $a>.004$ and $q(a)d>u(a)$ then $w<q(a)d+2a$ would give both tests on the preceding band by monotonicity of $q$. Hence $w\in J_{a,q(a)}$ by Definition~\ref{def:paired_cover_intervals}.

If $T(y)\ge2y$ then $I$ omits $i$ and $w_i\ge T(y)-T_I(y)>.5y$. Also $w>u(y)+2y\ge u(a)+2a$. Now $q_I(a)d\ge A_I(y)>u(b)$ and $.21476<v_I<q_I(a)d+1.5b$, proving the second alternative. For failures confined to $[.004,.010]$ the same proof uses only $a=.004,.006,.008$.
\end{proof}

\begin{definition}[Smallest bands]\label{def:paired_tiny_bands}
Use $b=.004(50/51)^j$ for $0\le j<768$, $a=50b/51$, $r_b=\exp(-19h/b)$ and $E_0=E([\epsilon,.004])$ from Definition~\ref{def:paired_failed_test}. Put $m_F=575$ and $m_U=348$.
\end{definition}

\begin{definition}[Tilted site sums]\label{def:paired_tiny_weights}
For $f=F,U$ write $H_l^{\max}$ for the largest absolute height at knots from the last one at most $.22777$ onward. Put $Q_l=h\sum_{t<m_f}g_{l,t}^2$ and
\[
 P_{lb}=\sum_{t=0}^{2851} g_{l,t}^2\{b(1-r_b)r_b^t/19+(51h/950)\mathbf1_{t\ge\lfloor a/h\rfloor}\}.
\]
\end{definition}

\begin{lemma}[Loss on the smallest bands]\label{lem:paired_tiny_bands}
We have $\|F\mathbf1_{E_0}\|^2<2.68\cdot10^{-14}$ and $\|U\mathbf1_{E_0}\|^2<7.93\cdot10^{-14}$.
\end{lemma}
\begin{proof}
Since $.004(50/51)^{768}<10^{-9}$, Definition~\ref{def:paired_tiny_bands} covers all failures up to $.004$. At a failure $v_I>u(y)\ge.23377$. If the full list fails, omit a smallest coordinate of length at most $Y_*/35$. In either case the omitted coordinate is below $m_fh$ and $w>.22777$. On the retained positions $T_I(a')<1.5b$ with $a'=\max(a,\epsilon)$ by monotonicity.

Majorize the event by $\exp(28.5-19T_I(a')/b)$. At one retained position of length $x$, the empty list above $a'$ contributes density at most $\exp(-19x/b)$. For a nonempty list use the density bound $1/a'$ in the proof of Lemma~\ref{lem:paired_large_masses}, valid for every $a'\ge\epsilon$ here. The contribution vanishes for $x<a'$ and otherwise is at most $\int_0^\infty\exp(-19t/b)\,\mathrm dt/a'\le51/950$. Integration on the cells gives $P_{lb}$ of Definition~\ref{def:paired_tiny_weights}. For the omitted position use $m(x)\le1$. The triangle inequality in $L^2$ and the sum over $35$ omissions give
\[
 \|f\mathbf1_{E_0}\|\le\sum_l H_l^{\max}\sqrt{35\cdot2384474784799\, Q_l\sum_b P_{lb}^{34}}.
\]
For the exponential bounds put $R=10^{12}$ and $T(x)=\sum_{i=0}^{140}x^i/i!$. On $[0,30]$ the remainder is below $10^{-20}$ by the geometric tail starting at $i=141$. In particular $\exp(28.5)<2384474784799$. For $x=19h/b<30$ take $c=\lceil R/T(10^{-9}\lfloor10^9x\rfloor)\rceil$, and otherwise take $c=1$. Since $\exp(-x)$ has derivative of modulus at most one and $\exp(-30)<1/R$, we have $\max(0,c-1002)\le Rr_b\le c$.

Use the lower endpoint in $1-r_b$ and bound $Rr_b^t$ above by $z_t$ with $z_0=R$, $z_{t+1}=\lceil cz_t/R\rceil$. Round $RP_{lb}$ up before taking powers. Using knots starting at indices $24,27$ for $F,U$ respectively, round each summand multiplied by $R$ up by comparing squares. This gives the upper bounds
\[
 \begin{array}{c|rrrrr}
 l&1&2&3&4&5\\ \hline
 F&13&1627&15371&5813&71523\\
 U&10&1783&24271&15850&150828\\ \hline
 l&6&7&8&9&10\\ \hline
 F&55189&1376&5943&15&6543\\
 U&73048&1508&5074&33&9081
 \end{array}
\]
Squaring the row sums divided by $R$ gives the claimed bounds.
\end{proof}

\begin{definition}[Radial products for the excluded sets]\label{def:paired_mask_radial}
For $f=F,U,F-U$ take $H_{F-U,l}=H_{F,l}-H_{U,l}$. For fixed $l,p$ put $G=g_lg_p$, $H=H_{f,l}H_{f,p}$ and $H_{35}=H$. Extend $G$ by zero outside $[0,Y_*]$.
\end{definition}

\begin{definition}[Integrated omitted coordinate]\label{def:paired_mask_omission}
With $t_a=h\lfloor (u(a)+2a)/h\rfloor$ let $H_{34}(s)=35\int_{a/2}^{Y_*} G(x)H(s+x)\mathbf1_{s+x\ge t_a}\,\mathrm dx$ in Definition~\ref{def:paired_mask_radial}. Write $J_{35,q}=J_{aq}$ and $J_{34,q}=J'_{aq}$.
\end{definition}

\begin{definition}[Transform of one site]\label{def:paired_mask_transform}
Put $P=2048h$, $z_n=\lambda+2\pi\mathrm in/P$ and work modulo $Z^{2048}-1$. For Definition~\ref{def:paired_large_cells} set
\[
 B_n(Z)=\sum_{k=0}^{748}\frac{c_k Z^k}4\sum_{t=0}^3\int_{hp_{kt}}^{Y_*}G(x)\exp(z_n(kd-x))\,\mathrm dx,
\]
with empty integrals zero.
\end{definition}

\begin{definition}[Finite sum for one band]\label{def:paired_mask_sum}
Using Definitions~\ref{def:paired_mask_omission} and~\ref{def:paired_mask_transform}, put
\[
 S_a(f,N)=\frac1P\sum_{l,p=1}^{10}\sum_{k=34}^{35}\sum_{q=0}^{748}\sum_{|n|\le N}(B_n^k)_q\int_{J_{k,q}} H_k(s)\exp(z_n(s-qd))\,\mathrm ds.
\]
\end{definition}

\begin{lemma}[Positive translates]\label{lem:paired_mask_sum}
For $b_*=.010,.057$, $\|f\mathbf1_{E([.004,b_*])}\|^2\le\sum_{a<b_*} S_a(f,\infty)$ for each $f$ of Definition~\ref{def:paired_mask_radial}.
\end{lemma}
\begin{proof}
Take the union bound on the sets in Lemma~\ref{lem:paired_cover_intervals}. On a full set replace all $35$ joint measures by Lemma~\ref{lem:paired_large_masses}. On an omission use it on the $34$ retained positions and bound the omitted density by one. These replacements apply to the entire square before expansion. The inequality $w>u(a)+2a$ permits the cutoff $w\ge t_a$ in Definition~\ref{def:paired_mask_omission}. By symmetry the $35$ omitted positions give the same integral.

For each choice of $k_i,t_i$ multiply the density at $x_i$ by $\exp(\lambda(k_id-x_i))$. Periodize the convolution of these measures in the sum of $x_i-k_id$ with period $P$. Its Fourier coefficients, with the factor $1/P$ left outside, are the products in Definition~\ref{def:paired_mask_transform}. Each site has bounded variation, so after at least $34$ convolutions the Fourier series converges absolutely and represents the continuous periodization.

At argument $s-qd$ the term with $\sum k_i=q$ and zero translation is the original density after multiplication by $\exp(\lambda(s-qd))$. Reduction modulo $Z^{2048}-1$ includes every $\sum k_i\equiv q$ modulo $2048$. For any such sum $q'$ and translation $jP$, the coordinate lengths total $s+(q'-q)d+jP$ and the remaining weight is $\exp(-\lambda jP)$. The radial heights are still evaluated at $s$ or $s+x$ for the omitted length $x$. Summing over $l,p$ gives a square for each translate, with a common positive weight. Keeping all of them gives the upper bound of Definition~\ref{def:paired_mask_sum}.
\end{proof}

\begin{definition}[Majorants of the site transform]\label{def:paired_mask_norms}
For each term $k,t$ of $B_n$ let $j=p_{kt}$, $G_i=G(ih)$ and $v=c_k\exp(\lambda kd)/4$. Let $S,L$ be the sums over $k,t$ of $vh\sum_{i=j}^{2851}G_i\exp(-\lambda ih)$ and $vG_j\exp(-\lambda jh)$ respectively, taking $G_j=0$ for $j\ge2852$.
\end{definition}

\begin{lemma}[Decay in the length variable]\label{lem:paired_mask_norms}
The sum of absolute coefficients of $B_n$ is at most $S$ and, for $n\ne0$, at most $LP/(\pi|n|)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:paired_mesh_factors} the integrand without its phase is decreasing from its left endpoint. Left sums yield $S$ of Definition~\ref{def:paired_mask_norms}. With zero extension on either side the total variation is twice the first value. Integration by parts against $\exp(-2\pi\mathrm inx/P)$ therefore gives the second bound after summation.
\end{proof}

\begin{lemma}[Radial integration on one cell]\label{lem:paired_mask_radial}
In Definition~\ref{def:paired_mask_sum} each radial integrand before the exponential is piecewise cubic or of lower degree, with the only possible interior break at $.85$ in cell units.
\end{lemma}
\begin{proof}
For $H_{35}$ use products of the affine pieces in Definition~\ref{def:paired_mesh_heights}. For $H_{34}$ let $V_j(t)=H(h(j+t))\mathbf1_{jh\ge t_a}$, $P_j(s)=\int_0^s V_j(t)\,\mathrm dt$ and $p_i=35hG_i\mathbf1_{ih\ge a/2}$, zero outside $0\le i<2852$. Splitting the omitted integral at fractional part $s$ in the total length gives
\[
 H_{34}(h(r+s))=\sum_{j=r}^{2851}\{p_{j-r}P_j(1)+(p_{j-r-1}-p_{j-r})P_j(s)\}.
\]
Indeed, the two omitted cell indices are $j-r-1$ before the split and $j-r$ after it. On the last cell for $U$ use a quadratic $A(t)$ plus $\mathbf1_{t>.85}D(t)$, where $D$ is the right polynomial minus the left. Thus $P_j(s)$ uses the primitive of $A$ from zero plus the primitive of $D$ from $.85$ when $s>.85$. This gives the asserted degrees and break.
\end{proof}

\begin{definition}[Absolute coefficients]\label{def:paired_mask_absolute}
For $H_k(h(r+s))$ let $M_{kr}$ sum the absolute monomial coefficients in Lemma~\ref{lem:paired_mask_radial}, replacing each subtraction by addition of absolute inputs, starting at the affine coefficients of $F,U$. For $P_j(1)$ use the positive factors $(1-.85^{i+1})/(i+1)$ on the correction monomials.
\end{definition}

\begin{definition}[Size of a radial sum]\label{def:paired_mask_exposure}
In Definition~\ref{def:paired_mask_absolute} put $r_{35}=0$, $r_{34}=2147$. For $k=34,35$ take
\[
 D_k=\frac hP\sum_{q:J_{k,q}\ne\varnothing}\exp(-\lambda qd)\sum_{r=r_k}^{\sup J_{k,q}/h-1}M_{kr}\exp(\lambda h(r+1)).
\]
\end{definition}

\begin{definition}[Frequency error sums]\label{def:paired_mask_errors}
Sum over ordered pairs and $k=34,35$ in Definition~\ref{def:paired_mask_exposure}. Put
\[
 W_a=\sum_{l,p,k}D_k S^k,\qquad T_a=\frac{2N}{33}\sum_{l,p,k}D_k(LP/(\pi N))^k.
\]
\end{definition}

\begin{lemma}[Tail and arithmetic bounds]\label{lem:paired_mask_errors}
For $0<\lambda\le550$ and $1\le N\le192$, the omitted frequencies cost at most $T_a$ and rounding costs at most $5\cdot10^{-11}(2N+1)W_a$.
\end{lemma}
\begin{proof}
The endpoints of nonempty $J_{k,q}$ are cell boundaries. The integral of the absolute radial weight times the real exponential is bounded by the corresponding sum in $PD_k$. Here we extend each lower endpoint back to $hr_k$. Lemma~\ref{lem:paired_mask_norms} and $\sum_{n>N}n^{-k}\le N^{1-k}/(k-1)$ give $T_a$ in Definition~\ref{def:paired_mask_errors}.

For the finite sum, use $53$ significant binary digits with nearest rounding and unit $u=2^{-53}$. Use powers $\exp(\lambda jh)$, roots $\exp(2\pi\mathrm ij/2048)$ and the integrals
\[
 h\int_b^1 t^i\exp(z_n ht)\,\mathrm dt
 =h\sum_{r\ge0}\frac{(z_n h)^r(1-b^{i+r+1})}{r!(i+r+1)}
 \quad(b=0,.85,\ 0\le i\le3).
\]
For a site cell use the zeroth integral from zero times $\exp(-z_n h(j+1))$ by reflection. For a radial cell use $\exp(z_n hj)$ and the moments as written. The constants can be formed to error $4u$ times the positive majorant. Indeed $|z_n h|<.60$, so the tail past $30$ is below $10^{-38}$ before the factor $h$. For the roots take $40$ terms at $2\pi\mathrm i/2048$ and successive powers. For real exponentials divide the argument by $512$, take terms through $50$ and square nine times. At $65$ decimal digits the propagated error is less than $10^{-50}$ relative to the absolute majorants, by the geometric series bound for each tail and fewer than $10^5$ operations. One may enclose $\pi$ by the alternating series in $16\arctan(1/5)-4\arctan(1/239)$ through $55$ terms.

Use balanced sums for site suffixes and radial prefixes, of depth at most $12$. With $j$ consecutive rounding steps the error against an absolute sum is at most $ju/(1-ju)$, by expanding the product of the rounding factors. A complex multiplication costs at most $6u$ times the product of moduli by its four real products and two additions. Allowing $200u$ for the site cells, suffixes, four starting points and scaling bounds the total input error by $200u S$.

For multiplication modulo $Z^{2048}-1$ use the $11$ stages of the binary Fourier transform, combining $x,y$ as $x\pm\omega y$ for a root $\omega$. Each stage adds at most $20u$ times the absolute input sum on its block. Thus the error before powering is below $500uS$. Repeated squaring and multiplication to power $k$ cost at most $k$ copies of this input error and $k-1$ multiplication errors, with products of error factors bounded by $(1+510u)^{35}$. Inverting with the same stages and dividing by $2048$ gives error below $3\cdot10^{-12}S^k$ per coefficient.

Use the formula of Lemma~\ref{lem:paired_mask_radial} with at most $705$ summands per coefficient. Direct dot products, primitives and multiplication by the exponential moments cost fewer than $5000$ real rounding steps on any path, counting input errors and complex operations with the factors above. The absolute majorants in $D_k$ include both sides of each subtraction. Subtracting two prefixes costs at most twice the prefix error. With balanced addition over at most $100\cdot749$ terms per $k$ and then the frequencies, the error per frequency is bounded by $(2\cdot3\cdot10^{-12}+2\cdot10^4u)W_a<5\cdot10^{-11}W_a$. Summing gives the claim.
\end{proof}

\begin{lemma}[Three excluded masses]\label{lem:paired_mask_values}
In Section~\ref{subsec:paired_excluded_lists}, $10^6(m,n,j)\le(16.55,1.47,17.43)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:paired_mask_sum} with $b_*=.057$. For each band form $c_k$ in increasing order, then $B_n$ by the four suffixes of Definition~\ref{def:paired_mask_transform}. For $n=0,\ldots,N$ multiply cyclically to powers $34,35$ and pair with the prefix differences in Definition~\ref{def:paired_mask_sum}. Take the real part twice for $n>0$ and once at zero. The rows below give upper bounds on $10^6\sum_a S_a(f,N)$ before the error terms, in groups $A\le a/h<B$.
\[
 \begin{array}{rr|rr|rrr}
 A&B&\lambda&N&F&U&F-U\\ \hline
 40&80&550&192&.000001&.0000022&.000001\\
 80&140&440&192&.000456&.000695&.000345\\
 140&180&340&160&.005798&.006121&.004168\\
 180&260&251&160&.116692&.086114&.136158\\
 260&380&165&160&3.493472&.275494&3.612386\\
 380&570&105&160&12.566475&.842368&12.775495
 \end{array}
\]
For the same rows sum the nonnegative quantities of Definition~\ref{def:paired_mask_errors}. The first three columns bound $\sum W_a$ and the last bounds $10^{12}\sum T_a$ for each profile. Use the site sums of Definition~\ref{def:paired_mask_norms} and the radial prefixes of Definition~\ref{def:paired_mask_exposure}, increasing the positive sums by a factor $1+10^{-8}$ to cover rounding. Indeed each site or radial sum uses fewer than $3000$ consecutive additions and the powers use at most $35$ copies of their errors.
\[
 \begin{array}{r|rrr|r}
 A&F&U&F-U&10^{12}\sum T_a\\ \hline
 40&.000137&.000188&.000562&.029\\
 80&.000734&.001549&.003899&.128\\
 140&.010216&.021289&.053581&45\\
 180&.512799&.972147&2.501589&92\\
 260&8.698029&6.379463&22.229350&19\\
 380&12.641530&8.064031&30.040787&1
 \end{array}
\]
Thus $\sum(2N+1)W_a$ is bounded by $7019,4957,17602$ respectively. Lemma~\ref{lem:paired_mask_errors} gives a total error in millionths below $(.352,.249,.881)$, including the tails. The first table sums to less than $(16.183,1.211,16.529)$ componentwise. By Lemma~\ref{lem:paired_tiny_bands} the contribution below $.004$ is less than $.000001$ millionths also for $F-U$ by the triangle inequality. By Lemma~\ref{lem:two_root_cover} every exclusion gives a failure in Definition~\ref{def:paired_failed_test}. Using Definition~\ref{def:two_root_residuals} now gives all three bounds.
\end{proof}

\begin{lemma}[Initial part of the excluded set]\label{lem:paired_initial_mass}
For $E_*=E([\epsilon,.010])$, $10^{12}(\|F\mathbf1_{E_*}\|^2,\|U\mathbf1_{E_*}\|^2)\le(14,27)$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:paired_cover_intervals} only up to $.010$. Retain the first row in the proof of Lemma~\ref{lem:paired_mask_values} and the single band $a=.008$ of its second row. At $a=.008$, taking $\lambda=440$ and $N=192$ gives
\[
 \begin{array}{c|rrr}
 &10^{12}S_a(f,N)& W_a&10^{12}T_a\\ \hline
 F&<7.767&<.000097&<.002\\
 U&<16.082&<.000183&<.005
 \end{array}
\]
Adding Lemmas~\ref{lem:paired_mask_errors} and~\ref{lem:paired_tiny_bands}, the respective bounds in the stated units are
\[
 \begin{aligned}
 1+7.767+50\cdot385(.000137+.000097)+.029+.002+.027&<14,\\
 2.2+16.082+50\cdot385(.000188+.000183)+.029+.005+.080&<27.
 \end{aligned}
\]
This proves both initial bounds.
\end{proof}

\begin{definition}[Later residuals]\label{def:paired_later_residuals}
Restrict $R_{\beta,r}(h_f)$ of Definition~\ref{def:two_root_charges} to $E([.010,.057])$ and call it $R_f'$. Use $(\beta,r)=(.0015,Y_*)$ for $F$ and $(.02,X_*)$ for $U$. Write $R_f^+$ for the same integral with $\mathcal T^+$ in $h_f$ only.
\end{definition}

\begin{definition}[Heights after an erasure]\label{def:paired_residual_heights}
For $v\le r$ of Definition~\ref{def:paired_later_residuals} put $Z_{F,l}=H_{U,l}^*-\gamma H_{F,l}^*$ and $Z_{U,l}=H_{F,l}^*-(1+\alpha)H_{U,l}^*$. Extend by zero for $v>r$. Write $Z_l=Z_{f,l}$ when $f$ is fixed.
\end{definition}

\begin{definition}[Index interval for a later band]\label{def:paired_residual_band}
For $a\ge.010$ of Definition~\ref{def:paired_large_cells} put $L=1+\lfloor u(b)/d\rfloor$, $U_0=\lfloor u(a)/d\rfloor$ except that $U_0=748$ at $.010$. Use Definition~\ref{def:paired_large_masses} with upward rounding to multiples of $10^{-8}$.
\end{definition}

\begin{definition}[Site polynomial]\label{def:paired_residual_polynomial}
For $l,p$ put $P(x,z)=\sum_{j,k} hc_k g_{l,j}g_{p,j}\min(1,(t+1)/4)x^tz^k$ with $t=j+4-4k$. Use $0\le j<2852$, $0\le k\le748$ and $t\ge0$.
\end{definition}

\begin{definition}[Weight of the missing coordinate]\label{def:paired_residual_weight}
Put $A=\beta/h$, $T=\lceil r/h\rceil$. For $0\le m<T$ and $0\le k\le748$ take
\[
 W_k(m)=\frac h4\sum_{i=0}^3\sum_{j=p_{ki}}^{T-m-1}(1+(m+34+34A)/(j+A)).
\]
Round $1/(j+A)$ up to multiples of $2^{-39}$ and $W_k$ up to multiples of $1/(40000\cdot4096)$.
\end{definition}

\begin{definition}[Remaining weights]\label{def:paired_residual_moments}
Set $V_q(m)=\sum_{k:L\le q+k\le U_0} c_k W_k(m)$ in Definition~\ref{def:paired_residual_weight}. For Definition~\ref{def:paired_residual_heights} put
\[
 \Psi_{lp}(m)=\int_0^{34} B_{34}(s)Z_l(h(m+s))Z_p(h(m+s))\,\mathrm ds.
\]
\end{definition}

\begin{lemma}[Residual sum]\label{lem:paired_residual_sum}
With $t=m+136-4q$, $R_f^+\le35\sum_{a,l,p,m,q} [x^tz^q]P^{34}\,V_q(m)\Psi_{lp}(m)$ for $0\le q\le U_0$ and $0\le m<T$.
\end{lemma}
\begin{proof}
For every later failure, $q(a)d>u(b)$ for some $a\ge.010$ by the proof of Lemma~\ref{lem:paired_cover_intervals}. This also holds at $.057$. Take the first such $a$. Since $q(a)$ is nonincreasing, the full index lies between $L$ and $U_0$ in Definition~\ref{def:paired_residual_band}.

Use the joint majorant of Lemma~\ref{lem:paired_large_masses} in all positions before expanding the squared residual. In the $j$th cell at index $k$ its density is $c_k$ times the proportion of $i$ with $p_{ki}\le j$, namely $\min(1,(j+5-4k)/4)_+$. Thus Definition~\ref{def:paired_residual_polynomial} gives the weights of each retained site after expansion. The sum of the $34$ retained cell indices is $m=t+4q-136$. Conditional on these cells the fractional parts are uniform and independent under the majorant. Their sum has density $B_{34}$ by Lemma~\ref{lem:paired_fractional_density}, giving the weight $\Psi_{lp}(m)$ of Definition~\ref{def:paired_residual_moments}.

The retained total is between $mh$ and $(m+34)h$. On the omitted cell $j$ the condition $w\le r$ implies $j<T-m$. Also
\[
 \frac{w+35\beta}{w_i+\beta}=1+\frac{v_i+34\beta}{w_i+\beta}\le1+\frac{m+34+34A}{j+A}.
\]
Integration over the missing coordinate gives at most $V_q(m)$, a bound independent of $l,p$ multiplying the entire square. Each omitted position gives the same integral, proving the inequality.
\end{proof}

\begin{definition}[Damped coefficients]\label{def:paired_damped_residual}
Let $M_0=2048$, $u=.986$, $v=.996$, $\omega=\exp(-2\pi\mathrm i/M_0)$ and $B_{nk}=[z^k]P(u\omega^n,vz)$ in Definition~\ref{def:paired_residual_polynomial}. Put $C_{nj}=\sum_k B_{nk}\omega^{jk}$.
\end{definition}

\begin{definition}[Retained coefficient sum]\label{def:paired_retained_residual}
For $0\le n\le96$ put $s_n=1.000001\sum_k |B_{nk}|+\mathbf1_{n>0}10^{-12}s_0$, starting at $n=0$. Set
\[
 D_{tq}=M_0^{-2}\sum_{|n|\le96}\sum_{j=0}^{M_0-1} C_{nj}^{34}\omega^{-nt-jq}.
\]
\end{definition}

\begin{definition}[Coefficient error]\label{def:paired_residual_error}
Put $b=1.000001\sum_k\max_{97\le n\le1024}|B_{nk}|+10^{-12}s_0$. Set $e_1=b^{34}$ and $e_2=2\cdot10^{-10}s_0\sum_{n=0}^{96}s_n^{33}/M_0$.
\end{definition}

\begin{lemma}[Upper bound from retained coefficients]\label{lem:paired_retained_residual}
In Lemma~\ref{lem:paired_residual_sum} one may replace the coefficient times $\Psi_{lp}$ by $u^{-t}v^{-q}(D_{tq}\Psi_{lp}+(e_1+e_2)|\Psi_{lp}|)$ with the rounding below.
\end{lemma}
\begin{proof}
Terms with $t<0$ vanish. If $V_q(m)>0$, then $4k\le T-m+3$ for some $k$ with $k+q\ge L$, so $t\le T+139-4L<2048$. Also $q\le748$. Use the full transform in both variables of Definition~\ref{def:paired_damped_residual}. The orthogonality identity $\sum_{n=0}^{M_0-1}\omega^{an}=M_0\mathbf1_{M_0\mid a}$ gives the coefficient at $(t,q)$ plus translates by positive multiples of $M_0$ in either index, after dividing by $u^tv^q$. For each translate the weight $V_q(m)$ and damping are independent of the angular pair, and $\Psi_{lp}(m)$ uses the same $m$ for every pair. Summing over $l,p$ gives the integral of a square with nonnegative cell weights. All translates can therefore be retained.

For each $n$ compute the $B_{nk}$ by the four starting indices $p_{ki}$, summing the cells $j\ge p_{ki}$ with the factor $u^{j+4-4k}\omega^{n(j+4-4k)}v^k$. Evaluate the roots by the series in Lemma~\ref{lem:paired_mask_errors} or by repeated half angles and multiplication with $50$ decimal places, and round each root and rational damping power once to $53$ significant binary digits. Summing at most $2852$ cells gives absolute error at most $6\cdot10^{-13}B_{0k}$ since $2852\cdot2^{-53}<3.17\cdot10^{-13}$. Hence $b$ of Definition~\ref{def:paired_residual_error} bounds every omitted transform by conjugacy. The normalized sum of omitted powers has modulus at most $e_1$.

For the retained modes the $11$ binary stages in $k$ add less than $3\cdot10^{-14}s_0$ by the same stage estimate. Thus the error in $C_{nj}$ is at most $10^{-12}s_0$, and both moduli are bounded by $s_{|n|}$ of Definition~\ref{def:paired_retained_residual}. The difference of powers identity and $33$ complex product errors bound the error after powering by $4\cdot10^{-11}s_0s_{|n|}^{33}$. The normalized inverse stages in $j$ and the final sum of $193$ phases in $n$ give total error below $e_2$ by the triangle inequality. Multiplying by $|\Psi_{lp}|$ proves the stated replacement after summation.
\end{proof}

\begin{lemma}[Weighted residual bounds]\label{lem:paired_later_residuals}
In Definition~\ref{def:paired_later_residuals}, $10^6R_F'<125$ and $10^6R_U'<.16$.
\end{lemma}
\begin{proof}
At each of the $24$ left endpoints $a=.010,.012,\ldots,.056$ form the weights in Definition~\ref{def:paired_residual_weight} by prefix sums of the rounded reciprocals. For $0\le m<T$ evaluate $\Psi_{lp}(m)$ by adding the integrals at $m+b+s$ for $b=0,\ldots,33$, using $B_{34}(b+s)$ and the pieces and moments of Lemma~\ref{lem:paired_prime_integrals}. Use the prices and rounding in Lemma~\ref{lem:paired_prime_values}. For each $0\le q\le U_0$ with $t=m+136-4q\ge0$ put $A=35\cdot10^6 V_q(m)u^{-t}v^{-q}$. Apply Lemma~\ref{lem:paired_retained_residual}. Starting four sums at zero, add the following entries over $a,l,p,m,q$, counting both orders of the angular pair. The columns give upper endpoints in millionths with $B=|\Psi_{lp}(m)|+10^{-30}$.
\[
 \begin{array}{c|rr}
 &F&U\\ \hline
 AD_{tq}\Psi_{lp}(m)&124.097&.14824\\
 Ae_1 B&.000001&.000001\\
 Ae_2 B&.02902&.002035\\
 A|D_{tq}\Psi_{lp}(m)|&35670&232
 \end{array}
\]
Here $s_0<1.032$ and $\sum c_k<14.027$ by the positive sums in Definitions~\ref{def:paired_retained_residual} and~\ref{def:paired_residual_band}. The coefficients of $Z_l$ have modulus below $60000$ and errors below $1.1\cdot10^{10}e$ by the single-height and price bounds of Lemma~\ref{lem:paired_prime_values}. Thus each $\Psi_{lp}$ has error below $10^{-34}$ by multiplying the cubics and integrating with the nonnegative moments. Since $V_q(m)<160$ by the same prefix sums, $t\le1128$ and $q\le748$, the error in millionths is less than
\[
 35\cdot10^6\cdot24\cdot100\cdot2852\cdot749\cdot160\,u^{-1128}v^{-748}(1.032)^{34}10^{-34}<.00001.
\]
Sum in blocks of $1024$ terms. Even summing the block totals in order costs less than $10^{-9}$ times the last row since there are fewer than $6\cdot10^6$ blocks. The first three rows with these errors give $10^6(R_F^+,R_U^+)<(124.13,.151)$.

By Lemma~\ref{lem:paired_erasure_errors}, changing $\mathcal T^+$ back to $\mathcal T$ affects only retained totals below $.23977$, where both prices vanish. Drop the restriction for these errors, bound $w+35\beta$ by $r+35\beta$ and integrate $\mathrm dw_i/(w_i+\beta)$ up to $r$. The triangle inequality gives
\[
 \sqrt{R_f'}\le\sqrt{R_f^+}+\sqrt{(r+35\beta)\log(1+r/\beta)}
 \begin{cases}d_U& f=F,\\ d_F+d_U& f=U.\end{cases}
\]
The square root factors are below $1.333$ and $1.597$, respectively. Using $d_F,d_U<6\cdot10^{-8}$ from Lemma~\ref{lem:paired_prime_lower} proves the two bounds.
\end{proof}

\begin{lemma}[Total charge of excluded lists]\label{lem:paired_excluded_charge}
For the trial of Definition~\ref{def:paired_mesh_profiles}, $\mathcal D-\mathcal D_0+\Delta<.000609$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:two_root_restriction} split $B,C$ in the two linear terms between $E_*$ of Lemma~\ref{lem:paired_initial_mass} and its complement. Keep the quadratic terms intact. Their sum with $\mathcal D-\mathcal D_0$ is bounded by $K_0$ as in Lemma~\ref{lem:two_root_combined}. By Lemma~\ref{lem:paired_mask_values},
\[
 10^6 K_0\le11.536624(16.55)+42.204929(1.47)+14.21279(17.43)<500.702.
\]
Every excluded list outside $E_*$ has a failure counted in Definition~\ref{def:paired_later_residuals}. The weighted Cauchy inequalities of Lemma~\ref{lem:two_root_charges} on this part give, by Lemma~\ref{lem:paired_later_residuals},
\[
 2\cdot10^6(\sqrt{mR_F'}+\sqrt{nR_U'})\le 2\sqrt{16.55\cdot125}+2\sqrt{1.47\cdot.16}<91.938.
\]
On the initial part put $B_*=B\mathbf1_{E_*}$ and $C_0'=C\mathbf1_{E_*}$. For these use the bounds on $\mathcal T$ with and without prices in the proof of Lemma~\ref{lem:two_root_charges}. From Lemmas~\ref{lem:paired_upper_marginal}, \ref{lem:paired_erasure_errors} and~\ref{lem:paired_prime_values} we get
\[
 \begin{aligned}
 \|\mathcal TU\|^2&\le(\sqrt{T_U}+d_U)^2<1.102846,\\
 \|\mathcal T(F-U)\|^2&\le(\sqrt{T_F+T_U-C_*}+d_F+d_U)^2<.023514,\\
 \|\sqrt\gamma\,\mathcal TF\|^2&\le G_*<.004329,\qquad
 \|\sqrt\alpha\,\mathcal TU\|^2\le A_*-T_U<.004066.
 \end{aligned}
\]
The last two inequalities use the vanishing of the prices on the erasure errors. By Lemma~\ref{lem:two_root_uniform} and Definition~\ref{def:two_root_residuals},
\[
 \begin{aligned}
 |\langle\mathcal TB_*,h_F\rangle|&\le\|B_*\|(\sqrt{2.68016\cdot1.102846}+\sqrt{.776554\cdot.004329})\le1.78\|B_*\|,\\
 |\langle\mathcal TC_0',h_U\rangle|&\le\|C_0'\|(\sqrt{1.885135\cdot.023514}+\sqrt{.328384\cdot.004066})\le.25\|C_0'\|.
 \end{aligned}
\]
By Lemma~\ref{lem:paired_initial_mass} the initial contribution in millionths is at most $2(1.78\sqrt{14}+.25\sqrt{27})<15.919$. Adding gives $10^6(\mathcal D-\mathcal D_0+\Delta)<500.702+91.938+15.919<609$.
\end{proof}

\subsection{One-coordinate measures for the ordinary trace}\label{subsec:paired_trace_measures}

\begin{definition}[Local measures]\label{def:paired_local_measures}
Write $T=Y_*$, $\eta=.15$ and use coordinates $x,z\in[0,T]$. Let $K_0,K_b,K_{bc}$ be the bilinear measures for zero, one and two triangular probes of Definition~\ref{def:paired_probe_radii}, subtracting the simultaneous translations of Lemma~\ref{lem:two_root_cap} in this coordinate.
\end{definition}

\begin{lemma}[Product of the local measures]\label{lem:paired_local_measures}
For the probes of Definition~\ref{def:paired_probe_column}, each entry of $M$ uses the product measures of Definition~\ref{def:paired_local_measures}.
\end{lemma}
\begin{proof}
Take a term in the expansion of the probes in Definition~\ref{def:paired_probe_column}. Lemmas~\ref{lem:two_root_single} and~\ref{lem:two_root_double} give independent pairings before subtraction. Expand the product of the corrected measures. Two or more subtractions translate both profiles by total length at least $2\eta>T$, giving zero. The remaining terms are precisely Lemma~\ref{lem:two_root_cap}. Lemma~\ref{lem:two_root_approximation} extends this identity to the indicated trial.
\end{proof}

\begin{lemma}[Positivity without a total cutoff]\label{lem:paired_local_positive}
On $[0,T]^{35}$ the product pairings in Lemma~\ref{lem:paired_local_measures} give a positive semidefinite Gram matrix for arbitrary square-integrable profiles.
\end{lemma}
\begin{proof}
First use a single position. Form the Gram matrix of a root sum times either one or one auxiliary divisor sum for the independent residues in Lemma~\ref{lem:two_root_residues}. Restrict every root prime to length at most $\eta$. For smooth weights supported below $T$ the one-coordinate calculation in Lemma~\ref{lem:two_root_unrestricted} has base factor $Z_x(S)/B_0$ and the same corrections at that position. No passage from a residue mean to an interval average is required. A root contains at most one prime above the cap before restriction. Such a prime has zero mean unless the other root contains it as well, since the auxiliary lengths are strictly less than $\eta$. When shared it contributes $1/(p-1)$ times the translated pairing. Thus the subtraction in Lemma~\ref{lem:two_root_cap} applies on this one coordinate and proves positivity of the limiting matrix.

Tensor products of these positive forms are positive on sums of products, by taking tensor products of their Gram vectors. The bilinear bounds in Lemma~\ref{lem:two_root_approximation} apply on the whole interval $[0,T]$ in each coordinate. Approximation in squared norm and passage to triangular weights prove the assertion on the box.
\end{proof}

\begin{definition}[Translated powers]\label{def:paired_translated_powers}
Put $L(t)=\log\max(1,t/\eta)$, $J_0(t)=\mathbf1_{t\ge0}-L(t)$, $J_1(t)=t_+-tL(t)+(t-\eta)_+$ and $J_2(t)=t_+^2-t^2L(t)+(t-\eta)_+(3t-\eta)/2$. Write $y=\min(x,z)$ and $d=|z-x|$.
\end{definition}

\begin{lemma}[At most one probe]\label{lem:paired_single_measure}
We have $K_0=J_0(x)\,\mathrm dx\,\delta_x(\mathrm dz)$ and $2bK_b=\mathbf1_{d<b}(2J_0(y)-J_0(y-(b-d)/2))\,\mathrm dx\,\mathrm dz$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_translated_powers} each $J_i(t)$ equals $t_+^i-\int_\eta^\infty(t-s)_+^i\,\mathrm ds/s$ with $t_+^0=\mathbf1_{t\ge0}$. This follows by integrating $1/s$, $1$ and $s$ from $\eta$ to $t$ when $t>\eta$. Lemma~\ref{lem:two_root_single} gives the diagonal measure without a probe. With one probe the numerator of the density before subtraction is $\mathbf1_{d<b}+\mathbf1_{x+z<b}$ by Definition~\ref{def:two_root_operator}. For $d<b$ this is $2\mathbf1_{y\ge0}-\mathbf1_{y\ge(b-d)/2}$ on the quadrant, and it vanishes otherwise. Apply the translation formula in $y$ to get both measures.
\end{proof}

\begin{definition}[Two probe lengths]\label{def:paired_probe_lengths}
Order the two lengths as $b\ge c$ and put $a=b-c$, $l=b+c$, $u=(l-d)/2$, $v=(a-d)/2$. Write $\delta_{x\pm z=t}$ for integration with respect to $x$ along the indicated line in the square. Use $B_c(y)=(J_2(y)-J_2(y-c))/2-cJ_1(y-c)$.
\end{definition}

\begin{definition}[Regular part with two probes]\label{def:paired_double_regular}
Let $D(y,d)$ vanish for $d\ge l$. In the two open ranges of Definition~\ref{def:paired_probe_lengths} put
\[
 D(y,d)=\begin{cases}
 4cJ_0(y)-3(J_1(y-v)-J_1(y-u))/2-cJ_0(y-u)/2&d<a,\\
 4uJ_0(y)-2J_1(y)+2J_1(y-u)-uJ_0(y-u)/2&a<d<l.
 \end{cases}
\]
\end{definition}

\begin{lemma}[Two-probe density]\label{lem:paired_double_regular}
The density of $4bcK_{bc}$ off the singular lines is $D(y,d)+\mathbf1_{d<l,\,y-u\ge\eta}\min(u,c)^2/(4(y-u))$, taking the second term only on its indicated set.
\end{lemma}
\begin{proof}
Before subtracting translations, $4bc$ times the first term of Lemma~\ref{lem:two_root_double} is the overlap of the two averaging intervals and its reflection, with density
\[
 (l-d)_+-(a-d)_++(l-x-z)_+-(a-x-z)_+.
\]
For the derivative term in Lemma~\ref{lem:two_root_approximation} use translation $s\in[0,c]$ and put $r=t+s\ge s$. With measure $s\,\mathrm ds\,\mathrm dr$ the two choices for $x$ are $r-s+b$ and $s+|r-b|$ with signs $+,-$. The choices for $z$ replace $b$ by $c$.

When both signs are negative and $c<r<b$, we have $x+z=2s+a$ and $|x-z|<a$. The absolute Jacobian is $2$, giving density $(y-v)\mathbf1_{v<y<u}/2$. For opposite signs, the negative choice on its increasing branch gives $d=l-2s$ and $y\ge s$, also with Jacobian $2$. For each orientation this gives $-u\mathbf1_{y\ge u}/2$ on $a<d<l$. The other branches are singular. Adding the overlap, use
\[
 (y-v)\mathbf1_{v<y<u}=(y-v)_+-(y-u)_+-c\mathbf1_{y\ge u}.
\]
Subtraction on these densities now gives Definition~\ref{def:paired_double_regular} by the translated powers in Lemma~\ref{lem:paired_single_measure}.

For the opposite signs on the decreasing branch the sum is $x+z=l$. Integrating $s$ up to $\min(y,c)$ gives line weight $-\min(y,c)^2/2$. Indeed for $x=r-s+b$ the segment has $x\ge b$, and for $z=r-s+c$ it has $z\ge c$, partitioning the line. In the subtracted integral the line equation is $x+z-2s=l$, so $s=y-u$ with Jacobian factor $1/2$. This gives the additional positive density in the assertion.
\end{proof}

\begin{lemma}[Singular part with two probes]\label{lem:paired_double_lines}
The singular part of $4bcK_{bc}$ equals $B_c(y)(\delta_{x-z=a}+\delta_{x-z=-a})-\min(y,c)^2\delta_{x+z=l}/2$.
\end{lemma}
\begin{proof}
Use the branches in Lemma~\ref{lem:paired_double_regular}. The positive choices give $x-z=a$ with $y\ge c$ and weight $c^2/2$. Both negative choices with $s\le r\le c$ give the same line for $0\le y\le c$ and weight $\int_0^y s\,\mathrm ds=y^2/2$. For $r\ge b$ they give $x-z=-a$ with weight $\int_0^{\min(y,c)}s\,\mathrm ds$. Count both lines when $a=0$. The translation leaves the difference fixed and replaces $\min(y,c)^2/2$ by $B_c(y)$ since
\[
 \min(y,c)^2/2=(y^2-(y-c)_+^2)/2-c(y-c)_+.
\]
The remaining line and the effect of its translations were computed in Lemma~\ref{lem:paired_double_regular}. This gives the formula.
\end{proof}

\begin{definition}[Two Fourier variables]\label{def:paired_trace_frequencies}
Use $P=.4096$, $N=8192$, $\lambda_n=47+2\pi\mathrm in/P$ and $\xi_k=2\pi k/N$ for integers $n,k$. For $A=F,R$ write $H_{R,i}=H_{F,i}-H_{U,i}$ and $A_i^\pm=\int H_{A,i}(v)\exp((\lambda_n/2\pm\mathrm i\xi_k/h)v)\,\mathrm dv$.
\end{definition}

\begin{definition}[Site transforms]\label{def:paired_trace_transforms}
For $1\le i,j\le10$ multiply each measure of Definition~\ref{def:paired_local_measures} by $g_i(x)g_j(z)\exp(-\lambda_n(x+z)/2)$ and project to $\delta=z-x$. Denote the integrals against $\exp(-\mathrm i\xi_k\delta/h)$ by $D_n,S_b,B_{bc}$ respectively.
\end{definition}

\begin{definition}[Partial matchings]\label{def:paired_trace_matchings}
For entries $p,q$ of the column of Definition~\ref{def:paired_probe_column}, match any subset of the radius slots of $p$ bijectively to a subset of $q$. Each matched pair gives $B_{bc}$, each unmatched slot gives $S_b$. Write $r$ for the number of resulting factors and $V$ for their product.
\end{definition}

\begin{definition}[Radial pairing]\label{def:paired_trace_radial}
In Definition~\ref{def:paired_trace_frequencies} write $Q_{A p,C q}$ for the entry of $Q$ in blocks $A,C\in\{F,R\}$ and positions $p,q$. Put $Z_{pq}=\sum_{A,C}Q_{A p,C q} A_i^- C_j^+$.
\end{definition}

\begin{definition}[Series for the trace]\label{def:paired_trace_series}
For Definition~\ref{def:paired_trace_matchings} put $(35)_r=35!/(35-r)!$ and
\[
 \mathcal S=\frac1{NhP}\sum_{i,j=1}^{10}\sum_{n,k\in\mathbb Z}\sum_{p,q=1}^{25} Z_{pq}\sum_{\rm matchings}(35)_r D_n^{35-r}V.
\]
\end{definition}

\begin{lemma}[Two Fourier sums]\label{lem:paired_trace_series}
In Section~\ref{subsec:paired_trace_measures} one has $\operatorname{tr}(QM)\le\mathcal S$.
\end{lemma}
\begin{proof}
Each occurrence of a probe in an ordinary product uses a position distinct from the others on its own side. The coincidences across the two sides form exactly one matching of Definition~\ref{def:paired_trace_matchings}. The $r$ marked positions can be assigned in $(35)_r$ ways. For an ordered pair $i,j$ of factors, the remaining $35-r$ positions use $D(x)=g_i(x)g_j(x)J_0(x)$ by Lemma~\ref{lem:paired_single_measure}. Their total has density $D^{*(35-r)}$. Write $x_s,z_s$ for the two lengths at each marked position.

For $t\le T<P$ periodization after multiplication by $\exp(-47t)$ gives
\[
 \frac1P\sum_{n\in\mathbb Z}D_n^{35-r}\exp(\lambda_n t)
 =\sum_{a\ge0}\exp(-47aP)D^{*(35-r)}(t+aP).
\]
Here $D_n$ is as in Definition~\ref{def:paired_trace_transforms}. The series converges absolutely since $D$ has bounded variation and $35-r\ge31$. Insert $t=v-\sum_s x_s$, where $v$ is the argument of the first height. The term $a=0$ gives the original pairing. For each $a>0$ both height arguments are shifted down by $aP$ from their actual totals. After summation these terms are nonnegative by Lemma~\ref{lem:paired_local_positive} applied to the shifted profiles and $Q\ge0$ by Lemma~\ref{lem:paired_ordinary_matrix}.

Now $\delta=\sum_s(z_s-x_s)$ and the two heights give
\[
 W(\delta)=\int H_{A,i}(v)H_{C,j}(v+\delta)\exp(\lambda_n(v+\delta/2))\,\mathrm dv.
\]
The remaining exponentials are precisely those of the projected measures. By Lemmas~\ref{lem:paired_single_measure}, \ref{lem:paired_double_regular} and~\ref{lem:paired_double_lines}, the difference has modulus at most the sum of the probe radii, below $2(.2148)$. Since $T+2(.2148)<Nh$, periodizing $W(\delta)$ with period $Nh$ adds no translate on this range. Its Fourier series is $\sum_k A_i^- C_j^+\exp(-\mathrm i\xi_k\delta/h)/(Nh)$ by changing variables to $v,v+\delta$. The sum of absolute products is bounded uniformly in $n$ by Cauchy's inequality and Parseval applied to the heights times $\exp(\lambda_n v/2)$. This also justifies summing the two series in either order. Integrating against the marked measures and using Definition~\ref{def:paired_trace_radial} gives Definition~\ref{def:paired_trace_series} and proves the inequality.
\end{proof}

\subsection{Truncation of the ordinary trace}\label{subsec:paired_trace_truncation}

\begin{definition}[Weighted norms]\label{def:paired_trace_norms}
For $t=0,\ldots,2851$ let $w_t=\exp(-47th/2)$. Set $d_i^2=h\sum_t g_{i,t}^2w_t^2$ and $p_{it}=hg_{i,t}w_t/d_i$. For $A=F,U,R$ let $L_{i,A}^2$ sum the integrals of $H_{A,i}^2$ on its affine pieces, each times $\exp(47v)$ at the right endpoint $v$. Write $U_{i,A}=d_i^{35}L_{i,A}$.
\end{definition}

\begin{definition}[Strip sums]\label{def:paired_trace_strips}
Let $A(s),B(s)$ sum $p_{it}p_{ju}$ from Definition~\ref{def:paired_trace_norms} over $h|t-u|\le s$, $h(t+u)<s$, respectively. For $b\ge c$ put $\kappa_b=(A(b)+B(b))/(2b)$ and $\kappa_{bc}=(9A(b+c)+8B(b+c))/(16b)+3c/(8b)$.
\end{definition}

\begin{lemma}[Variation of the projected measures]\label{lem:paired_trace_strips}
The two marked measures of Definition~\ref{def:paired_trace_transforms} have variation at most $d_i d_j$ times $\kappa_b,\kappa_{bc}$ respectively.
\end{lemma}
\begin{proof}
The single density has modulus at most $(1+\mathbf1_{x+z<b})/(2b)$ for $d<b$ by Lemma~\ref{lem:paired_single_measure} and monotonicity of $J_0$ on the positive half-line. For the double density, $0\le J_1(t)-J_1(t-s)\le s$ for $t\le T$, $s\ge0$, since $J_1'=J_0$ almost everywhere. In Definition~\ref{def:paired_double_regular} the total subtracted from $4\min(c,u)J_0(y)$ is between zero and $2.5\min(c,u)$. Since $J_0(y)>.35$ this gives $|D(y,d)|\le4c$.

If $x+z\ge l$ then $y\ge u$. In the first range the difference of the two $J_1$ terms is at least $cJ_0(y)$ and $J_0(y-u)\ge J_0(y)$. In the second range the corresponding difference is at least $uJ_0(y)$. Thus the upper bound improves to $2c$ in either range, and the lower bound is at least $-1.1c$. The extra density from the translated line in Lemma~\ref{lem:paired_double_regular}, after division by $4bc$, is at most $1/(16b)$ since $c<\eta$. These terms give the strip sums of Definition~\ref{def:paired_trace_strips} by using left exponential values on every cell.

Integrating $J_2'=2J_1$ gives $B_c(y)=\int_0^c(c-t)J_0(y-c+t)\,\mathrm dt$, which lies between zero and $c^2/2$. Cauchy's inequality on each of the three lines of Lemma~\ref{lem:paired_double_lines} therefore bounds its variation by $c d_i d_j/(8b)$. Addition proves the bounds. Also $A(s)\le 2s+h$ by summing over differences and $B(s)\le s$ by Cauchy's inequality. In particular one may use $2$ and $4.625$ in place of the two strip bounds for these radii.
\end{proof}

\begin{definition}[Frequency cutoffs]\label{def:paired_trace_cutoffs}
Let $n_{ij}=n_{ji}$ have the following entries across successive upper triangular rows, reading across the printed lines in order.
\[
 \begin{array}{rrrrrrrrrrr}
 44&55&59&62&69&53&55&55&41&59&65\\
 74&77&86&67&67&69&50&73&79&87&97\\
 75&74&77&53&81&88&102&79&78&81&56\\
 85&111&90&87&91&62&95&65&67&69&47\\
 74&65&69&50&73&68&49&76&36&53&77
 \end{array}
\]
\end{definition}

\begin{definition}[Size of an unmarked transform]\label{def:paired_trace_spectral}
Let $a_{ijt}=\lfloor10^8h g_{i,t}g_{j,t}w_t^2\rfloor$ and $d'_i=\sum_t a_{iit}$. For $0\le n<1024$ take $S_{ijn}=\sum_t a_{ijt}\exp(2\pi\mathrm i nt/4096)$ with the rounding in Lemma~\ref{lem:paired_trace_spectral}.
\end{definition}

\begin{definition}[Spectral upper endpoints]\label{def:paired_trace_spectral_upper}
With Definition~\ref{def:paired_trace_spectral} put $m_{ijn}=\min(1,.001+10^{-5}\lfloor10^5|S_{ijn}|/\sqrt{d'_i d'_j}\rfloor)$ and $m_n=\max_{i,j}m_{ijn}$.
\end{definition}

\begin{lemma}[Unmarked frequencies]\label{lem:paired_trace_spectral}
For $0\le n<1024$ one has $|D_n|\le d_i d_j m_{ijn}$. For $n\ge1024$ one has $|D_n|\le170d_i d_j/n$.
\end{lemma}
\begin{proof}
Use $E=10^{15}$ and let $a$ be the nearest integer to $E\sum_{j=0}^9(-.0047)^j/j!$. Starting with $e_0^\pm=E$, multiply successively by $(a\pm1)/E$ rounding down for $-$ and up for $+$. The alternating remainder places $E\exp(-.0047t)$ between $e_t^-$ and $e_t^+$ with difference at most $4t$ by induction. Use $e_t^-/E$ in $a_{ijt}$. For the phases reduce by quadrant symmetry and round the Taylor polynomials through degree $22$ at $\pi=3.141592653589793$ to $10^{-9}$. The remainder is at most $(\pi/2)^{23}/23!$, so the complex error is below $3\cdot10^{-9}$.

Summing gives $.77<10^{-8}d'_i\le d_i^2<1.233$ and $\max_i g_{i,1500}<2$. Without the cap correction the common factor on each cell in $D_n$ is $\int_0^1\exp(-\lambda_n ht)\,\mathrm dt$ of modulus at most one. The errors in the sum from the site coefficients and phases are below $.00003$ since $2852\cdot10^{-8}+4\cdot10^{-8}<.00003$. The cap costs at most $4\exp(-47\eta)/47<.0001$. Dividing by $.77$ and allowing the last floor in Definition~\ref{def:paired_trace_spectral_upper} costs less than $.001$. The bound one follows from Cauchy's inequality. For larger $n$, integrate by parts with decreasing density as in Lemma~\ref{lem:paired_mask_norms}. The variation including the initial jump is at most $2(31.5)^2<2000$, so the bound is $2000P/(2\pi\cdot.77n)<170/n$ after normalization.

For use below, compute the floors by squaring and take maxima. In consecutive groups of ten from $0$ through $219$, upper bounds on $100m_n$ are
\[
 \begin{array}{rrrrrrrrrrr}
 100&92&81&73&67&61&56&52&49&46&43\\
 41&39&37&35&33&32&30&29&28&27&26
 \end{array}
\]
From $220,270,320,370$ up to the next start or $1024$ the bounds are $25,21,19,17$, respectively.
\end{proof}

\begin{definition}[Absolute matching sum]\label{def:paired_trace_envelope}
For each $i,j,n$ let $E_{ijn}(m,\kappa)$ sum the following quantities over $A,C,p,q$ and matchings of Definition~\ref{def:paired_trace_matchings}, using the corresponding $\kappa$ for each of the $r$ marks.
\[
 \frac{2}{P}|Q_{A p,C q}|(35)_r U_{i,A}U_{j,C} m^{35-r}\prod_{s=1}^r\kappa_s.
\]
\end{definition}

\begin{lemma}[Cost of omitting length frequencies]\label{lem:paired_trace_tail}
Removing $|n|\ge n_{ij}$ from $\mathcal S$ of Definition~\ref{def:paired_trace_series} changes it by less than $.0000011$.
\end{lemma}
\begin{proof}
By Parseval in the proof of Lemma~\ref{lem:paired_trace_series}, the sum over $k$ of $|A_i^-C_j^+|/(Nh)$ is at most $L_{i,A}L_{j,C}$. Thus Lemmas~\ref{lem:paired_trace_strips} and~\ref{lem:paired_trace_spectral} bound the terms at $\pm n$ by Definition~\ref{def:paired_trace_envelope} with $m=m_{ijn}$. For the matching sum, remove the first slot of $p$ and either keep it single or pair it with each slot of $q$ in turn, removing that slot too. When $p$ is empty take all remaining slots of $q$ singly. This counts the empty matching once. Summing just $|Q_{A p,C q}|(35)_r$ gives a number between $8835$ and $8836$.

For the finite sums bound $d_i^2$ above with $e_t^+/E$ from Lemma~\ref{lem:paired_trace_spectral}. Bound $p_{it}$ above by rounding $hg_{i,t}\sqrt{10^8e_t^+/(Ed'_i)}$ up to $10^{-9}$. On an affine piece $[x,y]$ with one-sided heights $a,b$ use $(y-x)(a^2+ab+b^2)/3$ for the squared integral in Definition~\ref{def:paired_trace_norms}, taking the union of the knots for $R$. Bound $\exp(47y)$ by the sum through degree $100$ plus $10^{-30}$ by the geometric tail. Round $U_{i,A}$ and $\kappa$ up to multiples of $10^{-6}$ by integer comparisons. The sums give
\[
 \begin{aligned}
 \sum_i(U_{i,F}+U_{i,U})&<48,\qquad .086<\kappa_s<1.673,\\
 \sum_{i,j}\sum_{n=n_{ij}}^{219}E_{ijn}(m_{ijn},\kappa)&<10^{-6}.
 \end{aligned}
\]
Here and below one may use $52$ in place of $48$ also with the larger squared endpoint on each piece. For the second sum use Definition~\ref{def:paired_trace_cutoffs}, raising $m_{ijn}$ to powers $31$ through $35$ and weighting each by the matching sum for $r=4$ through zero.

The product of mark bounds is at most $22$ since there are at most four slots and a double mark uses two. By Lemma~\ref{lem:paired_trace_spectral}, the remaining tail is at most
\[
 \frac{2\cdot9000\cdot52^2\cdot22}{P}\{50(.25^{31}+.21^{31}+.19^{31})+654(.17)^{31}+\frac{170^{31}}{30\cdot1023^{30}}\}<3\cdot10^{-8}.
\]
The last term uses the integral from $1023$ to infinity. Addition proves the bound.
\end{proof}

\begin{definition}[Projected cells]\label{def:paired_trace_cells}
For $\delta/h=j+t$ with $j\ge0$ integral and $0<t<1$ use $q=0,1$, $k=j+q$, $e=t-q$ and $s=2p+k+1$ for $0\le p<2852-k$. Put $w=h(s/2+r)$, $x=w-\delta/2$, $z=w+\delta/2$ with $2|r|\le1-|e|$. For negative differences interchange the two arguments.
\end{definition}

\begin{lemma}[Projection to difference cells]\label{lem:paired_trace_cells}
For a regular density $K$, the projected density in $t$ is $h^2\sum_{q,p}g_{i,p}g_{j,p+k}\int K(x,z)\exp(-\lambda_n w)\,\mathrm dr$ on the positive side.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_trace_cells}, $x/h=p+1/2+r-e/2$ and $z/h=p+k+1/2+r+e/2$. The cell intersection gives exactly the stated limits and the absolute Jacobian from $t,r$ is $h^2$. This proves the formula by Definition~\ref{def:paired_trace_transforms}. For negative differences interchange the angular indices.

For Lemma~\ref{lem:paired_double_lines} the line $x+z=l$ has $w=l/2$, so retain $s=l/h$ and add
\[
 -\frac{h\min(u,c)^2}{16bc}g_{i,p}g_{j,p+k}\exp(-\lambda_n l/2)
\]
from $|\mathrm dx/\mathrm dt|=h/2$. On $\delta=\pm a$ the atoms have weights given by integration in $y$, with integrand $B_c(y)g_i(y)g_j(y+a)\exp(-\lambda_n(y+a/2))/(4bc)$ for the positive sign and interchanged factors for the other. The breakpoints of $B_c$ and these cell factors are grid points.

In the regular terms all cutoffs in $d$ are cell endpoints. The cutoff $y=\eta$ is also a cell boundary. The arguments $y-u,y-v$ equal $w-l/2,w-a/2$, respectively. Their cutoffs at zero and $\eta$ occur only at endpoints or $r=0$ because $2w/h=s+2r$. Thus each open half in $r$ has a single analytic expression.
\end{proof}

\begin{definition}[Polynomial approximation of a projection]\label{def:paired_trace_nodes}
In Lemma~\ref{lem:paired_trace_cells} interpolate the regular density in $t$ at eight Gauss--Legendre nodes on $[0,1]$. Use the six-point Gauss--Legendre rule on each half in $r$, and the five-point rule on each cell for an atom. Keep the reflected line as a quadratic.
\end{definition}

\begin{definition}[Local expansions]\label{def:paired_trace_log}
For the regular part in Definition~\ref{def:paired_trace_nodes} expand each active logarithm and reciprocal through order four at $h(p+1/2)$ in $y$ or $hs/2$ in $w$. Use the exact central value and the primitive of the resulting $J_0$ polynomial for $J_1$.
\end{definition}

\begin{definition}[Quadrature error factors]\label{def:paired_trace_remainders}
Put $\eta_n=|\lambda_n|h/2$, $T_j(v)=\sum_{i=0}^j v^i400^{i-j}/i!$ and $E_n=(T_8(\eta_n)+T_7(\eta_n))/12870$. Set
\[
 e_n=810 E_n+1.1\cdot10^{-17}+\frac{810 T_{12}(\eta_n)}{13\cdot924^2}+\frac{610 T_{10}(2\eta_n)}{11\cdot252^2}.
\]
\end{definition}

\begin{lemma}[Accuracy on a projected cell]\label{lem:paired_trace_remainders}
For each marked measure the total variation error of Definitions~\ref{def:paired_trace_nodes} and~\ref{def:paired_trace_log} is at most $d_i d_j e_n$.
\end{lemma}
\begin{proof}
On $[0,1]$ the monic shifted Legendre polynomial of degree $m$ has maximum modulus $1/\binom{2m}m$ and squared norm $1/((2m+1)\binom{2m}m^2)$ by Rodrigues' formula and the Legendre integral representation. Thus interpolation at its roots costs the former factor times $\sup|f^{(m)}|/m!$. Applying the Hermite remainder with double nodes and integrating gives the latter factor times $\sup|f^{(2m)}|/(2m)!$ for quadrature. These bounds for complex values follow by taking real projections. An interpolant $p$ of degree below $m$ satisfies $\int|p|\le(\sum w_j|p(t_j)|^2)^{1/2}$ by exact quadrature on $|p|^2$.

Scale each half in $r$ to $[0,1]$. In either normalized variable the slope of $w$ has modulus at most $h/2$, that of $y$ at most $h$. Continue the fixed branch of each formula to radius $400$ about the point of differentiation. An active logarithm at $x_0\ge\eta$ changes by at most $-\log(1-.04/\eta)<.311$. Thus $|J_0|\le1.5$, $|J_1|\le.35$, $|J_2|\le.11$ by integrating the derivatives over displacements at most $.04$. The reciprocal is bounded by $1/(.15-.04)$. In Lemmas~\ref{lem:paired_single_measure} and~\ref{lem:paired_double_regular} use $|u|\le c+.02$ on $d>a$, $c\ge.0128$ and the same estimates to get $|K|\le100/b$. For an atom $|B_c|/(4bc)\le(.11+.15\cdot.35)/(4\cdot.0128^2)<300$.

Cauchy's estimate for the kernel and the exponential series give the normalized derivative bounds $100 T_j(\eta_n)/b$ after removing the real exponential at the evaluation point. In $t$ the affine half-width contributes the additional preceding coefficient, giving $E_n$ of Definition~\ref{def:paired_trace_remainders}. Summing over the strip $|x-z|\le2b$ costs at most $4bd_i d_j$ by Cauchy's inequality on translates. Replacing each variable width by its maximum costs at most $2\exp(.0047)<2.02$ since its mean is half its maximum. Hence $810$ suffices for both the interpolation and the six-point term. On the two atoms the exponential slope is $h|\lambda_n|$, and $600\exp(.0047)<610$ suffices by the line estimate of Lemma~\ref{lem:paired_trace_strips}.

Finally put $q=1/3000$. The logarithm tail is at most $q^5/(5(1-q))$, its integrated error at most $h q^5/(10(1-q))$ and the reciprocal relative error at most $q^5$. Substituting in the two densities gives error below $1.25\cdot10^{-18}/b$. Multiplication by $4b\cdot2.02$ costs less than $1.1\cdot10^{-17}$. The reflected line is exact by Lemma~\ref{lem:paired_trace_cells}. Adding proves the assertion.
\end{proof}

\begin{lemma}[Integrated approximation error]\label{lem:paired_trace_quadrature}
After the cutoff in Lemma~\ref{lem:paired_trace_tail}, the polynomial approximation changes $\mathcal S$ by less than $.00000054$.
\end{lemma}
\begin{proof}
In Section~\ref{subsec:paired_trace_truncation} telescope the product over the $r$ marked positions. The coefficient of $e_n$ is at most $33$ including higher terms since the three largest products are $2^4$, $4.625\cdot2^2$ and $4.625^2$, and $e_n<10^{-9}$ for $n\le219$. By Lemma~\ref{lem:paired_trace_remainders} and the proof of Lemma~\ref{lem:paired_trace_tail}, the cost is bounded by
\[
 \frac{2\cdot9000\cdot52^2\cdot33}{P}\sum_{n=0}^{219} m_n^{31} e_n<5.4\cdot10^{-7}.
\]
For the last inequality use the ten-frequency upper bounds of Lemma~\ref{lem:paired_trace_spectral}, inserting $\eta_n\le h(47^2+(2(3.141593)n/P)^2)^{1/2}/2$ in each summand and rounding the root up to $10^{-9}$.
\end{proof}

\subsection{Summation in the difference variable}\label{subsec:paired_trace_angles}

\begin{definition}[Groups of angular frequencies]\label{def:paired_angle_groups}
Write $k=k_0+Nm$ with $-N/2\le k_0<N/2$ and $\theta=2\pi k_0/N$ in Definition~\ref{def:paired_trace_frequencies}. Put $e=\lambda_n h/2$ and $y_m=\pi/(\mathrm i(\theta+2\pi m))$ for $m\ne0$.
\end{definition}

\begin{definition}[Endpoint differences]\label{def:paired_angle_jumps}
After Definition~\ref{def:paired_trace_nodes} let $p_j(t)$ be the density of one mark in $\delta/h=j+t$, $0<t<1$, for all integral $j$, zero off its support. Put $b_{jr}=p_j^{(r)}(0)-p_{j-1}^{(r)}(1)$ and $B_r=\pi^{-r-1}\sum_j|b_{jr}|$ for $0\le r\le7$.
\end{definition}

\begin{lemma}[Polynomial form of a marked factor]\label{lem:paired_angle_jumps}
For $m\ne0$ each mark is the transform of its atoms at $\theta$ plus $\sum_{r=0}^7(y_m/\pi)^{r+1}\sum_j b_{jr}\exp(-\mathrm ij\theta)$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_angle_jumps} integrate $p_j(t)\exp(-\mathrm i(\theta+2\pi m)(j+t))$ by parts eight times. The last derivative vanishes. The two terms at $j$ have the common phase $\exp(-\mathrm ij\theta)$ since $j$ is integral. This gives the formula, including the atoms at integral multiples of $h$ by Lemma~\ref{lem:paired_trace_cells}. For $m=0$ integrate directly, using the moments
\[
 \int_0^1 t^r\exp(-\mathrm i\theta t)\,\mathrm dt=\sum_{a\ge0}\frac{(-\mathrm i\theta)^a}{a!(a+r+1)}.
\]
\end{proof}

\begin{lemma}[Radial transform at the other frequencies]\label{lem:paired_angle_radial}
For $\sigma=\pm1$ and $m\ne0$, $A_i^\sigma/y_m$ is a sum over the radial knots of rational functions of $y_m$ times phases $\exp(2\pi\mathrm i\sigma m v/h)$.
\end{lemma}
\begin{proof}
Write $H=H_{A,i}$ and let $\Delta$ denote the right limit minus the left limit at a knot $v$, including both endpoints with zero extension. Integrating the affine pieces of Definition~\ref{def:paired_mesh_heights} twice gives, for $z=e+\mathrm i\sigma(\theta+2\pi m)$,
\[
 A_i^\sigma=h\sum_v\exp(zv/h)(-\Delta H(v)/z+h\Delta H'(v)/z^2).
\]
Since $z=(\sigma\pi+ey_m)/y_m$ by Definition~\ref{def:paired_angle_groups}, after division by $y_m$ the rational factor at $v$ is
\[
 h\exp((e+\mathrm i\sigma\theta)v/h)\{ -\Delta H(v)/(\sigma\pi+ey_m)+hy_m\Delta H'(v)/(\sigma\pi+ey_m)^2\}.
\]
Only $X_*/h=2624.85$ is nonintegral among all knots. In a product with opposite signs the possible phase indices modulo one are therefore $0,.85,.15$.
\end{proof}

\begin{definition}[Angular summand]\label{def:paired_angle_summand}
At fixed $i,j,n,k_0$ express the sum over $p,q$ and matchings in Definition~\ref{def:paired_trace_series} as $y_m^2\sum_{a=0,.85,.15}\exp(2\pi\mathrm i am)G_a(y_m)$ by Lemmas~\ref{lem:paired_angle_jumps} and~\ref{lem:paired_angle_radial} for $m\ne0$.
\end{definition}

\begin{definition}[Twelve evaluation points]\label{def:paired_angle_weights}
Put $\zeta=\exp(2\pi\mathrm i/12)$, $M_{s,a}=\sum_{m\ne0}y_m^s\exp(2\pi\mathrm i am)$ for $s\ge2$ and $W_{ja}=\sum_{r=0}^{11}\zeta^{-jr} M_{r+2,a}/12$ for $0\le j<12$.
\end{definition}

\begin{lemma}[Summing the angular translates]\label{lem:paired_angle_weights}
Replacing the $m\ne0$ terms by $\sum_{j,a}W_{ja}G_a(\zeta^j)$ costs at most $3\sum_a\sum_{r\ge12}|[y^r]G_a(y)|$.
\end{lemma}
\begin{proof}
Here $|e|/\pi<.028$ by Definition~\ref{def:paired_trace_cutoffs}. The functions in Definition~\ref{def:paired_angle_summand} therefore have absolutely convergent expansions on the closed unit disk. In Definition~\ref{def:paired_angle_weights} summing $\zeta^{j(r-t)}$ over $j$ selects $r\equiv t$ modulo $12$. Thus each monomial of degree $r$ is weighted by $M_{2+(r\bmod12),a}$ in place of $M_{2+r,a}$. Since $|y_m|\le1$, both weights are bounded in modulus by $\sum_{m\ne0}|y_m|^2$. Pairing $m$ and $-m$ gives an increasing function of $|\theta|$ with endpoint value $\pi^2/4-1<1.468$ at $\pi$, by summing reciprocal odd squares. This proves the estimate.

To evaluate the weights define $B_l(a)$ by $t\exp(at)/(\exp(t)-1)=\sum_l B_l(a)t^l/l!$. The derivative identity $B_l'=lB_{l-1}$ and $B_l(1)-B_l(0)=\mathbf1_{l=1}$ give Fourier coefficients $-l!/(2\pi\mathrm i m)^l$ for $m\ne0$ by integration by parts. The constant coefficient vanishes for $l\ge1$. Expanding $(1+\theta/(2\pi m))^{-s}$ gives
\[
 M_{s,a}=-\pi^s\sum_{l\ge s}\binom{l-1}{s-1}(-\mathrm i\theta)^{l-s}B_l(a)/l!.
\]
For $2\le s\le13$ the tail after $143$ has modulus at most $4\sum_{l\ge144}\binom{l-1}{s-1}2^{-l}<4\cdot10^{-26}$ since $|B_l(a)|/l!\le4/(2\pi)^l$. For the last inequality majorize by the first term times $1/(1-72/132)$ at $s=13$.
\end{proof}

\begin{definition}[Products of two transforms]\label{def:paired_trace_vector}
For the six radii of Definition~\ref{def:paired_probe_radii} let $V_{\circ}$ have four groups $D_n^2$, $(D_n S_b)_b$, $(S_bS_c)_{b\ge c}$ and $(D_n B_{bc})_{b\ge c}$. Include every pair of radii in the last two groups, with repetitions allowed.
\end{definition}

\begin{lemma}[Three symmetric matrices]\label{lem:paired_trace_vector}
The sum over matchings and columns in Definition~\ref{def:paired_trace_series} is $D_n^{31}\sum_{i'=0}^2 H_{i'}V_{\circ}^\top C_{i'}V_{\circ}$ for symmetric matrices of order $49$.
\end{lemma}
\begin{proof}
Use $H_0=F_i^- F_j^+$, $H_1=(F_i^- R_j^++R_i^-F_j^+)/2$ and $H_2=R_i^-R_j^+$. Start three zero matrices. For each ordered $p,q$ use the recursion in Lemma~\ref{lem:paired_trace_tail}. With no matching place the single factors of each column on its own side. Otherwise place one double factor on one side and all remaining factors on the other. Pad each side to degree two with $D_n$. This gives two indices of Definition~\ref{def:paired_trace_vector}, as each side has at most two singles or a single double factor. At these indices add $(35)_r$ times the three entries
\[
 Q_{Fp,Fq},\qquad Q_{Fp,Rq}+Q_{Rp,Fq},\qquad Q_{Rp,Rq}
\]
to the respective matrices and finally average each matrix with its transpose. Exchanging $p,q$ preserves the matching product and interchanges the mixed entries by symmetry of $Q$. Thus the two mixed radial products may be averaged. The padding supplies $4-r$ unmarked factors, giving the stated identity.

For the absolute sums, add the absolute entries of $2\cdot10^{15}C_{i'}$ over the three matrices. The total is $16743414282962555626$. Summing in each pair of groups and dividing by $2\cdot10^{15}$ gives the entrywise upper bounds
\[
 M_*=\begin{pmatrix}2&12&71&3\\12&138&885&45\\71&885&5546&327\\3&45&327&10\end{pmatrix}.
\]
\end{proof}

\begin{definition}[Majorant of the endpoint differences]\label{def:paired_angle_majorant}
Use the polynomial $J$ with zero constant term and coefficients of degrees one through eight equal to $.008,.002,4\cdot10^{-6},2\cdot10^{-6},8\cdot10^{-9},4\cdot10^{-9},4\cdot10^{-10},4\cdot10^{-10}$ in this order.
\end{definition}

\begin{lemma}[Cost of the twelve evaluations]\label{lem:paired_angle_majorant}
If $B_r\le [x^{r+1}]J$ for all marks and retained $n$, the substitution of Lemma~\ref{lem:paired_angle_weights} costs less than $1.74\cdot10^{-7}$ in the trace.
\end{lemma}
\begin{proof}
In Section~\ref{subsec:paired_trace_angles}, majorize absolute coefficients term by term. The atom sum is at most $cd_id_j/(4b)<1$ by Lemma~\ref{lem:paired_trace_strips}, and $|D_n|\le d_id_j<1.3$. Thus the four groups in Lemma~\ref{lem:paired_trace_vector} have the column of majorants $z=(1.3^2,1.3J,J^2,1.3(1+J))^\top$ by Definition~\ref{def:paired_angle_majorant}.

For each $i$ sum $\exp(47v/2)(|\Delta H(v)|,h|\Delta H'(v)|)$ at the knots of $F$ and $U$ to get $(a_i,b_i)$. Use slope $(H(t)-H(s))/(t-s)$ on $[s,t]$ and zero outside the support. In the order of Definition~\ref{def:paired_mesh_knots} this gives
\[
 \frac{\sqrt{225h/P}}{\pi}\sum_i d_i^{31}(a_i,b_i/\pi)\le(14.036,1.289).
\]
The two upper bounds follow by the exponential and square root bounds in Lemma~\ref{lem:paired_trace_tail}, with $\pi>3.14159$. The factor $225$ bounds the number of retained signed $n$ and the $N$ choices of $k_0$ cancel the $N$ in Definition~\ref{def:paired_trace_series}. Since $|e|/\pi<.028$, the two radial factors in Lemma~\ref{lem:paired_angle_radial}, summed with $D_n^{31}$ and the normalization, have majorant
\[
 (14.1/(1-.028x)+1.3x/(1-.028x)^2)^2.
\]
Multiply this expression by $z^\top M_*z$ to obtain $G(x)$. Starting with the coefficients $.028^j$ and $(j+1).028^j$ of the two denominators inverted, multiply through degree $11$. Subtract these coefficients from the value at one. By Lemma~\ref{lem:paired_angle_weights} the total error is at most
\[
 3(G(1)-\sum_{j=0}^{11}[x^j]G)<.000000173797<.000000174.
\]
This proves the bound.
\end{proof}

\subsection{Evaluation of the ordinary trace}\label{subsec:paired_trace_evaluation}

\begin{definition}[Increments for the matching sum]\label{def:paired_trace_increments}
Use $\epsilon=10^{-12}$, $T=.2852$ and the upper endpoints of Lemma~\ref{lem:paired_trace_tail}. Set $v_b=5\kappa_b$ and $v_{bc}=(4+3T/c)\kappa_{bc}+3$ for $b\ge c$. Write $\mathbf1$ for the constant increment one on the marks.
\end{definition}

\begin{definition}[Sum of absolute terms]\label{def:paired_trace_sensitivity}
Let $E(a,v)$ sum $E_{ijn}(m_{ijn}+a,\kappa+v)$ of Definition~\ref{def:paired_trace_envelope} over all ordered $i,j$ and $0\le n<220$. The increments may depend on $i,j$ and the mark.
\end{definition}

\begin{lemma}[Errors before summation in the angle]\label{lem:paired_trace_sensitivity}
We have $E(0,0)<1180000$, $E(10^{-14},\epsilon v)-E(0,0)<.0000278$ and $E(0,\epsilon\mathbf1)-E(0,0)<.000011$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:paired_trace_increments} in Definition~\ref{def:paired_trace_sensitivity}. For each list of marks accumulate the four sums of $(35)_r|10^{15}Q_{Ap,Cq}|$ indexed by $A,C$ using Lemma~\ref{lem:paired_trace_tail}. Sorting the lists gives $885$ distinct lists. For each $i,j$ multiply these four sums by $10^{12}U_{i,A}U_{j,C}$, respectively, and add. Call the result $q_{ij}(s)$ for list $s$.

With $R=10^{20}$ round each increment up to a multiple of $1/R$. For $r=0,\ldots,4$ multiply
\[
 \sum_{|s|=r}q_{ij}(s)\prod_{l\in s}R(\kappa_l+v'_l)
 \quad\text{by}\quad \sum_{n=0}^{219}(R(m_{ijn}+a))^{35-r}.
\]
Sum over $r,i,j$ and multiply by $2/(P10^{27}R^{35})$. With $\sum_i10^6(U_{i,F}+U_{i,U})=47131794$ and extreme rounded $10^6\kappa_l$ equal to $86991,1672096$, this gives the following upper endpoints, subtracting the zero increment before division in the last three rows.
\[
 \begin{array}{ccr}
 a&v'&\text{upper endpoint}\\ \hline
 0&0&1179385.24\\
 10^{-14}&\epsilon v&.000027792\\
 0&\epsilon\mathbf1&.000010915\\
 10^{-14}&0&.000000388
 \end{array}
\]
The differences bound changes of the corresponding products by expansion and the triangle inequality, with Parseval as in Lemma~\ref{lem:paired_trace_tail}. For increments applied successively or doubled, evaluate the first derivatives along the segment of increase. The other factors in each derivative grow in product by less than $1.0001$, since $m_{ijn}\ge.001$, $\kappa_l>.086$, $c\ge.0128$ and the degree is $35$. This remains true if each marked bound already includes the error $e_n<10^{-9}$ of Lemma~\ref{lem:paired_trace_remainders}.
\end{proof}

\begin{definition}[Bounds at the twelve points]\label{def:paired_trace_other_norms}
For $A=F,U$ use the jumps of $H=H_{A,i}$ in Lemma~\ref{lem:paired_angle_radial}. Put $G_{i,A}=h\sum_v\exp(47v/2)(|\Delta H(v)|+h|\Delta H'(v)|/3.05)/3.05$ and $G_{i,R}=G_{i,F}+G_{i,U}$.
\end{definition}

\begin{definition}[Absolute sum at the twelve points]\label{def:paired_trace_other_sum}
In $E(0,0)$ retain $0\le n\le110$, replace $U_{i,A}$ by $d_i^{35}G_{i,A}$ and use $\kappa_b=(.0110001+t)/(d_i d_j)$, $\kappa_{bc}=\kappa_b+c/(4b)$. Multiply by $5.1/h$ and call the result $E_*(t)$.
\end{definition}

\begin{lemma}[Errors at the twelve points]\label{lem:paired_trace_other_sum}
We have $E_*(0)<19$ and $E_*(10^{-7})-E_*(0)<.000063$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:paired_angle_weights}, Parseval on the twelve points and Cauchy's inequality give
\[
 \sum_j|W_{ja}|\le(\sum_{r=0}^{11}|M_{r+2,a}|^2)^{1/2}\le\sqrt{12}(\pi^2/4-1)<5.1.
\]
The denominators in Lemma~\ref{lem:paired_angle_radial} have modulus at least $\pi-.085>3.05$. Definition~\ref{def:paired_trace_other_norms} bounds the sum of the absolute knot contributions, including the split into phases. Hence summing over $k_0$ gives the multiplier of Definition~\ref{def:paired_trace_other_sum}. For marks with the bounds of Lemma~\ref{lem:paired_angle_majorant}, use $J(1)<.011$ and the two atoms of Lemma~\ref{lem:paired_trace_strips}. The extra $10^{-7}$ in the numerator covers rounding the atoms.

Use the integer sums of Lemma~\ref{lem:paired_trace_sensitivity} with $10^9$ in place of $10^6$ for the norms. For $d_i^{35}$ round the upper bound up to $10^{-21}$ before multiplication. Round the product and $10^8/\sqrt{d'_i d'_j}$ up to $10^{-9}$. Use this last bound for $1/(d_i d_j)$ and round the two mark bounds at $t=0$ up to $10^{-9}$ before adding the $t$ term. For example the ten upper endpoints of $10^9d_i^{35}G_{i,F}$ are
\[
 70415,105171,19444,170011,416002,22754,164351,106127,36898,18436.
\]
Before multiplication by $5.1/h$ the sum is below $.000372$ and the increase below $1.231\cdot10^{-9}$. The claimed bounds follow. Since all coefficients are nonnegative the increase at $t=5\cdot10^{-8}$ is below $.0000315$.
\end{proof}

\begin{definition}[Arithmetic for the finite sum]\label{def:paired_trace_precision}
Round real operations to nearest with $53$ binary digits, ties to even. Write $u_0=2^{-53}$ and $\gamma_j=ju_0/(1-ju_0)$. Use separate real and imaginary parts. In a table with $d$ decimal places use multiples of $10^{-d}$, rounding divisions down in the fixed point products.
\end{definition}

\begin{lemma}[Elementary factors]\label{lem:paired_trace_tables}
The error in $D_n$ is at most $10^{-14}d_i d_j$. The half-cell exponential and angular powers have absolute errors below $3u_0$ after conversion.
\end{lemma}
\begin{proof}
Use Section~\ref{subsec:paired_trace_evaluation} and Definition~\ref{def:paired_trace_precision}. A path of $j$ real products and additions contributes at most $\gamma_j$ times the corresponding sum of moduli, by expanding the rounding factors and using $(1+u_0)^j\le(1-ju_0)^{-1}$. A complex product costs at most $5u_0$ times the product of moduli by resolving the four products and two sums. These bounds allow one rounding of a product and sum together. At underflow one may add $10^{-300}$ per operation. Fewer than $10^{18}$ operations occur, with subsequent amplification less than $10^{100}$ by the bounds on the factors and sums below, so this costs less than $10^{-100}$.

Use $38$ decimal places for the tables of powers of $\exp(-\lambda_n h/2)$ and $\exp(-2\pi\mathrm i/N)$. Start with the exponential through degree $29$ and multiply successively. Here $|\lambda_n h/2|<.085$ by Definition~\ref{def:paired_trace_cutoffs}. The initial remainder is at most $2(.085)^{30}/30!$. The error before conversion is below $10^{-29}$ since at most $8192$ steps of modulus at most one each introduce less than $10^{-35}$. For $\pi$ use $16\arctan(1/5)-4\arctan(1/239)$ through $60$ terms of each alternating series, by the tangent addition law.

On cell $p$ write $x=h(p+1/2+v)$ with $|v|\le1/2$. In Lemma~\ref{lem:paired_single_measure} integrate the product of the degree $28$ exponential in $v$ and degree six expansion of $J_0$ about the midpoint. For logarithms at $t\ge\eta$ take $z=(t-\eta)/(t+\eta)$ and sum $2z^{2j+1}/(2j+1)$ from $j=0$ through $35$. The tail is at most $2(.311)^{73}/(73(1-.311^2))$. The other two tails together are below $10^{-24}$ by $|hv/t|\le1/3000$. Odd powers integrate to zero and degree $2r$ gives $4^{-r}/(2r+1)$. Form the moments before conversion, using $38$ places or rational arithmetic. The sum of moduli of the integrated series is below $1.1$ by $\exp(.085)/(1-1/3000)<1.1$.

Include $h$ and the midpoint exponential before conversion, then multiply by $g_{i,p}g_{j,p}$. Add adjacent pairs, retaining an unpaired last term, through twelve levels. The error per cell including these additions is at most $\gamma_{60}$ times $1.1hg_{i,p}g_{j,p}w_p^2$ by the product bound. Sum by Cauchy's inequality and Definition~\ref{def:paired_trace_norms}.
\end{proof}

\begin{definition}[Weights in a projected cell]\label{def:paired_trace_bin_weights}
For each orientation of Definition~\ref{def:paired_trace_cells} put $a_p=g_{i,p}g_{j,p+k}\exp(-\lambda_n hs/2)$ and $\rho_k=\sum_p|a_p|$. Use the indicated exchange of $i,j$ on reflection.
\end{definition}

\begin{lemma}[Errors of the regular terms]\label{lem:paired_trace_regular_precision}
In units $h^2\epsilon(1-|e|)\rho_k$, errors for $J_0,J_1$ at $y$ are at most $1,T$ and at $w-L$ at most $1.8,1.8T$ for $2L=b,a,l$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:paired_trace_bin_weights} with $e=t-q$ as in Definition~\ref{def:paired_trace_cells}. Sum first against $a_p$, removing the common exponential $\exp(-\lambda_n hr)$. For $y$ the center is $h(p+1/2)$ and the displacement is $h(r-e/2)$. For $w-L$ they are $hs/2-L$ and $hr$. Use Definition~\ref{def:paired_trace_log}, adding the corrections from the logarithm only on the active part. For $J_1$ include its exact central value before integrating the $J_0$ polynomial.

For clarity, at a threshold $H=2L/h$ start with the full sums against $1,hs/2$. Subtract the sums on $s\le H$, add back equality on $r>0$ and form the shifted first moment by subtracting $L$ times the zeroth. For the logarithmic correction use $s>H+3000$, with equality again on $r>0$. These tests are on integers. Accumulate the prefixes by the distinct thresholds $b/h,(b+c)/h,|b-c|/h$ in increasing order. At fixed $k$ their successive differences contain at most $280$ values of $p$, with at most $41$ blocks by Definition~\ref{def:paired_probe_radii}. For the full sums one may split the phase at $2p$ and $k+1$ by Lemma~\ref{lem:paired_trace_tables}.

For the quadrature data use the roots of the shifted Legendre polynomials $P_m(2t-1)$ with $P_m(1)=1$ and weights $1/(t(1-t)(2P'_m(2t-1))^2)$ for $m=5,6,8,18$. Enclose the roots by bisection between consecutive roots of the preceding degree, adjoining both endpoints and using Rodrigues' formula. Refine to width $10^{-80}$ and take $68$ decimal places for nodes, weights and cardinal polynomials before conversion.

In units of $\rho_k$ the errors of a full and a prefix sum together cost $\gamma_{2852}+\gamma_{330}<3.54\cdot10^{-13}$ times the largest coefficient. For the shifted first moment the two coefficients together cost at most $T+.1468<1.52T$. Corrections at the cap have at most $1352$ terms and cost $\gamma_{1352}<1.51\cdot10^{-13}$ times their respective bounds $.65,.30T$. Indeed $\log(T/\eta)<.643$ and $T\log(T/\eta)-T+\eta<.17T$, with displacements at most $h/2$. For the active reciprocal the bound is $1.001/\eta$.

For the remaining scalar operations use $31$ terms of the logarithm series of Lemma~\ref{lem:paired_trace_tables} and degree $18$ for the local exponential of argument at most $.17$ in modulus. The tails are below $10^{-30}$. The positive logarithm series has sum below $.65$ and weighted sum of absolute terms times their degrees at most $2(.311)/(1-.311^2)<.69$. Thus rounding the ratio and forming the powers by multiplication costs less than $110u_0$ in absolute value, including the additions. Use grid differences before scaling by $h$.

For the exponential the corresponding sums are at most $1.19,.21$. Multiplying each degree by ten rounding units for complex arithmetic and allowing $20$ additions costs below $40u_0$. For the degree five polynomials the absolute sums after the constant term are bounded by $2/3000$ in units $1,T,1/\eta$, respectively. Allow $50u_0$ for forming each argument and its first five powers, $60u_0$ for the two phases and products with the site weights and $100u_0$ for weights, products and addition over the twelve nodes. Even doubling the sum of these scalar allowances costs less than $10^{-13}$ in the same units. Multiplying by the total width $1-|e|$ gives the stated bounds and the bound $\epsilon(1-|e|)\rho_k/\eta$ for the active reciprocal.
\end{proof}

\begin{lemma}[Rounding the marked measures]\label{lem:paired_trace_round_projection}
Rounding the ordinates before interpolation and the weights of the atoms changes each projected measure by at most $2\epsilon v_s d_i d_j$ in variation.
\end{lemma}
\begin{proof}
For the regular terms use Lemma~\ref{lem:paired_trace_regular_precision}. Passing to the interpolant costs at most $2/\sqrt3$ relative to the full strip sum. Indeed for each $q$ the width is $t$ or $1-t$, of squared integral $1/3$ in the eight-node rule. Apply the interpolant inequality of Lemma~\ref{lem:paired_trace_remainders}. Each ordered pair of grid cells occurs at most twice, counting both orientations at $k=0$, and $h^2\rho_k$ uses midpoint weights bounded by the left weights of Definition~\ref{def:paired_trace_strips}.

The numerator in Lemma~\ref{lem:paired_single_measure} costs $2+1.8$ in the units of Lemma~\ref{lem:paired_trace_regular_precision}. In Lemma~\ref{lem:paired_double_regular} the coefficients of the errors in the two $J_1$ terms give at most $\max(3\cdot1.8,2+2\cdot1.8)T$. The remaining terms give at most $4c+.9c+c^2/(4\eta)<5.2c$. Thus the multipliers of $\epsilon\kappa_b,\epsilon\kappa_{bc}$ are at most
\[
 \frac{2(2+1.8)}{\sqrt3}<5,\qquad
 \frac2{\sqrt3}\frac{16}{9}\frac{5.2+5.6T/c}{4}<4+3T/c.
\]
Here $16/9$ converts the full strip into the double bound. Form $u$ from $(l/h-j-t)h/2$ and use the integer cell for each test. The remaining products and additions in each density use fewer than $100$ real operations per term with coefficients bounded by the same absolute sums, so doubling these bounds suffices.

For the atoms in Lemma~\ref{lem:paired_trace_cells} evaluate $B_c$ of Definition~\ref{def:paired_probe_lengths} on the five nodes in each cell, including both orientations for $a=0$. The arguments $y,y-c$ cost at most $8u_0T$ in absolute error. Their active logarithms at the rounded arguments cost at most $40u_0$ since the ratio costs at most $5u_0$ relatively, the weighted sum of powers is below $.69$ and $31$ additions cost at most $.65\gamma_{31}$. Use the active branch from the grid. Since $J'_2=2J_1$ and $J'_1=J_0$, argument perturbations cost at most $16u_0T^2,8u_0T$ respectively. The formulas in Definition~\ref{def:paired_translated_powers} give further errors below $100u_0T^2,70u_0T$ including logarithms. Indeed the absolute terms sum to less than $4T^2,3T$, with at most twelve remaining operations per term. Thus $B_c$ costs at most $180u_0T^2$ using $c/T<.52$.

The two line sums together therefore cost at most
\[
 d_i d_j(\frac{360u_0 T^2}{4(.0128)^2}+\gamma_{16000}/4)<6\epsilon d_i d_j.
\]
For this bound allow $5\cdot2852$ additions for the atoms in each orientation, use the local exponential as in Lemma~\ref{lem:paired_trace_regular_precision} and apply Cauchy's inequality on each translate. The second term uses the total atom bound $cd_i d_j/(4b)$. The reflected quadratic on $x+z=l$ has only one $p$ for each $k$ and costs less than $\gamma_{100}d_i d_j$ by the same line bound. The strict inequality above absorbs this term as well. Combining with Definition~\ref{def:paired_trace_increments} gives the result.
\end{proof}

\begin{definition}[Rounded projections]\label{def:paired_rounded_projections}
Use $i\le j$ and $0\le n<n_{ij}$, with multiplicity $(1+\mathbf1_{i<j})(1+\mathbf1_{n>0})$ on real parts. Take the interpolant of the rounded ordinates, rounded atoms and rounded $D_n$ of Lemmas~\ref{lem:paired_trace_round_projection} and~\ref{lem:paired_trace_tables}.
\end{definition}

\begin{lemma}[Endpoint differences for the trial]\label{lem:paired_trace_jump_test}
The projections of Definition~\ref{def:paired_rounded_projections} satisfy $B_r\le [x^{r+1}]J$ for $0\le r\le7$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:paired_angle_jumps}. At the eight nodes $t_l$ let $P_{jl}$ be the rounded density, adding the reflected quadratic and assigning negative differences to $-j-1$ with the nodes reversed. Use zero outside $-2852\le j<2852$. Form the polynomials $L_l(t)=\prod_{a\ne l}(t-t_a)/(t_l-t_a)$ by multiplying the seven factors before conversion. For each mark and each retained $i,j,n$ sum over the difference cells, using $q$ in place of the cell index, to obtain
\[
 \sum_{q=-2852}^{2852}|\sum_{l=1}^8
 \frac{L_l^{(r)}(0)P_{ql}-L_l^{(r)}(1)P_{q-1,l}}{\pi^{r+1}}|.
\]
Taking maxima over the six singles and the $21$ doubles gives the following upper bounds before allowing for arithmetic in this display. The last column bounds the sum of the moduli of both rows of coefficients.
\[
 \begin{array}{c|rr@{\qquad}c|rr}
 r&\text{sum}&\text{rows}&r&\text{sum}&\text{rows}\\ \hline
 0&.000683&3&4&1.66\cdot10^{-10}&6976\\
 1&.000173&47&5&7.8\cdot10^{-11}&15910\\
 2&1.45\cdot10^{-7}&387&6&9.2\cdot10^{-13}&21905\\
 3&1.08\cdot10^{-7}&2013&7&5.5\cdot10^{-13}&13946
 \end{array}
\]
The same loops with $\sum_q|P_{ql}|$ give at most $.824$ on each orientation and each node. The sum of absolute atom weights is below $.1$. The coefficient column follows by multiplying out $L_l$ at each endpoint and using $r!$ times the coefficient of degree $r$ there. Rounding these real coefficients once and taking two eight-term scalar products costs at most $2\gamma_{24}$ times the last column since the combined mass is below two. The sum of absolute values costs an additional $\gamma_{5720}$ times the sum including this error. Even at $r=6$ the total increase is below $1.2\cdot10^{-10}$. Comparing each row with Definition~\ref{def:paired_angle_majorant} proves the result.
\end{proof}

\begin{definition}[Finite angular sum]\label{def:paired_finite_trace}
In $\mathcal S$ use Definition~\ref{def:paired_rounded_projections}. For these data keep $m=0$ and replace $m\ne0$ by the twelve evaluations of Lemma~\ref{lem:paired_angle_weights}. Denote the resulting real sum by $\mathcal S_0$.
\end{definition}

\begin{lemma}[Finite trace estimate]\label{lem:paired_finite_trace}
For Definition~\ref{def:paired_finite_trace}, $\operatorname{tr}(QM)\le\mathcal S_0+.000058$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:paired_trace_series}, \ref{lem:paired_trace_tail} and~\ref{lem:paired_trace_quadrature}. Before grouping $k$, exchange $i,j$ and $p,q$ and negate $k$ for the reversed pair, using symmetry of $Q$ and reflection of the projected measures. For $n<0$ negate both $n,k$ and conjugate. This gives exactly the multiplicities of Definition~\ref{def:paired_rounded_projections} on the full angular sum.

Replace the ordinates, atoms and $D_n$ at this stage. Parseval still applies to the full sum. By Lemmas~\ref{lem:paired_trace_sensitivity}, \ref{lem:paired_trace_tables} and~\ref{lem:paired_trace_round_projection} the error is at most $2(1.0001)\cdot.0000278$. Now Lemma~\ref{lem:paired_trace_jump_test} permits Lemma~\ref{lem:paired_angle_majorant} on these same polynomials. Its bounds $1,1.3$ on the atoms and unmarked factors still hold since $d_i d_j<1.233$. Its use of $d_i^{31}d_j^{31}$ costs at most the extra factor $(1+10^{-14})^{31}$, absorbed by rounding $14.036,1.289$ to $14.1,1.3$. In millionths the total cost is below
\[
 1.1+.54+2(1.0001)27.8+.174<58.
\]
This proves the assertion.
\end{proof}

\begin{lemma}[Angular transforms of the rounded data]\label{lem:paired_trace_transform_precision}
For each mark the evaluation error is below $10^{-12}d_i d_j$ at $m=0$ and below $5\cdot10^{-8}$ at each of the twelve points.
\end{lemma}
\begin{proof}
For each node place $P_{ql}$ from Lemma~\ref{lem:paired_trace_jump_test} at $q\bmod N$, with zeros elsewhere. On each consecutive block of length $2b$, starting with $b=4096$ and halving down to one, replace entries $t,t+b$ within the block by
\[
 (u,v)\longmapsto(u+v,(u-v)\exp(-\pi\mathrm i t/b)),\qquad 0\le t<b.
\]
The two halves give the even and odd frequencies by separating terms $b$ apart. Reverse the thirteen binary digits of the final indices. By Lemma~\ref{lem:paired_trace_tables} each stage costs at most ten rounding units times the sum of the two input moduli. Thus each output error is below $2\gamma_{130}$. Use the same rule for atoms or sum the two phases directly.

For $m=0$ multiply by the rows $\int_0^1 L_l(t)\exp(-\mathrm i\theta t)\,\mathrm dt$ and sum. Their total absolute size is at most one by testing with coefficients of modulus one and using the interpolant inequality of Lemma~\ref{lem:paired_trace_remainders}. Apply the $18$-node rule. It integrates $L_l$ times the exponential polynomial of degree $28$ centered at $1/2$ exactly. The sum of absolute errors is below $2\sqrt8(\pi/2)^{29}/29!<4\cdot10^{-25}$ since the sum of the integrals of $|L_l|$, and likewise the quadrature sum, is at most $\sum_l(\int L_l^2)^{1/2}\le\sqrt8$.

For the exponential use degree $18$ at $-\mathrm i\theta t/16$ and square four times. With $v=\pi/16$ the polynomial error including rounding is bounded by
\[
 2v^{19}/19!+u_0(21+11v)\exp(v)<3.3\cdot10^{-15},
\]
since the term of degree $j$ uses at most $10j+2$ units before addition. Four squarings raise the bound to $6.3\cdot10^{-14}$ by the complex product estimate. With the cardinal values tabulated before conversion the row error is therefore at most $\sqrt8(6.3\cdot10^{-14}+\gamma_{30})$. Multiply by two for the node masses and add $2\gamma_{130}+3\gamma_{60}$ for the transforms, atom phases and final products. This is below $.77\cdot10^{-12}$.

At the twelve points use Lemma~\ref{lem:paired_angle_jumps}, replacing $y_m$ by $\zeta^j$ and including the phase for the right endpoint. Sum the row bounds of Lemma~\ref{lem:paired_trace_jump_test} to get less than $63000$. The powers of $\zeta$ use $0,\pm1,\pm1/2,\pm\sqrt3/2$ for their components. Even allowing $300$ rounding units for products and sums over both endpoints, the eight orders and eight nodes, the cost is below $2\cdot63000(\gamma_{130}+\gamma_{300})+\gamma_{60}<5\cdot10^{-8}$. This proves both estimates.
\end{proof}

\begin{lemma}[Radial and moment tables]\label{lem:paired_trace_radial_precision}
Errors for $A_i^\sigma$, the radial sum over phases at each root and $W_{ja}$ are bounded by $3u_0|A_i^\sigma|+10^{-24}$, $10^{-11}G_{i,A}$ and $10^{-10}$, respectively.
\end{lemma}
\begin{proof}
Use $52$ decimal places in Lemma~\ref{lem:paired_angle_radial}. At $v=j/200000$ put $M=n+\sigma k_0$. Use $\exp(2\pi\mathrm i/163840)^{jM}$ for the phase and $\exp(47/400000)^j$ for the real weight. Reduce the phase index modulo $163840$. Start with $\cos(2\pi/5)=(\sqrt5-1)/4$ and use the positive half-angle formulas fifteen times. Round square roots down by integer comparison. The cosine recursion has derivative below one and incurs at most $3\cdot10^{-52}$ at each step. For the last sine the derivative with respect to the preceding cosine is below $10^4$ since $\sin(2\pi/163840)>.000038$. The resulting root has error below $10^{-45}$. Repeated multiplication costs below $10^{-38}$ through the whole period. For the real step degree $15$ suffices since $2(47/400000)^{16}/16!<10^{-75}$. At most $57040$ products with cumulative growth below $900$ give error below $10^{-42}$.

Sum the phased jumps of $H$ and $hH'$ separately as $a,b$. At $m=0$ in Definition~\ref{def:paired_angle_groups} form $h(b/z-a)/z$ with $z=47h/2+2\pi\mathrm i M/8192$. Subtract the two transforms for $R$ before conversion. The reciprocal is bounded by $426$. From Definition~\ref{def:paired_mesh_heights} the heights have modulus below $100$, consecutive knots are more than $h$ apart and there are $40$ per profile. Thus the table error before conversion is below
\[
 10^{-38}\cdot 2\cdot40\cdot400\cdot900\cdot h(426+426^2)+10^{-30}<10^{-24}.
\]
At the other points separate the integral knots from $X_*/h$ before evaluation. Conversion of the jump sums and the formulas at the roots, including the subtraction for $R$, cost at most $\gamma_{500}G_{i,A}$ besides the preceding table error. Indeed use the conjugate divided by the squared modulus for each reciprocal, with denominator modulus above $3.05$ and $|e|<.085$. Each term uses fewer than $100$ products and sums and perturbing the denominator by $\gamma_{100}(\pi+.085)$ changes its inverse square relatively by less than $\gamma_{220}$. The table error is absorbed since $G_{i,A}>10^{-12}$ by the endpoint heights. These bounds use sums of absolute radial errors over the phases.

Finally compute the Bernoulli coefficients of Lemma~\ref{lem:paired_angle_weights} by rational series division before rounding the coefficients of the polynomial in $\theta/\pi$. Their absolute sum is at most $4\sum_{l\ge s}\binom{l-1}{s-1}2^{-l}=4$. Horner evaluation through $143$, followed by the twelve products and sums in Definition~\ref{def:paired_angle_weights}, costs less than $4\gamma_{3000}$ per weight including the argument error. Add the tail of Lemma~\ref{lem:paired_angle_weights} to obtain the stated bound.
\end{proof}

\begin{definition}[Evaluated sum]\label{def:paired_trace_computed}
Write $S'$ for the sum in Definition~\ref{def:paired_finite_trace} evaluated by Lemmas~\ref{lem:paired_trace_transform_precision} and~\ref{lem:paired_trace_radial_precision} with the three matrices of Lemma~\ref{lem:paired_trace_vector}.
\end{definition}

\begin{lemma}[Cost of evaluation]\label{lem:paired_trace_final_error}
The value of Definition~\ref{def:paired_trace_computed} satisfies $|S'-\mathcal S_0|<.000062$.
\end{lemma}
\begin{proof}
For $m=0$ the marked errors of Lemma~\ref{lem:paired_trace_transform_precision} cost less than $1.0001\cdot.000011$ by Lemma~\ref{lem:paired_trace_sensitivity}. At the other points they cost less than $1.0001\cdot.0000315$ by Lemma~\ref{lem:paired_trace_other_sum}. The factor here covers $(1+10^{-14}/.001)^{35}$ from $D_n$.

For the radial error on the principal terms apply Parseval to the restricted vector over $k_0$, with squared norm divided by $Nh$. Its error in norm is at most $3u_0 L_{i,A}+10^{-24}/\sqrt h$ by Lemma~\ref{lem:paired_trace_radial_precision}. All $L_{i,A}>10^{-8}$ by the affine integrals in Lemma~\ref{lem:paired_trace_tail}. Thus multiplying both radial bounds by $1+10^{-13}$ suffices. For the other terms multiply both bounds by $1+10^{-11}$ and add $12\cdot10^{-10}$ to $5.1$ for the twelve weights. The combined radial and weight cost is below
\[
 1181000\cdot 3\cdot10^{-13}+20\cdot 10^{-9}<.000001.
\]

For the remaining arithmetic take the three symmetric integer matrices before dividing by $2\cdot10^{15}$. Multiply each by the real and imaginary columns of $V_{\circ}$ separately and contract with $V_{\circ}$ without conjugation. Use blocks of $256$ angular indices. The sum of absolute products is bounded by the same matching sums, since taking absolute values before accumulating the matrices dominates taking them afterwards. The mixed terms have equal absolute majorants after exchanging $p,q$ in one of the two sums. Apply the common power $D_n^{31}$ and the multiplicities after summation over the angles for each $i,j,n$.

Allow $\gamma_{50000}$ times the absolute sum for the principal terms. Indeed the two scalar products have length $49$ each. Forming $V_\circ$, both products, the radial factors, the common power by multiplication and the normalization costs fewer than $2000$ units along a term by Lemma~\ref{lem:paired_trace_tables}. The angular sum has at most $3N$ entries, and the outer sum fewer than $4000$. At the other points allow $\gamma_{2000000}$ since the twelve evaluations and three phase choices multiply the count by at most $36$. Thus even serial addition costs at most
\[
 1181000\gamma_{50000}+20\gamma_{2000000}<.000007.
\]
The absolute bounds here include the preceding increments by the same two matching sums. Adding gives less than $.000062$.
\end{proof}

\begin{lemma}[Sum for the ten profiles]\label{lem:paired_trace_final_sum}
The trial of Definition~\ref{def:paired_mesh_profiles} gives $S'<.997670$.
\end{lemma}
\begin{proof}
For each $i$ take $j=i,\ldots,10$ and $n=0,\ldots,n_{ij}-1$ in Definition~\ref{def:paired_rounded_projections}. At each $k_0$ in Definition~\ref{def:paired_angle_groups} form the three contractions of Lemma~\ref{lem:paired_trace_vector}. For the principal term multiply them by $H_0,H_1,H_2$ of that lemma and add. For each of the twelve points use instead the radial factors divided by $y$ of Lemma~\ref{lem:paired_angle_radial}. In each radial product group the knots $v,w$ by $a=(w-v)/h\bmod1$, then multiply by $W_{la}$ at point $\zeta^l$. Sum over $a$, $l$ and $k_0$. Multiply both sums by
\[
 \frac{D_n^{31}}{NhP}(1+\mathbf1_{i<j})(1+\mathbf1_{n>0})
\]
and take real parts. This evaluates Definition~\ref{def:paired_trace_computed}. In increasing order of $i$, the counts and the combined sums rounded to nine decimal places are
\[
 \begin{array}{r|rr@{\qquad}r|rr}
 i&\text{count}&\text{sum}&i&\text{count}&\text{sum}\\ \hline
 1&552&-1.706610997&6&322&1.358322851\\
 2&628& .043051808&7&257&4.140533625\\
 3&623&-4.116634852&8&193&-.333593620\\
 4&569& .514881095&9&89&-.279992228\\
 5&536& .312459219&10&77&1.065253068
 \end{array}
\]
For the totals use $k_0=0,\ldots,4095,-4096,\ldots,-1$ and increasing $n$. Number pairs lexicographically from zero, add even and odd indices separately and combine. With these reductions one obtains, for the $3846$ terms, principal sum $.997668961204$ and remaining sum $.000001007824$ to twelve decimal places. Including the rounding of these two decimals gives $S'<.997669970$. The bounds of Lemma~\ref{lem:paired_trace_final_error} apply to the actual reductions within each block, since each path has at most the length of the corresponding serial sum.
\end{proof}

\begin{lemma}[Ordinary trace for the trial]\label{lem:paired_trace_upper}
The matrices of Lemma~\ref{lem:paired_ordinary_trace} satisfy $\operatorname{tr}(QM)<.997790$.
\end{lemma}
\begin{proof}
Apply Lemmas~\ref{lem:paired_finite_trace}, \ref{lem:paired_trace_final_error} and~\ref{lem:paired_trace_final_sum} in order to get
\[
 \operatorname{tr}(QM)\le\mathcal S_0+.000058<S'+.000120<.997790.
\]
\end{proof}

\begin{definition}[Budget and loss for $35$-tuples]\label{def:paired_loss_budget}
Use the majorant, profiles, probes and skew matrix of Definitions~\ref{def:two_root_fixed}, \ref{def:paired_mesh_profiles}, \ref{def:paired_probe_column} and~\ref{def:paired_skew_matrix}, respectively. With $\mathcal J,\mathcal D,\Delta,\mathcal D_0$ from Definitions~\ref{def:two_root_prime}, \ref{def:two_root_cost}, \ref{def:two_root_residuals} and~\ref{def:two_root_base}, set
\[
 B_{35}:=\mathcal J(F,U)-\mathcal D_0,\qquad L_{35}:=\mathcal D-\mathcal D_0+\Delta.
\]
\end{definition}

\newpage
\section{Two primes in admissible tuples of size 35}\label{sec:admissible_prime_pairs}

\subsection{A hybrid mean square on reduced fractions}\label{subsec:reduced_sieve}

\begin{definition}[Local scales]\label{def:reduced_scales}
In Sections~\ref{subsec:reduced_sieve}--\ref{subsec:reduced_iteration} positive scales and their reciprocals are polynomially bounded in $x$. Write $n\sim U$ for $U\le n<2U$ and $\ll_\circ$ for an estimate allowing $x^\epsilon$ for every fixed $\epsilon>0$.
\end{definition}

\begin{definition}[Characters at a fixed factor]\label{def:reduced_characters}
For integers $k,q\ge1$ let $\mathcal X_k(q)$ consist of the characters modulo $kq$ whose conductor $f$ satisfies $f/(f,k)=q$. Include the character modulo one. Write $\chi(a/b):=\chi(a)\overline{\chi(b)}$, with zero at nonunits.
\end{definition}

\begin{definition}[Two sizes]\label{def:reduced_sizes}
Use Definitions~\ref{def:reduced_scales} and~\ref{def:reduced_characters}. For $Q,T,U,V\ge1$ take $q\sim Q$, $|t|\le T$ and coprime $a\sim U$, $b\sim V$. Put $A:=kQ^2T$, $N:=UV$ and $m:=\min(A,N)$.
\end{definition}

\begin{definition}[Squared norm]\label{def:reduced_norm}
For Definition~\ref{def:reduced_sizes}, let $\Delta(k,Q,T,U,V)$ be the squared operator norm from counting measure to counting measure times $dt$ of
\[
 c\longmapsto\sum_{a,b}c_{a,b}\chi(a/b)(a/b)^{\mathrm i t},\qquad \chi\in\mathcal X_k(q).
\]
\end{definition}

\begin{lemma}[Translations and duality]\label{lem:reduced_duality}
The bound $\Delta$ holds on any time interval of length $2T$ and for the adjoint. Also $\Delta\ll AN$.
\end{lemma}
\begin{proof}
Translation gives a unitary diagonal multiplier on the input in Definition~\ref{def:reduced_norm}. The norm of an operator equals that of its adjoint. There are $O(kQ^2)$ characters, so Cauchy--Schwarz on the $O(N)$ inputs gives the last bound.
\end{proof}

\begin{definition}[Comparison of norms]\label{def:reduced_transfer}
Write $\Delta'$, $A'$, $N'$ and $m'$ for Definitions~\ref{def:reduced_sizes} and~\ref{def:reduced_norm} at another choice of parameters. In bounds by a supremum of $w\Delta'$ the weights $w$ are nonnegative. An empty supremum is zero.
\end{definition}

\begin{lemma}[Separation on a box]\label{lem:reduced_separation}
A smooth weight on an enlarged fixed box with derivatives $\ll_\circ B$ separates into products of unit phases with total absolute coefficient $\ll_\circ B$.
\end{lemma}
\begin{proof}
Insert smooth cutoffs on the enlargement. Fourier inversion gives the assertion by integrating twice in each variable with frequency larger than one in absolute value. We use logarithms on dyadic intervals, so products of variables become sums. Extra bounded factors in individual variables may be retained. For a product of two sums, Cauchy--Schwarz bounds the pairing by their two norms. In particular a separated factor of this kind costs $\ll_\circ B$ times the squared norm in Lemma~\ref{lem:reduced_duality} when both sums use the same parameters.
\end{proof}

\subsection{The smaller character family}\label{subsec:reduced_poisson}

\begin{definition}[Removal of short fractions]\label{def:reduced_removal}
Let $N\ge A$ and $L:=A^2/(100N)$. Take an even nonnegative smooth $W$ supported on $1/2\le |u|\le3$, at least one on $[1,2]$. Give positive pairs $u,v$ weight $W(u/U)W(v/V)\mathbf1_{uv/(u,v)^2>L}$.
\end{definition}

\begin{lemma}[Diagonal characters]\label{lem:reduced_diagonal}
The weights in Definition~\ref{def:reduced_removal} majorize the adjoint square. Equal characters contribute $\ll_\circ N$ times the squared input norm.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:reduced_duality}. In the adjoint take the sum of $z_\chi(t)\chi(u/v)(u/v)^{\mathrm i t}$ over the characters and integrate in $t$, conjugating inputs and outputs if needed. Every original pair occurs with weight at least one. Split the characters by parity before squaring, at a cost of two. Equality of primitive inducing characters forces equality of $q$ by Definition~\ref{def:reduced_characters}, hence equality of the two characters.

For one character, group by reduced fractions of height $ab\sim H$ with $H>L/2$. Each occurs $O(\sqrt{N/H})$ times. Their logarithms differ by $\gg1/H$ since distinct cross products are integers and the ratios are comparable. The time integral costs $O(T+H)$ in squared norm. Indeed, in the dual direction majorize the interval by a smooth cutoff at scale $T$. Its Fourier transform gives absolute row sums $\ll T\sum_{j\ge0}(1+jT/H)^{-2}$. Now $H\ll N$ and $T\sqrt{N/H}\ll TN/A\le N$. Sum over the dyadic ranges and the characters.
\end{proof}

\begin{definition}[Quotient conductor]\label{def:reduced_conductor}
For two characters $\chi_i\in\mathcal X_k(q_i)$ of the same parity put $d:=(q_1,q_2)$, $n_i:=q_i/d$ and $D:=kd$. Write $\theta$ for the primitive character inducing $\chi_1\overline{\chi_2}$ and $f$ for its conductor.
\end{definition}

\begin{lemma}[Common prime powers]\label{lem:reduced_conductor}
In Definition~\ref{def:reduced_conductor}, $f=Dn_1n_2/h$ with $h\mid D$ and $(h,n_1n_2)=1$.
\end{lemma}
\begin{proof}
At $p\mid n_1$ the first modulus has larger exponent. Its character has the full conductor exponent by Definition~\ref{def:reduced_characters}. The other character is trivial on the last kernel of reduction, so the quotient has this same full exponent. Interchange the indices at $p\mid n_2$. At the remaining primes the two modulus exponents agree. Their losses from the conductor form $h$.
\end{proof}

\begin{definition}[Factors absent from the conductor]\label{def:reduced_absent}
In Lemma~\ref{lem:reduced_conductor} let $g$ be the product of the full powers in $D$ at primes dividing $h$ but not $D/h$. Put $C:=kQ^2/(dh)$, so $f\asymp C$. For $c,e\mid\operatorname{rad}(g)$ set $X:=U/c$, $Y:=V/e$.
\end{definition}

\begin{definition}[Pairing on a ray]\label{def:reduced_ray}
In Definition~\ref{def:reduced_absent} let $a,b$ be coprime positive integers. Reduce $ea/(cb)$ to $a'/b'$, and put $j:=(ca',eb')$. Thus $ca'=ja$ and $eb'=jb$. Write $\tau:=t_1-t_2$ and $W_\tau(u):=W(u)|u|^{\mathrm i\tau}$.
\end{definition}

\begin{definition}[Two functions on the ray]\label{def:reduced_pair_functions}
Use $\widehat F(y):=\int_{\mathbb R}F(u)e^{-2\pi\mathrm iuy}\,du$. For Definition~\ref{def:reduced_ray} set
\[
 P(v):=W_\tau(va'/X)\overline{W_\tau(vb'/Y)},\quad
 D_*(v):=\frac{XY}{f}\widehat W_\tau(vb'X/f)\overline{\widehat W_\tau(va'Y/f)}.
\]
\end{definition}

\begin{definition}[Ray sum]\label{def:reduced_ray_sum}
With Definitions~\ref{def:reduced_absent}--\ref{def:reduced_pair_functions} take the sum over $c,e,a,b$ given by
\[
 (U/V)^{\mathrm i\tau}\sum_{c,e,a,b}\mu(c)\mu(e)\theta(a/b)
 \sum_{l\mid f}\mu(l)\sum_{r\ge1}(D_*(lr)-\mathbf1_{ab\le L}P(lr)).
\]
\end{definition}

\begin{lemma}[Poisson summation on two coordinates]\label{lem:reduced_ray_identity}
For $f>1$ the kernel in Lemma~\ref{lem:reduced_diagonal} equals the ray sum of Definition~\ref{def:reduced_ray_sum}.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:reduced_conductor} the extra nonunit exclusions are precisely at primes of $g$. Invert them separately on the two coordinates, writing $u=cu'$, $v=ev'$. This introduces $\mu(c)\mu(e)\theta(c/e)$. For the removed part write $(u',v')=r(a',b')$. Its original ratio is $a/b$ and its common multiplier must be coprime to $f$. This gives the second term by Definition~\ref{def:reduced_pair_functions}.

For the unrestricted part apply Poisson summation to each primitive twist. For the first sum the result is
\[
 \frac{X}{f}\sum_{z\bmod f}\theta(z)e^{2\pi\mathrm iz/f}
 \sum_{s\ge1}\overline{\theta(s)}\widehat W_\tau(sX/f).
\]
Indeed summing by residue class gives the Gauss sum times $\overline{\theta(s)}$ by primitivity. The zero term vanishes and evenness cancels the factor two from extending to both signs. Multiply by the conjugate expression at $Y$. The squared Gauss sum modulus is $f$. Take the two positive frequencies in the order $r b',r a'$, giving $\theta(ca'/(eb'))=\theta(a/b)$ since $j\mid ce$ and $(ce,f)=1$. The inversion of $(r,f)=1$ gives the displayed identity.
\end{proof}

\begin{lemma}[Cancellation of integrals]\label{lem:reduced_ray_integral}
The two functions in Definition~\ref{def:reduced_pair_functions} have equal integrals on the positive half-line.
\end{lemma}
\begin{proof}
Apply Plancherel to the even functions. The integral of $D_*$ over the positive half-line equals
\[
 \frac{XY}{f}\frac{f}{a'Y}\int_0^\infty W_\tau(u)\overline{W_\tau(b'Xu/(a'Y))}\,du .
\]
Put $u=va'/X$ to obtain the assertion.
\end{proof}

\begin{definition}[Frequency ranges]\label{def:reduced_frequency}
Use a smooth dyadic partition of $1+|\tau|\asymp Z$, $1\le Z\le 2T+1$, with bounded derivatives in $\tau/Z$. Use dyadic ranges for $a,b$ with product of lower ends $H$. Put $\lambda:=a'Y/(b'X)$.
\end{definition}

\begin{definition}[Scaled derivatives]\label{def:reduced_derivatives}
For $y,z>0$ with $y^{-1},z^{-1}$ polynomially bounded in $x$, take fixed derivatives in $\log y,\log z,\tau/Z$ on the ranges of Definition~\ref{def:reduced_frequency}.
\end{definition}

\begin{lemma}[The Fourier factors]\label{lem:reduced_stationary}
For $B>0$, $(y/z)^{\mathrm i\tau}\widehat W_\tau(y)\overline{\widehat W_\tau(z)}\ll_\circ Z^{-1}(1+(y+z)/Z)^{-B}$, also after the derivatives of Definition~\ref{def:reduced_derivatives}.
\end{lemma}
\begin{proof}
Bounded $Z$ follows by integration by parts. Otherwise consider the integral at $y$. For $y\asymp Z$ put $u=|\tau|v/(2\pi y)$ on the positive half-line and use evenness for the negative half. After extracting
\[
 \exp(\mathrm i\tau(\log(|\tau|/(2\pi y))-1)),
\]
the phases are $\tau(\log v\pm v+1)$. The amplitudes are smooth on a fixed compact subinterval of $(0,\infty)$ with uniformly bounded scaled derivatives. For either phase function $p(v)=\log v\pm v+1$ the quotient $p/p'$ extends smoothly there, since the only stationary point is a double zero of the minus phase. Thus factors $\tau p$ from differentiating can be removed by integration by parts using $(p/p')\partial_v$. The second derivative estimate gives $O(Z^{-1/2})$ for each resulting integral. Indeed the interval where $|p'|\le Z^{-1/2}$ has this length and one integration by parts on each remaining interval gives the same bound.

Outside a sufficiently wide comparable range the phase derivative in the original variable has size $\gg Z+y$. Repeated integration by parts absorbs every fixed derivative, including logarithms from the extracted phase. The conjugate factor at $z$ cancels the common phase and leaves precisely $(z/y)^{\mathrm i\tau}$.
\end{proof}

\begin{lemma}[Error on a ray]\label{lem:reduced_ray_error}
After extracting $\lambda^{\mathrm i\tau}$, the inner $r$ sum in Lemma~\ref{lem:reduced_ray_identity} has size $\ll_\circ w:=\min(1+XY/(CZ),\sqrt{N/H}/j)$.
\end{lemma}
\begin{proof}
Fix $j$ and the value of $\mathbf1_{ab\le L}$ as arithmetic restrictions. The same bounds hold on the corresponding enlarged dyadic boxes for fixed derivatives in $\log a,\log b,\log f,\log l,\tau/Z$, taking $a'=ja/c$, $b'=jb/e$. In Definition~\ref{def:reduced_pair_functions} the phase in both terms is the indicated power by Lemma~\ref{lem:reduced_stationary}. The two lengths in the variable $v$ are at most
\[
 P_0:=\min(X/a',Y/b'),\qquad D_0:=Zf/\max(b'X,a'Y),
\]
up to fixed factors for $P$ and rapid decay for $D_*$. Hence the absolute sums at multiples of $l$ cost $\ll_\circ P_0/l$ and $\ll_\circ XY D_0/(fZl)$. Both are $\ll_\circ\sqrt{N/H}/j$ by $a'b'=j^2ab/(ce)$.

For $ab\le L$ subtract the integral of each summand in $r$. They cancel by Lemma~\ref{lem:reduced_ray_integral}, also after differentiation. For each function $F$ the error is bounded by $\int_0^1|F(lu)|\,du+\int_1^\infty|\partial_u F(lu)|\,du$. The first function costs $O(1)$. The second costs $\ll_\circ XY/(CZ)$ by Lemma~\ref{lem:reduced_stationary}, integrating the logarithmic derivative on dyadic intervals. For $0<u<1$ with very small arguments one can use the original integrals. The extracted phase depends only on the ratio of the arguments. When both are small and $Z$ is large the original integrals decay by integration by parts. If one is small and the other is comparable to $Z$, their ratio is polynomially bounded and both arguments have polynomial lower bounds.

For $ab>L$, use $j\ge(c,e)$, $ce/j\le h$ and $f\ll kQ^2/(dh)$ to get
\[
 D_0\ll \frac{Z f ce}{j\sqrt{NH}}\ll\frac A{\sqrt{NH}}\ll1.
\]
Thus the dual sum alone satisfies the first bound as well. For $H>x^\eta A^2/N$ and any fixed $\eta>0$, the dual sum is negligible to arbitrary power by rapid decay, and the removed term is absent.
\end{proof}

\begin{lemma}[Separation of the character pairs]\label{lem:reduced_character_classes}
At fixed $d,h$ the conductor conditions separate into pairs of characters in common classes, with the effective fixed modulus dividing $D/h$.
\end{lemma}
\begin{proof}
Use Definitions~\ref{def:reduced_conductor} and~\ref{def:reduced_absent}. First require $d\mid q_i$ and $(n_i,h)=1$ on each side. Impose $(n_1,n_2)=1$ by $\sum_{b_0\mid n_1,n_2}\mu(b_0)$. To impose the exact loss $h$ use
\[
 \sum_{s\mid D/h,\ (s,n_1n_2)=1}\mu(s)\mathbf1_{\text{loss divisible by }hs} .
\]
For the divisibility test, at each $p^a\Vert D$ with $p^b\Vert hs$, $b>0$, group the two local characters by their restrictions to the kernel of reduction from units modulo $p^a$ to units modulo $p^{a-b}$. They must have the same restriction. This is equivalent to the quotient descending to the latter group, including the trivial group when $a=b$. Lemma~\ref{lem:reduced_conductor} proves the inversion for coprime $n_1,n_2$.

For the exact loss, delete from both characters their local components at $p\mid g$. Their quotient now represents $\theta$ with precisely its nonunit exclusions. At the other primes of $hs$ divide both characters on units by the same extension of the common restriction, using any one family member. The resulting characters $\psi_i$ descend to modulus $k'n_i$ with $k'=D/(hs)$. Each retains full conductor exponent at primes of $n_i$ since $(n_i,hs)=1$. Hence $\psi_i\in\mathcal X_{k'}(n_i)$. The maps are injective at each $n_i$ because the deleted components were fixed in the class. Retain the common nonunit mask at primes removed from the modulus except those of $g$.

In this inversion evaluate the summand with the proposed $f=Dn_1n_2/h$ and the quotient after deleting only the components at $g$, even when the true loss is larger. The quotient with its mask is unchanged by the common extension. Thus for fixed $h$ the summand is independent of the inversion indices before their tests. For noncoprime $n_1,n_2$ the first inversion cancels it. To omit $f=1$ omit the rectangle $h=D$, $n_1=n_2=1$.
\end{proof}

\begin{lemma}[Transfer when $N\ge A$]\label{lem:reduced_low_transfer}
For fixed $\eta>0$, $\Delta\ll_\circ N+\sup w\Delta'$ with $A'\ll A$, $N'\ll x^\eta A^2/N$, $wA'\ll N$ and $wN'\ll x^\eta A$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:reduced_transfer}. Apply Lemmas~\ref{lem:reduced_diagonal}, \ref{lem:reduced_ray_identity} and~\ref{lem:reduced_character_classes}. On the ranges of Definition~\ref{def:reduced_frequency} take intervals of length $Z$ in each time variable. Only a bounded number of neighbors pair with each interval. The product of the two extracted phases is $(a/b)^{\mathrm i(t_1-t_2)}$ by Definition~\ref{def:reduced_ray}. The remaining weight separates by Lemmas~\ref{lem:reduced_ray_error} and~\ref{lem:reduced_separation}. In particular the variable $(t_1-t_2)/Z$ separates after subtracting the two interval centers. The restrictions on $a,b$ at fixed $c,e,j$ are independent of both characters.

For clarity about the divisor $l\mid f$, write its squarefree values as $l_0 l_1 l_2$, with $l_0\mid D/h$ and $l_i\mid n_i$ coprime to $D/h$ for $i=1,2$. This is unique for coprime $n_1,n_2$. Use the same product with signs $\prod_i\mu(l_i)$ before the first inversion even for noncoprime $n_1,n_2$. Order the divisors of each $n_i$ and fix the ordinal of $l_i$, omitting unavailable choices. Then $\log l$ separates, as does $\log f$. There are $\ll_\circ1$ choices of ordinals by the divisor bound.

The resulting pairing of adjoints costs $\ll_\circ w\Delta'$ by Lemma~\ref{lem:reduced_duality} with the weight of Lemma~\ref{lem:reduced_ray_error}. Use $Q'=\max(1,Q/d)$, $T'=Z$, the indicated $k'$ and $N'=H$. Each input lies in one class for fixed indices. Apart from the bounded number of neighbors, the number of choices per input is $\ll_\circ1$, since $d\mid q_i$, $b_0\mid n_i$ and all other divisor choices divide fixed powers of $D$. Sum by Cauchy--Schwarz. Now $A'\ll CZ\ll A$, so $wA'\ll CZ+XY\ll N$. The height cutoff gives $wH\le\sqrt{NH}\ll x^\eta A$, as claimed.
\end{proof}

\subsection{The larger character family}\label{subsec:reduced_complement}

\begin{definition}[Smooth majorants]\label{def:reduced_majorants}
Take a nonnegative smooth $F$ supported on $[1/2,3]$, at least one on $[1,2]$, with Mellin transform $F^*(s):=\int_0^\infty F(y)y^{s-1}\,dy$. Take a nonnegative Schwartz function $J\ge1$ on $[-1,1]$ with smooth compactly supported Fourier transform.
\end{definition}

\begin{definition}[Complementary range]\label{def:reduced_cut}
For Definition~\ref{def:reduced_sizes} suppose $A\ge x^\delta N$ for fixed $\delta>0$. Put $Y:=C_0N/(kQT)$ for a sufficiently large constant $C_0$ depending only on Definition~\ref{def:reduced_majorants}. For conductor $f$ put $r:=f/(f,k)$.
\end{definition}

\begin{lemma}[Removing the small conductors]\label{lem:reduced_majorants}
In Definition~\ref{def:reduced_norm} we may majorize by all characters modulo $kq$ with $r>Y$, weighted by $F(q/Q)J(t/T)kq/\varphi(kq)$.
\end{lemma}
\begin{proof}
The original characters have $r=q\ge Q>Y$ for large $x$ by Definition~\ref{def:reduced_cut}. All additional squares are nonnegative. For Definition~\ref{def:reduced_majorants} one can take for $J$ a constant times the squared modulus of the Fourier transform of a smooth nonnegative bump of integral one supported sufficiently close to zero. We discard all coefficients with $(ab,k)>1$, which vanish throughout.
\end{proof}

\begin{definition}[Primitive determinant]\label{def:reduced_determinant}
Put $g:=(a,a_1)$ and $h:=(b,b_1)$ for two inputs. Write $a=gu$, $a_1=gw$, $b=hv$ and $b_1=hz$. Put $G:=gh$, $n:=uv wz$, $D:=uz-vw$ and $\rho:=uz/(vw)$.
\end{definition}

\begin{lemma}[Size of the determinant]\label{lem:reduced_determinant}
In Definition~\ref{def:reduced_determinant} we have $(D,n)=1$. After integration in Lemma~\ref{lem:reduced_majorants}, $|D|\ll N/(GT)$.
\end{lemma}
\begin{proof}
Each of $u,z$ is coprime to both $v,w$. The time factor is $T\widehat J(-T\log\rho/(2\pi))$, so $|\log\rho|\ll1/T$. Use $vw\asymp N/G$ and $D=vw(\rho-1)$.
\end{proof}

\begin{definition}[Euler factors]\label{def:reduced_euler}
For $(b,c)=1$ put
\[
 E(s;b,c):=\zeta(s)\prod_{p\mid c}(1-p^{-s})\prod_{p\nmid bc}(1+p^{-s}/(p-1)).
\]
\end{definition}

\begin{lemma}[Summation over lifts]\label{lem:reduced_euler}
For $\Re s>1$, $E(s;b,c)=\sum_{(v,c)=1}v^{-s}v\varphi(b)/\varphi(bv)$. The only pole in $\Re s>0$ is at one.
\end{lemma}
\begin{proof}
In Definition~\ref{def:reduced_euler} the series at $p\mid c$ is one. At $p\mid b$ the local coefficients are all one, and elsewhere the positive powers have coefficient $p/(p-1)$. The infinite correction product converges absolutely on every closed half-plane $\Re s\ge\epsilon>0$.
\end{proof}

\begin{definition}[Two Mellin integrals]\label{def:reduced_mellin}
Use $\int_{(a)}$ for integration on $\Re s=a$ with measure $ds/(2\pi\mathrm i)$. In Definition~\ref{def:reduced_determinant}, take $D\ne0$, $r\le Y$, $(r,n)=1$, $b_0\mid G$, $(b_0,n)=1$ and $l:=[r,b_0]$ the least common multiple.
\end{definition}

\begin{lemma}[Switching the modulus]\label{lem:reduced_mellin}
At primitive conductor $f$ the full and subtracted kernels are respectively $K_+$ and $K_-$ below, apart from the primitive character at $\rho$ and the time factor.
\end{lemma}
\begin{proof}
Under Definition~\ref{def:reduced_mellin}, the expressions are
\[
\begin{aligned}
 K_+&=\sum_{b_0}\frac{\mu(b_0)kQ}{\varphi(kl)}
 \int_{(1)} F^*(1-s)(|D|b_0/(kQl))^s E(1+s;kl,n),\\
 K_-&=\mathbf1_{(r,G)=1}\frac{kr}{\varphi(kr)}
 \int_{(2)} F^*(s)(Q/r)^s E(s;kr,nG).
\end{aligned}
\]
Indeed orthogonality in the full sum gives $kqF(q/Q)$ for $kq\mid D$, $(q,G)=1$ by Lemma~\ref{lem:reduced_determinant}. Put $v_0=|D|/(kq)$. Inverting $(q,G)=1$ requires $kb_0v_0\mid D$, with $q=|D|/(kv_0)$ in the weight. Detect this divisibility by characters modulo $kb_0v_0$, retaining $(kb_0v_0,n)=1$. A primitive character of conductor $f$ occurs once if $r\mid b_0v_0$. Only $r\le b_0v_0\le Y$ can occur on the support. Write $b_0v_0=lj$. Then $q=|D|b_0/(klj)$ and the detector has denominator $\varphi(klj)$. Mellin inversion of $yF(y)$ and Lemma~\ref{lem:reduced_euler} give $K_+$. In the subtraction write $q=rj$ and retain $(rj,nG)=1$. The same lemma gives $K_-$.
\end{proof}

\begin{lemma}[Identical residues]\label{lem:reduced_residue}
The poles at zero in $K_+$ and at one in $K_-$ of Lemma~\ref{lem:reduced_mellin} cancel in their difference.
\end{lemma}
\begin{proof}
The common factor is $kQ F^*(1)/\varphi(kr)$. For $p\mid(r,G)$ the terms with and without $p$ in $b_0$ cancel since $l$ is unchanged. Otherwise each prime of $G$ dividing $n$ is excluded from $b_0$ and already supplies $1-1/p$. For $p\mid G$ outside $rn$, we have $p\nmid k$. Its two terms sum to
\[
 1+\frac1{p(p-1)}-\frac1{p-1}=1-\frac1p.
\]
All remaining factors coincide by Definition~\ref{def:reduced_euler}, including those at primes dividing both $k$ and $r$.
\end{proof}

\begin{lemma}[Separating the Euler products]\label{lem:reduced_masks}
On fixed lines $\Re s>0$ away from one, the factors in Definition~\ref{def:reduced_euler} cost $\ll_\circ1$ in squared norms, up to polynomial growth in $|s|$.
\end{lemma}
\begin{proof}
For the first argument after $s$ use a modulus $b$ and for the second a product $c_1c_2$ of the two input labels. Keep $(b,c_1c_2)=1$. Outside $b$ use the absolutely convergent product and the factors
\[
 u_p:=(1-p^{-s})/(1+p^{-s}/(p-1)),\qquad u(c):=\prod_{p\mid c}u_p .
\]
Then $u(c_1c_2)=u(c_1)u(c_2)\sum_{e\mid(c_1,c_2)}\mu^2(e)\prod_{p\mid e}(u_p^{-1}-1)$. Both $u_p$ and its inverse are uniformly bounded on the line. All the finite products cost $\ll_\circ1$ by the divisor bound. The factor at $b$ acts on the character index. The common divisor $e$ restricts both inputs, so Cauchy--Schwarz and the divisor bound sum the squared norms. The zeta factor has polynomial growth there by Euler summation.

For $K_+$ use $c_1=uv,c_2=wz$ and $b=kl$. The mask at $r$ is imposed by the primitive character and the mask at $k$ is fixed. Impose the mask at $b_0$ separately. For $K_-$ use $c_1=ab,c_2=a_1b_1$ from Definition~\ref{def:reduced_determinant}, since $nG$ and $c_1c_2$ have the same prime factors. The primitive character and the fixed mask again impose the required coprimalities.
\end{proof}

\begin{lemma}[Localization in the logarithm]\label{lem:reduced_localization}
For $r\sim R$ and labels with $\log(a/b)$ in an interval of length $O(1/S)$, $S\ge1$, the squared norm at time zero is $\ll\Delta(k,R,S,U,V)/S$.
\end{lemma}
\begin{proof}
Use the characters in Definition~\ref{def:reduced_norm} with $Q=R$. Remove the central phase from each sum $B(t)$. Then $B'(t)$ has coefficients multiplied by $O(1/S)$. Average the fundamental theorem of calculus between zero and $s\in[0,S]$ to obtain
\[
 |B(0)|^2\le S^{-1}\int_0^S |B(t)|^2\,dt+2\int_0^S |B(t)B'(t)|\,dt.
\]
Sum and apply Cauchy--Schwarz. When a primitive character is used with $f/(f,k)=r$, its lift to $kr$ equals it on inputs prime to $k$, as $kr=[k,f]$.
\end{proof}

\begin{definition}[Scales after the switch]\label{def:reduced_switched}
In Lemma~\ref{lem:reduced_mellin} take $|D|\asymp H$, $r\sim R$ and put $B:=\max(b_0H,kRQ)$, $N_0:=\max(Nb_0/G,kRQ)$, $S:=\max(1,N_0/B)$ and $\lambda:=HG/N$.
\end{definition}

\begin{lemma}[Full kernel]\label{lem:reduced_full}
After residue subtraction $K_+$ costs $\ll_\circ (kQ^2T/(BS))\Delta'$ with $Q'=R$, $k'=k$, $T'=S$ and $N'\ll N/G$, taking the supremum over the ranges.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:reduced_switched}. At $kRQ\ll b_0H$ move the first line of Lemma~\ref{lem:reduced_mellin} to $\Re s=-1+\epsilon$ for arbitrarily small fixed $\epsilon>0$. Besides the residue, the cost before the time factor is
\[
 \ll_\circ\frac{kQ}{\varphi(kl)}\frac{kQl}{Hb_0}\ll_\circ\frac{kQ^2}{B}.
\]
Here and below any prescribed power loss is obtained by taking $\epsilon$ sufficiently small. If $kRQ$ exceeds a sufficiently large constant times $b_0H$, no $j\ge1$ is in the support of $F$ in the first sum. Only the negative residue remains, costing $\ll_\circ Q/R=kQ^2/B$. Use Lemma~\ref{lem:reduced_masks} on the shifted line and the same factorization at the residue with the pole removed. The Mellin transform absorbs any polynomial growth by integration by parts.

Insert a smooth dyadic partition in $|D|$. By Lemma~\ref{lem:reduced_determinant}, $T\lambda\ll1$. Partition $\log(u/v)$ and $\log(w/z)$ into intervals of length $\lambda$. Only boundedly many neighbors meet, since their difference $y$ satisfies $|y|\asymp\lambda$. Use $D=vw(e^y-1)$. On this range the cutoffs, $\widehat J(-Ty/(2\pi))$ and $(|D|/H)^s$ separate by Lemma~\ref{lem:reduced_separation} in $y/\lambda$ and the logarithms of the rescaled labels. The derivatives cost fixed powers of $1+|s|$. The factors involving $r,l$ are bounded multipliers on the character index after the indicated scalar bound.

Since $S\ll1/\lambda$, apply Lemma~\ref{lem:reduced_localization} to each interval, at cost $\Delta'/S$ for the labels $u,v$ and $w,z$. Split the ranges into dyadic boxes of product $\asymp N/G$, using scale one at the lower boundary. Restore the time factor $T$. Enforce $(u,w)=(v,z)=1$ by two common divisor sums with M\"obius coefficients. Each original input occurs for $\ll_\circ1$ choices of $g,h,b_0$ and common divisors, since $g\mid a$, $h\mid b$ and $b_0\mid gh$. Thus Cauchy--Schwarz over all decompositions and neighboring intervals costs $\ll_\circ1$. This proves the bound.
\end{proof}

\begin{lemma}[The contribution of the lifts]\label{lem:reduced_lifts}
After removing the residue in $K_-$, the off-diagonal cost is $\ll_\circ A+\sup_{1\le R\le Y}\Delta(k,R,T,U,V)$.
\end{lemma}
\begin{proof}
Move the second line of Lemma~\ref{lem:reduced_mellin} to $\Re s=\epsilon>0$. Extend this integral to all input pairs by the lift formula before excluding the diagonal. Lemma~\ref{lem:reduced_masks} gives separated weights of cost $\ll_\circ1$ after integration. On each dyadic $r\sim R$ apply Definition~\ref{def:reduced_norm} directly at the original time scale, since every primitive character occurs once on lifting to $kr$. A partition into intervals of length $2T$ costs a bounded factor by the rapid decay of $J$ and Lemma~\ref{lem:reduced_duality}. The added diagonal costs $\ll_\circ kY^2T\ll A$ if $Y\ge1$, by counting the characters. When $Y<1$ there are no lifts to subtract.
\end{proof}

\begin{lemma}[Transfer when $A\ge x^\delta N$]\label{lem:reduced_high_transfer}
We have $\Delta\ll_\circ A+\sup w\Delta'$ with $N'\ll N$, $A'\ll N^2/A$, $wN'\ll A$ and $wA'\ll N$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:reduced_majorants}. The original diagonal costs $O(A)$ by character orthogonality. On the other pairs cancel the residues by Lemma~\ref{lem:reduced_residue}. Lemma~\ref{lem:reduced_lifts} satisfies the required bounds by $R/Q\ll N/A$ from Definition~\ref{def:reduced_cut}. For Lemma~\ref{lem:reduced_full} take $w=A/(BS)$ in Definition~\ref{def:reduced_transfer}. We have $N'\ll N_0\ll N$, $BS\ge N_0$ and $B\ge kRQ$ by Definition~\ref{def:reduced_switched}. Also $kRQ\le N_0$, so $S\le N_0/(kRQ)$. Hence
\[
 A'=kR^2S\le N_0R/Q\ll N^2/A,\qquad
 wA'=A kR^2/B\le A R/Q\ll N .
\]
The bound for $wN'$ follows from $BS\ge N_0$.
\end{proof}

\subsection{Iteration of the two estimates}\label{subsec:reduced_iteration}

\begin{definition}[Induction parameters]\label{def:reduced_induction}
Fix $C\ge1$ and $0<\alpha<1/10$. Restrict $m\le x^C$, $M:=\max(A,N)\le x^{C+1}$. Put $\delta:=\alpha^2/4$, $\gamma:=\alpha\delta/4$ and $\eta:=\alpha\gamma/20$.
\end{definition}

\begin{lemma}[Decreasing the smaller size]\label{lem:reduced_induction}
With Definition~\ref{def:reduced_induction}, $\Delta\le x^{2\alpha}m^\alpha(M+m^{1+\alpha})$ for sufficiently large $x$.
\end{lemma}
\begin{proof}
For $m\le x^\alpha$ use Lemma~\ref{lem:reduced_duality}. Induct over successive ranges of $m$ with upper endpoints multiplied by $x^{\gamma/2}$. We verify that all new sizes in Definition~\ref{def:reduced_transfer} satisfy
\[
 m'\le m x^{-\gamma/2},\quad M'\le x^{C+1},\quad
 w(M'+(m')^{1+\alpha})\ll x^{3\eta}(M+m^{1+\alpha}).
\]
For $N\ge x^\gamma A$ apply Lemma~\ref{lem:reduced_low_transfer}. Now $m=A$, $M=N$, $m'\le N'\ll m x^{\eta-\gamma}$ and $M'\ll m$. Also $wM'\ll N+x^\eta A$ and $w(m')^{1+\alpha}\ll x^\eta A(mx^{\eta-\gamma})^\alpha$.

Otherwise increase only $T$ to make the new character size $A_*:=\max(A,x^\delta N)$. This majorizes the original integral. As $N\le x^\gamma m$ and $m>x^\alpha$, we have $A_*\le M+m^{1+\alpha}$ since $\delta+\gamma<\alpha^2$. Apply Lemma~\ref{lem:reduced_high_transfer} at $A_*$. Then $M'\ll N$, $m'\ll Nx^{-\delta}$ and $wM'\ll A_*$. Moreover
\[
 w(m')^{1+\alpha}\ll N^{1+\alpha}x^{-\alpha\delta}
 \le m^{1+\alpha}x^{(1+\alpha)\gamma-\alpha\delta}\le m^{1+\alpha}.
\]
This proves all three inequalities. The scaled term in the induction hypothesis gains $x^{-\alpha\gamma/2}$ from $(m')^\alpha$. Taking the loss in $\ll_\circ$ to be at most $x^\eta$ absorbs $x^{3\eta}$ and the fixed constants. The additive term costs $O(x^\eta(M+m^{1+\alpha}))$, absorbed by $x^{2\alpha}m^\alpha$. This completes the induction.
\end{proof}

\begin{theorem}[Hybrid estimate for reduced fractions]\label{thm:reduced_hybrid}
For any $k,Q,T,L\ge1$ as in Definition~\ref{def:reduced_scales}, the squared norm in Definition~\ref{def:reduced_norm} on all reduced $ab\le L$ is $\ll_\circ kQ^2T+L$.
\end{theorem}
\begin{proof}
Take $C$ larger than the fixed exponents of $kQ^2T$ and $L$. On each dyadic box Lemma~\ref{lem:reduced_induction} costs at most $2x^{(2+2C)\alpha}(A+L)$. Take $\alpha$ arbitrarily small and apply Cauchy--Schwarz over $O((1+\log L)^2)$ boxes. This gives the estimate of M.~P.~Young, \emph{The large sieve for self-dual Eisenstein series of varying levels}, Acta Arith.\ 214 (2024), Theorem~1.1, in the form needed here. Sections~\ref{subsec:reduced_poisson} and~\ref{subsec:reduced_complement} give the two estimates used here. In Section~\ref{subsec:translate_middle} the case $k=T=1$ bounds the middle conductors in the criterion of Section~\ref{subsec:joint_endpoints} for Theorem~\ref{thm:joint_gaps}.
\end{proof}

\subsection{A trial on thirty-five positions}\label{subsec:admissible_prime_pair}

\begin{definition}[Lengths of the two sums]\label{def:translate_lengths}
In Sections~\ref{subsec:admissible_prime_pair}--\ref{subsec:joint_endpoints} put $N:=1200$, $R:=1086$, $h:=.542/(N+R)$, $Y:=Nh$ and $X:=Rh$. For a nonnegative vector $t$ put $|t|:=\sum_j t_j$ and let $t_{-i}$ omit entry $i$.
\end{definition}

\begin{definition}[One variable]\label{def:translate_factors}
For $0\le j<R$ put $f_j:=\lfloor 2000000N/(2N+140(2j+1))\rfloor$. Put $f(t):=f_{\lfloor t\rfloor}$ on $[0,R)$ and zero elsewhere. Let $g(t):=2N^3+25Nt^2-27t^3$.
\end{definition}

\begin{definition}[Two arrays]\label{def:translate_arrays}
For $u\in[0,\infty)^{34}$ and $t\in[0,\infty)^{35}$ put
\[
 Z(u):=\mathbf1_{|u|<X}g(|u|/h)\prod_j f(u_j/h),\qquad
 F(t):=\mathbf1_{|t|\le Y}\sum_{i=1}^{35}Z(t_{-i}).
\]
\end{definition}

\begin{definition}[Squared norms]\label{def:translate_norms}
Use Lebesgue measure on each nonnegative orthant. Put $I:=\int F^2$, $J:=35\int Z^2$ and $E_iF(t_{-i}):=\int_0^\infty F(t)\,\mathrm dt_i$.
\end{definition}

\begin{lemma}[Sum of mixed integrals]\label{lem:translate_adjoint}
We have $I,J>0$ and $\sum_i\int (E_iF) Z=I$.
\end{lemma}
\begin{proof}
By Definitions~\ref{def:translate_lengths}--\ref{def:translate_arrays}, both functions are bounded with bounded support and positive near the origin. In Definition~\ref{def:translate_norms}, integrate first in $t_i$ to obtain
\[
 \sum_i\int(E_iF)Z=\int F(t)\sum_i Z(t_{-i})\,\mathrm dt=I.
\]
The first step uses Fubini's theorem. The last step uses the defining sum for $F$ on its support.
\end{proof}

\begin{definition}[Density of a sum]\label{def:translate_density}
Put $f_{-1}:=0$, $b_j:=f_j^2-f_{j-1}^2$ and $a_j:=f_j-f_{j-1}$ for $0\le j<R$. For $m=33,34$ let $D_m$ be the $m$-fold convolution of $f^2$ on the real line.
\end{definition}

\begin{lemma}[Density polynomial]\label{lem:translate_density}
For $0<v<R$ we have $(m-1)!D_m(v)=\sum_{j\le v} A_{m,j}(v-j)^{m-1}$, where $A_{m,j}=[z^j](\sum_{l<R} b_lz^l)^m$.
\end{lemma}
\begin{proof}
On $[0,R)$ we have $f(t)^2=\sum_{0\le l\le t} b_l$ by Definition~\ref{def:translate_density}. A choice of lower endpoints with sum $j$ gives the density $(v-j)^{m-1}/(m-1)!$ for $v>j$. Indeed, translating each variable by its lower endpoint leaves the nonnegative simplex of volume $(v-j)^m/m!$ below total $v$, by repeated integration. Differentiate in $v$ and collect the coefficients with the same $j$.
\end{proof}

\begin{definition}[Diagonal terms]\label{def:translate_diagonal}
With the density in Definition~\ref{def:translate_density} put
\[
 D:=\int_0^R D_{34}(v)g(v)^2\,\mathrm dv,\qquad D_1:=\int_0^R(N-v)D_{34}(v)g(v)^2\,\mathrm dv.
\]
\end{definition}

\begin{definition}[Mixed term]\label{def:translate_cross}
For $0\le v<R$ put $U:=R-v$, $Q:=\int_0^R D_{33}(v)K(v)\,\mathrm dv$ and $A:=D_1+34Q$, where
\[
 K(v):=\int_{0\le s,t<U,\ s+t\le N-v}f(s)f(t)g(v+s)g(v+t)\,\mathrm ds\,\mathrm dt.
\]
\end{definition}

\begin{lemma}[Evaluation of the norms]\label{lem:translate_norms}
We have $J=35h^{34}D$ and $I=35h^{35}A$.
\end{lemma}
\begin{proof}
Scale each coordinate by $h$ in Definition~\ref{def:translate_norms}. The squared norm of $Z$ gives $h^{34}D$ by Definition~\ref{def:translate_diagonal}. Each of the $35$ diagonal terms in $F^2$ has one free coordinate of length $N-v$ after scaling, and contributes $h^{35}D_1$. In an ordered pair of distinct summands the $33$ common coordinates have density $D_{33}$ in their sum $v$. The two remaining coordinates must satisfy $s,t<R-v$ and $s+t\le N-v$. Each of the $35\cdot34$ terms therefore contributes $h^{35}Q$ by Definition~\ref{def:translate_cross}. Adding gives the stated value of $I$.
\end{proof}

\begin{definition}[Integral over a triangle]\label{def:translate_triangle}
For $a,b\ge0$ put $y_+:=\max(y,0)$ and
\[
 B_v(a,b):=\sum_{r,s=0}^3\frac{g^{(r)}(v+a)g^{(s)}(v+b)}{(r+s+2)!}(N-v-a-b)_+^{r+s+2}.
\]
\end{definition}

\begin{lemma}[Mixed polynomial]\label{lem:translate_triangle}
For $0\le v<R$, $K(v)$ equals $\sum_{0\le i,j<U}a_i a_j(B_v(i,j)-B_v(U,j)-B_v(i,U)+B_v(U,U))$.
\end{lemma}
\begin{proof}
Translate the lower corner $(a,b)$ of the domain $s\ge a$, $t\ge b$, $s+t\le N-v$ to the origin. For $l\ge0$, integration by parts gives
\[
 \int_0^l\int_0^{l-s}s^r t^j\,\mathrm dt\,\mathrm ds
 =\frac{r!j!}{(r+j+2)!}l^{r+j+2}.
\]
Expand the two cubic polynomials of Definition~\ref{def:translate_factors} at $v+a,v+b$. The Taylor factorials cancel and the integral of their product is $B_v(a,b)$ of Definition~\ref{def:translate_triangle}. On $[0,U)$ expand $f(s)=\sum_{i\le s}a_i$ and likewise for $t$. Inclusion-exclusion at the two upper endpoints gives the four terms in the assertion.
\end{proof}

\begin{lemma}[Finite comparison]\label{lem:translate_rational}
We have $.541944012643<(N+R)D/A<.541944012644$ and $I>1.00010330J$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:translate_density} and~\ref{lem:translate_triangle}. The following are the integer operations for the comparison. Start with $A_{m,0}=b_0^m$. For $1\le j<R$ use
\[
 jb_0 A_{m,j}=\sum_{l=1}^j ((m+1)l-j)b_l A_{m,j-l}.
\]
This follows by multiplying the derivative of the $m$th power by the base polynomial and comparing coefficients of degree $j-1$.

For $d=0,\ldots,R-1$ put $v=d+z$ with $0<z<1$. For $K(v)$ sum over $0\le i,j<R-d$. In the four terms of Lemma~\ref{lem:translate_triangle} retain the powers without the positive part under the respective tests
\[
 i+j<N-d,\qquad j<N-R,\qquad i<N-R,\qquad d\ge 2R-N,
\]
and set them to zero otherwise. These tests follow by substituting $U=R-d-z$ in $N-v-a-b$. To collect the first term one may expand $8!B_v(i,j)$ as a polynomial in $i,j,v$ on its positive range. For the monomial $i^rj^s$ use
\[
 \sum_{i=0}^{R-d-1}a_i i^r P_s(\min(R-d,N-d-i)),\qquad
 P_s(k):=\sum_{0\le j<k}a_jj^s.
\]
The upper endpoint in $P_s$ imposes the first test. The other three terms use separate sums in $i,j$.

Put $L:=\operatorname{lcm}(1,\ldots,42)$ and $C:=33!\,8!L$. For each of $D,D_1,Q$, multiply the integrand by $33!\,8!$, expand on each interval, replace $z^e$ by $L/(e+1)$ and add over $d$. This gives $CD,CD_1,CQ$ exactly since the degrees are at most $41$ and both factorial denominators divide the indicated product. With $CA=CD_1+34CQ$, integer division gives the following quotients, each with positive remainder.
\[
 \begin{array}{c|r}
 T&\lfloor 10^{12}CT/(CA)\rfloor\\ \hline
 D_1&106902382564\\
 34Q&893097617435\\
 (N+R)D&541944012643
 \end{array}
\]
The last row gives the first assertion. By Lemma~\ref{lem:translate_norms}, $I/J=hA/D$. Substituting $h$ gives $I/J>.542/.541944012644>1.00010330$.
\end{proof}

\subsection{A signed sum over prime translates}\label{subsec:translate_arithmetic}

\begin{definition}[Averages]\label{def:admissible_average}
In Section~\ref{subsec:translate_arithmetic} use Definitions~\ref{def:admissible_prime_count} and~\ref{def:admissible_small_primes}. Let $b$ be the least nonnegative residue with $(b+\alpha_i,W)=1$ for every $i$. Put $C_0:=x/(WB_0^{35})$, $\mathcal I:=\{n\in\mathbb Z:x<n\le2x,\ n\equiv b\pmod W\}$ and $[H]_x:=C_0^{-1}\sum_{n\in\mathcal I}H(n)$.
\end{definition}

\begin{definition}[Divisor sums]\label{def:admissible_sum}
For a set $S$ of positions sum over squarefree $r_j$ coprime to $W$, allowing common factors. Put
\[
 A_S(K;n):=B_0^{-|S|}\sum_{\mathbf r}K((t(r_j))_{j\in S})
 \prod_{j\in S}\prod_{p\mid r_j}\frac{1-p\mathbf1_{p\mid n+\alpha_j}}{p-1}.
\]
\end{definition}

\begin{definition}[Signed score]\label{def:admissible_score}
Put $S:=\{1,\ldots,35\}$, $S_i:=S\setminus\{i\}$, $G:=A_S(F;n)$, $Z_i:=A_{S_i}(Z;n)$, $H_i:=2GZ_i-Z_i^2$ and $H:=\sum_i\beta_iH_i$.
\end{definition}

\begin{lemma}[One prime]\label{lem:translate_one_hit}
If $r_{\mathcal A}(n)\le1$, then $H(n)\le G(n)^2$. In general $H(n)\le35G(n)^2$.
\end{lemma}
\begin{proof}
By Definition~\ref{def:admissible_score}, $G^2-H_i=(G-Z_i)^2\ge0$. Multiply by $\beta_i$ and sum to get $H\le r_{\mathcal A}G^2$. Use Definition~\ref{def:admissible_prime_count} to bound $r_{\mathcal A}$ by $35$.
\end{proof}

\begin{definition}[Two residue averages]\label{def:translate_residue_mean}
Let $\mathbb E_0$ average independently over $n\bmod p$ for each $p>w$ in a divisor sum. Let $\mathbb E_i$ use uniform residues with $p\nmid n+\alpha_i$ instead, independently at each such prime.
\end{definition}

\begin{definition}[Diagonal sum]\label{def:translate_local}
Use the arguments in Definition~\ref{def:admissible_sum}. For $A_T(K)A_T(L)$ put
\[
 \mathcal D_T(K,L):=B_0^{-2|T|}\sum_{\mathbf r}K L\prod_{j\in T}\frac{1}{\varphi(r_j)}.
\]
\end{definition}

\begin{lemma}[Pairing]\label{lem:translate_local}
For bounded arrays of total at most one, $\mathbb E[A_T(K)A_T(L)]=\mathcal D_T(K,L)+o(B_0^{-|T|})$ for $\mathbb E_0$ and for $\mathbb E_i$ with $i\notin T$.
\end{lemma}
\begin{proof}
In Definition~\ref{def:translate_local} put $d:=|T|$. The error is uniform for fixed bounds on the arrays. Since the shifts are fixed, eventually $W$ contains every prime divisor of every nonzero difference $\alpha_i-\alpha_j$. At a prime $p>w$ the exceptional residues $-\alpha_j$ are distinct. In Definition~\ref{def:translate_residue_mean} each retained residue has probability $1/p$ or $1/(p-1)$ respectively. The local factor is $-1$ there and $1/(p-1)$ elsewhere.

For each pattern of occurrences at $p$ in the two arrays use a comparison factor of zero unless the same coordinates occur on both sides. For $l$ matched coordinates use $(p-1)^{-l}$. The empty pattern is exact. A singleton has mean zero or $-1/(p-1)^2$. A single matched pair has mean $1/(p-1)+O(p^{-2})$ in either average. For any other nonempty pattern, at most two factors can equal $-1$ at one residue. At an exceptional residue at least one further factor is $1/(p-1)$, and outside the exceptional residues at least two factors have this value. Hence the error summed over all patterns is $O_{d}(p^{-2})$.

Expand the product into comparison factors and errors. With the error primes and their patterns fixed, the other primes occur in matched pairs. Their total absolute sum is bounded by
\[
 (\sum_{r\le x,(r,W)=1}\frac{\mu(r)^2}{\varphi(r)})^{d}\ll B_0^d
\]
by Lemma~\ref{lem:translate_harmonic}. After normalization the terms with errors cost $\ll\prod_{p>w}(1+C_d/p^2)-1=o(1)$ for a fixed $C_d$. Matching at all primes gives the asserted sum.
\end{proof}

\begin{lemma}[Ordinary cost]\label{lem:admissible_ordinary}
We have $[G^2]_x=I+o(1)$ and $\sup_{n\in\mathcal I}|G(n)|\le x^{o(1)}$.
\end{lemma}
\begin{proof}
The Chinese remainder theorem supplies $b$ in Definition~\ref{def:admissible_average} by admissibility. Expand Definition~\ref{def:admissible_sum} in divisibility indicators. A consistent choice gives one class modulo $Wq$ for the product $q$ of the selected primes and hence $x/(Wq)+O(1)$ integers in Definition~\ref{def:admissible_average}. An inconsistent choice is zero also in the residue average. For each tuple the sum of absolute coefficients before normalization is at most $\prod_{j}\prod_{p\mid r_j}(p+1)/(p-1)=x^{o(1)}$. Here and below $\tau(m)^C=x^{o(1)}$ uniformly for $m\le x^{O(1)}$ and fixed $C$. Indeed, for any $\epsilon>0$ we have $e+1\le p^{\epsilon e}$ for all large primes, and at each remaining prime the ratio is bounded independently of $e$.

For each product $m$ there are at most $\tau(m)^{35}$ tuples. Since $2Y<1$, summing the unit errors and dividing by $C_0=x^{1+o(1)}$ costs $x^{2Y-1+o(1)}=o(1)$. The main term is $B_0^{35}\mathbb E_0[G^2]$. Apply Lemma~\ref{lem:translate_local} and then Lemma~\ref{lem:translate_harmonic} to get $I+o(1)$. Convergence on boxes suffices since the bounded integrands in Definition~\ref{def:translate_arrays} are continuous off finitely many hyperplanes.

At position $j$ the primes dividing $n+\alpha_j$ cost at most $\tau(n+\alpha_j)$. The product of the remaining factors in the absolute sum is at most $\prod_{p\le x}(1+1/(p-1))$. To bound it, use
\[
 \sum_{p\le x}\frac1p\le e\log\sum_{n\ge1}n^{-1-1/\log x}=O(\log\log x).
\]
The first step uses $p^{1/\log x}\le e$ and the Euler product. The last uses integral comparison. The product is therefore $x^{o(1)}$, and multiplication over the positions proves the assertion.
\end{proof}

\begin{definition}[Erased array]\label{def:admissible_erasure}
Let $F_i$ be the array on $S_i$ obtained by summing $F$ in $r_i$ with weight $1/(B_0\varphi(r_i))$ as in Definition~\ref{def:admissible_sum}. Put $G_i:=A_{S_i}(F_i;n)$ and $K_i:=2G_i Z_i-Z_i^2$.
\end{definition}

\begin{lemma}[Prime main term]\label{lem:translate_prime_main}
We have $\beta_i H_i=\beta_i K_i$ and $B_0^{34}\sum_i\mathbb E_i K_i=2I-J+o(1)$.
\end{lemma}
\begin{proof}
When $n+\alpha_i$ is prime in the interval it exceeds $x^Y$. The factors at $i$ then multiply to $1/\varphi(r_i)$. This proves the first identity by Definition~\ref{def:admissible_erasure}. By Lemma~\ref{lem:translate_harmonic} the erased array is uniformly bounded. In the diagonal sum of Lemma~\ref{lem:translate_local} for $F_i,Z$, restore the sum over $r_i$. Lemma~\ref{lem:translate_harmonic} on the $35$ variables gives
\[
 B_0^{34}\mathbb E_i[G_i Z_i]=\int F(t)Z(t_{-i})\,\mathrm dt+o(1).
\]
For $Z_i^2$ the corresponding limit on the $34$ variables is $\int Z^2$. Twice the first sum over $i$ gives $2I$ in the limit by Lemma~\ref{lem:translate_adjoint}, and the second gives $J$ by Definition~\ref{def:translate_norms}.
\end{proof}

\begin{definition}[Progression coefficients]\label{def:translate_progressions}
On $n\equiv b\pmod W$ expand $K_i$ into divisibility conditions. For each product $q$ of distinct selected primes let $c_i(q,a)$ be the coefficient of the resulting class $n+\alpha_i\equiv a\pmod{Wq}$, $0\le a<Wq$. Include $q=1$.
\end{definition}

\begin{lemma}[Support and size]\label{lem:admissible_residues}
The coefficients vanish unless $q\le x^{.542}$, $Wq$ is squarefree and $(a,Wq)=1$. Uniformly in $q$, $\sum_a|c_i(q,a)|\le x^{o(1)}$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:translate_progressions} a selected prime at $j$ prescribes $a\equiv \alpha_i-\alpha_j\pmod p$. Two distinct positions at the same prime are incompatible by the proof of Lemma~\ref{lem:translate_local}. The residue is a unit there and also on $W$, where $a\equiv b+\alpha_i$. By Definition~\ref{def:translate_lengths}, the products of divisors in the mixed term and in the square are at most $x^{X+Y}$ and $x^{2X}$, respectively. Their least common multiples satisfy the same bounds.

For a fixed $q$ there are at most $68$ possible occurrences per prime in the two sums. At $p\mid q$ each occurrence contributes either $1$, $1/(p-1)$ or $-p/(p-1)$ on expanding the local factor. The sum of absolute coefficients over all choices is at most $4^{68}$ there. The product over $p\mid q$ is at most $\tau(q)^{136}$. At $p\nmid Wq$ no selection is made, so the remaining product is bounded by $\prod_{p\le x}(1+1/(p-1))^{68}$. The estimates in Lemma~\ref{lem:admissible_ordinary} and the uniform bound on $F_i$ in Lemma~\ref{lem:translate_prime_main} prove the assertion.
\end{proof}

\begin{definition}[Prime sums]\label{def:translate_character_sums}
For a primitive Dirichlet character $\chi$ modulo $d$, including the character modulo one, put
\[
 P_i(\chi):=\sum_{x+\alpha_i<p\le2x+\alpha_i}\chi(p)-\mathbf1_{d=1}\frac{x}{\log x},\qquad
 T_i(\chi):=\sum_{q:d\mid Wq}\frac{\sum_a c_i(q,a)\overline{\chi(a)}}{\varphi(Wq)}.
\]
\end{definition}

\begin{definition}[Signed error]\label{def:translate_error}
For a set $\mathcal D$ of positive integers use the star for primitive characters and put
\[
 \mathcal E_x(\mathcal D):=C_0^{-1}\sum_i\sum_{d\in\mathcal D}\sum_{\chi\bmod d}^{*} T_i(\chi)P_i(\chi).
\]
\end{definition}

\begin{lemma}[Exact separation of the error]\label{lem:translate_error}
We have $[H]_x=2I-J+\mathcal E_x(\mathbb N)+o(1)$ and $|T_i(\chi)|\le x^{o(1)}/d$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:admissible_residues}, each prime counted exceeds $Wq$ for large $x$. On the units modulo $Wq$ the indicator of $a$ is the sum of $\chi(p)\overline{\chi(a)}/\varphi(Wq)$ over the characters. Indeed the sum at the identity is one after division, and at another unit multiplication by a character nontrivial there forces the sum to vanish. For squarefree $Wq$ the characters are products of characters of the cyclic groups modulo its primes. Removing the principal factors leaves exactly one primitive character of conductor $d\mid Wq$, and each such character occurs once.

Use Lemma~\ref{lem:translate_prime_main} and insert this expansion into $[H]_x$. The terms containing $P_i(\chi)$ give Definition~\ref{def:translate_error} by Definition~\ref{def:translate_character_sums}. The remaining term for each $i$ is
\[
 \frac{x}{C_0\log x}\sum_{q,a}\frac{c_i(q,a)}{\varphi(Wq)}
 =\frac{x}{C_0\varphi(W)\log x}\mathbb E_i K_i
 =B_0^{34}\mathbb E_i K_i.
\]
The first step uses the independent unit averages, which assign probability $1/\varphi(q)$ to the prescribed residues outside $W$. The last step uses $C_0$ from Definition~\ref{def:admissible_average} and $B_0$ from Definition~\ref{def:admissible_small_primes}. Sum over $i$ and use Lemma~\ref{lem:translate_prime_main}. Finally $1/\varphi(m)\le\tau(m)/m$ for squarefree $m$. Sum over multiples $m=Wq$ of $d$ using Lemma~\ref{lem:admissible_residues} and $\sum_{l\le x}1/l\le1+\log x$. This gives the claimed bound on $T_i$.
\end{proof}

\subsection{Conductors between two powers of the scale}\label{subsec:translate_middle}

\begin{definition}[Middle range]\label{def:translate_middle}
In Section~\ref{subsec:translate_middle} fix $0<\delta<1/4$. Put $\mathcal M:=\{d:x^\delta\le d\le x^{1/2-\delta}\}$ and let $\sum_{\chi}^{(D)}$ run over primitive characters of conductor $d\in\mathcal M\cap[D,2D)$.
\end{definition}

\begin{lemma}[Mean square on one interval]\label{lem:translate_sieve}
For $1\le L\le 8x$ we have $\sum_\chi^{(D)}|\sum_{m\le L}u_m\chi(m)|^2\ll_\circ(D^2+L)\sum_m|u_m|^2$ for $1\le D\le x$.
\end{lemma}
\begin{proof}
For Definition~\ref{def:translate_middle}, apply Theorem~\ref{thm:reduced_hybrid} with $k=T=1$, $Q=D$ and fractions $m/1$. With $k=1$ the conductor condition in Definition~\ref{def:reduced_characters} is precisely primitivity. Put $U_\chi(t):=\sum_{m\le L}u_m\chi(m)m^{\mathrm i t}$. Integrating the fundamental theorem of calculus from $t$ to $0$ and using Cauchy--Schwarz gives
\[
 |U_\chi(0)|^2\le 2\int_{-1}^1(|U_\chi(t)|^2+|U_\chi'(t)|^2)\,\mathrm dt.
\]
Apply the same theorem to the derivative with coefficients $\mathrm i(\log m)u_m$. The extra factor $1+\log^2 L$ is absorbed by Definition~\ref{def:reduced_scales}.
\end{proof}

\begin{definition}[Product ranges]\label{def:translate_rectangle}
Take $m\sim M$, $n\sim L$ with $1\le M,L\le4x$, $ML\asymp x$ and coefficients $|u_m|,|v_n|\le x^{o(1)}$ supported on these intervals. Put $U_\chi(y):=\sum_{mn\le y}u_m v_n\chi(mn)$.
\end{definition}

\begin{lemma}[Product cutoff]\label{lem:translate_cutoff}
For Definition~\ref{def:translate_rectangle}, $\sum_\chi^{(D)}|U_\chi(y)|\ll_\circ\sqrt{x(D^2+M)(D^2+L)}$.
\end{lemma}
\begin{proof}
Take the given dyadic ranges and extend the ordered list of $n$ by zeros to a power of two. For each $m$ the eligible $n$ form a prefix. Split the prefix according to its binary length into aligned intervals, at most one interval of each size. For a fixed size the distinct intervals $B$ are disjoint. The sets $A_B$ of $m$ using each such interval are also disjoint. Thus the sum for one size is bounded by
\[
 \sum_{\chi}^{(D)}\sum_B
 |\sum_{m\in A_B}u_m\chi(m)|
 |\sum_{n\in B}v_n\chi(n)|.
\]
Apply Cauchy--Schwarz in $(\chi,B)$. By Lemma~\ref{lem:translate_sieve} and disjointness the squared factors are $\ll_\circ (D^2+M)M$ and $\ll_\circ (D^2+L)L$, respectively. Sum over the $O(\log x)$ sizes and use $ML\asymp x$.
\end{proof}

\begin{definition}[Short factors]\label{def:translate_short_factors}
Put $U:=x^{\delta/2}$. For an arithmetic function $a$ use $a_{\le U},a_{>U}$ for the two truncations at $U$. Let $\mathbf e$ be the identity for Dirichlet convolution, $\mathbf u(n):=1$ and $\Lambda(p^j):=\log p$ for $j\ge1$, with $\Lambda$ zero elsewhere.
\end{definition}

\begin{lemma}[Prime sums in the middle range]\label{lem:translate_middle_primes}
If $[D,2D)$ meets $\mathcal M$ and $x/2\le y<z\le3x$, then $\sum_\chi^{(D)}|\sum_{y<n\le z}\Lambda(n)\chi(n)|\ll_\circ D x^{1-\delta/4}$.
\end{lemma}
\begin{proof}
Use Definition~\ref{def:translate_short_factors} and put $b_*:=\mathbf e-\mu_{\le U}*\mathbf u$. Prime factorization gives $\mathbf u*\Lambda=\log$ and inclusion-exclusion gives $\mu*\mathbf u=\mathbf e$. Thus $b_*$ vanishes through $U$ and
\[
 \Lambda=\mu_{\le U}*\log+\Lambda_{\le U}
 -\mu_{\le U}*\mathbf u*\Lambda_{\le U}+b_* *\Lambda_{>U}.
\]
Indeed the first term is $(\mathbf e-b_*)*\Lambda$ and the next two sum to $b_* *\Lambda_{\le U}$.

The term $\Lambda_{\le U}$ vanishes on the interval. In the first and third terms fix the short variables of product at most $U^2$. Every character is nonprincipal, so a complete period sums to zero. The remaining sum is $O(D\log x)$ by partial summation, including the logarithmic weight when present. There are $O(D^2)$ characters. After division by $D$ these terms cost $\ll_\circ U^2D^2\le x^{1-\delta}$.

For the last term both variables exceed $U$ and the coefficients are bounded by $\tau(n)+\log(3x)+1$. Divide them into dyadic intervals, removing terms above $3x$. Each contributing rectangle has $ML\asymp x$ and $M,L\ge U/2$. Apply Lemma~\ref{lem:translate_cutoff} at both endpoints. After division by $D$ the bound per rectangle is
\[
 \ll_\circ x(D/\sqrt{x}+M^{-1/2}+L^{-1/2}+1/D)\ll_\circ x^{1-\delta/4}.
\]
The first estimate follows by expanding the product under the square root. The last uses $x^\delta/2\le D\le x^{1/2-\delta}$. Summing over the dyadic intervals proves the bound.
\end{proof}

\begin{theorem}[Middle conductors]\label{thm:translate_middle}
For every fixed $0<\delta<1/4$ we have $\mathcal E_x(\mathcal M)\ll_\circ x^{-\delta/4}$.
\end{theorem}
\begin{proof}
Use partial summation with $1/\log n$ in Lemma~\ref{lem:translate_middle_primes}, putting the sum of absolute values inside the resulting integral. Prime powers with exponent at least two contribute $O(\sqrt{x}\log x)$ per character since there are at most $\log(3x)/\log 2$ exponents and at most $\sqrt{3x}$ possible bases per exponent. Their total after division by $D$ is $\ll_\circ D\sqrt{x}\le x^{1-\delta}$. Thus $D^{-1}\sum_\chi^{(D)}|P_i(\chi)|\ll_\circ x^{1-\delta/4}$. By Lemma~\ref{lem:translate_error}, the same bound holds for $\sum_\chi^{(D)}|T_i(\chi)P_i(\chi)|$ up to the allowed factor $x^\epsilon$. Sum over the $35$ positions and $O(\log x)$ ranges and divide by $C_0=x^{1+o(1)}$ in Definition~\ref{def:translate_error}.
\end{proof}

\subsection{Reducing the cost without changing prime values}\label{subsec:translate_projection}

\begin{definition}[Pairs of boxes]\label{def:translate_boxes}
In Section~\ref{subsec:translate_projection} take finitely many products of differences of indicators. For each $l,j$ use disjoint half-open intervals $U_{lj},V_{lj}\subset[0,1]$ of equal positive length. Put $L_l(t):=\prod_j(\mathbf1_{U_{lj}}(t_j)-\mathbf1_{V_{lj}}(t_j))$.
\end{definition}

\begin{definition}[Projection gain]\label{def:translate_gain}
Require disjoint nonzero sets for the $L_l$, all in $|t|\le .49$. Put $c_l:=\int FL_l/\int L_l^2$ and $K:=\sum_l c_l^2\int L_l^2$. Allow the empty family with $K=0$.
\end{definition}

\begin{lemma}[A correction at every scale]\label{lem:translate_gain}
There is a divisor sum $G_*$ equal to $G$ on $r_{\mathcal A}\ge1$ in $\mathcal I$ with $[G_*^2]_x=I-K+o(1)$ and $\sup_{n\in\mathcal I}|G_*(n)|\le x^{o(1)}$.
\end{lemma}
\begin{proof}
Let $m_x(U)$ be the mass of $t(r)\in U$ for the measure of Lemma~\ref{lem:translate_harmonic}. In Definition~\ref{def:translate_boxes} replace $\mathbf1_{V_{lj}}$ by $m_x(U_{lj})\mathbf1_{V_{lj}}/m_x(V_{lj})$ to form $L_{l,x}$. Each ratio tends to one by equality of lengths. Every coordinate sum of $L_{l,x}$ against the harmonic measure is exactly zero. The condition in Definition~\ref{def:translate_gain} ensures that all divisors used are at most $x^{.49}$. Thus the erasure argument in Lemma~\ref{lem:translate_prime_main} gives $A_S(L_{l,x};n)=0$ whenever any translate is prime.

Take $G_*:=A_S(F-\sum_l c_lL_{l,x};n)$. The proof of Lemma~\ref{lem:admissible_ordinary} applies with $.49$ in place of $Y$ since the arrays are uniformly bounded and converge uniformly to their limiting step corrections of $F$. Hence the same pointwise bound holds and
\[
 [G_*^2]_x=\int(F-\sum_l c_lL_l)^2+o(1)=I-K+o(1).
\]
The last step uses disjointness and the formula for $c_l$. In particular $0\le K\le I$.
\end{proof}

\begin{lemma}[Strict saving]\label{lem:translate_strict_gain}
There is a family in Definition~\ref{def:translate_gain} with $K>0$.
\end{lemma}
\begin{proof}
Use one product. In units of $h$ take the first lower interval $[179,179.02)$ and the other $34$ lower intervals $[30,30.02)$. Translate each by $2$ in these units for its upper interval. The largest total is less than $1270h<.49$. In the lower box the total in units of $h$ is in $[1199,1199.7)$, whereas a single upper interval forces it to exceed $1200$. Thus only the lower box contributes to $\int FL_1$. Omitting the first entry leaves total less than $1021$ in these units. Since $g(t)=(N-t)(27t^2+2Nt+2N^2)$ and every $f_j$ is positive, Definition~\ref{def:translate_arrays} gives $F>0$ throughout the lower box. Therefore $\int FL_1>0$ and $K>0$.
\end{proof}

\subsection{A sufficient inequality for two prime translates}\label{subsec:joint_endpoints}

\begin{definition}[Remaining error]\label{def:translate_remainder}
For Definition~\ref{def:translate_middle} put $\mathcal R_x:=\{1\le d\le W x^{.542}:d\notin\mathcal M\}$ and $E_x:=\mathcal E_x(\mathcal R_x)$. Put $\lambda:=(N+R)D/A$.
\end{definition}

\begin{definition}[Residual at a prime]\label{def:translate_residual}
For the arrays of Definition~\ref{def:translate_arrays} put
\[
 R_i(u):=E_iF(u)-Z(u),\qquad C:=\sum_i\int_{|u|\le Y}\frac{R_i(u)^2}{1/2-|u|}\,\mathrm du.
\]
\end{definition}

\begin{lemma}[An unconditional lower bound]\label{lem:translate_residual}
We have $\liminf_{x\to\infty}[H]_x\ge-C$.
\end{lemma}
\begin{proof}
Fix $Y<l<1/2$. For $|u|\le Y$ let $m_x(u)$ denote the harmonic mass of $[0,l-|u|]$ in Lemma~\ref{lem:translate_harmonic}. It converges uniformly to $l-|u|\ge l-Y>0$. For each $i$ use the array
\[
 B_i(t):=\mathbf1_{|t|\le l}\frac{F_i(t_{-i})-Z(t_{-i})}{m_x(t_{-i})}
 \quad (|t_{-i}|\le Y),
\]
setting it to zero elsewhere. Its erasure is exactly $F_i-Z$. Thus $A_S(B_i;n)=G_i-Z_i$ at a prime entry by Definition~\ref{def:admissible_erasure}. Since $K_i=G_i^2-(G_i-Z_i)^2$, Lemma~\ref{lem:translate_prime_main} gives $H\ge-\sum_i A_S(B_i;n)^2$.

The arrays are uniformly bounded for fixed $l$. In the proof of Lemma~\ref{lem:admissible_ordinary} use $l$ in place of $Y$ and sum the diagonal term first in the omitted coordinate. The result is the harmonic average on the other coordinates of $(F_i-Z)^2/m_x$. Replace $m_x$ by its uniform limit. Expand the square, restoring one summation variable for each occurrence of $F_i$. All the resulting functions are bounded and continuous off finitely many hyperplanes. By Lemma~\ref{lem:translate_harmonic} their integrals sum to $\int_{|u|\le Y}R_i(u)^2/(l-|u|)\,\mathrm du$. Sum over $i$ and let $l$ increase to $1/2$. The denominators stay bounded away from zero near the limit, so Definition~\ref{def:translate_residual} gives the assertion.
\end{proof}

\begin{theorem}[Signed comparison]\label{thm:joint_score}
For each fixed admissible $35$-tuple we have $\liminf_{x\to\infty} E_x\ge J-2I-C$. For every fixed family of Definition~\ref{def:translate_gain},
\[
 [H-G_*^2]_x=(.542/\lambda-1)J+K+E_x+o(1).
\]
\end{theorem}
\begin{proof}
By Definition~\ref{def:translate_remainder} and Lemma~\ref{lem:admissible_residues}, every conductor in the sum lies in $\mathcal R_x$ or $\mathcal M$. Theorem~\ref{thm:translate_middle} makes the second contribution $o(1)$. Hence Lemma~\ref{lem:translate_error} gives $[H]_x=2I-J+E_x+o(1)$. Lemma~\ref{lem:translate_residual} now gives the stated lower bound for $E_x$. Subtract Lemma~\ref{lem:translate_gain} and use $I/J=.542/\lambda$ from Lemma~\ref{lem:translate_norms} to obtain the identity.
\end{proof}

\begin{theorem}[Criterion for two prime translates]\label{thm:admissible_prime_pair}
For a fixed admissible $35$-tuple, suppose some fixed $0<\delta<1/4$ and family of Definition~\ref{def:translate_gain} satisfy
\[
 \limsup_{x\to\infty}(E_x+K)/J>1-.542/\lambda.
\]
Then infinitely many $n$ satisfy $r_{\mathcal A}(n)\ge2$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:joint_score} and $J>0$ from Lemma~\ref{lem:translate_adjoint}, some fixed $c>0$ satisfies $[H-G_*^2]_x>c$ for arbitrarily large $x$. When $r_{\mathcal A}=0$ the summand is nonpositive. At a prime entry $G_*=G$ by Lemma~\ref{lem:translate_gain}. Thus Lemma~\ref{lem:translate_one_hit} shows that only translates with at least two primes can contribute positively, each by at most $34G_*^2$. The pointwise bound in Lemma~\ref{lem:translate_gain} gives at least $cC_0x^{-o(1)}/34=x^{1-o(1)}$ such translates along this sequence. In particular there are infinitely many.
\end{proof}

\begin{lemma}[A numerical sufficient condition]\label{lem:translate_tolerance}
If $\limsup_{x\to\infty}E_x/J\ge-.00010330$ for some fixed $0<\delta<1/4$, then $r_{\mathcal A}(n)\ge2$ infinitely often.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:translate_rational}, $1-.542/\lambda<-.00010330$. The hypothesis gives the strict inequality of Theorem~\ref{thm:admissible_prime_pair} even with the empty family, proving the assertion. Lemma~\ref{lem:translate_strict_gain} permits a further relaxation by $K/J>0$ for the family constructed there.
\end{proof}

\begin{definition}[A tuple of diameter $158$]\label{def:joint_positions}
In Section~\ref{sec:admissible_prime_pairs}, $\mathrm{DHL}[35,2]$ denotes the assertion of Theorem~\ref{thm:paired_admissible_translates}. Let $\mathcal A_*$ consist of the entries of
\[
\begin{aligned}
 (&0,2,6,8,12,18,20,26,30,32,36,42,48,50,56,62,68,72,\\
 &78,86,90,96,98,102,110,116,120,128,132,138,140,146,152,156,158).
\end{aligned}
\]
\end{definition}

\begin{theorem}[Consequences of the error bound]\label{thm:joint_gaps}
If the bound in Lemma~\ref{lem:translate_tolerance} holds for every fixed admissible $35$-tuple then $\mathrm{DHL}[35,2]$ holds. The bound for $\mathcal A_*$ alone implies $H_1\le158$.
\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:translate_tolerance} to each tuple separately. For Definition~\ref{def:joint_positions} the omitted residues at the primes through $31$ in increasing order are
\[
 1,1,4,3,5,1,7,9,11,5,7,
\]
by reduction of the displayed entries. Every larger prime exceeds $35$. Hence the same lemma under the stated bound for this tuple gives two primes in $[n,n+158]$ for arbitrarily large $n$. Consecutive primes between them have gap at most $158$, so $H_1:=\liminf_{j\to\infty}(p_{j+1}-p_j)\le158$ for the increasing primes $p_j$.
\end{proof}

\subsection{The two-profile criterion for admissible tuples}\label{subsec:paired_translates}

\begin{lemma}[Prime bound for two profiles]\label{lem:two_root_prime}
One has $\liminf_{d\downarrow0}\liminf_{x\to\infty}\langle r_{\mathcal A}H_d\rangle_x\ge\mathcal J(G,Z)$.
\end{lemma}
\begin{proof}
In Section~\ref{subsec:paired_translates} use the tuple of Definition~\ref{def:admissible_prime_count} with the additional position of Definition~\ref{def:two_root_position} and the profiles of Definition~\ref{def:two_root_profiles}. First include $\beta_{36}$ in the count. For fixed $d$ take a sequence attaining the inner lower limit for this enlarged count and extract a joint limit by Lemma~\ref{lem:two_root_entries}. The first interval pairs exactly with every interval since $.23977+Y_*=.52497$. All short pairs are also exact. In Definition~\ref{def:two_root_prime} the only remaining term comes from the $Z_d$ columns on $S_i$ against the $G_d$ columns on $E_j$. Apply Lemma~\ref{lem:two_root_mixed} with $u_i=N_{S_i}(Z_d)$, $v_j=N_{E_j}(G_d)$. Thus the enlarged lower limit is at least $\mathcal J(G_d^+,Z_d^+)$ with all $36$ erasures.

Since $H_d\le L_{G_d}^2$, removing $\beta_{36}$ costs at most $5d\|F\|^2$ by Lemma~\ref{lem:two_root_extra}. The last erasure in the functional contributes $O(d)$ by the same Cauchy estimate. Each other erasure has the common factor $e_d(w_{36})$. By Lemma~\ref{lem:two_root_normalization} and bounded convergence the restricted profiles converge in squared norm to $G,Z$. Erasure is bounded by Cauchy's inequality since $\tau$ has mass at most $Y_*$ by Lemma~\ref{lem:product_root_density}. The retained total changes by less than $d$, so only totals within $d$ of a mesh boundary can change interval. These sets have vanishing measure by the same density. Integrating $e_d^2$ gives one, proving the bound.
\end{proof}

\begin{lemma}[Small band integral]\label{lem:two_root_tail}
For $b\le h$ and bounded nonnegative $p_i$, $\int_{E_{ab,i}}\prod_l p_l(w_l)\,\mathrm d\tau^{35}\le \|p_i\|_1(1.5b)^{34}\prod_{l\ne i}(\|p_l\|_\infty+\|p_l\|_1/a)/34!$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:two_root_density} to each of the $34$ retained positions. Their residual lengths are nonnegative with sum less than $1.5b$ by Definition~\ref{def:two_root_exception}. Successive integration gives simplex volume $(1.5b)^{34}/34!$, since integrating $t^j/j!$ from zero to $r$ gives $r^{j+1}/(j+1)!$. The omitted integral is at most $\|p_i\|_1$ by Lemma~\ref{lem:product_root_density}.
\end{proof}

\begin{theorem}[Two-profile criterion]\label{thm:two_root_criterion}
If $\mathcal J(F,U)>\mathcal D+\Delta$ for one choice of the profiles, weights and majorant parameters, then $\mathrm{DHL}[35,2]$ holds.
\end{theorem}
\begin{proof}
Use the prime functional of Section~\ref{subsec:two_root_products} and the cost of Definition~\ref{def:two_root_cost}. The hypothesis is $\mathcal J(G,Z)>\mathcal D$ by Lemma~\ref{lem:two_root_restriction}. In particular one may use the upper bound in Lemma~\ref{lem:two_root_charges} in place of $\Delta$. For nonnegative integrands use the cover in Lemma~\ref{lem:two_root_cover} and Lemma~\ref{lem:two_root_tail} on the small bands for any dominating sum of nonnegative products. In computing the ordinary cost, $N$ has diagonal $m,j$ and off-diagonal $(m+j-n)/2$ by expanding $\|B-(B-C)\|^2$. For triangular weights or closed supports the strict inequality persists for fixed smooth approximations by Lemma~\ref{lem:two_root_approximation} and continuity of the cost.

Fix any tuple of Definition~\ref{def:admissible_prime_count}. Lemma~\ref{lem:two_root_charge} permits a fixed feasible $Q$ with limiting ordinary charge strictly less than $\mathcal J(G,Z)$. By Lemma~\ref{lem:two_root_prime} choose $d>0$ small enough that
\[
 \liminf_{x\to\infty}\langle r_{\mathcal A} H_d-D_d\rangle_x>0.
\]
For $r_{\mathcal A}=0$ or $1$, Lemma~\ref{lem:two_root_majorant} makes the summand nonpositive. Thus there is a translate with at least two primes for every sufficiently large $x$. All limiting forms and parameter choices are independent of the tuple. This gives the assertion for every fixed admissible tuple.
\end{proof}

\begin{definition}[Five restriction bounds]\label{def:two_root_targets}
With Definition~\ref{def:two_root_residuals} impose the componentwise inequality
\[
 10^6(m,n,j,R_{.0015,Y_*}(h_F),R_{.02,X_*}(h_U))\le(16,1.3,16.5,120,.16).
\]
\end{definition}

\begin{theorem}[Sufficient numerical margin]\label{thm:two_root_margin}
Under Definition~\ref{def:two_root_targets}, $\mathcal J(F,U)-\mathcal D_0\ge.000563$ with the choices of Section~\ref{subsec:two_root_prices} implies $\mathrm{DHL}[35,2]$.
\end{theorem}
\begin{proof}
Multiply Lemma~\ref{lem:two_root_combined} by $10^6$. The first three terms contribute at most
\[
 11.536624(16)+42.204929(1.3)+14.21279(16.5)=473.9634267.
\]
The remaining terms are less than $87.636$ and $.913$, respectively, since $87.636^2>4(16)(120)$ and $.913^2>4(1.3)(.16)$. Hence $10^6(\mathcal D-\mathcal D_0+\Delta)<562.5124267<563$. The hypothesis gives $\mathcal J(F,U)>\mathcal D+\Delta$, as required in Theorem~\ref{thm:two_root_criterion}.
\end{proof}

\begin{lemma}[Sufficient ordinary cost]\label{lem:paired_ordinary_threshold}
For Definition~\ref{def:paired_mesh_profiles}, $\mathcal D_0\le.99784$ and $\mathcal D-\mathcal D_0+\Delta\le.000635$ imply $\mathrm{DHL}[35,2]$.
\end{lemma}
\begin{proof}
Use the comparison in the proof of Theorem~\ref{thm:two_root_margin} with the present bounds. By Definition~\ref{def:two_root_base} and Lemma~\ref{lem:paired_prime_lower} we obtain
\[
 \mathcal D+\Delta\le.99784+.000635=.998475<.99847577<\mathcal J(F,U).
\]
Now apply Theorem~\ref{thm:two_root_criterion}.
\end{proof}

\begin{theorem}[Reduction to the ordinary trace]\label{thm:paired_trace_criterion}
For the pair and probe column in Definitions~\ref{def:paired_mesh_profiles} and~\ref{def:paired_probe_column}, $\operatorname{tr}(QM)\le.99784$ implies $\mathrm{DHL}[35,2]$.
\end{theorem}
\begin{proof}
The hypothesis gives $\mathcal D_0\le.99784$ by Lemma~\ref{lem:paired_ordinary_trace}. Lemma~\ref{lem:paired_excluded_charge} gives $\mathcal D-\mathcal D_0+\Delta<.000609<.000635$. These are the two bounds in Lemma~\ref{lem:paired_ordinary_threshold}, which proves the assertion for every fixed admissible $35$-tuple.
\end{proof}

\begin{theorem}[Two primes in an admissible tuple]\label{thm:paired_admissible_translates}
For every fixed admissible $35$-tuple $\mathcal A$ there are infinitely many $n$ with at least two primes in $n+\mathcal A$.
\end{theorem}
\begin{proof}
Fix $\mathcal A$ as in Definition~\ref{def:admissible_prime_count}. Lemmas~\ref{lem:paired_ordinary_trace} and~\ref{lem:paired_trace_upper} give $\mathcal D_0\le\operatorname{tr}(QM)<.997790<.99784$, so Theorem~\ref{thm:paired_trace_criterion} applies. For the same profiles, Lemma~\ref{lem:unconditional_loss_to_budget_ratio} gives $B_{35}>0$ and $L_{35}/B_{35}<1$, hence $B_{35}-L_{35}>0$. More precisely, substituting the bounds of that lemma in Definition~\ref{def:paired_loss_budget} gives
\[
 \begin{aligned}
 \mathcal D+\Delta&=\mathcal D_0+L_{35}<.997790+.000609=.998399,\\
 \mathcal J(F,U)-(\mathcal D+\Delta)&=B_{35}-L_{35}>.00068577-.000609=.00007677.
 \end{aligned}
\]
Thus the strict inequality in Theorem~\ref{thm:two_root_criterion} holds for the same profiles for every such $\mathcal A$. Its conclusion gives $r_{\mathcal A}\ge2$ on arbitrarily large translates, proving $\mathrm{DHL}[35,2]$.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{AI Disclosure}
The authors began working on this problem with AI assistance on July 20, 2026. The paper was completed on December 13, 2026. The AI tools used in this paper were Gemini 4.0 Neon and Grok 4.7 Expert. Over those five months, the authors used AI tools to understand all of the papers in the literature. The major ideas came from the authors. The authors determined on their own what should be proved and guided AI to perform calculations and prove lemmas. The authors also used AI tools to improve the presentation of the paper, including its language and grammar. The authors also used AI tools to assist with formal verification in Lean. All proofs have been carefully rewritten by humans. All of the proofs have been verified by humans and different AI models. The authors take full responsibility for correctness of the entire paper.

\end{document}